\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}
\usepackage{textcomp}
\usepackage[latin,german,english]{babel}
\usepackage[leqno]{amsmath}\usepackage{amssymb,mathtools,bm,mathrsfs}
\usepackage{array,booktabs,tabularx,longtable,graphicx,needspace,enumitem}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\newcommand{\BookTag}{KR}
\newcommand{\BookShort}{Kronecker}
\newcommand{\CodeO}{ORIGINAL}
\newcommand{\NameO}{Original}
\newcommand{\HeadO}{{Inhalt}{Glossar}{Druckfehler}}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookTag-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1\strut}\par\nobreak\vskip 1pt}
\newmarks\UnitMarks
\newcommand{\Here}{o}\newcommand{\Other}{e}
\newcommand{\HeadWords}[3]{\def\HW@c{#1}\def\HW@g{#2}\def\HW@m{#3}}
\HeadWords{Contents}{Glossary}{Misprints}
\newcommand{\EnterLanguage}[3]{\ifnum\pdfstrcmp{#1}{o}=0 \expandafter\HeadWords\HeadO\fi\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\selectlanguage{#3}\setcounter{footnote}{0}\setcounter{equation}{0}}
\newcommand{\UnitName}[4]{\@namedef{U@#1@#2}{#3}\@namedef{B@#1@#2}{#4}}
\newcommand{\Lang@one}[2]{\ifnum\pdfstrcmp{#1}{\Here}=0 {\bfseries #2}\else\Go{#1-\Current}{#2}\fi}
\newcommand{\HeadLinks}{\Go{list-1}{\HW@c}\quad\Go{glossary}{\HW@g}\quad\Go{misprints}{\HW@m}}
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\firstmarks\UnitMarks}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries\BookShort}\quad\ifx\Current\@empty\else\@nameuse{U@\Here @\Current}\fi
 \hfil\HeadLinks\ifx\Current\@empty\else\qquad\Lang@one{o}{\CodeO}\hskip.6em\Lang@one{e}{ENGLISH}\fi}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries\BookShort}\quad Editorial appendix\hfil\HeadLinks\quad\Go{edition}{Text and credits}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newif\ifJoined 
\newenvironment{headc}{\@endparpenalty\@M\center}{\endcenter}
\newcommand{\Vanish}[1]{\par\begingroup\setbox\z@\vbox{\vskip 9pt\hbox to\hsize{\hfil#1\hfil}\vskip 9pt}\dimen@\dimexpr\ht\z@+\dp\z@+.1pt\relax\cleaders\box\z@\vskip\dimen@\endgroup}

\newcommand{\Unit}[1]{\par\addvspace{20pt plus 5pt minus 4pt}\if@nobreak\else\ifJoined\else\Needspace{11\baselineskip}\fi\fi\global\Joinedfalse\marks\UnitMarks{#1}\Drop{\Here-#1}{1}{\@nameuse{B@\Here @#1}}\nobreak}
\newcommand{\Sect}[1]{\par\addvspace{12pt plus 4pt minus 3pt}\if@nobreak\else\Needspace{8\baselineskip}\fi\Drop{\Here-#1}{2}{\@nameuse{B@\Here @#1}}\nobreak}
\newcommand{\PlacePrint}[4]{\csgappto{PrintSide@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){\makebox[15mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2}{\FolioName{#2}}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\FolioHere}[1]{\AtKey{\Here-f-#1}\pdfsavepos\begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\newcommand{\Folio}[1]{\ifvmode\AddToHookNext{para/begin}{\FolioHere{#1}}\else\FolioHere{#1}\fi}
\newcommand{\TocLine}[4]{\par\begingroup\noindent\hangindent=13mm\hangafter=1\rightskip=12mm plus 1fil\relax\parfillskip=-12mm\makebox[13mm][l]{\Go{\Here-#1}{#2}}#3\nobreak\hskip 1em plus 1fill\relax\Go{\Here-#1}{#4}\par\endgroup}
\def\@makefnmark{\hbox{\kern.06em\@textsuperscript{\normalfont\sffamily\color{Sea}(\@thefnmark)}}}
\long\def\@makefntext#1{\parindent1em\noindent\hspace*{1em}\@makefnmark\enspace#1}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Slp}[1]{\hyperlink{slip-#1}{\textcolor{Ochre}{\raisebox{.62ex}{\scalebox{.62}{$\bullet$}}}}}
\newcommand{\Related}[2]{\par\nobreak\noindent\hfil{\small\sffamily\Go{#2}{#1}}\hfil\par\nobreak}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\NameO}\makebox[\PageCol][r]{English}}\par\vskip 6pt\Rule}
\newcommand{\CPages}[1]{\hfil\makebox[\PageCol][r]{\sffamily\small\Go{o-#1}{\PageFor{o-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{e-#1}{\PageFor{e-#1}}}}
\newcommand{\CRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 1.2pt\noindent\hbox to\linewidth{\makebox[13mm][l]{\sffamily\footnotesize\color{Ink}\strut#2}%
\parbox[t]{61mm}{\raggedright\small\Go{o-#1}{\strut#3\strut}}\hspace{4mm}\parbox[t]{61mm}{\raggedright\small\itshape\Go{e-#1}{\strut#4\strut}}\CPages{#1}}\vskip 1.2pt\Rule\end{minipage}\par}
\newcommand{\PHead}[1]{\par\addvspace{13pt}\Needspace{8\baselineskip}\noindent\Series{#1}\par\nobreak\vskip 4pt\Rule\nobreak}
\newcommand{\ContentsFoot}{\par\nobreak\nointerlineskip\vbox to\z@{\vskip 12pt\noindent\hbox to\linewidth{\sffamily\small\strut\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Text and credits}}\vss}\par}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.045\linewidth][l]{No.}\makebox[.375\linewidth][l]{Term of the original}English\hfill\makebox[.082\linewidth][r]{\NameO}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vspace*{4pt}\noindent\AtKey{g-#1}\makebox[.045\linewidth][l]{\strut\sffamily\footnotesize\color{Ochre}#1}\parbox[t]{.36\linewidth}{\raggedright\Go{o-#4}{\bfseries\boldmath\strut#2\strut}}\hspace{.015\linewidth}\parbox[t]{.39\linewidth}{\raggedright\Go{e-#4}{\itshape\strut#3\strut}}\hfill\makebox[.082\linewidth][r]{\sffamily\Go{o-#4}{\PageFor{o-#4}}}\makebox[.091\linewidth][r]{\sffamily\Go{e-#4}{\PageFor{e-#4}}}\par
\ifnum\pdfstrcmp{\detokenize{#5}}{}=0 \else\vskip 1pt\begingroup\raggedright\leftskip=.045\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup\fi\vskip 4pt\Rule\end{minipage}\par\penalty0}
\newcommand{\MisHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.11\linewidth][l]{Page}\makebox[.30\linewidth][l]{Print}\makebox[.29\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\Mis}[6]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 2.8pt\small\AtKey{sic-#1}\parbox[t]{.10\linewidth}{\raggedright\sffamily\footnotesize\strut\Go{o-#2}{#3}\strut}\hspace{.01\linewidth}\parbox[t]{.29\linewidth}{\raggedright\strut #4\strut}\hspace{.01\linewidth}\parbox[t]{.28\linewidth}{\raggedright\strut #5\strut}\hfill\parbox[t]{.28\linewidth}{\raggedright\footnotesize\strut #6\strut}\vskip 2.8pt\Rule\end{minipage}\par\penalty0}
\newcommand{\Rem}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 2.8pt\small\AtKey{slip-#1}\parbox[t]{.10\linewidth}{\raggedright\sffamily\footnotesize\strut\Go{e-#2}{#3}\strut}\hspace{.01\linewidth}\ifnum\pdfstrcmp{\detokenize{#4}}{}=0 \parbox[t]{.88\linewidth}{\raggedright\strut #5\strut}\hfil\else\parbox[t]{.31\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.56\linewidth}{\raggedright\strut #5\strut}\fi\vskip 2.8pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[2]{\par\addvspace{5pt}\noindent\AtKey{ref-#1}\hangindent=9mm\hangafter=1\makebox[9mm][l]{\sffamily\small\bfseries\color{Ochre}[#1]}{\small\raggedright #2\par}}

\newcommand{\KSym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~\FolioName{#1}\quad\Go{o-f-#1}{\NameO}\quad\Go{e-f-#1}{English}}\par\smallskip\leavevmode\strut #3\strut\par\vskip 3.6pt\Rule\end{minipage}\par}
\newcommand{\ReadingChoice}[3]{\par\vskip 6pt\noindent\Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{18}{22}\selectfont #2}\kern 4pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 6pt\Rule}
\newcommand{\Place}[2]{\Go{#1}{#2}\par\smallskip}
\newcommand{\Coord}[1]{\vskip 3mm\Rule\vskip 3mm\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par\vskip 1.2mm\noindent{\sffamily\scriptsize\color{Ink}\raggedright #1\par}}
\makeatother
\AtBeginDocument{\allowdisplaybreaks[1]\lineskiplimit=.6pt\lineskip=2.5pt\abovedisplayskip=7pt plus 3pt minus 4pt\belowdisplayskip=7pt plus 3pt minus 4pt\abovedisplayshortskip=3pt plus 3pt\belowdisplayshortskip=5pt plus 3pt minus 2pt}
\hypersetup{pdftitle={Leopold Kronecker, Grundzüge einer arithmetischen Theorie der algebraischen Grössen, with De unitatibus complexis (1882). German and Latin text with an AI translation into English},pdfsubject={The whole Festschrift for Kummer's doctoral jubilee: the arithmetical theory of algebraic quantities and the dissertation of 1845 on complex units, in the original languages and in English. Generated under the coordination of Floris Alderliefste.},pdfauthor={Leopold Kronecker}}
\newcommand{\R}{\mathfrak{R}}
\newcommand{\G}{\mathfrak{G}}
\newcommand{\ordpow}[1]{\bigl(#1\bigr)^{\mathrm{\ifnum\pdfstrcmp{\Here}{o}=0 ten\else th\fi}}}
\makeatletter
\newcommand{\CNums}[2]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 1.8pt\noindent\hbox to\linewidth{\hspace*{13mm}\parbox[t]{61mm}{\raggedright\footnotesize\sffamily\strut #1\strut}\hspace{4mm}\parbox[t]{61mm}{\raggedright\footnotesize\sffamily\strut #2\strut}\hfil}\vskip 1.8pt\Rule\end{minipage}\par}
\makeatother

\UnitName{o}{title}{Titel}{Titel}
\UnitName{o}{ded}{An Ernst Eduard Kummer}{An Ernst Eduard Kummer}
\UnitName{o}{contents}{Inhalts-Verzeichniss}{Inhalts-Verzeichniss}
\UnitName{o}{start}{Einleitung}{Einleitung}
\UnitName{o}{de1}{§ 1. Rationalitäts-Bereiche}{§ 1. Rationalitäts-Bereiche}
\UnitName{o}{de2}{§ 2. Algebraische Grössen, Gattungen}{§ 2. Algebraische Grössen, Gattungen}
\UnitName{o}{de3}{§ 3. Natürliche Bereiche, Gattungs-Bereiche}{§ 3. Natürliche Bereiche, Gattungs-Bereiche}
\UnitName{o}{de4}{§ 4. Zerlegung ganzer Functionen}{§ 4. Zerlegung ganzer Functionen}
\UnitName{o}{de5}{§ 5. Ganze algebraische Grössen, Arten}{§ 5. Ganze algebraische Grössen, Arten}
\UnitName{o}{de6}{§ 6. Darstellung der Haupt-Art}{§ 6. Darstellung der Haupt-Art}
\UnitName{o}{de7}{§ 7. Besondere Fälle}{§ 7. Besondere Fälle}
\UnitName{o}{de8}{§ 8. Discriminanten}{§ 8. Discriminanten}
\UnitName{o}{de9}{§ 9. Discriminanten verschiedener Gattungen}{§ 9. Discriminanten verschiedener Gattungen}
\UnitName{o}{de10}{§ 10. Systeme von Gleichungen}{§ 10. Systeme von Gleichungen}
\UnitName{o}{de11}{§ 11. Das Galoissche Princip}{§ 11. Das Galoissche Princip}
\UnitName{o}{de12}{§ 12. Functionen mehrerer Grössen}{§ 12. Functionen mehrerer Grössen}
\UnitName{o}{de13}{§ 13. Arithmetische Existenz}{§ 13. Arithmetische Existenz}
\UnitName{o}{de14}{§ 14. Grösste gemeinschaftliche Theiler}{§ 14. Grösste gemeinschaftliche Theiler}
\UnitName{o}{de15}{§ 15. Algebraische Divisoren}{§ 15. Algebraische Divisoren}
\UnitName{o}{de16}{§ 16. Divisoren aus Linearformen}{§ 16. Divisoren aus Linearformen}
\UnitName{o}{de17}{§ 17. Allgemeine Divisoren}{§ 17. Allgemeine Divisoren}
\UnitName{o}{de18}{§ 18. Irreductible Divisoren}{§ 18. Irreductible Divisoren}
\UnitName{o}{de19}{§ 19. Kummers Princip der Aequivalenz}{§ 19. Kummers Princip der Aequivalenz}
\UnitName{o}{de20}{§ 20. Divisoren-Systeme und Stufen}{§ 20. Divisoren-Systeme und Stufen}
\UnitName{o}{de21}{§ 21. Eigenschaften der Divisoren-Systeme}{§ 21. Eigenschaften der Divisoren-Systeme}
\UnitName{o}{de22}{§ 22. Ganze algebraische Formen}{§ 22. Ganze algebraische Formen}
\UnitName{o}{de23}{§ 23. Relative Aequivalenz}{§ 23. Relative Aequivalenz}
\UnitName{o}{de24}{§ 24. Fundamentalformen}{§ 24. Fundamentalformen}
\UnitName{o}{de25}{§ 25. Fundamentalgleichungen}{§ 25. Fundamentalgleichungen}
\UnitName{o}{latin}{De unitatibus complexis}{De unitatibus complexis}
\UnitName{o}{la1}{De unitatibus complexis, § 1}{De unitatibus complexis, § 1}
\UnitName{o}{la2}{De unitatibus complexis, § 2}{De unitatibus complexis, § 2}
\UnitName{o}{la3}{De unitatibus complexis, § 3}{De unitatibus complexis, § 3}
\UnitName{o}{la4}{De unitatibus complexis, § 4}{De unitatibus complexis, § 4}
\UnitName{o}{la5}{De unitatibus complexis, § 5}{De unitatibus complexis, § 5}
\UnitName{o}{la6}{De unitatibus complexis, § 6}{De unitatibus complexis, § 6}
\UnitName{o}{la7}{De unitatibus complexis, § 7}{De unitatibus complexis, § 7}
\UnitName{o}{la8}{De unitatibus complexis, § 8}{De unitatibus complexis, § 8}
\UnitName{o}{la9}{De unitatibus complexis, § 9}{De unitatibus complexis, § 9}
\UnitName{o}{la10}{De unitatibus complexis, § 10}{De unitatibus complexis, § 10}
\UnitName{o}{la11}{De unitatibus complexis, § 11}{De unitatibus complexis, § 11}
\UnitName{o}{la12}{De unitatibus complexis, § 12}{De unitatibus complexis, § 12}
\UnitName{o}{la13}{De unitatibus complexis, § 13}{De unitatibus complexis, § 13}
\UnitName{o}{la14}{De unitatibus complexis, § 14}{De unitatibus complexis, § 14}
\UnitName{o}{la15}{De unitatibus complexis, § 15}{De unitatibus complexis, § 15}
\UnitName{o}{la16}{De unitatibus complexis, § 16}{De unitatibus complexis, § 16}
\UnitName{o}{la17}{De unitatibus complexis, § 17}{De unitatibus complexis, § 17}
\UnitName{o}{la18}{De unitatibus complexis, § 18}{De unitatibus complexis, § 18}
\UnitName{o}{la19}{De unitatibus complexis, § 19}{De unitatibus complexis, § 19}
\UnitName{o}{la20}{De unitatibus complexis, § 20}{De unitatibus complexis, § 20}
\UnitName{e}{title}{Title}{Title}
\UnitName{e}{ded}{To Ernst Eduard Kummer}{To Ernst Eduard Kummer}
\UnitName{e}{contents}{Table of contents}{Table of contents}
\UnitName{e}{start}{Introduction}{Introduction}
\UnitName{e}{de1}{§ 1. Domains of rationality}{§ 1. Domains of rationality}
\UnitName{e}{de2}{§ 2. Algebraic quantities, genera}{§ 2. Algebraic quantities, genera}
\UnitName{e}{de3}{§ 3. Natural domains, genus domains}{§ 3. Natural domains, genus domains}
\UnitName{e}{de4}{§ 4. Decomposition of polynomials}{§ 4. Decomposition of polynomials}
\UnitName{e}{de5}{§ 5. Integral algebraic quantities, species}{§ 5. Integral algebraic quantities, species}
\UnitName{e}{de6}{§ 6. Representation of the principal species}{§ 6. Representation of the principal species}
\UnitName{e}{de7}{§ 7. Special cases}{§ 7. Special cases}
\UnitName{e}{de8}{§ 8. Discriminants}{§ 8. Discriminants}
\UnitName{e}{de9}{§ 9. Discriminants of different genera}{§ 9. Discriminants of different genera}
\UnitName{e}{de10}{§ 10. Systems of equations}{§ 10. Systems of equations}
\UnitName{e}{de11}{§ 11. Galois's principle}{§ 11. Galois's principle}
\UnitName{e}{de12}{§ 12. Functions of several quantities}{§ 12. Functions of several quantities}
\UnitName{e}{de13}{§ 13. Arithmetical existence}{§ 13. Arithmetical existence}
\UnitName{e}{de14}{§ 14. Greatest common divisors}{§ 14. Greatest common divisors}
\UnitName{e}{de15}{§ 15. Algebraic divisors}{§ 15. Algebraic divisors}
\UnitName{e}{de16}{§ 16. Divisors formed from linear forms}{§ 16. Divisors formed from linear forms}
\UnitName{e}{de17}{§ 17. General divisors}{§ 17. General divisors}
\UnitName{e}{de18}{§ 18. Irreducible divisors}{§ 18. Irreducible divisors}
\UnitName{e}{de19}{§ 19. Kummer's principle of equivalence}{§ 19. Kummer's principle of equivalence}
\UnitName{e}{de20}{§ 20. Divisor systems and levels}{§ 20. Divisor systems and levels}
\UnitName{e}{de21}{§ 21. Properties of divisor systems}{§ 21. Properties of divisor systems}
\UnitName{e}{de22}{§ 22. Integral algebraic forms}{§ 22. Integral algebraic forms}
\UnitName{e}{de23}{§ 23. Relative equivalence}{§ 23. Relative equivalence}
\UnitName{e}{de24}{§ 24. Fundamental forms}{§ 24. Fundamental forms}
\UnitName{e}{de25}{§ 25. Fundamental equations}{§ 25. Fundamental equations}
\UnitName{e}{latin}{On complex units}{On complex units}
\UnitName{e}{la1}{On complex units, § 1}{On complex units, § 1}
\UnitName{e}{la2}{On complex units, § 2}{On complex units, § 2}
\UnitName{e}{la3}{On complex units, § 3}{On complex units, § 3}
\UnitName{e}{la4}{On complex units, § 4}{On complex units, § 4}
\UnitName{e}{la5}{On complex units, § 5}{On complex units, § 5}
\UnitName{e}{la6}{On complex units, § 6}{On complex units, § 6}
\UnitName{e}{la7}{On complex units, § 7}{On complex units, § 7}
\UnitName{e}{la8}{On complex units, § 8}{On complex units, § 8}
\UnitName{e}{la9}{On complex units, § 9}{On complex units, § 9}
\UnitName{e}{la10}{On complex units, § 10}{On complex units, § 10}
\UnitName{e}{la11}{On complex units, § 11}{On complex units, § 11}
\UnitName{e}{la12}{On complex units, § 12}{On complex units, § 12}
\UnitName{e}{la13}{On complex units, § 13}{On complex units, § 13}
\UnitName{e}{la14}{On complex units, § 14}{On complex units, § 14}
\UnitName{e}{la15}{On complex units, § 15}{On complex units, § 15}
\UnitName{e}{la16}{On complex units, § 16}{On complex units, § 16}
\UnitName{e}{la17}{On complex units, § 17}{On complex units, § 17}
\UnitName{e}{la18}{On complex units, § 18}{On complex units, § 18}
\UnitName{e}{la19}{On complex units, § 19}{On complex units, § 19}
\UnitName{e}{la20}{On complex units, § 20}{On complex units, § 20}
\newcommand{\FolioName}[1]{\ifcsname FN@#1\endcsname\else#1\fi}

\begin{document}
\shorthandoff{"}
\Drop{cover}{0}{Kronecker, Grundzüge and De unitatibus complexis}
\noindent\Series{READING EDITION, GERMAN AND LATIN WITH ENGLISH}\hfill{\sffamily\small\color{Sea}1845, 1882}\par
\vspace*{7mm}
\noindent{\LARGE\color{Ink}Leopold Kronecker}\par
\vskip 5mm
\noindent{\fontsize{23}{28}\selectfont\color{Ink}\raggedright Grundzüge einer arithmetischen Theorie der algebraischen Grössen\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Outlines of an Arithmetical Theory of Algebraic Quantities\par}
\vskip 4mm
\noindent{\large\color{Ink}With his dissertation of 1845, complete: \emph{De unitatibus complexis}, On Complex Units\par}
\vskip 4mm\Rule\vskip 4mm
\noindent{\large\raggedright Kronecker wrote this book for the fiftieth anniversary of the doctorate of his teacher Kummer. Algebraic numbers and algebraic functions are treated together in it, as quantities that arise from a domain of given elements. The first part is about these domains, about genera and discriminants, elimination and Galois's principle. The second finds a greatest common divisor for any integral algebraic quantities. Where Kummer had ideal numbers and Dedekind ideals, Kronecker takes forms with indeterminate coefficients. The dissertation, written at the age of twenty-one, studies the units among the numbers that are made from the periods of the roots of unity.\par}
\vskip 4mm
\noindent\Series{READ THE TEXT}\par\vskip 5pt\Rule
\ReadingChoice{o-title}{German and Latin text, AI-transcribed}{After the printing of 1882}
\ReadingChoice{e-title}{English translation}{AI translation of both works}
\vskip 5mm
\noindent\begin{minipage}[t]{.55\linewidth}
\Series{IN ENGLISH}\par\vskip 6pt
\large\raggedright
\Place{list-1}{Contents}
\Place{e-ded}{To Ernst Eduard Kummer}
\Place{e-start}{What the book is about}
\Place{e-de1}{Domains of rationality (§ 1)}
\Place{e-de4}{How to decide what is irreducible (§ 4)}
\Place{e-de11}{Galois's principle (§ 11)}
\Place{e-de14}{Greatest common divisors (§ 14)}
\Place{e-de19}{Kummer's principle of equivalence (§ 19)}
\Place{e-latin}{On complex units}
\end{minipage}\hfill
\begin{minipage}[t]{.43\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 6pt
\large\raggedright
\Place{glossary}{Glossary}
\Place{symbols}{Notation}
\Place{misprints}{Misprints}
\Place{edition}{Text, sources and credits}
\Place{english}{Earlier translations and studies}
\end{minipage}\par
\vfill
\noindent{\raggedright\small The words at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par}
\Coord{AI transcription and AI translation: OpenAI GPT-6.2 Sol at reasoning effort max; transcription of pp.~1--29: ChatGPT, June 2026, model not recorded. Title page and first assembly: OpenAI GPT-6.3 Astra at reasoning effort max. Readings beside the print and the original: Claude Sonnet 5.6 at effort medium, Claude Opus 5.5 at efforts medium and high, Claude Opus 5.6 at effort max. Corrections, appendix and layout: Claude Opus 5.6 at effort max.}
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The parts of the book}
\THead
\PHead{THE FESTSCHRIFT}
\CRow{title}{}{Die Titelblätter}{The title pages}
\CRow{ded}{}{Widmung an Ernst Eduard Kummer}{Dedication to Ernst Eduard Kummer}
\CRow{contents}{}{Inhalts-Verzeichniss}{Table of contents}
\CRow{start}{}{Einleitung}{Introduction}
\PHead{GRUNDZÜGE, PART ONE}
\CRow{de1}{§ 1}{Die Rationalitäts-Bereiche}{Domains of rationality}
\CRow{de2}{§ 2}{Die algebraischen Grössen; ihre Eintheilung in Gattungen}{Algebraic quantities; their classification into genera}
\CRow{de3}{§ 3}{Die natürlichen Rationalitäts-Bereiche und die Gattungs-Bereiche}{Natural domains of rationality and genus domains}
\CRow{de4}{§ 4}{Die Zerlegung ganzer Functionen von Variabeln in irreductible Factoren}{The decomposition of polynomials in variables into irreducible factors}
\CRow{de5}{§ 5}{Die ganzen algebraischen Grössen; ihre Eintheilung in Arten}{Integral algebraic quantities; their classification into species}
\CRow{de6}{§ 6}{Lineare Darstellung der Grössen der Haupt-Art durch eine endliche Anzahl von Elementen}{Linear representation of the quantities of the principal species by a finite number of elements}
\CRow{de7}{§ 7}{Besondere Fälle, in denen die lineare Darstellung der Grössen der Art nur eine der Ordnungszahl gleiche Anzahl von Elementen erfordert}{Special cases in which the linear representation of the quantities of the species requires only as many elements as the order}
\CRow{de8}{§ 8}{Die Discriminanten der Gattungen und Arten}{The discriminants of genera and species}
\CRow{de9}{§ 9}{Die Beziehungen zwischen Discriminanten verschiedener Gattungen, von denen die eine unter der anderen enthalten ist}{The relations between discriminants of different genera, one of which is contained in the other}
\CRow{de10}{§ 10}{Die Systeme von Gleichungen; ihre Discriminanten und ihre verschiedenen Resolventen}{Systems of equations; their discriminants and their various resolvents}
\CRow{de11}{§ 11}{Die besonderen Gleichungssysteme, durch welche conjugirte algebraische Grössen definirt werden. Das \emph{Galois}sche algebraische Princip}{The special systems of equations defining conjugate algebraic quantities. \emph{Galois}'s algebraic principle}
\CRow{de12}{§ 12}{Die Gattungen rationaler Functionen mehrerer unbestimmten Grössen}{The genera of rational functions of several indeterminate quantities}
\CRow{de13}{§ 13}{Begründung der arithmetischen Existenz der algebraischen Grössen}{Establishing the arithmetical existence of algebraic quantities}
\PHead{GRUNDZÜGE, PART TWO}
\CRow{de14}{§ 14}{Die grössten gemeinschaftlichen Theiler von ganzen algebraischen Grössen}{The greatest common divisors of integral algebraic quantities}
\CRow{de15}{§ 15}{Die algebraischen Divisoren}{The algebraic divisors}
\CRow{de16}{§ 16}{Die algebraischen Divisoren, welche aus Linearformen gebildet sind}{The algebraic divisors formed from linear forms}
\CRow{de17}{§ 17}{Die allgemeinen algebraischen Divisoren; ihre Aequivalenz mit den besonderen, welche aus Linearformen gebildet sind}{The general algebraic divisors; their equivalence to the special ones formed from linear forms}
\CRow{de18}{§ 18}{Die Zerlegung der algebraischen Divisoren in irreductible Factoren}{The decomposition of the algebraic divisors into irreducible factors}
\CRow{de19}{§ 19}{Die ganzen algebraischen Zahlen und ihre Divisoren. Das \emph{Kummer}sche Princip der Aequivalenz}{The algebraic integers and their divisors. \emph{Kummer}'s principle of equivalence}
\CRow{de20}{§ 20}{Einführung von Divisoren-Systemen verschiedener Stufen}{Introduction of divisor systems of different levels}
\CRow{de21}{§ 21}{Die Eigenschaften der Divisoren-Systeme}{The properties of divisor systems}
\CRow{de22}{§ 22}{Die ganzen algebraischen Formen der verschiedenen Stufen; ihre absolute Aequivalenz; ihre Zerlegung in irreductible Factoren}{The integral algebraic forms of the various levels; their absolute equivalence; their resolution into irreducible factors}
\CRow{de23}{§ 23}{Die relative Aequivalenz der ganzen algebraischen Formen}{The relative equivalence of integral algebraic forms}
\CRow{de24}{§ 24}{Die Fundamentalformen, insbesondere die linearen des algebraischen Zahlenreichs}{The fundamental forms, in particular the linear forms of the realm of algebraic numbers}
\CRow{de25}{§ 25}{Die Fundamentalgleichungen; die Discriminanten-Formen und ihre Divisoren der verschiedenen Stufen}{The fundamental equations; the discriminant forms and their divisors of the various levels}
\PHead{DE UNITATIBUS COMPLEXIS}
\CRow{latin}{}{De unitatibus complexis. Introductio}{On complex units. Introduction}
\CRow{la1}{§ 1}{Pars prior}{First part}
\CNums{\Go{o-la1}{\S\,1} \Go{o-la2}{\S\,2} \Go{o-la3}{\S\,3} \Go{o-la4}{\S\,4} \Go{o-la5}{\S\,5} \Go{o-la6}{\S\,6} \Go{o-la7}{\S\,7}}{\Go{e-la1}{\S\,1} \Go{e-la2}{\S\,2} \Go{e-la3}{\S\,3} \Go{e-la4}{\S\,4} \Go{e-la5}{\S\,5} \Go{e-la6}{\S\,6} \Go{e-la7}{\S\,7}}
\CRow{la8}{§ 8}{Pars altera}{Second part}
\CNums{\Go{o-la8}{\S\,8} \Go{o-la9}{\S\,9} \Go{o-la10}{\S\,10} \Go{o-la11}{\S\,11} \Go{o-la12}{\S\,12} \Go{o-la13}{\S\,13} \Go{o-la14}{\S\,14} \Go{o-la15}{\S\,15} \Go{o-la16}{\S\,16} \Go{o-la17}{\S\,17} \Go{o-la18}{\S\,18} \Go{o-la19}{\S\,19} \Go{o-la20}{\S\,20}}{\Go{e-la8}{\S\,8} \Go{e-la9}{\S\,9} \Go{e-la10}{\S\,10} \Go{e-la11}{\S\,11} \Go{e-la12}{\S\,12} \Go{e-la13}{\S\,13} \Go{e-la14}{\S\,14} \Go{e-la15}{\S\,15} \Go{e-la16}{\S\,16} \Go{e-la17}{\S\,17} \Go{e-la18}{\S\,18} \Go{e-la19}{\S\,19} \Go{e-la20}{\S\,20}}

\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{o}{e}{german}
\bookmark[dest=KR-o-title,level=0]{AI-transcribed original}
\Unit{title}
\begin{center}
\vspace*{.8cm}
{\large GRUNDZÜGE EINER ARITHMETISCHEN THEORIE}\par
{\large DER ALGEBRAISCHEN GRÖSSEN.}
\end{center}\par\bigskip\begin{center}\large
GRUNDZÜGE\\[.4em]
EINER ARITHMETISCHEN THEORIE\\
DER ALGEBRAISCHEN GRÖSSEN.\par
\medskip\rule{3em}{.3pt}\par\medskip
FESTSCHRIFT\\[.22em]
{\normalsize ZU}\\[.22em]
HERRN ERNST EDUARD KUMMER'S\\
{\normalsize FÜNFZIGJÄHRIGEM DOCTOR-JUBILÄUM,}\\
{\small 10. SEPTEMBER 1881,}\par\medskip
{\small VON}\par\medskip
\textbf{L. KRONECKER.}\par\bigskip
{\footnotesize ANGEFÜGT IST EINE NEUE AUSGABE DER AM 10. SEPT. 1845 ERSCHIENENEN INAUGURAL-DISSERTATION:\\
DE UNITATIBUS COMPLEXIS.}\par\bigskip
BERLIN.\\
{\small DRUCK UND VERLAG VON G. REIMER.}\\
1882.
\end{center}

\Unit{ded}
\begin{center}
{\Large\bfseries HERRN ERNST EDUARD KUMMER}\par
\vspace{0.5em}
{zum 10. September 1881.}
\end{center}

Lieber Freund! Seit siebenundvierzig Jahren Dein Schüler und beinahe ebenso lange Dein Freund, glaube ich mich berechtigt, zu Deinem Doctor-Jubiläum diese Festschrift zu veröffentlichen. Ihr Inhalt weniger als ihre Bestimmung motivirt wohl auch die Anfügung einer neuen, vollständigen Ausgabe meiner Doctor-Dissertation, welche Dir am 10. September 1845 von mir gewidmet, aber damals nicht bis zu Ende abgedruckt worden ist. Beide Arbeiten berichten auf ihren Blättern von dem, was ich Dir verdanke. Aber nur unvollkommen. In Wahrheit verdanke ich Dir mein mathematisches Dasein; ich verdanke Dir in der Wissenschaft, der Du mich früh zugewendet, wie in der Freundschaft, die Du mir früh entgegengebracht hast, einen wesentlichen Theil des Glückes meines Lebens.

\begin{flushright}
\textsc{Leopold Kronecker.}
\end{flushright}

\clearpage
\Unit{contents}
\par\Needspace{6\baselineskip}\begin{center}
{\Large\bfseries Inhalts-Verzeichniss.}
\end{center}

\noindent\Go{\Here-start}{\textbf{Grundzüge einer arithmetischen Theorie der algebraischen Grössen.}}\hfill\Go{\Here-start}{\textbf{1--122}}\par\smallskip
\par\Needspace{6\baselineskip}\begin{center}\textbf{I. Theil.}\end{center}
\TocLine{de1}{\S\ 1.}{Die Rationalitäts-Bereiche.}{3}
\TocLine{de2}{\S\ 2.}{Die algebraischen Grössen; ihre Eintheilung in Gattungen.}{5}
\TocLine{de3}{\S\ 3.}{Die natürlichen Rationalitäts-Bereiche und die Gattungs-Bereiche.}{7}
\TocLine{de4}{\S\ 4.}{Die Zerlegung ganzer Functionen von Variabeln in irreductible Factoren.}{10}
\TocLine{de5}{\S\ 5.}{Die ganzen algebraischen Grössen; ihre Eintheilung in Arten.}{13}
\TocLine{de6}{\S\ 6.}{Lineare Darstellung der Grössen der Haupt-Art durch eine endliche Anzahl von Elementen.}{16}
\TocLine{de7}{\S\ 7.}{Besondere Fälle, in denen die lineare Darstellung der Grössen der Art nur eine der Ordnungszahl gleiche Anzahl von Elementen erfordert.}{19}
\TocLine{de8}{\S\ 8.}{Die Discriminanten der Gattungen und Arten.}{20}
\TocLine{de9}{\S\ 9.}{Die Beziehungen zwischen Discriminanten verschiedener Gattungen, von denen die eine unter der anderen enthalten ist.}{25}
\TocLine{de10}{\S\ 10.}{Die Systeme von Gleichungen; ihre Discriminanten und ihre verschiedenen Resolventen.}{27}
\TocLine{de11}{\S\ 11.}{Die besonderen Gleichungssysteme, durch welche conjugirte algebraische Grössen definirt werden. Das \emph{Galois}sche algebraische Princip.}{32}
\TocLine{de12}{\S\ 12.}{Die Gattungen rationaler Functionen mehrerer unbestimmten Grössen.}{34}
\TocLine{de13}{\S\ 13.}{Begründung der arithmetischen Existenz der algebraischen Grössen.}{42}

\par\Needspace{6\baselineskip}\begin{center}
{\bfseries II. Theil.}
\end{center}

\TocLine{de14}{\S\ 14.}{Die grössten gemeinschaftlichen Theiler von ganzen algebraischen Grössen.}{45}
\TocLine{de15}{\S\ 15.}{Die algebraischen Divisoren.}{48}
\TocLine{de16}{\S\ 16.}{Die algebraischen Divisoren, welche aus Linearformen gebildet sind.}{53}
\TocLine{de17}{\S\ 17.}{Die allgemeinen algebraischen Divisoren; ihre Aequivalenz mit den besonderen, welche aus Linearformen gebildet sind.}{55}
\TocLine{de18}{\S\ 18.}{Die Zerlegung der algebraischen Divisoren in irreductible Factoren.}{60}
\TocLine{de19}{\S\ 19.}{Die ganzen algebraischen Zahlen und ihre Divisoren. Das \emph{Kummer}sche Princip der Aequivalenz.}{63}
\TocLine{de20}{\S\ 20.}{Einführung von Divisoren-Systemen verschiedener Stufen.}{70}
\TocLine{de21}{\S\ 21.}{Die Eigenschaften der Divisoren-Systeme.}{77}
\TocLine{de22}{\S\ 22.}{Die ganzen algebraischen Formen der verschiedenen Stufen; ihre absolute Aequivalenz; ihre Zerlegung in irreductible Factoren.}{84}
\TocLine{de23}{\S\ 23.}{Die relative Aequivalenz der ganzen algebraischen Formen.}{96}
\TocLine{de24}{\S\ 24.}{Die Fundamentalformen, insbesondere die linearen des algebraischen Zahlenreichs.}{98}
\TocLine{de25}{\S\ 25.}{Die Fundamentalgleichungen; die Discriminanten-Formen und ihre Divisoren der verschiedenen Stufen.}{108}\par\medskip
\noindent\Go{\Here-latin}{\textbf{De unitatibus complexis.}\quad (Dissertatio inauguralis arithmetica).}\hfill\Go{\Here-latin}{123--174}\par

\clearpage
\Unit{start}

\Folio{1}%
Gleichzeitige Beschäftigung mit algebraischen und zahlentheoretischen Studien hat mich schon früh dazu geleitet, die arithmetische Seite der Algebra besonders ins Auge zu fassen. So führte mich die Untersuchung der aus Wurzeln \emph{Abel}scher Gleichungen gebildeten complexen Zahlen auf jenes algebraisch-arithmetische Problem, alle \emph{Abel}schen Gleichungen für irgend einen Rationalitäts-Bereich aufzustellen, dessen Lösung ich im Juni 1853 der hiesigen Akademie mitgetheilt habe. Seitdem habe ich stets in gedruckten Publicationen wie in meinen Universitäts-Vorlesungen die arithmetischen Gesichtspunkte in der Algebra besonders hervorgehoben und auch vielfach die arithmetischen Methoden auf einzelne algebraische Fragen angewendet. Doch war es mir kaum möglich, über diese meine Arbeiten Mittheilung zu machen, ohne mich auf die allgemeine Theorie berufen zu können, und ich habe mich desshalb seit längerer Zeit mit dem Gedanken getragen, eine ausführliche Arbeit darüber zu veröffentlichen. Aber mannigfache Hindernisse, vor Allem der Wunsch die vielen noch vorhandenen Lücken der Untersuchung auszufüllen, haben mich davon zurückgehalten, bis jetzt der Wunsch überwog, meinem Freunde und Lehrer zu seinem Festtage die Ergebnisse anhaltender Forschungen gesammelt und geordnet darzubringen, obgleich ich mir beim Anfange ebenso der Schwierigkeit meines Vorhabens wie nachher beim Abschlusse der Unvollkommenheit des Werkes bewusst gewesen bin.

Da der Umfang der Arbeit über das Maass einer Abhandlung angewachsen ist, habe ich sie der Uebersicht wegen in zwei Theile gesondert. In dem ersten werden die weiteren und engeren Sphären der Existenz der algebraischen Grössen fixirt, es wird die Art ihrer Existenz genauer dargelegt und zwar auch in dem Falle, wo mehrere derselben zugleich durch irgend
\Folio{2}%
eine Anzahl algebraischer Gleichungen definirt oder eigentlich nur gefordert werden. Im zweiten Theile werden die arithmetischen Eigenschaften der \emph{ganzen} algebraischen Grössen, d. h. diejenigen, welche auf ihre Theilbarkeit Bezug haben, entwickelt. --- Während im ersten Theile von der unendlichen Menge algebraischer Grössen einer Sphäre ausgegangen wird und ihre zunächst nur begriffliche Zusammenfassung in Gattungen und Arten durch eine gemeinschaftliche Darstellung concreten Ausdruck erhält, wird im zweiten Theile von einer beliebigen endlichen Anzahl ganzer algebraischer Grössen ausgegangen und dem zunächst nur durch Analogie mit den ganzen rationalen Grössen geforderten Begriffe des gemeinsamen Theilers durch einen algebraischen Ausdruck entsprochen. Wie jener elementareren Aufgabe der Darstellung aller ganzen algebraischen Grössen einer Gattung nur dadurch genügt werden konnte, dass an die Stelle ganzer Functionen \emph{einer} algebraischen Grösse lineare Functionen von mehreren genommen, d. h. dass den Potenzen einer einzigen algebraischen Grösse noch andere Elemente der Gattung associirt wurden, um die gebrochenen „idealen“ Grössen zu wirklichen zu machen\footnote{Diese Darstellungsweise hat in dem speciellen Falle der algebraischen Zahlen auch Herr \emph{Dedekind} angewendet und vor mir 1871 durch den Druck veröffentlicht (vgl. die Vorbemerkung zu meiner Abhandlung im Journ. f. Math. Bd. 91, S. 301). Die Bedeutung gebrochener idealer Zahlen ist schon auf S. 31 der \emph{Kummer}schen Abhandlung „Ueber die allgemeinen Reciprocitätsgesetze“ aus dem Jahre 1859 dargelegt.}, so erforderte das höhere Problem der Darstellung des gemeinschaftlichen Theilers ganzer algebraischer Grössen die Association der „ganzen algebraischen Formen“, um diesen aus der Sphäre blosser Abstraction in die Wirklichkeit algebraischer Gebilde zu versetzen. Aus der Vereinigung dieser beiden Darstellungs-Principien werden im Schlussparagraphen die Fundamentalgleichungen hergeleitet, mit Hülfe deren sich die gesammte Theorie der algebraischen Grössen auf die der rationalen Functionen von Variabeln reduciren lässt, und da bei dieser Reduction sich die Anzahl der Variabeln und die Stufenzahl der Formen erhöht, so zeigt sich, dass jener mit den Formen selbst zugleich eingeführte Begriff ihrer verschiedenen Stufen den Begriff der algebraischen Irrationalität zu ersetzen geeignet ist.

Dass viele zum Thema gehörige Fragen noch unerledigt geblieben, viele behandelte Punkte näher auszuführen sind, habe ich an den einzelnen Stellen der Arbeit selbst hervorgehoben und schon durch den Titel angedeutet. Ich habe hier nur die „Grundzüge“ einer im Wesentlichen neuen Behandlungsweise der algebraischen Grössen geben wollen oder können.

\Unit{de1}
\Folio{3}%

\begin{center}
{\Large\bfseries Erster Theil.}\par\vspace{1em}
{\large\bfseries \S\ 1.}\par
{\bfseries Die Rationalitäts-Bereiche.}
\end{center}

Ich fixire, wie in meinen früheren Aufsätzen, z. B. in denjenigen, welche in den Monatsberichten der Berliner Akademie vom Juni 1853, vom Februar 1873 und vom März 1879 abgedruckt sind, durch die Grössen $\R', \R'', \R''',\ldots$ einen bestimmten Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$. In dem ersten von jenen erwähnten Aufsätzen sind die den Rationalitäts-Bereich charakterisirenden Grössen mit $A, B, C,\ldots$ bezeichnet. Die dort zuerst eingeführte Fixirung eines solchen Bereichs war, wie a. a. O. näher dargelegt ist, für die Klärung der Theorie der algebraischen Gleichungen durchaus nothwendig. Das Bedürfniss einer Präcisirung dessen, was bei einer bestimmten Untersuchung als rational zu betrachten sei, tritt bei \emph{Galois} und auch schon bei \emph{Abel}, namentlich in der Einleitung zu seinem unvollendeten Aufsatze „sur la résolution algébrique des équations“ (Oeuvres complètes, Tome II p. 185), deutlich hervor. Doch geht \emph{Abel} in seinen betreffenden Ausführungen, wie sich dann zeigt, nicht bis auf das nothwendige Fundament rationaler Functionen mit ganzzahligen Coefficienten zurück, sondern behält im Gegentheil die nähere Bestimmung der Coefficienten vor, und bei \emph{Galois} macht die weitere Entwickelung die Präcisirung des „Rationalen“ überflüssig. In dem letzten meiner oben erwähnten Aufsätze habe ich, wie auch stets in meinen Universitäts-Vorlesungen, den Ausdruck „Rationalitäts-Bezirk“ gebraucht, um dessen in gewisser Hinsicht willkürliche Abgrenzung zu kennzeichnen; doch glaube ich den hier gewählten Ausdruck „Bereich“ um desswillen vorziehen zu sollen, weil darin der Begriff des Räumlichen weniger scharf ausgeprägt ist, und weil er sich in Folge dessen den anderen in meinen Arbeiten und Universitäts-Vorlesungen eingeführten, durchweg nach \emph{Gauss}' klassischem Muster der Systematik der beschreibenden Naturwissenschaften entlehnten Bezeichnungen näher anschliesst. Ueberdies findet sich auch im gewöhnlichen Sprachgebrauch bei dem Begriffe eines „Bereichs“ die Möglichkeit einer verschiedenen Abgrenzung nicht geradezu ausgeschlossen, wenn sie auch darin weniger --- als in dem Ausdruck „Bezirk“ --- hervorgehoben ist.

\Folio{4}%
Der Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ enthält, wie schon die Bezeichnung deutlich erkennen lässt, alle diejenigen Grössen, welche rationale Functionen der Grössen $\R',\R'',\R''',\ldots$ mit ganzzahligen Coefficienten sind. Diese Bestimmung, dass die Coefficienten ganzzahlig sein sollen, ist nur hier im Anfange, um jedes Missverständniss auszuschliessen, hinzugefügt. Im Folgenden soll stets, wie in allen meinen früheren Aufsätzen, der Begriff „der rationalen Function der Grössen $\R$“, auch ohne weitere Hinzufügung, in seiner ursprünglichen, einzig präcisen Bedeutung als der einer rationalen Function mit ganzzahligen Coefficienten gebraucht werden. Wenn an einzelnen Stellen der Untersuchung bei rationalen Functionen der Grössen $\R$ von der Beschaffenheit der Coefficienten abgesehen werden soll, so ist es geeigneter, sie als solche zu bezeichnen, welche die Elemente $\R$ in rationaler Weise enthalten oder durch rationale Operationen aus denselben gebildet sind.

Durch den „Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$“ sollen die sämmtlichen rationalen Functionen der Elemente $\R$ --- nur zur Erleichterung der Ausdrucksweise bei der Darstellung der Theorie --- begrifflich zusammengefasst werden, und in derselben Weise soll auch noch weiterhin die Einordnung von „Grössen“ nach bestimmten, besonders darzulegenden, gemeinsamen Eigenschaften in geschlossene Kreise oder Kategorieen erfolgen. Der Ausdruck „Grösse“ ist hierbei in der weitesten arithmetisch-algebraischen Bedeutung zu nehmen, und es sind im Allgemeinen auch Grössengebilde wie „rationale Functionen unbestimmter Grössen“, sogenannte „Formen beliebig vieler Veränderlicher“ u. s. w. mit darunter zu verstehen, denen der Begriff der Maassgrösse, der des „grösser oder kleiner Seins“ gänzlich fremd ist. Aber die gewöhnlichen Zahlengrössen, die rationalen wie die algebraischen irrationalen Zahlen, gehören mit in die Kategorie der zu behandelnden Grössen, und es ist desshalb ausdrücklich hervorzuheben, dass, obgleich hier das „grösser oder kleiner Sein“ volle Bedeutung hat, dennoch bei allen im Folgenden vorkommenden Gruppirungen, weil sie nach allgemeineren Gesichtspunkten vorzunehmen sind, die Maassgrösse keinerlei Rücksicht bilden wird. Bei der in \S\ 3 erfolgenden Einführung des Gattungsbegriffs liegt z. B. die zu einer besonderen Gattung gehörige Grösse $\sqrt{2}$ \emph{„begrifflich“} weit ab von irgend einer der Quadratwurzel aus \emph{zwei} noch so nahe liegenden rationalen Zahl; ebenso tritt bei der späteren Unterscheidung der ganzen und gebrochenen Zahlen für die der Grösse nach benachbarten
\Folio{5}%
Zahlen der beiden Kategorieen eine begriffliche Trennung ein. Eben desshalb, und weil man doch gewohnt ist, sich die Zahlengrössen ihrer Maassgrösse nach, nicht aber ihren algebraischen Eigenschaften nach, an einander gereiht oder irgend wie räumlich gruppirt vorzustellen, halte ich es für angemessen, in der Terminologie die Ausdrücke mit entschieden räumlichem Gepräge zu vermeiden und nur solche, kaum zu umgehende allgemeine Ausdrücke --- wie eben jenes Wort „Bereich“ --- oder allgemeine Bilder zu gebrauchen, welche die ursprünglich räumliche Bedeutung bei ihrer vielfachen Verwendung im gewöhnlichen Sprachgebrauche schon fast verloren haben. Aus diesem Gesichtspunkte habe ich auch geglaubt, von der Adoption der \emph{Dedekind}schen Bezeichnung „Körper“ absehen und meine ältere Bezeichnungsweise im Wesentlichen beibehalten zu sollen, zumal gerade --- wenigstens für die vorliegenden Untersuchungen --- mir eine ganz neue Begriffsbildung zur Zusammenfassung der rationalen Functionen bestimmter Grössen $\R',\R'',\R''',\ldots$ nicht erforderlich und diese Zusammenfassung selbst durch das Wort „Rationalitäts-Bereich“ in schlichter, ungezwungener Weise ausdrückbar erschien.

Mit der Fixirung des Rationalitäts-Bereichs wird die Frage der Zerlegbarkeit ganzer Functionen von einer oder mehreren Veränderlichen, deren Coefficienten jenem Bereich angehören, zu einer völlig bestimmten, insofern dabei verlangt wird, dass auch die Coefficienten der Factoren eben demselben Bereich angehören sollen. In diesem Sinne soll nun stets eine ganze Function von beliebig vielen Veränderlichen mit Coefficienten aus dem Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ schlechthin als „irreductibel“ oder „unzerlegbar“ bezeichnet werden, wenn sie keine eben solche ganze Function, d. h. keine ganze Function derselben Veränderlichen mit Coefficienten aus demselben Rationalitäts-Bereich als Factor enthält (vgl. \S\ 4). Die von den Veränderlichen unabhängigen Factoren werden hierbei vorläufig ausser Acht gelassen, da sie erst mit der Betrachtung der \emph{ganzen} Functionen von $\R',\R'',\R''',\ldots$, d. h. der \emph{ganzen} Grössen des Bereichs zu fixiren sind.

\Unit{de2}

\begin{center}
{\large\bfseries \S\ 2.}\par
{\bfseries Die algebraischen Grössen; ihre Eintheilung in Gattungen.}
\end{center}

Jede Wurzel einer irreductibeln Gleichung $n^{\mathrm{ten}}$ Grades, deren Coefficienten dem Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ angehören, heisst eine
\Folio{6}%
algebraische Function $n^{\mathrm{ter}}$ Ordnung der Grössen $\R',\R'',\R''',\ldots$. Die $n$ Wurzeln einer und derselben Gleichung sind „conjugirte algebraische Functionen“ von $\R',\R'',\R''',\ldots$.

Wenn man eine bestimmte algebraische Function $n^{\mathrm{ter}}$ Ordnung von $\R',\R'',\R''',\ldots$ zu eben diesen Grössen $\R$ hinzunimmt oder „adjungirt“, so constituirt die Gesammtheit derjenigen dem neuen Rationalitäts-Bereich angehörigen Grössen, welche algebraische Functionen $n^{\mathrm{ter}}$ Ordnung sind, eine bestimmte \emph{„Gattung“} (\emph{genus}) algebraischer Functionen $n^{\mathrm{ter}}$ Ordnung von $\R',\R'',\R''',\ldots$, also eine besondere, dem Bereich $(\R',\R'',\R''',\ldots)$ \emph{„entstammende“} Grössengattung. Die Zahl $n$ soll auch die \emph{„Ordnung der Gattung“} bezeichnen. Sind $\G,\G'$ zwei algebraische Functionen verschiedener Gattungen von der Beschaffenheit, dass sämmtliche Functionen der Gattung $\G$ zum Rationalitäts-Bereich $(\G',\R',\R'',\R''',\ldots)$ gehören, so soll die Beziehung der beiden Gattungen dadurch zum Ausdruck gebracht werden, dass die Gattung $\G$ als unter der Gattung $\G'$ \emph{„enthalten“} bezeichnet wird. --- Die Ordnung der enthaltenen Gattung $\G$ ist ein Divisor der Ordnung der enthaltenden Gattung $\G'$. Denn wenn $f(x)$ eine rationale Function von $x$ bedeutet und mit $x_1,x_2,\ldots x_n$ die $n$ conjugirten algebraischen Functionen $x$ bezeichnet werden, so muss \emph{jeder} irreductible Factor des Products
\[
\Pi\bigl(y-f(x_k)\bigr) \qquad (k=1,2,\ldots n)
\]
offenbar für \emph{jeden} der conjugirten Werthe $y=f(x_k)$ verschwinden, und diese irreductibeln Factoren müssen also sämmtlich identisch sein. Die Anzahl der unter einander \emph{verschiedenen} Werthe $f(x_k)$, d. h. die Ordnung der algebraischen Function $f(x)$, ist demnach ein Theiler von $n$ (vgl. meinen citirten Aufsatz vom März 1879). --- Wenn conjugirte algebraische Functionen zu verschiedenen Gattungen gehören, so werden diese Gattungen selbst als \emph{„conjugirt“} bezeichnet. Es giebt also höchstens so viel einander conjugirte Gattungen, als ihre Ordnung beträgt. Wenn die Anzahl nur \emph{Eins} ist, d. h. also, wenn die Gattung keine conjugirten hat, so ist sie eine „\emph{Galois}sche Gattung“.

Der Rationalitäts-Bereich $(\G',\R',\R'',\R''',\ldots)$ umfasst ausser den algebraischen Functionen der Gattung $\G'$ noch alle diejenigen, welche den unter $\G'$ enthaltenen Gattungen angehören, und dazu sind auch die rationalen Functionen von $\R',\R'',\R''',\ldots$ zu rechnen, da sie gewissermassen die Gattung erster Ordnung bilden. Der bezeichnete Bereich soll „\emph{der Bereich der Gattung $\G'$}“ genannt werden, und es wird also durch den Zusatz
\Folio{7}%
des Wortes „Bereich“ dem Gattungsbegriff eine erweiterte Bedeutung beigelegt. Die Gesammtheit der algebraischen Functionen höchster Ordnung, welche in dem Gattungs\emph{bereich} enthalten sind, bildet die Gattung selbst, im engeren Sinne des Wortes. Das Verhältniss der Gattungen zu dem Bereich $(\R',\R'',\R''',\ldots)$, aus welchem sie entstammen, kann füglich dadurch zum Ausdruck kommen, dass dieser als der „\emph{Stammbereich}“ der daraus hervorgegangenen Gattungen bezeichnet wird. Jeder Gattungsbereich enthält seinen Stammbereich.

Sind $\G',\G'',\G''',\ldots$ beliebige Gattungen algebraischer Functionen von $\R',\R'',\R''',\ldots$, so bildet die Gesammtheit der Grössen des Rationalitäts-Bereichs $(\G',\G'',\G''',\ldots \R',\R'',\R''',\ldots)$ wiederum einen Gattungsbereich $(\G,\R',\R'',\R''',\ldots)$, wie in dem zweiten Absatze des folgenden Paragraphen näher dargelegt wird. Die bestimmende Gattung $\G$ ist hierbei ebensowohl dadurch charakterisirt, dass sie durch die algebraischen Functionen höchster Ordnung des Bereichs $(\G',\G'',\G''',\ldots \R',\R'',\R''',\ldots)$ gebildet wird, als dadurch, dass sie die Gattung niedrigster Ordnung ist, unter welcher die sämmtlichen Gattungen $\G',\G'',\G''',\ldots$ enthalten sind.

\Unit{de3}

\begin{center}
{\large\bfseries \S\ 3.}\par
{\bfseries Die natürlichen Rationalitäts-Bereiche und die Gattungs-Bereiche.}
\end{center}

Die Wahl der Grössen $\R',\R'',\R''',\ldots$, d. h. also der Elemente eines Rationalitäts-Bereichs, unterliegt an sich keinerlei Beschränkung, doch ist es für die Behandlung der algebraischen Grössen völlig bedeutungslos, transcendente Zahlengrössen oder transcendente Functionen von Variabeln unter die Elemente mit aufzunehmen; denn die Resultate bleiben ungeändert, wenn an Stelle solcher transcendenten neue unabhängige Veränderliche gesetzt werden. Sind nämlich die Resultate der Theorie algebraischer Functionen von $\R',\R'',\R''',\ldots$ erst für diesen Fall, wo die transcendenten $\R$ durch unabhängige Variable ersetzt sind, entwickelt, so können dieselben, ihrer Natur und Herleitung nach, nur durch solche Specialisation von Grössen $\R$ alterirt oder modificirt werden, bei welcher \emph{algebraische} Beziehungen zwischen denselben eintreten\footnote{In dem oben erwähnten, unvollendeten Aufsatze \emph{Abel}s (Oeuvres complètes 1839 Tome II p. 185) kommen Stellen vor, z. B. auf S. 188 und S. 196, aus welchen hervorzugehen scheint, dass \emph{Abel} bei seiner ersten Beschäftigung mit dem Gegenstande noch glaubte, den Fall transcendenter Grössen $\R$ mit in Betracht ziehen zu müssen.}. Es kann daher, unbeschadet der Allgemeinheit,
\Folio{8}%
angenommen werden, \emph{dass die Elemente eines Rationalitäts-Bereichs nur aus einer Anzahl veränderlicher oder unbestimmter Grössen und algebraischer Functionen derselben bestehen.}

Es ist an sich klar, dass man zu den Elementen eines Rationalitäts-Bereichs, ohne denselben zu ändern, jede beliebige rationale Function derselben hinzufügen, sowie auch andererseits jede der Grössen $\R$, welche eine rationale Function der übrigen ist, weglassen kann. Wenn ferner eine der Grössen $\R$ eine \emph{algebraische} Function der übrigen ist, so kann eine beliebige andere Function derselben Gattung dafür gesetzt werden. Da nun für zwei algebraische Functionen verschiedener Gattungen $\G',\G''$ stets auf unendlich viele Weisen lineare Functionen mit ganzzahligen Coefficienten $\mathfrak{N}'\G'+\mathfrak{N}''\G''$ bestimmt werden können, welche die Gattung niedrigster Ordnung repräsentiren, unter denen\Sic{k8a} beide Gattungen enthalten sind, so kann, wenn $\G'$ und $\G''$ unter den Elementen vorkommen, erst $\mathfrak{N}'\G'+\mathfrak{N}''\G''$ hinzugefügt, alsdann aber sowohl $\G'$ als $\G''$ weggelassen werden, und man gelangt auf diese Weise allmählich zu dem am Schlusse des \S\ 2 angegebenen Resultat, dass der Rationalitäts-Bereich $(\G',\G'',\G''',\ldots \R',\R'',\R''',\ldots)$ mit einem Rationalitäts-Bereich $(\G,\R',\R'',\R''',\ldots)$ identisch ist, in welchem $\G$ als Gattung niedrigster Ordnung bestimmt ist, unter der die sämmtlichen Gattungen $\G',\G'',\G''',\ldots$ enthalten sind. Man kann sich hiernach schliesslich auf die Annahme solcher Rationalitäts-Bereiche $(\R',\R'',\R''',\ldots)$ beschränken, in welchen die Elemente eine Anzahl veränderlicher oder unbestimmter Grössen sind, zu denen höchstens \emph{eine} algebraische Function derselben tritt. Für ein solches Hinzutreten von Grössen $\R$, die den Rationalitäts-Bereich in einer für die algebraische Betrachtung wesentlichen Weise modificiren, bedient man sich seit \emph{Galois} des technischen Ausdrucks der Adjunction. Die allgemeinste Annahme kann also dahin formulirt werden, dass für die Grössen $\R$ eine Anzahl Variabler zu setzen und denselben höchstens \emph{eine} algebraische Function zu adjungiren ist. Hierin ist auch der Fall mit inbegriffen, wo die Grössen $\R$ überhaupt fehlen, d. h. der Fall, in welchem der Rationalitäts-Bereich derjenige der rationalen Zahlen, also der \emph{„absolute“} Rationalitäts-Bereich ist, und dieser kann offenbar auch dadurch bezeichnet werden, dass nur \emph{eine} Grösse $\R$ und diese gleich \emph{Eins} angenommen wird. Die algebraischen Functionen der Grössen $\R$, d. h. die aus dem Rationalitäts-Bereich hervorgehenden algebraischen Grössen sind in diesem Falle \emph{„algebraische Zahlen“}; sie sind es offenbar auch in dem Falle, wenn nur \emph{ein} Element
\Folio{9}%
$\R$, und dieses selbst gleich einer bestimmten algebraischen Zahl angenommen wird.

Wenn für den allgemeinen Fall, wo die Elemente $\R$ eine Anzahl veränderlicher oder unbestimmter Grössen enthalten, unbedenklich von algebraischen Functionen der Grössen $\R$ die Rede sein konnte, so erscheint doch diese Ausdrucksweise nicht mehr völlig zutreffend, wenn nur \emph{eine} Grösse $\R=1$ vorhanden ist. Um diesen besonderen Fall auch in der \emph{Ausdrucksweise} mit zu umfassen, ist es vorzuziehen, die algebraischen Functionen der Grössen $\R$ auch im allgemeinen Falle veränderlicher oder unbestimmter Grössen $\R$ als algebraische, dem Rationalitäts-Bereich $(\R)$ entstammende \emph{Grössen} zu bezeichnen. Da jedoch die Anwendung des Begriffs der algebraischen Functionen auf den besonderen Fall $\R=1$ nur in ganz äusserlicher Hinsicht bedenklich erscheint, so kann dieser Begriff und die dem entsprechende Ausdrucksweise neben der anderen, welche sich dem Falle $\R=1$ besser anpasst, gebraucht werden.

Ein Rationalitäts-Bereich ist im Allgemeinen ein \emph{willkürlich} abgegrenzter Grössenbereich, doch nur, so weit es der Begriff gestattet. Da nämlich ein Rationalitäts-Bereich nur durch Hinzufügung beliebig gewählter Elemente $\R$ vergrössert werden kann, so erfordert jede willkürliche Ausdehnung seiner Begrenzung zugleich die Umschliessung \emph{aller} durch das neue Element rational ausdrückbaren Grössen. Es giebt aber auch \emph{natürlich} abgegrenzte Rationalitäts-Bereiche, so das Reich der gewöhnlichen rationalen Zahlen, welches als das absolute in allen Rationalitäts-Bereichen enthalten ist und, wie es durch $\R=1$ bezeichnet worden, auch gewissermassen die absolute Einheit des Rationalitäts-Begriffs repräsentirt. Auch das Reich der rationalen Functionen von $\R',\R'',\R''',\ldots$, wenn diese sämmtlich unabhängige Variable bedeuten, ist ein „\emph{natürlich}“ abgegrenztes; es ist darin das Reich der rationalen Zahlen sowie überhaupt das der rationalen Functionen von einem \emph{Theile} der Variabeln $\R',\R'',\R''',\ldots$ mit enthalten.

Aus einem Rationalitäts-Bereich „gehen die verschiedenen Gattungen algebraischer Functionen hervor“; sie können wieder ganz oder theilweise in einen grösseren Bereich zusammengefasst werden, in welchem dann nothwendig der ursprüngliche Rationalitäts-Bereich enthalten ist. Es ist an sich klar, dass, wenn die Elemente $\R'_0,\R''_0,\ldots$ zu einem Rationalitäts-Bereich $(\R',\R'',\ldots)$ gehören, der Rationalitäts-Bereich $(\R'_0,\R''_0,\ldots)$ ein Theilbereich dessen mit den Elementen $\R',\R'',\ldots$ ist. Sind die Elemente $\R'_0,\R''_0,\ldots$
\Folio{10}%
und $\R',\R'',\ldots$ \emph{gegenseitig} durch einander rational ausdrückbar, so sind die beiden dadurch bestimmten Rationalitäts-Bereiche identisch.

Die \emph{sämmtlichen} aus einem natürlichen Rationalitäts-Bereich hervorgehenden Gattungen algebraischer Grössen bilden zusammen ein geschlossenes, den Stammbereich mit einschliessendes Grössenreich, so z. B. das Gesammtreich der algebraischen Zahlen, oder das Gesammtreich aller algebraischen Functionen von unabhängigen Variabeln $\R',\R'',\ldots$, welches das erstere in sich schliesst. Man kann aber auch ein solches kleineres \emph{Gesammt}reich $(\R'_0,\R''_0,\ldots)$ einem grösseren Rationalitäts-Bereich $(\R'_0,\R''_0,\ldots,\R',\R'',\ldots)$ anschliessen und also z. B. im Falle $\R_0=1$ einen aus variabeln Elementen $\R$ gebildeten Rationalitäts-Bereich $(\R',\R'',\ldots)$ mit dem Reiche aller algebraischen Zahlen verbinden, d. h. also bei der Behandlung algebraischer Functionen der Variabeln $\R',\R'',\ldots$ von den „Constanten“ absehen. Dies geschieht z. B. in der Regel bei analytisch-geometrischen Untersuchungen, wenn $\R',\R'',\ldots$ die Coordinaten bedeuten. So kommt es bei der Frage nach der Zerlegbarkeit einer ganzen rationalen Function $F(x,y,z)$, wenn man $F(x,y,z)=0$ als die Gleichung einer algebraischen Fläche betrachtet, in der Regel nicht darauf an, ob die Coefficienten der Factoren rationale Zahlen sind oder nicht. Aber man braucht, wie dieses Beispiel zeigt, bei bestimmten Fragen doch nur die Adjunction \emph{bestimmter} Grössen, und anstatt von vorn herein unendlich viele Grössen zu adjungiren, genügt es daher, sich nur die Adjunction besonderer, aus der Untersuchung selbst sich ergebender Grössen vorzubehalten. --- Im Allgemeinen hat sich also, wie oben dargelegt worden, die arithmetische Behandlung der algebraischen Grössen auf Rationalitäts-Bereiche mit lauter unabhängigen Variabeln und solche, bei denen überdies noch eine Gattung algebraischer Functionen derselben adjungirt ist, also auf „\emph{natürliche Stammbereiche und Gattungsbereiche}“ zu beschränken (vgl. meinen Aufsatz „Ueber die verschiedenen \emph{Sturm}schen Reihen“ im Monatsbericht der Berliner Akademie vom Febr. 1873, S. 122 und 123).

\Unit{de4}

\begin{center}
{\large\bfseries \S\ 4.}\par
{\bfseries Die Zerlegung ganzer Functionen von Variabeln in irreductible Factoren.}
\end{center}

Die im Art. 1 aufgestellte Definition der Irreductibilität entbehrt so lange einer sicheren Grundlage, als nicht eine Methode angegeben ist, mittels deren bei einer bestimmten, vorgelegten Function entschieden werden
\Folio{11}%
kann, ob dieselbe der aufgestellten Definition gemäss irreductibel ist oder nicht\footnote{Das analoge Bedürfniss, welches freilich häufig unbeachtet geblieben ist, zeigt sich auch in vielen anderen Fällen, bei Definitionen wie bei Beweisführungen, und ich werde bei einer anderen Gelegenheit in allgemeiner und eingehender Weise darauf zurückkommen.}. Die zunächst sich darbietende Methode, die Coefficienten der Theiler einer ganzen Function von Veränderlichen durch Elimination aus den dafür bestehenden Gleichungen zu bestimmen, empfiehlt sich schon um desswillen nicht, weil bei naturgemässer und vollständiger Entwickelung der Theorie der Elimination die Zerlegung ganzer Functionen in ihre Factoren gebraucht wird. Desshalb soll hier eine neue Methode dargelegt werden, welche nur einfache, hier bereits verwendbare Hülfsmittel in Anspruch nimmt.

Ist erstens zu entscheiden, ob eine ganze ganzzahlige Function einer Variabeln $x$ rationale Divisoren hat oder nicht, so braucht man, wenn dieselbe vom Grade $2n$ oder $2n+1$ ist, offenbar nur die etwaigen Theiler $n^{\mathrm{ten}}$ oder niedrigeren Grades zu ermitteln. Sind nun $r_0,r_1,r_2,\ldots r_n$ beliebige, von einander verschiedene, positive oder negative ganze Zahlen, und setzt man
\[
g_0(x)=\frac{(x-r_1)(x-r_2)\cdots(x-r_n)}{(r_0-r_1)(r_0-r_2)\cdots(r_0-r_n)},\qquad
g_1(x)=\frac{(x-r_0)(x-r_2)\cdots(x-r_n)}{(r_1-r_0)(r_1-r_2)\cdots(r_1-r_n)},\quad\ldots,
\]
so ist jede ganze ganzzahlige Function $f(x)$, deren Grad höchstens gleich $n$ ist, als ganze ganzzahlige lineare Function der $n+1$ Functionen $g(x)$ darstellbar, und zwar ist
\[
f(x)=f(r_0)g_0(x)+f(r_1)g_1(x)+\cdots+f(r_n)g_n(x).
\]
Soll also $f(x)$ ein Theiler der vorgelegten Function $F(x)$ sein, so muss bei dieser Darstellungsweise der Coefficient von $g_h(x)$ ein Divisor der ganzen Zahl $F(r_h)$ sein, und man hat daher nur eine endliche Anzahl von Coefficienten-Systemen zu discutiren, um alle Theiler von $F(x)$ zu erhalten oder der Irreductibilität von $F(x)$ gewiss zu sein. --- Eben dasselbe Verfahren kann nun direct auf ganze Functionen mehrerer Variabeln ausgedehnt oder beim allmählichen Uebergange zu 2, 3 und mehr Variabeln angewendet werden. Aber es ist schon an sich (theoretisch) auch für Functionen mehrerer Variabeln vollkommen ausreichend, da eine ganze Function von $x,x',x'',x''',\ldots x^{(n)}$, wenn
\[
x'=c_1x^g,\qquad x''=c_2x^{g^2},\qquad x'''=c_3x^{g^3},\qquad \ldots \qquad x^{(n)}=c_nx^{g^n}
\]
gesetzt und $g$ hinreichend gross genommen wird, in eine ganze Function
\Folio{12}%
der einzigen Variabeln $x$ übergeht, welche in Beziehung auf ihre Zerlegbarkeit so wie überhaupt in algebraischer Hinsicht die transformirte Function von $x,x',x'',\ldots x^{(n)}$ durchaus zu ersetzen geeignet ist. Bei genügender Grösse der Zahl $g$ werden nämlich die verschiedenen Producte von Potenzen der $n+1$ Variabeln $x$ in ganze Functionen der einzigen Variabeln $x$ verwandelt, welche von lauter verschiedenen Graden und also linear unabhängig sind. (Vgl. meine Mittheilung im Monatsbericht der Berliner Akademie vom Nov. 1880, S. 938, 939.)

Nachdem hiermit eine Methode angegeben worden, mittels deren eine ganze ganzzahlige Function von beliebig vielen Veränderlichen in ihre irreductibeln Factoren zerlegt werden kann, wenn für den Begriff der Irreductibilität der natürliche Rationalitäts-Bereich festgehalten wird, bleibt nur noch übrig, die Zerlegung auch für den Fall, wo eine der Grössen $\R$ eine algebraische Grösse ist, zu bewirken. Dies geschieht in folgender Weise, wenn der Einfachheit halber eine der Variabeln hervorgehoben wird und also nur die Zerlegung einer ganzen Function $F(x)$ zu bewirken ist, deren Coefficienten einem Rationalitäts-Bereich $(\R,\R',\R'',\ldots)$ angehören, in welchem $\R$ eine algebraische Function der übrigen Grössen $\R',\R'',\R''',\ldots$ ist. Dabei kann angenommen werden, dass die Function $F(x)$ keine gleichen Factoren enthält; denn anderenfalls würde man dieselbe von gleichen Factoren dadurch befreien können, dass man sie durch den grössten Theiler, den die Function $F(x)$ mit ihrer Ableitung gemein hat, dividirt. Man setze nun zuvörderst $z+u\R$ an Stelle von $x$ in $F(x)$, wo $u$ eine unbestimmte Grösse bedeutet; man betrachte ferner $F$ selbst als Function von $x$ und der zum Rationalitäts-Bereich gehörigen algebraischen Grösse $\R$, welche also auch in den Coefficienten vorkommen kann, bezeichne demnach die Function $F$ durch $F(x,\R)$ und bilde das Product aller mit einander conjugirten Ausdrücke
\[
F(z+u\R,\R),
\]
d. h. aller derjenigen, welche entstehen, wenn man die mit $\R$ conjugirten algebraischen Grössen an Stelle von $\R$ setzt. Dieses Product ist eine ganze Function von $x$\Sic{k12a}, deren Coefficienten rationale Functionen der Variabeln $\R',\R'',\R''',\ldots$ sind, kann also nach dem Vorhergehenden in irreductible Factoren zerlegt werden. Sind diese Factoren: $F_1(z), F_2(z),\ldots$, so bilden, wie leicht zu sehen, die grössten gemeinschaftlichen Theiler von
\[
F(z+u\R,\R) \quad \text{und} \quad F_h(x)\Sic{k12a}
\]
\Folio{13}%
für $h=1,2,\ldots$ die irreductibeln Factoren von $F(z+u\R,\R)$, aus denen die Factoren von $F(x)$ selbst unmittelbar hervorgehen, wenn wieder $x-u\R$ an Stelle von $z$ gesetzt wird. Es ist noch zu bemerken, dass die Einführung von $z+u\R$ an Stelle von $x$ zu dem Zwecke erfolgt ist, das Vorkommen von $\R$ in den Coefficienten zu sichern.

Für jede ganze Function beliebig vieler Veränderlicher, deren Coefficienten einem festgesetzten Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ angehören, ist hiermit die Möglichkeit ihrer Zerlegung in irreductible Factoren dargethan. Dass eine solche Zerlegung nur in einer einzigen Weise möglich, also vollkommen bestimmt ist, beruht --- da man sich aus dem oben angeführten Grunde auf Functionen einer Variabeln beschränken kann --- einfach auf dem Satze, dass ein Product von zwei ganzen Functionen von $x$ nur dann durch einen irreductibeln Factor theilbar sein kann, wenn eine der beiden Functionen diesen Factor enthält. Für den absoluten Rationalitäts-Bereich behält dieser Satz auch noch seine Geltung, wenn der irreductible Factor eine Function \emph{null}ten Grades ist, also $x$ gar nicht enthält. Ein solcher irreductibler Factor ist demnach eine gewöhnliche Primzahl, und es ist schon in Art. 42 von \emph{Gauss}' Disqq. Arithm. nachgewiesen, dass ein Product $\varphi(x)\psi(x)$ nicht durch eine Primzahl $p$ theilbar sein kann, ohne dass einer der Factoren $\varphi(x)$ oder $\psi(x)$ durch $p$ theilbar ist. In dem angenommenen Falle $\R=1$ sind die Functionen, deren Zerlegung entwickelt worden ist, \emph{ganze ganzzahlige Functionen beliebig vieler Veränderlicher}, und die obigen Ausführungen enthalten daher die Methode, wie jede solche Function in irreductible Factoren zerlegt werden kann, und zugleich den Nachweis, dass dies nur auf eine einzige völlig bestimmte Weise möglich ist.

\Unit{de5}

\begin{center}
{\large\bfseries \S\ 5.}\par
{\bfseries Die ganzen algebraischen Grössen; ihre Eintheilung in Arten.}
\end{center}

Wenn der Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ ein natürlicher ist, d. h. wenn es der Bereich $\R=1$ ist, oder wenn die Elemente $\R$ sämmtlich unabhängige Variable sind, so bilden die ganzen ganzzahligen Functionen von $\R',\R'',\R''',\ldots$ einen in sofern wieder in sich geschlossenen Theilbereich, als die sämmtlichen ganzen ganzzahligen Functionen der darin enthaltenen Grössen ebenfalls mit darin enthalten sind. Diese ganzen Functionen von $\R',\R'',\R''',\ldots$ sollen kurzweg als die „\emph{ganzen}“ Grössen des
\Folio{14}%
Rationalitäts-Bereichs bezeichnet werden. Für den dieselben umfassenden Theilbereich könnte auch füglich, nach Analogie des Ausdrucks „Rationalitäts-Bereich“, die Benennung \emph{„Integritäts-Bereich“} eingeführt werden. Doch werde ich in der vorliegenden Arbeit von dieser Benennung kaum Gebrauch machen, sondern nur die Bezeichnung des Theilbereichs der „\emph{ganzen}“ Grössen eines Rationalitäts-Bereichs mit den Elementen $\R',\R'',\R''',\ldots$ durch eckige Parenthesen anwenden und denselben demgemäss als den Bereich $[\R',\R'',\R''',\ldots]$ von dem gesammten Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ unterscheiden. Dies vorausgeschickt, kann die Definition der \emph{ganzen algebraischen} Functionen in einfacher Form gegeben werden.

Eine Grösse $x$ soll eine „\emph{ganze algebraische Function der Variabeln $\R$}“ oder eine „\emph{ganze algebraische Grösse}“ genannt werden, wenn sie einer Gleichung genügt, in welcher der Coefficient der höchsten Potenz von $x$ gleich \emph{Eins} ist, und die übrigen Coefficienten ganze ganzzahlige Functionen der Variabeln $\R$, also Grössen des Bereichs $[\R',\R'',\R''',\ldots]$ sind. Für den Fall $\R=1$ sollen die ganzen algebraischen Grössen auch als „\emph{ganze algebraische Zahlen}“ bezeichnet werden. Für den Fall veränderlicher $\R$ ist eine Grösse als ganze algebraische Function einer der Variabeln $\R$ dadurch charakterisirt, dass sie für endliche Werthe derselben niemals unendlich wird. Da ganze algebraische Functionen von ganzen algebraischen Grössen offenbar selbst ganze algebraische Grössen sind, so bildet die Gesammtheit der aus einem natürlichen Stammbereich $[\R',\R'',\R''',\ldots]$ hervorgehenden ganzen algebraischen Grössen ein in sich geschlossenes algebraisches Grössenreich.

Für jeden natürlichen Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ gilt der Satz, dass eine ganze algebraische Grösse, wenn sie rational ist, auch eine ganze ganzzahlige Function von $\R',\R'',\R''',\ldots$ sein muss. Soll nämlich eine gebrochene rationale Function von $\R',\R'',\R''',\ldots$ einer Gleichung $n^{\mathrm{ten}}$ Grades genügen, in welcher der Coefficient von $x^n$ gleich \emph{Eins} ist, und die übrigen Coefficienten ganze ganzzahlige Functionen von $\R',\R'',\R''',\ldots$ sind, so muss offenbar die $n^{\mathrm{te}}$ Potenz des Zählers der gebrochenen rationalen Functionen durch den Nenner theilbar sein. Dies ist aber, da Zähler und Nenner nach \S\ 4 in ihre irreductibeln Factoren zerlegt vorausgesetzt werden können, unmöglich, wenn nicht der Nenner gleich \emph{Eins} ist. Falls eine der Grössen $\R$ eine algebraische Function der übrigen und also der Rationalitäts-Bereich ein Gattungsbereich ist, hat der Satz --- genau in der obigen
\Folio{15}%
Form --- nicht mehr unbeschränkte Geltung; so ist z. B. für $\R=\sqrt{-3}$ die dritte Wurzel der Einheit $\frac12(-1+\sqrt{-3})$, obgleich in Bruchform erscheinend, algebraisch ganz.

Bezeichnet $(\R',\R'',\R''',\ldots)$, wie durchweg in diesem und dem folgenden Paragraphen, einen natürlichen Rationalitäts-Bereich, und sind $\mathfrak{S}',\mathfrak{S}'',\mathfrak{S}''',\ldots$ irgend welche jenem Bereich entstammende, \emph{ganze} algebraische Grössen der Gattung $\G$, so bilden diejenigen ganzen ganzzahligen Functionen von
\[
\R',\quad \R'',\quad \R''',\ldots;\qquad \mathfrak{S}',\quad \mathfrak{S}'',\quad \mathfrak{S}''',\ldots,
\]
welche der Gattung angehören, eine besondere \emph{„Art“} oder \emph{„Species“} derselben. Ebenso wie der Begriff der Gattung in \S\ 2 durch den des Gattungsbereichs erweitert worden ist, soll auch der Begriff der Art erweitert und im \emph{„Art-Bereich“} $[\R',\R'',\R''',\ldots;\mathfrak{S}',\mathfrak{S}'',\mathfrak{S}''',\ldots]$ die \emph{Gesammtheit} der ganzen ganzzahligen Functionen der „Elemente“ $\R$ und $\mathfrak{S}$ zusammengefasst werden. Der Art-Bereich schliesst also auch ganze algebraische Grössen von Gattungen, die nicht zur Gattung $\G$ gehören, sondern nur unter derselben enthalten sind, in sich ein, aber er ist vollständig in dem Gattungs\emph{bereich} $(\G)$ enthalten, bildet also einen Theilbereich desselben. Auch verschiedene Arten einer und derselben Gattung stehen, wie die Gattungen selbst, in der Beziehung zu einander, dass eine unter der anderen enthalten, dass also ein Art-Bereich von dem anderen eingeschlossen ist. Die sämmtlichen Bereiche der besonderen Arten einer Gattung sind, wie sich von selbst versteht, in dem Gesammtbereich der ganzen algebraischen Grössen der Gattung enthalten. Dass aber auch dieser Gesammtbereich selber ein „Art-Bereich“ im oben definirten Sinne des Wortes ist, d. h. also, dass ganze algebraische Grössen $\mathfrak{S}',\mathfrak{S}'',\mathfrak{S}''',\ldots$ existiren, durch welche im Verein mit den Grössen $\R$ sich alle ganzen algebraischen Grössen der Gattung ganz und rational darstellen lassen, bedarf eines besonderen Beweises; es ist dies eines der Fundamente der arithmetischen Theorie der algebraischen Grössen. Die durch solche Grössen $\mathfrak{S}$ bestimmte Art soll, um ihrem Verhältniss zu den übrigen Arten Ausdruck zu geben, als die \emph{„Haupt-Art“} oder \emph{„Haupt-Species“} bezeichnet werden.

Nach den gegebenen Begriffsbestimmungen enthalten die verschiedenen Arten algebraischer Grössen überhaupt \emph{nur ganze} algebraische Grössen; dennoch soll zur Erinnerung in der Regel das Beiwort „ganz“ hinzugefügt
\Folio{16}%
werden. Es ist ferner hervorzuheben, dass die „Grössen der Haupt-Art“ mit den „ganzen algebraischen Grössen der Gattung“ identisch sind, und es soll nur, je nachdem auf den Gattungs- oder Art-Begriff mehr Gewicht zu legen ist, die eine oder die andere Ausdrucksweise vorgezogen werden.

Die Bezeichnung der hier unterschiedenen Kategorieen ganzer algebraischer Grössen als „Arten“ oder „Species“ ist \emph{Dirichlet} entlehnt. Im zweiten Theile seiner berühmten Abhandlung „Recherches sur diverses applications de l'Analyse infinitésimale à la Théorie des Nombres“ (Journal für Mathematik, Bd. 21 S. 2) hat er die von \emph{Gauss} „eigentlich und uneigentlich primitiv“ genannten quadratischen Formen als solche von erster und zweiter Art (formes de première et de seconde espèce) bezeichnet. Geht man von den quadratischen Formen zu den complexen Zahlen über, welche aus ihren Linearfactoren entstehen, so entsprechen den beiden \emph{Dirichlet}schen „Arten“ eben diejenigen, für welche oben diese Benennung eingeführt ist. Im Uebrigen aber sind es die verschiedenen „Ordnungen“ der quadratischen Formen, denen die hier unterschiedenen „Arten“ der zugehörigen complexen Zahlen entsprechen, und es erscheint mir als ein Vortheil, dass der \emph{Gauss}sche Ausdruck „Ordnung“, welcher schon so viele Bedeutungen hat, durch die in erweitertem Sinne gebrauchte \emph{Dirichlet}sche Bezeichnung umgangen wird.

\Unit{de6}

\begin{center}
{\large\bfseries \S\ 6.}\par
{\bfseries Lineare Darstellung der Grössen der Hauptart durch eine endliche Anzahl von Elementen.}
\end{center}

Um den Nachweis zu führen, dass die Gesammtheit der ganzen algebraischen Grössen einer dem natürlichen Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ entstammenden Gattung $\G$ in der That, wie im vorigen Paragraphen gesagt, eine „Art“ und zwar die „Hauptart“ bildet, soll nunmehr gezeigt werden, dass sich jede ganze algebraische Grösse der Gattung $\G$ als homogene ganze lineare Function einer endlichen Anzahl solcher Grössen mit Coefficienten aus dem Bereich $[\R',\R'',\R''',\ldots]$ darstellen lässt, d. h. so, dass die Coefficienten ganze ganzzahlige Functionen von $\R',\R'',\R''',\ldots$ sind. Dabei stütze ich mich in erster Linie darauf, dass jede Grösse einer Gattung $n^{\mathrm{ter}}$ Ordnung als homogene ganze lineare Function von $n$ linear unabhängigen Grössen der Gattung ausdrückbar ist, d. h. von $n$ Grössen, zwischen denen keine lineare Relation mit rationalen, dem Bereich $(\R',\R'',\R''',\ldots)$ angehörigen Coefficienten besteht. Bei einer solchen Darstellung
\Folio{17}%
brauchen aber die Coefficienten der homogenen linearen Function nicht nothwendig ganz zu sein, selbst dann nicht, wenn jede der $n$ Grössen und auch die dargestellte Grösse ganz ist. Indessen tritt in diesem Falle offenbar nur die aus den $n$ zur Darstellung verwendeten Grössen und ihren Conjugirten gebildete Determinante als Nenner der Coefficienten auf. Es lassen sich daher alle ganzen algebraischen Grössen der Gattung als homogene ganze lineare Functionen von $n$ ganzen Grössen der Gattung so darstellen, dass die Coefficienten gebrochene Functionen von $\R',\R'',\R''',\ldots$ mit einem bestimmten Nenner werden, welcher das Quadrat jener Determinante, also, als ganze symmetrische Function von conjugirten ganzen algebraischen Grössen, eine ganze Function von $\R',\R'',\R''',\ldots$ ist und als „\emph{die Discriminante der $n$ Grössen}“ bezeichnet werden soll. Da nun aber nicht \emph{alle} linearen Functionen der $n$ Grössen mit solchen Coefficienten \emph{ganze} algebraische Grössen der Gattung sind, so handelt es sich nur noch darum, die Bedingungen für die Coefficienten festzustellen, unter denen die dargestellte Grösse algebraisch ganz wird. Hierbei genügt es offenbar, wie hier und im vorigen Paragraphen durchweg geschehen ist, nur natürliche Rationalitäts-Bereiche in Betracht zu ziehen, wo die Grössen $\R$ lediglich unabhängige Veränderliche sind, also keine algebraische Grösse enthalten. In dem einfachsten Falle, wo die Anzahl dieser Veränderlichen gleich Null oder also $\R=1$ ist, reicht es hin, für die Coefficienten alle echten Brüche zu setzen, deren Nenner die Discriminante ist, und alle auf diese Weise resultirenden algebraischen Zahlen darauf hin zu prüfen, ob sie \emph{ganz} sind oder nicht. Nimmt man alsdann diejenigen derselben, welche sich als algebraisch ganz erweisen, als neue Elemente zu den ursprünglichen $n$ Elementen der Darstellung hinzu, so leuchtet ein, dass eine homogene lineare ganzzahlige Function aller dieser Elemente an sich eine ganze algebraische Zahl der Gattung ist und auch zur Darstellung \emph{aller} ausreicht. --- Für den Fall, wo die Grössen $\R',\R'',\R''',\ldots$ Variable sind, ist die allgemeine Theorie der Elimination zu Hülfe zu nehmen (vgl. \S\ 10). Sind z. B. nur zwei Veränderliche $\R'=v$, $\R''=w$ vorhanden, so kann vorausgesetzt werden, dass die Zahl, welche den Grad der Discriminante in Beziehung auf $v$ bezeichnet, zugleich die Dimension in Beziehung auf $v$ und $w$ angiebt, da sich dies durch lineare Transformation der beiden Variabeln stets erreichen lässt. Alsdann ist eine homogene lineare Function der $n$ linear unabhängigen algebraischen Grössen, die zunächst als Elemente der Darstellung dienen,
\Folio{18}%
zu bilden, deren Coefficienten als ganze Functionen von $v$, dividirt durch die Discriminante, anzunehmen sind, und zwar so, dass der Grad dieser ganzen Functionen kleiner als der Grad der Discriminante ist. Die Coefficienten dieser $n$ ganzen Functionen von $v$ sind nun als ganze Functionen von $w$ so zu bestimmen, dass jene angenommene homogene lineare Function der $n$ Elemente algebraisch ganz wird. Dadurch erhält man für die zu bestimmenden ganzen Functionen von $w$ ein System von Bedingungsgleichungen, in welchem die Coefficienten ganze Functionen von $w$ sind, und welches --- wie aus der Entstehung erhellt --- so beschaffen sein muss, dass, wenn zwei verschiedene Systeme von Functionen
\[
\varphi_1(w),\quad \varphi_2(w),\quad \ldots;\quad \psi_1(w),\quad \psi_2(w),\quad \ldots
\]
demselben genügen würden, auch deren lineare Verbindungen
\[
\lambda\varphi_1(w)+\mu\psi_1(w),\quad \lambda\varphi_2(w)+\mu\psi_2(w),\quad \ldots
\]
das Gleichungssystem befriedigen müssten. Man erschliesst hierdurch aus der Natur des Problems selbst, dass die Resolvente des Gleichungssystems (vgl. \S\ 10) linear sein muss, und dass sich eine Anzahl der zu bestimmenden Functionen von $w$ als lineare Functionen der übrigen in der Form
\[
\varphi_1\theta_1+\varphi_2\theta_2+\cdots+\varphi_m\theta_m=\varphi_{m+1}\theta,\quad
\varphi_1\theta'_1+\varphi_2\theta'_2+\cdots+\varphi_m\theta'_m=\varphi_{m+2}\theta,\quad \ldots
\]
ergiebt, wenn $\varphi_1,\varphi_2,\ldots$ die zu bestimmenden, und $\theta,\theta_1,\theta_2,\ldots,\theta'_1,\theta'_2,\ldots$ bestimmte ganze Functionen von $w$ bedeuten. Die Functionen $\varphi_1,\varphi_2,\ldots$ sind hiernach nur der Bedingung unterworfen, dass die Ausdrücke
\[
\varphi_1\theta_1+\varphi_2\theta_2+\cdots+\varphi_m\theta_m,\quad
\varphi_1\theta'_1+\varphi_2\theta'_2+\cdots+\varphi_m\theta'_m,\quad \ldots
\]
sämmtlich durch $\theta$ theilbar sein sollen, und daraus resultiren, wenn die Functionen $\varphi$ sämmtlich von niedrigerem Grade als $\theta$ angenommen werden, lineare Gleichungen für die Coefficienten der $m$ Functionen $\varphi_1,\varphi_2,\ldots\varphi_m$. Bei dieser Methode zur Bestimmung einer allgemeinen Form der ganzen algebraischen Grössen einer Gattung ist der Einfachheit halber von den Zahlcoefficienten abgesehen und nur dafür gesorgt worden, dass die dargestellte Grösse in Beziehung auf die Variabeln $v$ und $w$ ganz, d. h. also für endliche Werthe derselben niemals unendlich werde. Die Methode selbst ist aber auch anzuwenden, um aus jener allgemeinen Form diejenige speciellere zu ermitteln, welche nur ganze algebraische Grössen, im vollen Sinne des Wortes, enthält; sie führt ganz unmittelbar zu einer Reihe von solchen Grössen, welche als Elemente zur Darstellung aller ganzen algebraischen
\Folio{19}%
Grössen der Gattung in der oben bezeichneten Weise dienen können, nämlich so, dass eine homogene ganze lineare Function der Elemente mit Coefficienten, die ganze rationale Functionen von $v$ und $w$ sind, jede ganze algebraische der Gattung angehörige Function von $v$ und $w$ repräsentirt.

\Unit{de7}

\begin{center}
{\large\bfseries \S\ 7.}\par
{\bfseries Besondere Fälle, in denen die lineare Darstellung der Grössen der Art\\
nur eine der Ordnungszahl gleiche Anzahl von Elementen erfordert.}
\end{center}

In besonderen Fällen genügen zur Darstellung der sämmtlichen Grössen einer bestimmten Art solche Systeme von Elementen, deren Anzahl die Ordnung der Gattung nicht übersteigt. Dies findet namentlich durchweg für den Bereich $\R=1$ und auch für den Fall einer einzigen Variabeln $\R$ statt, sofern alsdann von den Zahlcoefficienten abgesehen wird; es findet ferner unter derselben Bedingung --- es bleibe dahin gestellt, ob die Bedingung \emph{nothwendig} ist --- im Bereich von $n$ unabhängigen Variabeln $(\R',\R'',\ldots\R^{(n)})$ für alle Gattungen statt, die durch irgend eine rationale Function der $n$ Wurzeln der Gleichung
\[
x^n+\R'x^{n-1}+\R''x^{n-2}+\cdots+\R^{(n)}=0
\]
repräsentirt werden (vgl. \S\ 12). Um ein zur Reduction der Anzahl der Elemente dienendes Verfahren darzulegen, wähle ich den Fall, wo nur eine Variable $\R=v$ vorhanden ist. Bedeutet $n$ die Ordnung der Gattung, und bilden die $n+m$ ganzen algebraischen Grössen $x',x'',\ldots x^{(n+m)}$ ein zur Darstellung aller ganzen algebraischen Grössen der Species ausreichendes System von Elementen, so kann man sich diese so geordnet denken, dass die Discriminante der \emph{ersten} $n$ Grössen von möglichst niedrigem Grade, d. h. dass jede der übrigen Discriminanten von höherem oder gleich hohem Grade in $v$ ist. Die $m$ letzten Elemente lassen sich nun als homogene lineare Functionen der $n$ ersten darstellen, und zwar so, dass die Coefficienten gebrochene rationale Functionen von $v$ werden, deren Nenner jene Discriminante der ersten $n$ Elemente oder ein Theiler derselben ist. Durch Hinzufügung homogener linearer Functionen von $x',x'',\ldots x^{(n)}$, deren Coefficienten \emph{ganze} Functionen von $v$ sind, können daher die folgenden Elemente $x$ so modificirt werden, dass bei ihrer Darstellung durch $x',x'',\ldots x^{(n)}$ die Zähler der Coefficienten von niedrigerem Grade sind als die bezüglichen Nenner, und dass \emph{ganze} Functionen von $v$ als Coefficienten gar nicht vorkommen.

\Folio{20}%
Nach dieser Modification, durch welche die Zahl der Elemente und auch der Grad der Discriminanten sich vermindert haben kann, sind die Elemente, also die $n$ ersten nebst denjenigen von den $m$ letzten, welche geblieben sind, zusammen von Neuem in der angegebenen Weise zu ordnen. Wird hierauf das obige Verfahren auf das neue Elementen-System und alsdann wiederholt angewendet, so muss einmal der Fall eintreten, dass die ersten $n$ Elemente --- weil ihre Discriminante schon von möglichst niedrigem Grade ist --- an ihrer ersten Stelle verbleiben. In diesem Falle können keine weiteren Elemente mehr vorkommen; denn ein solches Element $x^{(n+1)}$ müsste bei der Darstellung durch die ersten $n$ Elemente wenigstens \emph{einen} Coefficienten haben, dessen Grad in Bezug auf $v$ negativ wäre, und wenn dies der Coefficient von $x'$ ist, so würde die Discriminante der $n$ Elemente $x'',x''',\ldots x^{(n+1)}$ von niedrigerem Grade sein als die der Elemente $x',x'',\ldots x^{(n)}$. Ich bemerke noch, dass genau dieselbe Deduction für den Fall $\R=1$ mit der Massgabe anwendbar ist, dass an Stelle der Grösse des Grades in Bezug auf $v$ die Grösse der Zahlen selbst tritt (vgl. \S\ 24).

\Unit{de8}

\begin{center}
{\large\bfseries \S\ 8.}\par
{\bfseries Die Discriminanten der Gattungen und Arten.}
\end{center}

Ein System von ganzen algebraischen Grössen $x',x'',\ldots x^{(n+m)}$, einer bestimmten Art oder Species, welches so beschaffen ist, dass sich alle Grössen derselben in der Form
\[
\varphi'x'+\varphi''x''+\cdots+\varphi^{(n+m)}x^{(n+m)}
\]
darstellen lassen, wo $\varphi',\varphi'',\ldots\varphi^{(n+m)}$ ganze ganzzahlige Functionen von $\R',\R'',\R''',\ldots$ bedeuten, soll als ein „Fundamentalsystem der Art“ und wenn es die Haupt-Art ist, auch als ein „Fundamentalsystem \emph{der Gattung}“ bezeichnet werden.

Damit auch für einen \emph{Gattungs}-Bereich $(\R',\R'',\R''',\ldots)$ die in \S\ 5 aufgestellte Begriffsbestimmung einer „ganzen algebraischen Grösse“ oder einer „ganzen algebraischen Function der Elemente $\R$“ Geltung behalte, müssen die der adjungirten Gattung entnommenen Elemente so gewählt werden, dass sich alle aus dem Stammbereich hervorgehenden ganzen algebraischen Grössen des Gattungs-Bereichs als \emph{ganze} Functionen derselben ausdrücken lassen; dies ist z. B. der Fall, wenn die sämmtlichen Elemente eines Fundamentalsystems der adjungirten Gattung unter die Elemente $\R$ mit aufgenommen werden.

\Folio{21}%
Jedes Fundamentalsystem kann auf seine nothwendigen Elemente beschränkt angenommen werden, d. h. auf diejenigen, von denen keines sich als homogene ganze lineare Function der übrigen so darstellen lässt, dass die Coefficienten ganze Functionen der Grössen $\R$ werden. Die sämmtlichen Discriminanten von je $n$ Elementen eines Fundamentalsystems bilden ein System von Discriminanten, welches --- als Ganzes betrachtet --- selbst, so zu sagen, fundamental ist. Auch gelangt man, wenn man das Quadrat der Determinante
\[
\left|x_i^{(h)}\right| \qquad (h,i=1,2,\ldots n+m)
\]
bildet, in welcher $x_1^{(h)},x_2^{(h)},\ldots x_n^{(h)}$ unter einander conjugirte algebraische Grössen und aber $x_{n+1}^{(h)},x_{n+2}^{(h)},\ldots x_{n+m}^{(h)}$ unbestimmte oder variable Grössen bedeuten, zu einer ganzen homogenen „Form“ dieser $m(m+n)$ Variabeln, deren Coefficienten ein fundamentales System von Discriminanten bilden, und welche also dieses System vertritt. Ebenso wird dieses System von Discriminanten durch irgend eine lineare homogene Function derselben mit unbestimmten Coefficienten $u',u'',\ldots$, d. h. also durch eine lineare homogene Form der Variabeln $u$ repräsentirt, deren Coefficienten die verschiedenen Discriminanten eines Fundamentalsystems sind. Eine solche Linearform sowie überhaupt --- wenn von jeder Darstellungsweise abstrahirt wird --- \emph{die Gesammtheit dessen, was den Discriminanten eines Fundamentalsystems und zugleich den als ganze homogene Functionen derselben} (mit ganzen rationalen dem Bereich $[\R',\R'',\R''',\ldots]$ angehörigen Coefficienten) \emph{darstellbaren Grössen gemeinsam ist}, d. h. der Complex aller derjenigen Eigenschaften jener Discriminanten, welche für ganze homogene Verbindungen derselben erhalten bleiben, gehört offenbar \emph{jeder} Discriminante von je $n$ Functionen der Art, oder --- wenn es die Haupt-Art ist --- der Gattung an und bildet somit einen Complex von Eigenschaften, welche der Art oder der Gattung als solcher angehören, also einen Complex von „Invarianten“ der Art oder Gattung im höheren Sinne des Wortes\footnote{Vgl. \S\ 25 und auch die Darlegung des allgemeineren Invarianten-Begriffs am Schlusse meines im Monatsbericht der Berliner Akademie vom April 1874 abgedruckten Aufsatzes.}.

Sind die Grössen $\R$ die Elemente eines natürlichen Rationalitäts-Bereichs, d. h. also, kommen unter den Grössen $\R$ keine algebraischen Grössen sondern nur unabhängige Variable vor, so giebt es stets eine ganze ganzzahlige Function derselben (für $\R=1$ eine ganze von \emph{Eins} verschiedene
\Folio{22}%
Zahl), welche gemeinsamer Theiler aller Discriminanten des Fundamentalsystems und desshalb füglich (wie in meinem citirten Aufsatze vom April 1874) als „Discriminante der Art oder Gattung“ bezeichnet werden kann. Dies findet nicht mehr immer statt, wenn eine Gattung algebraischer Grössen zum Rationalitäts-Bereich gehört, wenn dieser also ein Gattungs-Bereich ist. So haben, wie ich schon im Monatsberichte der Berliner Akademie vom Juni 1862 S. 368 erwähnt habe, die Gattungen singulärer Moduln der elliptischen Functionen die merkwürdige Eigenschaft, bei Adjunction von gewissen Quadratwurzeln, bei welcher die Gleichung der Moduln in Theilgleichungen zerfällt, keine „Discriminante der Gattung“ mehr zu besitzen; so hat ferner die von mir im Monatsberichte der Berliner Akademie vom Juni 1861 S. 611 aufgestellte Gleichung
\[
x^6+4ax^5+10bx^3+4cx-4ac+5b^2=0
\]
die Eigenschaft, dass ihre Discriminante abgesehen vom Factor \emph{Fünf} das Quadrat einer ganzen ganzzahligen Function der Grössen $a,b,c$ ist, und dass bei Adjunction der Quadratwurzel aus dieser ganzen Function von $a,b,c$ die durch eine Wurzel der Gleichung repräsentirte Gattung algebraischer Functionen der Grössen $a,b,c$ keine Discriminante hat.

Giebt es Fundamentalsysteme von $n$ Elementen, d. h. von genau so vielen als die Ordnung beträgt, so ist die Discriminante der Elemente des Fundamentalsystems selbst die Discriminante der Art oder Gattung, und diese allein repräsentirt dann die „Invariante“. Ist die Anzahl der unabhängigen Variabeln $\R$ gleich $\nu$, so repräsentirt eine bestimmte Gattung algebraischer Functionen derselben eine $\nu$-fache Mannigfaltigkeit, und die Discriminante der Gattung, gleich Null gesetzt, eine $(\nu-1)$-fache Mannigfaltigkeit. Aber nicht bloss diese $(\nu-1)$-fache Mannigfaltigkeit, sondern auch alle diejenigen weniger ausgedehnten Mannigfaltigkeiten, d. h. die $(\nu-2)$-fachen, $(\nu-3)$-fachen u. s. w., in welchen sämmtliche Discriminanten eines Fundamentalsystems von mehr als $n$ Elementen zugleich Null werden, sind Invarianten der Gattung. Doch bleibt dahingestellt, ob solche Invarianten wirklich vorkommen.

Da jede einem Bereich $(\R',\R'',\R''',\ldots)$ entstammende algebraische Grösse sich als homogene lineare Function von $n$ linear unabhängigen algebraischen Grössen der Gattung so ausdrücken lässt, dass die Coefficienten zum Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ gehören, so stehen die Discriminanten von je $n$ algebraischen Grössen der Gattung zu einander in
\Folio{23}%
quadratischen Verhältnissen, d. h. in Verhältnissen von Quadraten rationaler Grössen des Bereichs. Was nach \emph{Sylvester}scher Weise als Discriminante einer homogenen Form
\[
c_nx^n+c_{n-1}x^{n-1}y+\cdots+c_1xy^{n-1}+c_0y^n
\]
oder als Discriminante der Gleichung
\[
c_nx^n+c_{n-1}x^{n-1}+\cdots+c_1x+c_0=0
\]
bezeichnet wird, ist nach den obigen Definitionen die Discriminante der $n$ algebraischen Grössen
\[
c_nx^{n-1}+c_{n-1}x^{n-2}+\cdots+c_1,\quad
c_nx^{n-2}+c_{n-1}x^{n-3}+\cdots+c_2,\quad \ldots,\quad c_nx+c_{n-1},\quad 1,
\]
welche sämmtlich \emph{ganze} algebraische Functionen der $n+1$ Grössen $c$ sind, wenn $x$ eine Wurzel jener Gleichung $n^{\mathrm{ten}}$ Grades bedeutet. Die Discriminante\Sic{k23a} aller derselben Gattung angehörigen Gleichungen\footnote{Der Begriff der Gattung ist hier, wie im Monatsbericht der Berliner Akademie vom März 1879 S. 214, von den algebraischen Grössen auf die Gleichungen übertragen, durch welche sie definirt werden. --- Die Discriminante der Gleichung, welcher eine ganze algebraische Grösse $x$ genügt, habe ich früher kurz als Discriminante der Grösse $x$ und den mit der Discriminante der Gattung identischen Theiler derselben als ihren „wesentlichen“, den anderen als „ausserwesentlichen“ Theiler bezeichnet.}
\[
c_nx^n+c_{n-1}x^{n-1}+\cdots+c_1x+c_0=0,
\]
in welchen die Coefficienten $c$ offenbar als \emph{ganze} rationale Grössen des Bereichs vorausgesetzt werden können, stehen also zu einander in quadratischen Verhältnissen und enthalten sämmtlich die Discriminante der Gattung als gemeinsamen Theiler. Dies ist freilich nicht immer der \emph{grösste} gemeinsame Theiler; aber es lässt sich zeigen, dass nur ein Divisor einer gewissen \emph{Potenz} der Discriminante der Gattung grösster gemeinsamer Theiler aller Gleichungs-Discriminanten sein kann. Der Nachweis dieser für die Theorie der algebraischen Gleichungen höchst wichtigen Eigenschaft der Discriminanten beruht auf folgendem elementaren Determinantensatze.

Wird das Product der $n(n-1)$ Differenzen von $n$ homogenen linearen Functionen der Variabeln $u_1,u_2,\ldots u_n$
\[
a_{11}u_1+a_{12}u_2+\cdots+a_{1n}u_n,\quad \ldots,\quad a_{n1}u_1+a_{n2}u_2+\cdots+a_{nn}u_n
\]
nach den verschiedenen Producten von Potenzen der Grössen $u$ entwickelt, so besteht für die dabei auftretenden Coefficienten $\Phi(a_{11},\ldots a_{nn})$, welche ganze ganzzahlige Functionen der Coefficienten $a_{ik}$ sind, eine Gleichung
\[
\sum \Phi(a_{11},\ldots a_{nn})\Psi(a_{11},\ldots a_{nn})=|a_{ik}|^{n(n-1)}\qquad(i,k=1,2,\ldots n),
\]
in welcher auch die Multiplicatoren $\Psi$ ganze ganzzahlige Functionen der Coefficienten $a_{ik}$ sind, und in welcher die Summation auf alle Coefficienten
\Folio{24}%
$\Phi$ zu erstrecken ist. Dabei ist zu bemerken, dass die Functionen $\Phi$ und $\Psi$ in Beziehung auf die verschiedenen Horizontalreihen der Coefficienten $a_{ik}$ symmetrisch sind. Der Beweis dieses Satzes ergiebt sich unmittelbar, wenn
\[
\sum_k a_{ik}u_k=|a_{ik}|v_i \qquad (i,k=1,2,\ldots n)
\]
gesetzt wird, so dass, wenn die Grössen $\alpha_{ik}$ die Adjungirten der Grössen $a_{ik}$ bedeuten, die Variabeln $u$ sich durch die neuen Variabeln $v$ mittels der Gleichungen
\[
\sum_k \alpha_{ik}v_k=u_i \qquad (i,k=1,2,\ldots n)
\]
bestimmen. Dann ist nämlich
\[
|a_{ik}|^{n(n-1)}\Pi(v_g-v_h)=\sum \Phi_{r_1,r_2,\ldots r_n}u_1^{r_1}u_2^{r_2}\cdots u_n^{r_n}\qquad(i,k=1,2,\ldots n),
\]
wo sich das Productzeichen links auf alle unter einander verschiedenen Werthe $g,h=1,2,\ldots n$ und das Summationszeichen rechts auf alle Exponenten-Systeme $r_1,r_2,\ldots r_n$ bezieht, und diese Gleichung wird eine Identität, wenn man die Grössen $u$ auf der rechten Seite durch die linearen Functionen $\sum \alpha_{1k}v_k$, $\sum \alpha_{2k}v_k$, $\ldots$ ersetzt. Werden alsdann auf beiden Seiten die Coefficienten des Gliedes $v_1^{n-1}\cdot v_2^{n-2}\cdots v_{n-1}$\Sic{k24a} mit einander verglichen, so resultirt jene Gleichung
\[
|a_{ik}|^{n(n-1)}=\sum \Phi(a_{11},\ldots a_{nn})\Psi(a_{11},\ldots a_{nn}),
\]
da auf der rechten Seite jeder der Coefficienten $\Phi_{r_1,r_2,\ldots r_n}$ mit einer ganzen ganzzahligen Function der Adjungirten von $a_{11},\ldots a_{nn}$, also in der That mit einer ganzen ganzzahligen Function dieser Grössen selbst multiplicirt erscheint.

Nimmt man nunmehr an Stelle der $n^2$ Grössen $a_{ik}$ die ganzen algebraischen Grössen $x_i^{(k)}$, d. h. $n$ conjugirte Reihen von je $n$ Elementen, so bilden die mit $\Phi$ bezeichneten Ausdrücke die Coefficienten der Entwickelung der Discriminante von
\[
u_1x'+u_2x''+\cdots+u_nx^{(n)}
\]
nach Producten der Potenzen von $u_1,u_2,\ldots u_n$. Die Grössen $\Phi$ sind demnach \emph{ganze} rationale Grössen des Bereichs, und deren grösster gemeinsamer Theiler muss nach obigem Satze ein Theiler der $\ordpow{\frac{1}{2}n(n-1)}$ Potenz der Discriminante der $n$ Elemente
\[
x',\quad x'',\quad \ldots\quad x^{(n)}
\]
sein. Bilden ferner, wie oben, die $n+m$ ganzen algebraischen Grössen
\[
x',\quad x'',\quad \ldots\quad x^{(n+m)}
\]
\Folio{25}%
ein Fundamentalsystem, so repräsentirt der lineare Ausdruck mit unbestimmten Coefficienten
\[
u_1x'+u_2x''+\cdots+u_{n+m}x^{(n+m)}
\]
die allgemeinste ganze algebraische Grösse der Gattung, und die Discriminante der Gleichung, der dieser Ausdruck genügt, kann keinen von den Grössen $u$ unabhängigen Theiler haben, der nicht ein Divisor der $\ordpow{\frac{1}{2}n(n-1)}$ Potenz aller Discriminanten von je $n$ Elementen $x$, d. h. also ein Divisor der $\ordpow{\frac{1}{2}n(n-1)}$ Potenz der Discriminante der Gattung wäre. Dies ist der eigentliche Zielpunkt der vorstehenden Entwickelung. Es folgt daraus, dass alle Discriminanten der verschiedenen Gleichungen der Gattung, d. h. alle die Discriminanten, welche man erhält, wenn man den Grössen $u$ alle möglichen Werthe beilegt, keinen Divisor gemein haben können, der nicht zugleich Divisor der $\ordpow{\frac{1}{2}n(n-1)}$ Potenz der Discriminante der Gattung wäre, sofern nämlich eine ganze Function der unbestimmten Grössen $u$, welche keinen von denselben unabhängigen Theiler enthält, durch geeignete Bestimmung von $u_1,u_2,\ldots u_{n+m}$ so eingerichtet werden kann, dass sie mit einer gegebenen ganzen rationalen Function von $\R',\R'',\R''',\ldots$ keinerlei gemeinsamen Theiler hat. Dies ist stets möglich, wenn wenigstens eine Variable unter den Grössen $\R$ vorkommt, während allerdings für $\R=1$ z. B. der Ausdruck $u^p-u$, obgleich ohne einen von $u$ unabhängigen Factor, doch falls $p$ Primzahl ist, für jeden ganzzahligen Werth von $u$ durch $p$ theilbar wird (vgl. \S\ 25).

Im Vorhergehenden ist vielfach von Theilern und namentlich von „grössten gemeinschaftlichen Theilern“ ganzer rationaler Functionen von $\R',\R'',\R''',\ldots$ die Rede gewesen. Für natürliche Rationalitäts-Bereiche ist dies durch die in \S\ 4 nachgewiesene Möglichkeit der Zerlegung ganzer ganzzahliger Functionen von Variabeln in irreductible Factoren völlig gerechtfertigt; für die Gattungs-Bereiche aber bedarf es des Hinweises auf die erst im zweiten Theile folgende Begründung.

\Unit{de9}

\begin{center}
{\large\bfseries \S\ 9.}\par
{\bfseries Die Beziehungen zwischen Discriminanten verschiedener Gattungen,\\
von denen die eine unter der anderen enthalten ist.}
\end{center}

Repräsentirt die ganze algebraische Grösse $x$ eine Gattung $n^{\mathrm{ter}}$ Ordnung und die ganze algebraische Grösse $y$ eine Gattung $mn^{\mathrm{ter}}$ Ordnung, unter welcher die erstere enthalten ist, so theilen sich die $mn$ conjugirten
\Folio{26}%
Grössen $y$ in $n$ Gruppen von je $m$ Grössen. Jede von diesen $n$ Gruppen besteht aus denjenigen $m$ Grössen $y$, welche bei Adjunction einer bestimmten der $n$ conjugirten Grössen $x$ mit einander conjugirt bleiben. Die Gleichung $mn^{\mathrm{ten}}$ Grades, welcher $y$ genügt, zerfällt nämlich in $n$ Gleichungen $m^{\mathrm{ten}}$ Grades, welche gewissermassen mit einander conjugirt sind; denn es ist, wenn die zu $x_k$ gehörige Gruppe von Grössen $y$ mit $y_{1k},y_{2k},\ldots y_{mk}$ bezeichnet wird,
\[
(y-y_{1k})(y-y_{2k})\cdots(y-y_{mk})=G(y,x_k),
\]
wo $G(y,x)$ eine ganze Function von $y$ und $x$ bedeutet, deren Coefficienten dem Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ angehören, und die Gleichung
\[
\prod_k G(y,x_k)=0 \qquad (k=1,2,\ldots n)
\]
ist also diejenige Gleichung $mn^{\mathrm{ten}}$ Grades, durch welche die algebraische Grösse $y$ definirt wird. Bildet man nun für irgend eine Reihe ganzer algebraischer Grössen $y',y'',y''',\ldots y^{(r)}$ der durch $y$ bezeichneten Gattung die $mn$ Reihen conjugirter Grössen
\[
y'_{ik},\quad y''_{ik},\quad y'''_{ik},\quad \ldots\quad y^{(r)}_{ik}\qquad(i=1,2,\ldots m;\ k=1,2,\ldots n)
\]
und ersetzt alsdann in diesem Grössensystem jede der $n$ Reihen
\[
y'_{1k},\quad y''_{1k},\quad y'''_{1k},\quad \ldots\quad y^{(r)}_{1k}\qquad(k=1,2,\ldots n)
\]
durch die Reihe von Summen
\[
\sum_{i=1}^{i=m}y'_{ik},\quad \sum_{i=1}^{i=m}y''_{ik},\quad \sum_{i=1}^{i=m}y'''_{ik},\quad \ldots\quad \sum_{i=1}^{i=m}y^{(r)}_{ik}\qquad(k=1,2,\ldots n),
\]
welche sämmtlich Grössen der Gattung $x_k$ sind, so entsteht ein System von $mn$ Reihen von je $r$ Elementen, unter denen $n$ Reihen beziehungsweise den $n$ conjugirten Gattungen $x_1,x_2,\ldots x_n$ angehören. Hieraus geht hervor, dass die Discriminante von je $mn$ ganzen algebraischen Grössen der Gattung $y$ sich als lineare homogene Function von Discriminanten der Gattung $x$ \emph{so} darstellen lässt, dass die Coefficienten ganze algebraische Grössen sind. Jede der „Invarianten“ der Gattung $x$ ist also gewissermassen in den „Invarianten“ der Gattung $y$ enthalten, und namentlich ist \emph{die Discriminante der Gattung $x$ ein Theiler der Discriminante der Gattung $y$, unter welcher jene enthalten ist}. Da ferner jede Discriminante von je $n$\Sic{k26a} Grössen der Gattung $y$ durch die Discriminante der Gattung theilbar ist, so folgt, \emph{dass die Discriminante einer Gattung algebraischer Grössen $x$ Divisor der Discriminante
\Folio{27}%
einer jeden (auch reductibeln) Gleichung ist, welche die Eigenschaft hat, dass sich durch eine ihrer Wurzeln die Grössen jener Gattung $x$ rational ausdrücken lassen}.

\Unit{de10}

\begin{center}
{\large\bfseries \S\ 10.}\par
{\bfseries Die Systeme von Gleichungen; ihre Discriminanten und ihre verschiedenen Resolventen.}
\end{center}

Der oben entwickelte Begriff der Discriminante der Gattung findet vielfache Anwendung in der Theorie der Elimination, und eine der wichtigsten dieser Anwendungen soll hier kurz erwähnt werden. --- Bedeuten $F_1,F_2,\ldots F_n$ ganze homogene Functionen der $n+1$ Variabeln $x^0,x',x'',\ldots x^{(n)}$, welche vollständige Ausdrücke der Dimensionen $r_1,r_2,\ldots r_n$ sind, so werden durch das Gleichungssystem
\[
F_1=0,\quad F_2=0,\quad \ldots\quad F_n=0
\]
die Verhältnisse der $n+1$ Grössen $x$ als algebraische Functionen der Coefficienten von $F_1,F_2,\ldots F_n$ definirt. Alle diese algebraischen Functionen gehören einer bestimmten Gattung an, und die Discriminante dieser Gattung ist eine ganze ganzzahlige Function jener Coefficienten, welche auch in folgender Weise, unabhängig von den obigen allgemeinen Entwickelungen, erklärt werden kann. Bedeutet $F_0$ eine ganz beliebige (z. B. eine lineare) homogene Function der $n+1$ Grössen $x$ mit unbestimmten Coefficienten, so hat die Eliminations-Resultante der $n+1$ homogenen Gleichungen
\[
F_1=0,\quad F_2=0,\quad \ldots\quad F_n=0,\quad |F_{gh}|=0\qquad(g,h=0,1,\ldots n)
\]
einen von den Coefficienten der Function $F_0$ unabhängigen Factor, welcher füglich als die Discriminante des Functionen-Systems $(F_1,F_2,\ldots F_n)$ oder des Gleichungssystems
\[
F_1=0,\quad F_2=0,\quad \ldots\quad F_n=0
\]
zu bezeichnen ist und mit jener Discriminante der Gattung genau übereinstimmt. Nur für das Vorzeichen derselben bedürfte es noch einer besonderen Bestimmung.

Die Discriminante des Functionen-Systems $(F_1,F_2,\ldots F_n)$ ist irreductibel, wie ich in einer anderen Abhandlung beweisen werde. Das Verschwinden derselben enthält die nothwendige und hinreichende Bedingung dafür, dass zwei Gleichungen $F=0$ genügende Werthsysteme mit einander identisch werden.

Die Behandlung ganz allgemeiner Gleichungssysteme, welche hier einen zu grossen Raum einnehmen würde, behalte ich einem besonderen
\Folio{28}%
Aufsatze vor; doch muss hier eine Andeutung der Methode und eine Angabe der Hauptresultate ihren Platz finden, weil ich mich in den folgenden Paragraphen darauf zu beziehen haben werde. Ein System von beliebig vielen algebraischen Gleichungen für $z^0,z',z'',\ldots z^{(n-1)}$, in welchen die Coefficienten dem Rationalitäts-Bereich $(\R',\R'',\R''',\ldots)$ angehören, definirt algebraische Beziehungen zwischen den Grössen $z$ und $\R$, deren Erkenntniss und Darlegung den Zielpunkt der Theorie der Elimination bildet. Die $m$ Functionen $G_1,G_2,\ldots G_m$, welche, gleich Null gesetzt, die Gleichungen bilden, sind als ganze rationale Functionen der $n$ Grössen $z$ vorauszusetzen, deren Coefficienten aber nur als rationale (ganze oder gebrochene) Functionen der Grössen $\R$ mit ganzzahligen Coefficienten. Für die Anzahl der Functionen, welche mit $m$ bezeichnet ist, soll keinerlei Beschränkung angenommen werden; sie kann, wie im obigen speciellen --- dem sogenannten allgemeinen --- Falle, gleich $n$, d. h. gleich der Anzahl der zu bestimmenden Grössen $z$, aber auch grösser oder kleiner als diese Zahl $n$ sein. Werden die Grössen $z$ als unbeschränkt veränderlich aufgefasst, so constituiren die Gleichungen $G=0$ eine gewisse Beschränkung dieser Variabilität, deren nähere Charakterisirung als die Aufgabe der Elimination bezeichnet werden kann. Dabei ist aber die Unbestimmtheit der etwaigen unbestimmten Grössen $\R',\R'',\R''',\ldots$ oder, falls diese als Variable aufgefasst werden, die uneingeschränkte Variabilität derselben festzuhalten, d. h. es ist nur diejenige Beschränkung der Variabilität der Grössen $z$ zu charakterisiren, welche keinerlei Beschränkung der Variabilität der Grössen $\R$ erfordert. Die hier präcisirte Unterscheidung zwischen den Variabeln $z$ und denen, die unter den Grössen $\R$ vorkommen, ist von der grössten Wichtigkeit; sie involvirt keinerlei Beschränkung der Allgemeinheit, sondern sie scheidet nur die verschiedenen Aufgaben, welche bei der Elimination gestellt werden können, nach ihrem begrifflichen Inhalt. (Vgl. die Unterscheidung zwischen den Unbestimmten $u$ und den Variabeln $\R$ in den Conclusionen des \S\ 22.)

Um die Functionen $G$ von Zufälligkeiten zu befreien, ist auf die Grössen $z$ eine allgemeine lineare Transformation anzuwenden, deren Specialisation vorbehalten bleibt. Werden die $n$ transformirten Variabeln mit $x',x'',\ldots x^{(n)}$ bezeichnet, so ist nunmehr an Stelle von $x^{(n)}$ eine lineare Function
\[
u_1x'+u_2x''+\cdots+u_nx^{(n)}
\]
mit unbestimmten Coefficienten $u$ einzuführen, die mit $x$ bezeichnet werden
\Folio{29}%
möge. Hiernach treten an Stelle der $m$ Gleichungen $G=0$ ebensoviel Gleichungen
\[
H_1=0,\quad H_2=0,\quad \ldots\quad H_m=0,
\]
in welchen $H_1,H_2,\ldots H_m$ ganze Functionen von $x,x',x'',\ldots x^{(n-1)}$ und deren Coefficienten rationale Functionen der Grössen $u$ und $\R$ sind. Diese können überdies als \emph{ganz} in Beziehung auf $u_1,\ldots u_n$ vorausgesetzt werden, da, um diese Voraussetzung zu erfüllen, nur mit einer Potenz von $u_n$ multiplicirt zu werden braucht. Jede der Functionen $H$ kann ferner von etwaigen gleichen Factoren befreit gedacht werden. Endlich kann der grösste gemeinsame Theiler aller Functionen $H$ herausgehoben werden. Dieser sei
\[
F_1(x,x',x'',\ldots x^{(n-1)}),
\]
und der Quotient der Division von $H_\alpha$ durch $F_1$ sei $K_\alpha$; alsdann ist das System der Gleichungen $H=0$, abgesehen von dem Inhalte der Gleichung $F_1=0$, äquivalent dem Systeme der Gleichungen $K=0$. Bildet man nun zwei lineare Verbindungen der letzteren $m$ Gleichungen
\[
U_1K_1+U_2K_2+\cdots+U_mK_m=0,
\qquad
V_1K_1+V_2K_2+\cdots+V_mK_m=0,
\]
entwickelt die aus der Elimination von $x^{(n-1)}$ hervorgehende Resultante nach Producten von Potenzen der unbestimmten Grössen $U,V$, und setzt alle einzelnen Coefficienten gleich Null, so gelangt man zu einem Gleichungssystem für die $n-1$ Grössen $x,x',x'',\ldots x^{(n-2)}$, welches zum neuen Ausgangspunkt genommen werden kann. Es wird demgemäss der grösste gemeinsame Theiler aller jener Coefficienten der Resultante, nachdem derselbe von etwaigen gleichen Factoren befreit ist, mit $F_2(x,x',x'',\ldots x^{(n-2)})$ zu bezeichnen sein, und allmählich bei wiederholter Anwendung des angegebenen Verfahrens eine Reihe von Functionen
\[
F_1(x,x',x'',\ldots x^{(n-1)}),\quad
F_2(x,x',x'',\ldots x^{(n-2)}),\quad \ldots\quad F_n(x)
\]
sich ergeben, welche, gleich Null gesetzt, ein dem ursprünglichen System $G=0$ äquivalentes Gleichungssystem bilden. Die Productgleichung
\[
F_1\cdot F_2\cdots F_n=0
\]
ist die Gesammtresolvente des Gleichungssystems $G=0$; jede Theilresolvente $F_k=0$ repräsentirt eine durch die Gleichungen $G=0$ aus der gesammten $n$-fachen Mannigfaltigkeit $(z)$ ausgeschiedene $(n-k)$-fache Mannigfaltigkeit, also ein $(n-k)$-fach ausgedehntes Gebilde, und es kann daher im Allgemeinen durch irgend ein Gleichungssystem $G=0$ eine Anzahl von Gebilden jeglicher Ausdehnung, Punkten, Linien u. s. w., d. h. eine Anzahl nullfacher, einfacher, zweifacher, $\ldots$ $(n-1)$-facher Mannigfaltigkeiten $(z)$ \emph{simultan} definirt werden.

\Folio{30}%
Die Functionen $F_k$ sind sämmtlich, als Functionen von $u_1,u_2,\ldots u_n$, in lineare Factoren zerlegbar. Jeder Linearfactor von $F_k$ ergiebt, gleich Null gesetzt, die letzten $k$ Grössen $x$, nämlich $x^{(n-k+1)},x^{(n-k+2)},\ldots x^{(n)}$ als algebraische Functionen der ersten $n-k$ Grössen $x',x'',\ldots x^{(n-k)}$; denn ein solcher Linearfactor hat die Form
\[
x-u_1\varphi'-u_2\varphi''-\cdots-u_n\varphi^{(n)},
\]
wo $\varphi',\varphi'',\ldots\varphi^{(n)}$ algebraische Functionen von $x',x'',\ldots x^{(n-k)}$ bedeuten, und es sind dabei die ersten $n-k$ Grössen $\varphi$ beziehungsweise mit den ersten $n-k$ Grössen $x$ selbst identisch, so dass bei Einsetzung des Werthes von $x$ nur ein Aggregat
\[
u_{n-k+1}(x^{(n-k+1)}-\varphi^{(n-k+1)})+\cdots+u_n(x^{(n)}-\varphi^{(n)})
\]
verbleibt, welches, gleich Null gesetzt, wegen der Unbestimmtheit der Grössen $u$ den Complex der $k$ Gleichungen
\[
x^{(n-k+1)}=\varphi^{(n-k+1)},\quad\ldots\quad x^{(n)}=\varphi^{(n)}
\]
und also eine $(n-k)$-fache Mannigfaltigkeit darstellt. Weil hiernach die Theilresolvente $F_k=0$ ein System von $k$ Gleichungen vertritt, soll die Function $F_k$ so wie die Gleichung $F_k=0$ als eine von „\emph{$k$\textsuperscript{ter} Stufe}“ bezeichnet werden.

Die einzelnen Functionen $F_k$ können, als Functionen von $x,x',\ldots x^{(n-k)}$ betrachtet, mit Berücksichtigung des Rationalitäts-Bereichs $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ in irreductible Factoren zerlegt gedacht werden. Jeder dieser irreductibeln Factoren, sowie überhaupt jeder Theiler $\Phi$ des Products $F_1F_2\ldots F_n$ stellt, gleich Null gesetzt, die Gesammtresolvente eines gewissen Gleichungssystems dar. Man erhält dasselbe, indem man in dem herausgehobenen Theiler jenes Products $\Phi$ die Grösse $x$ wieder durch ihren Werth
\[
u_0x^0+u_1x'+\cdots+u_{n-1}x^{(n-1)}
\]
ersetzt und alsdann den Grössen $u$ eine Anzahl bestimmter Werthsysteme beilegt. Man sieht dabei leicht, dass stets $n+1$ solcher Werthsysteme ausreichen\Slp{k30a}, damit die hieraus entstehenden Gleichungen
\[
\Phi_1=0,\quad\Phi_2=0,\quad\ldots\quad\Phi_{n+1}=0
\]
die Gesammtresolvente $\Phi=0$ haben, und es ergiebt sich daher das Resultat,
\begin{quote}
dass der gesammte Inhalt jedes Theilers der Resolvente eines Gleichungssystems für $n$ Grössen $z$ durch ein System von nur $n+1$ Gleichungen dargestellt, also auch jedes System von beliebig vielen Gleichungen durch ein solches von nur $n+1$ Gleichungen ersetzt werden kann.
\end{quote}

\Folio{31}%
Die „Ordnung“ eines Gleichungssystems wird durch den Grad seiner Resolvente bezeichnet. Das Gleichungssystem heisst irreductibel, wenn die Resolvente irreductibel ist. Stellt das irreductible Gleichungssystem ein $(n-k)$-fach ausgedehntes Gebilde dar, so ist es unmöglich, nur einen ebenfalls $(n-k)$-fach ausgedehnten \emph{Theil} desselben durch ein algebraisches Gleichungssystem auszudrücken. Auch für eine Resolvente $F_n=0$, welche nur einzelne Punkte der $n$-fachen Mannigfaltigkeit $(z)$ darstellt, behält der Begriff der Irreductibilität mit Rücksicht auf den angenommenen Rationalitäts-Bereich seine Bedeutung. Nur von den Potenzen irreductibler Resolventen ist bei der vorstehenden Betrachtung gänzlich abgesehen, da ja schon bei der Methode der Bildung die Befreiung von gleichen Factoren Bedingung war.

Derjenige Theil der Resolvente eines beliebigen Gleichungssystems, welcher eine $(n-k)$-fache Mannigfaltigkeit $(z)$ repräsentirt, drückt eine zwischen $n-k+1$ Grössen $x$ bestehende Beziehung
\[
F_k(x,x',x'',\ldots x^{(n-k)})=0
\]
aus, während die $n$ Variabeln $z$ durch diese $n-k+1$ Grössen $x$ und durch die Grössen $u$ und $\mathfrak{R}$ rational darstellbar sind. Auch können den unbestimmten Grössen $u$ solche \emph{speciellen} Werthe beigelegt werden, dass diese Art der Darstellbarkeit erhalten bleibt. Bezeichnet man die Function $F_k$ für derartige specielle Werthe der Grössen $u$ mit $\Phi$, so repräsentirt die Gleichung $\Phi=0$ eine aus der $(n-k+1)$-fachen Mannigfaltigkeit $x,x',x'',\ldots x^{(n-k)}$ ausgesonderte $(n-k)$-fache Mannigfaltigkeit, auf welche jene aus der $n$-fachen Mannigfaltigkeit $(z)$ ausgesonderte $(n-k)$-fache Mannigfaltigkeit eindeutig bezogen ist. Es lässt sich daher jedes $m$-fach ausgedehnte Gebilde einer beliebig grossen Mannigfaltigkeit auf ein solches eindeutig beziehen, das aus einer nur $(m+1)$-fachen Mannigfaltigkeit entnommen ist.

Es ist schliesslich als ein Hauptresultat der allgemeinen Eliminationstheorie hervorzuheben, dass der in \S~2 an die Betrachtung einer einzigen Gleichung geknüpfte Begriff der algebraischen Grösse keinerlei Erweiterung bedarf, wenn Systeme von Gleichungen mit in den Kreis der Betrachtung gezogen werden. Sind nämlich eine Anzahl Grössen zusammen durch eine beliebige Anzahl von algebraischen Gleichungen definirt, deren Coefficienten dem Rationalitäts-Bereich $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ angehören, so ist, wie aus der Theorie der Elimination hervorgeht, jede einzelne der so definirten Grössen eine algebraische Function von $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$ auch in dem \emph{engeren} in \S~2 angegebenen Sinne des Wortes.

\Unit{de11}
\Folio{32}%

\begin{center}
{\large\bfseries \S~11.}\par
{\bfseries Die besonderen Gleichungssysteme, durch welche conjugirte algebraische Grössen definirt werden. Das \emph{Galois}sche algebraische Princip.}
\end{center}

Die allgemeine Theorie der Elimination, wie sie im vorhergehenden Paragraphen skizzirt worden ist, zeigt die eigentliche Quelle des neuen Lichts, welches gerade vor einem halben Jahrhundert durch \emph{Galois} in die Theorie der algebraischen Gleichungen gebracht worden ist.

Es seien $c_1,c_2,\ldots c_n$ Grössen des Rationalitäts-Bereichs $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ und
\[
(A)\qquad x^n-c_1x^{n-1}+c_2x^{n-2}-\cdots\pm c_n=0
\]
eine irreductible Gleichung mit den Wurzeln $\xi_1,\xi_2,\ldots\xi_n$, welche also conjugirte algebraische Functionen der Grössen $\mathfrak{R}$ sind. Es seien ferner
\[
\mathfrak{f}_1(x_1,x_2,\ldots x_n),\quad\mathfrak{f}_2(x_1,x_2,\ldots x_n),\quad\ldots\quad\mathfrak{f}_n(x_1,x_2,\ldots x_n)
\]
die $n$ durch die identische Gleichung
\[
(x-x_1)(x-x_2)\ldots(x-x_n)=x^n-\mathfrak{f}_1x^{n-1}+\mathfrak{f}_2x^{n-2}-\cdots\pm\mathfrak{f}_n
\]
definirten „elementaren symmetrischen“ Functionen von $x_1,x_2,\ldots x_n$. Alsdann kann man die $n$ Grössen $\xi$, ebenso wie durch die \emph{eine} Gleichung $(A)$, auch durch das System von $n$ Gleichungen
\[
(B)\qquad \mathfrak{f}_k(\xi_1,\xi_2,\ldots\xi_n)=c_k\qquad (k=1,2,\ldots n)
\]
bestimmt ansehen, und es ist diese höhere Auffassung der in einer algebraischen Gleichung enthaltenen Bestimmungen, welche --- wenn auch nicht geradezu ausgesprochen --- der \emph{Galois}schen Behandlung der algebraischen Gleichungen zu Grunde liegt. Um dies zu erkennen, braucht man nur das besondere, $n$ \emph{conjugirte} algebraische Grössen definirende Gleichungssystem
\[
(C)\qquad \mathfrak{f}_k(x_1,x_2,\ldots x_n)=c_k\qquad(k=1,2,\ldots n)
\]
nach der allgemeinen im vorhergehenden Paragraphen entwickelten Methode zu behandeln.

Das Gleichungssystem
\[
(C)\qquad \mathfrak{f}_k(x_1,x_2,\ldots x_n)=c_k\qquad(k=1,2,\ldots n)
\]
kann nur eine Resolvente $n$\textsuperscript{ter} Stufe haben, da ja aus diesem Gleichungssystem auch das folgende hervorgeht
\[
(\overline{A})\qquad x_k^n-c_1x_k^{n-1}+c_2x_k^{n-2}-\cdots\pm c_n=0\qquad(k=1,2,\ldots n).
\]
Hierbei ist jedoch hervorzuheben, dass die beiden Gleichungssysteme $(C)$ und $(\overline{A})$
\Folio{33}%
keineswegs äquivalent sind; sondern das letztere, welches von der Ordnung $n^n$ ist, enthält das erstere, welches nur von der Ordnung $n!$ ist.

Bedeutet nun $F(x)=0$ die Resolvente des Gleichungssystems $(C)$ und ist
\[
x=u_1x_1+u_2x_2+\cdots+u_nx_n,
\]
so sind die Coefficienten von $F(x)$ ganze Functionen der Unbestimmten $u_1,u_2,\ldots u_n$ und rationale Functionen der Grössen $\mathfrak{R}$. Da die Gleichungen $(C)$ nur durch Werthsysteme
\[
x_1=\xi_{r_1},\quad x_2=\xi_{r_2},\quad\ldots\quad x_n=\xi_{r_n}
\]
erfüllt werden können, wo $r_1,r_2,\ldots r_n$ gewisse Permutationen der Zahlen $1,2,\ldots n$ bedeuten, so muss $F(x)$ gleich dem über alle diese Permutationen erstreckten Producte
\[
\Pi(x-u_1\xi_{r_1}-u_2\xi_{r_2}-\cdots-u_n\xi_{r_n})
\]
sein. Aber nicht bloss das Gleichungssystem $(C)$ selbst, sondern auch jedes andere, welches durch Hinzufügung irgend welcher Gleichungen entsteht und mit $(\overline{C})$ bezeichnet werden möge, kann nur eine eben solche Resolvente
\[
\Pi(x-u_1\xi_{r_1}-u_2\xi_{r_2}-\cdots-u_n\xi_{r_n})=0
\]
haben. Also, welche Gleichungen auch für $x_1,x_2,\ldots x_n$ bestehen mögen, stets muss, sobald nur $n$ Gleichungen $(C)$ daraus abzuleiten sind, die Resolvente von der angegebenen Art sein. Bezeichnet man nunmehr mit
\[
G(x,\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)=0
\]
die \emph{Galois}sche Gleichung, deren $n!$ Wurzeln durch
\[
x=u_1x_{i_1}+u_2x_{i_2}+\cdots+u_nx_{i_n}
\]
für sämmtliche $n!$ Permutationen $i_1,i_2,\ldots i_n$ repräsentirt werden, so sind die Coefficienten der mit $G$ bezeichneten Function von $x,\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ ganze ganzzahlige Functionen von $u_1,u_2,\ldots u_n$. Irgend einer der irreductibeln Factoren von $G(x,c_1,c_2,\ldots c_n)$ muss daher, gleich Null gesetzt, die Resolvente des Gleichungssystems $(C)$\Sic{k33a} repräsentiren. Ein solcher Factor ist also eine ganze Function von $x$ und den Unbestimmten $u_1,u_2,\ldots u_n$ mit Coefficienten des Rationalitäts-Bereichs $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ und möge mit
\[
g(x,u_1,u_2,\ldots u_n)
\]
bezeichnet werden. Dann ist gemäss den oben eingeführten Bezeichnungen
\[
g(x,u_1,u_2,\ldots u_n)=\Pi(x-u_1\xi_{r_1}-u_2\xi_{r_2}-\cdots-u_n\xi_{r_n}),
\]
oder wenn die Linearfactoren des Products --- statt nach $u_1,u_2,\ldots u_n$ ---
\Folio{34}%
nach $\xi_1,\xi_2,\ldots\xi_n$ geordnet werden,
\[
g(x,u_1,u_2,\ldots u_n)=\Pi(x-u_{r_1}\xi_1-u_{r_2}\xi_2-\cdots-u_{r_n}\xi_n).
\]
Es ist daher
\begin{quote}
$g(x,u_1,u_2,\ldots u_n)$, als Function der Unbestimmten $u_1,u_2,\ldots u_n$ betrachtet, eine solche, die bei gewissen durch $r_1,r_2,\ldots r_n$ bezeichneten Permutationen ungeändert bleibt,
\end{quote}
\noindent und man gelangt somit, von irgend einer \emph{speciellen} Gleichung $(A)$ ausgehend, zu allgemeinen Functionen von $n$ unbestimmten Grössen, welche die Eigenschaft haben, bei gewissen Permutationen derselben ihren Werth unverändert beizubehalten. Hierin liegt die grosse Bedeutung des \emph{Galois}schen algebraischen Princips, anstatt einer einzigen Gleichung das die conjugirten Wurzeln gleichzeitig definirende \emph{Gleichungssystem} der Untersuchung zu Grunde zu legen. \emph{Galois} selbst hat es klar erkannt, dass seine neue Auffassung der algebraischen Gleichungen es möglich macht, von jeder einzelnen Gleichung mit ganz speciellen Coefficienten, z.~B. von jeder Zahlengleichung, die für die algebraische Theorie einzig wesentlichen Eigenschaften\footnote{Die Bedingungen, unter denen die nach dem \emph{Galois}schen Princip sich ergebenden Eigenschaften der algebraischen Gleichungen, welche ich als „Affecte“ bezeichne, in der That die einzigen sind, werde ich in einem folgenden Aufsatze vollständig entwickeln.} zu abstrahiren, und er hat diese zur wahren Erkenntniss führende Methode dadurch vollständig dargelegt, dass er gezeigt hat, wie jeder speciellen Gleichung eine von der Werth-Bedeutung der Coefficienten oder Wurzeln unabhängige Eigenschaft in der von ihm so genannten „Gruppe der Substitutionen“ zukommt. Nur scheint mir, dass der \emph{Galois}schen Theorie noch eine weitere \emph{formale} Ausbildung durch die leichte hier eingeführte Modification zu geben ist, bei welcher an Stelle der abstracten Substitutionen und deren Gruppen die concreten bei einer Gruppe von Permutationen unveränderlichen Functionen behandelt werden.

\Unit{de12}

\begin{center}
{\large\bfseries \S~12.}\par
{\bfseries Die Gattungen rationaler Functionen mehrerer unbestimmten Grössen.}
\end{center}

Nachdem gezeigt worden ist, wie das \emph{Galois}sche Princip für jede specielle algebraische Gleichung eine für dieselbe charakteristische ganze Function von $n$ Unbestimmten $u$ ergiebt, können diese Functionen selbst
\Folio{35}%
zum Ausgangspunkt der Entwickelung genommen werden. Setzt man $x_1,x_2,\ldots x_n$ an Stelle der Unbestimmten $u_1,u_2,\ldots u_n$, so sind also ganze Functionen der $n$ unbestimmten Grössen $x$ in Beziehung auf die Veränderungen zu untersuchen, welche sie erfahren, wenn die Grössen $x$ darin auf alle möglichen Weisen permutirt werden. Diese Untersuchung ordnet sich aber naturgemäss in die arithmetische Theorie der algebraischen Grössen ein, sobald man die ganzen Functionen von $x_1,x_2,\ldots x_n$ als algebraische Functionen der $n$ elementaren symmetrischen Functionen $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ auffasst, und hiermit wird also die Stelle bezeichnet, an welcher die \emph{Galois}schen Resultate sich in die allgemeine Theorie einfügen.

Werden die $n$ Functionen $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ an Stelle von $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$ genommen, so dass $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)$ den Rationalitäts-Bereich bezeichnet, so ist jede rationale Function von $x_1,x_2,\ldots x_n$ eine aus dem Bereich hervorgehende algebraische Function und gehört als solche einer bestimmten Gattung an, welche nun einfach als „\emph{Gattung von Functionen von $x_1,x_2,\ldots x_n$}“ bezeichnet werden soll\footnote{Vgl.~meinen mehrerwähnten Aufsatz im Monatsbericht vom März 1879, aus welchem hier auch einige Stellen wörtlich aufgenommen sind.}. Der Begriff „conjugirt“, sowie der Begriff der Ordnung soll auf diese Gattungen von Functionen übertragen werden, und auch der Begriff der „Art“ kann bei den \emph{ganzen} Functionen von $x_1,x_2,\ldots x_n$ Anwendung finden.

Jede der einzelnen Grössen $x$ repräsentirt eine Gattung $n$\textsuperscript{ter} Ordnung; durch eine lineare Function
\[
u_1x_1+u_2x_2+\cdots+u_nx_n
\]
mit unbestimmten Coefficienten $u$ wird die „\emph{Galois}sche Gattung“ repräsentirt, welche von der Ordnung $n!$ ist und alle andern Gattungen unter sich enthält. Die Ordnungen der einzelnen Gattungen sind hiernach Theiler von $n!$, und wenn eine Gattung mit $\mathfrak{g}$, deren Ordnung mit $\varrho$ und der Quotient $\frac{n!}{\varrho}$ mit $r$ bezeichnet wird, so ist $r$ die Anzahl der „\emph{Permutationen der Gattung $\mathfrak{g}$}“, d.~h. die Anzahl \emph{derjenigen Permutationen von $x_1,x_2,\ldots x_n$}, bei denen eine Function der Gattung $\mathfrak{g}$ ungeändert bleibt. Ist die Gattung $\mathfrak{g}$ unter der Gattung $\mathfrak{g}'$ enthalten, so ist $\varrho$ ein Theiler von $\varrho'$ und also $r'$, d.~h. die Anzahl der Permutationen von $\mathfrak{g}'$, ein Theiler der mit $r$ bezeichneten Anzahl der Permutationen von $\mathfrak{g}$, und es sind offenbar die ersteren Permutationen selbst unter den letzteren enthalten.

\Folio{36}%
Die Gattungen scheiden sich in „\emph{eigentliche}“ Gattungen von Functionen von $n$ Grössen und in „\emph{uneigentliche}“, je nachdem unter deren Adjunction die Gleichung $x^n-\mathfrak{f}_1x^{n-1}+\mathfrak{f}_2x^{n-2}-\cdots\pm\mathfrak{f}_n=0$ irreductibel bleibt oder reductibel wird. Die uneigentlichen Gattungen lassen sich also auf Gattungen von Functionen von weniger als $n$ Grössen zurückführen.

Werden die einer \emph{eigentlichen} Gattung $\mathfrak{g}$ angehörigen Functionen den symmetrischen adjungirt, und wird demgemäss an Stelle des Rationalitäts-Bereichs $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)$ der erweiterte Bereich $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n,\mathfrak{g})$ festgesetzt, so ändert sich damit der algebraische Charakter der durch die Gleichung
\[
x^n-\mathfrak{f}_1x^{n-1}+\mathfrak{f}_2x^{n-2}-\cdots\pm\mathfrak{f}_n=0
\]
definirten algebraischen Function, und sie tritt damit in eine besondere „Classe“ von algebraischen Grössen ein. Die auf diese Weise definirten Classen algebraischer Functionen umfassen die einzelnen Gattungen. Ueberträgt man die Begriffe der Gattung und Classe von den algebraischen Functionen auf die Gleichungen, denen sie genügen, so gehören bei Festsetzung eines bestimmten Rationalitäts-Bereichs $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ alle diejenigen irreductibeln Gleichungen $\Phi(x)=0$ in eine und dieselbe Gattung, welche durch rationale Substitution von $x$ aus einander entstehen, und alle diejenigen in dieselbe Classe, bei welchen die einer bestimmten Gattung $\mathfrak{g}$ angehörigen Functionen der Wurzeln zugleich dem festgesetzten Rationalitäts-Bereich $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ angehören. Die Classe der algebraischen Grössen und Gleichungen wird daher ebenso wie die Gattung und Ordnung durch den angenommenen Rationalitäts-Bereich bedingt. Ist aber dieser Bereich festgesetzt, so wird die Classe durch eine \emph{wesentliche}, bei allen rationalen Transformationen von $x$ bleibende, besondere Eigenschaft der Gleichung charakterisirt, welche ich desshalb nach einer von \emph{Jacobi}, wenn auch in anderem Sinne, gebrauchten Ausdrucksweise als den „\emph{Affect}“ der Gleichung zum Unterschiede von anderen Eigenschaften derselben bezeichne. Eine irreductible Gleichung
\[
(A)\qquad x^n-c_1x^{n-1}+c_2x^{n-2}-\cdots\pm c_n=0,
\]
deren Coefficienten $c$ dem Rationalitäts-Bereich $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ angehören, hat also einen besonderen Affect, wenn eine bestimmte Gattung von Functionen ihrer Wurzeln, welche die „Affect-Gattung“ heissen soll, ebenfalls dem festgesetzten Rationalitäts-Bereich angehört. Die Gruppe der Permutationen der Affect-Gattung ist die \emph{Galois}sche „Gruppe der Gleichung“. Wird
\Folio{37}%
die Affect-Gattung durch $\mathfrak{g}(x_1,x_2,\ldots x_n)$ repräsentirt, so ist es das System der $n+1$ Gleichungen
\[
(\overline{B})\qquad \mathfrak{g}(\xi_1,\xi_2,\ldots\xi_n)=c_0,\quad\mathfrak{f}_k(\xi_1,\xi_2,\ldots\xi_n)=c_k\qquad(k=1,2,\ldots n),
\]
welches nach dem \emph{Galois}schen Princip an die Stelle der einen Gleichung $(A)$ tritt, und wenn $x_1,x_2,\ldots x_n$ als die Unbekannten eines Gleichungssystems aufgefasst werden, so ist das System der $n$\Sic{k37a} Gleichungen
\[
(\overline{C})\qquad \mathfrak{g}(x_1,x_2,\ldots x_n)=c_0,\quad\mathfrak{f}_k(x_1,x_2,\ldots x_n)=c_k\qquad(k=1,2,\ldots n)
\]
so beschaffen, dass es nur durch die $r$ Werthsysteme
\[
x_1=\xi_{r_1},\quad x_2=\xi_{r_2},\quad\ldots\quad x_n=\xi_{r_n}
\]
befriedigt wird, welche durch die $r$ Permutationen $(r_1,r_2,\ldots r_n)$ der Gattung $\mathfrak{g}$ charakterisirt sind. Es ist also von der Ordnung $r$ und bildet den irreductibeln Theil des oben mit $(C)$ bezeichneten Gleichungssystems
\[
\mathfrak{f}_k(x_1,x_2,\ldots x_n)=c_k\qquad(k=1,2,\ldots n),
\]
welches von der Ordnung $n!$ ist. Die Zahl $r$ soll auch die Ordnung des Affects und der durch denselben bestimmten Classe genannt werden. Alsdann
\begin{quote}
gehört also --- immer bei festgesetztem Rationalitäts-Bereich --- eine algebraische Grösse $n$\textsuperscript{ter} Ordnung und die Gleichung, durch welche sie definirt wird, in eine bestimmte Classe der Ordnung $r$, wenn das Gleichungssystem, durch welches die $n$ conjugirten algebraischen Grössen zugleich definirt werden, von der Ordnung $r$ und durch $n+1$ Gleichungen $(\overline{C})$ darstellbar ist, von denen die erste eine Function einer besonderen für die Classe bestimmenden Gattung, jede der übrigen $n$ aber nur je eine der elementaren symmetrischen Functionen enthält.
\end{quote}
\noindent Dass, wie hier entwickelt worden ist, jeder irreductible Theil eines Gleichungssystems, welches $n$ conjugirte algebraische Grössen definirt, durch $n+1$ Gleichungen, und zwar --- mit Ausnahme des Falles, wo die Ordnung $n!$ ist --- nicht durch weniger Gleichungen dargestellt werden kann, fällt unter den allgemeinen für beliebige Gleichungssysteme geltenden Satz, welcher im vorhergehenden Paragraphen aufgestellt worden ist. Aber es bildet eine höchst bemerkenswerthe Eigenthümlichkeit dieser $n+1$ Gleichungen, dass sie auf jene, so zu sagen, „separirte Form“ $(\overline{C})$ gebracht werden können, bei welcher die einen Seiten der Gleichungen nur ganze ganzzahlige, von den gegebenen Grössen $\mathfrak{R}$ unabhängige Functionen der
\Folio{38}%
Unbekannten, die anderen Seiten lediglich rationale Functionen der Grössen $\mathfrak{R}$ enthalten.

An die eigenthümliche „separirte Form“ der Gleichungen $(\overline{C})$ lässt sich die Darlegung des principiellen Unterschiedes der \emph{Abel}schen und \emph{Galois}schen Behandlung der algebraischen Gleichungen am besten anknüpfen. \emph{Abel} bleibt nämlich bei den durch die specielle Gleichung gegebenen oder zu ermittelnden rationalen Functionen $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$ stehen, welche in dem Systeme $(\overline{C})$ die rechte Seite bilden, während \emph{Galois}, wenigstens implicite durch die Aufstellung der Gruppe, von dem speciellen Gleichungsproblem die theoretisch allein wichtigen Functionen auf der linken Seite des Systems $(\overline{C})$ abstrahirt. Freilich entgeht \emph{Galois} eben durch diese vollständige Abstraction auch eines der interessantesten Probleme, welches \emph{Abel} in der Theorie der algebraischen Gleichung findet und auch behandelt. Es ist das Problem der Aufstellung aller Gleichungen einer bestimmten Classe für einen gegebenen Rationalitäts-Bereich, und ich will dasselbe hier auch desshalb näher darlegen, weil dabei die arithmetische Natur algebraischer Fragen deutlich hervortritt.

Wenn mit $\mathfrak{g}$, wie oben, eine Function einer Gattung $\varrho$\textsuperscript{ter} Ordnung bezeichnet wird, so besteht zwischen $\mathfrak{g}$ und den elementaren symmetrischen Functionen $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ eine Gleichung
\[
\Phi(\mathfrak{g},\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)=0,
\]
in welcher $\Phi$ eine ganze ganzzahlige Function der $n+1$ Grössen $\mathfrak{g},\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ bedeutet, die in Bezug auf $\mathfrak{g}$ vom Grade $\varrho$ ist. Soll es nun für einen Rationalitäts-Bereich $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ Gleichungen einer durch die Gattung $\mathfrak{g}$ bestimmten Classe geben, so müssen $n+1$ rationale Functionen der Grössen $\mathfrak{R}$
\[
\varphi_0,\quad\varphi_1,\quad\varphi_2,\quad\ldots\quad\varphi_n
\]
existiren, für welche die Gleichung
\[
\Phi(\varphi_0,\varphi_1,\varphi_2,\ldots\varphi_n)=0
\]
erfüllt wird. Die Aufgabe, alle Gleichungen eines bestimmten Affects aufzustellen, ist hiernach durchaus arithmetischer Art, sie ist eine sogenannte Diophantische Aufgabe für den gegebenen Rationalitäts-Bereich, die freilich ebenso schwierig wie interessant zu sein scheint. Selbst für den einfachsten Fall, wo $\mathfrak{g}$ eine alternirende Function bedeutet, ist die Aufgabe für ein allgemeines $n$, so viel ich weiss, noch nicht gelöst worden. In diesem Falle
\Folio{39}%
ist der Grad von $\Phi$ in Bezug auf $\mathfrak{g}$ möglichst klein, nur gleich \emph{Zwei}; die Schwierigkeit der Aufgabe scheint aber nicht mit der Grösse des Grades zu wachsen; denn für den Fall, wo $\mathfrak{g}$ eine cyclische Function darstellt, und also jener Grad so gross als möglich ist, habe ich die Lösung schon in meiner oben citirten Mittheilung vom Juni 1853 gegeben. Damals hatte ich allerdings für allgemeine Rationalitäts-Bereiche den Fall, wo $n$ eine Potenz von \emph{Zwei} ist, noch ausschliessen müssen, ich habe aber später auch diesen Fall erledigt und dabei gefunden, dass die Aufgabe in der That für $n=8,16,32,\ldots$ einen ganz anderen Charakter hat als für die übrigen Zahlen $n$.

Da die ganzen rationalen Functionen\Sic{k39a} $x_1,x_2,\ldots x_n$ als algebraische Functionen von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ aufgefasst werden können und als solche eben jene Gattungen bilden, welche zur Definition der Functions-Gattungen gedient haben, so müssen alle zu einer Gattung gehörigen ganzen Functionen, welche also die Haupt-Art bilden, gemäss \S~6 durch eine bestimmte Anzahl von Elementen linear darstellbar sein, und es ist schon in \S~7 erwähnt, dass die ausreichende Anzahl in diesem Falle nicht grösser ist als die Ordnung der Gattung. Ich habe diesen Fundamentalsatz zuerst in meinen im Winter 1870/71 gehaltenen Universitäts-Vorlesungen vorgetragen und will hier die damals gegebene Entwickelung in Kürze mittheilen.

Das Fundamentalsystem für die \emph{Galois}sche Gattung kann durch die $n!$ Elemente
\[
x_1^{h_1}x_2^{h_2}\ldots x_{n-1}^{h_{n-1}}\qquad(h_k=0,1,\ldots n-k;\ k=1,2,\ldots n-1)
\]
dargestellt werden. Ich habe dies zuerst in meinem schon oben citirten Aufsatz „Ueber die verschiedenen \emph{Sturm}schen Reihen“ im Monatsbericht der Berliner Akademie vom Febr.~1873 nachgewiesen. Da nämlich das Product
\[
(x-x_k)(x-x_{k+1})\ldots(x-x_n)
\]
für jeden der $n$ Werthe $k=1,2,\ldots n$ eine ganze Function $(n-k+1)$\textsuperscript{ten} Grades von $x$ ist, deren Coefficienten ganze ganzzahlige Functionen von
\[
x_1,\quad x_2,\quad\ldots\quad x_{k-1};\qquad \mathfrak{f}_1,\quad\mathfrak{f}_2,\quad\ldots\quad\mathfrak{f}_n
\]
sind, so stellt dasselbe, gleich Null gesetzt, eine Gleichung für $x_k$ dar, mit deren Hülfe sich jede höhere als die $(n-k)$\textsuperscript{te} Potenz von $x_k$ durch niedrigere so ausdrücken lässt, dass die Coefficienten ganze ganzzahlige Functionen von $x_1,x_2,\ldots x_{k-1}$ und $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ werden. Indem man dies nun der Reihe nach für $k=n,n-1,n-2,\ldots$ ausführt, kann man jede ganzzahlige
\Folio{40}%
Function von $x_1,x_2,\ldots x_n$ auf eine solche reduciren, welche in Beziehung auf jedes $x_k$ nur vom Grade $n-k$ ist, und deren Coefficienten ganze ganzzahlige Functionen der elementaren symmetrischen Functionen $\mathfrak{f}$ sind. Eine solche „reducirte Form“ einer ganzen Function von $x_1,x_2,\ldots x_n$ ist offenbar völlig bestimmt\Slp{k40a} und eben nichts Anderes als die Darstellung durch das angegebene Fundamentalsystem der \emph{Galois}schen Gattung. Dabei ergiebt sich übrigens in einfachster, naturgemässer Weise die Darstellbarkeit jeder ganzen symmetrischen Function von $x_1,x_2,\ldots x_n$ als ganze ganzzahlige Function von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$.

Denkt man sich die obigen Elemente eines Fundamentalsystems der \emph{Galois}schen Gattung nach ihrer Dimension geordnet, diejenigen von gleicher Dimension aber in je eine Gruppe vereinigt, und bezeichnet man dieselben der Reihe nach mit $\gamma',\gamma'',\gamma''',\ldots$, so kann man entsprechende ganze Functionen einer gegebenen Gattung $\mathfrak{g}',\mathfrak{g}'',\mathfrak{g}''',\ldots$ daraus bilden, indem man diejenigen aus einem Element $\gamma$ durch die $r$ Permutationen der Gattung entstehenden Functionen, welche unter einander verschieden sind, zu einander addirt. Dann lässt sich offenbar jede ganze Function der Gattung $\mathfrak{g}$ als lineare ganze Function von $\mathfrak{g}',\mathfrak{g}'',\mathfrak{g}''',\ldots$ so darstellen, dass die Coefficienten ganze ganzzahlige Functionen von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ sind; die $n!$ Elemente bilden also im vollen Sinne des Wortes ein Fundamentalsystem der Gattung $\mathfrak{g}$. Es soll aber nunmehr nachgewiesen werden, dass sich alle diese $n!$ Elemente durch nur $\varrho$ derselben linear darstellen lassen, wenn man als Coefficienten ganze Functionen von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ mit bloss rationalen, d.~h. auch mit gebrochenen Zahlcoefficienten zulässt, dass also für ein Fundamentalsystem in diesem nicht ganz vollen Sinne des Wortes eine die Ordnungszahl $\varrho$ nicht übersteigende Anzahl von Elementen genügt (vgl. den Anfang des \S~7).

Bei jeder Darstellung einer Function $\mathfrak{g}$ durch die Functionen $\gamma$
\[
(\Gamma)\qquad \mathfrak{g}^{(k)}=\varphi'_k\gamma'+\varphi''_k\gamma''+\varphi'''_k\gamma'''+\cdots,
\]
wobei $\varphi'_k,\varphi''_k,\varphi'''_k,\ldots$ ganze ganzzahlige Functionen von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ bedeuten, können nur Functionen $\gamma$ von der durch $\mathfrak{g}$ selbst repräsentirten oder von voranstehenden Gruppen vorkommen. Addirt man alle diejenigen Gleichungen $(\Gamma)$, welche bei den $r$ Permutationen der Gattung daraus entstehen, zu einander, so resultirt eine Gleichung
\[
(G)\qquad r\mathfrak{g}^{(k)}=m'\varphi'_k\mathfrak{g}'+m''\varphi''_k\mathfrak{g}''+m'''\varphi'''_k\mathfrak{g}'''+\cdots,
\]
in welcher $m',m'',m''',\ldots$ ganze Zahlen und zwar Theiler von $r$ bedeuten,
\Folio{41}%
da $\Sigma\gamma$, wenn in Beziehung auf alle $r$ Permutationen summirt wird, die entsprechende Function $\mathfrak{g}$ mehrmals ergiebt. Die Gleichung $(G)$ zeigt, dass alle diejenigen Functionen $\mathfrak{g}^{(k)}$, bei deren Darstellung $(\Gamma)$ durch die Elemente $\gamma$ nur solche von voranstehenden Gruppen vorkommen, sich zugleich auf lineare Functionen von \emph{Gattungs-Elementen} $\mathfrak{g}$ der voranstehenden Gruppen reduciren. Die Coefficienten dieser linearen Functionen sind ganze Functionen von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ mit rationalen Zahlcoefficienten. Alle auf die angegebene Weise reducirbaren Elemente $\mathfrak{g}$ können also weggelassen werden, und es bleiben dann nur solche Functionen $\mathfrak{g}^{(k)}$ übrig, welche bei der Darstellung $(\Gamma)$ auch Elemente $\gamma$ von derselben Gruppe wie die dargestellte Function $\mathfrak{g}$ und zwar diese mit ganzzahligen Coefficienten enthalten. Bezeichnet man diese linearen Aggregate von Elementen $\gamma$ der höchsten Dimension, welche nur ganzzahlige Coefficienten haben, mit $\Gamma^{(k)}$, so ist $\mathfrak{g}^{(k)}-\Gamma^{(k)}$ eine Function, welche bei ihrer Darstellung durch die Elemente $\gamma$ nur solche von geringerer Dimension enthält. Nimmt man nun die einzelnen Functionen $\mathfrak{g}^{(k)}$, welche einer und derselben Gruppe angehören, in einer beliebigen Reihenfolge, so lässt sich, wenn eines der Aggregate $\Gamma^{(k)}$ durch Aggregate $\Gamma^{(k-1)},\Gamma^{(k-2)},\ldots$ von voranstehenden Elementen $\mathfrak{g}^{(k-1)},\mathfrak{g}^{(k-2)},\ldots$ linear darstellbar ist, das Element $\mathfrak{g}^{(k)}$ selbst als eine lineare Function voranstehender Elemente $\mathfrak{g}^{(k-1)},\mathfrak{g}^{(k-2)},\ldots$ ausdrücken. Ist nämlich
\[
\Gamma^{(k)}=c_1\Gamma^{(k-1)}+c_2\Gamma^{(k-2)}\Sic{k41a}+\cdots,
\]
so wird
\[
\begin{aligned}\mathfrak{g}^{(k)}&=c'\mathfrak{g}^{(k-1)}+c''\mathfrak{g}^{(k-2)}+\cdots+(\mathfrak{g}^{(k)}-\Gamma^{(k)})\\&\quad-c'(\mathfrak{g}^{(k-1)}-\Gamma^{(k-1)})-c''(\mathfrak{g}^{(k-2)}-\Gamma^{(k-2)})-\cdots,\end{aligned}
\]
und ebenso, wie jedes einzelne Glied $\mathfrak{g}-\Gamma$, enthält der ganze zweite Theil auf der rechten Seite dieser Gleichung bei der Darstellung durch die Elemente $\gamma$ nur solche von geringerer Dimension als $\mathfrak{g}^{(k)}$, und erfüllt daher, als Function der Gattung $\mathfrak{g}$, diejenigen Bedingungen, für welche oben nachgewiesen worden, dass sich eine solche Function linear durch Gattungs-Elemente $\mathfrak{g}$ von geringerer Dimension darstellen lässt. Nach Weglassung aller solcher Elemente $\mathfrak{g}^{(k)}$, deren zugehörige Aggregate $\Gamma^{(k)}$ durch Aggregate voranstehender linear ausdrückbar sind, bleiben nur Elemente
\[
\mathfrak{g}_1,\quad\mathfrak{g}_2,\quad\mathfrak{g}_3,\ldots
\]
übrig, welche in dem Sinne linear unabhängig von einander sind, dass keine Relation
\[
\psi_1\mathfrak{g}_1+\psi_2\mathfrak{g}_2+\psi_3\mathfrak{g}_3+\cdots=0
\]
\Folio{42}%
besteht, in welcher $\psi_1,\psi_2,\psi_3,\ldots$ ganze Functionen von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ sind. Denn schon zwischen den entsprechenden Aggregaten der höchsten Dimension $\Gamma_1,\Gamma_2,\Gamma_3,\ldots$ kann keine lineare Relation mit Coefficienten $\psi$ bestehen. Die Anzahl der übrig gebliebenen Functionen $\mathfrak{g}$ muss demnach genau gleich $\varrho$ sein, da dies die Anzahl der von einander linear unabhängigen Functionen der Gattung $\mathfrak{g}$ ist.

Wird die Discriminante der durch $x_k$ bezeichneten Gattung, nämlich das Product
\[
\Pi(x_i-x_k)\qquad (i,k=1,2,\ldots n;\ i\gtrless k)
\]
mit $\mathfrak{D}$ bezeichnet, so ist die Discriminante der \emph{Galois}schen Gattung $\mathfrak{D}^{\frac12 n!}$. Nach \S~8 ist also auch die Discriminante jeder anderen Gattung eine Potenz von $\mathfrak{D}$. Denn jede solche Gattung ist unter der \emph{Galois}schen enthalten; ihre Discriminante muss daher Theiler einer Potenz von $\mathfrak{D}$ und also, da $\mathfrak{D}$ im Rationalitäts-Bereich $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)$ irreductibel ist, selbst eine Potenz von $\mathfrak{D}$ sein.

Bedeuten $\mathfrak{g}_1,\mathfrak{g}_2,\mathfrak{g}_3,\ldots$ ganze ganzzahlige Functionen von $x_1,x_2,\ldots x_n$, welche der Gattung $\mathfrak{g}$ angehören, und in dem oben angegebenen Sinne ein Fundamentalsystem dieser Gattung bilden, so kann nach \S~8 die Discriminante der Gleichung, welcher
\[
u_1\mathfrak{g}_1+u_2\mathfrak{g}_2+u_3\mathfrak{g}_3+\cdots
\]
genügt, keinen anderen von den unbestimmten Grössen $u$ unabhängigen Factor enthalten als einen solchen, der Theiler einer Potenz der Discriminante der Gattung $\mathfrak{g}$ ist; es kann daher, wenn jene Discriminante nach Producten von Potenzen der unbestimmten Grössen $u$ entwickelt wird, der grösste gemeinsame Theiler sämmtlicher dabei auftretender Coefficienten nur eine Potenz von $\mathfrak{D}$ sein. Hieraus folgt, dass sich für irgend welche gegebenen Werthe von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ --- vorausgesetzt nur, dass der Werth von $\mathfrak{D}$ dafür nicht verschwindet --- stets unendlich viele specielle Functionen jeder Gattung $\mathfrak{g}$ bestimmen lassen, deren sämmtliche conjugirte unter einander verschieden sind, und durch die sich daher jede andere Function derselben Gattung rational ausdrücken lässt.

\Unit{de13}

\begin{center}
{\large\bfseries \S~13.}\par
{\bfseries Begründung der arithmetischen Existenz der algebraischen Grössen.}
\end{center}

Die am Schlusse des vorigen Paragraphen entwickelte Eigenschaft der Gattungen algebraischer Functionen von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ bildet die wesentlichste Grundlage bei einem dem \emph{Gauss}schen Beweise von 1815
\Folio{43}%
nachgebildeten Existenzbeweise für die Wurzeln algebraischer Gleichungen, welchen ich schon in meiner an der hiesigen Universität gehaltenen Wintervorlesung von 1870/71 vorgetragen und seitdem in meinen Vorlesungen über die Theorie der algebraischen Gleichungen stets fast in derselben Weise gegeben habe. --- Der Beweis stützt sich auf „uneigentliche“ Functionsgattungen, welche entstehen, wenn man aus einer Gattung $\mathfrak{g}(x_1,x_2,\ldots x_h)$, falls $h<\frac12 n$ ist, eine neue bildet, die durch
\[
(z-\mathfrak{g}(x_1,x_2,\ldots x_h))(z-\mathfrak{g}(x_{h+1},x_{h+2},\ldots x_{2h}))
\]
repräsentirt wird. Nimmt man nämlich nach einander $h=1,2,4,\ldots 2^\nu$, und bezeichnet die entsprechenden Gattungen mit $\mathfrak{g}_0,\mathfrak{g}_1,\mathfrak{g}_2,\ldots\mathfrak{g}_\nu$, so enthält die Zahl, welche die Ordnung der Gattung $\mathfrak{g}_\mu$ angiebt, genau die $(\nu-\mu)$\textsuperscript{te} Potenz von $2$, wenn die Zahl $n$ keine höhere als die $\nu$\textsuperscript{te} Potenz von $2$ enthält. Die Ordnung von $\mathfrak{g}_\nu$ ist also ungrade. Es ist ferner $\mathfrak{g}_{\mu-1}$ Wurzel einer quadratischen Gleichung, deren Coefficienten der Gattung $\mathfrak{g}_\mu$ angehören, so dass
\[
\mathfrak{g}_{\mu-1}=\varphi(\mathfrak{g}_\mu)+\sqrt{\psi(\mathfrak{g}_\mu)}
\]
wird. Hierbei bedeuten $\varphi$ und $\psi$ ganze Functionen von $\mathfrak{g}_\mu$, deren Coefficienten rationale Functionen von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ sind, und es kann darin nur die Discriminante der Gleichung, welcher die als Repräsentant der Gattung gewählte, bestimmte Function $\mathfrak{g}_\mu$ genügt, oder ein Theiler derselben als Nenner vorkommen. Die Kette jener Gleichungen für $\mu=1,2,\ldots\nu$ giebt hiernach $\mathfrak{g}_0$ oder, was dafür genommen werden kann, $x_1$ als explicite, lediglich Quadratwurzeln enthaltende, ganze algebraische Function von $\mathfrak{g}_\nu$ und $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$, dividirt durch eine ganze Function von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$, welche nur ein Theiler des Products gewisser Discriminanten sein kann. Wird dieses Product mit $\mathfrak{p}$ bezeichnet, so existirt daher eine lediglich durch Quadratwurzeln aus ganzen ganzzahligen Functionen von $y,\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ zu bildende algebraische Function $\theta(y)$, welche, wenn darin $y=\mathfrak{g}_\nu$ genommen wird, $\mathfrak{p}x_1$ ergiebt. Die algebraische Function $\theta(y)$ ist von der Ordnung $2^\nu$; es besteht daher eine Gleichung $\mathfrak{P}(x,y)=0$ des Grades $2^\nu$, welche durch den Werth $x=\frac{\theta(y)}{\mathfrak{p}}$ befriedigt wird, und, wenn der Coefficient der höchsten Potenz von $x$ gleich Eins ist, in ihren übrigen Coefficienten nur ganze Functionen von $y,\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$, dividirt durch Potenzen von $\mathfrak{p}$, enthält. Nun ist
\[
\underset{h}{\Pi}(x-x_h)=\mathfrak{P}(x,\mathfrak{g}_\nu)\qquad(h=1,2,3,\ldots 2^\nu)
\]
und folglich
\[
\mathfrak{F}(x)=\mathfrak{P}(x,\mathfrak{g}_\nu)\mathfrak{Q}(x,\mathfrak{g}_\nu),
\]
\Folio{44}%
wo auch $\mathfrak{Q}$ ganz ebenso wie $\mathfrak{P}$ eine ganze Function von $x,\mathfrak{g}_\nu$ bedeutet, deren Coefficienten rationale, nur Potenzen von $\mathfrak{p}$ im Nenner enthaltende Functionen der Grössen $\mathfrak{f}$ sind. Wenn also $\mathfrak{G}(y)=0$ die Gleichung ist, durch welche $\mathfrak{g}_\nu$ als algebraische Function der Grössen $\mathfrak{f}$ definirt wird, so muss eine identische Gleichung
\[
\mathfrak{F}(x)=\mathfrak{P}(x,y)\mathfrak{Q}(x,y)+\mathfrak{G}(y)\mathfrak{R}(x,y)
\]
bestehen, in welcher auch $\mathfrak{R}(x,y)$ eine Function von derselben Beschaffenheit wie $\mathfrak{P}$ und $\mathfrak{Q}$ bedeutet. Setzt man hierin $x=\frac{\theta(y)}{\mathfrak{p}}$, so wird $\mathfrak{P}(x,y)=0$, und es resultirt die identische, d.~h. für jeden beliebigen Werth von $y$ geltende Gleichung
\[
\mathfrak{F}\left(\frac{\theta(y)}{\mathfrak{p}}\right)=\mathfrak{G}(y)\,\mathfrak{R}\left(\frac{\theta(y)}{\mathfrak{p}},y\right),
\]
welche zeigt, dass die Gleichung $\mathfrak{F}(x)=0$ durch die algebraische Grösse $\frac{\theta(y)}{\mathfrak{p}}$ befriedigt wird, wenn $y$ der Gleichung $\mathfrak{G}(y)=0$ genügt und $\mathfrak{p}$ nicht verschwindet. Da nun am Ende des vorigen Paragraphen der diesen letzten Schluss einzig ermöglichende Nachweis geführt ist, dass für solche Werthe von $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$, für welche die Discriminante der Gleichung $\mathfrak{F}(x)=0$ von Null verschieden ist, stets die Functionen $\mathfrak{g}_1,\mathfrak{g}_2,\ldots\mathfrak{g}_n\Sic{k44a}$ so gewählt werden können, dass jede der betreffenden Discriminanten und also auch deren Product $\mathfrak{p}$ einen von Null verschiedenen Werth hat, so folgt, dass jeder Gleichung durch eine explicite algebraische, nur Quadratwurzeln enthaltende Function einer Grösse $y$ genügt wird, welche selbst Wurzel einer Gleichung ungraden Grades ist.

Es verdient hervorgehoben zu werden, dass in dieser Entwickelung, wie in der citirten \emph{Gauss}schen Abhandlung von 1815, eine viel \emph{speciellere} Art der Existenz algebraischer Grössen dargelegt wird, als bei allen anderen Beweismethoden. Dieser Unterschied tritt besonders deutlich hervor, wenn man den oben für Gleichungen ungraden Grades vorausgesetzten Begriff der reellen Wurzeln algebraischer Gleichungen genauer analysirt, wie ich es in meinen Universitäts-Vorlesungen regelmässig gethan habe; und ich gedenke auch diese Analyse bei einer nächsten Gelegenheit durch den Druck zu veröffentlichen. Der hier entwickelte Beweis enthält recht eigentlich eine Begründung der \emph{arithmetischen} Existenz der algebraischen Grössen und fügt sich desshalb in die systematische Darstellung, welche ich in der vorliegenden Arbeit zu geben versucht habe, vollständig ein.

\Unit{de14}
\Folio{45}%
\begin{center}
\textbf{Zweiter Theil.}
\end{center}

\begin{center}
\textbf{\S~14.}
\par
\textbf{Die grössten gemeinschaftlichen Theiler von ganzen algebraischen Grössen.}
\end{center}

Mit dem Begriffe der ganzen algebraischen Grössen (vgl. \S~5) ist der Begriff der Theilbarkeit unmittelbar gegeben. Eine ganze algebraische Grösse $x$ ist durch eine andere $x'$ theilbar, wenn der Quotient der Division von $x$ durch $x'$ wiederum eine ganze algebraische Grösse ist. Hierbei ist der Divisor $x'$ als gegeben zu betrachten. Aber auch die andere Frage der Auffindung oder Aufstellung der Divisoren gegebener algebraischer Grössen lässt eine höchst einfache Behandlung zu. In der That hat man zu den algebraischen Grössen einer bestimmten Art oder Species $\mathfrak{S}$ nur \emph{lineare Functionen derselben mit unbestimmten Coefficienten} hinzu zu nehmen, um ohne alle Symbolik und ohne alle Mittel der Abstraction die grössten gemeinsamen Theiler je zweier algebraischer Grössen der gesammten Art $\mathfrak{S}$ wirklich darzustellen. Bedeuten nämlich $u',u'',\ldots$ unbestimmte Grössen und $x,x',x'',\ldots$ ganze algebraische Grössen einer bestimmten Art $\mathfrak{S}$, so ist das über alle conjugirten Werthe erstreckte Product
\[
\Pi(x+u'x'+u''x''+\cdots),
\]
welches auch nach der üblichen Ausdrucksweise als die „Norm“ von $x+u'x'+u''x''+\cdots$ und demnach mit
\[
\mathrm{Nm}(x+u'x'+u''x''+\cdots)
\]
bezeichnet werden kann, eine ganze Function der Grössen $u$, deren Coefficienten ganze rationale Grössen des Bereichs sind. Wird nun zunächst --- wie unbeschadet der Allgemeinheit geschehen kann --- von dem Falle abstrahirt, wo nicht sämmtliche Grössen $\mathfrak{R}$ von einander unabhängig sind, wird also ein natürlicher Rationalitätsbereich angenommen, so ist der Begriff des grössten gemeinsamen Theilers aller jener Coefficienten ohne Weiteres begründet, da diese Coefficienten alsdann nur ganze Zahlen oder ganze ganzzahlige Functionen unabhängiger Veränderlicher sind. Eben derselbe Theiler kann auch als der grösste von den Unbestimmten $u$ unabhängige Theiler der Norm von $x+u'x'+u''x''+\cdots$ charakterisirt werden, und der nach Absonderung dieses Theilers verbleibende Theil der Norm ist eine ganze
\Folio{46}%
Function von $u',u'',\ldots$, deren Coefficienten ganze rationale Grössen des Bereichs sind, die nicht sämmtlich einen und denselben gemeinsamen Theiler haben. Nennt man diese ganze Function, obwohl sie nicht homogen ist, doch in \emph{Gauss}scher Weise eine in Linearfactoren zerlegbare „\emph{primitive Form $n$\textsuperscript{ten} Grades von $u',u'',\ldots$}“, deren „\emph{abgeleitete}“ die Norm von $x+u'x'+u''x''+\cdots$ ist, und bezeichnet dieselbe mit
\[
\mathrm{Fm}(x+u'x'+u''x''+\cdots),
\]
so besteht, der Definition gemäss, zwischen der „Norm“ und der „Form“ eine Relation
\[
P\mathbin{.}\mathrm{Fm}(x+u'x'+u''x''+\cdots)=\mathrm{Nm}(x+u'x'+u''x''+\cdots),
\]
in welcher $P$ eine ganze rationale Grösse des Bereichs ist. Dies vorausgeschickt, kann „\emph{der grösste gemeinschaftliche Theiler}“ beliebig vieler ganzer algebraischer Grössen $x,x',x'',\ldots$ durch den Bruch
\[
\frac{x+u'x'+u''x''+\cdots}{\mathrm{Fm}(x+u'x'+u''x''+\cdots)}
\]
vollkommen dargestellt werden, da jede lineare Function $x+v'x'+v''x''+\cdots$ mit beliebigen Coefficienten $v$ durch jenen Bruch theilbar ist, der Quotient der Division aber keinen solchen Bruch mehr als Theiler enthalten kann. Um das Erstere einzusehen, braucht man nur die Gleichung zu bilden, welcher der Quotient
\[
\frac{x+v'x'+v''x''+\cdots}{x+u'x'+u''x''+\cdots}\mathbin{.}\mathrm{Fm}(x+u'x'+u''x''+\cdots)
\]
genügt, d.~h. also, wenn dieser Quotient mit $Q(x,x',x'',\ldots)$ bezeichnet wird, die Gleichung
\[
\mathrm{Nm}(X-Q(x,x',x'',\ldots))=0,
\]
in welcher $X$ die Unbekannte bedeutet. Die Norm auf der linken Seite der Gleichung nimmt nämlich, wenn zur Abkürzung erst
\[
\mathrm{Fm}(x+u'x'+u''x''+\cdots)=F
\]
und dann
\[
X-F=w,\quad u'X-v'F=w',\quad u''X-v''F=w'',\ldots
\]
gesetzt wird, die Gestalt an
\[
\frac{\mathrm{Fm}(wx+w'x'+w''x''+\cdots)}{\mathrm{Fm}(x+u'x'+u''x''+\cdots)},
\]
und es wird hiermit evident, dass dieser Ausdruck eine ganze ganzzahlige
\Folio{47}%
Function der Grössen $X,\ \mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\allowbreak{}\ldots,\allowbreak{}\ u',u'',\ldots v',v'',\ldots$ ist, welcher überdies als Coefficienten der höchsten Potenz von $X$ die Zahl Eins und also, gleich Null gesetzt, \emph{ganze} algebraische Grössen zu Wurzeln hat.\Slp{k47a} Dass nun zweitens der mit $Q(x,x',x'',\ldots)$ bezeichnete Quotient nicht noch durch einen Bruch
\[
\frac{x_1+u_1'x_1'+u_1''x_1''+\cdots}{\mathrm{Fm}(x_1+u_1'x_1'+u_1''x_1''+\cdots)}
\]
theilbar sein kann, erhellt unmittelbar, wenn man nach erfolgter Division die Norm bildet. Diese Norm wird nämlich, wenn
\[
P_1\mathbin{.}\mathrm{Fm}(x_1+u_1'x_1'+u_1''x_1''+\cdots)=\mathrm{Nm}(x_1+u_1'x_1'+u_1''x_1''+\cdots)
\]
ist, gleich
\[
\frac{1}{P_1}\mathrm{Fm}(x+v'x'+v''x''+\cdots)\mathbin{.}\bigl(\mathrm{Fm}(x+u'x'+u''x''+\cdots)\mathbin{.}\mathrm{Fm}(x_1+u_1'x_1'+u_1''x_1''+\cdots)\bigr)^{n-1},
\]
also nur dann ganz, wenn $P_1=1$ ist.

Dass die Divisoren der ganzen algebraischen Grössen in Bruchform dargestellt sind, kann keinen Anstoss erregen; denn die Uebertragung des ursprünglichsten Begriffes der Division mit ganzen Zahlen auf die mit gebrochenen gehört schon den Elementen an. \emph{Complexe} gebrochene Zahlen habe ich als Moduln oder Divisoren zuerst in \S~6 meiner Doctordissertation „De unitatibus complexis“ (Berlin 1845) genau so angewendet, wie sie wenige Jahre darauf in der \emph{Kummer}schen Definition der idealen Zahlen benutzt werden (vgl. die Anmerk. in \S~19), und sie haben namentlich auch in den \emph{Exponenten} der Einheiten wesentliche Dienste geleistet. Aber erst viel später wurde ich beim Uebergang von den complexen Zahlen zu den zerlegbaren Formen (vgl. \S~19) darauf geführt, das Hülfsmittel der gebrochenen Divisoren mit jenem „methodischen Hülfsmittel der unbestimmten Coefficienten“ combinirt anzuwenden, um alle unnützen und theilweise auch verwirrenden Specialitäten abzustreifen. Damit erschienen dann in der That die Divisoren der ganzen algebraischen Grössen in einfacher, übersichtlicher, naturgemässer Gestalt, in welcher für den speciellen Fall der gewöhnlichen Zahlen, d.~h. für den Fall $\mathfrak{R}=1$, alle sowohl bei der \emph{Kummer}schen Begriffsbestimmung der idealen Zahlen als auch bei der \emph{Dedekind}schen Definition der „Ideale“ benutzten abstracten Eigenschaften an einem concreten algebraischen Gebilde vereinigt sind. Der Grund dieses Erfolges liegt einfach darin, dass mit jenen Divisoren das Gebiet der algebraischen Grössen, welche den Ausgangspunkt bilden, genügend erweitert wird, um den bei
\Folio{48}%
ganzen Zahlen und bei ganzen rationalen Functionen von Variabeln geltenden einfachen Gesetzen der Theilbarkeit, welche beim Uebergang zu den ganzen algebraischen Grössen modificirt werden, wiederum Raum zur vollen Wirksamkeit zu schaffen. Es ist also ein von den bisher angewendeten Methoden principiell verschiedenes Verfahren, welches ich bei Einführung jener Divisoren eingeschlagen habe, es ist das „\emph{Princip der Association neuer Grössengebilde zu der gegebenen Gattung und Species algebraischer Grössen}“, welches hierbei die Grundlage bildet\footnote{Vgl. die weiteren Ausführungen über die „Association“ in \S~22.}.

\Unit{de15}

\begin{center}
\textbf{\S~15.}
\par
\textbf{Die algebraischen Divisoren.}
\end{center}

Eine ganze algebraische Grösse, deren Norm gleich Eins und durch welche also jede ganze algebraische Grösse theilbar ist, soll eine „algebraische Einheit“ genannt werden. Diese Einheiten sind durch keine anderen ganzen algebraischen Grössen theilbar. Ebendieselbe Eigenschaft besitzen auch die „primitiven Formen“, welche die Nenner jener „Divisoren ganzer algebraischer Grössen“ bilden, und es könnten desshalb die Zähler allein schon als Repräsentanten der Divisoren gebraucht werden, wenn bei den Quotienten der Division von solchen Nennern, die durch keine ganze algebraische Grösse theilbar sind, abgesehen wird. Diese Betrachtungsweise wird später (in \S~22) systematisch angewendet werden; hier im Anfang der Entwickelung glaube ich der obigen Darstellung der Divisoren den Vorzug geben zu sollen, weil sie \emph{keinerlei} Abstraction erfordert. Nur eine der Sache entsprechende abgekürzte Ausdrucks- und Bezeichnungsweise einzuführen erscheint wohl statthaft. Um nämlich nicht jedes Mal für die \emph{Form} eines linearen Ausdrucks $x+u'x'+u''x''+\cdots$ ein besonderes Zeichen zu benutzen, soll unter dem „Modul $[x+u'x'+u''x''+\cdots]$“ oder „dem Divisor $[x+u'x'+u''x''+\cdots]$“ der lineare Ausdruck selbst, dividirt durch die daraus entstehende primitive Form, verstanden und mit
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots]\quad\text{oder}\quad \mathrm{div}[x+u'x'+u''x''+\cdots]
\]
bezeichnet werden. Im Sinne des in dieser Arbeit vielfach benutzten „methodischen Hülfsmittels der unbestimmten Coefficienten“, welches zu der obigen Bildungsweise der Divisoren geführt hat, sind die Ausdrücke $x+u'x'+u''x''+\cdots$
\Folio{49}%
dabei als lineare Functionen der Grössen $x$ mit unbestimmten Coefficienten $u$ bezeichnet worden; doch ist es von allgemeinerem Gesichtspunkte aus geeigneter, die Grössen $x$ als die Coefficienten der Unbestimmten $u$ und also jene algebraischen Ausdrücke als „lineare Formen“ mit ganzen algebraischen Coefficienten aufzufassen. Denn ausser den bereits eingeführten, aus linearen Formen hervorgegangenen algebraischen Divisoren können noch allgemeinere aus Formen beliebiger Grade gebildet werden, und es ist sogar \emph{nothwendig}, diese mit in den Kreis der Betrachtung zu ziehen, weil bei der Division einer linearen Form durch einen der oben eingeführten Divisoren der Quotient eine ganze Function der Unbestimmten von höherem Grade, also eine „Form“ höheren Grades wird.

Zum Zwecke der Definition der allgemeineren Divisoren muss nunmehr die der Formen vorausgeschickt werden.

\noindent I.\quad Eine ganze rationale Function beliebig vieler unbestimmter Grössen $u,v,w,\ldots$ soll, wenn die Coefficienten \emph{ganze} Grössen des natürlichen Rationalitäts-Bereichs $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, also Grössen des in \S~5 mit $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ bezeichneten Bereichs sind, eine „\emph{ganze}“ \emph{(rationale) Form des Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ mit den Unbestimmten $u,v,w,\ldots$}, und, wenn die Coefficienten ganze algebraische Grössen eines Gattungs-Bereichs $(\mathfrak{G})$ und eines Art-Bereichs $(\mathfrak{S})$ sind und wenigstens einer derselben der Art $\mathfrak{S}$ selbst angehört, eine „\emph{ganze algebraische Form der Gattung $\mathfrak{G}$ und der Art $\mathfrak{S}$}“ genannt werden.

Die ganzen algebraischen Formen, im weiteren Sinne des Wortes, umfassen auch die ganzen rationalen Formen, ebenso wie die ganzen algebraischen Grössen die ganzen rationalen mit umfassen.

\noindent II.\quad Enthalten die Formen die Unbestimmten nur linear, so sollen sie als „ganze rationale“ oder „ganze algebraische \emph{Linearformen}“ bezeichnet werden.

\noindent III.\quad Die ganzen rationalen Formen heissen „\emph{primitiv}“, wenn ihre Coefficienten keinen gemeinsamen Theiler haben. Eine ganze algebraische Form ist als primitiv zu bezeichnen, wenn ihre Norm primitiv ist.

Eine weitere Unterscheidung der primitiven Formen in eigentlich und uneigentlich primitive wird später in \S~22 gegeben werden.

Die Uebertragung der üblichen Bezeichnung „Form“ auf nicht homogene ganze Functionen scheint mir keinem Bedenken zu unterliegen. Das
\Folio{50}%
Zutreffende an der Bezeichnung ist, dass sie, im Gegensatz zur Benennung „\emph{Function} der Grössen $u,v,w,\ldots$“, die Coefficienten als das Wesentliche, die Unbestimmten als das Unwesentliche kennzeichnet. Da hier, genau so wie im gewöhnlichen Sinne, das Wort „Form“ schon an sich einen Ausdruck bedeutet, welcher in Bezug auf die Unbestimmten der Form ganz und rational ist, so konnten in den aufgestellten Definitionen jene Bezeichnungen „ganze rationale“, „ganze algebraische“ Formen, welche die Natur der \emph{Coefficienten} charakterisiren sollen, unbedenklich als adjectivische den Formen selbst beigelegt werden. Auch die Begriffe des Conjugirt-Seins, der Norm u.~s.~w. sollen im Folgenden, ebenso wie der Begriff der Gattung und Art, von den \emph{Coefficienten} auf die algebraischen Formen selbst übertragen werden.

\noindent IV.\quad Wird eine ganze algebraische Form durch diejenige primitive Form dividirt, deren abgeleitete die Norm der algebraischen Form ist, so repräsentirt der Quotient einen allgemeinen „\emph{algebraischen Modul oder Divisor}“, dessen „\emph{Elemente}“ durch die Coefficienten der algebraischen Form gebildet werden.

Es verdient hervorgehoben zu werden, dass diese Definition auch für den besonderen Fall Geltung behält, wo die ganze algebraische Form sich auf eine ganze \emph{rationale} reducirt, also die Anzahl der Conjugirten gleich Eins, und die Norm daher mit der ganzen rationalen Form selbst identisch wird.

Nach den gegebenen Definitionen sind die ganzen algebraischen Grössen selbst ebenso in den ganzen algebraischen Formen wie in den algebraischen Divisoren mit inbegriffen, und eben, damit dies der Fall sei, hat die Beschränkung auf homogene Formen aufgegeben werden müssen. Das Verhältniss der ganzen algebraischen Grössen zu den Formen und Divisoren, unter denen sie mit inbegriffen sind, ist in folgender Weise einfach zu charakterisiren:

\noindent V.\quad In einer bestimmten Art oder Species bilden die ganzen algebraischen \emph{Grössen} die „Hauptclasse“ der algebraischen Divisoren; sie gehören auch zur Hauptclasse der ganzen algebraischen Formen (vgl. \S~22, VII), sowie die algebraischen Einheiten gewissermassen die Hauptclasse der \emph{primitiven} algebraischen Formen ausmachen.

Mit Hülfe der obigen Definitionen kann der Begriff der Theilbarkeit der Formen und Divisoren genau und einfach präcisirt werden.

\noindent\Folio{51}%
 VI.\quad Eine ganze algebraische Form ist durch einen algebraischen Divisor theilbar, wenn der Quotient ebenfalls eine ganze algebraische Form ist.

\noindent VII.\quad Ein algebraischer Divisor soll als theilbar durch einen anderen Divisor bezeichnet werden, wenn die Form, welche den Zähler des ersteren bildet, durch den letzteren theilbar ist.

Der hier aufgestellte Begriff der Theilbarkeit ist in der gewöhnlichen Weise nach \emph{Gauss} für den Congruenzbegriff zu benutzen, und es soll auch das \emph{Gauss}sche Congruenzzeichen zuweilen gebraucht werden.

Da die Brüche, welche in der obigen Definition (IV) als algebraische Divisoren definirt sind, nur in ihrer Eigenschaft als Divisoren Anwendung finden, so sind alle diejenigen, welche einander in dieser Eigenschaft vollkommen ersetzen, als äquivalent zu betrachten; und, um dies ausdrücklich zu formuliren, sei hier der Satz angefügt:

\noindent VIII.\quad Zwei algebraische Divisoren sind „absolut äquivalent“, wenn jeder von beiden durch den anderen theilbar ist.\par\hspace*{2em}Ein algebraischer Divisor ist dann und nur dann äquivalent Eins, also überhaupt kein Divisor in der eigentlichen Bedeutung des Wortes, wenn die ganze algebraische Form, aus welcher derselbe gebildet worden, primitiv ist.

Das Beiwort „absolut“ ist um desswillen hinzugefügt, weil später (S.~64) auch ein Begriff „relative Aequivalenz“ eingeführt werden soll.

An die entwickelten Begriffsbestimmungen ist nun zunächst ein Satz zu knüpfen, welcher den Einheitscharakter der primitiven Formen darlegt und somit ein Fundamentaltheorem für die algebraischen Formen und Divisoren bildet.

\noindent IX.\quad Wenn das Product von zwei ganzen algebraischen Formen, deren eine primitiv ist, für einen algebraischen Divisor congruent Null ist, so muss die andere Form selbst durch den Divisor theilbar sein.

Der aufgestellte Satz fällt unter die bereits in \S~4 enthaltenen Entwickelungen, wenn in demselben ganze \emph{rationale} Formen und Grössen an die Stelle der \emph{algebraischen} gesetzt werden; denn alsdann sind Formen und Grössen nichts Anderes als ganze ganzzahlige Functionen von Variabeln und somit in irreductible Factoren zerlegbar. Auf diesen besonderen Fall kann aber der allgemeine Satz leicht zurückgeführt werden. Der Voraussetzung nach soll nämlich, wenn der Divisor der Hauptclasse angehört,
\Folio{52}%
eine Gleichung
\[
(A)\quad F(u,v,w,\ldots)\mathbin{.}G(u,v,w,\ldots)=X\mathbin{.}H(u,v,w,\ldots)
\]
bestehen, in welcher $X$ eine ganze algebraische Grösse und $F,\ G,\ H$ ganze algebraische Formen bedeuten, von denen die erste primitiv ist. Mit $u,v,w,\ldots$ sind die Unbestimmten der Formen bezeichnet. Aus der Gleichung $(A)$ geht unmittelbar die folgende hervor:
\[
(B)\quad \mathrm{Nm}\left(z-\frac{G(u,v,w,\ldots)}{X}\right)=\mathrm{Nm}\left(z-\frac{H(u,v,w,\ldots)}{F(u,v,w,\ldots)}\right),
\]
in welcher das Zeichen $\mathrm{Nm}$, wie oben, das über alle conjugirten algebraischen Grössen und Formen erstreckte Product andeutet. Wird dieser Gleichung $(B)$ die Gestalt gegeben
\[
(C)\quad\begin{aligned}{}&\mathrm{Nm} F(u,v,w,\ldots)\mathbin{.}\mathrm{Nm}\bigl(zX-G(u,v,w,\ldots)\bigr)\\ &{}=\mathrm{Nm} X\mathbin{.}\mathrm{Nm}\bigl(zF(u,v,w,\ldots)-H(u,v,w,\ldots)\bigr),\end{aligned}
\]
so sieht man, dass sie genau die oben erwähnten Voraussetzungen des zu beweisenden Satzes für den Fall rationaler Formen und Grössen enthält; denn an die Stelle der in der Gleichung $(A)$ vorkommenden Formen und Grössen
\[
F,\qquad G,\qquad X,\qquad H
\]
sind in der Gleichung $(C)$ die Ausdrücke
\[
\mathrm{Nm} F,\quad \mathrm{Nm}(zX-G),\quad \mathrm{Nm} X,\quad \mathrm{Nm}(zF-H)
\]
getreten, von denen der erste eine primitive ganze rationale Form mit den Unbestimmten $u,v,w,\ldots$, der zweite und vierte eine ganze rationale Form mit den Unbestimmten $z,u,v,w,\ldots$ und der dritte eine ganze rationale Grösse des Bereichs darstellt. Mit Hülfe der Entwickelungen in \S~4 ist daher aus der Gleichung $(C)$ zu erschliessen, dass der zweite Factor auf der linken Seite durch den ersten Factor auf der rechten theilbar, also die linke Seite der Gleichung $(B)$ \emph{ganz} sein muss. Die Gleichung für $z$:
\[
\mathrm{Nm}\left(z-\frac{G(u,v,w,\ldots)}{X}\right)=0
\]
ist somit eine solche, deren Coefficienten sämmtlich algebraisch ganz sind, und es ist also
\[
\frac{G(u,v,w,\ldots)}{X}
\]
algebraisch ganz, oder, der Behauptung des Satzes gemäss, $G(u,v,w,\ldots)$ durch $X$ theilbar. --- Wird nun endlich an Stelle der ganzen algebraischen
\Folio{53}%
Grösse $X$ ein Divisor, $\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]$, genommen, in welchem $x,x',x'',\ldots$ ganze algebraische Grössen und $\varphi,\varphi',\varphi'',\ldots$ die verschiedenen Producte von Potenzen unbestimmter Grössen $\mathfrak{v},\ \mathfrak{w},\ldots$ bedeuten, so folgt aus der darnach modificirten Gleichung $(A)$ die Relation
\[
(A')\quad FG\Phi=PH,
\]
in welcher $\Phi$ und $P$ durch die Gleichung
\[
(\varphi x+\varphi'x'+\varphi''x''+\cdots)\Phi=P\mathbin{.}\mathrm{Fm}(\varphi x+\varphi'x'+\varphi''x''+\cdots)
\]
erklärt und zur Vereinfachung die Unbestimmten der verschiedenen Formen weggelassen sind. Die Gleichung $(A')$ geht in $(A)$ über, wenn $G$ an Stelle von $G\Phi$ und $X$ an Stelle von $P$ gesetzt wird. Aus der obigen Entwickelung folgt daher, dass die Congruenz
\[
G\Phi\equiv0\quad(\mathrm{mod.}\,P)
\]
bestehen muss, dass also, da
\[
P=\Phi\mathbin{.}\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]
\]
ist, $G$ in der That, wie im obigen Satze behauptet worden, durch den mit $\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]$ bezeichneten Divisor theilbar sein muss.

\Unit{de16}

\begin{center}
\textbf{\S~16.}
\par
\textbf{Die algebraischen Divisoren, welche aus Linearformen gebildet sind.}
\end{center}

Jeder der allgemeineren Divisoren ist, wie nachher gezeigt werden wird, einem aus Linearformen gebildeten Divisor absolut äquivalent. Es genügt desshalb, die Eigenschaften dieser besonderen Divisoren darzulegen, welche in \S~14 zuerst eingeführt worden sind, und es ist nothwendig, die Entwickelung damit zu beginnen, weil bei jenem Nachweise der Aequivalenz mit den allgemeineren Divisoren davon Gebrauch zu machen ist.

Die aus Linearformen entstandenen Divisoren haben, wie bereits in \S~14 gezeigt worden ist, die Haupteigenschaft, dass \emph{jede} Linearform durch einen Divisor theilbar ist, dessen Elemente die Coefficienten der Linearform bilden. Dies ist nach den in \S~15 aufgestellten Definitionen in den Satz zu fassen:

\noindent I.\quad Divisoren, welche dieselben Elemente haben, sind einander absolut äquivalent.

Hierbei sind, wie überhaupt zunächst, unter den Divisoren nur solche zu verstehen, die aus Linearformen hervorgehen. Mit der Begriffsbestimmung dieser besonderen Divisoren sind folgende Eigenschaften unmittelbar gegeben.

\noindent\Folio{54}%
 II.\quad Jede Grösse, welche durch den algebraischen Divisor theilbar ist, kann dessen Elementen hinzugefügt werden, und es kann jedes Element weggelassen werden, welches für den aus den übrigen Elementen gebildeten Divisor congruent Null ist; d.~h. bei den angegebenen Veränderungen wird der Divisor nur in einen absolut äquivalenten transformirt.

\noindent III.\quad Der grösste gemeinsame Theiler von zwei algebraischen Divisoren wird durch einen dritten dargestellt, der die Elemente beider als Elemente enthält, so dass
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots+y+v'y'+v''y''+\cdots]
\]
der grösste gemeinsame Theiler von
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots]\qquad\text{und}\qquad \mathrm{mod}[y+v'y'+v''y''+\cdots]
\]
ist, wenn die Theilbarkeit eines Divisors in dem oben (\S~15, VII) definirten Sinne, d.~h. als wirkliche Theilbarkeit seines Zählers aufgefasst wird.

Hieraus folgt jene Eigenschaft der algebraischen Divisoren, von welcher in \S~14, S.~46 bei der Bildung derselben ausgegangen wurde, nämlich, dass jeder algebraische Divisor den grössten gemeinschaftlichen Theiler seiner Elemente darstellt. --- Ist der grösste gemeinsame Theiler von zwei Divisoren äquivalent Eins, so haben sie „keinen gemeinsamen Theiler“ in der eigentlichen Bedeutung des Wortes und können auch als „gegen einander relativ prim“ bezeichnet werden.

\noindent IV.\quad Das Product von zwei algebraischen Divisoren entsteht durch wirkliche Multiplication der Zähler, d.~h. es ist
\[
\begin{aligned}{}&\mathrm{mod}[x+u'x'+u''x''+\cdots]\mathbin{.}\mathrm{mod}[y+v'y'+v''y''+\cdots]\\ &\sim \mathrm{mod}[xy+w'xy'+w''x'y+\cdots],\end{aligned}
\]
da in der That erstens jedes einzelne Element des linearen Ausdrucks rechts
\[
xy+w'xy'+w''x'y+\cdots,
\]
also dieser Ausdruck selbst durch das Product links theilbar ist, und da zweitens jedes Glied des entwickelten Products
\[
(x+u'x'+u''x''+\cdots)(y+v'y'+v''y''+\cdots)
\]
ein Element des Moduls rechts bildet und also durch denselben theilbar ist.

\noindent\Folio{55}%
 V.\quad Ist das Product von zwei algebraischen Divisoren durch einen dritten theilbar, und hat der erste Divisor mit dem dritten keinen gemeinsamen Theiler, so ist der zweite durch den dritten theilbar.

Denn wenn die Elemente der drei Divisoren
\[
x,x',x'',\ldots;\qquad y,y',y'',\ldots;\qquad z,z',z'',\ldots
\]
sind, so ist für $\mathrm{mod}[z+w'z'+w''z''+\cdots]$ der Voraussetzung nach
\[
(x+u'x'+u''x''+\cdots)(y+v'y'+v''y''+\cdots)\equiv0,
\]
also auch
\[
(x+u'x'+u''x''+\cdots+z+w'z'+w''z''+\cdots)(y+v'y'+v''y''+\cdots)\equiv0,
\]
und der aus dem ersteren dieser beiden Factoren zu bildende Modul ist der Voraussetzung nach äquivalent Eins.

\Unit{de17}

\begin{center}
\textbf{\S~17.}
\par
\textbf{Die allgemeinen algebraischen Divisoren; ihre Aequivalenz mit den besonderen, welche aus Linearformen gebildet sind.}
\end{center}

Abgesehen von der Definition der Hauptclasse (\S~15, V) ist bei den bisherigen Darlegungen über die „algebraischen Divisoren“ vom Begriffe der Art oder Gattung kein Gebrauch gemacht worden. In der That bedarf es einzig und allein der Feststellung des Begriffs der mit einander „conjugirten“ Ausdrücke $x+u'x'+u''x''+\cdots$, um die Norm und daraus den mit $\mathrm{Fm}(x+u'x'+u''x''+\cdots)$ bezeichneten Nenner des Divisors bilden zu können. Der Begriff der speciellen \emph{Art} und damit auch der \emph{Gattung} tritt aber von selbst auf, wenn man eine Anzahl ganzer algebraischer Grössen zusammen betrachtet, nämlich der Begriff derjenigen Art und Gattung niedrigster Ordnung, unter welcher dieselben enthalten sind, und in diesem Sinne ist mit dem Begriffe des grössten gemeinsamen Theilers von ganzen algebraischen Grössen $x,x',x'',\ldots$ auch der Begriff der Art gegeben, welche durch die Elemente $x,x',x'',\ldots$ bestimmt ist, sowie der Gattung, welcher die Art angehört.

Erst mit Festsetzung der Art oder eigentlich der Gattung, zu welcher die Art gehört, wird für einen algebraischen Divisor der Begriff der Irreductibilität bestimmbar, und dieser soll vorläufig in folgender Weise definirt werden, indem dabei --- wie auch weiterhin --- nur die \emph{Haupt-Arten}, also diejenigen, welche \emph{alle} ganzen Grössen einer Gattung umfassen, zu Grunde gelegt werden sollen.

\noindent\Folio{56}%
 I.\quad Ein algebraischer Divisor ist „irreductibel“ oder „prim“ (Primmodul, Primtheiler, Primdivisor), wenn er durch keinen anderen „eigentlichen“ Divisor der festgesetzten Art oder Gattung theilbar ist, d.~h. also, wenn er nur durch solche Divisoren der Art theilbar ist, die ihm selbst oder der Eins äquivalent sind.

Ich hebe ausdrücklich hervor, dass bei dieser Erklärung nur der Begriff der Theilbarkeit der Divisoren (nach \S~15, VII), nicht der ihrer Zerlegbarkeit, d.~h. ihrer Darstellbarkeit als Product von anderen Divisoren zur Anwendung kommt. Doch genügt diese beschränkte Definition zur Herleitung eines zweiten Fundamentalsatzes der Divisoren-Theorie, mit Hülfe dessen alsdann die Definition der Irreductibilität vervollständigt werden soll.

\noindent II.\quad Algebraische Divisoren, welche dieselben Elemente haben, sind absolut äquivalent im Sinne der in \S~15, VIII gegebenen Definition.

Um den Satz allgemein zu beweisen, genügt es offenbar, den Fall zu behandeln, wo einer der beiden Divisoren aus einer linearen Form hervorgegangen ist. Dass jeder andere algebraische Divisor durch einen solchen theilbar ist, folgt unmittelbar daraus, dass nach \S~14 und \S~16, I jedes einzelne Element eines Divisors, welcher aus einer Linearform gebildet ist, denselben als Theiler enthält. Es ist also nur noch andererseits der Nachweis zu führen, dass $x+u'x'+u''x''+\cdots$ durch $\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]$ theilbar ist, wenn $x,x',x'',\ldots$, wie oben, ganze algebraische Grössen und $\varphi,\varphi',\varphi'',\ldots$ die verschiedenen Producte von Potenzen irgend welcher unbestimmten Grössen $v,w,\ldots$ bedeuten.

Gemäss der unter No.~I gegebenen Definition der Irreductibilität und auf Grund des in \S~16, V aufgestellten Satzes kann ein Product ganzer algebraischer Grössen einer bestimmten Gattung $\mathfrak{G}$ nur dann durch einen irreductibeln aus einer Linearform gebildeten Divisor theilbar sein, wenn einer der Factoren des Products durch denselben theilbar ist. Dieser Satz gilt ebenso für ganze algebraische \emph{Formen} mit beliebig vielen Unbestimmten; denn wenn man denselben für den Fall von $m-1$ Unbestimmten als erwiesen voraussetzt und beide Factoren des Products nach steigenden Potenzen der $m$\textsuperscript{ten} Unbestimmten $u$ entwickelt denkt, so ist aus der Annahme, dass in dem einen Factor nur die ersten $h$ Coefficienten, in dem anderen nur die ersten $k$ Coefficienten durch einen irreductibeln Divisor theilbar seien, unmittelbar zu erschliessen, dass in dem Product der beiden Factoren der Coefficient von $u^{h+k}$ den irreductibeln Divisor nicht enthalten kann, da ja
\Folio{57}%
dieser Coefficient --- nur in Bezug auf die Theilbarkeit durch den Divisor betrachtet --- sich auf das Product der beiden Coefficienten von $u^h$ in dem einen, und von $u^k$ in dem anderen Factor, die beide als nicht theilbar angenommen worden, reducirt. --- Bedeutet nun $\mathfrak{G}$ irgend eine Gattung, unter welcher alle conjugirten algebraischen Formen $x+u'x'+u''x''+\cdots$ enthalten sind, und $\mathfrak{D}$ einen im Sinne dieser Gattung irreductibeln, aus einer Linearform gebildeten algebraischen Divisor von $\mathrm{Nm}(\varphi x+\varphi'x'+\varphi''x''+\cdots)$, d.~h. also einen Divisor desjenigen Theilers dieser Norm, welcher von den in $\varphi,\varphi',\varphi'',\ldots$ enthaltenen Unbestimmten $v,\ w,\ldots$ unabhängig ist, so muss nach jenem eben bewiesenen Satze einer der conjugirten des Ausdrucks $\varphi x+\varphi'x'+\varphi''x''+\cdots$ durch $\mathfrak{D}$ theilbar sein, und es muss daher dieser Ausdruck $\varphi x+\varphi'x'+\varphi''x''+\cdots$ selbst einen der conjugirten des Divisors $\mathfrak{D}$ als Theiler enthalten. Dividirt man demnach $\varphi x+\varphi'x'+\varphi''x''+\cdots$ durch den bezüglichen Divisor, so erhält man als Quotienten wiederum eine ganze algebraische Form der Gattung $\mathfrak{G}$, und diese Divisionen sind so lange fortzusetzen, bis der Quotient eine primitive Form wird. Durch ein solches Verfahren erhält man also den Ausdruck $\varphi x+\varphi'x'+\varphi''x''+\cdots$, von welchem ausgegangen wurde, als ein Product von irreductibeln, aus Linearformen hervorgegangenen algebraischen Divisoren und einer primitiven Form der Gattung $\mathfrak{G}$ dargestellt, und es wird daher, wenn man das Product der irreductibeln Divisoren nach der Multiplications-Regel (\S~16, IV) zu einem einzigen, aus einer Linearform gebildeten, algebraischen Divisor der Gattung $\mathfrak{G}$, $\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]$, vereinigt:
\[
(A)\quad \varphi x+\varphi'x'+\varphi''x''+\cdots=\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]\mathbin{.}\mathfrak{F}(\mathfrak{u},\mathfrak{u}',\ldots v,w,\ldots),
\]
wo $\mathfrak{F}$ eine primitive Form ist. Nur der \emph{zweite} Factor rechts enthält die Unbestimmten $v,\ w,\ldots$ und ist daher eine lineare homogene Function der verschiedenen Producte von Potenzen derselben, welche mit $\varphi,\varphi',\varphi'',\ldots$ bezeichnet sind. Die Gleichung $(A)$ repräsentirt daher lauter Gleichungen
\[
(A')\quad x^{(k)}=\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]\mathbin{.}\mathfrak{F}^{(k)}(\mathfrak{u},\mathfrak{u}',\ldots)\quad\scriptstyle(k=0,1,2,\ldots),
\]
in welchen $\mathfrak{F}^{(k)}$ ganze algebraische Formen der Gattung $\mathfrak{G}$ mit den Unbestimmten $\mathfrak{u},\mathfrak{u}',\ldots$ sind, oder lauter Congruenzen
\[
x^{(k)}\equiv0\quad\bigl(\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]\bigr)\quad\scriptstyle(k=0,1,2,\ldots).
\]
Sind $u',u'',\ldots$ neue Unbestimmte, so besteht also die Congruenz
\[
x+u'x'+u''x''+\cdots\equiv0\quad\bigl(\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]\bigr),
\]
\Folio{58}%
welche, verbunden mit der Gleichung $(A)$ zeigt, dass
\[
(x+u'x'+u''x''+\cdots)\mathbin{.}\mathfrak{F}(\mathfrak{u},\mathfrak{u}',\ldots v,w,\ldots)
\]
durch $\varphi x+\varphi'x'+\varphi''x''+\cdots$, also auch durch den mit $\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]$ zu bezeichnenden allgemeineren algebraischen Divisor theilbar ist, und da $\mathfrak{F}$ eine \emph{primitive} Form ist, so folgt aus jenem in \S~15, IX aufgestellten ersten Fundamentaltheorem, dass in der That die Congruenz
\[
x+u'x'+u''x''+\cdots\equiv0\quad\bigl(\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]\bigr)
\]
und also die Aequivalenz
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots]\sim \mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]
\]
besteht, welche den Inhalt des zu beweisenden zweiten Fundamentaltheorems bildet.

Da \emph{jeder} algebraische Divisor, wie eben nachgewiesen worden, einem solchen äquivalent ist, der aus einer Linearform entsteht, so braucht man keine anderen als diese besonderen Divisoren anzuwenden. Der zweite Fundamentalsatz zeigt, dass, wenn man sich auf das Gebiet dieser besonderen Divisoren beschränken will, man auch bei der \emph{Division} innerhalb desselben bleiben kann. Denn wenn ein Divisor $\mathrm{mod}[z+w'z'+w''z''+\cdots]$ durch einen anderen, $\mathrm{mod}[y+v'y'+v''y''+\cdots]$, theilbar sein soll, so muss nach der Definition (\S~15, VI) der Quotient, abgesehen vom Nenner des ersten Moduls, eine ganze algebraische Form sein, und der aus einer solchen gebildete Divisor ist eben stets einem Linearform-Divisor äquivalent. Um aber diesen entscheidenden Punkt noch genauer darzulegen, sei
\[
\mathrm{Nm}(y+v'y'+v''y''+\cdots)=Q\mathbin{.}\mathrm{Fm}(y+v'y'+v''y''+\cdots).
\]
Wenn nun der Modul mit den Elementen $z$ durch den Modul mit den Elementen $y$ theilbar sein soll, so muss nach der Definition (\S~15, V und VI) der Ausdruck
\[
(B)\quad\frac{z+w'z'+w''z''+\cdots}{y+v'y'+v''y''+\cdots}\mathbin{.}\mathrm{Fm}(y+v'y'+v''y''+\cdots)
\]
oder der damit übereinstimmende Ausdruck
\[
(B')\quad\frac{1}{Q}(z+w'z'+w''z''+\cdots)\mathbin{.}\frac{\mathrm{Nm}(y+v'y'+v''y''+\cdots)}{y+v'y'+v''y''+\cdots}
\]
eine ganze algebraische Form sein. In dieser letzteren Gestalt $(B')$ ist es evident, dass der Ausdruck \emph{ganz} in Bezug auf die Unbestimmten $v,\ w$ ist. Denkt man sich denselben nach den verschiedenen Producten von Potenzen der Unbestimmten $v,\ w$ entwickelt und bezeichnet alle diese verschiedenen
\Folio{59}%
Producte der Einfachheit halber mit $\varphi,\varphi',\varphi'',\ldots$, so nimmt der Ausdruck die Gestalt an
\[
\varphi x+\varphi'x'+\varphi''x''+\cdots,
\]
und die Coefficienten der von einander linear unabhängigen Functionen $\varphi,\varphi',\varphi'',\ldots$, welche mit $x,x',x'',\ldots$ bezeichnet sind, müssen nach der Voraussetzung \emph{ganze} algebraische Grössen sein.

Die Congruenz
\[
(C)\quad z+w'z'+w''z''+\cdots\equiv0\quad\bigl(\mathrm{mod}[y+v'y'+v''y''+\cdots]\bigr),
\]
welche die Voraussetzung der Theilbarkeit des einen Divisors durch den anderen enthält, hat also eine Gleichung
\[
(\bar{C})\quad (\varphi x+\varphi'x'+\varphi''x''+\cdots)\mathbin{.}\mathrm{mod}[y+v'y'+v''y''+\cdots]=z+w'z'+w''z''+\cdots
\]
zur Folge, und aus dieser Gleichung soll nun die Aequivalenz $(D)$
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots]\mathbin{.}\mathrm{mod}[y+v'y'+v''y''+\cdots]\sim \mathrm{mod}[z+w'z'+w''z''+\cdots]
\]
abgeleitet werden. Dass der Divisor auf der rechten Seite durch das Product der beiden Divisoren links theilbar ist, folgt aus der ersten Grundeigenschaft der Divisoren. Denn da jedes Element $x$ durch $\mathrm{mod}[x+u'x'+u''x''+\cdots]$ theilbar ist (vgl. \S~16, I), so muss das Product auf der linken Seite der Gleichung $(\bar{C})$ und also auch $z+w'z'+w''z''+\cdots$ durch das Product auf der linken Seite der Aequivalenz $(D)$ theilbar sein. Damit aber auch andererseits das Product der beiden Divisoren auf der linken Seite der Aequivalenz $(D)$ durch den Divisor auf der rechten theilbar sei, ist nothwendig und hinreichend, dass
\[
(x+u'x'+u''x''+\cdots)(y+v'y'+v''y''+\cdots)\mathbin{.}\mathrm{Fm}(z+w'z'+w''z''+\cdots)
\]
durch $z+w'z'+w''z''+\cdots$, oder also, mit Rücksicht auf die Gleichung $(\bar{C})$, durch
\[
(\varphi x+\varphi'x'+\varphi''x''+\cdots)\mathbin{.}\mathrm{mod}[y+v'y'+v''y''+\cdots]
\]
theilbar sei. Es ist also nachzuweisen, dass der Ausdruck
\[
\frac{x+u'x'+u''x''+\cdots}{\varphi x+\varphi'x'+\varphi''x''+\cdots}\mathbin{.}\mathrm{Fm}(y+v'y'+v''y''+\cdots)\mathbin{.}\mathrm{Fm}(z+w'z'+w''z''+\cdots)
\]
\emph{ganz}, d.~h. eine ganze algebraische Form ist. Bezeichnet man diesen Ausdruck mit $\Phi$ und setzt
\[
\frac{\mathrm{Nm}(z+w'z'+w''z''+\cdots)}{\mathrm{Fm}(z+w'z'+w''z''+\cdots)}=R,
\]
\Folio{60}%
so wird mit Hülfe der Gleichung $(\bar{C})$
\[
\Phi R=G,
\]
wo $G$ die ganze algebraische Form
\[
(x+u'x'+u''x''+\cdots)(y+v'y'+v''y''+\cdots)\mathbin{.}\frac{\mathrm{Nm}(z+w'z'+w''z''+\cdots)}{z+w'z'+w''z''+\cdots}
\]
bedeutet. Da nun nach dem obigen zweiten Fundamentalsatz die Congruenz
\[
x+u'x'+u''x''+\cdots\equiv0\quad\bigl(\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]\bigr)
\]
besteht, also $\Phi\mathbin{.}\mathrm{Fm}(\varphi x+\varphi'x'+\varphi''x''+\cdots)$ oder
\[
\frac{G}{R}\mathrm{Fm}(\varphi x+\varphi'x'+\varphi''x''+\cdots)
\]
eine ganze algebraische Form ist, so folgt aus dem ersten Fundamentalsatz (\S~15, IX), dass $G$ selbst durch $R$ theilbar sein muss, und dass daher $\Phi$ in der That eine ganze algebraische Form ist. Hiermit ist also der Nachweis geführt, dass aus der Congruenz $(C)$ die Aequivalenz $(D)$ hervorgeht, dass also, wenn ein algebraischer Divisor durch einen anderen theilbar ist, auch der Quotient wieder als ein eben solcher, aus einer Linearform gebildeter Divisor dargestellt werden kann.

Nunmehr kann auch an Stelle der obigen Irreductibilitäts-Definition (I) die folgende gesetzt werden:

\noindent $\mathrm{I}'$.\quad Ein algebraischer Divisor ist irreductibel oder prim, wenn er nicht einem Product algebraischer Divisoren der festgesetzten Gattung äquivalent ist.

Ferner kann als ein Corollar des obigen zweiten Fundamentaltheorems der Satz aufgestellt werden:

\noindent $\mathrm{II}'$.\quad Jedes Element eines beliebigen allgemeinen algebraischen Divisors ist durch denselben theilbar,

\noindent durch welchen jene erste Grundeigenschaft der in \S~14 eingeführten besonderen Divisoren auf die allgemeineren ausgedehnt wird.

\Unit{de18}

\begin{center}
\textbf{\S~18.}
\par
\textbf{Die Zerlegung der algebraischen Divisoren in irreductible Factoren.}
\end{center}

Zur vollen Begründung der in No.~I des vorigen Paragraphen gegebenen Irreductibilitäts-Erklärung fehlt noch der Nachweis, dass es stets möglich ist, bei einem gegebenen algebraischen Divisor zu ermitteln, ob derselbe die Bedingungen der Irreductibilität erfüllt oder nicht. Es wird nun zwar später in \S~25 noch gezeigt werden, wie die irreductibeln Divisoren
\Folio{61}%
einer gegebenen algebraischen Grösse mit Hülfe weiterer Entwickelungen der Theorie direct aufzustellen sind, aber es erscheint doch angemessen, darzulegen, wie diese nothwendige Ergänzung der im vorigen Paragraphen enthaltenen Grundlagen der Theorie auch gleich Anfangs, wenn auch in einer weniger einfachen und eleganten Weise, erfolgen kann. Die Aufstellung der irreductibeln Divisoren braucht nur für die Haupt-Art, d.~h. also für die Gattung zu erfolgen.

Um alle irreductibeln Divisoren einer gegebenen algebraischen Grösse aufzufinden, braucht man offenbar nur diejenigen zu suchen, die in ihrer Norm enthalten sind. Es genügt daher zu zeigen, wie die sämmtlichen irreductibeln Divisoren einer irreductibeln, ganzen rationalen Grösse des Bereichs $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ zu bestimmen sind\footnote{Es ist kaum nöthig zu bemerken, dass der Ausdruck „Irreductibilität“ sich bei „irreductibeln, ganzen, \emph{rationalen} Grössen des Bereichs $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, wie schon in \S~1 hervorgehoben worden, auf diesen Bereich selbst bezieht, dass also solche Grössen keine ganzen rationalen, wohl aber \emph{algebraische} Divisoren haben können.}. Für den Fall $\mathfrak{R}=1$ ist dies eine Primzahl $p$, und man hat alsdann zuvörderst alle ganzen algebraischen Zahlen der Gattung aufzustellen, bei denen die Coefficienten der Elemente des Fundamentalsystems nicht negativ und kleiner als $p$ sind. Hierauf denke man sich, wenn $x$ alle jene algebraischen Zahlen repräsentirt, die sämmtlichen Divisoren $\mathrm{div}[x+up]$, und von denjenigen, die nicht äquivalent Eins sind, alle grössten gemeinsamen Theiler gebildet. Die Reihe dieser Divisoren enthält dann alle, durch welche $p$ theilbar ist, und wenn man aus derselben diejenigen weglässt, welche äquivalent Eins sind, sowie diejenigen, welche andere Divisoren der Reihe als Theiler enthalten, so bleiben \emph{alle verschiedenen algebraischen Primdivisoren von $p$} übrig. Denn sie genügen den hierfür aufgestellten Kriterien, nämlich durch keinen anderen Divisor --- der ja ebenfalls ein Divisor von $p$ sein müsste --- theilbar und nicht äquivalent Eins zu sein. --- Für den Fall von Variabeln $\mathfrak{R}$ erfolgt, im Anschluss an das so eben für $\mathfrak{R}=1$ auseinandergesetzte Verfahren, die Bestimmung der irreductibeln Divisoren einer beliebigen irreductibeln, ganzen rationalen Grösse des Bereichs ganz analog, wie in \S~6 die Bestimmung der Elemente eines Fundamentalsystems gegeben worden ist.

Dividirt man einen aus einer Linearform gebildeten algebraischen Divisor der Gattung $\mathfrak{G}$ durch einen der in ihm enthaltenen algebraischen Divisoren, so ist der Quotient gemäss den am Ende des vorigen Paragraphen
\Folio{62}%
gegebenen Entwickelungen wieder ein solcher algebraischer Divisor; \emph{man gelangt daher durch fortgesetzte Division zur vollständigen Zerlegung eines algebraischen Divisors der Gattung $\mathfrak{G}$ in seine irreductibeln Divisoren, und diese ist auf Grund des Satzes} \S~16, V \emph{eine völlig bestimmte}. Es ist also im Besonderen auch jede irreductible ganze rationale Grösse des Bereichs als ein Product irreductibler algebraischer Divisoren der Gattung $\mathfrak{G}$ darstellbar, und zwar kommt darin dann und nur dann wenigstens einer der Primdivisoren mehrfach vor, wenn jene ganze rationale Grösse ein Theiler der Discriminante der Gattung ist (vgl. \S~25). Die \emph{verschiedenen} irreductibeln algebraischen Divisoren einer und derselben irreductibeln ganzen rationalen Grösse des Bereichs sollen „\emph{verbundene algebraische Divisoren}“ oder „\emph{Factoren}“ (divisores conjuncti)\footnote{Da der Ausdruck „conjugirt“ bereits seine bestimmte Bedeutung hat, musste für den neu auftretenden Begriff eine davon verschiedene Bezeichnung gewählt werden, und ich habe dafür in dem nächstverwandten und auch von \emph{Gauss} bei den Grössen $a+bi$ angewendeten Ausdruck „numeri conjuncti“ eine geeignete Bezeichnung zu finden geglaubt. Dass bei \emph{diesen} Grössen, wie auch bei den aus Wurzeln der Einheit gebildeten Zahlen, im Lateinischen der Ausdruck „numeri conjuncti“, im Deutschen und Französischen das Wort „conjugirt“ gebraucht wird, konnte keinen Gegengrund für jene Einführung bilden, weil in diesen Fällen --- wie überhaupt in allen Fällen, wo die Gattung keine conjugirten hat und also eine \emph{Galois}sche Gattung ist, --- die beiden unterschiedenen Begriffe selbst sich decken.} genannt werden, während nach der bereits oben (S.~50) getroffenen Festsetzung zwei algebraische Divisoren „\emph{conjugirte}“ (divisores conjugati) heissen, wenn die Elemente des einen die (im gewöhnlichen Sinne) conjugirten des anderen sind. Das Product der verschiedenen, verbundenen Divisoren eines irreductibeln, ganzen rationalen Factors $P$ der Discriminante der Gattung hat --- da ein solcher Factor $P$, wie eben erwähnt, mindestens einen der verbundenen Divisoren mehrfach enthält --- die Eigenschaft, dass es, zu einer gewissen Potenz erhoben, durch jene ganze rationale Grösse des Bereichs, welche mit $P$ bezeichnet ist, theilbar wird. --- Die Norm eines irreductibeln algebraischen Divisors ist der Potenz einer irreductibeln ganzen (rationalen) Grösse des Bereichs $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ äquivalent; der Exponent dieser Potenz soll die „Ordnung“ des irreductibeln Divisors bezeichnen. Für eine Gattung $n$\textsuperscript{ter} Ordnung ist daher die Summe der Ordnungen sämmtlicher verbundener irreductibler Divisoren einer irreductibeln ganzen rationalen Grösse gleich $n$, wenn diese nicht Theiler der Discriminante ist und also keinen der verbundenen algebraischen Divisoren mehrfach enthält.

\Folio{63}%
Im Falle $\mathfrak{R}=1$ lässt sich für jeden algebraischen Divisor der Gattung $\mathfrak{G}$ und der Art $\mathfrak{S}$ ein System solcher Zahlen aufstellen, die ein vollständiges Restsystem bilden. Die Anzahl der verschiedenen Zahlen dieses Systems ist der Norm des Divisors gleich oder äquivalent. Dies folgt, wenn es keine zu $\mathfrak{G}$ conjugirten Gattungen giebt, d.~h. wenn $\mathfrak{G}$ eine \emph{Galois}sche Gattung ist, unmittelbar daraus, dass erstens die Anzahl der Elemente eines Restsystems für ein Product von Divisoren stets gleich dem Producte der Zahlen ist, welche die Anzahl der Elemente für die einzelnen Divisoren bezeichnen, dass zweitens die Anzahl der Elemente für conjugirte Divisoren dieselbe ist, und dass drittens die Anzahl der Elemente eines Restsystems für einen Divisor $m$, wenn $m$ eine gewöhnliche Zahl bedeutet, offenbar gleich $m^n$ ist, da das Restsystem alsdann aus allen denjenigen Zahlen besteht, welche man erhält, wenn man den $n$ Coefficienten der Elemente eines Fundamentalsystems alle modulo $m$ incongruenten Werthe beilegt. Der allgemeine Satz über die Anzahl der Elemente eines Restsystems für eine \emph{beliebige} Gattung lässt sich aus dem für eine \emph{Galois}sche Gattung herleiten; er kann aber auch direct auf die besondere Art und Weise gegründet werden, wie sich für die Primdivisoren die Restsysteme aufstellen lassen. Mittels eben jenes Verfahrens, welches zur Aufstellung eines Fundamentalsystems einer Art und Gattung führt, lässt sich nämlich das Restsystem für einen Primdivisor $h$\textsuperscript{ter} Ordnung, dessen Norm $p^h$ ist, so aufstellen, dass alle Zahlen nur lineare Functionen von $h$ Elementen des Fundamentalsystems sind, und hieraus folgt dann, dass die Anzahl dieser in Bezug auf den Primdivisor incongruenten Zahlen genau $p^h$ ist.

\Unit{de19}

\begin{center}
\textbf{\S~19.}
\par
\textbf{Die ganzen algebraischen Zahlen und ihre Divisoren. Das \emph{Kummer}sche Princip der Aequivalenz.}
\end{center}

Die in \S~14 eingeführten, aus Linearformen gebildeten algebraischen Divisoren, deren Eigenschaften in den darauf folgenden Paragraphen entwickelt worden sind, genügen für den einfachsten Fall $\mathfrak{R}=1$ vollkommen, um die Theorie der aus dem Rationalitäts-Bereich hervorgehenden algebraischen Grössen, d.~h. also die Theorie der \emph{algebraischen Zahlen} zu erledigen. Man braucht nur noch jene Aequivalenz-Bestimmung, welche Herr \emph{Kummer} für seine idealen Divisoren aufgestellt hat, auf diese \emph{wirklichen} algebraischen Divisoren zu übertragen, um auch die Theorie der einzelnen besonderen
\Folio{64}%
„Arten“ (Species) von algebraischen Zahlen zu vervollständigen. Da jedoch für die algebraischen Divisoren schon oben (\S~15, VIII) eine Aequivalenz-Bestimmung gegeben worden ist, so erscheint es nothwendig bei der Anwendung des
\[
\text{\emph{„Kummerschen Princips der Aequivalenz“}}
\]
die neue „\emph{weitere} Aequivalenz“, welche durch die besondere „Art“ der behandelten algebraischen Zahlen bedingt wird, mittels der Zusatzbestimmung „relativ“ von jener \emph{engeren} „absoluten“ Aequivalenz zu unterscheiden.

Wenn zwei Divisoren $\varphi$ und $\psi$ die Eigenschaft haben, dass beide, mit einem und demselben Divisor $\chi$ multiplicirt, einem Divisor der Hauptclasse absolut äquivalent sind, so begründet dies eine speciell auf die „Art“ bezügliche „relative Aequivalenz“ der Divisoren $\varphi$ und $\psi$. An die Stelle der angegebenen Bedingung für die relative Aequivalenz kann auch \emph{die} gesetzt werden, dass zwei Divisoren der Hauptclasse, also zwei algebraische \emph{Grössen} $\eta,\theta$ existiren, welche zur festgesetzten Art gehören und für welche die Divisorenproducte $\theta\varphi$ und $\eta\psi$ absolut äquivalent sind, so dass sich der Quotient relativ äquivalenter Divisoren $\dfrac{\varphi}{\psi}$ durch den Quotienten ganzer algebraischer Grössen $\dfrac{\eta}{\theta}$, multiplicirt mit einem Quotienten primitiver Formen, darstellen lässt. Relativ äquivalente Divisoren sind also solche, die sich im Sinne der absoluten Aequivalenz nur durch Factoren von einander unterscheiden, welche ganze algebraische Grössen der festgesetzten Art sind, und es sind also absolut äquivalente Divisoren a fortiori relativ äquivalent.

Die Gesammtheit der einander relativ äquivalenten Divisoren ganzer algebraischer Grössen einer Art constituirt eine „\emph{Classe}“. Für den hier behandelten Fall der algebraischen Zahlen $(\mathfrak{R}=1)$ folgt nun unmittelbar nach der in \S~6 meiner Doctordissertation angewendeten Methode (vgl. das Citat in \S~14), dass die Anzahl der Classen endlich ist. Diese Methode beruht einzig und allein auf der Kenntniss der Anzahl der Elemente eines vollständigen Restsystems für einen complexen Modul, ob dieser nun --- wie eben in meiner Dissertation --- eine wirkliche gebrochene complexe Zahl, ob er ein Modulsymbol und zwar nach der \emph{Kummer}schen Theorie eine „ideale Zahl“ oder nach der \emph{Dedekind}schen ein „Ideal“ sei. Die allgemeine Anwendbarkeit jener Methode ist an sich einleuchtend; sie bildete den Ausgangspunkt meiner Untersuchungen über die allgemeineren complexen Zahlen, und ich hatte \emph{Dirichlet} schon \emph{vor} meiner Dissertation eine Arbeit
\Folio{65}%
übergeben, in welcher nach jener Methode die Endlichkeit der Anzahl der Multiplicatoren für die Darstellung von Zahlen als Normen ganzer complexer Zahlen bewiesen war, allerdings nur für solche complexe Zahlen, die als ganze ganzzahlige Functionen einer ganzen algebraischen Zahl definirt sind.

Bedeutet $N$ die der Norm irgend eines Divisors $\varphi$ (absolut) äquivalente ganze Zahl, bestimmt man ferner eine ganze Zahl $k$ gemäss der Bedingung
\[
k^n\leqq N<(k+1)^n,
\]
wo $n$, wie immer, die Ordnung der Gattung ist, und denkt man sich alle ganzen algebraischen Zahlen der Haupt-Art oder der Gattung gebildet, in denen die Coefficienten der $n$ Elemente eines Fundamentalsystems nur die Werthe $0,1,2,\ldots k$ haben, so müssen mindestens zwei darunter sein, welche für den Modul $\varphi$ einander congruent sind, da das gesammte Restsystem nur $N$, also weniger als $(k+1)^n$ Zahlen enthält. Es giebt daher ganze algebraische, durch den Divisor $\varphi$ theilbare Zahlen der Haupt-Art, deren Coefficienten sämmtlich ihrem absoluten Werthe nach kleiner als $k$\Slp{k65a} sind. Die Norm einer solchen Zahl ist kleiner als $M.N$, wenn $M$ so beschaffen ist, dass die Normen aller algebraischen Zahlen, bei denen die Coefficienten der Elemente echte Brüche sind, die Zahl $M$ nicht übersteigen. Hieraus folgt, dass die Anzahl der Divisoren-Classen endlich ist, und daraus wiederum, dass jeder Divisor zu einer gewissen Potenz erhoben, deren Exponent ein Theiler der Classenanzahl ist, ein Divisor der Hauptclasse wird. Diese Divisoren sind ganzen algebraischen Zahlen der Gattung $\mathfrak{G}$ absolut äquivalent; man kann also \emph{jeden} Divisor durch eine Wurzel aus einer ganzen algebraischen Zahl der Gattung $\mathfrak{G}$ darstellen, und es genügt schon eine endliche Anzahl von solchen ganzen algebraischen Zahlen höherer Gattung, um jeden algebraischen Divisor der Gattung $\mathfrak{G}$ durch ein Product einer dieser Zahlen und einer \emph{gebrochenen} algebraischen Zahl der Gattung $\mathfrak{G}$ auszudrücken. Sollen aber nur \emph{ganze} algebraische Zahlen zur Darstellung der algebraischen Divisoren einer Gattung $\mathfrak{G}$ verwendet werden, so kann dies freilich auf unendlich vielfache Weise geschehen, doch lässt die bezügliche Frage eine nähere Präcisirung zu. Zuvörderst sei bemerkt, dass das Hinzunehmen ganzer algebraischer Zahlen anderer Gattungen zum Zwecke der Darstellung der Divisoren von $\mathfrak{G}$ nur in einer besonderen Weise, nämlich multiplicatorisch, zu erfolgen hat. Dieses Hinzunehmen ist also eine gewisse beschränkte Weise des „Adjungirens“ und möge demgemäss, im Anschluss
\Folio{66}%
an \emph{Eisenstein}\footnote{Vergl. \emph{Crelle}s Journal Bd.~28 S.~318. Der Association der Formen, im Sinne \emph{Eisenstein}s, entspricht, nach der hier eingeführten Terminologie, in der Theorie einer bestimmten Species algebraischer Zahlen genau die Association algebraischer Divisoren.}, als ein „\emph{Associiren}“ bezeichnet werden. Da alle nur durch Einheiten von einander verschiedenen ganzen algebraischen Zahlen, als Divisoren, einander „absolut äquivalent“ sind, so kann jede associirte Zahl durch eine ihr absolut äquivalente ersetzt werden. Ferner sind bei Uebertragung der oben eingeführten Begriffsbestimmung zwei associirte Zahlen als relativ äquivalent zu bezeichnen, sobald sie sich nur durch Factoren von einander unterscheiden, welche Zahlen der Gattung $\mathfrak{G}$ sind. Wenn sich nun zunächst als zu associirende Zahlen gewisse Wurzeln aus ganzen algebraischen Zahlen der Gattung $\mathfrak{G}$ darbieten, so ist doch dabei zu beachten, dass diese --- wenn \emph{alle} Divisoren damit dargestellt werden sollen --- nicht in einer Gattung zusammengefasst werden können. Es tritt daher die Frage auf, ob es dennoch eine bestimmte Gattung $\Gamma$ giebt, welche zur Darstellung aller Divisoren genügt. Ist dies der Fall, so müssen sich alle jene Wurzeln aus unendlich vielen ganzen algebraischen Zahlen der Gattung $\mathfrak{G}$ durch Zahlen der Gattung $\Gamma$, multiplicirt mit Einheiten, darstellen lassen; diese Gattung $\Gamma$ muss also, in \emph{naturgemässer} Weise der Gattung $\mathfrak{G}$ associirt, den vollständigsten Aufschluss über alle Theilbarkeits-Fragen derselben geben. Aber nicht um das für die Behandlung der complexen Zahlen geeignetste \emph{Mittel} zu erlangen\footnote{Vergl. Herrn \emph{Dedekind}s Aufsatz „Sur la théorie des nombres entiers algébriques“ im Bulletin des Sciences mathématiques et astronomiques, $2^{\mathrm{me}}$ série, t.~I, 1 p.~83. S.~50 der Separatausgabe.} --- denn ich habe die in \S~14 eingeführte Darstellung der Divisoren, welche einer anderen Art von Association ihre Entstehung verdankt, von Anfang an als ein durchaus naturgemässes, äusserst werthvolles Mittel angesehen --- sondern weil es mir von vorn herein als ein erstrebenswerthes höchstes \emph{Ziel} der Theorie der algebraischen Zahlen erschien, habe ich mich bemüht, die Frage der \emph{zu associirenden Gattungen} zu ergründen. Auf die Wichtigkeit dieser Frage bin ich schon bei meiner ersten Beschäftigung mit den singulären Moduln der elliptischen Functionen aufmerksam geworden, und dieselbe fand sich alsdann bei der Erledigung der analogen Frage für algebraische Functionen einer Variabeln durch die \emph{Weierstrass}sche transcendente Darstellung der Primfunctionen bestätigt. Die Auffindung aller derjenigen Resultate in der Theorie der allgemeinen complexen Zahlen, welche in der Theorie der aus quadratischen Gleichungen entstehenden Zahlen oder also
\Folio{67}%
in der Theorie der binären quadratischen Formen ihr vollkommenes Analogon haben, bot --- sobald einmal die unzerlegbaren Divisoren in genügender Weise begrifflich fixirt und definirt waren --- keinerlei Schwierigkeiten dar, da die von \emph{Gauss} aufgestellten Principien mit Benutzung der \emph{Dirichlet}schen Methoden dazu vollständig ausreichten, und ich habe schon im Jahre 1858 in einer Arbeit über die allgemeinen complexen Zahlen eben jene Resultate entwickelt\footnote{Auf die erwähnte Arbeit bezieht sich die Stelle in der \emph{Kummer}schen Abhandlung über die allgemeinen Reciprocitätsgesetze: „\emph{Ich kann in Betreff dieser, so wie überhaupt der allgemeinen Sätze, welche allen Theorieen complexer Zahlen gemein sind, auch auf eine Arbeit von Herrn Kronecker verweisen, welche nächstens erscheinen wird, in welcher die Theorie der allgemeinsten complexen Zahlen, in ihrer Verbindung mit der Theorie der zerlegbaren Formen aller Grade, vollständig und in grossartiger Einfachheit entwickelt ist}“. (Abhandlungen der Königl. Akademie der Wissenschaften zu Berlin 1859 S.~57). Ich hatte dieselbe Arbeit schon im Sommer 1858 \emph{Dirichlet}, bei einer zu diesem Zwecke verabredeten Zusammenkunft in Ilsenburg, vorgelegt und deren Resultate näher erläutert.}. Nur für die Frage der Association der Gattungen gab es in früheren Untersuchungen nichts Analoges; es war ein ganz neues, überraschendes und interessantes Phänomen, als mir bei der Beschäftigung mit der complexen Multiplication der elliptischen Functionen (im Winter 1856) Gattungen algebraischer Zahlen vor die Augen traten, welche in der angegebenen Weise mit den Gattungen von Quadratwurzeln negativer ganzer Zahlen associirt sind. Eine solche der Gattung $\sqrt{-n}$ associirte Gattung $\Gamma$ liefert, wie ich schon in einer im Monatsbericht vom October 1857 abgedruckten Mittheilung hervorgehoben habe, die sämmtlichen, nach der \emph{Kummer}schen Bezeichnung, idealen Divisoren der Gattung $\sqrt{-n}$; ihre Ordnung ist gleich der Classenanzahl für die Gattung $\sqrt{-n}$, und es haben überhaupt alle tieferen, auf die Composition und Classeneintheilung bezüglichen Eigenschaften der Gattung $\sqrt{-n}$ in den elementaren Eigenschaften der associirten Gattung $\Gamma$, so zu sagen, ihr Abbild. Durch dieses Beispiel belehrt, glaubte ich meine Arbeiten über die complexen Zahlen nicht eher veröffentlichen zu sollen, als bis ich denselben durch Erledigung jener Frage den eigentlichen Abschluss zu geben vermöchte, und ich habe eben darum auch die im \emph{Kummer}schen Citat erwähnte Publication damals zurückgehalten. Aber ich habe mich nunmehr auf Grund anderweitiger Erwägungen (vergl. die Einleitung) um so eher dazu entschlossen, meine Methode der Behandlung der algebraischen Grössen und Zahlen hier zu entwickeln, als ich neuerdings, d.~h. im Anfang des vorigen Jahres, zur aprioristischen Erkenntniss,
\Folio{68}%
nämlich zu einer von der analytischen Entstehung unabhängigen Auffassung der Natur jener den Gattungen $\sqrt{-n}$ associirten Gattungen gelangt bin und damit Gesichtspunkte für das Studium der allgemeinen Frage dieser Art der Association gewonnen habe.

Das \emph{Kummer}sche Princip der Aequivalenz oder Classeneintheilung für die idealen Zahlen, welches im Anfange dieses Paragraphen erwähnt worden, ist für die Theorie der algebraischen Zahlen und in seiner weiteren Ausbildung auch für die allgemeine arithmetische Theorie der algebraischen Grössen von fundamentaler Bedeutung. Freilich lag es schon als Grundgedanke in der \emph{Gauss}schen Theorie der Composition der quadratischen Formen verborgen; aber eben diesen Gedankenkern aus der formalen Umhüllung, mit welcher ihn \emph{Gauss} umgeben hatte, herausgelöst und den etwas umständlichen Apparat mittels einer neuen Begriffsbestimmung entbehrlich gemacht zu haben, ist, was \emph{Kummer}s Einführung der idealen Zahlen den grossen und dauernden Werth verleiht. Die \emph{Kummer}sche, dem ursprünglichen abstracten Begriffe idealer Theiler adäquate \emph{Ausdrucksweise} passt freilich nicht für jene wirklichen Divisoren, sei es, dass sie in der Form von Brüchen, sei es, dass sie als associirte ganze Zahlen, sei es, dass sie, wie in \S~22, als associirte Formen erscheinen, aber die Idee des Idealen bleibt in der Anwendung des \emph{Kummerschen Aequivalenz-Princips} für die --- wie immer --- definirten Divisoren erhalten. Dieses Princip der Aequivalenz oder der Classeneintheilung bildet den ganzen eigentlichen und neuen Inhalt der Theorie der idealen Zahlen. Als \emph{Divisoren} hatte ich schon vorher in meiner Doctordissertation, sowie in allgemeineren oben erwähnten Untersuchungen, ideale Zahlen in der Form als wirkliche gebrochene Zahlen angewendet, und zwar, wie schon oben erwähnt, genau so, wie sie bei der \emph{Kummer}schen Definition gebraucht werden\footnote{Vgl. die \emph{Kummer}sche Abhandlung im 35.~Bande des \emph{Crelle}schen Journals S.~342. Die Theilbarkeit einer complexen Zahl $f(\alpha)$ durch einen Primfactor von $q$ ist daselbst mit Hülfe einer complexen Zahl $\psi(\eta)$, deren Norm die Primzahl $q$ nur in der ersten Potenz als Factor enthält, durch die Congruenz
\[
f(\alpha)\Psi(\eta)\equiv 0\ (\mathrm{mod.}\,q),\quad\text{wo}\quad\Psi(\eta)=\frac{N\psi(\eta)}{\psi(\eta)}\quad\text{ist,}
\]
definirt. Als \emph{Divisor} ist der so definirte ideale Primfactor von $q$ nichts Anderes als der Bruch $\dfrac{q}{\Psi(\eta)}$, und dieser geht in den Bruch $\dfrac{p}{\varphi(\varepsilon)}$ über, welcher in \S~6 meiner Doctordissertation als Modul eingeführt ist, wenn $p$ an die Stelle von $q$ gesetzt und die Periode mit $\varepsilon$, statt mit $\eta$, bezeichnet wird.}; aber die Idee, derartige
\Folio{69}%
Divisoren nun auch selbständig zu betrachten und eine Begriffsbestimmung der Aequivalenz daran zu knüpfen, lag von der Auffassung der Divisoren als solcher weit ab. Ich meinerseits habe bei meinen Arbeiten über complexe Zahlen in den Jahren 1843 bis 1846 zu einer solchen Erkenntniss nicht durchzudringen vermocht. Als ich dann später in den Jahren 1856 und 1857 durch das Studium der complexen Multiplication der elliptischen Functionen veranlasst wurde, auf meine früheren Untersuchungen über complexe aus Wurzeln beliebiger ganzzahliger Gleichungen $F(x)=0$ gebildete Zahlen zurückzukommen, konnte ich mich auf das bereits seit einem Jahrzehnt bekannte \emph{Kummer}sche Princip stützen und bediente mich bei dessen Anwendung zuerst jenes in \S~25 für allgemeine algebraische Grössen dargelegten Mittels der Zerlegung der \emph{Congruenz} $F(x)\equiv 0$ für die verschiedenen Primzahlmoduln zur Erklärung der Theilbarkeit durch einen idealen Primfactor oder Divisor. Die Darstellung der Divisoren mit Hülfe von Linearformen benutzte ich nur zum Uebergang von den „idealen“ Zahlen zu den zerlegbaren Formen. Die Schwierigkeit, welche die ausserwesentlichen Primfactoren der Discriminante --- die ich wegen dieses unregelmässigen Verhaltens damals als „irregulär“ bezeichnete --- bei der Zerlegung der Congruenz $F(x)\equiv 0$ darboten, suchte ich Anfangs dadurch zu beseitigen, dass ich andere Gleichungen derselben Gattung zu Grunde legte. Bald aber nahm ich zu jenem „methodischen Hülfsmittel der unbestimmten Coefficienten“ meine Zuflucht und legte, um jegliche Zufälligkeit der besonderen Wahl einer Gleichung auszuschliessen, eine „Fundamentalgleichung“ (vgl. \S~25), d.~h. eine solche Gleichung zu Grunde, deren $n$ Wurzeln lineare Functionen unbestimmter Grössen $u_1,u_2,\ldots u_n$ sind, und welche alle ganzzahligen Gleichungen der Gattung repräsentirt, sobald man sich für $u_1,u_2,\ldots u_n$ alle möglichen ganzen Zahlen gesetzt denkt.

So bildete die Aufstellung der „Fundamentalgleichungen“ den ursprünglichen Zweck einer Untersuchung, welche in ihrem Verlauf den richtigen \emph{Ausgangspunkt} der Theorie, die wahre allgemeine Form der complexen Zahlen zeigte und zugleich auf die Methode führte, durch Association von linearen Formen und Divisoren die \emph{Ziele} der Theorie „\emph{vollständig}“ und „\emph{auf die einfachste Weise}“ zu erreichen (vgl. \S~22).

Zur Begründung der Definition der relativen Aequivalenz gehört noch die Angabe eines Verfahrens, mittels dessen entschieden werden kann, ob zwei gegebene Divisoren äquivalent sind oder nicht. Die Frage der relativen
\Folio{70}%
Aequivalenz ist aber unmittelbar auf die Frage zurückzuführen, ob eine gegebene Zahl sich als Norm einer complexen Zahl darstellen lässt, und diese ist nach Ermittelung der Einheiten durch Discussion einer endlichen Anzahl von Normen complexer Zahlen zu erledigen.

\Unit{de20}

\begin{center}
\textbf{\S~20.}
\par
\textbf{Einführung von Divisoren-Systemen verschiedener Stufen.}
\end{center}

Die in \S~14 bis \S~17 enthaltenen Entwickelungen zeigen, dass auch für Gattungs-Bereiche $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, d.~h. auch wenn zwischen den Grössen $\mathfrak{R}$ algebraische Beziehungen statthaben, der grösste gemeinschaftliche Theiler je zweier ganzen rationalen Grössen des Bereichs, also jeder nothwendige Divisor --- ohne irgend welche Verallgemeinerung des Begriffes der Division und ohne irgend welche Uebertragung seiner eigentlichen Bedeutung --- in Wirklichkeit dargestellt werden kann. Der Uebergang aus der Sphäre der ganzen \emph{rationalen} Zahlen oder der ganzen \emph{rationalen} Functionen von Variabeln in die Sphäre der ganzen \emph{algebraischen} Grössen einer Gattung macht eben keine Erweiterung des Begriffes der Division erforderlich. Wohl aber zeigt sich eine solche Erweiterung als geboten, sobald man von den Bereichen, in denen keine Variable $\mathfrak{R}$ vorhanden ist, zu solchen mit Variabeln $\mathfrak{R}$, oder, falls von den Zahlen abgesehen wird, von Bereichen, wo nur eine Variable $\mathfrak{R}$ vorhanden ist, zu solchen mit zwei oder mehr Variabeln $\mathfrak{R}$ übergeht, während auch hier wieder der Schritt von den rationalen zu den algebraischen Grössen keinerlei neue Einführung nothwendig macht. \emph{Diese Erhaltung der Begriffsbestimmungen beim Uebergang vom Rationalen zum Algebraischen} war die Forderung, welche mir von vorn herein als leitendes Princip bei der Behandlung der algebraischen Grössen gedient hat.

Ganze rationale Functionen mehrerer Variabeln können, wenn sie zu Systemen von zwei oder mehreren Functionen zusammengefasst werden, zwar auch noch einen allen gemeinsamen Theiler haben, aber sie können überdies „\emph{Gemeinsames}“ haben, welches sich, wenn sämmtliche Functionen gleich Null gesetzt werden, als ein Gebilde von gewisser Ausdehnung oder als eine Zusammenfassung, ein „Complex“ mehrerer algebraischer Gebilde verschiedener Ausdehnung charakterisiren lässt. Dieses „Gemeinsame“ kann mit Hülfe der allgemeinen Eliminations-Theorie auch als eine Eigenschaft der Functionen selbst definirt werden, d.~h. ohne die Werthsysteme der
\Folio{71}%
Variabeln, wofür die Functionen gleichzeitig verschwinden, und die sich daran knüpfende Anschauungsweise zu benutzen, ohne also denjenigen „\emph{arithmetischen}“ Boden zu verlassen, der für alle Rationalitäts-Bereiche $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, wenn die Grössen $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$ nicht als veränderliche sondern als unbestimmte und in ihrer Unbestimmtheit zu erhaltende Grössen aufgefasst werden, derselbe ist, wie für den der gewöhnlichen rationalen Zahlen. Das Studium des einer beliebigen Anzahl von ganzen Functionen mehrerer Variabeln „Gemeinsamen“ war es, wodurch ich im Jahre 1865 zu einer erneuten Behandlung der Eliminations-Theorie geführt worden bin, und es hat sich dabei jene „Interpolationsformel für ganze Functionen mehrerer Variabeln\footnote{Vgl. meine Mittheilung im Monatsbericht der Akademie der Wissenschaften vom December 1865.}“ ergeben, welche die Bedeutung dessen, was als einer Anzahl von Functionen gemeinsam zu betrachten ist, in klares Licht treten liess. Die \emph{Lagrange}sche Interpolationsformel war bis dahin nur in der, so zu sagen, trivialen Weise verallgemeinert worden, dass eine ganze Function von \emph{mehreren} Variabeln $x_1,x_2,\ldots x_n$ aufgestellt wurde, welche vorgeschriebene Werthe annimmt, wenn der Variabeln $x_1$ einer der $\nu_1$ Werthe beigelegt wird, für welche $F_1(x_1)=0$ wird, der Variabeln $x_2$ einer der $\nu_2$ Werthe, für welche $F_2(x_2)=0$ wird, u.~s.~f. Aber bei dieser Weise der Verallgemeinerung zeigte sich weder irgend welche Schwierigkeit noch auch irgend welche Besonderheit; erst beim Wegfall der Beschränkung, die darin liegt, dass jede der Functionen $F$ nur \emph{eine} der Variabeln enthält, gewann die Frage an Interesse und die Lösung an Bedeutung. Soll nämlich eine ganze Function von $x_1,x_2,\ldots x_n$ gebildet werden, welche für die $m$ durch die $n$ Gleichungen
\[
F_i(x_1,x_2,\ldots x_n)=0 \tag*{\scriptsize$(i=1,2,\ldots n)$}
\]
definirten Werthsysteme
\[
x_1=\xi_{1k},\quad x_2=\xi_{2k},\quad\ldots\quad x_n=\xi_{nk} \tag*{\scriptsize$(k=1,2,\ldots m)$}
\]
$m$ vorgeschriebene Werthe annimmt, so bedarf man dazu --- genau wie im Falle, wo $n=1$ ist --- nur der Lösung der Aufgabe unter der speciellen Voraussetzung, dass $m-1$ der vorgeschriebenen Werthe Null sind. Eine ganze Function von $x_1,x_2,\ldots x_n$, welche für die $m-1$ Werthsysteme
\[
x_1=\xi_{1k},\quad x_2=\xi_{2k},\quad\ldots\quad x_n=\xi_{nk} \tag*{\scriptsize$(k=2,3,\ldots m)$}
\]
verschwindet, repräsentirt aber offenbar eine Verallgemeinerung des im Falle $n=1$ aus der Division von $F_1(x_1)$ durch $x_1-\xi_1$ hervorgehenden Resultats;
\Folio{72}%
mit der Herstellung einer solchen Function war daher diejenige Erweiterung des Begriffes der Division gegeben, welche beim Uebergang von ganzen Functionen einer Variabeln zu Functionen mehrerer Variabeln erfordert wird. Denkt man sich die Functionen $F_i$ als ganze homogene lineare Functionen von $x_1-\xi_{1k},\,x_2-\xi_{2k},\,\ldots$ dargestellt, so dass
\[
F_i=(x_1-\xi_{1k})F_{1i}^{(k)}+(x_2-\xi_{2k})F_{2i}^{(k)}+\cdots+(x_n-\xi_{nk})F_{ni}^{(k)}
\]
wird, so sind $F_{1i}^{(k)},\,F_{2i}^{(k)},\,\ldots$ ganze Functionen von $x_1,x_2,\ldots x_n$ und $\xi_{1k},\xi_{2k},\ldots \xi_{nk}$. Die Determinante
\[
\bigl|F_{hi}^{(1)}\bigr| \tag*{\scriptsize$(h,i=1,2,\ldots n)$}
\]
ist dann eine ganze Function von $x_1,x_2,\ldots x_n$ und $\xi_{11},\xi_{21},\ldots \xi_{n1}$, welche für die $m-1$ Werthsysteme
\[
x_1=\xi_{1k},\quad x_2=\xi_{2k},\quad\ldots\quad x_n=\xi_{nk} \tag*{\scriptsize$(k=2,3,\ldots m)$}
\]
verschwindet und daher unmittelbar zur Herstellung einer allgemeinen Interpolationsformel verwendet werden kann. Eben diese Determinante hat nun offenbar die Eigenschaft, dass sie, mit einem der Ausdrücke $x_i-\xi_{ik}$ multiplicirt, eine homogene lineare Function von $F_1,F_2,\ldots F_n$ ergiebt; an Stelle der Theilbarkeit durch eine ganze Function $F(x)$ --- im Falle einer Variabeln --- tritt also für den Fall von mehreren Variabeln \emph{die Darstellbarkeit als homogene lineare Function von mehreren ganzen Functionen $F(x_1,x_2,\ldots x_n)$}. Bei der Analogie mit der einfachen Division erscheint es wohl gerechtfertigt, zur Abkürzung der Ausdrucksweise, wie ich es in meinen Universitäts-Vorlesungen öfters gethan habe, das System der Elemente $F_1,F_2,\ldots F_n$ in Bezug auf die daraus gebildeten homogenen linearen Functionen als ein
\[
\text{\emph{Divisoren-System}\quad oder\quad\emph{Modulsystem }} n^{\mathrm{ter}}\ \text{\emph{Stufe}}\ (F_1,F_2,\ldots F_n)
\]
zu bezeichnen und der Congruenz
\[
G(x_1,x_2,\ldots x_n)\equiv 0\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n)
\]
die Bedeutung beizulegen, dass die ganze Function $G(x_1,x_2,\ldots x_n)$ sich als ganze homogene lineare Function von $F_1,F_2,\ldots F_n$ darstellen lässt, in welcher die Coefficienten ebenfalls ganze Functionen von $x_1,x_2,\ldots x_n$ sind. Jene Congruenz bezeichnet also das Bestehen einer Gleichung
\[
G(x_1,x_2,\ldots x_n)=\sum_{h=1}^{h=n} P_h(x_1,x_2,\ldots x_n)F_h(x_1,x_2,\ldots x_n),
\]
in welcher $P_1,P_2,\ldots P_n$ ganze Functionen der $n$ Variabeln $x$ bedeuten. Zwei Modulsysteme sind als „äquivalent“ zu betrachten, wenn jede Function
\Folio{73}%
des einen mit Beziehung auf das andere congruent Null ist. Die Aequivalenz
\[
(F_1,F_2,\ldots F_n)\sim(\Phi_1,\Phi_2,\ldots\Phi_n)
\]
ist demnach durch das System von Congruenzen
\[
F_h\equiv 0\ (\mathrm{modd.}\,\Phi_1,\Phi_2,\ldots\Phi_n),\quad
\Phi_h\equiv 0\ (\mathrm{modd.}\,F_1,F_2,\ldots F_n)
\tag*{\scriptsize$(h=1,2,\ldots n)$}
\]
definirt. Wird die Voraussetzung festgehalten, welche meinen Entwickelungen in der erwähnten Mittheilung vom Dec. 1865 zu Grunde liegt, nämlich dass die Discriminante des Gleichungssystems $F_1=0,\,F_2=0,\,\ldots\, F_n=0$ von Null verschieden ist, so ist nicht bloss das System der Gleichungen
\[
G(\xi_{1k},\xi_{2k},\ldots\xi_{nk})=0 \tag*{\scriptsize$(k=1,2,\ldots m)$}
\]
eine \emph{Folge} der Congruenz
\[
G(x_1,x_2,\ldots x_n)\equiv 0\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
sondern es geht auch umgekehrt diese Congruenz aus jenem System von Gleichungen hervor. Dies beruht darauf, dass sich die Resultante von $n+1$ ganzen Functionen von $n$ Variabeln als ganze homogene lineare Function der $n+1$ Functionen darstellen lässt. Denkt man sich nämlich die $n+1$ Functionen $F_0,F_1,\ldots F_n$ als \emph{vollständige} ganze Functionen von $x_1,x_2,\ldots x_n$, d.~h. als vollständige Ausdrücke der Dimensionen $\nu_0,\nu_1,\ldots\nu_n$ mit unbestimmten Coefficienten $c^{(0)},c^{(1)},\ldots c^{(n)}$, so ist die Resultante eine ganze ganzzahlige Function aller dieser Coefficienten $c$, welche verschwindet, sobald die Coefficienten $c$ irgend welche Werthe erhalten, wofür die $n+1$ Functionen $F$ gleichzeitig Null werden können. Ersetzt man nun in der Resultante die Coefficienten $c^{(k)}_{000\ldots}$, welche die von $x_1,x_2,\ldots x_n$ unabhängigen Glieder der Functionen $F_k$ bilden, durch die Differenzen $c^{(k)}_{000\ldots}-F_k$, so werden die $n$ Gleichungen $F=0$ identisch erfüllt, und es ist daher auch die Resultante \emph{identisch} gleich Null. Entwickelt man dieselbe nunmehr nach $F_1,F_2,\ldots F_n$, so gelangt man zu dem oben bezeichneten Satze, dass sich die Resultante ganzer Functionen als homogene lineare Function derselben darstellen lässt, und zwar so, dass die Coefficienten ganze Functionen von $x_1,x_2,\ldots x_n$ sind. Setzt man $F_0=x-(u_1x_1+u_2x_2+\cdots+u_nx_n)$, so wird die Resultante eine ganze Function von $x$. Wenn diese mit $F(x)$ bezeichnet wird, so ist also
\[
F(u_1x_1+u_2x_2+\cdots+u_nx_n)\equiv 0\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
und die \emph{Gleichung}
\[
F(u_1x_1+u_2x_2+\cdots+u_nx_n)=0
\]
\Folio{74}%
stellt die Resolvente des Gleichungssystems
\[
F_1=0,\quad F_2=0,\quad \ldots\quad F_n=0
\]
dar. Wenn man die Resultante der allgemeinen $n+1$ Functionen $F_0,F_1,\ldots F_n$, nachdem darin wie oben die Coefficienten $c^{(k)}_{000\ldots}$ durch die Differenzen $c^{(k)}_{000\ldots}-F_k$ ersetzt worden, nach einem beliebigen Coefficienten $c^{(i)}_{h_1,h_2,\ldots h_n}$, welcher mit $x_1^{h_1}x_2^{h_2}\ldots x_n^{h_n}$ multiplicirt ist, differentiirt, so erhält man eine identische Gleichung
\[
-R'x_1^{h_1}x_2^{h_2}\ldots x_n^{h_n}+\overline{R}=0,
\]
in welcher $R'$ die partielle Ableitung der Resultante nach $c^{(i)}_{000\ldots}$ und $\overline{R}$ die partielle Ableitung nach $c^{(i)}_{h_1,h_2,\ldots h_n}$ bedeutet. Dabei sind aber immer noch in $R'$ und $\overline{R}$ an Stelle der Coefficienten $c^{(k)}_{000\ldots}$, und zwar für alle $n$ Werthe $k=1,2,\ldots n$, die Differenzen $c^{(k)}_{000\ldots}-F_k$ zu denken. Lässt man nunmehr diese Differenzen wieder in die Coefficienten $c^{(k)}_{000\ldots}$ selbst übergehen, so geht jene Gleichung offenbar in eine Congruenz für das Modulsystem $(F_0,F_1,\ldots F_n)$ über, und für den obigen Fall $F_0=x-(u_1x_1+u_2x_2+\cdots+u_nx_n)$ resultirt daher eine Congruenz
\[
Px_1^{h_1}x_2^{h_2}\ldots x_n^{h_n}\equiv Q\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
in welcher $P$ und $Q$ ganze Functionen von $u_1x_1+u_2x\Sic{k74a}+\cdots+u_nx_n$ bedeuten. Wenn endlich $P_1(x)$ so bestimmt wird, dass für jede Wurzel der Gleichung $F(x)=0$
\[
P(x)P_1(x)=1
\]
wird, so ist
\[
P(x)P_1(x)\equiv 1\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
also
\[
x_1^{h_1}x_2^{h_2}\ldots x_n^{h_n}\equiv P_1(x)Q(x)\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
und es geht hieraus hervor, dass \emph{jede ganze Function von $x_1,x_2,\ldots x_n$ für das Modulsystem $(F_1,F_2,\ldots F_n)$ einer ganzen Function der einen linearen Verbindung $u_1x_1+u_2x_2+\cdots+u_nx_n$ congruent wird, und dass sich hierdurch jede Congruenz für dieses Modulsystem in eine solche für den einfachen Modul $F(x)$ verwandeln lässt}.

Die vorstehende Entwickelung, bei welcher \emph{allgemeine} Functionen $F_1,F_2,\ldots F_n$ zu Grunde gelegt worden, gilt auch noch für alle speciellen Functionen, sobald nur die Discriminante von Null verschieden ist; denn in diesem Falle ist $R'$ nicht mit der Resultante zugleich Null und also $P(x)$
\Folio{75}%
nicht congruent Null $\mathrm{modd.}\,F_1,F_2,\ldots F_n$. Unter der Voraussetzung, dass die oben mit $F(x)=0$ bezeichnete Resolvente des Gleichungssystems
\[
F_1=0,\quad F_2=0,\quad\ldots\quad F_n=0
\]
nicht gleiche Factoren enthält, kann also die Zerlegung der ganzen Function einer Variabeln $F(x)$ unmittelbar auf die „Zerlegung des Divisoren-Systems $(F_1,F_2,\ldots F_n)$“ übertragen werden, wenn man die einzelnen den verschiedenen Factoren der Resolvente entsprechenden Gleichungssysteme bildet. Sobald eines dieser Gleichungssysteme mehr als $n$ Gleichungen erfordert\footnote{Dass $n+1$ stets genügen, ist oben in \S~10 nachgewiesen worden.}, braucht man nur $n$ lineare Verbindungen mit unbestimmten Coefficienten einzuführen, um zu erschliessen, dass die ganze Function von $x$, welche --- gleich Null gesetzt --- die Resolvente bildet, congruent Null für ein Modulsystem ist, dessen (mehr als $n$) Elemente --- gleich Null gesetzt --- jene Gleichungen bilden. Ist nämlich $F(x)=\Phi(x)\Psi(x)$, ist ferner
\[
\begin{aligned}
\Phi(x)=0&\quad\text{die Resolvente des Gleichungssystems}\quad \Phi_1=0,\quad\Phi_2=0,\quad\ldots\quad\Phi_r=0,\\
\Psi(x)=0&\quad\text{die Resolvente des Gleichungssystems}\quad \Psi_1=0,\quad\Psi_2=0,\quad\ldots\quad\Psi_r=0,
\end{aligned}
\]
ist endlich $V(x,v_1,v_2,\ldots)=0$ die Resolvente von $n$ Gleichungen
\[
v_1\Phi_1+v_2\Phi_2+\cdots+v_r\Phi_r=0,\quad v'_1\Phi_1+v'_2\Phi_2+\cdots+v'_r\Phi_r=0,\quad\ldots\, .,
\]
und ebenso $W(x,w_1,w_2,\ldots)=0$ die Resolvente von $n$ Gleichungen
\[
w_1\Psi_1+w_2\Psi_2+\cdots+w_r\Psi_r=0,\quad w'_1\Psi_1+w'_2\Psi_2+\cdots+w'_r\Psi_r=0,\quad\ldots\, .,
\]
so ist $\Phi(x)$ der grösste von den unbestimmten Grössen $v$ unabhängige Theiler von $V(x,v_1,v_2,\ldots)$ und $\Psi(x)$ der grösste von den unbestimmten Grössen $w$ unabhängige Theiler von $W(x,w_1,w_2,\ldots)$. Ferner ist gemäss den obigen Darlegungen $V(x,v_1,v_2,\ldots)$ congruent Null für das Modulsystem
\[
(v_1\Phi_1+v_2\Phi_2+\cdots+v_r\Phi_r,\quad v'_1\Phi_1+v'_2\Phi_2+\cdots+v'_r\Phi_r,\quad\ldots\, .)
\]
also auch
\[
V(x,v_1,v_2,\ldots)\equiv 0\quad(\mathrm{modd.}\,\Phi_1,\Phi_2,\ldots\Phi_r);
\]
endlich ist, wenn die verschiedenen Coefficienten der Glieder $v_1^{k_1}v_2^{k_2}\ldots$ in $V(x,v_1,v_2,\ldots)$ mit $\Phi(x)P_1(x),\allowbreak{}\,\allowbreak{}\Phi(x)P_2(x),\,\ldots$ bezeichnet werden,
\[
\Phi(x)P_1(x)\equiv 0,\quad\Phi(x)P_2(x)\equiv 0,\quad\ldots\, .\qquad(\mathrm{modd.}\,\Phi_1,\Phi_2,\ldots\Phi_r)
\]
und daher, weil der Voraussetzung nach nicht alle Functionen $P(x)$ einen und denselben gemeinsamen Theiler haben und desshalb Functionen $Q(x)$ existiren, für welche
\Folio{76}%
\[
P_1(x)Q_1(x)+P_2(x)Q_2(x)+\cdots=1
\]
wird,
\[
\Phi(x)\equiv 0\quad(\mathrm{modd.}\,\Phi_1,\Phi_2,\ldots\Phi_r),
\]
und ebenso
\[
\Psi(x)\equiv 0\quad(\mathrm{modd.}\,\Psi_1,\Psi_2,\ldots\Psi_r).
\]
Das Gleichungssystem
\[
\Phi_i\Psi_k=0 \tag*{\scriptsize$(i,k=1,2,\ldots r)$,}
\]
welches aus $r^2$ Gleichungen besteht, wird offenbar nur erfüllt, wenn eines oder das andere der beiden Gleichungssysteme
\[
\Phi_k=0\quad\text{oder}\quad\Psi_k=0 \tag*{\scriptsize$(k=1,2,\ldots r)$}
\]
erfüllt wird, d.~h. also, wenn die Resolvente $\Phi=0$ oder $\Psi=0$ befriedigt wird. Die Functionen $\Phi$ und $\Psi$ haben aber der Voraussetzung nach keinen gemeinsamen Theiler, da $F(x)$ oder $\Phi(x)\Psi(x)$ keine gleichen Factoren enthält; es muss daher $\Phi\Psi=0$ oder $F=0$ die Resolvente des Gleichungssystems
\[
\Phi_i\Psi_k=0 \tag*{\scriptsize$(i,k=1,2,\ldots r)$}
\]
sein, ebenso wie diejenige des Gleichungssystems
\[
F_k=0 \tag*{\scriptsize$(k=1,2,\ldots r)$,}
\]
und die beiden Modulsysteme
\[
(\Phi_i\Psi_k)\quad\text{und}\quad(F_k) \tag*{\scriptsize$(i,k=1,2,\ldots r)$}
\]
sind demnach einander äquivalent. Hieraus geht als Regel für die Composition zweier Modulsysteme hervor, dass man die einzelnen Elemente des einen Systems mit je einem Elemente des anderen Systems zu multipliciren hat, um die sämmtlichen Elemente des componirten Systems zu erhalten.

Immer unter der Voraussetzung, dass die Discriminante von Null verschieden ist, muss der vorstehenden Darlegung gemäss das Modulsystem $(F_1,F_2,\ldots F_n)$ in ebensoviel „Factoren“ zerlegbar sein wie die Function $F(x)$. Es gilt daher auch für Functionen mehrerer Variabeln der Satz, dass eine ganze Function $G(x_1,x_2,\ldots x_n)$, wenn sie für irgend ein Werthsystem zugleich mit den $n$ ganzen Functionen $F_1,F_2,\ldots F_n$ verschwindet, nothwendig für das Modulsystem $(F_1,F_2,\ldots F_n)$ congruent Null sein muss, falls dieses irreductibel ist.

\Unit{de21}
\Folio{77}%

\begin{center}
{\large\bfseries \S\ 21.}\par
{\bfseries Die Eigenschaften der Divisoren-Systeme.}
\end{center}

Die im vorigen Paragraphen aus der Eliminations-Theorie entwickelten Begriffsbestimmungen beruhen einzig und allein darauf, dass auch bei der Betrachtung homogener linearer Functionen \emph{mehrerer} Elemente ganz ebenso von den Coefficienten abstrahirt wird, wie dies im Falle eines einzigen Elements durch die Construction des Congruenzbegriffes erfolgt und durch die \emph{Gauss}sche Bezeichnungsweise zum Ausdruck gebracht ist. Wenn man nun diese Begriffsbestimmungen in die allgemeine Sphäre eines \emph{beliebigen} Rationalitäts-Bereichs $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ überträgt, so gelangt man zu folgenden Definitionen, welche der arithmetischen Behandlung der ganzen rationalen Functionen von $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$, d.~h. also der ganzen rationalen Grössen eines beliebigen Bereichs zu Grunde zu legen sind, um eine erschöpfende Darlegung alles dessen geben zu können, was einer beliebigen Anzahl solcher Grössen $M_1,\ M_2,\ M_3,\ \ldots$ gemeinsam ist und also dem, im Falle $\mathfrak{R}=1$, allein vorhandenen, grössten gemeinschaftlichen Theiler einer beliebigen Reihe ganzer Zahlen $m_1,\ m_2,\ m_3,\ \ldots$ entspricht.

I.\quad Jede homogene lineare ganze Function von $M_1,\ M_2,\ M_3,\ \ldots$ mit ganzen, dem Bereich $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ angehörigen Coefficienten wird als „das Modulsystem $(M_1,M_2,M_3,\ldots)$ enthaltend“ oder auch als „congruent Null für dieses Modulsystem“ bezeichnet, und es ist
\[
M\equiv M'\quad(\mathrm{modd.}\,M_1,M_2,M_3,\ldots),
\]
wenn die Differenz $M-M'$ das Modulsystem $(M_1,M_2,M_3,\ldots)$ enthält. Bei der vollkommenen Analogie mit dem einfachen Falle, wo die Anzahl der Elemente des Systems gleich Eins ist, erscheint es auch unbedenklich, wie schon oben, die Bezeichnung „Divisoren-System“ an Stelle von „Modulsystem“ zu gebrauchen, welche jener Analogie unmittelbareren Ausdruck giebt.

II.\quad Ein Modulsystem $(M_1,M_2,\ldots)$ enthält ein anderes $(M'_1,M'_2,\ldots)$, wenn jedes Element des ersteren das Modulsystem $(M'_1,M'_2,\ldots)$ enthält. Wenn jedes der beiden Modulsysteme das andere enthält, so sind sie einander äquivalent, und dies wird durch: $(M_1,M_2,\ldots)\sim(M'_1,M'_2,\ldots)$ bezeichnet.

III.\quad Jede ein Modulsystem $(M_1,M_2,\ldots)$ enthaltende Grösse kann dessen Elementen hinzugefügt werden, und es kann ebenso jedes Element eines Modulsystems weggelassen werden, welches für das durch die übrigen gebildete Modulsystem congruent Null ist; d.~h. bei den angegebenen Veränderungen wird 
\Folio{78}%
das Modulsystem nur in ein äquivalentes transformirt. Wenn daher die Zahl Eins für ein Modulsystem $(M_1,M_2,\ldots)$ congruent Null ist, so ist dieses äquivalent Eins und also überhaupt kein Modulsystem im eigentlichen Sinne des Wortes.

IV.\quad Das zwei Modulsystemen $(M_1,M_2,\ldots)$, $(M'_1,M'_2,\ldots)$ gemeinsame, d.~h. in beiden zugleich enthaltene Modulsystem wird durch die Elemente beider gebildet, ist also durch das System $(M_1,M_2,\ldots,M'_1,M'_2,\ldots)$ repräsentirt, da offenbar \emph{jedes} in den beiden ersten zugleich enthaltene Modulsystem auch in diesem dritten enthalten ist.

V.\quad Ein Modulsystem $(M_1,M_2,\ldots)$, dessen einzelne Elemente durch die verschiedenen Producte von je zwei Elementen $M'_hM''_k$ zweier Modulsysteme $(M'_1,M'_2,\ldots)$, $(M''_1,M''_2,\ldots)$ gebildet werden, heisst „aus diesen beiden Systemen zusammengesetzt oder componirt“, und diese beiden Systeme sollen, wegen der Analogie der Composition mit der Multiplication, auch als „Factoren“ bezeichnet werden.

Der Ausdruck „Composition“ soll ohne Weiteres auf äquivalente Systeme übertragen und demnach auch jedes dem System $(M'_hM''_k)$ äquivalente System als aus den beiden Systemen $(M')$ und $(M'')$ componirt bezeichnet werden, so dass die Elemente des componirten Systems als \emph{bilineare} Functionen der beiderseitigen Elemente $M',\ M''$ mit ganzen dem Bereich angehörigen Coefficienten zu charakterisiren sind.

Ein Modulsystem $(M.M',M_1,M_2,\ldots)$ ist aus den beiden Systemen
\[
(M,M_1,M_2,\ldots),\quad (M',M_1,M_2,\ldots)
\]
zusammengesetzt, wenn das Modulsystem $(M,M')\sim 1$ ist, da dann stets je zwei bei der Composition entstehende Elemente $M_kM,\ M_kM'$ durch $M_k$ zu ersetzen sind.

VI.\quad Ein Modulsystem heisst irreductibel (oder ein Primmodulsystem), wenn es nicht aus zwei anderen zusammengesetzt ist, deren jedes ein Modulsystem im eigentlichen Sinne des Wortes ist.

VII.\quad Enthalten die Grössen $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$ nur genau $\mathfrak{n}-1$ von einander unabhängige variable oder unbestimmte Grössen $\mathfrak{R}',\ \mathfrak{R}'',\ \ldots\ \mathfrak{R}^{(\mathfrak{n}-1)}$, so giebt es Modulsysteme erster, zweiter, $\ldots$ $\mathfrak{n}$\textsuperscript{ter} „\emph{Stufe}“, und daher auch Modulsysteme, die aus solchen verschiedener Stufe zusammengesetzt sind. Die Modulsysteme $\mathfrak{m}$\textsuperscript{ter} Stufe sind an sich $\mathfrak{m}$-faltige Systeme und können nicht aus weniger als $\mathfrak{m}$ Elementen gebildet werden.

Bei der Zerlegung eines Modulsystems in seine den verschiedenen Stufen angehörigen Factoren ist genau so wie bei der Elimination zu
\Folio{79}%
verfahren, nur dass auch noch die Zahlengrössen zu beachten sind. Es ist zuerst der grösste gemeinsame Divisor (im engeren Sinne des \S\ 14), also der Divisor erster Stufe, aus allen Elementen herauszuheben; aus den vom grössten gemeinsamen Theiler befreiten Elementen sind nunmehr zwei lineare Functionen mit unbestimmten Coefficienten $U$ zu bilden, und alsdann ist für eine der Variabeln $\mathfrak{R}',\ \mathfrak{R}'',\ \ldots$ z.~B. für $\mathfrak{R}^{(\mathfrak{n}-1)}$ eine lineare Function aller mit unbestimmten Coefficienten $u$ einzuführen. Wird diese mit $\mathfrak{R}$ bezeichnet, so enthält die nach Elimination von $\mathfrak{R}^{(\mathfrak{n}-2)}$ aus jenen beiden linearen Functionen entstehende Resultante nur noch die $\mathfrak{n}-2$ Variabeln $\mathfrak{R},\ \mathfrak{R}',\ \ldots\ \mathfrak{R}^{(\mathfrak{n}-3)}$. Von dieser Resultante ist der grösste von den Grössen $U$ unabhängige Theiler, falls sie einen solchen hat, abzusondern, und es zerfällt alsdann das Modulsystem gemäss der unter No.~V gegebenen Vorschrift --- vorausgesetzt, dass die dort angegebene Bedingung erfüllt ist --- in zwei Systeme, von denen das eine dem abgesonderten, das andere dem übrig gebliebenen Theiler der Resultante entspricht. Das erstere bildet das gesammte in dem ursprünglichen enthaltene Modulsystem zweiter Stufe, während das andere nur noch Modulsysteme höherer Stufen enthalten kann. Mit diesem ist alsdann ebenso zu verfahren. --- Sind $\mathfrak{M}_1,\ \mathfrak{M}_2,\ \ldots$ die Elemente eines Modulsystems $\mathfrak{m}$\textsuperscript{ter} Stufe, und zwar eines solchen, welchem auch keine Systeme höherer Stufen beigemischt sind, so ist die Resultante von $\mathfrak{m}$ linearen Verbindungen mit unbestimmten Coefficienten $U$ eine ganze Function von $\mathfrak{R},\ \mathfrak{R}',\ \ldots\ \mathfrak{R}^{(\mathfrak{n}-\mathfrak{m}-1)}$ und von den unbestimmten Grössen $U$, für den Fall $\mathfrak{m}=\mathfrak{n}$ also \emph{nur} von diesen letzteren. Bezeichnet man nun den nach Absonderung des gesammten von den Grössen $U$ unabhängigen Factors verbleibenden Theil der Resultante mit $\mathfrak{N}$, so bilden jene $\mathfrak{m}$ linearen Verbindungen der Elemente $\mathfrak{M}$, dividirt durch $\mathfrak{N}$, die $\mathfrak{m}$ Elemente eines Divisoren-Systems $\mathfrak{m}$\textsuperscript{ter} Stufe, welches dem ursprünglichen aus beliebig vielen Elementen $\mathfrak{M}$ bestehenden System äquivalent ist. Dabei ist indessen vorausgesetzt, dass jener von der Resultante abgesonderte Factor aus lauter ungleichen Factoren besteht. Es ist ferner zu bemerken, dass die Resultante --- falls noch algebraische Grössen $\mathfrak{R}$ vorhanden sind --- immer mit Benutzung der bezüglichen Gleichung zu bilden ist.

Die angegebene Art, Modulsysteme $\mathfrak{m}$\textsuperscript{ter} Stufe aus nur $\mathfrak{m}$ Elementen zu bilden, ist vollkommen analog jener Art, einfache Divisoren mit Hülfe linearer Functionen in Bruchform darzustellen. Sollen nur ganze rationale Grössen des Bereichs zu Elementen des Systems verwendet werden, so
\Folio{80}%
genügt im Allgemeinen und zwar selbst bei natürlichen Rationalitäts-Bereichen nicht die der Stufenzahl gleiche Anzahl von Elementen, sondern es giebt auch Systeme, die mehr Elemente erfordern, ganz ähnlich wie es Gattungen algebraischer Grössen giebt, für welche die nothwendige Anzahl der Elemente des Fundamentalsystems die Ordnungszahl der Gattung übersteigt. Es erscheint daher angemessen, diejenigen irreductibeln Divisoren-Systeme, welche eine Darstellung durch eine der Stufenzahl gleiche Anzahl von Elementen gestatten, als zur „Hauptclasse“ gehörig zu bezeichnen. Alsdann gehören offenbar, wenn unter den Grössen $\mathfrak{R}$ keine von den übrigen algebraisch abhängige vorkommen, alle irreductibeln Divisoren erster Stufe zur Hauptclasse. Wenn ferner die Anzahl der Grössen $\mathfrak{R}$ gleich Eins ist, wenn also die ganzen ganzzahligen Functionen \emph{einer} unbestimmten Grösse $\mathfrak{R}'$ arithmetisch behandelt werden, so hat man noch Divisoren-Systeme zweiter Stufe zu betrachten, in denen eines der Elemente eine ganze Zahl, die übrigen aber ganze ganzzahlige Functionen von $\mathfrak{R}'$ sind. Diese Systeme sind also unmittelbar in solche zu zerlegen, bei denen die ganze Zahl die Potenz einer Primzahl $p^m$ ist, und die übrigen Elemente sind hiernach nur im Sinne der Congruenz für den Modul $p^m$ zu behandeln. Für $m=1$ wird alsdann ein solches Divisoren-System zweiter Stufe nach der aus der Theorie der Congruenzen bekannten Weise als Product irreductibler Systeme von zwei Elementen $(F(\mathfrak{R}'),p)$ dargestellt, wo $F(\mathfrak{R}')$ eine ganze nach dem Modul $p$ irreductible Function von $\mathfrak{R}'$ bedeutet. Diese Betrachtung zeigt die Theorie der höheren Congruenzen in einem neuen Lichte und bringt dieselbe mit ganz anderen zahlentheoretischen Gebieten in Verbindung. Es finden sich auch in dieser Theorie, sowohl in der von Herrn \emph{Dedekind} aus \emph{Gauss}' Nachlass publicirten Arbeit als in den \emph{Schönemann}schen früher veröffentlichten Aufsätzen die ersten Andeutungen von Divisoren-Systemen zweiter Stufe, wenngleich nur unter beschränkterem Gesichtspunkte. Die naturgemässe und weitreichende Unterscheidung der Modulsysteme nach ihren verschiedenen Stufen, die Sonderung der in \emph{Wahrheit} mehrfaltigen Divisoren-Systeme von denjenigen, die nur einfache Divisoren vertreten, konnte sich erst bei der arithmetischen Behandlung ganzer Functionen \emph{mehrerer} Variabeln ergeben, und über diese ist bisher meines Wissens nichts bekannt gemacht worden. Wohl beruhen auch die \emph{Dedekind}schen, nur den Fall $\mathfrak{R}=1$ betreffenden Entwickelungen --- nach der hier angenommenen Terminologie ausgedrückt --- wesentlich auf der Betrachtung ganzer homogener linearer Functionen
\Folio{81}%
mehrerer Elemente mit ganzen, dem Rationalitäts-Bereich angehörigen Coefficienten, also implicite auch auf der Betrachtung von „Divisoren-Systemen“; aber es sind dies --- da bei algebraischen Zahlen überhaupt nur Divisoren erster Stufe vorhanden sind --- doch nur solche, die die Stelle einfacher Divisoren vertreten. Ueberdies liegt grade darin, dass bei der \emph{Dedekind}schen Auffassung die homogene lineare Function selbst, bei der meinigen aber das System der Elemente derselben als Divisoren-System den Ausgangspunkt bildet, noch eine gedankliche Verschiedenheit. In der That stellt Herr \emph{Dedekind}, die Abweichung von der \emph{Kummer}schen Auffassung selbst hervorhebend, den Inbegriff der durch einen idealen Divisor theilbaren wirklichen Zahlen an die Spitze der Entwickelung, während meine Begriffsbestimmungen von jeher, sowohl vor der Einführung der \emph{Kummer}schen idealen Divisoren als nachher, in Uebereinstimmung mit der \emph{Kummer}schen Gedankenrichtung auf die Erhaltung des Divisoren-Begriffes selbst zielten. Und dafür war gerade in den Elementen der homogenen linearen Functionen, wie sie bei der Behandlung von Functionen mehrerer Variabeln mit Nothwendigkeit an Stelle dessen auftraten, was der Divisor bei Functionen einer einzigen Variabeln ist, ein deutlicher Fingerzeig gegeben.

Divisoren-Systeme, welche die Stelle einfacher Divisoren vertreten, also nicht selbst Systeme höherer Stufe sind, können ebenso wie die gebrochenen Divisoren als Mittel der Untersuchung verwendet werden, aber die obige Zusammenfassung in Linearformen entspricht begrifflich und formal dem Zwecke am Besten. Die Beziehung der verschiedenen Darstellungsweisen der Divisoren lässt sich an den \emph{Kummer}schen idealen Zahlen am Einfachsten erläutern. Sind nämlich nach den \emph{Kummer}schen Bezeichnungen $\varphi(\alpha)$ und $\psi(\alpha)$ zwei äquivalente ideale Zahlen, die beide, mit derselben idealen Zahl $f(\alpha)$ multiplicirt, die wirklichen Zahlen $\Phi(\alpha)$ und $\Psi(\alpha)$ ergeben, und sind je zwei der drei idealen Zahlen ohne gemeinsamen Theiler, so kann offenbar der Bruch
\[
\frac{\Phi(\alpha)}{\Psi(\alpha)}\quad\text{an Stelle des idealen Moduls}\quad\varphi(\alpha),
\]
und das Divisoren-System
\[
(\Phi(\alpha),\Psi(\alpha))\quad\text{an Stelle des idealen Moduls}\quad f(\alpha)
\]
verwendet werden. Dieses System von zwei Elementen ist aber nicht ein Modulsystem \emph{zweiter Stufe}, da es nach der in \S\ 14 dargelegten Weise, wenn
\[
\mathrm{Nm}(u\Phi(\alpha)+v\Psi(\alpha))=\mathrm{Nm}\,f(\alpha).F(u,v)
\]
\Folio{82}%
ist, durch den einfachen Divisor
\[
\frac{u\Phi(\alpha)+v\Psi(\alpha)}{F(u,v)}
\]
ersetzt werden kann. Indessen lässt sich doch auch ein Ursprung jenes Divisoren-Systems von zwei Elementen in einem eigentlichen Modulsystem zweiter Stufe nachweisen. Bezeichnet man nämlich mit $X(x)=0$ die irreductible Gleichung, welcher $\alpha$ genügt, so kommen in der arithmetischen Theorie der ganzen ganzzahligen Functionen von $x$ Divisoren-Systeme zweiter Stufe mit in Betracht, in denen $X(x)$ eines der Elemente ist. Alle diese besonderen Systeme sind, von einem anderen Gesichtspunkte aus betrachtet, Gegenstand der Theorie der complexen aus $\alpha$ gebildeten Zahlen, und die Zerlegung dieser Systeme in ihre irreductibeln Factoren stimmt mit der Zerlegung der complexen Zahlen in ihre idealen Primfactoren vollkommen überein (vgl. \S\ 25). Das Verhältniss der einzelnen Theorieen complexer Zahlen zu der arithmetischen Theorie der ganzen ganzzahligen Functionen einer Variabeln, in der sie sämmtlich inbegriffen sind, lässt sich --- wie überhaupt die besondere Natur der Modulsysteme höherer Stufen --- am Deutlichsten darlegen, wenn die oben mit $\mathfrak{n}-1$ bezeichnete Anzahl der unabhängigen Variabeln $\mathfrak{R}$ grösser als Eins genommen wird. Nimmt man z.~B. $\mathfrak{n}=4$ und denkt sich die drei Variabeln $\mathfrak{R}$ als irgend welche Coordinaten des Raumes, so sind die Divisoren erster Stufe entweder Zahlen oder ganze Functionen der Coordinaten, deren Verschwinden also Flächen repräsentirt. Unter den Divisoren-Systemen zweiter Stufe kommen hier solche vor, bei denen überhaupt nicht die sämmtlichen Elemente gleichzeitig verschwinden können und eines der Elemente als eine Zahl gewählt werden kann, aber auch solche, bei denen das gleichzeitige Verschwinden sämmtlicher Elemente eine Curve repräsentirt; unter den Modulsystemen dritter Stufe sind solche, die in ähnlicher Weise Punktsysteme darstellen. In die Hauptclasse jener Divisoren-Systeme zweiter Stufe gehören dann diejenigen Curven, welche den vollständigen Durchschnitt von zwei Flächen bilden, und man findet hierbei in überraschender Weise einen höheren Gesichtspunkt, von welchem aus die Frage der Darstellung ganzer Zahlen als Normen complexer Zahlen mit der Frage der isolirten Darstellung geometrischer Gebilde in der unmittelbarsten Beziehung erscheint. Endlich zeigt sich die Analogie jenes oben berührten Verhältnisses der arithmetischen Theorie der ganzen ganzzahligen Functionen einer Variabeln zu den einzelnen Theorieen complexer Zahlen für den Fall
\Folio{83}%
$\mathfrak{n}=4$ z.~B. in dem Verhältnisse der analytischen Geometrie des Raumes zu den einzelnen „Geometrieen“ auf besonderen algebraischen Flächen.

Die vorstehenden Entwickelungen enthalten nur die Einführung, keineswegs aber eine erschöpfende Behandlung der Modulsysteme höherer Stufen. So ist oben die Zerlegung solcher Modulsysteme nicht ganz allgemein sondern nur unter gewissen Einschränkungen erfolgt, deren Beseitigung vorbehalten bleiben muss. Die Erläuterung der hierbei auftretenden Fragen lässt sich schon an den einfachsten Fall der Divisoren-Systeme zweiter Stufe für den Fall einer einzigen Variabeln $\mathfrak{R}'$ anknüpfen, und es bietet sich dabei zugleich die Möglichkeit, die Besonderheiten der Divisoren-Systeme höherer Stufen im Vergleich mit den einfachen Divisoren principiell darzulegen. Setzt man die Variable $x$ an Stelle von $\mathfrak{R}'$, so kommen in der Theorie der ganzen ganzzahligen Functionen von $x$ die Divisoren-Systeme zweiter Stufe
\[
(x,p),\quad (x^2,px,p^2),\quad (x^2+p,p^2),\quad (x,pq)
\]
vor, wo $p$ und $q$ zwei verschiedene ungerade Primzahlen bedeuten sollen. Die drei letzten Modulsysteme enthalten offenbar das erste, und das zweite und vierte lässt sich auch als das Product je zweier Factoren darstellen, von denen der eine $(x,p)$ ist; denn es ist in der That
\[
(x^2,px,p^2)\sim(x,p)^2,\quad (x,pq)\sim(x,p)(x,q),
\]
da $(x^2,px,qx,pq)\sim(x,pq)$ wird. Aber das dritte Modulsystem $(x^2+p,p^2)$ ist, obgleich das erste im Sinne der oben gegebenen Definition „enthaltend“, doch zugleich der bezüglichen oben entwickelten Begriffsbestimmung nach unzerlegbar; es enthält also das erste System nicht in der Weise, wie eine gewöhnliche Zahl einen ihrer Divisoren enthält, sondern etwa in der Weise, wie ein Gattungs-Bereich höherer Ordnung einen von niederer Ordnung enthält. Dieses von den Gesetzen der gewöhnlichen Theilbarkeit abweichende Verhalten bildet eine Besonderheit der Modulsysteme höherer Stufen. Behandelt man auch die Divisoren erster Stufe als Divisoren-\emph{Systeme}, so muss nachgewiesen werden, dass sie eben diese Besonderheit \emph{nicht} haben. Dies ist auch Herrn \emph{Dedekind} nicht entgangen; in seiner höchst sorgfältigen und scharfsinnigen Art der Deduction, die bei seinen ganz abstracten Begriffsbestimmungen ebenso nothwendig als bewundernswerth erscheint, hat er in \S\ 172 seiner „allgemeinen Zahlentheorie“\footnote{Vorlesungen über Zahlentheorie, III. Auflage, Braunschweig 1879. Supplement XI. S.~521.} den erwähnten Umstand ausdrücklich hervorgehoben.

\Unit{de22}
\Folio{84}%

\begin{center}
{\large\bfseries \S\ 22.}\par
{\bfseries Die ganzen algebraischen Formen der verschiedenen Stufen; ihre absolute Aequivalenz; ihre Zerlegung in irreductible Factoren.}
\end{center}

Für irgend einen Rationalitäts-Bereich oder eigentlich Integritäts-Bereich $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, sei es ein natürlicher oder ein Gattungs-Bereich, ist nach der obigen Definition (\S\ 15, III) eine Form des Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ \emph{primitiv}, wenn ihre Coefficienten keinen gemeinsamen Theiler haben. Aber nach den Ergebnissen der in \S\S\ 20 und 21 gegebenen Entwickelungen bedeutet diese Bedingung nur, dass die Coefficienten keinen gemeinsamen Theiler \emph{erster Stufe} haben sollen. Während also durch die in \S\ 15, III aufgestellte Bedingung eine Form nur in Beziehung auf Divisoren erster Stufe primitiv wird, ist nunmehr mit Hülfe der Entwickelungen in den beiden vorhergehenden Paragraphen der Begriff des „Primitiven“ enger zu fassen, und
\begin{quote}
eine \emph{eigentlich} primitive Form ist dadurch zu charakterisiren, dass ihre Coefficienten überhaupt keinen Divisor irgend einer Stufe mit einander gemein haben sollen.
\end{quote}

Der Einfachheit halber sind hier bei dem Ausdruck „Form“ die Beiwörter „ganz“ und „algebraisch“ weggelassen worden, und dies soll auch weiter in diesem Paragraphen geschehen, weil keinerlei Unklarheit dadurch entstehen kann. Ist $F$ eine Form des Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ mit den Unbestimmten $u',\ u'',\ u''',\ \ldots$, und sind $U',\ U'',\ U''',\ \ldots$ die verschiedenen Producte von Potenzen der Unbestimmten $u',\ u'',\ u''',\ \ldots$ in der Entwickelung von $F$, so dass
\[
F=M'U'+M''U''+M'''U'''+\cdots
\]
ist, wo die Coefficienten $M$ „ganze“ Grössen des Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ sind, so ist die Bedingung dafür, dass $F$ eigentlich primitiv sei, die Aequivalenz
\[
(M',M'',M''',\ldots)\sim 1,
\]
nach den in \S\ 21 gegebenen Begriffsbestimmungen. Eine Form ist also eigentlich primitiv, wenn das Modulsystem, dessen Elemente durch ihre Coefficienten gebildet werden, äquivalent Eins ist. Die hierbei hervortretende Beziehung der beiden Betrachtungsweisen, nämlich der einen, wonach die Grössen $M$ ganz abstract als Elemente eines Systems betrachtet, und der anderen, wonach sie als Coefficienten einer Form zur Construction eines concreten Grössengebildes verwendet werden, soll nun zur Uebertragung der in \S\ 21 enthaltenen Definitionen auf die Formen leiten, deren Coefficienten die Grössen $M$ sind.

\Folio{85}%
I.\quad Eine Form soll als eine andere Form „\emph{enthaltend}“ bezeichnet werden, wenn das Coefficienten-System der letzteren in dem der ersteren (nach der in \S\ 21, II gegebenen Bestimmung) enthalten ist.

II.\quad Ist die Form $F$ in der Form $F_0$, aber auch umgekehrt $F_0$ in $F$ enthalten, so sind die beiden Formen einander „absolut äquivalent“ (vgl. \S\ 21, II).

III.\quad Jede eigentlich primitive Form ist absolut äquivalent Eins.

IV.\quad Die Form $uF+F_0$, welche durch eine lineare Verbindung von irgend zwei Formen $F$ und $F_0$ mit dem unbestimmten Coefficienten $u$ entsteht, ist in jeder der beiden Formen $F$ und $F_0$ enthalten, und bildet deren grössten gemeinsamen Inhalt (vgl. \S\ 21, IV).

Ist daher $F$ in $F_0$ enthalten, so ist $F$ der Form $uF+F_0$ absolut äquivalent.

V.\quad Eine Form, welche durch wirkliche Multiplication von zwei anderen Formen entsteht, und jede einem solchen Product zweier Formen äquivalente Form soll auch, im Anschluss an die in \S\ 21, V eingeführte Ausdrucksweise, die aus den beiden ersten zusammengesetzte oder componirte Form genannt werden.

VI.\quad Eine Form wird als „\emph{nicht zerlegbar}“, „\emph{irreductibel}“ oder als „\emph{Primform}“ bezeichnet, wenn sie keinem Producte von zwei \emph{nicht primitiven} Formen des festgesetzten Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ äquivalent ist (vgl. \S\ 21, VI).

VII.\quad Enthalten die Grössen $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$ nur genau $\mathfrak{n}-1$ von einander unabhängige Variable $\mathfrak{R}',\ \mathfrak{R}'',\ \ldots\ \mathfrak{R}^{(\mathfrak{n}-1)}$, so giebt es Formen erster, zweiter, $\ldots$ $\mathfrak{n}$\textsuperscript{ter} Stufe und auch Formen, die aus solchen verschiedener Stufen zusammengesetzt sind (vgl. \S\ 21, VII).

Formen zweiter oder höherer Stufe und überhaupt solche, die keine Formen erster Stufe enthalten, sind zwar in dem früheren, weiteren Sinne primitiv, aber \emph{uneigentlich} primitiv, und diese Eigenschaft des „uneigentlich Primitiven“ ist offenbar, wie die Formen selbst, verschieden „abgestuft“.

Formen $\mathfrak{m}$\textsuperscript{ter} Stufe bestehen aus $\mathfrak{m}$ oder mehr Gliedern; diejenigen, welche nicht mehr als $\mathfrak{m}$ Glieder haben, deren Coefficienten-System also auch nur aus $\mathfrak{m}$ Elementen besteht, bilden nebst allen, die solchen Formen äquivalent sind, die Hauptclasse. In natürlichen Rationalitäts-Bereichen sind sämmtliche Formen erster Stufe
\Folio{86}%
zur Hauptclasse gehörig, nicht aber alle Formen höherer Stufe (vgl. \S\ 21).

VIII.\quad Verschiedene Formen mit \emph{denselben Coefficienten} sind einander absolut äquivalent, da die oben (unter I und II) gegebenen Definitionen überhaupt nur auf die Coefficienten der Form Bezug nehmen.

Jede Form ist also einer \emph{linearen} absolut äquivalent.

IX.\quad Ist eine homogene lineare Form $F$ in einer anderen $F_0$ enthalten, so lässt sich die erstere in die letztere dadurch transformiren, dass für die Unbestimmten von $F$ Formen des Bereichs substituirt werden; diese Formen sind selbst linear, sobald auch $F_0$ eine lineare Form ist. In diesem Falle lässt sich also die enthaltene lineare Form $F$ in die enthaltende Form $F_0$ durch eine lineare Substitution mit \emph{ganzen} Coefficienten transformiren, und es ist dies zugleich eine \emph{hinreichende} Bedingung für das Enthalten-Sein von $F$ in $F_0$.

Die „lineare Substitution“ bezieht sich natürlich auf die \emph{Unbestimmten} der Formen, und unter „ganzen“ Coefficienten sind solche zu verstehen, welche ganze rationale Functionen von $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$, also \emph{ganze} Grössen des Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ sind. Als Corollar des Satzes IX muss noch der Satz hervorgehoben werden:

X.\quad Aequivalente homogene lineare Formen sind durch Substitutionen mit ganzen Coefficienten in einander transformirbar.

Wenn die Formen $F,\ F_0$ beziehungsweise die Elemente $M,\ M_0$ haben und also
\[
\tag{$A$}
F_0=\sum_h M_0^{(h)}u_0^{(h)},\quad F=\sum_k M^{(k)}u^{(k)}
\qquad {\scriptstyle(h=1,2,\ldots;\ k=1,2,\ldots)}
\]
ist, so bestehen gemäss der Definition I Relationen
\[
\tag{$B$}
M_0^{(h)}=\sum_k C_{hk}M^{(k)}
\qquad {\scriptstyle(h=1,2,\ldots;\ k=1,2,\ldots)}.
\]
Es wird also
\[
\tag{$C$}
F_0=\sum_h\sum_k C_{hk}M^{(k)}u_0^{(h)}
\qquad {\scriptstyle(h=1,2,\ldots;\ k=1,2,\ldots)},
\]
und die Form $F$ wird demzufolge durch die Substitution
\[
\tag{$\overline{C}$}
u^{(k)}=\sum_h C_{hk}u_0^{(h)}
\qquad {\scriptstyle(h=1,2,\ldots;\ k=1,2,\ldots)}
\]
in die Form $F_0$ transformirt, wie es in dem mit IX bezeichneten Satze ausgesprochen ist.

Da nach \S\ 14 oder \S\ 17, $\mathrm{II}'$ jedes Element $M$ durch den aus $F$ gebildeten algebraischen Divisor theilbar ist, so hat, wie die Gleichung $(C)$
\Folio{87}%
zeigt, auch die Form $F_0$ diese Eigenschaft, d.~h. es ist
\[
\tag{$D$}
\mathrm{Fm}(M'u'+M''u''+M'''u'''+\cdots).F_0\equiv 0\quad (\mathrm{mod.}\,F).
\]
Die Form $F$ charakterisirt sich als reine Form erster Stufe dadurch, dass die mit $\mathrm{Fm}(M'u'+M''u''+M'''u'''+\dots)$ bezeichnete Form eigentlich primitiv ist, da sonst die Norm von $F$ ausser dem Divisor erster Stufe, welchen alle ihre Coefficienten mit einander gemein haben, noch Divisoren-Systeme höherer Stufen enthält. Wenn also eine solche Form $F$ durch eine lineare Substitution mit ganzen Coefficienten in $F_0$ transformirt werden kann, so ist die Form $F_0$, multiplicirt mit einer eigentlich primitiven Form, durch $F$ theilbar. Es lässt sich aber auch andererseits jene Transformirbarkeit aus dem, was sich hier als Consequenz ergeben hat, ableiten, wie jetzt gezeigt werden soll.

Es seien $E,\ F,\ F_0$ lineare oder nicht lineare Formen des Bereichs, und zwar $E$ eine \emph{eigentlich} primitive Form und $F_0$ eine \emph{reine Form erster Stufe}; es sei ferner
\[
F_0=\sum_i M_0^{(i)}U_0^{(i)},\quad F=\sum_k M^{(k)}U^{(k)},
\]
wo $U_0^{(i)},\ U^{(k)}$ Producte von Potenzen der Unbestimmten der Formen bedeuten. Nun soll angenommen werden, dass die Congruenz
\[
\tag{$E$}
EF_0\equiv 0\quad(\mathrm{mod.}\,F)
\]
bestehe, so dass also auch $F$ eine reine Form erster Stufe sein muss. Die angenommene Congruenz kann nach den in \S\ 14 eingeführten Bezeichnungen auch in folgender Weise dargestellt werden:
\[
\tag{$E'$}
E.\mathrm{Fm}(M'_0U'_0+M''_0U''_0+\cdots).\mathrm{mod}\,[M'_0U'_0+M''_0U''_0+\cdots]\equiv 0\quad(\mathrm{mod.}\,F),
\]
und hierbei ist $\mathrm{Fm}(M'_0U'_0+M''_0U''_0+\cdots)$ eine \emph{eigentlich} primitive Form, weil $F_0$ als reine Form erster Stufe vorausgesetzt worden ist. Auch das Product $E.\mathrm{Fm}(M'_0U'_0+M''_0U''_0+\cdots)$ ist also eine eigentlich primitive Form, und diese möge, nach den Producten von Potenzen der Unbestimmten entwickelt, gleich $L'V'+L''V''+L'''V'''+\cdots$ sein. Alsdann geht die Congruenz $(E')$ in
\[
\mathrm{mod}\,[M'_0U'_0+M''_0U''_0+\cdots].\sum_h L^{(h)}V^{(h)}\equiv 0\quad(\mathrm{mod.}\,F)
\]
über. Da auf Grund jenes zweiten Fundamentalsatzes (\S\ 17, II oder $\mathrm{II}'$) jedes Element der Form $F_0$ durch $\mathrm{mod}\,[M'_0U'_0+M''_0U''_0+\cdots]$ theilbar ist, so ergiebt sich für jedes dieser Elemente $M_0^{(i)}$ die Congruenz
\[
M_0^{(i)}\sum_h L^{(h)}V^{(h)}\equiv 0\quad(\mathrm{mod.}\,F),
\]
aus welcher die Congruenzen nach dem \emph{Modulsystem} der Coefficienten von $F$
\[
M_0^{(i)}L^{(h)}\equiv 0\quad(\mathrm{modd.}\,M',\ M'',\ M''',\ldots)
\]
\Folio{88}%
und endlich, da das Modulsystem $(L',\ L'',\ L''',\ldots)$ äquivalent Eins ist, die Congruenzen
\[
M'_0\equiv 0,\quad M''_0\equiv 0,\quad M'''_0\equiv 0,\quad\ldots\qquad(\mathrm{modd.}\,M',\ M'',\ M''',\ldots)
\]
hervorgehen. Diese Congruenzen enthalten die nothwendige und hinreichende Bedingung dafür, dass die Form $F$ in $F_0$ enthalten und also $F$ in $F_0$ durch eine Substitution mit ganzen Coefficienten transformirbar ist.

Aus der vorstehenden Entwickelung ergiebt sich, dass für reine Formen erster Stufe die obige Definition IX durch folgende ersetzt werden kann:

$\mathrm{IX}'$.\quad Eine Form $F$ ist in $F_0$ enthalten, wenn eine eigentlich primitive Form $E$ existirt, für welche das Product $EF_0$ wirklich durch $F$ theilbar wird.

Für den Fall, dass diese Beziehung der beiden Formen eine gegenseitige ist, sind dieselben äquivalent, und man gelangt somit zu der neuen Aequivalenz-Bestimmung:

$\mathrm{X}'$.\quad Zwei Formen sind absolut äquivalent, wenn sie sich nur durch Factoren von einander unterscheiden, welche eigentlich primitive Formen sind.

Von den beiden verschiedenen Aequivalenz-Bestimmungen X und $\mathrm{X}'$ ist die erstere auf die Transformation, die letztere auf die Composition der Formen gegründet; die erstere stützt sich also auf das \emph{Gauss}sche Princip der Aequivalenz, mit welchem die Theorie der quadratischen Formen in der V.~Section der Disqq. Arithm. art.~157 beginnt, die letztere auf das \emph{Kummer}sche Princip der Aequivalenz, welches in seiner Theorie der idealen Zahlen den Ausgangspunkt bildet, während es bei \emph{Gauss} erst in der weiteren Entwickelung der Theorie (Disqq. Arithm. art.~234 sqq.) zur Anwendung kommt. Dass die beiden verschiedenen Definitionen, welche unter No.~X und $\mathrm{X}'$ für die Aequivalenz der ganzen algebraischen Formen gegeben worden sind, sich vollkommen decken, bildet den Kernpunkt der obigen Auseinandersetzungen, und diese selbst basiren --- wie wohl zu beachten ist --- wesentlich auf jenem in \S\ 17, II entwickelten zweiten Fundamentaltheorem.

Es ist offenbar der vollständige Einheitscharakter der \emph{eigentlich} primitiven Formen, welcher durch jene zweite Definition der absoluten Aequivalenz $\mathrm{X}'$ zum natürlichen Fundament der arithmetischen Theorie der ganzen algebraischen Grössen und Formen gemacht wird, und auf diesem natürlichen Fundamente lässt sich auch die ganze Theorie am einfachsten aufbauen. So lassen sich z.~B. die Hauptresultate, welche in den \S\S\ 14 bis 18
\Folio{89}%
an den Begriff der algebraischen Divisoren geknüpft worden sind, in der übersichtlichsten Weise als Hauptsätze der Formentheorie aussprechen, wenn man dabei die eigentlich primitiven Formen wirklich als Einheiten oder „Einheitsformen“ betrachtet und einfach
\begin{quote}
eine Form $F$ als Factor oder Divisor einer Form $F_0$ bezeichnet, sobald diese Theilbarkeit von $F_0$ durch $F$ im Sinne der absoluten Aequivalenz stattfindet, d.~h. also, sobald $F_0$ multiplicirt mit einer eigentlich primitiven Form wirklich durch $F$ theilbar wird.
\end{quote}

Die beiden Fundamentalsätze (\S\ 15, IX und \S\ 17, II) lauten alsdann folgendermassen:

XI.\quad Absolut äquivalente Formen haben dieselben Theiler.

XII.\quad Formen mit denselben Coefficienten sind äquivalent.

Die beiden Sätze legen also dar, dass erstens äquivalente Formen in Bezug auf die Division durch andere Formen einander ersetzen können, und dass zweitens die ganzen algebraischen Grössen, welche die Coefficienten der Formen bilden, das einzig Wesentliche derselben sind (vgl. No.~VIII).

Endlich aber ist die in \S\ 18 angegebene Zerlegbarkeit der Divisoren in den Satz zu fassen:

XIII.\quad Jede ganze algebraische Form ist im Sinne der absoluten Aequivalenz als Product von irreductibeln Formen (Primformen) darstellbar und zwar nur auf eine einzige, also völlig bestimmte Weise.

Sowohl die Aequivalenz-Definition $\mathrm{X}'$ als die hier daran geknüpften Darlegungen beziehen sich ausschliesslich auf reine Formen erster Stufe, d.~h. also auf solche Formen
\[
M'u'+M''u''+M'''u'''+\cdots,
\]
für welche die (schon in \S\ 14) mit $\mathrm{Fm}(M'u'+M''u''+M'''u'''+\dots)$ bezeichnete Form \emph{eigentlich} primitiv ist. Sie genügen aber vollständig für den einfachsten Fall der algebraischen Zahlen, wo keine Divisoren höherer Stufen existiren; sie genügen ferner, um die allgemeine Bedeutung zu würdigen, welche die Einführung der ganzen algebraischen Formen für die Theorie der algebraischen Grössen hat, und auch um die Art und Weise zu erkennen, in welcher die Resultate auf die Formen höherer Stufen auszudehnen sind.

Die „ganzen“ Grössen irgend eines natürlichen Rationalitäts-Bereichs mit den Elementen $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$, d.~h. also die ganzen ganzzahligen Functionen beliebig vieler unabhängiger Variabeln $\mathfrak{R}$ sind, wie in \S\ 4 dargelegt ist, in irreductible Factoren zerlegbar, und zwar nur auf eine einzige,
\Folio{90}%
also bestimmte Weise. Der Nachweis hierfür beruht einzig und allein darauf, dass
\begin{quote}
erstens ein Verfahren angegeben wird, mittels dessen die Zerlegung einer solchen Grösse in Factoren, die dem festgesetzten Grössenbereich angehören, bewirkt, also auch die Irreductibilität erkannt werden kann, und dass

zweitens der grösste gemeinsame Theiler zweier Grössen, also wenn sie gegen einander relativ prim sind, die Zahl Eins als lineare homogene Function derselben dargestellt werden kann und zwar mit Coefficienten, welche ebenfalls dem festgesetzten Grössenbereich entnommen sind.
\end{quote}

Bezeichnet man dies als die beiden Erfordernisse der eindeutigen Zerlegung in irreductible Factoren, so ist bekanntlich das zweite nicht mehr allgemein erfüllt, sobald man von einem natürlichen Rationalitäts-Bereich zu Gattungs-Bereichen übergeht, und die dadurch bestimmten Grössenbereiche nicht weiter verändert. Erweitert man aber diesen Grössenbereich durch die Gesammtheit der ganzen algebraischen \emph{Formen} des Gattungs-Bereichs, so wird dem zweiten Erforderniss entsprochen, und es wird in dieser erweiterten Sphäre algebraischer Gebilde immer noch sowohl jenem ersten als auch dem allgemeineren Erforderniss \emph{der Erhaltung der algebraischen Rechnungsgesetze} vollkommen genügt, mit der einzigen Massgabe, dass durchweg an Stelle der Gleichheit die absolute Aequivalenz treten muss. So bildet z.~B. die Gesammtheit der Formen mit beliebig vielen Unbestimmten, deren Coefficienten ganze algebraische \emph{Zahlen} einer bestimmten Gattung sind, einen Bereich, in welchem alle Rechnungsoperationen sowie die einfachen Gesetze der gewöhnlichen ganzen Zahlen in vollem Umfange Geltung haben. Ebenso bleibt beim Uebergang von ganzen rationalen Functionen variabler $\mathfrak{R}$ zu ganzen algebraischen Functionen die eindeutige Zerlegbarkeit in irreductible Divisoren (erster Stufe) bestehen (vgl. XIII), wenn die Gesammtheit der Formen erster Stufe, unter welche die ganzen algebraischen Functionen selbst mit gehören, associirt wird. Wenn endlich zur vollständigen Entwickelung der Theorie der ganzen (rationalen und algebraischen) Functionen variabler Grössen $\mathfrak{R}$ auch die \emph{Systeme} von Divisoren mit in Betracht gezogen werden, so ist die Association der Formen für die Erhaltung der Gesetze der Zerlegbarkeit erforderlich und ausreichend und zwar, was wohl zu beachten ist, ebenso bei natürlichen wie bei Gattungs-Bereichen, so dass
\Folio{91}%
der Uebergang vom Rationalen zum Algebraischen auch hierin keinen Unterschied bedingt.

Bei der Definition der algebraischen Divisoren in \S\S\ 14 und 15 und also auch bei deren Zerlegung ist von Divisoren höherer Stufen abstrahirt; die dort als primitiv bezeichneten Formen sind nicht \emph{eigentlich} primitiv und können daher noch Divisoren höherer Stufen enthalten, und die Definition (\S\ 15, VIII) der Aequivalenz algebraischer Divisoren begründet also für die Formen, aus denen sie gebildet sind, nur eine „Aequivalenz \emph{erster Stufe}“. Bei jenen ersten Entwickelungen in Bezug auf die Divisoren sollte eben zur Erleichterung der Uebersicht nur der eine Schritt aus dem Gebiete der ganzen rationalen Functionen in das der algebraischen und nicht zugleich der andere Schritt von den Divisoren erster zu denen zweiter Stufe gemacht werden. Aber nachdem in den \S\S\ 20 und 21 erst für natürliche und dann für beliebige Rationalitäts-Bereiche die Divisoren der verschiedenen Stufen eingeführt und behandelt worden sind, können auch die obigen Definitionen und Ergebnisse von den Formen erster Stufe auf die Formen höherer Stufe übertragen werden. An die Stelle der Definitionen $\mathrm{IX}'$, $\mathrm{X}'$ treten die allgemeineren für reine Formen $\mathfrak{m}$\textsuperscript{ter} Stufe:

$\mathrm{IX}^{0}$.\quad Bedeuten $F_1,\ F_2,\ \ldots\ F_{\mathfrak{m}}$ ganze algebraische Formen, welche sämmtlich dieselben Coefficienten haben und sich also nur durch die Systeme der Unbestimmten von einander unterscheiden, so ist eine dieser Formen in einer Form $F_0$ enthalten, wenn $F_0$ einer ganzen homogenen Function der $\mathfrak{m}$ Formen $F_1,\ F_2,\ \ldots\ F_{\mathfrak{m}}$ im Sinne der Definition $\mathrm{X}'$ absolut äquivalent ist.

$\mathrm{X}^{0}$.\quad Zwei Formen sind absolut äquivalent, wenn sie sich gegenseitig enthalten.

In der Definition $\mathrm{IX}^{0}$ ist die für die Formen erster Stufe gegebene Aequivalenz-Bestimmung $\mathrm{X}'$ benutzt, implicite also auch in der Definition $\mathrm{X}^{0}$, welche auf jene erstere zurückgreift; aber jene Aequivalenz-Bestimmung $\mathrm{X}'$ würde für Divisoren $\mathfrak{m}$\textsuperscript{ter} Stufe zu eng und also nicht ausreichend sein. Die Aequivalenz-Bestimmung im Sinne der Definition $\mathrm{X}^{0}$ ist eine Folge derjenigen nach der Definition $\mathrm{X}'$, aber nicht umgekehrt diese eine Folge jener.

Da bei jeder naturgemässen Aequivalenz-Bestimmung alle Formen mit denselben Coefficienten einander äquivalent sein müssen, so kann die Definition $\mathrm{X}^{0}$ auf zwei solche Formen angewendet werden. Alsdann muss eine Form $\mathfrak{m}$\textsuperscript{ter} Stufe $F$, welche für andere und andere Systeme von
\Folio{92}%
Unbestimmten, wie oben in $\mathrm{IX}^{0}$ mit $F_1,\ F_2,\ \ldots\ F_{\mathfrak{m}}$ bezeichnet werden möge, im Sinne der Aequivalenz-Bestimmung $\mathrm{X}'$ als homogene lineare Function von $F_1,\ F_2,\ \ldots\ F_{\mathfrak{m}}$ darstellbar sein.\Slp{k92a} Dies kann zugleich als Definition für die Stufenzahl $\mathfrak{m}$ einer reinen Form $F$ gelten, wenn nur noch hinzugefügt wird, dass keine kleinere Zahl als $\mathfrak{m}$ bei jener Darstellung ausreicht. Die allgemeine auf Formen aller Stufen bezügliche Aequivalenz-Bestimmung $\mathrm{X}^{0}$ ist ebenso wie jene speciellere $\mathrm{X}'$, welche für Formen erster Stufe gegeben worden ist, mit der früheren auf die Transformation gegründeten Definition der Aequivalenz in genauer Uebereinstimmung; sie gestattet auf Grund der Entwickelungen in den \S\S\ 20 und 21 und nur, wie dort, mit Ausschliessung der Formen, die mehrfache Factoren enthalten, die Aufstellung des allgemeinen Satzes über die Zerlegung ganzer algebraischer Formen in ihre irreductibeln Factoren der verschiedenen Stufen, welcher als ein Hauptresultat hervorzuheben ist:

$\mathrm{XIII}^{0}$.\quad Jede ganze algebraische Form ist im Sinne der absoluten Aequivalenz $\mathrm{X}^{0}$ als Product von irreductibeln Formen (Primformen) darstellbar, und zwar nur auf eine einzige, also völlig bestimmte Weise.

Dieser Satz zeigt, dass die Fundamentalgesetze der gewöhnlichen Zahlen auch in der allgemeinsten Sphäre algebraischer Grössen --- bei Association der algebraischen Formen --- noch Geltung behalten, und er legt zugleich jenes allgemeine Resultat der Eliminations-Theorie, welches in \S\ 10 entwickelt worden ist, in dem umfassenderen Sinne der arithmetischen Theorie der algebraischen Grössen dar. Denn wenn $G',\ G'',\ G''',\ \ldots$ ganze ganzzahlige Functionen von $\mathfrak{n}-1$ unabhängig veränderlichen Grössen $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$ und $U',\ U'',\ U''',\ \ldots$ die verschiedenen Producte von Potenzen unbestimmter Grössen $u',\ u'',\ u''',\ \ldots$ bedeuten, so ist
\[
\tag{$F$}
G'U'+G''U''+G'''U'''+\cdots
\]
nach \S\ 15, I eine ganze rationale Form des Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, und durch die Gleichung
\[
G'U'+G''U''+G'''U'''+\cdots=0,
\]
welche das Gleichungssystem
\[
\tag{$G$}
G'=0,\quad G''=0,\quad G'''=0,\quad\ldots
\]
repräsentirt, werden nach \S\ 10 algebraische Beziehungen zwischen den Veränderlichen $\mathfrak{R}$ hergestellt, deren nähere Darlegung a.~a.~O. als die Aufgabe der Eliminations-Theorie bezeichnet ist. Wird nun die Form $(F)$ nach $\mathrm{XIII}^{0}$ als Product von Primformen dargestellt, so sind diese insofern von
\Folio{93}%
zweierlei Charakter, als die einen für besondere Werthe der Variabeln $\mathfrak{R}$ gleich Null werden, die anderen aber nicht. Zu den letzteren gehören z.~B. Primzahlen, welche etwa Divisoren von $(F)$ sind. Die ersteren Primformen aber, welche nur von den ersten $\mathfrak{n}-1$ Stufen sein können, ergeben, gleich Null gesetzt, die verschiedenen irreductibeln Resolventen des Gleichungssystems $(G)$, und die Systeme von Gleichungen, welche dadurch entstehen, dass die einzelnen Coefficienten je einer der Primformen gleich Null gesetzt werden, bilden die einzelnen, den verschiedenen Stufen angehörigen irreductibeln Theile jenes ursprünglichen Systems $(G)$.

\begin{center}\rule{4em}{0.35pt}\end{center}

Die Association der ganzen algebraischen Formen, zu welcher die weitere Ausbildung jenes „methodischen Hülfsmittels der unbestimmten Coefficienten“ geführt hat, bewirkt, wie das obige Hauptresultat $\mathrm{XIII}^{0}$ zeigt, „die Erhaltung der Begriffsbestimmungen und Gesetze beim Uebergang vom Rationalen zum Algebraischen“, welche im Anfange des \S\ 20 als Forderung aufgestellt worden ist; sie gewährt den „\emph{einfachsten}“ erforderlichen und hinreichenden Apparat, um die arithmetischen Eigenschaften der allgemeinsten algebraischen Grössen „\emph{vollständig}“ und „\emph{auf die einfachste Weise}“ darzulegen. Die hervorgehobenen Ausdrücke sind dem ersten Satze von Herrn \emph{Kirchhoff}s Mechanik entnommen, in welchem als die Aufgabe der Mechanik bezeichnet wird, die in der Natur vor sich gehenden Bewegungen \emph{vollständig} und \emph{auf die einfachste Weise} zu beschreiben. In dem Worte „beschreiben“ wird hierbei mit Recht ein Hinweis auf den zu benutzenden wissenschaftlichen Apparat gegeben, und die \emph{Kirchhoff}sche Forderung der Einfachheit ist ebensowohl auf die Mittel der Beschreibung als auf diese selbst zu beziehen. An sich könnte freilich die einfachste Darlegung mechanischer Vorgänge, auch wenn sie die ausgebildetsten Mittel der Analysis in Anspruch nimmt, genügend erscheinen, aber jener andere Vorzug der einfachsten Mittel, wie ihn \emph{Dirichlet}s Aufsatz über die Stabilität des Gleichgewichts\footnote{Journal f. Mathematik Bd.~32, S.~85.} zeigt, erfüllt, was die zweite \emph{Kirchhoff}sche Forderung im höheren Sinne verlangt, dass die einfachsten Quellen der Erkenntniss aufzusuchen sind.

Die Association der Formen hat in der arithmetischen Theorie der algebraischen Grössen genau dieselbe Nothwendigkeit für sich wie die
\Folio{94}%
Association der imaginären zu den reellen Grössen in der Analysis und ist überhaupt in vielfacher Hinsicht damit vergleichbar. Ganz ähnlich wie die Linie der reellen Zahlen durch die „laterale Einheit“\footnote{\emph{Gauss} Werke Bd.~II, S.~178.} zur Ebene der complexen Zahlen sich ausdehnt, wird ein Grössenbereich $[\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ldots]$ durch die Unbestimmten der ganzen algebraischen Formen gewissermassen in Bezug auf seine „Dimension“ erweitert, und \emph{genau} ebenso wie der biquadratische Restcharakter in der Linie der reellen Zahlen nur von Punkten zu beiden Seiten derselben zu erkennen ist, sind die Gesetze der Erscheinungen an der Grenze des \emph{Formen}gebietes, welche durch den ursprünglichen \emph{Grössen}bereich gebildet wird, in der einfachsten Weise nur von Standpunkten aus darzulegen, welche im Innern des Gebietes der den Grössen associirten Formen liegen. So wie es ferner wohl angeht, die Eigenschaften der Functionen von $x+yi$ auch als solcher von $x$ und $y$ „vollständig“ zu entwickeln, so können auch an Stelle der Formen erster Stufe die Systeme ihrer Coefficienten als Modulsysteme nach \S\ 21 „vollständig“ behandelt werden. In dem einen wie im anderen Falle würde jedoch bei solcher Behandlungsweise der zweiten \emph{Kirchhoff}schen Forderung nicht genügt und das Wesentlichste der Einsicht und Erkenntniss entgangen sein.

Wenn einerseits die Zweckmässigkeit der Association der Formen durch die fast überraschende Einfachheit und Allgemeinheit der erzielten Resultate dargethan wird, so erscheint sie andererseits bei Bereichen mit variabeln Grössen $\mathfrak{R}$ auch vollkommen \emph{angemessen}, weil die hinzugefügten algebraischen Gebilde ganz in der Sphäre der Betrachtung bleiben, und zwar so sehr, dass es vielmehr Sorgfalt erfordert, die Unbestimmten der Formen $(u)$ von den Unbestimmten oder Variabeln $(\mathfrak{R})$, welche die Elemente des Bereichs bilden, nach ihren ganz verschiedenen Stellungen in der Entwickelung gehörig aus einander zu halten\footnote{In \S\ 10 kommt eine ähnliche Unterscheidung zwischen den Variabeln $z$ und $\mathfrak{R}$ vor.}. Aber für die aus dem absoluten Rationalitäts-Bereich $\mathfrak{R}=1$ hervorgehenden Gattungs-Bereiche, d.~h. also für Bereiche algebraischer \emph{Zahlen}, hat die Association der Formen mit ganzen algebraischen Coefficienten auf den ersten Blick etwas Fremdartiges; jedoch braucht man nur an die \emph{Gauss}sche Einführung der quadratischen Formen in die reine Arithmetik zu erinnern, um den Schein des Fremdartigen aufzuheben. Vor \emph{Gauss} kannte man nur quadratische Formen der \emph{Zahlen};
\Folio{95}%
erst \emph{Gauss} hat bei den quadratischen Formen den früheren beschränkten Gesichtspunkt, bei welchem nur die Darstellbarkeit der Zahlen ins Auge gefasst wurde, fallen gelassen und Formen mit wirklichen „Unbestimmten“ (indeterminatae) in die Arithmetik eingeführt. Diese ganz neue und von der früheren völlig abweichende Auffassung der quadratischen Formen ist eine der bewundernswerthesten Conceptionen seines weit- und scharfblickenden Geistes. Welche Wichtigkeit er selbst der Einführung der Unbestimmten in die Arithmetik beigelegt hat, zeigt sich an vielen Stellen seiner neuen, in ihren Haupttheilen darauf gegründeten, systematischen Behandlung der quadratischen Formen, und es sind namentlich die späteren Theile der Entwickelung, die Composition der Formen, die Darstellung der ternären durch binäre Formen\Sic{k95a}, welche darauf beruhen. Die Nebenstellung, welche \emph{Gauss} den Unbestimmten $x,\ y$ in der Form $ax^2+2bxy+cy^2$ anweist, charakterisirt er gleich Anfangs durch die Bezeichnung $(a,b,c)$, welche er für die Form einführt. Und in der That könnte die ganze \emph{Gauss}sche Theorie der binären quadratischen Formen $ax^2+2bxy+cy^2$, nachdem die Aequivalenz durch die Transformationsgleichungen der Coefficienten erklärt ist, als eine Theorie der Systeme von drei Zahlen $(a,b,c)$ aufgefasst und behandelt werden; aber wenn man so das Rechnungs-Substrat der Unbestimmten $x$ und $y$ ganz wegliesse, würde die Uebersicht der Operationen und Resultate bedeutend erschwert sein, und es würden auch wesentliche theoretische Gesichtspunkte damit verloren gehen. --- Diese Darlegung kann auch zugleich als erläuterndes Beispiel für das oben erwähnte Verhältniss dienen, in welchem eine Theorie der abstracten Modulsysteme zur Theorie der mit dem Rechnungs-Substrat der Unbestimmten versehenen Formen steht.

Irgend eine Art der Association ist erforderlich; entweder der „analytische“ oder der „dimensionale“ Charakter der algebraischen Grössen muss erweitert werden, wenn beim Uebergange von der rationalen zur algebraischen Sphäre die Gesetze bezüglich der Zerlegung in Factoren vollständige Geltung behalten sollen. Während in der obigen Association der \emph{Formen} eine dimensionale Erweiterung des ursprünglichen Grössenbereichs liegt, enthält jene Art der Association, welche in \S\ 19 erwähnt worden ist, eine Modification des analytischen Charakters; denn die \emph{Weierstrass}schen \emph{transcendenten} Primfunctionen waren den \emph{algebraischen} Functionen einer Variabeln, und die singulären Moduln der elliptischen Functionen waren den aus Quadratwurzeln gebildeten, also durch Kreistheilungsgrössen rational
\Folio{96}%
darstellbaren, algebraischen Zahlen zu associiren. Auch die \emph{Kummer}schen idealen Zahlen sind, wenigstens begrifflich, associirte Gebilde, und dass hierbei, wie bei der obigen Association der Formen, an Stelle der Gleichheit eine gewisse Aequivalenz tritt, findet sich ganz ebenso bei \emph{jeder} stufenweisen Gebietserweiterung der Arithmetik\footnote{\emph{Gauss} Werke Bd.~II, S.~175.}, welche durch das Hinzunehmen neuer Gebilde, also durch „Associiren“ erfolgt.

\Unit{de23}

\begin{center}
{\large\bfseries \S\ 23.}\par
{\bfseries Die relative Aequivalenz der ganzen algebraischen Formen.}
\end{center}

Im vorigen Paragraphen ist ein ganz beliebiger Rationalitäts-Bereich zu Grunde gelegt und von jeder Unterscheidung der natürlichen und Gattungs-Bereiche abgesehen worden; es war dies nicht nur zulässig, sondern auch angemessen, um deutlich zu zeigen, dass die dort gegebenen Entwickelungen keinerlei Unterscheidung zwischen rationalen und algebraischen Functionen erheischen. Aber für die in diesem und in den folgenden Paragraphen enthaltenen Darlegungen ist eine solche Unterscheidung wesentlich, und es soll für dieselben desshalb ein natürlicher Rationalitäts-Bereich $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ und eine bestimmte daraus hervorgegangene Gattung $\mathfrak{G}$ und Species $\mathfrak{S}$ algebraischer Grössen von vorn herein festgesetzt werden. Nunmehr lässt sich nach dem \emph{Kummer}schen Princip der Aequivalenz (vgl.\ \S\ 19) für die allgemeinsten ganzen algebraischen Formen in analoger Weise, wie es in \S\ 19 für die algebraischen Zahlen und Divisoren erster Stufe geschehen ist, der Begriff relativer (durch die besondere Art $\mathfrak{S}$ bedingter) Aequivalenz aufstellen.

\begin{quote}
I.\quad Zwei Formen irgend welcher Stufe sind relativ äquivalent, wenn beide, mit derselben Form zusammengesetzt (\S\ 22, V), einer ganzen algebraischen Grösse der Art $\mathfrak{S}$, also einer nach \S\ 15, V der Hauptclasse zugehörigen Form absolut äquivalent sind.
\end{quote}

Die hier aufgestellte Bedingung der relativen Aequivalenz ist stets hinreichend, aber nur für Formen erster Stufe zugleich nothwendig, und es wird unten ($\mathrm{I}^{0}$) für Formen höherer Stufen die allgemeinere gegeben werden. Aber um dahin zu leiten, muss diese erste beschränktere Bedingung noch etwas modificirt werden.

Zwei Formen $F$ und $F_0$, welche die aufgestellte Bedingung erfüllen, müssen Gleichungen
\[
F\mathbin{.}\overline{F}\mathbin{.}\Phi=X\Psi,\qquad F'\mathbin{.}\overline{F}\mathbin{.}\Phi'=X'\Psi'
\]
\Folio{97}%
genügen, in denen $X,X'$ ganze algebraische Grössen und $\overline{F},\Phi,\Psi,\Phi',\Psi'$ ganze algebraische Formen der Species $\mathfrak{S}$ bedeuten, von denen die vier letzteren eigentlich primitiv sind. Hieraus folgt die Relation $FX'\Phi\Psi'=F'X\Phi'\Psi$, oder also, da $\Phi\Psi'$ und $\Phi'\Psi$ eigentlich primitive Formen der Species $\mathfrak{S}$ sind, die \emph{absolute} Aequivalenz $FX'\sim F'X$, und zwar in dem engeren Sinne, \emph{welcher bei der Benutzung der absoluten Aequivalenz für die relative überhaupt durchweg festzuhalten ist}\footnote{Auch oben im \S\ 19 (S.~64) ist die bei der relativen Aequivalenz benutzte absolute Aequivalenz der algebraischen Divisoren in dem engeren Sinne zu nehmen, dass der Zähler je eines algebraischen Divisors, dividirt durch den andern Divisor, gleich einer ganzen algebraischen Form \emph{der festgesetzten Art} wird.}, dass die primitiven --- als Factoren zur Verwandlung der Aequivalenz in eine Gleichung dienenden --- Formen ebenfalls der für den Begriff der \emph{relativen} Aequivalenz massgebenden Species angehören. Rechnet man nun zur \emph{Hauptclasse} der Formen von $\mathfrak{S}$ alle diejenigen, welche den (schon nach \S\ 15, V dazu gehörigen) ganzen algebraischen \emph{Grössen} der Species $\mathfrak{S}$ in dem angegebenen engeren Sinne absolut äquivalent sind, so kann an Stelle der obigen Definition I eine Modification derselben gesetzt werden, welche der in \S\ 22, $\mathrm{X}'$ gegebenen Begriffsbestimmung der absoluten Aequivalenz vollkommen analog ist.

\begin{quote}
$\mathrm{I}'$.\quad Ganze algebraische Formen sind relativ äquivalent, wenn sie sich nur durch Factoren von einander unterscheiden, welche der Hauptclasse angehören. Im Sinne der relativen Aequivalenz verhalten sich also Formen der Hauptclasse wie Einheiten.
\end{quote}

Diese Begriffsbestimmung der relativen Aequivalenz reicht auch für Formen höherer Stufe aus, wenn man darin die weiteren und allgemeineren, in \S\ 22, VII und $\mathrm{X}^{0}$ gegebenen Bestimmungen der Hauptclasse und der absoluten Aequivalenz für die engeren (\S\ 15, V u.\ \S\ 22, $\mathrm{X}'$) substituirt.

Für die Formen \emph{erster} Stufe ergeben sich ferner den in \S\ 22, II und X aufgestellten Bedingungen der absoluten Aequivalenz entsprechende, nämlich:

\begin{quote}
II.\quad Zwei ganze algebraische Formen erster Stufe $F,F'$ sind relativ äquivalent, wenn die Coefficienten von $F$, multiplicirt mit einer ganzen algebraischen Grösse $X'$ und die Coefficienten von $F'$, multiplicirt mit einer ganzen algebraischen Grösse $X$, so beschaffen sind, dass sich die einen als homogene lineare Functionen der anderen und zwar so darstellen lassen, dass die Coefficienten der linearen Ausdrücke zum festgesetzten Art-Bereich $(\mathfrak{S})$ gehören.
\end{quote}

\Folio{98}%
\begin{quote}
III.\quad \emph{Lineare} ganze algebraische Formen erster Stufe sind relativ äquivalent, wenn sie, multiplicirt mit je einer ganzen algebraischen Grösse der Art $\mathfrak{S}$, durch lineare Substitutionen mit ganzen, dem Art-Bereich $(\mathfrak{S})$ angehörigen Coefficienten in einander transformirt werden können.
\end{quote}

Die Aufstellung analoger Transformations-Bedingungen für die relative Aequivalenz von Formen höherer Stufen muss noch vorbehalten bleiben. Diese Bedingungen werden sich wohl einfacher aus derjenigen Auffassung ergeben, welche in \S\ 25 dargelegt ist, wonach ganze \emph{algebraische} Formen $\mathfrak{m}$\textsuperscript{ter} Stufe eines Bereichs mit $\mathfrak{n}-1$ Variabeln $\mathfrak{R}$ durch ganze \emph{rationale} Formen $(\mathfrak{m}+1)$\textsuperscript{ter} Stufe eines Bereichs mit $\mathfrak{n}$ Variabeln $\mathfrak{R}$ zu ersetzen sind.

\Unit{de24}

\begin{center}
{\large\bfseries \S\ 24.}\par
{\bfseries Die Fundamentalformen, insbesondere die linearen des algebraischen Zahlenreichs.}
\end{center}

Um zu zeigen, dass die Darlegung der \emph{allgemeinen} Eigenschaften der ganzen algebraischen Formen nur die einfachsten Mittel und namentlich keinerlei formalen Apparat erfordert, ist bisher von jeder „Reduction“ der Formen abgesehen worden. Nunmehr soll aber eine solche Reduction auf gewisse „Grundformen“ angegeben werden, um einige \emph{speciellere} Entwickelungen daran knüpfen zu können.

Multiplicirt man die Elemente eines Modulsystems $(M',M'',M''',\ldots)$ der Gattung $\mathfrak{G}$ mit den sämmtlichen Elementen eines Fundamentalsystems von $(\mathfrak{G})$, so resultirt ein äquivalentes Modulsystem $(M_0',M_0'',M_0''',\ldots)$, welches die Eigenschaft hat, dass jede das Modulsystem $M_0$ enthaltende ganze Grösse des Gattungs-Bereichs $\mathfrak{G}$ sich als homogene lineare ganze Function von $M_0',M_0'',M_0''',\ldots$ mit ganzen dem Rationalitäts-Bereich $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, also dem \emph{Stammbereich} angehörigen Coefficienten darstellen lässt. \emph{Alle} durch diese Eigenschaft charakterisirten Systeme $M_0$ --- und es existiren solche auch in jeder besonderen \emph{Species} $\mathfrak{S}$ --- gestatten hiernach eine speciellere als die bisher angewendete Darstellungsweise, bei welcher Coefficienten der Gattung oder der Species selbst zugelassen wurden, und wenn diese auch, wie sich zeigen wird, von besonderem Interesse ist, so darf man sich doch nicht auf die Anwendung der specielleren Systeme $M_0$ beschränken, weil man sich dadurch mannigfacher Vortheile begeben würde. Die Systeme $M_0$ können nach der in \S\S\ 6 und 7 angegebenen Weise auf äquivalente mit möglichst wenig
\Folio{99}%
Elementen reducirt werden, und die Anzahl der Elemente dieser reducirten Systeme ist für $\mathfrak{R}=1$ immer gleich $n$, d.\,h.\ gleich der Zahl, welche die Ordnung der Art $\mathfrak{S}$ bezeichnet. Irgend eine daraus gebildete Form, d.\,h.\ also eine Form, deren Coefficienten die Elemente jenes Modulsystems $(M_0)$ sind, soll als „\emph{Grundform}“ oder „\emph{Fundamentalform}“ bezeichnet werden. Eine Form, deren Coefficienten die verschiedenen Elemente eines Fundamentalsystems der Species $\mathfrak{S}$ sind, ist demnach eine „\emph{eigentlich primitive Fundamentalform}“.

\par\medskip\centerline{\rule{.23\linewidth}{.35pt}}\medskip
Für den Fall des absoluten Rationalitäts-Bereichs $\mathfrak{R}=1$, auf welchen jetzt näher eingegangen werden soll, existiren für alle Formen äquivalente lineare Grundformen von $n$ Gliedern
\[
u'x'+u''x''+\cdots+u^{(n)}x^{(n)},
\]
in welchen $x',x'',x''',\ldots$ ganze algebraische Zahlen des Art-Bereichs $(\mathfrak{S})$ bedeuten. Dies geht unmittelbar aus den vorstehenden allgemeineren Auseinandersetzungen hervor; doch soll die dem Gedanken nach höchst einfache Entwickelung, welche zu solchen Grundformen führt, zur besseren Uebersicht für den vorliegenden elementarsten Fall $\mathfrak{R}=1$, hier noch ausführlich dargelegt werden.

Bedeuten $\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots$ irgend welche ganze algebraische Zahlen eines Gattungs-Bereichs $(\mathfrak{G})$, von denen wenigstens eine, z.\,B.\ $\mathfrak{x}'$, zur Gattung $\mathfrak{G}$ selbst gehört und also von der Ordnung $n$ ist, so bilden nach \S\ 5 die ganzen ganzzahligen Functionen von $\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots$ einen bestimmten mit $[\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots]$ zu bezeichnenden Art-Bereich $(\mathfrak{S})$ des Gattungs-Bereichs $(\mathfrak{G})$; die \emph{homogenen} ganzen Functionen von $\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots$, d.\,h.\ diejenigen, welche bei der Darstellung als ganze Functionen kein von $\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots$ unabhängiges Glied haben und also homogene ganze \emph{lineare} Functionen der Grössen $\mathfrak{x}$ mit Coefficienten des Art-Bereichs $(\mathfrak{S})$ sind, füllen entweder den ganzen Bereich $(\mathfrak{S})$ aus, oder sie bilden einen Theilbereich $(\overline{\mathfrak{S}})$ von $(\mathfrak{S})$. Da schon die $n$\textsuperscript{te} Potenz jedes der Elemente $\mathfrak{x}$ sich als ganze ganzzahlige Function $(n-1)$\textsuperscript{ten} Grades von $\mathfrak{x}$ darstellen lässt, so genügen alle diejenigen Producte von Potenzen der Elemente $\mathfrak{x}$, in welchen der Exponent kleiner als $n$ ist, um jene homogenen Functionen sämmtlich als homogene ganze ganzzahlige lineare Functionen derselben auszudrücken. Bezeichnet man diese neuen, zur \emph{linearen} Darstellung ausreichenden Elemente mit $\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots$, so bildet
\Folio{100}%
das System $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$ ein Modulsystem von jener besonderen schon oben erwähnten Beschaffenheit, vermöge welcher sich jede das Modulsystem enthaltende Zahl der Art $\mathfrak{S}$ als homogene lineare Function der Elemente mit ganzzahligen, also dem Stammbereich $\mathfrak{R}=1$ angehörigen Coefficienten darstellen lässt, und es ist auch für den Zweck dieser besonderen Darstellung offenbar jedem anderen $(\mathfrak{x}_1',\mathfrak{x}_1'',\mathfrak{x}_1''',\ldots)$ äquivalent, welches die Eigenschaft hat, dass jedes der Elemente des einen Systems eine homogene ganze ganzzahlige lineare Function des anderen ist. Denkt man sich nun in dem System $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$ jedes der Elemente als homogene lineare Function von irgend welchen $n$ derselben $\mathfrak{x}_0',\mathfrak{x}_0'',\ldots\,\mathfrak{x}_0^{(n)}$, die nur linear unabhängig sein müssen, dargestellt, so sind die Coefficienten rationale, ganze oder gebrochene Zahlen; und wenn man in allen diesen Ausdrücken die ganzzahligen Coefficienten durch Null ersetzt und die gebrochenen Coefficienten auf die durch ganzzahlige Differenzen von ihnen verschiedenen, positiven, echten Brüche reducirt, so resultirt ein äquivalentes System $(\mathfrak{x}_0',\mathfrak{x}_0'',\ldots\,\mathfrak{x}_0^{(n)},\mathfrak{x}_1^{(n+1)},\ldots)$, welches die ersten $n$ Elemente mit dem ursprünglichen System gemein hat. Falls dieses System überhaupt noch aus mehr als $n$ Elementen besteht, so muss der lineare Ausdruck von $\mathfrak{x}_1^{(n+1)}$ durch $\mathfrak{x}_0',\mathfrak{x}_0'',\ldots\,\mathfrak{x}_0^{(n)}$ wenigstens \emph{eines} dieser $n$ Elemente, z.\,B.\ $\mathfrak{x}_0'$, wirklich enthalten. Der Coefficient von $\mathfrak{x}_0'$ in dem linearen Ausdrucke ist dann ein echter Bruch, und es ist also die Discriminante der $n$ ganzen algebraischen Zahlen $\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots\,\mathfrak{x}_1^{(n+1)}$ kleiner als die Discriminante der ersten $n$ Elemente $\mathfrak{x}_0',\mathfrak{x}_0'',\ldots\,\mathfrak{x}_0^{(n)}$. Da nun schon in dem System $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$, von welchem ausgegangen wird, die ersten $n$ Elemente als diejenigen angenommen werden können, deren Discriminante möglichst klein ist, so lässt sich das Resultat der obigen Deduction dahin formuliren,

\begin{quote}
dass ein System von $n+1$ oder mehr ganzen algebraischen Zahlen $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$ entweder durch ein solches ersetzt werden kann, welches nur $n$ von den Elementen $\mathfrak{x}_0$ enthält, oder durch ein solches, in welchem eine der Discriminanten kleiner ist als die kleinste von allen, die aus den Elementen des ersteren Systems zu bilden sind.
\end{quote}

Da indessen die Möglichkeit der Verkleinerung der Discriminanten einmal aufhören muss, so folgt schliesslich, dass \emph{jedes} Modulsystem von ganzen algebraischen Zahlen $n$\textsuperscript{ter} Ordnung $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$ durch ein Fundamentalsystem $(x',x'',\ldots\,x^{(n)})$ von nur $n$ Elementen zu ersetzen ist. Für den Fall, dass die Zahl Eins das fundamentale Modulsystem $(x',x'',\ldots\,x^{(n)})$
\Folio{101}%
enthält, ist dasselbe ein Fundamentalsystem der Art $\mathfrak{S}$ oder des Art-Bereichs $(\mathfrak{S})$.

Wird der Inhalt der vorstehenden Auseinandersetzungen gemäss \S\ 22 von den „Modulsystemen“ auf die „Formen“ übertragen, so ergiebt sich, dass in dem hier behandelten Falle jede Grundform einer linearen mit nur $n$ Coefficienten absolut äquivalent ist, und es kommt damit für die Theorie der ganzen algebraischen Formen, welche aus dem absoluten Rationalitäts-Bereich $\mathfrak{R}=1$ hervorgehen, ein neues Element der Entwickelung hinzu. Um dies näher darzulegen, soll hier eine kurze übersichtliche Aufstellung dieser Theorie folgen, welche auch zeigen mag, dass die allgemeineren Resultate sich in der Anwendung auf diesen besonderen Fall vollständig bewähren.

Aus dem absoluten Rationalitäts-Bereich der rationalen Zahlen geht das Gesammtreich der ganzen algebraischen Formen hervor, deren Coefficienten irgend welche ganze algebraische Zahlen sind. Alle ganzen rationalen Functionen von Formen des bezeichneten Formenreichs, speciell auch alle ganzen algebraischen Zahlen, gehören selbst dazu, und man bleibt also bei jeder ganzen rationalen Operation innerhalb des bezeichneten Gebiets. Diesem gesammten Formenreiche selbst, nicht den einzelnen Gattungs- und Art-Bereichen von ganzen algebraischen Formen, welche dasselbe in sich schliesst, gehören die Begriffe des Conjugirt-Seins, der Norm\footnote{Nur der Begriff der „Partialnorm“ gehört der einzelnen Gattung an.}, des Enthalten-Seins und der absoluten Aequivalenz der Formen an, den einzelnen Art-Bereichen aber die Begriffe der relativen Aequivalenz und der Fundamentalform, und für den Begriff der Irreductibilität der Form ist der Gattungs-Bereich massgebend.

Eine ganze rationale Form ist primitiv, wenn ihre Coefficienten nicht sämmtlich einen gemeinsamen Theiler haben; eine ganze algebraische Form ist primitiv, wenn ihre Norm primitiv ist. In dem hier betrachteten Formenreiche sind alle primitiven Formen \emph{eigentlich} primitiv. Die algebraischen Einheiten werden von der Gesammtheit der primitiven Formen mit umfasst, welche oben auch als Einheitsformen bezeichnet wurden. Eine Form $F$ ist in einer anderen Form $F_0$ enthalten, wenn jeder Coefficient von $F_0$ sich als eine ganze lineare homogene Function der Coefficienten von $F$ so darstellen lässt, dass die Coefficienten dieser Function ganze algebraische Zahlen
\Folio{102}%
werden (vgl.\ \S\ 22, I und \S\ 21, II). Die zweite hiermit sich völlig deckende Begriffsbestimmung für das Enthalten-Sein von $F$ in $F_0$ ist hier fast wörtlich nach \S\ 22, $\mathrm{IX}'$ anzufügen: Eine Form $F$ ist in $F_0$ enthalten, wenn eine primitive Form (Einheitsform) $E$ existirt, für welche das Product $E\mathbin{.}F_0$ durch $F$, im gewöhnlichen Sinne des Wortes, theilbar wird. Zwei Formen sind absolut äquivalent, wenn sie sich gegenseitig enthalten. Jedes der Coefficienten-Systeme äquivalenter Formen ist also durch das andere in linearer homogener Weise mit ganzen algebraischen Coefficienten darstellbar, und der Quotient von zwei äquivalenten Formen ist gleich dem Quotienten von zwei primitiven. Dass Formen mit denselben Coefficienten, die sich also nur durch die Unbestimmten von einander unterscheiden, absolut äquivalent sind, folgt unmittelbar aus der ersteren der beiden Aequivalenz-Bedingungen. Jede primitive Form (Einheitsform) ist äquivalent Eins, also eine „Einheit“ im Sinne der absoluten Aequivalenz. In demselben Sinne ist alsdann eine Form $F$, die in $F_0$ enthalten ist, als ein Theiler von $F_0$, und eine lineare homogene Function von zwei oder mehreren Formen $u'F'+u''F''+\cdots$ mit den unbestimmten Coefficienten $u',u'',\ldots$ als der grösste gemeinschaftliche Theiler von $F',F'',\ldots$ zu bezeichnen.

Bei Festsetzung eines bestimmten Gattungs-Bereichs $(\mathfrak{G})$ ist jede ganze algebraische Form nach \S\ 22, XIII einem unveränderlichen Product irreductibler Formen (Primformen) äquivalent. Bei Festsetzung eines bestimmten \emph{Art-Bereichs} $(\mathfrak{S})$ der Ordnung $n$ ist jede ganze algebraische Form einer linearen Grundform desselben Bereichs absolut äquivalent, also auch speciell einer solchen, die eine lineare Function von nur $n$ Unbestimmten $u',u'',\ldots\,u^{(n)}$ mit ganzen algebraischen dem Art-Bereich $(\mathfrak{S})$ angehörigen Zahlcoefficienten ist, und es soll fernerhin in diesem Paragraphen der Ausdruck „Grundform“ \emph{nur} in der angegebenen engeren Bedeutung gebraucht werden. Primitive lineare Grundformen sind diejenigen, deren Coefficienten ein Fundamentalsystem des Art-Bereichs $(\mathfrak{S})$ bilden und zwar ein solches von nur $n$ Elementen. Ist eine lineare Grundform $F$ in irgend einer Form $F_0$ enthalten, so lässt sie sich nach \S\ 22, IX in $F_0$ dadurch transformiren, dass für die Unbestimmten von $F$ \emph{ganzzahlige Formen} mit den Unbestimmten von $F_0$ substituirt werden, d.\,h.\ Formen, deren Coefficienten gewöhnliche ganze Zahlen sind. Wenn $F_0$ ebenfalls eine lineare Grundform ist, so sind auch die substituirten Formen linear, und es findet daher die Transformirbarkeit in dem gewöhnlichen Sinne des Wortes statt, dass die Form $F$ in $F_0$ durch eine lineare
\Folio{103}%
ganzzahlige Substitution übergeführt werden kann. Für die absolute Aequivalenz linearer Grundformen ergiebt sich hieraus als nothwendige und hinreichende Bedingung, dass die eine in die andere durch eine ganzzahlige Substitution mit der Determinante Eins transformirt werden kann. Die Vergleichung mit der obigen auf die Composition gegründeten Aequivalenz-Bedingung führt daher zu dem Schluss, dass die Existenz einer Transformation von
\[
\sum_h u^{(h)}x^{(h)}\quad\text{in}\quad\sum_k v^{(k)}y^{(k)}\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
durch eine Substitution
\[
u^{(h)}=\sum_k c_{hk}v^{(k)}\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
oder
\[
y^{(k)}=\sum_h c_{hk}x^{(h)}\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
mit ganzzahligen Coefficienten $c$, deren Determinante gleich Eins ist, zugleich die Existenz von zwei primitiven Formen $E,E'$ mit den Unbestimmten $u,v$ bedingt, für welche die Gleichung
\[
(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})\mathbin{.}E=(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})\mathbin{.}E'
\]
besteht. Eine solche Gleichung begründet nach \S\ 15 die Aequivalenz der beiden aus den Linearformen gebildeten Divisoren
\[
\mathrm{mod}[u'x'+u''x''+\cdots+u^{(n)}x^{(n)}]\sim\mathrm{mod}[v'y'+v''y''+\cdots+v^{(n)}y^{(n)}],
\]
und die Entwickelungen a.~a.~O.\ geben das Mittel, geeignete primitive Formen $E$ und $E'$ zu bestimmen. Das Product
\[
(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})\mathbin{.}\mathrm{Fm}(v'y'+v''y''+\cdots v^{(n)}y^{(n)})
\]
muss nämlich durch $v'y'+v''y''+\cdots+v^{(n)}y^{(n)}$ theilbar und der Quotient alsdann, ebenso wie die mit $\mathrm{Fm}$ bezeichnete Form, primitiv sein. So sind, um ein einfaches Beispiel aus der durch $\sqrt{-31}$ bezeichneten Species ganzer algebraischer Formen anzuführen, die drei Formen
\[
\begin{gathered}5u+(2+\sqrt{-31})u',\qquad (1+3\sqrt{-31})v+(1-2\sqrt{-31})v',\\
5w+(1-2\sqrt{-31})w'\end{gathered}
\]
einander absolut äquivalent. Nur die ersten beiden sind Grundformen der Species, die dritte gehört einer darin enthaltenen Species an; desshalb sind auch die Substitutions-Coefficienten bei den Transformationen der ersten beiden in einander und in die dritte gewöhnliche ganze Zahlen, aber bei der Transformation der dritten in eine der beiden ersten sind es ganze algebraische Zahlen der Species. In der That sind
\[
\begin{gathered} \begin{aligned}u&=-v+v'\\
u'&=3v-2v'\end{aligned},\quad \begin{aligned}v&=2u+u'\\
v'&=3u+u'\end{aligned};\\
\begin{aligned}u&=w+w'\\
u'&=-2w'\end{aligned},\quad \begin{aligned}w&=u+2(6+\sqrt{-31})u'\\
w'&=(4-\sqrt{-31})u'\end{aligned} \end{gathered}
\]
\Folio{104}%
die betreffenden Substitutionen, und die Gleichung
\[
\begin{multlined}\dfrac{5u+(2+\sqrt{-31})u'}{5v+(1-2\sqrt{-31})v'}\\
{}=\dfrac{5uv+(2+\sqrt{-31})u'v+(1+2\sqrt{-31})uv'-(12-\sqrt{-31}u'v')\Sic{k104a}}{5v^2+2vv'+25v^{\prime 2}}\end{multlined}
\]
legt den Quotienten der ersten und dritten Form als Quotienten von zwei primitiven Formen dar.

Die ganzen algebraischen \emph{Zahlen} der Art $\mathfrak{S}$ und alle ihnen absolut äquivalenten Formen bilden die Hauptclasse derselben. Zwei Formen der Art $\mathfrak{S}$ sind einander relativ äquivalent, wenn sie, mit Formen der Hauptclasse multiplicirt, einander absolut äquivalent werden, d.\,h.\ also wenn sie sich im Sinne der absoluten Aequivalenz nur durch algebraische Zahlfactoren von einander unterscheiden. Im Sinne der relativen Aequivalenz verhalten sich also die Formen der Hauptclasse wie Einheiten (vgl.\ \S\ 23, $\mathrm{I}'$). Die Gesammtheit unter einander relativ äquivalenter Formen bildet je eine Formenclasse der Art $\mathfrak{S}$. Nach der zweiten, in \S\ 23, II gegebenen Definition sind zwei Formen relativ äquivalent, wenn die \emph{Verhältnisse} der Coefficienten je einer derselben in diejenigen der Coefficienten der anderen durch eine lineare Substitution mit ganzen algebraischen Zahlcoefficienten des Art-Bereichs $(\mathfrak{S})$ transformirbar sind. Wendet man diese Aequivalenz-Bestimmung auf die linearen Grundformen mit $n$ Coefficienten an, so ergiebt sich als nothwendige und hinreichende Bedingung dafür, dass
\[
u'x'+u''x''+\cdots+u^{(n)}x^{(n)}\quad\text{relat. aequ.}\quad v'y'+v''y''+\cdots+v^{(n)}y^{(n)}
\]
ist, die Existenz einer Substitution
\[
x':x'':\ldots:x^{(n)}=\textstyle\sum\limits_k c_{1k}y^{(k)}:\textstyle\sum\limits_k c_{2k}y^{(k)}:\ldots:\textstyle\sum\limits_k c_{nk}y^{(k)}\qquad {\scriptstyle(k=1,2,\ldots\,n)},
\]
bei welcher die $n^2$ Coefficienten $c$ ganze Zahlen mit der Determinante Eins sind. Diese Aequivalenz-Bedingung ist besonders hervorzuheben, insofern eine völlig neue Auffassungs- und Behandlungsweise der ganzen algebraischen Zahlen eines bestimmten Art-Bereichs $(\mathfrak{S})$ darauf gegründet werden kann. Die ganze Theorie charakterisirt sich dann als eine solche der \emph{Proportionen} von $n$ Zahlen der festgesetzten Species, welche begrifflich in Systeme zusammen zu fassen sind. Ich beabsichtige in einer nächsten Abhandlung, in welcher ich die \emph{speciellere} Theorie der ganzen algebraischen Zahlen entwickeln werde, auch auf diese Theorie der Proportionen näher einzugehen, und bemerke hier nur noch, dass ich durch meine Untersuchungen über die singulären Moduln der elliptischen Functionen zuerst auf den hier angegebenen Gesichtspunkt aufmerksam geworden bin; denn dort drängten sich
\Folio{105}%
mir die (im Allgemeinen) gebrochenen, durch Gleichungen $ax^2+bx+c=0$ definirten algebraischen Zahlen $x$, also die Verhältnisse zweier \emph{ganzen} algebraischen Zahlen bestimmter Art, als Gegenstand arithmetischer Behandlung auf, und zwar in der Weise, dass die Aequivalenz-Bestimmung zweier durch die Gleichungen $ax^2+bx+c=0$, $a_0x_0^2+b_0x_0+c_0=0$ erklärten algebraischen Zahlen $x$ und $x_0$ mit derjenigen der quadratischen Formen $(a,b,c)$, $(a_0,b_0,c_0)$ übereinkommt.

Gemäss der \emph{dritten} in \S\ 23, III aufgestellten Definition sind zwei lineare Grundformen (von $n$ Gliedern) relativ äquivalent, wenn sie nach Multiplication mit ganzen algebraischen Zahlen der Species $\mathfrak{S}$ durch lineare Substitutionen, deren Coefficienten gewöhnliche ganze Zahlen sind, in einander transformirt werden können. Diese Definition ist unmittelbar auf die zerlegbaren homogenen Formen $n$\textsuperscript{ten} Grades anzuwenden, welche aus den linearen Grundformen entstehen. Es seien nämlich
\[
u'x'+u''x''+\cdots+u^{(n)}x^{(n)},\qquad v'y'+v''y''+\cdots+v^{(n)}y^{(n)}
\]
einander relativ äquivalente lineare Grundformen der Species $\mathfrak{S}$; ferner seien $x^0,y^0$ ganze algebraische Zahlen der Species $\mathfrak{S}$, und es gehe
\[
y^0(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})
\]
in
\[
x^0(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})
\]
mittels einer Substitution
\[
u^{(h)}=c_{h1}v'+c_{h2}v''+\cdots+c_{hn}v^{(n)}\qquad {\scriptstyle(h=1,2,\ldots\,n)}
\]
über, bei welcher die $n^2$ Substitutions-Coefficienten $c_{hi}$ gewöhnliche ganze Zahlen mit der Determinante \emph{Eins} sind, so dass die Gleichung
\[
(A)\qquad y^0\mathbin{.}\sum_h u^{(h)}x^{(h)}=x^0\mathbin{.}\sum_k v^{(k)}y^{(k)}\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
unter der Transformations-Bedingung
\[
(B)\qquad u^{(h)}=\sum_k c_{hk}v^{(k)},\quad |c_{hk}|=1\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
besteht. Wird nun in $(A)$ auf beiden Seiten die Norm genommen und zur Abkürzung
\[
\mathrm{Nm}\,x^0=X,\quad\mathrm{Nm}\,y^0=Y,
\]
ferner gemäss den Bezeichnungen in \S\ 14:
\[
\begin{aligned}\mathrm{Nm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})&=P\mathbin{.}\mathrm{Fm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)}),\\
\mathrm{Nm}(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})&=Q\mathbin{.}\mathrm{Fm}(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})\end{aligned}
\]
\Folio{106}%
gesetzt, so resultirt die Gleichung
\[
P\mathbin{.}Y\mathbin{.}\mathrm{Fm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})=Q\mathbin{.}X\mathbin{.}\mathrm{Fm}(v'y'+v''y''+\cdots+v^{(n)}y^{(n)}),
\]
und es muss daher, da beide mit $\mathrm{Fm}$ bezeichneten Formen primitiv sind,
\[
\mathrm{Fm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})=\mathrm{Fm}(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})
\]
sein, d.\,h.\ die eine dieser Formen muss in die andere durch die Substitution $(B)$ übergehen. Die primitiven Formen
\[
\mathrm{Fm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})
\]
sind nichts Anderes als die „\emph{allgemeinen, in Linearfactoren zerlegbaren, homogenen ganzen ganzzahligen Formen mit einer ihrer Dimension gleichen Anzahl von Unbestimmten}“; es sind dies diejenigen Formen, welche bisher hauptsächlich für die Verallgemeinerung der binären quadratischen Formen ins Auge gefasst worden sind. Da jedoch die Theorie derselben aus derjenigen der linearen Grundformen unmittelbar resultirt, so charakterisirt sie sich nur als ein gewisser \emph{Theil} der allgemeinen Theorie der „\emph{ganzen algebraischen Formen}“. Aber diese Theorie hat nicht bloss den Vortheil grösserer Allgemeinheit für sich, sondern sie entspricht auch nicht minder den leitenden Gedanken der \emph{Gauss}schen Einführung von Unbestimmten in die Arithmetik als denjenigen der \emph{Kummer}schen Schöpfung der idealen Zahlen, und indem sie einerseits die Anwendung der unbestimmten Grössen überhaupt weiter entwickelt, andererseits die idealen Divisoren zu wirklichen algebraischen Ausdrücken mit unbestimmten Grössen umbildet, vermittelt sie die beiden „entgegengesetzten“ Auffassungen der Theorie der zerlegbaren Formen und derjenigen der complexen Zahlen. Mit derselben Uebersichtlichkeit wie bei den \emph{Kummer}schen idealen Zahlen lassen sich bei den ganzen algebraischen Formen alle aus der Compositions-Theorie hervorgehenden Resultate entwickeln, und ich habe dies schon in einer an Herrn \emph{Schering}s Abhandlung über die Fundamentalclassen\footnote{„Die Fundamentalclassen der zusammensetzbaren arithmetischen Formen“ von \emph{Ernst Schering} (Abhandlungen d.\ Königl.\ Gesellsch.\ d.\ Wissensch.\ zu Göttingen, Bd.~XIV, 1869).} anknüpfenden Arbeit\footnote{Monatsbericht der Berliner Akad.\ d.\ Wissensch.\ 1.~Dec.\ 1870.} gezeigt, in welcher --- nach der hier eingeführten Terminologie ausgedrückt --- gewisse Beziehungen zwischen der Classenanzahl ganzer algebraischer Formen einer Gattung und derjenigen von Formen „enthaltener“ Gattungen dargelegt sind. Aus denselben Principien lässt sich die einer elementareren Sphäre angehörige Bestimmung des Verhältnisses der Classenanzahlen für die verschiedenen Arten einer Gattung
\Folio{107}%
herleiten, und zwar desshalb in so einfacher Weise, weil die zu den Fundamentalclassen der Haupt-Art $\mathfrak{S}$ bei irgend einer anderen Art $\overline{\mathfrak{S}}$ hinzukommenden Classen nur Formen enthalten, welche Producte von primitiven Formen und von solchen ganzen algebraischen Zahlen der Haupt-Art $\mathfrak{S}$ sind, die sich in der Art $\overline{\mathfrak{S}}$ nur als gebrochene Zahlen darstellen lassen.

Die verschiedene Dichtigkeit in verschiedenen Classen zerlegbarer Formen wird in der ersten \emph{Kummer}schen Abhandlung mit Recht als ein wesentlicher Mangel der Theorie der zerlegbaren Formen gegenüber der Theorie der complexen Zahlen bezeichnet. Dieser Mangel rührt davon her, dass die Linearfactoren, welche als „ganze algebraische Formen“ für sich zu behandeln sind, in den zerlegbaren Formen durch die Multiplication confundirt werden. Die ganzen algebraischen Formen haben also mit den \emph{Kummer}schen idealen Zahlen auch den Vorzug gemein, dass ihre Dichtigkeit in jeder Classe dieselbe ist. Diese Vorbedingung eines sachgemässen Begriffes der Classenanzahl findet sich nämlich bei zerlegbaren Formen nicht erfüllt, wenn die conjugirten Linearfactoren nicht sämmtlich verschiedenen Gattungen angehören, und wenn die gewöhnliche (auf die lineare Transformation mit der Substitutions-Determinante Eins basirte) Aequivalenz-Bestimmung nicht modificirt wird. \emph{Gauss} hat bei den quadratischen Formen eine solche Modification eingeführt, indem er die „\emph{eigentliche} Aequivalenz“ durch die Bedingung positiver Substitutions-Determinanten beschränkt; diese Weise der Beschränkung passt freilich nicht für Formen, welche mehr als zwei Unbestimmte enthalten, aber es lassen sich dann andere geeignete Beschränkungen aufstellen, und das massgebende Princip für die einzuführende Aequivalenz-Bestimmung ist,

\begin{quote}
dass auf Grund derselben jede der Classen gleich dicht und ihre Anzahl möglichst klein werde.
\end{quote}

Die ganzen algebraischen Formen haben endlich vor den zerlegbaren Formen das voraus, dass sie allen rationalen Rechnungsoperationen --- nicht, wie diese, bloss dem in der Composition enthaltenen Multiplications-Verfahren --- unterworfen werden können; sie können also, genau so wie gewöhnliche ganze Zahlen oder wie ganze Functionen von Variabeln, zu einander addirt, mit einander multiplicirt und auch durch einander dividirt werden, und wenn alsdann die Rechnungsresultate, d.\,h.\ die aus der Rechnung hervorgehenden Formen durch die ihnen absolut äquivalenten linearen Grundformen ersetzt werden, so tritt an die Stelle der Gleichheit die Aequivalenz.

\Unit{de25}
\Folio{108}%

\begin{center}
{\large\bfseries \S~25.}\par
{\bfseries Die Fundamentalgleichungen; die Discriminanten-Formen und ihre Divisoren der verschiedenen Stufen.}
\end{center}

Wenn mit $x',\,x'',\,\ldots\,x^{(n+m)}$, wie in \S~8, die Elemente eines Fundamentalsystems der Art $\mathfrak{S}$ bezeichnet und die $n$ Conjugirten jedes Elements durch untere Indices von einander unterschieden werden, so bilden die $n(n+m)$ ganzen algebraischen Grössen
\[
x_i^{(k)}\qquad (i=1,2,\ldots\,n;\ k=1,2,\ldots\,n+m)
\]
ein System, aus welchem das fundamentale System der Discriminanten hervorgeht, wenn man die verschiedenen Determinanten $n$\textsuperscript{ter} Ordnung des Systems $x_i^{(k)}$ bildet und jede derselben zum Quadrat erhebt. Nun ist schon a.~a.~O. eine „Form“ gebildet worden, welche dieses Discriminanten-System vertritt, indem ein System von $m(m+n)$ „Unbestimmten“
\[
x_h^{(k)}\qquad (h=n+1,n+2,\ldots\,n+m;\ k=1,2,\ldots\,n+m)
\]
eingeführt und alsdann das Determinanten-Quadrat
\[
\lvert x_{k'}^{(k)}\rvert^2\qquad (k,k'=1,2,\ldots\,n+m)
\]
gebildet wurde. Es ist dies gemäss der Definition \S~15, I eine ganze (rationale) Form des natürlichen Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ mit den $m(m+n)$ Unbestimmten $x_{n+1}^{(k)},\,x_{n+2}^{(k)},\,\ldots\,x_{n+m}^{(k)}$, und diese kann durch jede ihr absolut äquivalente Form, z.~B. auch durch eine lineare, ersetzt werden. Eine solche Form soll nunmehr als „\emph{Discriminanten-Form} der Art $\mathfrak{S}$ oder des Art-Bereichs $(\mathfrak{S})$“ bezeichnet werden; denn sie repräsentirt --- wie die Darlegungen in \S~8, verbunden mit den Entwickelungen in \S~22, ergeben --- den Complex der sämmtlichen Discriminanten des Art-Bereichs. Nämlich:

\begin{quote}
I.\quad Die Discriminanten-Form ist der grösste gemeinschaftliche Theiler aller Discriminanten von je $n$ ganzen algebraischen \emph{Formen} des Art-Bereichs und als solcher dessen vollständige Invariante.
\end{quote}

Wenn für einen Art-Bereich $(\mathfrak{S})$ ein Fundamentalsystem von nur $n$ Elementen existirt, so gehört die Discriminanten-Form der Hauptclasse an, und an ihre Stelle tritt dann jene ganze rationale Form von $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$, welche in \S~8 „die Discriminante der Art“ genannt worden ist.

Nach der im Anfange des vorigen Paragraphen aufgestellten Definition repräsentirt der Ausdruck
\[
u'x'+u''x''+\cdots+u^{(n+m)}x^{(n+m)}
\]
\Folio{109}%
eine „lineare, eigentlich primitive Fundamentalform“ mit den Unbestimmten $u$, und soll, weil er die Art $\mathfrak{S}$ repräsentirt, wenn an Stelle der Unbestimmten $u$ ganze Grössen des natürlichen Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ treten, einfach mit $\mathfrak{S}$ bezeichnet werden. Wird das Product
\[
\prod_i(x-u'x_i'-u''x_i''-\cdots-u^{(n+m)}x_i^{(n+m)})\qquad(i=1,2,\ldots\,n)
\]
mit $\mathfrak{F}(x)$ und das Product
\[
\prod_h(x-u'x_h'-u''x_h''-\cdots-u^{(n+m)}x_h^{(n+m)})\qquad(h=n+1,n+2,\ldots\,n+m),
\]
in welchem die Grössen $x_h$, wie oben, $m(m+n)$ Unbestimmte bedeuten, mit $F(x)$ bezeichnet, so genügt jene mit $\mathfrak{S}$ bezeichnete eigentlich primitive Fundamentalform der Gleichung
\[
\mathfrak{F}(\mathfrak{S})=0,
\]
welche desshalb die „\emph{Fundamentalgleichung} des Art-Bereichs $(\mathfrak{S})$“ genannt werden soll.

Dem in \S~8 aufgestellten Determinantensatze kann auf Grund der späteren Entwickelungen eine einfachere Fassung gegeben werden. Dort lautete nämlich der Satz so, dass die $n(n-1)$\textsuperscript{te} Potenz der Determinante von $n$ linearen Ausdrücken
\[
\sum_k a_{ik}u_k\qquad (i,k=1,2,\ldots\,n)
\]
eine lineare ganze homogene Function der Coefficienten $\Phi$ ist, welche bei der Entwickelung des Productes
\[
\prod_{h,i}\left(\sum_k a_{hk}u_k-\sum_k a_{ik}u_k\right)\qquad(h,i,k=1,2,\ldots\,n;\ h\gtrless i)
\]
auftreten. Da hiernach $\lvert a_{ik}\rvert^{n(n-1)}$ für das „Modulsystem“ $\Phi$ congruent Null, also auch durch jede \emph{Form} theilbar ist, deren Coefficienten die Elemente dieses Modulsystems sind, so ist
\[
\lvert a_{ik}\rvert^{n(n-1)}\quad\text{\emph{theilbar durch}}\quad\prod_{h,i}\left(\sum_k a_{hk}u_k-\sum_k a_{ik}u_k\right)\qquad(h,i,k=1,2,\ldots\,n),
\]
im Sinne der absoluten Aequivalenz.

Die Discriminante der Gleichung $\mathfrak{F}(x)=0$ ist ein Theiler der Discriminante der Gleichung $\mathfrak{F}(x).F(x)=0$, und diese wiederum, gemäss jenem Determinantensatze, wie er hier formulirt worden ist, ein Theiler von
\[
\lvert x_{k'}^k\rvert^{n(n-1)}\qquad(k,k'=1,2,\ldots\,n).
\]
Mit Benutzung des obigen Satzes I folgt also der Satz:

\begin{quote}
II.\quad Für jeden Art-Bereich ist die Discriminante der Fundamentalgleichung ein Theiler der $\tfrac12 n(n-1)$\textsuperscript{ten} Potenz der Discriminanten-Form, und enthält daher ausser der Discriminanten-Form selbst nur noch Theiler derselben.
\end{quote}

\Folio{110}%
Werden alle einzelnen Elemente des Fundamentalsystems $x',\,x'',\,x''',\,\ldots$ als ganze Functionen $(n-1)$\textsuperscript{ten} Grades von $\mathfrak{S}$ ausgedrückt, so erscheinen die Coefficienten als Brüche, und zwar als ganze rationale Formen des Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, dividirt durch die Discriminante der Fundamentalgleichung. In der reducirten Gestalt haben diese Brüche also nur solche Nenner, welche Theiler der Discriminante der Fundamentalgleichung sind. Denkt man sich alle diese Nenner, welche ganze ganzzahlige Functionen der Variabeln $\mathfrak{R}$ und der Unbestimmten $u$ sind, nach \S~4 in ihre irreductibeln Factoren zerlegt, und dieselben in zwei Gruppen gesondert, von denen die eine die (eigentlich oder uneigentlich) primitiven \emph{Formen} (mit den Unbestimmten $u$), die andere die rationalen \emph{Grössen} des Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ umfasst, so kann die Discriminante der Fundamentalgleichung nur in \emph{dem} Falle, nach Division durch die Discriminanten-Form, noch Theiler derselben enthalten, wenn überhaupt Factoren jener zweiten Gruppe vorkommen. Ist dies also nicht der Fall, so ist die Discriminante der Fundamentalgleichung der Discriminanten-Form äquivalent, wenigstens in jenem früheren weiteren Sinne, dass sich die eine von der anderen nur durch Factoren unterscheidet, welche (eigentlich oder uneigentlich) primitive Formen sind. Man findet aber leicht Beispiele von Art-Bereichen, für welche eine solche Aequivalenz nicht besteht, also die Discriminante der Fundamentalgleichung einzelne irreductible Divisoren der Discriminanten-Form, und zwar solche erster Stufe, in grösserer Anzahl enthält, als die Discriminanten-Form selbst. Anders verhält es sich bei der Haupt-Art, welche nunmehr allein betrachtet werden soll.

Sind $x',\,x'',\,\ldots\,x^{(n+m)}$ die Elemente des Fundamentalsystems der Haupt-Art $\mathfrak{S}$ oder der Gattung $\mathfrak{G}$, so soll die lineare eigentlich primitive Fundamentalform
\[
u'x'+u''x''+\cdots+u^{(n+m)}x^{(n+m)},
\]
weil sie alle ganzen algebraischen Grössen der Gattung repräsentirt, mit $\mathfrak{G}$ bezeichnet werden. Wird nun für eine Variable $\mathfrak{R}$
\[
\mathfrak{F}(\mathfrak{R})=\prod_i(\mathfrak{R}-u'x_i'-u''x_i''-\cdots-u^{(n+m)}x_i^{(n+m)})\qquad(i=1,2,\ldots\,n)
\]
gesetzt, die Discriminante der Gleichung $\mathfrak{F}(\mathfrak{R})=0$ mit $\mathfrak{D}$ und das Determinanten-Quadrat
\[
\lvert x_{k'}^k\rvert^2\qquad(k,k'=1,2,\ldots\,n)
\]
mit $D$ bezeichnet, so soll
\Folio{111}%
\begin{quote}
$\mathfrak{F}(\mathfrak{R})=0$ die „Fundamentalgleichung \emph{der Gattung}“,\\
$\mathfrak{D}$ die „Discriminante der Fundamentalgleichung \emph{der Gattung}“ und\\
$D$ die „Discriminanten-Form \emph{der Gattung}“
\end{quote}
genannt werden. Nach dem obigen Satze I ist alsdann $D$ der grösste gemeinschaftliche Theiler aller Discriminanten der Gattung, also auch ein Theiler von $\mathfrak{D}$, und nach dem Satze II ist $\mathfrak{D}$ wiederum ein Theiler von $D^{\frac12 n(n-1)}$. Bedeutet nun $\mathfrak{H}$ eine ganze algebraische Form, welche aus der Form $\mathfrak{G}$ entsteht, wenn die Unbestimmten $u',\,u'',\,\ldots$ durch $v',\,v'',\,\ldots$ ersetzt werden, unterscheidet man ferner die Conjugirten von $\mathfrak{G}$ und $\mathfrak{H}$, den conjugirten Werthen der Elemente $x$ entsprechend, durch untere Indices von einander, so ist
\[
\mathfrak{H}_i-\mathfrak{H}_k=\sum_h v^{(h)}(x_i^{(h)}-x_k^{(h)})\qquad(h=1,2,\ldots\,n+m).
\]
Dieser Ausdruck stellt eine ganze algebraische Form dar, welche nach \S~17, II durch den algebraischen Divisor
\[
\operatorname{mod}\Bigl[\sum_h u^{(h)}(x_i^{(h)}-x_k^{(h)})\Bigr]\quad\text{oder}\quad\operatorname{mod}[\mathfrak{G}_i-\mathfrak{G}_k]\qquad(h=1,2,\ldots\,n+m)
\]
theilbar ist, und nach der in \S~14 eingeführten Bezeichnungsweise ist daher
\[
\frac{\mathfrak{H}_i-\mathfrak{H}_k}{\mathfrak{G}_i-\mathfrak{G}_k}\operatorname{Fm}(\mathfrak{G}_i-\mathfrak{G}_k)
\]
eine ganze algebraische Form. Demgemäss ist auch
\[
\operatorname{Fm}(\mathfrak{G}_i-\mathfrak{G}_k)\cdot\sum_k\frac{\mathfrak{H}_i-\mathfrak{H}_k}{\mathfrak{G}_i-\mathfrak{G}_k}\qquad(k=1,2,\ldots\,i-1,i+1,\ldots\,n)
\]
eine ganze algebraische Form und zwar von der Gattung $\mathfrak{G}_i$. Denkt man sich $\mathfrak{H}$ als ganze Function $(n-1)$\textsuperscript{ten} Grades von $\mathfrak{G}$ dargestellt, so erscheinen, wie oben erwähnt, die Coefficienten als Brüche mit Nennern, deren irreductible Factoren dort in zwei Gruppen gesondert worden sind. Die Factoren der ersten Gruppe, welche in den Nennern vorkommen, können nun, da sie primitive Formen sind, weggeschafft werden, wenn $\mathfrak{H}$ mit einer dazu erforderlichen primitiven Form multiplicirt wird. Nachdem dies geschehen, mögen alle diejenigen Glieder der Form weggelassen werden, in welchen die Coefficienten der Potenzen von $\mathfrak{G}$ \emph{ganz} sind. Ist alsdann $\mathfrak{G}^m$ die höchste Potenz von $\mathfrak{G}$, welche in der resultirenden Form, die mit $\mathfrak{H}^0$ bezeichnet werden möge, vorkommt, so ist der Coefficient von $\mathfrak{G}^m$ ein Bruch, dessen Nenner $N$, da er nur Factoren jener zweiten Gruppe enthält, eine Grösse des Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ ist. Derselbe Coefficient bildet aber,
\Folio{112}%
multiplicirt mit $(n-m)$, den Coefficienten von $\mathfrak{G}^{m-1}$, d.~h. der höchsten Potenz von $\mathfrak{G}$, in der Form
\[
\operatorname{Fm}(\mathfrak{G}_i-\mathfrak{G}_k)\cdot\sum_k\frac{\mathfrak{H}_i^0-\mathfrak{H}_k^0}{\mathfrak{G}_i-\mathfrak{G}_k}\qquad(k=1,2,\ldots\,i-1,i+1,\ldots\,n),
\]
und wenn also der Nenner $N$ nicht eine in $(n-m)$ enthaltene Zahl ist, so kann aus dieser Form auf die angegebene Weise eine neue gebildet werden, welche in Beziehung auf $\mathfrak{G}$ nur vom $(m-2)$\textsuperscript{ten} Grade ist. Solche Formen können aber nicht von beliebig kleinem Grade $m$ existiren, namentlich nicht solche, für welche $m=0$ ist, und es ergiebt sich demnach, dass, wenn die mit $x',\,x'',\,\ldots$ bezeichneten Elemente der Form $\mathfrak{H}$ als ganze Functionen von $\mathfrak{G}$ dargestellt werden, in den Coefficienten als Nenner nur eigentlich primitive Formen und solche Factoren der Discriminanten-Form auftreten können, welche uneigentlich primitive Formen mit den Unbestimmten $u$ oder ganze Zahlen aus der Reihe $2,\,3,\,\ldots\,n-2$ sind. Diese Zahlenreihe kann noch weiter beschränkt werden, aber statt hierauf näher einzugehen, soll die wichtigere Bemerkung angefügt werden, dass diese Zahlenreihe und demnach die zweite Alternative überhaupt wegfällt, wenn die Gattung $\mathfrak{G}$ keine Conjugirte hat, also eine \emph{Galois}sche Gattung ist. In diesem Falle kann nämlich die Form
\[
\frac{\mathfrak{H}_i^0-\mathfrak{H}_k^0}{\mathfrak{G}_i-\mathfrak{G}_k}\operatorname{Fm}(\mathfrak{G}_i-\mathfrak{G}_k)
\]
selbst, weil sie alsdann ebenfalls zur Gattung $\mathfrak{G}$ gehört, an Stelle der oben daraus gebildeten Summe, zur Reduction verwendet werden, und wenn man diese aus $\mathfrak{H}^0$ gebildete Form mit $\mathfrak{H}'$ bezeichnet, dann aus $\mathfrak{H}'$ ebenso eine Form $\mathfrak{H}''$ u.~s.~w. bildet, so reducirt sich $\mathfrak{H}^{(m)}$ einfach auf den Coefficienten, welcher in $\mathfrak{H}^0$ mit $\mathfrak{G}^m$ multiplicirt ist. Da dieser Coefficient hiernach eine ganze rationale Grösse des Bereichs sein muss, so kann ein Nenner $N$ der zweiten Gruppe überhaupt nicht vorkommen. Die vorstehende Deduction stimmt ihrem wesentlichen Inhalte nach mit derjenigen überein, welche ich in \S~5 meiner Abhandlung „über die Discriminante algebraischer Functionen einer Variabeln\footnote{Journal für Mathematik, Bd.~91, S.~301 sqq.}“ gegeben habe; aber mit Hülfe der in der vorliegenden Arbeit enthaltenen Entwickelungen konnte die Darstellung vereinfacht und der Kern der Sache bloss gelegt werden. Die Deduction zeigt,

\Folio{113}%
\begin{quote}
III.\quad dass für irgend eine Gattung $\mathfrak{G}$ die Discriminante der Fundamentalgleichung $\mathfrak{D}$ entweder mit der Discriminanten-Form der Gattung $D$ im Sinne der vollständigen absoluten Aequivalenz (\S~22, $\mathrm{X}^0$) übereinstimmt oder doch, in demselben Sinne der Aequivalenz, ausser $D$ selbst nur noch solche Divisoren von $D$ enthalten kann, welche Formen höherer als erster Stufe oder --- falls die Gattung $\mathfrak{G}$ Conjugirte hat --- Zahlen aus der Reihe $2,\,3,\,\ldots\,n-2$ sind.
\end{quote}

Ob in Wirklichkeit solche überflüssigen Zahlentheiler in der Discriminante der Fundamentalgleichung vorkommen, habe ich noch nicht ermitteln können; ich habe mich vergeblich bemüht ein Beispiel dafür aufzufinden,\Slp{k113a} habe aber ebensowenig vermocht das Gegentheil zu beweisen. Jene Beschränkung ist also vielleicht unnöthig; im Wesentlichen hat das aus dem obigen (III) abzuleitende fernere Resultat,

\begin{quote}
IV.\quad dass die gesammte arithmetische Theorie der algebraischen Grössen auf eine Theorie der ganzen ganzzahligen Functionen von Variabeln und Unbestimmten zurückgeführt werden kann,
\end{quote}

seine Geltung; es ist für die früher allein betrachteten Divisoren erster Stufe auch von jeder Einschränkung zu befreien, und weil es auf diese angewendet und an denselben näher erläutert werden soll, möge es hiermit specieller formulirt werden:

\begin{quote}
$\mathrm{IV}^0$.\quad Die arithmetische Theorie der algebraischen Grössen eines durch $(\mathfrak{G},\allowbreak{}\mathfrak{R}',\allowbreak{}\mathfrak{R}'',\allowbreak{}\ldots\,\allowbreak{}\mathfrak{R}^{(\mathfrak{n}-1)})$ bezeichneten Gattungs-Bereichs ist durch die Theorie der ganzen rationalen „\emph{Formen}“ eines natürlichen Rationalitäts-Bereichs von $\mathfrak{n}$ Variabeln $(\mathfrak{R}^{0},\mathfrak{R}',\ldots\,\mathfrak{R}^{(\mathfrak{n}-1)})$ zu ersetzen, und zwar so, dass dabei an die Stelle der jenem Gattungs-Bereich angehörigen ganzen \emph{algebraischen} Formen $\mathfrak{m}$\textsuperscript{ter} Stufe diejenigen ganzen \emph{rationalen} Formen dieses natürlichen Rationalitäts-Bereichs treten, deren Stufenzahl $\mathfrak{m}+1$ ist.
\end{quote}

Einzig und allein die Formen höherer als erster Stufe, welche Factoren der Discriminanten-Form von $\mathfrak{G}$ sind, würden da, wo die obige zweite Alternative eintritt, eine besondere Behandlung (z.~B. ein Zurückgehen auf eine höhere Gattung) erfordern; für die Formen erster Stufe aber soll jene principiell wichtige Reduction vom Algebraischen auf das Rationale hier vollständig dargelegt werden.

Es bedeute $\mathfrak{F}(\mathfrak{R})=0$, wie oben, die Fundamentalgleichung der durch $\mathfrak{G}$ bezeichneten Gattung, so dass $\mathfrak{F}(\mathfrak{G})=0$ wird; es sei ferner $P$ eine
\Folio{114}%
irreductible ganze rationale Function der Variabeln $\mathfrak{R}',\,\mathfrak{R}'',\,\mathfrak{R}''',\,\ldots$, also eine Grösse des Rationalitäts-Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, und es sei endlich mit $F(\mathfrak{R})$ irgend eine ganze Function von $\mathfrak{R}$, deren Coefficienten Grössen desselben Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ sind, d.~h. also eine ganze ganzzahlige Function von $\mathfrak{R},\,\mathfrak{R}',\,\mathfrak{R}'',\,\mathfrak{R}''',\,\ldots$ bezeichnet. Alsdann lässt sich die nothwendige und hinreichende Bedingung dafür, dass
\[
\operatorname{Nm}F(\mathfrak{G})\equiv0\quad(\mathrm{mod.}\,P)
\]
sei, dadurch ausdrücken, dass die beiden Formen
\[
P+\mathfrak{v}\mathfrak{F}(\mathfrak{R}),\quad P+vF(\mathfrak{R})
\]
einen gemeinschaftlichen Theiler zweiter Stufe haben. Ist dies nämlich nicht der Fall, so kann die Resultante der Elimination von $\mathfrak{R}$ aus $\mathfrak{F}(\mathfrak{R})$ und $F(\mathfrak{R})$ nicht durch $P$ theilbar sein, und da dieselbe in der Form
\[
\Phi(\mathfrak{R})F(\mathfrak{R})+\Psi(\mathfrak{R})\mathfrak{F}(\mathfrak{R})
\]
dargestellt werden kann, so ist sie auch gleich $\Phi(\mathfrak{G})F(\mathfrak{G})$. Die Norm dieses Products $\operatorname{Nm}\Phi(\mathfrak{G})\cdot\operatorname{Nm}F(\mathfrak{G})$ ist also die $n$\textsuperscript{te} Potenz der Resultante und folglich $\operatorname{Nm}F(\mathfrak{G})$ nicht durch $P$ theilbar. Wenn aber andererseits jene beiden Formen einen gemeinsamen Theiler zweiter Stufe haben, so muss wenigstens einer der irreductibeln Factoren von $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ in $P+vF(\mathfrak{R})$ enthalten sein. Die erstere der beiden Formen ist eine Form zweiter Stufe, und ihre irreductibeln Factoren sind, wie nachher (S.~117) gezeigt werden soll, sämmtlich von einander verschieden. Wird von Formen höherer als zweiter Stufe abgesehen, d.~h. werden diese äquivalent Eins angenommen, so wie es bei den algebraischen Divisoren in \S\S~14 sqq. schon mit den Formen zweiter Stufe geschah, so lässt sich die Zerlegung durch folgende Aequivalenz darstellen:
\[
P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})\sim(P+\mathfrak{v}_1\mathfrak{F}_1(\mathfrak{R}))(P+\mathfrak{v}_2\mathfrak{F}_2(\mathfrak{R}))\ldots,\tag{A}
\]
und es ist hiernach die auf alle Wurzeln der Gleichung $\mathfrak{F}_1(\mathfrak{R})=0$ bezogene Norm von $\mathfrak{F}(\mathfrak{R})$ durch $P$ theilbar. Diese Norm ist ihrem absoluten Werthe nach mit $\operatorname{Nm}\mathfrak{F}_1(\mathfrak{G})$ identisch, so dass die Congruenz
\[
\operatorname{Nm}(P+\mathfrak{v}_1\mathfrak{F}_1(\mathfrak{G}))\equiv0\quad(\mathrm{mod.}\,P)\tag{B}
\]
besteht. Die Voraussetzung, dass die Form $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ in $P+vF(\mathfrak{R})$ enthalten sei, hat demnach in der That die Congruenz
\[
\operatorname{Nm}(P+vF(\mathfrak{G}))\equiv0\quad(\mathrm{mod.}\,P)
\]
\Folio{115}%
und also schliesslich auch die Congruenz
\[
\operatorname{Nm}F(\mathfrak{G})\equiv0\quad(\mathrm{mod.}\,P)
\]
zur Folge. --- Die obige Zerlegung der Form $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ in irreductible Formen zweiter Stufe kann aus der Zerlegung der Congruenz $\mathfrak{F}(\mathfrak{R})\equiv0\ (\mathrm{mod.}\,P)$ in ihre $(\mathrm{mod.}\,P)$ irreductibeln Factoren hergeleitet werden. Wird nämlich eine solche Zerlegung durch die Congruenz
\[
\mathfrak{F}(\mathfrak{R})\equiv f_1(\mathfrak{R})^{n_1}f_2(\mathfrak{R})^{n_2}\ldots\quad(\mathrm{mod.}\,P)\tag{C}
\]
dargestellt, in welcher unter den Functionen $f_1(\mathfrak{R}),\,f_2(\mathfrak{R}),\,\ldots$ irreductible, im Sinne der Congruenz modulo $P$, zu verstehen sind, so bedeutet diese Congruenz nichts Anderes als eine Gleichung
\[
\mathfrak{F}(\mathfrak{R})=f_1(\mathfrak{R})^{n_1}f_2(\mathfrak{R})^{n_2}\ldots+P\cdot\overline{\mathfrak{F}}(\mathfrak{R}).\tag{C\textsuperscript{0}}
\]
Da $\mathfrak{F}(\mathfrak{R})$ irreductibel ist, so kann der grösste gemeinschaftliche Theiler von $\overline{\mathfrak{F}}(\mathfrak{R})$ und $f_1(\mathfrak{R})^{n_1}$, im Sinne der Congruenz modulo $P$, nur eine Potenz von $f_1(\mathfrak{R})$ sein, deren Exponent kleiner als $n_1$ ist, und die Zerlegung von $\overline{\mathfrak{F}}(\mathfrak{R})$ liefert daher eine Gleichung
\[
\overline{\mathfrak{F}}(\mathfrak{R})=f_1(\mathfrak{R})^{m_1}f_2(\mathfrak{R})^{m_2}\ldots+P\cdot\overline{\overline{\mathfrak{F}}}(\mathfrak{R}),
\]
in welcher $n_1>m_1,\,n_2>m_2,\,\ldots$ ist. Zerlegt man hier wieder $\overline{\overline{\mathfrak{F}}}(\mathfrak{R})$ und fährt dann in derselben Weise fort, so gelangt man schliesslich zu einer Gleichung, in welcher die mit $P$ multiplicirte Function von $\mathfrak{R}$, im Sinne der Congruenz modulo $P$, keinen der Factoren $f_1(\mathfrak{R}),\,f_2(\mathfrak{R}),\,\ldots$ mehr enthält. Für einen dieser Factoren z.~B. für $f_1(\mathfrak{R})$ resultirt daher eine Gleichung
\[
\begin{aligned}
\mathfrak{F}(\mathfrak{R})={}&f_1(\mathfrak{R})^{n_1}\varphi(\mathfrak{R})+P f_1(\mathfrak{R})^{m_1}\varphi_1(\mathfrak{R})\\
&+P^2 f_1(\mathfrak{R})^{l_1}\varphi_2(\mathfrak{R})+\cdots+P^r\varphi_r(\mathfrak{R}),
\end{aligned}\tag{D}
\]
in welcher $\varphi_r(\mathfrak{R})$, nach dem Modul $P$ betrachtet, keinen Factor mit $\mathfrak{F}(\mathfrak{R})$ gemein hat, also $\operatorname{Nm}\varphi_r(\mathfrak{G})$ nicht durch $P$ theilbar ist, und in welcher überdies die Bedingungen
\[
n_1\geqq r,\qquad m_1\geqq r-1,\qquad l_1\geqq r-2,\ldots
\]
erfüllt sind. Wenn nun in der Gleichung $(D)$ für die Variable $\mathfrak{R}$ der Werth $\mathfrak{G}$ substituirt wird, so resultirt eine Gleichung für den Bruch
\[
\frac{P}{f_1(\mathfrak{G})}\operatorname{Nm}\varphi_r(\mathfrak{G}),
\]
welche denselben als \emph{ganze} algebraische Form charakterisirt, und da dieser Bruch auch als ein solcher mit dem Nenner $P$ dargestellt werden kann,
\Folio{116}%
so folgt, dass $P$ ein Theiler der Discriminanten-Form und zwar, da $P$ eine ganze rationale Grösse des Bereichs ist, zur zweiten Gruppe gehörig sein muss. Nach dem obigen Satze (III) existiren aber solche Theiler nicht, ausser etwa --- falls die Gattung $\mathfrak{G}$ Conjugirte hat --- Zahlen aus der Reihe $2,\,3,\,\ldots\,n-2$. Wenn ferner $P$ nicht Theiler der Discriminanten-Form und also auch nicht Theiler der Discriminante der Fundamentalgleichung ist, so ist überhaupt keiner der Exponenten $n_1,\,n_2,\,\ldots$ in der Congruenz $(C)$ grösser als Eins. Es ergiebt sich also aus vorstehender Entwickelung, dass --- abgesehen von dem Falle, wo $P$ eine der Zahlen $2,\,3,\,\ldots\,n-2$ und zugleich Theiler der Discriminanten-Form ist, und wo überdies die Gattung $\mathfrak{G}$ Conjugirte hat --- stets
\begin{quote}
die durch die Gleichung $(C^0)$ definirte Function $\overline{\mathfrak{F}}(\mathfrak{R})$, im Sinne der Congruenz modulo $P$, relativ prim gegen die Function $\mathfrak{F}(\mathfrak{R})$ und daher $\operatorname{Nm}\overline{\mathfrak{F}}(\mathfrak{G})$ nicht durch $P$ theilbar ist.
\end{quote}

Das hier entwickelte Resultat begründet die vollkommene Regularität der durch die Congruenz $(C)$ oder durch die Gleichung $(C^0)$ dargestellten Zerlegung der Congruenz $\mathfrak{F}(\mathfrak{R})\equiv0\ (\mathrm{mod.}\,P)$ in ihre irreductibeln Factoren. Es ergiebt sich daraus unmittelbar die Zerlegung von $P$ in die irreductibeln algebraischen Divisoren der Gattung $\mathfrak{G}$, auf welche im Anfange des \S~18 (S.~60) hingewiesen worden ist, nämlich\Slp{k116a}
\[
P\sim\operatorname{mod}[P+\mathfrak{v}_1 f_1(\mathfrak{G})]^{n_1}\cdot\operatorname{mod}[P+\mathfrak{v}_2 f_2(\mathfrak{G})]^{n_2}\ldots,\tag{A\textsuperscript{0}}
\]
so wie auch die Zerlegung der Form zweiter Stufe $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ in ihre irreductibeln Factoren:
\[
P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})\sim(P+\mathfrak{v}_1 f_1(\mathfrak{R})^{n_1})(P+\mathfrak{v}_2 f_2(\mathfrak{R})^{n_2})\ldots,\tag{\(A'\)}
\]
und es ist also in jener Aequivalenz $(A)$
\[
\mathfrak{F}_1(\mathfrak{R})=f_1(\mathfrak{R})^{n_1},\qquad\mathfrak{F}_2(\mathfrak{R})=f_2(\mathfrak{R})^{n_2},\ldots
\]
zu nehmen. Hieraus ist auch, wenn $F(\mathfrak{R})$, wie oben, irgend eine ganze ganzzahlige Function von $\mathfrak{R},\,\mathfrak{R}',\,\mathfrak{R}'',\,\ldots$ bedeutet, die Zerlegung der Formen
\[
F(\mathfrak{R})+\mathfrak{v}\mathfrak{F}(\mathfrak{R})\tag{E}
\]
(wie bei $(A)$, im Sinne der Aequivalenz) herzuleiten. Unter den irreductibeln Formen zweiter Stufe, welche bei Fixirung von $\mathfrak{F}(\mathfrak{R})$ als Factoren der unendlich vielen Formen $(E)$ auftreten, bilden diejenigen die Hauptclasse (im Sinne der relativen durch Fixirung von $\mathfrak{F}(\mathfrak{R})$ bedingten Aequivalenz, genau übereinstimmend mit der in \S~23, I gegebenen Definition), welche unter
\Folio{117}%
den Formen $(E)$ selbst vorkommen, also aus zwei Gliedern bestehen, deren eines $\mathfrak{F}(\mathfrak{R})$ selbst zum Coefficienten hat. Im Uebrigen sind es nämlich Formen $P+\mathfrak{v}_k f_k(\mathfrak{R})^{n_k}$, welche die irreductibeln Factoren der Formen $(E)$ bilden.

Es ist wohl zu beachten, dass die Formen zweiter Stufe $P+\mathfrak{v}_k f_k(\mathfrak{R})^{n_k}$, auch wenn $n_k>1$ ist, irreductibel sind. Die Zerlegung $(A')$ der Formen $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ ergiebt also, wie oben (S.~114) schon im Voraus erwähnt worden ist, stets ungleiche irreductible Factoren; aber bei der Zerlegung $(A^0)$ von $P$ in algebraische Divisoren kommen dann und nur dann Divisoren mehrfach vor, wenn $P$ ein irreductibler Factor der Discriminanten-Form ist. Ist dies nämlich nicht der Fall, so sind --- wie schon oben (S.~116) hervorgehoben worden --- die Zahlen $n_1,\,n_2,\,\ldots$ sämmtlich nur gleich Eins. Wenn andererseits $P$ Factor der Discriminanten-Form ist, so muss wenigstens eine der Zahlen grösser als Eins sein, weil dann die Function $\mathfrak{F}(\mathfrak{R})$ mit ihrer nach $\mathfrak{R}$ genommenen Ableitung, im Sinne der Congruenz modulo $P$, einen gemeinsamen Theiler hat. Der hier bewiesene Satz kann dahin formulirt werden,
\begin{quote}
dass von den sämmtlichen irreductibeln ganzen rationalen Grössen eines Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ nur alle diejenigen, welche Theiler der Discriminanten-Form der Gattung $\mathfrak{G}$ sind, irreductible algebraische Divisoren der Gattung mehrfach enthalten.\Slp{k117a}
\end{quote}
Für den Fall, wo die Gattung $\mathfrak{G}$ Conjugirte hat, kann der Satz ohne Weiteres aus der Geltung des Satzes für eine die Gattung $\mathfrak{G}$ enthaltende \emph{Galois}sche Gattung erschlossen werden.

Tritt an Stelle eines beliebigen Rationalitäts-Bereichs $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ der absolute der gewöhnlichen ganzen Zahlen, so ist $P$ Primzahl und die oben eingeführte Grösse $\mathfrak{R}$ die einzige Variable; es existiren also keine Formen höherer als zweiter Stufe, und jene Zerlegung $(A')$ der Form zweiter Stufe $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ in ihre irreductibeln Factoren gilt also im Sinne der vollständigen absoluten Aequivalenz (\S~22, $\mathrm{X}^0$). Der Sache nach stimmt jene Zerlegung mit derjenigen der Congruenz $\mathfrak{F}(\mathfrak{R})\equiv0\ (\mathrm{mod.}\,P)$ überein, und die Benutzung \emph{dieser} für die Zerlegung $(A^0)$ einer Primzahl $P$ in ihre algebraischen Primtheiler oder (nach der \emph{Kummer}schen Ausdrucksweise) in ihre idealen Primfactoren ist ebenso einfach als natürlich. Wie schon in \S~19 (S.~69) erwähnt, habe ich gleich im Anfange meiner Beschäftigung mit der Theorie der algebraischen Zahlen den Versuch gemacht, die Theorie der höheren Congruenzen dafür zu benutzen, und wenn man von den Factoren der Discriminante absieht, so gelingt dies auch in der elementarsten und leichtesten
\Folio{118}%
Weise. Denn bei der Uebertragung der \emph{Kummer}schen Definition der idealen Zahlen auf ganzzahlige Functionen einer Wurzel einer ganzzahligen Gleichung $\varphi(x)=0$ handelt es sich nur darum, für die Coefficienten einer ganzen ganzzahligen Function $\psi(x)$ die linearen Congruenz-Bedingungen aufzustellen, unter denen die Eliminations-Resultante von $\varphi(x)$ und $\psi(x)$ durch eine Primzahl $p$ theilbar wird; offenbar müssen aber dann $\varphi(x)$ und $\psi(x)$, modulo $p$ betrachtet, einen gemeinsamen Theiler haben, und jene Congruenz-Bedingungen bestehen also einfach darin, dass $\psi(x)$ irgend einen der modulo $p$ irreductibeln Factoren von $\varphi(x)$, im Sinne einer Congruenz modulo $p$, als Theiler enthalten muss. Es ist dies fast nur eine andere Einkleidung jener elementaren Resultate, welche in der schon in \S~21 (S.~80) citirten \emph{Schönemann}schen Abhandlung\footnote{Journal f. Mathematik Bd.~31, S.~269.} entwickelt sind. Ganz anders verhält es sich aber, wenn die Primfactoren der Discriminante mit in Betracht gezogen werden. Ein Versuch, auch diese in einer Theorie mit zu umfassen, welche auf jener beschränkten Darstellungsweise der complexen Zahlen (als ganze Functionen einer einzigen ganzen algebraischen Zahl) aufgebaut ist, liegt in der \emph{Zolotareff}schen Arbeit vor, die im neusten Bande des \emph{Resal}schen Journals veröffentlicht ist. Dieser Versuch ist aber, wie ich glaube, verfehlt; und nach den von \emph{Zolotareff} im Eingange seiner Arbeit citirten \emph{Dedekind}schen Publicationen aus dem Jahre 1871, in welchen mit voller Klarheit und Schärfe die Nothwendigkeit dargethan ist, jene beschränkte Grundlage der complexen Zahlentheorie aufzugeben, musste ein Versuch, dieselbe dennoch beizubehalten, von vorn herein, als der Natur der Sache widersprechend, aussichtslos erscheinen. Nicht bei irgend einer speciellen Gleichung einer Gattung algebraischer Zahlen, sondern nur bei der \emph{Fundamentalgleichung}, deren Bildung sich einerseits auf die Construction des Fundamentalsystems und andererseits auf die Association der „Formen“ stützt, ist jene Anknüpfung an die Theorie der höheren Congruenzen von Erfolg. Da in dem hier betrachteten Falle des absoluten Rationalitäts-Bereichs die Discriminanten-Form einer gewöhnlichen ganzen Zahl äquivalent ist, so kann diese selbst unter $D$ verstanden werden, und der Quotient $\dfrac{\mathfrak{D}}{D}$ ist alsdann eine primitive Form mit den Unbestimmten $u$, welche nur, falls die Gattung $\mathfrak{G}$ Conjugirte hat, noch mit Potenzen von Primfactoren von $D$, die kleiner als $n-1$ sind, multiplicirt sein kann. Ist dies wirklich der Fall, so hat natürlich auch die
\Folio{119}%
Discriminante jeder speciellen Zahlengleichung der Gattung $\mathfrak{G}$ dieselben überflüssigen Factoren, aber auch wenn es nicht der Fall und der Quotient $\dfrac{\mathfrak{D}}{D}$ also nur eine primitive Form ohne Zahlenfactor ist, kann dieselbe doch für alle ganzzahligen Werthe der Unbestimmten $u$ einen und denselben Theiler enthalten; denn dies tritt z.~B. ein (vgl. \S~8 am Schlusse, S.~25), wenn die primitive Form sich als ganze homogene Function von lauter Ausdrücken $u^p-u$ darstellen lässt und $p$ Primzahl ist. Ein solcher Fall liegt bei einer von Herrn \emph{Dedekind} angegebenen Gattung algebraischer Zahlen vor, die durch die kubische Gleichung $\alpha^3-\alpha^2-2\alpha-8=0$ definirt wird\footnote{\emph{R. Dedekind}, „Ueber den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen.“ Abhandlungen der Königl. Gesellschaft der Wissensch. zu Göttingen. Bd.~23, S.~30.}. Hierbei ist, wenn $u$ eine Unbestimmte bedeutet, $\alpha+\dfrac{4u}{\alpha}$ Wurzel einer Fundamentalgleichung, und deren Discriminante enthält ausser $D$ nur das Quadrat der primitiven Form $2u^3+u^2+u-2$, welche allerdings für alle ganzzahligen Werthe von $u$ durch $2$ theilbar wird. Ich selbst habe bei meiner ersten Beschäftigung mit dieser Theorie im Jahre 1858 ein ähnliches Beispiel bei den dreizehnten Wurzeln der Einheit gefunden. Diese Beispiele zeigen eben nur, dass die Association der Formen nicht bloss in der allgemeinen Theorie der algebraischen Grössen, sondern selbst in der specielleren der algebraischen Zahlen der Natur der Sache entspricht. Doch darf hier nicht unerwähnt bleiben, dass merkwürdiger Weise auch bei dieser elementareren Frage der Darstellung der complexen Zahlen, ganz analog wie bei der höheren Frage der Darstellung ihrer Primtheiler, eine zweite Art der Association, nämlich die von algebraischen Zahlen höherer Ordnung, zu demselben Ziele führt. In der That sieht man leicht, dass die Unbestimmten jener primitiven Form, welche eine Wurzel der Fundamentalgleichung darstellt, stets als ganze \emph{algebraische} Zahlen dem angegebenen Zwecke gemäss bestimmt werden können, und wenn man z.~B. oben für $u$ eine dritte Wurzel der Einheit setzt, so wird die primitive Form ihrem absoluten Werthe nach gleich Eins.

\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
Kommen im Rationalitäts-Bereich überhaupt Variable $\mathfrak{R}$ vor, so enthält die Discriminanten-Form stets Formen höherer Stufen als mehrfache
\Folio{120}%
Theiler; sie bilden „die Singularitäten“ der Discriminanten-Form, deren Untersuchung das grösste Interesse aber auch wohl grosse Schwierigkeiten bietet. Um so mehr ist es hervorzuheben, dass in einer von Herrn \emph{Netto} neuerdings veröffentlichten Arbeit\footnote{\emph{E. Netto}, „Zur Theorie der Discriminanten“. Journal f. Mathematik, Bd.~90, S.~164.}, welche die algebraischen Probleme ebenfalls, wie es hier geschehen, im Geiste der Arithmetik behandelt, schon eine Reihe von Resultaten jener Art entwickelt sind. Um deren Bedeutung für die allgemeine Theorie der algebraischen Grössen darzulegen, muss ich an die aus einem Rationalitäts-Bereich $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\,\mathfrak{f}_n)$ hervorgehenden Gattungen anknüpfen, welche den Gegenstand der Erörterungen des \S~12 bilden. Die ganzen algebraischen Grössen dieser Gattungen sind ganze Functionen der Variabeln $x_1,\,x_2,\,\ldots\,x_n$ und also algebraische Functionen der mit $\mathfrak{f}_1,\,\mathfrak{f}_2,\,\ldots\,\mathfrak{f}_n$ bezeichneten elementaren symmetrischen Functionen derselben $n$ Variabeln $x$. In jeder dieser Gattungen existiren Fundamentalsysteme von nur ebenso viel Elementen, als die Ordnung der Gattung beträgt (vgl. \S~12, S.~39), und diese Ordnung ist oben (\S~12, S.~35), wie auch a.~a.~O. von Herrn \emph{Netto}, mit $\varrho$ bezeichnet worden. An die Stelle der Discriminanten-Form tritt demnach\footnote{Vgl. den oben (S.~108) an den Satz I angeschlossenen Zusatz.} eine „Discriminante der Gattung“, und diese ist eine Potenz der Discriminante der Gleichung
\[
x^n-\mathfrak{f}_1 x^{n-1}+\mathfrak{f}_2 x^{n-2}-\cdots\pm\mathfrak{f}_n=0,
\]
deren Exponent in der \emph{Netto}schen Arbeit bestimmt wird. Die Discriminante jeder einzelnen Gleichung der Gattung ist durch diese Discriminante der Gattung theilbar, und überdies enthält, wie von Herrn \emph{Netto} gezeigt wird, jede der Gleichungs-Discriminanten (nach der hier angenommenen Terminologie) noch Divisoren-Systeme oder Formen höherer Stufe als Theiler, welche zugleich mehrfache Theiler der Discriminanten-Form selbst sind. Wenn diese \emph{Netto}schen Resultate sich, wie es mir wahrscheinlich ist, auch für die hier eingeführte Fundamentalgleichung verwenden lassen, so würden sie Beiträge zur Erkenntniss jener primitiven Form $\dfrac{\mathfrak{D}}{D}$ (namentlich in Bezug auf ihre Divisoren höherer Stufe) liefern, welche einen Hauptgegenstand der obigen Entwickelungen (vgl. den Satz III) bildet.

Für einen natürlichen Rationalitäts-Bereich von $\mathfrak{n}-1$ Variabeln $(\mathfrak{R}',\,\mathfrak{R}'',\,\ldots\,\mathfrak{R}^{(\mathfrak{n}-1)})$ repräsentirt eine bestimmte Gattung algebraischer Grössen
\Folio{121}%
insofern eine $(\mathfrak{n}-1)$-fache Mannigfaltigkeit, als jedem System reeller Werthe der $\mathfrak{n}-1$ Variabeln $\mathfrak{R}$ eine Gattung algebraischer Grössenwerthe $\mathfrak{G}$ entspricht. Das Gleichungssystem, welches dadurch entsteht, dass die Discriminanten-Form $D$ gleich Null gesetzt wird, definirt den „Ort“ derjenigen Punkte der $(\mathfrak{n}-1)$-fachen Mannigfaltigkeit $\mathfrak{R}$, für welche alle Elemente des Fundamentalsystems und daher \emph{alle} Grössen der Gattung mit conjugirten zusammenfallen, wo also der Gattungsbegriff eigentlich aufhört. Dieser Ort ist im Allgemeinen eine $(\mathfrak{n}-2)$-fache Mannigfaltigkeit, aber es können auch „isolirte“ Mannigfaltigkeiten geringerer Ausdehnung dazu gehören, wie ich schon an dem Beispiele der durch biquadratische Gleichungen definirten Gattungen gezeigt habe\footnote{Vgl. meine beiden im Monatsbericht der Berliner Akademie vom Febr.~1878 veröffentlichten Mittheilungen, in denen überhaupt den obigen verwandte Entwickelungen gegeben sind.}. Die Mannigfaltigkeiten geringerer Ausdehnung werden von denjenigen Punkten $\mathfrak{R}$ erfüllt, für welche mehr als zwei conjugirte Reihen von Elementen des Fundamentalsystems, z.~B. also drei Reihen oder zwei Paare von Reihen, mit einander identisch werden, und alle diese besonderen Mannigfaltigkeiten bilden die „Singularitäten“ jener gesammten durch $D=0$ repräsentirten $(\mathfrak{n}-2)$-fachen Mannigfaltigkeit. Die für irgend eine Gattung $\mathfrak{G}$ --- also allgemeiner als für eine einzelne \emph{Gleichung} --- zu bildenden \emph{Sturm}schen Reihen haben keine andere Bestimmung als die weitere Sonderung der durch die $(\mathfrak{n}-2)$-fache Mannigfaltigkeit $D=0$ von einander abgetrennten $(\mathfrak{n}-1)$-fach ausgedehnten Gebiete, gemäss der Anzahl reeller oder complexer Reihen conjugirter Elemente des Fundamentalsystems, und da diese Gebietstheile nur durch jene Singularitäten von einander geschieden sind, so ist für die Bildung einer \emph{Sturm}schen Reihe ganzer rationaler Functionen der Variabeln $\mathfrak{R}$ allein der Gesichtspunkt massgebend, dass sie, gleich Null gesetzt, $(\mathfrak{n}-2)$-fache Mannigfaltigkeiten darstellen sollen, welche bestimmte von jenen Singularitäten enthalten und im Uebrigen mit der Mannigfaltigkeit $D=0$ nichts gemeinsam haben. \emph{Die ganze theoretische Bedeutung der Sturmschen Reihen geht hiernach in jenen „Singularitäten der Discriminantenform“ vollständig auf}\footnote{Es ist wohl zu unterscheiden zwischen dem ursprünglichen, klassischen \emph{Sturm}schen \emph{Verfahren} und den später so viel behandelten \emph{Sturm}schen Reihen oder Functionen. Jenes Verfahren bewährt sich gerade auch in denjenigen Entwickelungen, welche über den beschränkten Standpunkt der \emph{Sturm}schen Reihen hinaus führen. (Vgl. meine citirte Mittheilung im Monatsbericht d. Berl. Akademie vom Febr.~1878 S.~149.)}; und diese Singularitäten selbst
\Folio{122}%
sind --- von jenen Hülfsmitteln der Anschauung losgelöst und rein arithmetisch aufgefasst --- nichts Anderes als
\begin{quote}
V.\quad \emph{die in der Discriminantenform als mehrfache Theiler enthaltenen Formen höherer Stufe.}
\end{quote}

Aber diese arithmetische Auffassung greift in derselben Weise über jene „geometrische“ hinaus wie in \S~22 $\mathrm{XIII}^0$ (S.~92) bei der Zerlegung einer Form in ihre irreductibeln Factoren, wenn hier wie dort unter den Formen auch solche vorkommen, die für keinerlei Werthsysteme der Variabeln $\mathfrak{R}$ gleich Null werden und sich also der bildlichen geometrischen Darstellung entziehen. Dass aber gerade auch derartige Formen, unter diesen auch reine \emph{Zahlen}, als Discriminanten-Theiler wirklich vorkommen und von wesentlicher Bedeutung sein können, dafür habe ich bei meinen arithmetischen Untersuchungen über die singulären Moduln ein Beispiel in den Gleichungen gefunden, von denen die Theilung der elliptischen Functionen mit unbestimmten Moduln abhängt.

\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
Der eigentliche Ausgangspunkt für die vorliegende arithmetische Behandlung der algebraischen Grössen wurde in \S~3 durch die Einschränkung der allgemeinsten Rationalitäts-Bereiche gewonnen; aber es mussten dabei die Gattungs-Bereiche noch neben den natürlichen in Betracht gezogen werden. Gleich nach Einführung der Gattungen wurden alsdann in \S~8 die charakteristischen Invarianten derselben in den fundamentalen Systemen der Discriminanten ermittelt; aber der dortige Standpunkt gestattete noch keinen Einblick in ihren ganz verschiedenartigen Inhalt. Wenn jetzt in diesem Schlussparagraphen oben (IV) die weitere Einschränkung der Rationalitäts-Bereiche und hier (V) die Erkenntniss der verschiedenen Stufen der in der Discriminanten-Form enthaltenen Divisoren dargelegt werden konnte, so hat die arithmetische Theorie der algebraischen Grössen, indem sie in ihrer weiteren Entwickelung zur grösstmöglichen Vereinfachung und vollständigsten Klärung der eigenen Grundlagen geführt hat, ihre innere Wahrheit und Folgerichtigkeit dargethan.

\clearpage
\setcounter{footnote}{0}\selectlanguage{latin}\clearpage
\Unit{latin}

\Folio{123}%
\begin{center}{\LARGE\bfseries De unitatibus complexis.}\end{center}

\begin{center}Dissertatio inauguralis arithmetica{\footnote{Haec dissertatio aestate anni MDCCCXLV ordini philosophorum universitatis Berolinensis proposita eique ex auctoritate summi viri \emph{Lejeune-Dirichlet} probata est. Typis autem tum non excusa est nisi pars aliqua, scilicet paragraphi 1--16, quae publice prodiit d.~X. m.~Septembris a.~MDCCCXLV; quae sequuntur paragraphi 17--20 ineditae adhuc nunc primum evulgantur.}}.\end{center}

In principalia doctrinae numerorum incrementa introductionem numerorum complexorum, ipsi summo huius scientiae creatori debitam, referendam esse inter omnes constat. Qui numeri quam vim ad promovendam scientiam habeant, inde elucet, quod arcte et cum residuis potestatum et cum theoria formarum altiorum graduum et cum circuli sectione cohaerent. Summus \emph{Gauss} primus disquisitiones de numeris complexis formae $a+b\sqrt{-1}$ in publicum edidit, quarum theoriam postea Cl.~\emph{Lejeune-Dirichlet} uberius tractavit{\footnote{\emph{Crelle}s Journal Bd.~24.}}. Generalioris numerorum complexorum speciei mentionem fecit Cl.~\emph{Jacobi}, qui circuli sectionem pertractans in hanc quaestionem incidit{\footnote{Monatsberichte der Berliner Akademie, 1837 (S.~127 sqq.); v.~etiam commentationem Illi.~\emph{Eisenstein}. „Beiträge zur Kreistheilung“ (\emph{Crelle}s Journal Bd.~27).}}. Praeterea ad hanc partem doctrinae numerorum spectant et observatio Cli.~\emph{Jacobi}{\footnote{\emph{Crelle}s Journal Bd.~19 S.~314.}} et recentiore tempore disputatio Cli.~\emph{Kummer} „de numeris complexis qui unitatis radicibus et numeris integris realibus constant,“ et commentatio Illi.~\emph{Eisenstein} „de formis cubicis trium variabilium etc.“{\footnote{\emph{Crelle}s Journal Bd.~28.}}. --- Ex quo prospectu, quam pauca de numeris complexis huc usque in publicum edita sint, iam elucet, ideoque in sequentibus praecipue tantum ad illam Cli.~\emph{Kummer} disputationem lectorem reiicere potero. Cum vero nonnulla theoremata in illa commentatione iam tradita elegantius demonstrare mihi contigerit, etiamque alia quaedam nondum tradita ad perscrutandas unitates complexas adhibenda sint, cumque denique, quoad nunc possim,
\Folio{124}%
totum aliquod conficere velim, disquisitionem fere ab initio repetere praeferam. Quem ad finem pars prior huius dissertationis, unitatibus complexis deditae, illas disquisitiones numerorum complexorum quasi fundamentales continebit.

Denique adnotandum recentissimo tempore Clum.~\emph{Lejeune-Dirichlet}, dum in Italia versabatur, quaestiones de unitatibus principales ratione maxime generali latissimeque patente mira quidem simplicitate tractavisse, quarum rerum prospectum nunc in publicum editurus est. Quod quidem cum acciperem his meis disquisitionibus iam finitis, eas elaborare tamen non plane inutile videbatur, et quia hae quae proferentur methodi ab illis methodis generalibus omnino differunt, et quia in pertractandis unitatibus ex unitatis radicibus compositis quaestiones quaedam se offerunt, quas ipsas tanquam speciales alicuius momenti esse arbitror.

\Unit{la1}
\begin{center}{\Large\bfseries PARS PRIOR.}\end{center}

\begin{center}\textbf{\S~1.}\end{center}

Ne postea investigationum ordinem interrumpere oporteat, hoc quod sequitur lemma, cuius frequens erit usus et quo nonnullae demonstrationes praecidentur, antea praemittimus.

Sint aequationis algebraicae $n$\textsuperscript{ti} gradus coefficientibus integris (coefficiens ipsius $x^n$ sit unitas) $n$ radices: $\alpha,\ \beta,\ \gamma$ etc. atque eiusdem aequationis, si tanquam congruentiam modulo $p$ (ubi $p$ numerus primus) consideres, $n$ radices: $a,\ b,\ c$ etc.; sit porro $f(\alpha,\beta,\gamma,\ldots)$ functio radicum algebraica integra symmetrica, congruentiam
\[
f(\alpha,\beta,\gamma,\ldots)\equiv f(a,b,c,\ldots)\;(\mathrm{mod.}\,p)
\]
locum habere dico.

\emph{Dem.} Etenim quamque functionem radicum algebraicam integram symmetricam \emph{identice} tanquam functionem integram expressionum: $\alpha+\beta+\gamma+\cdots$, $\alpha\beta+\alpha\gamma+\cdots$ etc. repraesentari posse constat. Ergo $f(a,b,c,\ldots)$ eadem functio integra expressionum: $a+b+\cdots$, $ab+ac+\cdots$ etc., quae $f(\alpha,\beta,\gamma,\ldots)$ ipsarum $\alpha+\beta+\gamma+\cdots$, $\alpha\beta+\alpha\gamma+\cdots$ etc. sit oportet. Cum vero $a+b+c+\cdots$ coefficienti ipsius $x^{n-1}$ i.~e. quantitati $\alpha+\beta+\gamma+\cdots$ pariterque $ab+ac+\cdots$
\Folio{125}%
ipsi $\alpha\beta+\alpha\gamma+\cdots$ etc. secundum modulum $p$ congrua esse notum est, id quod contendimus facile concludi potest.

Nunc sit $\nu$ numerus primus, $\omega$ radix aequationis $\omega^\nu=1$ primitiva, sint porro $\varepsilon,\ \varepsilon_1,\ \ldots\ \varepsilon_{\lambda-1}$ periodi radicum $\omega$, quarum quaeque $\mu$ terminos contineat, ita ut habeamus $\lambda\mu=\nu-1$ et:
\[
\tag{I.}
\left\{\begin{aligned}\varepsilon&=\omega+\omega^{g^\lambda}+\omega^{g^{2\lambda}}+\cdots+\omega^{g^{(\mu-1)\lambda}},\\\varepsilon_1&=\omega^g+\omega^{g^{\lambda+1}}+\omega^{g^{2\lambda+1}}+\cdots+\omega^{g^{(\mu-1)\lambda+1}},\\&{}\kern3em\relax \vdots\qquad\quad\vdots\qquad\quad\vdots\\\varepsilon_{\lambda-1}&=\omega^{g^{\lambda-1}}+\omega^{g^{2\lambda-1}}+\omega^{g^{3\lambda-1}}+\cdots+\omega^{g^{\mu\lambda-1}},\end{aligned}\right.
\]
ubi $g$ est radix primitiva ipsius $\nu$. Ex quibus aequationibus statim colligitur:
\[
\varepsilon_{\varkappa\lambda+r}=\varepsilon_r\quad\text{et}\quad1+\varepsilon+\varepsilon_1+\cdots+\varepsilon_{\lambda-1}=0.
\]

Iam posito
\begingroup
\postdisplaypenalty=10000\relax
\[
a\varepsilon+a_1\varepsilon_1+a_2\varepsilon_2+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}=f(\varepsilon)\mbox{\footnotemark},
\]
\postdisplaypenalty=0\relax \footnotetext{Cum illa periodorum functio linearis eadem tanquam functio ipsius $\varepsilon$ rationalis integra repraesentari possit.}\endgroup
ubi literis: $a,\ a_1,\ \ldots\ a_{\lambda-1}$ numeri reales integri designantur, talem expressionem $f(\varepsilon)$ numerum complexum voco. Iam quia omnis periodorum functio rationalis tanquam omnium periodorum functio linearis repraesentari potest, productum numerorum complexorum rursum in formam ipsius $f(\varepsilon)$ redigi posse patet. Deinde eadem, qua Cl.~\emph{Kummer} in disputatione illa iam laudata (\S~1) usus est ratione, ex aequatione:
\[
a\varepsilon+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}=b\varepsilon+b_1\varepsilon_1+\cdots+b_{\lambda-1}\varepsilon_{\lambda-1}
\]
sequitur, ut sint $a=b,\ a_1=b_1,\ \ldots\ a_{\lambda-1}=b_{\lambda-1}$.

Numeri $f(\varepsilon_1),\ f(\varepsilon_2),\ \ldots\ f(\varepsilon_{\lambda-1})$ numero $f(\varepsilon)$ coniuncti dicuntur et facile, brevitatis causa $f(\varepsilon)=f,\ f(\varepsilon_1)=f_1$ etc. positis, aequationes sequentes locum habere elucet:
\[
\tag{II.}
\left\{\begin{aligned}a\varepsilon&+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}&&=f,\\a\varepsilon_1&+a_1\varepsilon_2+\cdots+a_{\lambda-1}\varepsilon&&=f_1,\\&\vdots\qquad\quad\vdots\qquad\vdots\\a\varepsilon_{\lambda-1}&+a_1\varepsilon+\cdots+a_{\lambda-1}\varepsilon_{\lambda-2}&&=f_{\lambda-1}.\end{aligned}\right.
\]
Quod aequationum systema ut secundum quantitates $a,\ a_1,\ \ldots$ solvamus, litera $\alpha$ aliquam aequationis $\alpha^\lambda=1$ radicem designamus. Tum aequatione prima in $1$, secunda in $\alpha$, tertia in $\alpha^2$ etc. postrema in $\alpha^{\lambda-1}$ ductis iisque additis aequationem:
\Folio{126}%
\[
\tag{III.}
\begin{gathered}(\varepsilon+\varepsilon_1\alpha+\varepsilon_2\alpha^2+\cdots+\varepsilon_{\lambda-1}\alpha^{\lambda-1})(a+a_1\alpha^{-1}+a_2\alpha^{-2}+\cdots+a_{\lambda-1}\alpha^{-(\lambda-1)})\\=f+f_1\alpha+f_2\alpha^2+\cdots+f_{\lambda-1}\alpha^{\lambda-1}\end{gathered}
\]
pro quaque unitatis radice $\lambda$\textsuperscript{ta} $\alpha$ obtinemus.

Cum vero expressio $\varepsilon+\varepsilon_1\alpha+\cdots+\varepsilon_{\lambda-1}\alpha^{\lambda-1}$ nihil aliud sit, nisi id quod Cl.~\emph{Jacobi} in commentatione illa iam supra laudata{\footnote{Monatsberichte der Berliner Akademie 1837 (S.~128).}} signo $F(\alpha)$ denotat, formulam l.~c. traditam in auxilium vocamus:
\[
(\varepsilon+\varepsilon_1\alpha+\cdots+\varepsilon_{\lambda-1}\alpha^{\lambda-1})(\varepsilon+\varepsilon_1\alpha^{-1}+\cdots+\varepsilon_{\lambda-1}\alpha^{-(\lambda-1)})=\nu\mathbin{.}\alpha^{\frac12(\nu-1)}=\nu\mathbin{.}\alpha^{\frac12\mu\lambda},
\]
quae pro quoque ipsius $\alpha$ valore, excepto illo $\alpha=1$, locum habet. Qua adhibita atque aequatione (III) per ipsum $\varepsilon+\varepsilon_1\alpha^{-1}+\varepsilon_2\alpha^{-2}+\cdots+\varepsilon_{\lambda-1}\alpha^{-(\lambda-1)}$ multiplicata aequatio:
\[
\tag{IV.}
\begin{gathered}\nu(a+a_1\alpha^{-1}+a_2\alpha^{-2}+\cdots+a_{\lambda-1}\alpha^{-(\lambda-1)})\\=(f+f_1\alpha+\cdots+f_{\lambda-1}\alpha^{\lambda-1})\mathbin{.}(\varepsilon+\varepsilon_1\alpha^{-1}+\cdots+\varepsilon_{\lambda-1}\alpha^{-(\lambda-1)})\end{gathered}
\]
(posito $\mu$ numerum esse parem) oritur, atque pro quoque ipsius $\alpha$ valore unitate excepta valet. Unde concludi licet:
\[
\tag{V.}
\left\{\begin{aligned}\nu a&=f\varepsilon+f_1\varepsilon_1+f_2\varepsilon_2+\cdots+f_{\lambda-1}\varepsilon_{\lambda-1}+m,\\\nu a_1&=f\varepsilon_1+f_1\varepsilon_2+f_2\varepsilon_3+\cdots+f_{\lambda-1}\varepsilon+m,\\&\qquad\quad\vdots\qquad\quad\vdots\qquad\qquad\qquad\vdots\\\nu a_{\lambda-1}&=f\varepsilon_{\lambda-1}+f_1\varepsilon+f_2\varepsilon_1+\cdots+f_{\lambda-1}\varepsilon_{\lambda-2}+m.\end{aligned}\right.
\]
Quando enim pro quibusvis quantitatibus $b$ et $c$ systema aequationum habemus:
\[
\begin{aligned}b+b_1\alpha+\cdots+b_r\alpha^r+\cdots+b_{\lambda-1}\alpha^{\lambda-1}&=c+c_1\alpha+\cdots+c_r\alpha^r+\cdots+c_{\lambda-1}\alpha^{\lambda-1},\\b+b_1\alpha^2+\cdots+b_r\alpha^{2r}+\cdots+b_{\lambda-1}\alpha^{2(\lambda-1)}&=c+c_1\alpha^2+\cdots+c_r\alpha^{2r}+\cdots+c_{\lambda-1}\alpha^{2(\lambda-1)},\\\vdots\qquad\qquad\vdots\qquad\quad\vdots\qquad&\vdots\qquad\quad\vdots\qquad\quad\vdots\\b+b_1\alpha^{\lambda-1}+\cdots+b_r\alpha^{(\lambda-1)r}+\cdots+b_{\lambda-1}\alpha&=c+c_1\alpha^{\lambda-1}+\cdots+c_r\alpha^{(\lambda-1)r}+\cdots+c_{\lambda-1}\alpha,\end{aligned}
\]
facile prima aequatione in $\alpha^{-r}$, secunda in $\alpha^{-2r}$ etc. ducta iisque additis aequatio colligitur:
\[
\lambda b_r-(b+b_1+\cdots+b_{\lambda-1})=\lambda c_r-(c+c_1+\cdots+c_{\lambda-1})\quad\text{seu}\quad b_r=c_r+m,
\]
ubi $m$ respectu $r$ constans est.

Ut quantitas $m$ definiatur, adnotamus istis aequationibus $\nu$\Sic{k126a} additis fieri:
\[
\tag{VI.}
\nu(a+a_1+\cdots+a_{\lambda-1})=(f+f_1+\cdots+f_{\lambda-1})(\varepsilon+\varepsilon_1+\cdots+\varepsilon_{\lambda-1})+\lambda m.
\]
Cum vero $\varepsilon+\varepsilon_1+\cdots+\varepsilon_{\lambda-1}=-1$ sit et $a+a_1+\cdots+a_{\lambda-1}=-(f+f_1+\cdots+f_{\lambda-1})$ esse ex aequatione (III) ibi ponendo $\alpha=1$ colligatur, aequatio (VI) mutatur in:
\Folio{127}%
\[
-(\nu-1)(f+f_1+\cdots+f_{\lambda-1})=\lambda m\quad\text{seu}\quad-\mu(f+f_1+\cdots+f_{\lambda-1})=m.
\]
Quo valore ipsius $m$ substituto has consequimur aequationes, systemata (II) et (V) repraesentantes:
\[
\tag{VII.}
\left\{\begin{aligned}f_r&=a\varepsilon_r+a_1\varepsilon_{r+1}+\cdots+a_{\lambda-1}\varepsilon_{r-1},\\-\nu a_r&=f(\mu-\varepsilon_r)+f_1(\mu-\varepsilon_{r+1})+\cdots+f_{\lambda-1}(\mu-\varepsilon_{r-1})\end{aligned}\right.
\]
pro ipsius $r$ valoribus: $0,\ 1,\ 2,\ \ldots\ \lambda-1$.

Iam vero respecta analogia numerorum complexorum, qui radicibus unitatis ad numeros compositos $(\nu)$ pertinentibus constant, numeros complexos $f(\varepsilon)$ sub hac forma accipere convenit, scilicet:
\[
f(\varepsilon)=a+a_1\varepsilon+a_2\varepsilon^2+\cdots+a_{\lambda-1}\varepsilon^{\lambda-1},
\]
quamquam \emph{unitates} complexas in posterum illius formae supra exhibitae ponemus. --- Productum talium numerorum $f(\varepsilon)$ rursus in eandem formam redigi posse inde elucet, quod quaevis periodus tanquam functio rationalis integra unius repraesentari potest, quodque quaevis functio integra periodi $\varepsilon$ per aequationem illam gradus $\lambda$\textsuperscript{ti}, quarum radices $\varepsilon,\ \varepsilon_1,\ \ldots\ \varepsilon_{\lambda-1}$ sunt, ad gradum $(\lambda-1)$\textsuperscript{tum} redigi potest. Denique ex aequalitate duorum numerorum complexorum aequalitatem singulorum coefficientium colligi posse inde patet, quod functio periodi integra gradus $(\lambda-1)$\textsuperscript{ti} evanescere nequit, nisi omnes eius coefficientes evanescunt.

Productum omnium numerorum coniunctorum, tanquam functio periodorum invariabilis integra, numerus realis integer est atque norma appellatur. Est igitur:
\[
f(\varepsilon)f(\varepsilon_1)\cdots f(\varepsilon_{\lambda-1})=\operatorname{Nm} f(\varepsilon)
\]
et quidem respectu $\varepsilon$. Quodsi enim $f(\varepsilon)$ tanquam functio alius periodi e.~g. ipsius $\omega$ consideratur, ita ut sit: $f(\varepsilon)=\varphi(\omega)$, apparet esse
\[
\operatorname{Nm}\varphi(\omega)=\varphi(\omega)\varphi(\omega_1)\cdots\varphi(\omega_{\nu-2})\quad\text{sive}\quad\operatorname{Nm}\varphi(\omega)=(\operatorname{Nm} f(\varepsilon))^\mu.
\]
Neque unquam, ne ex aequalitate signorum ambiguitas oriatur, verendum est. Caeterum ex ipsa definitione colliguntur aequationes:
\[
\operatorname{Nm} f(\varepsilon)=\operatorname{Nm} f(\varepsilon_r)\quad\text{et}\quad\operatorname{Nm}(f(\varepsilon)\mathbin{.}\varphi(\varepsilon))=\operatorname{Nm} f(\varepsilon)\mathbin{.}\operatorname{Nm}\varphi(\varepsilon).
\]
Cum sit
\[
(\operatorname{Nm} f(\varepsilon))^\mu=\operatorname{Nm}\varphi(\omega)\equiv1\;(\mathrm{mod.}\,\nu),
\]
posito numerum $\operatorname{Nm} f(\varepsilon)$ ad ipsum $\nu$ primum esse (Disput. Cli.~\emph{Kummer} \S~2), sequitur, ut quaevis norma respectu $\varepsilon$ residuum sit $\lambda$\textsuperscript{tae} potestatis modulo $\nu$.

\Unit{la2}
\Folio{128}%

\begin{center}\textbf{\S~2.}\end{center}

Ponatur $p$ numerus primus eiusmodi, ut sit $p^\mu\equiv1\;(\mathrm{mod.}\,\nu)$, atque sit:
\[
p=p(\varepsilon)p(\varepsilon_1)\cdots p(\varepsilon_{\lambda-1})=\operatorname{Nm} p(\varepsilon),
\]
istos factores ulterius in factores complexos ex his ipsis periodis $\varepsilon$ compositos discerpi non posse atque inter se diversos esse, eadem qua Cl.~\emph{Kummer} in disputatione sua (\S~5) usus est ratione probatur. Deinde cum nuper a Clo.~\emph{Kummer} demonstratum sit, congruentiam $\lambda$\textsuperscript{ti} gradus:
\[
(x-\varepsilon)(x-\varepsilon_1)\cdots(x-\varepsilon_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p)
\]
semper habere $\lambda$ radices, si $p$ condicioni sufficit $p^\mu\equiv1\;(\mathrm{mod.}\,\nu)${\footnote{In commentatione „de divisoribus formarum quarundam etc.“ quae proximo tempore edetur; vel etiam in commentatione Cli.~\emph{Schoenemann} (\emph{Crelle}s Journal, Bd.~19, S.~306).}}, has ipsas designemus literis: $e,\ e_1,\ \ldots\ e_{\lambda-1}${\footnote{Adnotamus quodvis $e_r$ eandem ipsius $e$ functionem integram esse quam $\varepsilon_r$ ipsius $\varepsilon$.}}. Iam haec duo habentur theoremata:

1.~Si $f(\varepsilon)$ numerus est complexus, cuius norma per numerum primum $p$ divisibilis est, unus numerorum $f(e),\ f(e_1),\ \ldots$ secundum modulum $p$ nihilo congruus erit; et quando unus numerorum $f(e)$ ipsum $p$ metitur, etiam $\operatorname{Nm} f(\varepsilon)$ factorem $p$ implicat.

\emph{Dem.} Cum productum $f(\varepsilon)f(\varepsilon_1)\cdots f(\varepsilon_{\lambda-1})$ functio sit algebraica integra symmetrica radicum aequationis $(x-\varepsilon)(x-\varepsilon_1)\cdots(x-\varepsilon_{\lambda-1})=0$, secundum primum nostrum lemma erit:
\[
\begin{gathered}f(\varepsilon)f(\varepsilon_1)\cdots f(\varepsilon_{\lambda-1})\equiv f(e)f(e_1)\cdots f(e_{\lambda-1})\;(\mathrm{mod.}\,p)\\\text{sive}\quad\operatorname{Nm} f(\varepsilon)\equiv f(e)f(e_1)\cdots f(e_{\lambda-1})\;(\mathrm{mod.}\,p),\end{gathered}
\]
unde theoremata illa sponte manant.

2.~\emph{Theorema.} Sint $p(\varepsilon),\ p(\varepsilon_1),\ \ldots$ factores primi complexi numeri primi $p$ sitque $p(e)$ ille factor, qui condicionem explet $p(e)\equiv0\;(\mathrm{mod.}\,p)$, congruentia haec locum habebit:
\[
e\equiv\varepsilon\;(\mathrm{mod.}\,p(\varepsilon)).
\]

\emph{Dem.} Ponatur
\[
(e-\varepsilon)p(\varepsilon_1)p(\varepsilon_2)\cdots p(\varepsilon_{\lambda-1})=\varphi(\varepsilon),
\]
unde
\[
(e-\varepsilon_1)p(\varepsilon)p(\varepsilon_2)\cdots p(\varepsilon_{\lambda-1})=\varphi(\varepsilon_1)\quad\text{etc.};
\]
tum erit $\varphi(e)=0$ et $\varphi(e_1)\equiv\varphi(e_2)\equiv\cdots\equiv\varphi(e_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p)$, quia omnes hi numeri factorem $p(e)$ implicant, quem nihilo congruum supposuimus. Iam erit secundum illud lemma:
\[
\varphi(\varepsilon)+\varphi(\varepsilon_1)+\cdots+\varphi(\varepsilon_{\lambda-1})\equiv\varphi(e)+\varphi(e_1)+\cdots+\varphi(e_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p).
\]

\Folio{129}%
Deinde erit $\varphi(\varepsilon)^2+\varphi(\varepsilon)\varphi(\varepsilon_1)+\cdots+\varphi(\varepsilon)\varphi(\varepsilon_{\lambda-1})\equiv\varphi(\varepsilon)^2$, cum reliqua producta omnes factores $p(\varepsilon)$ ideoque ipsum $p$ contineant. Ergo habemus: $\varphi(\varepsilon)^2\equiv0\;(\mathrm{mod.}\,p)$. Iam si $p$ ad $\nu$ primum supponitur, erit $p^{\nu-1}\equiv1\;(\mathrm{mod.}\,\nu)$ atque (cf.~\S~3, 1)
\[
\varphi(\varepsilon)^{p^{\nu-1}}\equiv\varphi(\varepsilon^{p^{\nu-1}})\equiv\varphi(\varepsilon)\;(\mathrm{mod.}\,p).
\]
Erit autem
\[
\varphi(\varepsilon)^{p^{\nu-1}}=\varphi(\varepsilon)^{p^{\nu-1}-2}\mathbin{.}\varphi(\varepsilon)^2\equiv0\;(\mathrm{mod.}\,p),
\]
unde denique:
\[
\begin{gathered}\varphi(\varepsilon)\equiv0\;(\mathrm{mod.}\,p),\quad\text{i. e.}\\(e-\varepsilon)p(\varepsilon_1)p(\varepsilon_2)\cdots p(\varepsilon_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p(\varepsilon)p(\varepsilon_1)\cdots p(\varepsilon_{\lambda-1})),\end{gathered}
\]
ergo:
\[
e-\varepsilon\equiv0\;(\mathrm{mod.}\,p(\varepsilon)).
\]

Casu $p=\nu$ habemus $\operatorname{Nm} p(\varepsilon)=\nu$ et posito $p(\varepsilon)=f(\omega)$ erit $\operatorname{Nm} f(\omega)=(\operatorname{Nm} p(\varepsilon))^\mu$, ergo $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,\nu^\mu)$. Eaque de re $f(1)\equiv0\;(\mathrm{mod.}\,\nu)$ (disputatio Cli.~\emph{Kummer} \S~2); ergo cum sit $(1-\omega)(1-\omega^2)\cdots=\nu$, erit quoque $f(1)\equiv0\;(\mathrm{mod.}\,(1-\omega))$. Deinde propter congruentiam $1\equiv\omega\;(\mathrm{mod.}\,(1-\omega))$ habemus $f(\omega)\equiv0\;(\mathrm{mod.}\,(1-\omega))$.

Iam posito $f(\omega)=(1-\omega)f'(\omega)$ erit $\operatorname{Nm} f'(\omega)\equiv0\;(\mathrm{mod.}\,\nu^{\mu-1})$,

ergo sicut supra $f'(\omega)=(1-\omega)f''(\omega)$.

Qua ratione denique obtinemus $f(\omega)=(1-\omega)^\mu\varphi(\omega)$. Est vero
\[
\operatorname{Nm} f(\omega)=\nu^\mu=\nu^\mu\operatorname{Nm}\varphi(\omega),
\]
unde $\varphi(\omega)$ unitatem complexam esse patet. Ergo erit quoque:
\[
(1-\omega)^\mu\equiv0\;(\mathrm{mod.}\,f(\omega))\quad\text{seu}\quad(\mathrm{mod.}\,p(\varepsilon)).
\]

Deinde cum simili modo e congruentia $\operatorname{Nm}(e-\varepsilon)\equiv0\;(\mathrm{mod.}\,\nu)$ colligatur
\[
(e-\varepsilon)=(1-\omega)^\mu\psi(\omega)\quad\text{sive}\quad(e-\varepsilon)\equiv0\;(\mathrm{mod.}\,(1-\omega)^\mu),
\]
denique respecta congruentia illa: $(1-\omega)^\mu\equiv0\;(\mathrm{mod.}\,p(\varepsilon))$ habebitur:
\[
e-\varepsilon\equiv0\;(\mathrm{mod.}\,p(\varepsilon)).
\]

3.~\emph{Theorema.} Si duo habentur factores primi complexi non coniuncti eiusdem numeri primi $p$ e.~g. $p(\varepsilon)$ et $p^1(\varepsilon)$, singuli factores $p^1(\varepsilon)$ e singulis $p(\varepsilon)$ multiplicando per unitates complexas deducuntur{\footnote{Quod theorema casus tantum specialis theorematis 2 in \S~3 est.}}.

\emph{Dem.} Sint $p(e)$ et $p^1(e)$ factores per ipsum $p$ divisibiles, erit:
\[
p^1(e)\equiv0\;(\mathrm{mod.}\,p)\quad\text{ideoque etiam}\quad(\mathrm{mod.}\,p(\varepsilon)).
\]
Est vero $e\equiv\varepsilon\;(\mathrm{mod.}\,p(\varepsilon))$, unde $p^1(\varepsilon)\equiv0\;(\mathrm{mod.}\,p(\varepsilon))$ i.~e. $p^1(\varepsilon)=p(\varepsilon)\mathbin{.}\varphi(\varepsilon)$, ubi $\varphi(\varepsilon)$ unitas complexa est, quia $\operatorname{Nm} p^1(\varepsilon)=p=\operatorname{Nm} p(\varepsilon)\mathbin{.}\operatorname{Nm}\varphi(\varepsilon)=p\mathbin{.}\operatorname{Nm}\varphi(\varepsilon)$, ergo $\operatorname{Nm}\varphi(\varepsilon)=1$.

\Folio{130}%
4.~\emph{Theorema.} Quando norma numeri complexi $p(\varepsilon)$ numerus primus $p$ est ab ipso $\nu$ diversus, unum tantum numerorum $p(e)$ numerus $p$ metiri potest.

\emph{Dem.} Sit $p(e)\equiv p(e_r)\equiv0\;(\mathrm{mod.}\,p)$ ergo $p(e_r)\equiv0\;(\mathrm{mod.}\,p(\varepsilon))$. Deinde cum habeamus $e\equiv\varepsilon$ et $e_r\equiv\varepsilon_r\;(\mathrm{mod.}\,p(\varepsilon))${\footnote{v.~adnotationem secundam ad \S~2.}}, sequitur, ut sit:
\[
p(\varepsilon_r)\equiv0\;(\mathrm{mod.}\,p(\varepsilon))\quad\text{sive}\quad p(\varepsilon_r)=p(\varepsilon)\mathbin{.}\varphi(\varepsilon).
\]
Ergo cum sit: $p(\varepsilon)\mathbin{.}p(\varepsilon_1)\cdots p(\varepsilon_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p)$, etiam erit:
\[
\varphi(\varepsilon)\mathbin{.}p(\varepsilon)\mathbin{.}p(\varepsilon_1)\cdots p(\varepsilon_{\lambda-1})=p(\varepsilon_r)^2\mathbin{.}p(\varepsilon_1)\cdots p(\varepsilon_{r-1})p(\varepsilon_{r+1})\cdots\equiv0\;(\mathrm{mod.}\,p)
\]
etiamque
\begingroup
\postdisplaypenalty=10000\relax
\[
p(\varepsilon_r)^{p^\mu}\mathbin{.}p(\varepsilon_1)\cdots p(\varepsilon_{r-1})p(\varepsilon_{r+1})\cdots\equiv p(\varepsilon_r)\mathbin{.}p(\varepsilon_1)\cdots\equiv0\mbox{\footnotemark}\;(\mathrm{mod.}\,p)
\]
\postdisplaypenalty=0\relax \footnotetext{v.~\S~3, 1.}\endgroup
i.~e.
\[
\frac{\operatorname{Nm} p(\varepsilon)}{p(\varepsilon)}=\frac{p}{p(\varepsilon)}\equiv0\;(\mathrm{mod.}\,p),\quad\text{sive}\quad\frac{p}{p(\varepsilon)}=p\mathbin{.}f(\varepsilon)
\]
sive denique $1=f(\varepsilon)\mathbin{.}p(\varepsilon)$, id quod fieri non posse facile patet, si in utraque aequationis parte normam formes. Tum enim esset $1=p\mathbin{.}\operatorname{Nm} f(\varepsilon)$.

\Unit{la3}

\begin{center}\textbf{\S~3.}\end{center}

Cum omnes numeri complexi, qui periodis constant, etiam tanquam functiones ipsarum radicum considerari possint, cumque iis quae sequuntur haec forma simplicior magis accommodata sit, hanc ipsam accipiemus, ubicunque salva quaestionum generalitate fieri poterit.

1.~\emph{Theorema.} Quando norma aliqua $\operatorname{Nm} f(\omega)$ numerum primum $p$ continet, qui ad exponentem $\mu$ modulo $\nu$ pertineat, illam ipsam normam $\mu$\textsuperscript{ta} ipsius $p$ potestas metiri debet.

\emph{Dem.} Cum sit $\mu\mathbin{.}\lambda=\nu-1$ cumque $p$ ad numerum $\mu$ pertineat, ponatur $p\equiv g^\lambda$. Iam erit secundum rationem saepe usitatam:
\[
f(\omega)\equiv f(\omega),\quad f(\omega)^p\equiv f(\omega^p),\quad f(\omega)^{p^2}\equiv f(\omega^{p^2}),\quad\ldots\ f(\omega)^{p^{\mu-1}}\equiv f(\omega^{p^{\mu-1}})\;(\mathrm{mod.}\,p).
\]
Quibus congruentiis inter se multiplicatis obtinemus:
\[
f(\omega)^{1+p+p^2+\cdots+p^{\mu-1}}\equiv f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\;(\mathrm{mod.}\,p).
\]
Qua in congruentia si deinceps valores: $\omega^g,\ \omega^{g^2},\ \ldots\ \omega^{g^{\lambda-1}}$ loco ipsius $\omega$ substituuntur, atque congruentiae, quae hoc modo prodeunt, inter se multiplicantur, fit:
\[
\left\{f(\omega)\mathbin{.}f(\omega^g)\cdots f(\omega^{g^{\lambda-1}})\right\}^{1+p+\cdots+p^{\mu-1}}\equiv\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,p)
\]
\Folio{131}%
sive posito $f(\omega)\mathbin{.}f(\omega^g)\cdots f(\omega^{g^{\lambda-1}})=\varphi(\omega)$:
\[
\varphi(\omega)^{1+p+\cdots+p^{\mu-1}}\equiv0\;(\mathrm{mod.}\,p).
\]

Iam cum sit $1+p+\cdots+p^{\mu-1}<p^\mu$, certo etiam erit
\[
\varphi(\omega)^{p^\mu}\equiv0\;(\mathrm{mod.}\,p).
\]

Est vero
\[
\varphi(\omega)^{p^\mu}\equiv\varphi(\omega^{p^\mu})\equiv\varphi(\omega)\;(\mathrm{mod.}\,\vert p)\Sic{k131a},\quad\text{ergo}\quad\varphi(\omega)\equiv0\;(\mathrm{mod.}\,p),
\]
unde mutatis radicibus $\omega$ oriuntur relationes:
\[
\varphi(\omega)\equiv\varphi(\omega^{g^\lambda})\equiv\varphi(\omega^{g^{2\lambda}})\equiv\cdots\equiv\varphi(\omega^{g^{(\mu-1)\lambda}})\equiv0\;(\mathrm{mod.}\,p),
\]
unde denique respecta ipsius $\varphi(\omega)$ definitione:
\[
\operatorname{Nm} f(\omega)=\varphi(\omega)\mathbin{.}\varphi(\omega^{g^\lambda})\cdots\varphi(\omega^{g^{(\mu-1)\lambda}})\equiv0\;(\mathrm{mod.}\,p^\mu).
\]

2.~\emph{Theorema.} Normam aliquam $\operatorname{Nm} f(\omega)$ si numerus primus $p$ metitur, qui ad exponentem $\mu$ modulo $\nu$ pertinet quique in $\lambda$ factores primos complexos e periodis $\varepsilon$ compositos dissolvi potest, quotiens illius normae et summae quae ea continetur numeri primi potestatis ipse tanquam norma repraesentari potest.

\emph{Dem.} Primum adnotamus summam ipsius $p$ potestatem numero $\operatorname{Nm} f(\omega)$ contentam secundum supra dicta multiplum ipsius $\mu$ esse debere. Iam sit $p=\operatorname{Nm} p(\varepsilon)$, deinde ponatur
\begingroup
\postdisplaypenalty=10000\relax
\[
f(\omega)\mathbin{.}f(\omega^{g^\lambda})\mathbin{.}f(\omega^{g^{2\lambda}})\cdots f(\omega^{g^{(\mu-1)\lambda}})=\varphi(\varepsilon)\mbox{\footnotemark}.
\]
\postdisplaypenalty=0\relax \footnotetext{\emph{Gauss} disq. arithm. 345.}\endgroup

Tum habemus secundum suppositionem nostram:
\[
\operatorname{Nm} f(\omega)=\operatorname{Nm}\varphi(\varepsilon)\equiv0\;(\mathrm{mod.}\,p),
\]
unde secundum \S~2, 1: $\varphi(e_r)\equiv0\;(\mathrm{mod.}\,p)$ ideoque $(\mathrm{mod.}\,p(\varepsilon))$. Cumque habeamus secundum \S~2, 2: $e\equiv\varepsilon\;(\mathrm{mod.}\,p(\varepsilon))$, erit: $\varphi(\varepsilon_r)\equiv0\;(\mathrm{mod.}\,p(\varepsilon))$, sive mutatis periodis $\varphi(\varepsilon)\equiv0\;(\mathrm{mod}\,p(\varepsilon_{-r}))$ i.~e.
\[
f(\omega)\mathbin{.}f(\omega^{g^\lambda})\cdots f(\omega^{g^{(\mu-1)\lambda}})\equiv0\;(\mathrm{mod.}\,p(\varepsilon_{-r})),
\]
sive si congruentiam $p\equiv g^\lambda\;(\mathrm{mod.}\,\nu)$ respicimus:
\[
f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\equiv0\;(\mathrm{mod.}\,p(\varepsilon_{-r})).
\]

Est vero:
\begingroup
\postdisplaypenalty=10000\relax
\[
f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\equiv f(\omega)^{1+p+\cdots+p^{\mu-1}}\;(\mathrm{mod.}\,p)\mbox{\footnotemark}
\]
\postdisplaypenalty=0\relax \footnotetext{v.~paragraphum antecedentem.}\endgroup
ideoque $(\mathrm{mod.}\,p(\varepsilon_{-r}))$, unde ratione supra exhibita colligimus esse:
\[
f(\omega)\equiv0\;(\mathrm{mod.}\,p(\varepsilon_{-r}))\quad\text{sive}\quad f(\omega)=\psi(\omega)\mathbin{.}p(\varepsilon_{-r}).
\]

\Folio{132}%
Ad normam transeuntes obtinemus aequationem:
\[
\operatorname{Nm} f(\omega)=p^\mu\mathbin{.}\operatorname{Nm}\psi(\omega)\quad\text{sive}\quad\operatorname{Nm}\frac{f(\omega)}{p^\mu}=\operatorname{Nm}\psi(\omega)\quad\text{q. e. d.}
\]

Iam hac methodo iterum atque iterum adhibita facile patet e suppositione $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,p^{n\mathbin{.}\mu})$ congruentiam colligi huiusmodi:
\[
f(\omega)\equiv0\;(\mathrm{mod.}\,p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\cdots),
\]
ubi $m+m'+\cdots=n$; denique habebitur theorema hocce: quando norma aliqua divisibilis est per numerum, cuius factores primi reales in factores complexos quam plurimos discerpi possunt{\footnote{Numerum aliquem primum $p$ ad divisorem $\mu$ ipsius $\nu-1$ pertinentem in factores complexos quam plurimos discerpi posse dicimus, si in $\frac{\nu-1}{\mu}$ factores complexos e periodis $\varepsilon$ compositos eosque coniunctos dissolvi potest.}}, quotiens illius normae et summae quae ea continetur denominatoris potestatis ipse tanquam norma repraesentari potest.

\emph{Adnotatio.} Si $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,\nu)$, habemus $f(\omega)\equiv0\;(\mathrm{mod.}\,(1-\omega))${\footnote{v.~\S~2, 2.}}, pariterque e congruentia $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,\nu^m)$ congruentiam colligimus
\[
f(\omega)\equiv0\;(\mathrm{mod.}\,(1-\omega)^m).
\]

\Unit{la4}

\begin{center}\textbf{\S~4.}\end{center}

Sit $f(\omega)$ numerus aliquis complexus, $N$ numerus realis eiusmodi, ut factores eius primi reales in factores complexos quam plurimos discerpi possint, sitque factor numerorum $f(\omega)$ et $N$ communis maximus $\varphi(\omega)${\footnote{De factore communi maximo sermonem esse posse inde elucet, quod factores ipsius $N$ primi in factores complexos dissolvi queunt, igitur ad eos omnes theorema \S~3, 2 adhiberi potest. Caeterum hoc in ipsa demonstratione probabitur.}}, numerus $\psi(\omega)$ inveniri potest talis, ut sit: $\psi(\omega)\mathbin{.}f(\omega)\equiv\varphi(\omega)\;(\mathrm{mod.}\,N)${\footnote{Modulum realem accipimus, quia si complexus est multiplicando per factores coniunctos realis reddi potest.}}.

\emph{Dem.} Sit primum numerus $N$ potestas numeri primi, ergo: $N=p^\pi$; sit deinde $p=\operatorname{Nm} p(\varepsilon)$ et $p\equiv g^\lambda\;(\mathrm{mod.}\,\nu)$.

Iam erit secundum \S.~3, 2:
\[
f(\omega)=F(\omega)\mathbin{.}p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots,
\]
ubi $p^{m+m'+\cdots}$ summa ipsius $p$ potestas numero $\operatorname{Nm} f(\omega)$ contenta. Est igitur $\operatorname{Nm} F(\omega)$ numerus ad ipsum $p$ primus, quare exstat numerus $x$ talis, ut sit: $x\mathbin{.}\operatorname{Nm} F(\omega)\equiv1\;(\mathrm{mod.}\,p^\pi)$. Hinc habemus:
\Folio{133}%
\[
\tag{I.}
\begin{aligned}x\mathbin{.}F(\omega^2)F(\omega^3)\cdots F(\omega^{\nu-1})\mathbin{.}f(\omega)&=x\mathbin{.}\operatorname{Nm} F(\omega)\mathbin{.}p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots\\&\equiv p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots\;(\mathrm{mod.}\,p^\pi).\end{aligned}
\]

Designemus complexum factorum omnium et producto $p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots$ et numero $p^\pi$ i.~e. producto $p(\varepsilon)^\pi\mathbin{.}p(\varepsilon_1)^\pi\ldots$ communium signo $P(\varepsilon)$, ita ut sint:
\[
\begin{aligned}P(\varepsilon)\mathbin{.}p(\varepsilon_a)^\alpha\mathbin{.}p(\varepsilon_{a'})^{\alpha'}\ldots&=P(\varepsilon)\mathbin{.}A(\varepsilon)=p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots,\\P(\varepsilon)\mathbin{.}p(\varepsilon_b)^\beta\mathbin{.}p(\varepsilon_{b'})^{\beta'}\ldots&=P(\varepsilon)\mathbin{.}B(\varepsilon)=p^\pi.\end{aligned}
\]

Iam nullum indicem $a$ nulli indici $b$ aequalem esse patet. Sint $c,\ c',\ \ldots$ indices ii, qui coniuncti cum indicibus $a$ et $b$ seriem $0,\ 1,\ 2,\ \ldots\ \lambda-1$ efficiunt, atque posito $C(\varepsilon)=p(\varepsilon_c)\mathbin{.}p(\varepsilon_{c'})\ldots$ formetur expressio:
\[
V(\varepsilon)=A(\varepsilon)+B(\varepsilon)\mathbin{.}C(\varepsilon),
\]
normam huius expressionis numerus $p$ metiri nequit; tum enim pro uno valore $e$ congruentiae $\operatorname{Nm}(e-\varepsilon)\equiv0\;(\mathrm{mod.}\,p)$ esse deberet $V(e)\equiv0\;(\mathrm{mod.}\,p)${\footnote{v.~\S~2, 1.}} i.~e.
\[
A(e)+B(e)\mathbin{.}C(e)\equiv0.
\]
Cum vero pro quovis $e$ unus tantum factorum $p(e)$ nihilo congruus esse possit{\footnote{v.~\S~2, 4.}}, aut $A(e)$ aut $B(e)$ aut $C(e)$, minime igitur $A(e)+B(e)\mathbin{.}C(e)$, nihilo congruum erit. Quare iam existet numerus $y$ talis, ut sit: $y\mathbin{.}\operatorname{Nm} V(\varepsilon)\equiv1\;(\mathrm{mod.}\,p^\pi)$ sive substituto ipsius $V(\varepsilon)$ valore:
\[
\begin{gathered}y\mathbin{.}V(\varepsilon_1)\cdots V(\varepsilon_{\lambda-1})A(\varepsilon)\\{}+y\mathbin{.}V(\varepsilon_1)\cdots V(\varepsilon_{\lambda-1})B(\varepsilon)\mathbin{.}C(\varepsilon)\equiv1\;(\mathrm{mod.}\,p^\pi).\end{gathered}
\]
Qua congruentia in numerum $P(\varepsilon)$ ducta, atque respectu habito aequationis $B(\varepsilon)\mathbin{.}P(\varepsilon)=p^\pi$, obtinemus:
\[
\tag{II.}
y\mathbin{.}V(\varepsilon_1)\cdots V(\varepsilon_{\lambda-1})A(\varepsilon)\mathbin{.}P(\varepsilon)\equiv P(\varepsilon)\;(\mathrm{mod.}\,p^\pi).
\]

Unde si illam congruentiam (I):
\[
x\mathbin{.}F(\omega^2)\cdots F(\omega^{\nu-1})\mathbin{.}f(\omega)\equiv A(\varepsilon)\mathbin{.}P(\varepsilon)\;(\mathrm{mod.}\,p^\pi)
\]
respicimus atque
\[
x\mathbin{.}F(\omega^2)\cdots F(\omega^{\nu-1})\mathbin{.}y\mathbin{.}V(\varepsilon_1)\cdots V(\varepsilon_{\lambda-1})=\psi(\omega)
\]
ponimus, denique prodit congruentia:
\[
\psi(\omega)\mathbin{.}f(\omega)\equiv P(\varepsilon)\;(\mathrm{mod.}\,p^\pi),
\]
ubi numerum $P(\varepsilon)$ factorem esse numerorum $f(\omega)$ et $p^\pi$ communem maximum ex ipsa expressionis $P(\varepsilon)$ definitione elucet. Istam congruentiam si tanquam aequationem scribimus designante $G(\omega)$ numerum integrum complexum,
\Folio{134}%
obtinemus:
\[
\psi(\omega)\mathbin{.}f(\omega)=P(\varepsilon)+G(\omega)\mathbin{.}p^\pi\quad\text{sive}\quad\psi(\omega)\mathbin{.}\frac{f(\omega)}{p^\pi}=\frac{1}{B(\varepsilon)}+G(\omega).
\]

Casu $p=\nu$ habemus $f(\omega)=(1-\omega)^\pi F(\omega)$, ubi numerus $\operatorname{Nm} F(\omega)$ ad ipsum $\nu$ primus est{\footnote{v.~adnotationem in fine paragraphi 3.}}. Iam posito $x\mathbin{.}\operatorname{Nm} F(\omega)\equiv1\;(\mathrm{mod.}\,\nu^\pi)$ atque:
\[
x\mathbin{.}F(\omega^2)\mathbin{.}F(\omega^3)\cdots F(\omega^{\nu-1})=\psi(\omega)
\]
obtinemus:
\[
\psi(\omega)f(\omega)\equiv(1-\omega)^\pi\;(\mathrm{mod.}\,\nu^\pi).
\]

Iam posito $N=p^a\mathbin{.}q^b\ldots$, ubi $p,\ q,\ \ldots$ sunt numeri primi inter se diversi, inveniri possunt numeri $\psi(\omega)\Sic{k134a},\ \psi_2(\omega),\ \ldots$ tales, ut sint:
\[
\begin{gathered}\psi_1(\omega)\mathbin{.}f(\omega)\equiv P(\varepsilon)\;(\mathrm{mod.}\,p^a),\qquad\psi_2(\omega)\mathbin{.}f(\omega)\equiv Q(\varepsilon')\;(\mathrm{mod.}\,q^b),\quad\ldots,\end{gathered}
\]
ubi $P(\varepsilon)$ factor est communis maximus numerorum $f(\omega)$ et $p^a$, $Q(\varepsilon')$ factor communis maximus numerorum $f(\omega)$ et $q^b$ etc. Itaque habemus:
\[
\begin{aligned}Q(\varepsilon')\mathbin{.}R(\varepsilon'')\ldots\psi_1(\omega)\mathbin{.}f(\omega)&=\chi_1(\omega)f(\omega)\equiv P(\varepsilon)\,Q(\varepsilon')\ldots\;(\mathrm{mod.}\,p^a),\\P(\varepsilon)\mathbin{.}R(\varepsilon'')\ldots\psi_2(\omega)\mathbin{.}f(\omega)&=\chi_2(\omega)f(\omega)\equiv P(\varepsilon)\,Q(\varepsilon')\ldots\;(\mathrm{mod.}\,q^b).\\\vdots\qquad\quad\vdots\quad&\vdots\end{aligned}
\]

Deinde numerus inveniri potest complexus $\psi(\omega)$ talis, ut sit:
\[
\psi(\omega)\equiv\chi_1(\omega)\;(\mathrm{mod.}\,p^a),\qquad\psi(\omega)\equiv\chi_2(\omega)\;(\mathrm{mod.}\,q^b),\quad\ldots,
\]
quia pro singulis coefficientibus potestatum radicum $\omega$ in ipsis $\chi(\omega)$ hae ipsae congruentiae expleri possunt. Unde denique habemus:
\[
\psi(\omega)\mathbin{.}f(\omega)\equiv P(\varepsilon)\mathbin{.}Q(\varepsilon')\mathbin{.}R(\varepsilon'')\ldots\;(\mathrm{mod.}\,N),
\]
ubi dextra congruentiae pars factorem numerorum $f(\omega)$ et $N$ communem maximum continet.

\Unit{la5}

\begin{center}\textbf{\S~5.}\end{center}

Dato aliquo numero primo $p$, qui condicionem implet $p^\mu\equiv1\;(\mathrm{mod.}\,p)$\Sic{k134b}, semper exstare numerum $\pi$ talem, ut sit $\pi p=\operatorname{Nm}(e-\varepsilon)$, iam supra diximus (v.~\S.~2). Quem numerum $\pi$ generaliter ita eligere possumus, ut sit ad $p$ primus. Quodsi enim $\pi$ numerum $p$ ideoque $\operatorname{Nm}(e-\varepsilon)$ numerum $p^2$ implicat, habemus:
\[
\begin{gathered}\operatorname{Nm}(p+e-\varepsilon)=\pi'p=\operatorname{Nm}(e-\varepsilon)\\{}+p\left\{(e-\varepsilon_1)(e-\varepsilon_2)\cdots+(e-\varepsilon)(e-\varepsilon_2)\cdots+\cdots\right\}+p^2\{\cdots\}.\end{gathered}
\]

Iam si et ipsum $\pi'$ factorem $p$ contineret, etiam illa expressio per ipsum $p$
\Folio{135}%
multiplicata nihilo congrua foret modulo $p$. Quae expressio, tanquam functio ipsorum $\varepsilon$ symmetrica, etiam mutatis quantitatibus $\varepsilon$ cum numeris $e$ nihilo congrua esse deberet. Tum autem omnes termini primo excepto evanescunt, qua de causa obtinemus:
\[
(e-e_1)(e-e_2)\cdots\equiv0\;(\mathrm{mod.}\,p)
\]
sive igitur
\[
e\equiv e_r\;(\mathrm{mod.}\,p),
\]
id quod fieri non potest, nisi pro certis quibusdam numeris $p$, qui et ipsi divisores numeri $\operatorname{Nm}(\varepsilon-\varepsilon_r)$ sunt. Quodsi enim $e\equiv e_r\;(\mathrm{mod.}\,p)$, est quoque:
\[
\begin{aligned}(e-e_r)(e_1-e_{r+1})\cdots(e_{\lambda-1}-e_{r+\lambda-1})&\equiv0\\&\equiv(\varepsilon-\varepsilon_r)(\varepsilon_1-\varepsilon_{r+1})\cdots\\&\equiv\operatorname{Nm}(\varepsilon-\varepsilon_r)\;(\mathrm{mod.}\,p).\end{aligned}
\]

\emph{Theorema.} Si normam numeri complexi $\operatorname{Nm} f(\omega)$ numerus primus $p$ metitur ad exponentem $\mu$ modulo $\nu$ pertinens atque $\pi p=\operatorname{Nm}(e-\varepsilon)$ est, numerum $\pi\mathbin{.}f(\omega)$ aliquis factor $e-\varepsilon_k$ metiri debet.

\emph{Dem.} Ponatur
\begingroup
\postdisplaypenalty=10000\relax
\[
f(\omega)\mathbin{.}f(\omega^{g^\lambda})\cdots f(\omega^{g^{(\mu-1)\lambda}})=\varphi(\varepsilon)\mbox{\footnotemark}.
\]
\postdisplaypenalty=0\relax \footnotetext{v.~\emph{Gauss} disq. arithm. 345.}\endgroup

Tum habemus: $\operatorname{Nm} f(\omega)=\operatorname{Nm}\varphi(\varepsilon)\equiv0\;(\mathrm{mod.}\,p)$, ergo secundum \S~2, 1:
\[
\varphi(e_r)\equiv0\;(\mathrm{mod.}\,p)\quad\text{et}\quad\pi\mathbin{.}\varphi(e_r)\equiv0\;(\mathrm{mod.}\,\pi\mathbin{.}p)\quad\text{ideoque}\quad(\mathrm{mod.}\,(e-\varepsilon)).
\]

Deinde cum appareat esse $e\equiv\varepsilon$ et $e_r\equiv\varepsilon_r\;(\mathrm{mod.}\,(e-\varepsilon))$, obtinemus congruentias:
\[
\pi\varphi(e_r)\equiv\pi\mathbin{.}\varphi(\varepsilon_r)\equiv0\;(\mathrm{mod.}\,(e-\varepsilon))\quad\text{sive}\quad\pi\mathbin{.}\varphi(\varepsilon)\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_{-r}))
\]
i.~e.
\[
\pi\mathbin{.}f(\omega)\mathbin{.}f(\omega^{g^\lambda})\cdots f(\omega^{g^{(\mu-1)\lambda}})\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_{-r}))
\]
sive, si congruentiam $p\equiv g^\lambda$ respicimus,
\[
\pi\mathbin{.}f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_{-r})).
\]

Est vero
\[
\pi\mathbin{.}f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\equiv\pi\mathbin{.}f(\omega)^{1+p+\cdots+p^{\mu-1}}\;(\mathrm{mod.}\,\pi p)\quad\text{ideoque}\quad(\mathrm{mod.}\,(e-\varepsilon_{-r}))
\]
ergo ratione supra adhibita:
\[
\pi\mathbin{.}f(\omega)\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_{-r}))\quad\text{q. e. d.}
\]

Qua ratione iterata facile supposita congruentia $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,p^{n\mathbin{.}\mu})$ colligimus congruentiam locum habere huiusmodi:
\[
\pi^n\mathbin{.}f(\omega)\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_k)^m\mathbin{.}(e-\varepsilon_{k'})^{m'}\ldots),
\]
ubi $m+m'+\cdots=n$ est.

\Unit{la6}
\Folio{136}%

\begin{center}
{\bfseries \S\ 6.}
\end{center}

Sit $p$ numerus primus talis, ut sit $p^\mu\equiv 1\;(\mathrm{mod.}\,\nu)$ atque $\pi p=\operatorname{Nm}(e-\varepsilon)$, sitque $\pi$ numerus ad ipsum $p$ primus. Deinde ponatur
\[
(e-\varepsilon_1)(e-\varepsilon_2)\ldots(e-\varepsilon_{\lambda-1})=\varphi(\varepsilon),
\]
ubi $\varphi(\varepsilon)$ ipsum $p$ metiri non posse patet, quia posito $\varphi(\varepsilon)=p.\,\psi(\varepsilon)$ esset
\[
(e-\varepsilon).\varphi(\varepsilon)=\operatorname{Nm}(e-\varepsilon)=\pi p=p.(e-\varepsilon)\,\psi(\varepsilon),
\]
ergo
\[
\pi=(e-\varepsilon)\,\psi(\varepsilon)\quad\text{et}\quad\pi^\lambda=\pi p.\operatorname{Nm}\psi(\varepsilon),
\]
unde sequeretur, ut ipsum $\pi$ per numerum $p$ divisibile esset. --- Iam numero complexo fracto $\dfrac{p}{\varphi(\varepsilon)}$ tanquam modulo ad hanc quae sequitur disquisitionem utamur; id quod facile fieri potest, si statuamus
\[
\text{congruentiam }a\equiv b\;\left(\mathrm{mod.}\,\frac{m}{n}\right)\quad\text{locum tenere huiusce }an\equiv bn\;(\mathrm{mod.}\,m).
\]

Iam patet esse
\[
e\equiv\varepsilon\;\left(\mathrm{mod.}\,\frac{p}{\varphi(\varepsilon)}\right);
\]
est enim re vera
\[
(e-\varepsilon)\,\varphi(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p),\quad\text{quia}\quad(e-\varepsilon)\,\varphi(\varepsilon)=\operatorname{Nm}(e-\varepsilon)=\pi p.
\]
Deinde si numerus complexus $f(\varepsilon)$ congruentiae sufficit
\[
f(\varepsilon)\equiv 0\;\left(\mathrm{mod.}\,\frac{p}{\varphi(\varepsilon)}\right),
\]
numerus $p$ eius normam metiatur oportet. Ex ista enim congruentia concluditur $f(\varepsilon).\varphi(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$ sive $\operatorname{Nm}f(\varepsilon).\operatorname{Nm}\varphi(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p^\lambda)$, et cum habeamus $\operatorname{Nm}\varphi(\varepsilon)=p^{\lambda-1}\pi^{\lambda-1}$, obtinemus $\pi^{\lambda-1}\operatorname{Nm}f(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$, et quia $\pi$ ad ipsum $p$ primus est,
\[
\operatorname{Nm}f(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p).
\]
Ex illa congruentia
\[
e\equiv\varepsilon\;\left(\mathrm{mod.}\,\frac{p}{\varphi(\varepsilon)}\right)
\]
sequitur, ut quivis numerus complexus numero reali congruus sit, scilicet
\[
f(\varepsilon)\equiv f(e)\;\left(\mathrm{mod.}\,\frac{p}{\varphi(\varepsilon)}\right),
\]
unde $p$ residua hoc modulo incongrua exstare elucet eaque numeri $0,1,2,\ldots p-1$. Etenim plures non existere inde patet, quod quivis numerus complexus numero
\Folio{137}%
reali quivis autem numerus realis uni illorum numerorum modulo $p$, etiamque igitur modulo $\dfrac{p}{\varphi(\varepsilon)}$, congruus est. Sin vero duo illorum numerorum inter se congrui essent, earum differentia nihilo congrua fieret. Quam si litera $d$ designamus, esset $d.\varphi(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$, ergo $d^\lambda.\operatorname{Nm}\varphi(\varepsilon)=d^\lambda.\pi^{\lambda-1}.p^{\lambda-1}\equiv 0\;(\mathrm{mod.}\,p^\lambda)$, ergo: $d^\lambda.\pi^{\lambda-1}\equiv 0\;(\mathrm{mod.}\,p)$, id quod esse nequit, quia $\pi$ ad ipsum $p$ primus atque $d<p$ est.

Iam accepto numero $k$ eiusmodi, ut sit $k^\lambda\leqq p<(k+1)^\lambda$, statuamus cunctos numeros complexos formae $c+c_1\varepsilon+\cdots+c_{\lambda-1}\varepsilon^{\lambda-1}$, in quibus coefficientes isti $c$ valores $0,1,2,\ldots k$ induunt. Horum multitudo erit $(k+1)^\lambda>p$, inter quos igitur certe duo inter se congrui erunt secundum modulum $\dfrac{p}{\varphi(\varepsilon)}$. Quorum altero ab altero subtracto obtinemus numerum complexum $f(\varepsilon)$, cuius coefficientes omnes inter $-k$ et $+k$ sunt, et cuius norma numerum $p$ continet, cum ipse nihilo congruus sit modulo $\dfrac{p}{\varphi(\varepsilon)}$. Quare sit $\operatorname{Nm}f(\varepsilon)=np$.

Iam si litera $M_\lambda$ maximum valorem expressionis
\[
\operatorname{Nm}(x+x_1\varepsilon+\cdots+x_{\lambda-1}\varepsilon^{\lambda-1})
\]
designamus, ea condicione ut quantitates $x$ cunctae inter $-1$ et $+1$ sint, obtinemus:
\[
\frac{np}{k^\lambda}=\operatorname{Nm}\frac{f(\varepsilon)}{k},\quad\text{ideoque}\quad\frac{np}{k^\lambda}<M_\lambda
\]
sive
\[
np<M_\lambda\,k^\lambda<M_\lambda p,\quad\text{unde denique}\quad n<M_\lambda.
\]

Hinc habemus hoc theorema magni momenti. Dato aliquo numero $p$, qui condicionem implet $p^\mu\equiv 1\;(\mathrm{mod.}\,\nu)$, semper invenire licet numerum $n$ minorem finita quadam quantitate ab ipso $p$ independente eumque talem, ut productum $np$ in $\lambda$ factores complexos coniunctos dissolvi possit. Quod theorema respondet illi in theoria formarum quadraticarum theoremati fundamentali, secundum quod numerus formarum reductarum finitus est. Etiam adnotandum illam rationem agendi adhiberi non posse ad eos numeros primos $p$, qui divisores sunt numerorum $\operatorname{Nm}(\varepsilon-\varepsilon_r)$, quarum igitur multitudo finita est. --- Deinde ope huius theorematis, quantitate $M$ determinata, numerus quam minimus inveniri potest numerorum $n$, quibus opus est, ut pro quolibet numero primo $p$, proprietate supra dicta praedito, unum productorum $np$ norma numeri complexi sit.

Ut pro certis quibusdam numeris $\nu$ pro quovis ipsius $\nu-1$ divisore $\lambda$ omnes numeri primi, residua $\lambda$\textsuperscript{tarum} potestatum ipsius $\nu$, in $\lambda$ factores complexos
\Folio{138}%
dissolvi possint\footnote{Adnotamus illud etiam ita exhiberi posse, ut pro his numeris $\nu$ omnes numeros primos formarum $k\nu+g^\lambda$ in $\lambda$ factores complexos coniunctos dissolvi posse dicamus. Id quod illi sententiae aequivalere e facili consideratione elucet.}, tantummodo necesse est, numeros primos, qui sint residua $\lambda$\textsuperscript{tae} potestatis modulo $\nu$ quantitatibus illis $M_\lambda$ minores, in $\lambda$ factores complexos coniunctos discerpi posse\footnote{Addendum est praeterea eos numeros primos, qui numeros $\operatorname{Nm}(\varepsilon-\varepsilon_r)$ metiantur, pro se quosque disquirendos esse.}. --- Sit enim $\lambda$ divisor ipsius $\nu-1$, designetur deinde signo $d$ quilibet ipsius $\lambda$ divisor excepto ipso $\lambda$; probandum est, quemvis numerum primum, residuum $\lambda$\textsuperscript{tae} potestatis, in $\lambda$ factores complexos dissolvi posse, simodo hoc pro numeris primis $p$ ipso $M_\lambda$ minoribus eveniat praetereaque omnes numeri primi, residua $d$\textsuperscript{tarum} potestatum, in $d$ factores complexos discerpi possint. Cum enim $np$ tanquam norma repraesentari liceat, cumque factores ipsius $n$ primi aut residua $d$\textsuperscript{tarum} potestatum aut residua $\lambda$\textsuperscript{tae} potestatis iique $\leqq n<M_\lambda$ sint ideoque in factores complexos discerpi possint, respectu habito theorematis \S~3, 2 sententiam illam probari elucet. Iam primum pro ipso $\lambda$ factores ipsius $\nu-1$ primos accipientes, illa quae ad divisores numeri $\lambda$ spectat condicione sublata, ea tantum restat, ut numeri primi, residua $\lambda$\textsuperscript{tae} potestatis quantitate $M_\lambda$ minores, in $\lambda$ factores complexos discerpi possint. Deinde transeundo ad eos ipsius $\lambda$ divisores, qui duabus tantum numeris primis constant, similem condicionem adiiciendam tantum esse patet; eaque ipsa ratione ad divisores ipsius $\nu-1$, e pluribus factoribus primis compositos, progredientes denique illam condicionem supra indicatam obtineri liquet. --- Ita, ut unum tantum exemplum afferamus, posito $\nu=5$ pro ipso numero $\nu-1=4$ simplicissimis iam adiumentis $M_4=49$ invenitur. Iam vero tres numeri primi formae $5n+1$ ipso $M$ minores, scilicet $11$, $31$, $41$, in quatuor factores complexos coniunctos, e radicibus unitatis quintis compositos, discerpi possunt\footnote{v. Cli. \emph{Kummer} disput. pag.~21.}. Deinde pro divisore $\lambda=2$ omnes numeri primi, residua ipsius $5$ quadratica, in duos factores complexos $(a+a_1\varepsilon).(a+a_1\varepsilon_1)$ dissolvi possunt. Id quod vel illa ipsa ratione erui vel e theoria formarum secundi gradus probari potest. Est enim
\[
(a+a_1\varepsilon)(a+a_1\varepsilon_1)=(a+a_1\omega+a_1\omega^{-1}).(a+a_1\omega^2+a_1\omega^{-2})=a^2-aa_1-a_1^2.
\]
Hinc igitur quemvis numerum primum formae $5n+1$ in quatuor, quemvis numerum primum formae $5n-1$ in duos factores complexos coniunctos, e radicibus unitatis quintis compositos, discerpi posse colligimus.

\Unit{la7}
\Folio{139}%

\begin{center}
{\bfseries \S\ 7.}
\end{center}

Iam transeuntes ad numeros $\nu$ compositos adnotamus, nos plerumque, ut iteratione supersedere possimus, ad methodos pro numeris primis exhibitas lectorem delegaturos esse, quippe quae in his quae sequantur paucis exceptis prorsus adhiberi possint.

Ponatur numerus compositus $\nu=a^\alpha.b^\beta.c^\gamma\ldots$ designantibus $a,b,c,\ldots$ numeros primos inter se diversos, sitque $\omega$ radix primitiva aequationis $x^\nu=1$; hanc ipsam radicem esse aequationis:
\[
f(x)=\frac{(x^\nu-1)(x^{\frac{\nu}{ab}}-1)(x^{\frac{\nu}{ac}}-1)\ldots}{(x^{\frac{\nu}{a}}-1)(x^{\frac{\nu}{b}}-1)(x^{\frac{\nu}{c}}-1)\ldots}=0
\]
notis methodis probatur, quae quidem aequatio $\varphi(\nu)$\textsuperscript{ti} gradus\footnote{$\varphi(\nu)$ numerus ille est numerorum ad ipsum $\nu$ primorum eoque minorum.} omnes $\nu$\textsuperscript{tas} radices unitatis primitivas amplectitur. Hanc vero aequationem reduci non posse, sive radices quasdam $\omega$ aequatione inferioris gradus atque coefficientium integrorum contineri non posse, hic probare omittimus\footnote{Demonstrationem illam, de qua sermo est, proximo tempore in publicum editurus sum.}, cum limites huius libelli demonstrationem hic tradere non patiantur. Ex ea vero aequationis illius proprietate sequitur, ut quaecunque functio ipsius $\omega$ integra pro quibusdam ipsius $\omega$ valoribus evanescat eadem pro omnibus quoque reliquis valoribus nihilo aequalis fiat. Quod nisi fieret, factor communis maximus istius functionis et functionis $f(x)$, cum et idem functio sit integra, tamen illas certas tantum radices $\omega$ haberet atque factor functionis $f(x)$ foret, id quod fieri nequit. --- Iam designentur radices primitivae numerorum $a^\alpha,b^\beta,\ldots$ resp. literis $g,h,\ldots$, deinde ponatur $\dfrac{\nu}{a^\alpha}=a'$, $\dfrac{\nu}{b^\beta}=b'$, $\ldots$; tum forma
\[
a'g^m+b'h^n+\cdots
\]
systema numerorum ad numerum $\nu$ primorum atque inter se incongruorum contineri constat, si numeris $m,n,\ldots$ sensim sensimque resp. valores $1,2,\ldots a^{\alpha-1}(a-1)$; $1,2,\ldots b^{\beta-1}(b-1)$; etc. tribuuntur. --- Nunc sit $\lambda$ divisor aliquis ipsius $a^{\alpha-1}(a-1)$ talis, ut multiplum sit ipsius $a^{\alpha-1}$, $\lambda'$ divisor ipsius $b^{\beta-1}(b-1)$, multiplum ipsius $b^{\beta-1}$, etc., ita ut habeamus
\[
\lambda\mu=a^{\alpha-1}(a-1),\quad\lambda'\mu'=b^{\beta-1}(b-1),\quad\ldots,
\]
\Folio{140}%
et ponatur:
\[
\varepsilon_{k,k',\ldots}=\sum_{m=0}^{m=\mu-1}\sum_{n=0}^{n=\mu'-1}\ldots\omega^{a'g^{m\lambda+k}+b'h^{n\lambda'+k'}+\cdots}
\]
sive
\[
\varepsilon_{k,k',\ldots}=\sum_m\omega^{a'g^{m\lambda+k}}.\sum_n\omega^{b'h^{n\lambda'+k'}}\ldots,
\]
quae expressiones partes periodorum in numeris primis $\nu$ agunt. --- Numerus terminorum expressionis talis erit: $\mu.\mu'.\mu''\ldots$, numerus periodorum $\varepsilon$ inter se diversarum: $\lambda.\lambda'.\lambda''\ldots$, cum quantitates $k,k',\ldots$ resp. valores $0,1,2,\ldots\lambda-1$; $0,1,2,\ldots\lambda'-1$; etc. induere possint.

Productum $\prod(x-\varepsilon)$, ubi signum $\prod$ in omnes ipsius $\varepsilon$ valores extendi debet, functionem radicum $\omega$ symmetricam ideoque integris potestatum $x$ coefficientibus gaudere apparet. --- Per aequationem $\prod(x-\varepsilon)=0$, quippe quae sit gradus $\lambda.\lambda'.\lambda''\ldots$, quaevis ipsius $\varepsilon$ potestas $\geqq\lambda\lambda'\lambda''\ldots$ potestatibus inferioribus exprimi potest.

Duae periodi $\varepsilon$ diversorum indicum aequales esse non possunt.

Primum enim ex aequatione $\varepsilon_{0,0,\ldots}=\varepsilon_{k,k',k'',\ldots}$ sequeretur aequatio eiusmodi $\varepsilon_{0,0,\ldots}=\varepsilon_{k,mk',nk'',\ldots}$\footnote{Nempe mutando ipsum $\omega$, id quod secundum supra dicta facere licet.} designantibus $m,n,\ldots$ numeros quoscunque integros. Iam ponendo $m=b^{\beta-1}(b-1)$, $n=c^{\gamma-1}(c-1)$, etc. obtinemus $\varepsilon_{0,0,0,\ldots}=\varepsilon_{k,0,0,\ldots}$ sive respecta illa altera ipsorum $\varepsilon$ definitione atque sublatis factoribus utriusque partis communibus:
\[
\sum\omega^{a'g^{m\lambda}}=\sum\omega^{a'g^{m\lambda+k}},
\]
cumque $\omega^{a'}$ sit radix aequationis $x^{a^\alpha}=1$ primitiva, pro iis unitatis radicibus, quae ad numerorum primorum potestates pertinent, illud theorema demonstrare sufficit. Quem ad finem designamus brevitatis causa signo $\varepsilon_k$ expressionem $\sum\omega^{a'g^{m\lambda+k}}$ et ipsam radicem unitatis $a^{\alpha}$\textsuperscript{tam} primitivam litera $\omega$, ponatur denique $a^{\alpha-1}(a-1)=\mathfrak{a}$, ita ut habeamus $\varepsilon_k=\sum\omega^{g^{m\lambda+k}}$. Iam colliguntur ex aequatione $\varepsilon_0=\varepsilon_k$ haece: $\varepsilon_1=\varepsilon_k+1$\Sic{k140a}, $\varepsilon_2=\varepsilon_k+2$\Sic{k140a}, etc., unde igitur:
\[
\mathrm{I.}\quad
\varepsilon+\varrho\,\varepsilon_1+\varrho^2\,\varepsilon_2+\cdots+\varrho^{\lambda-1}\varepsilon_{\lambda-1}
=\varepsilon_k+\varrho\,\varepsilon_{k+1}+\varrho^2\,\varepsilon_{k+2}+\cdots+\varrho^{\lambda-1}\varepsilon_{k+\lambda-1},
\]
ubi $\varrho$ radix quaecunque sit aequationis $x^{\mathfrak{a}}=1$. Posito:
\[
\omega+\varrho\,\omega^g+\varrho^2\omega^{g^2}+\cdots+\varrho^{\mathfrak{a}-1}\omega^{g^{\mathfrak{a}-1}}=(\varrho,\omega)
\]
obtinemus secundum I pro quovis ipsius $\varrho$ valore, qui radix est aequationis $x^\lambda=1$:
\[
(\varrho,\omega)=(\varrho,\omega^{g^k})=(\varrho,\omega).\varrho^{-k},\quad\text{unde}\quad(\varrho,\omega)\,(1-\varrho^{-k})=0,
\]
\Folio{141}%
id quod certe fieri non posse pro radicibus $\varrho$ aequationis $x^\lambda=1$ primitivis iam probemus. Pro his enim $1-\varrho^{-k}$ evanescere nequit, quia $k<\lambda$ est. Deinde $(\varrho,\omega)$ non evanescit, quod demonstrari potest\footnote{Id quod fusius exponere omittimus.} productum $(\varrho,\omega)(\varrho^{-1},\omega)=\pm a^\alpha$ evadere nisi $\varrho^{a^{\alpha-2}(a-1)}=1$; cumque $\lambda$ multiplum ipsius $a^{\alpha-1}$ atque $\varrho$ radicem aequationis $x^\lambda=1$ primitivam supposuerimus, radicem $\varrho$ aequationi $\varrho^{a^{\alpha-2}(a-1)}=1$ sufficere non posse ideoque quantitatem $(\varrho,\omega)$ non evanescere facile perspicitur.

Posito $A,A_1,\ldots$ numeros reales integros esse, expressio formae:
\postdisplaypenalty=10000\relax
\[
A+A_1\varepsilon+A_2\varepsilon^2+\cdots+A_{L-1}\varepsilon^{L-1}=f(\varepsilon)\mbox{\footnotemark}
\]
\postdisplaypenalty=0\relax \footnotetext{Posuimus $L=\lambda.\lambda'.\lambda''\ldots$}
numerus complexus dicetur.

Ex aequatione $f(\varepsilon)=0$ colligitur $f(\varepsilon_k)=0$, quia $f(\varepsilon)$ radicum $\omega$ functio est integra. --- Deinde e relatione $f(\varepsilon)=0$ colligimus esse $A=A_1=A_2=\cdots=0$. Cum enim $f(x)$ pro omnibus periodis $\varepsilon$ i.~e. pro $L$ valoribus ipsius $x$ (quos inter se diversos esse supra probavimus) evanescat, tamenque gradus tantum $L-1$\textsuperscript{ti} sit, coefficientes evanescere necesse est. Unde haec theoremata patent: duabus numeris complexis inter se aequalibus et singuli numeri coniuncti et coefficientes resp. aequales sunt.

Quaevis periodus $\varepsilon_{k,k',k'',\ldots}$ tanquam functio integra coefficientium rationalium unius periodi repraesentari potest. Ad quod probandum primum numerus $\nu$ potestas numeri primi $(\nu=a^\alpha)$ ponendus est. Iam designante litera $\omega$ radicem primitivam aequationis $x^{a^\alpha}=1$ ponatur:
\[
\omega^{g^k}+\omega^{g^{\lambda+k}}+\cdots+\omega^{g^{(\mu-1)\lambda+k}}=\varepsilon_k=\varepsilon(\omega^{g^k}),
\]
denique $\lambda=a^{\alpha-1}.d$ et $d.\mu=a-1$. --- Radix $\omega$ cum aequationi sufficiat:
\[
1+\omega^{a^{\alpha-1}}+\omega^{2a^{\alpha-1}}+\cdots+\omega^{(a-1)a^{\alpha-1}}=0
\]
ideoque
\[
\omega^r+\omega^{r+a^{\alpha-1}}+\omega^{r+2a^{\alpha-1}}+\cdots+\omega^{r+(a-1)a^{\alpha-1}}=0,
\]
habemus aequationes:
\[
\varepsilon(\omega^r)+\varepsilon(\omega^{a^{\alpha-1}+r})+\cdots+\varepsilon(\omega^{(a-1)a^{\alpha-1}+r})=0,
\]
in quibus numerus $r$ valores $1,2,\ldots a^{\alpha-1}-1$ induere potest. Inter quas vero quaeque $\mu$ inter se congruunt, unde numerus aequationum inter se
\Folio{142}%
diversarum est $\dfrac{a^{\alpha-1}-1}{\mu}+1$, addita illa aequatione pro $r=0$ scilicet:
\[
\mu+\varepsilon(\omega^{a^{\alpha-1}})+\cdots+\varepsilon(\omega^{(a-1)a^{\alpha-1}})=0.
\]

Numerus expressionum omnium $\varepsilon(\omega^r)$ inter se diversarum est $\dfrac{a^\alpha-1}{\mu}$, quarum autem $\dfrac{a^{\alpha-1}-1}{\mu}+1$ reliquis per illas aequationes lineariter exprimere licet; qua de causa tantum $\dfrac{a^\alpha-a^{\alpha-1}}{\mu}-1$ sive $\lambda-1$ restant. Iam quamvis ipsius $\varepsilon(\omega^{g^k})$ potestatem tanquam functionem linearem \emph{omnium} expressionum $\varepsilon(\omega^r)$ ideoque tanquam functionem linearem aliquarum $(\lambda-1)$ quantitatum $\varepsilon(\omega^r)$ repraesentari posse nullo negotio perspicitur. Qua de causa ponamus potestates $\varepsilon_k^2,\varepsilon_k^3,\ldots\varepsilon_k^{\lambda-1}$ repraesentatas $\lambda-1$ expressionibus $\varepsilon(\omega^r)$, inter quas sint $\varepsilon_k$ et $\varepsilon(\omega^n)$. Ex quibus $\lambda-2$ aequationibus, reliquis $\lambda-3$ quantitatibus $\varepsilon(\omega^r)$ eliminatis, restabit aequatio huius formae:
\[
A+A_1\varepsilon_k+A_2\varepsilon_k^2+\cdots+A_{\lambda-1}\varepsilon_k^{\lambda-1}=B\varepsilon(\omega^n),
\]
ubi certe non omnes coefficientes $A$ evanescere possunt. Coefficientem $B$ evanescere non posse, solutionem igitur non illusoriam esse, inde elucet, quod functio periodi $\varepsilon_k$ gradus $(\lambda-1)$\textsuperscript{ti} integra evanescere nequit, nisi ipsi coefficientes nihilo aequales sunt\footnote{Id quod ratione supra (pag.~19) exhibita probatur.}.

Quodsi iam $\nu$ numerum aliquem compositum ponimus, atque
\[
\sum\omega^{a'g^{m\lambda+k}}=\varepsilon_k,\qquad\sum\omega^{b'h^{n\lambda+k'}}=\varepsilon'_{k'},\quad\text{etc.}
\]
igitur secundum illam definitionem: $\varepsilon_{k,k',\ldots}=\varepsilon_k.\varepsilon'_{k'}\ldots$ scimus hoc productum exprimi posse producto functionum rationalium ipsorum $\varepsilon,\varepsilon',\varepsilon'',\ldots$. Restat igitur, ut probemus quodvis productum $\varepsilon^i.\varepsilon'^{i'}\ldots$ repraesentari posse potestatibus $(\varepsilon.\varepsilon'.\varepsilon''\ldots)$, $(\varepsilon.\varepsilon'.\varepsilon''\ldots)^2$, $\ldots$ $(\varepsilon.\varepsilon'.\varepsilon''\ldots)^{L-1}$. Cum vero quaeque $i$\textsuperscript{ta} ipsius $\varepsilon$ potestas potestate prima, secunda, etc., $(\lambda-1)$\textsuperscript{ta} exprimi possit, illae $L-1$ potestates quantitatis $(\varepsilon.\varepsilon'.\varepsilon''\ldots)$ repraesentari possunt variis productis $\varepsilon^i.\varepsilon'^{i'}\ldots$, in quibus $i<\lambda$, $i'<\lambda'$, $\ldots$, quorum igitur numerus est $\lambda.\lambda'.\lambda''\ldots=L$, vel excepto producto $\varepsilon^0.\varepsilon'^{0}\ldots=1$ restant $L-1$ producta, quibus potestates $(\varepsilon.\varepsilon'\ldots)^2$, $(\varepsilon.\varepsilon'\ldots)^3$, $\ldots$ expressae sunt. Ex quibus aequationibus $L-2$ si omnia eliminamus producta exceptis $\varepsilon.\varepsilon'.\varepsilon''\ldots$ et certo quodam $\varepsilon^i.\varepsilon'^{i'}\ldots$, quorum igitur multitudo $L-3$, obtinemus aequationem formae:
\[
A+A_1(\varepsilon.\varepsilon'\ldots)+A_2(\varepsilon.\varepsilon'\ldots)^2+\cdots+A_{L-1}(\varepsilon.\varepsilon'\ldots)^{L-1}=B\varepsilon^i.\varepsilon'^{i'}\ldots,
\]
\Folio{143}%
in qua certe non omnes coefficientes $A$ evanescere possunt. Ideoque coefficientem $B$ non evanescere inde patet, quod functio periodi $\varepsilon$ gradus $L-1$\textsuperscript{ti} evanescere nequit, nisi omnes eius coefficientes evanescunt (v. supra pag.~19).

Ex quibus dictis satis elucet, quodque numerorum complexorum productum rursus in formam:
\[
A+A_1\varepsilon+A_2\varepsilon^2+\cdots+A_{L-1}\varepsilon^{L-1}
\]
redigi posse ideoque et ipsum numerum complexum esse.

Productum numerorum coniunctorum omnium norma appellatur et sicut supra signo $\operatorname{Nm}f(\varepsilon)$ denotatur.

Iam eadem ratione, qua Cl. \emph{Kummer} in numeris primis $\nu$ demonstravit congruentiam $\lambda$\textsuperscript{ti} gradus $\operatorname{Nm}(x-\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$ habere $\lambda$ radices, et numero primo $p$ sufficiente condicioni $p^\mu\equiv 1\;(\mathrm{mod.}\,\nu)$ et casu $p=\nu$ (v. \S~2), id quod huic rei respondet, posito $\nu$ numerum esse compositum, probari potest: scilicet congruentiam gradus $\lambda\lambda'\lambda''\ldots$ hanc $\operatorname{Nm}(x-\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$ habere totidem radices reales, si $p$ supponitur numerus talis, ut sit $p^\mu\equiv 1\;(\mathrm{mod.}\,a^\alpha)$, $p^{\mu'}\equiv 1\;(\mathrm{mod.}\,b^\beta)$, $\ldots$, vel etiam pro aliquo ipso ipsius $\nu$ factore primo e.~g. $p=a$, dummodo $a^{\mu'}\equiv 1\;(\mathrm{mod.}\,b^\beta)$ etc. sit\footnote{Id quod etiam e theoremate quodam generali a Clo. \emph{Schoenemann} tradito colligi potest (\emph{Crelle}s Journal Bd.~19, S.~293).}.

Pro talibus numeris primis $p$, quales tantum congruentiis sufficiunt
\[
p^{a^k.\delta}\equiv 1\;(\mathrm{mod.}\,a^\alpha),\quad p^{b^{k'}.\delta'}\equiv 1\;(\mathrm{mod.}\,b^\beta),\quad\ldots,
\]
ubi $\delta,\delta'\ldots$ divisores numerorum $a-1,b-1,\ldots$, numeri autem $k,k',\ldots$ vel omnes vel partim $>0$ sunt, erit $\operatorname{Nm}(x-\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$ designante $\varepsilon$ periodum compositam e radicibus primitivis aequationis $z^{a^{\alpha-k}.b^{\beta-k'}\ldots}=1$ atque habebuntur $\dfrac{\varphi(\nu)}{a^k.\delta.b^{k'}.\delta'\ldots}$ istius congruentiae radices $x$.

Quibus iam praeparatis theoremata iis, quae in paragraphis 2--6 pro numeris primis $\nu$ tradita sunt, respondentia nullo fere negotio pro numeris compositis $\nu$ probari possunt.

\Unit{la8}
\Folio{144}%
\begin{center}
{\large\bfseries PARS ALTERA.}
\end{center}

\begin{center}
{\bfseries \S\ 8.}
\end{center}

Posito literas $\nu,\mu,\lambda,\omega,\varepsilon$ eandem habere vim quam in \S~1 etiamque acceptis numeris complexis formae illius:
\[
a\varepsilon+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}=f(\varepsilon)
\]
numerum talem complexum, cuius norma sit $\pm 1$, unitatem complexam vocamus.

Disquisitio igitur unitatum complexarum eadem est, quae disquisitio formarum quarundam altiorum graduum $F=1$. Normam enim numeri
\[
a\varepsilon+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}
\]
formam esse $\lambda$\textsuperscript{ti} gradus atque $\lambda$ indeterminatarum $a,a_1,\ldots a_{\lambda-1}$ et quidem determinantis, ut ita dicam, numeri primi $\nu$ sponte patet\footnote{Cf. \emph{Eisenstein} „de formis cubicis etc.“ (\emph{Crelle}s Journal, Bd.~28).}. Quas aequationes $F=1$ fere partes aequationis Pellianae agere imprimis ex eo elucet, quod casu $\lambda=2$ atque $\nu\equiv 1\;(\mathrm{mod.}\,4)$ fit
\[
\varepsilon=-\tfrac12+\tfrac12\sqrt{\nu},\quad\varepsilon_1=-\tfrac12-\tfrac12\sqrt{\nu},
\]
unde:
\[
\operatorname{Nm}f(\varepsilon)=\tfrac14\bigl\{(a+a_1)^2-\nu(a-a_1)^2\bigr\}.
\]
Nunc primum adnotamus ipsas unitatis radices $\omega$ unitates simplices appellari atque quamlibet unitatem complexam, unitate simplici multiplicatam, realem reddi posse demonstrabimus, in qua demonstratione Cli. \emph{Kummer} vestigia fere omnino sequemur\footnote{Disputatio Cli. \emph{Kummer} \S~4.}.

Cum omnis periodorum functio etiam tanquam ipsarum radicum functio considerari possit, ponimus $f(\varepsilon)=\varphi(\omega)$, sitque $\operatorname{Nm}f(\varepsilon)=1$, ergo etiam $\operatorname{Nm}\varphi(\omega)=1$. Sit porro
\[
\frac{\varphi(\omega)}{\varphi(\omega^{-1})}=\psi(\omega),
\]
quem numerum integrum esse apertum est, scilicet
\[
\psi(\omega)=\varphi(\omega)^2\varphi(\omega^2)\ldots\varphi(\omega^{\nu-2}).
\]
Iam posito
\[
\psi(\omega)=c+c_1\omega+c_2\omega^2+\cdots+c_{\nu-1}\omega^{\nu-1}
\]
\Folio{145}%
additis aequationibus:
\[
\begin{aligned}
\psi(\omega).\psi(\omega^{-1})&=1,\quad\psi(\omega^2).\psi(\omega^{-2})=1,\quad\ldots\\
\psi(\omega^{\nu-1}).\psi(\omega^{-(\nu-1)})&=1
\end{aligned}
\]
obtinemus:
\postdisplaypenalty=10000\relax
\[
\nu\,(c^2+c_1^2+\cdots+c_{\nu-1}^2)-(c+c_1+\cdots+c_{\nu-1})^2=\nu-1\mbox{\footnotemark},
\]
\postdisplaypenalty=0\relax \footnotetext{Cf. id quod pag.~4 exposuimus.}
unde
\[
c+c_1+\cdots+c_{\nu-1}\equiv\pm 1\;(\mathrm{mod.}\,\nu),
\]
quocirca haec coefficientium summa etiam aequalis $\pm 1$ accipi potest. Itaque habemus:
\[
c^2+c_1^2+\cdots+c_{\nu-1}^2=1,
\]
unde sequitur, ut esse debeat $c_n=\pm 1$, omnes reliqui vero numeri $c$ nihilo aequales. Invenimus igitur
\[
\psi(\omega)=\frac{\varphi(\omega)}{\varphi(\omega^{-1})}=\pm\omega^n
\]
esse, unde (cum signum $+$ valere ex congruentia $\varphi(\omega)\equiv\omega^n\varphi(\omega^{-1})\;(\mathrm{mod.}\,(1-\omega))$ colligere possimus):
\[
\varphi(\omega)=\omega^n.\varphi(\omega^{-1})
\]
atque posito $-n\equiv 2m\;(\mathrm{mod.}\,\nu)$ denique:
\[
\omega^m\varphi(\omega)=\omega^{-m}\varphi(\omega^{-1}).
\]
Ex qua aequatione apparet, quamlibet unitatem $\varphi(\omega)$, multiplicando per unitatem quandam simplicem, talem fieri posse, ut mutato $\omega$ in $\omega^{-1}$ immutata maneat, i.~e. ut functio ipsorum $\omega+\omega^{-1},\ \omega^2+\omega^{-2},\ldots$, ergo realis evadat. Igitur si ad unitates formae $f(\varepsilon)$ revertimur, unitates complexae tanquam functiones periodorum \emph{paris} terminorum numeri accipi possunt.

Iam ostendemus pro quibusvis numeris $\nu$ et $\lambda$ unitates existere infinite multas easque inter se diversas. Posito enim:
\[
\varphi(\omega)=\frac{(1-\omega^g)(1-\omega^{g^{\lambda+1}})\ldots(1-\omega^{g^{(\mu-1)\lambda+1}})}{(1-\omega)(1-\omega^{g^\lambda})\ldots(1-\omega^{g^{(\mu-1)\lambda}})}=\psi(\varepsilon)
\]
normam huius expressionis unitati aequalem facile patet, cum norma et numeratoris et denominatoris sit $\nu^\mu$. Deinde illam expressionem numerum complexum integrum esse patet, cum pro se quisque factor numeratoris $(1-\omega^{g^{k\lambda+1}})$ factore quodam denominatoris $(1-\omega^{g^{k\lambda}})$ dividi possit, quia $\dfrac{1-\omega^{g^{k\lambda+1}}}{1-\omega^{g^{k\lambda}}}=\dfrac{1-x^g}{1-x}$ posito $\omega^{g^{k\lambda}}=x$. Denique illa expressio functio periodorum $\varepsilon$ est, quia mutata
\Folio{146}%
radice $\omega$ in $\omega^{g^{k\lambda}}$ immutata manet. Hinc igitur patet $\psi(\varepsilon)$ unitatem esse integram complexam. --- Etiamque producta:
\[
\psi(\varepsilon)^n.\psi(\varepsilon_1)^{n_1}\ldots\psi(\varepsilon_{\lambda-1})^{n_{\lambda-1}},
\]
designantibus $n_1,n_2,\ldots n_{\lambda-1}$ quoscunque numeros integros, unitates integras complexas esse apparet, quas quidem omnes inter se diversas infra probabimus.

Adnotamus quamvis quantitatem $\psi(\varepsilon_k)$ positivam realem esse. Etenim cum numerus $\mu$ par suppositus sit, cuique factori
\[
1-\omega^{g^{n\lambda+k+1}}\qquad\text{factor}\qquad 1-\omega^{-g^{n\lambda+k+1}}
\]
respondet. Quibus multiplicatis obtinemus $2-2\cos v=4\sin^2\tfrac12 v$, ubi
\[
v=\frac{2}{\nu}.g^{n\lambda+k+1}.\pi.
\]
Unde iam et numeratorem et denominatorem ipsius $\psi(\varepsilon_k)$ positivum esse elucet.

\Unit{la9}

\begin{center}
{\bfseries \S\ 9.}
\end{center}

Sit unitas illa $\psi(\varepsilon)=c\varepsilon+c_1\varepsilon_1+\cdots+c_{\lambda-1}\varepsilon_{\lambda-1}$, quam positivam realem esse modo demonstravimus, atque ponatur:
\[
\mathrm{(I.)}\qquad\left\{\begin{aligned}
c\varepsilon+c_1\varepsilon_1+\cdots+c_{\lambda-1}\varepsilon_{\lambda-1}&=r_1,\\
c\varepsilon_1+c_1\varepsilon_2+\cdots+c_{\lambda-1}\varepsilon&=r_2,\\
\vdots\qquad\vdots\qquad\vdots&\quad\vdots\\
c\varepsilon_{\lambda-1}+c_1\varepsilon+\cdots+c_{\lambda-1}\varepsilon_{\lambda-2}&=r_\lambda.
\end{aligned}\right.
\]
Deinde sit data aliqua unitas $a\varepsilon+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}$ atque designentur similiter valores absoluti factorum coniunctorum resp. literis $f_1,f_2,\ldots f_\lambda$. Iam ponantur:
\[
\mathrm{(II.)}\qquad\left\{\begin{aligned}
f_1&=r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}},\\
f_2&=r_2^{n_1}.r_3^{n_2}\ldots r_\lambda^{n_{\lambda-1}},\\
f_3&=r_3^{n_1}.r_4^{n_2}\ldots r_1^{n_{\lambda-1}},\\
&\qquad\vdots\qquad\vdots\qquad\vdots\\
f_{\lambda-1}&=r_{\lambda-1}^{n_1}.r_\lambda^{n_2}\ldots r_{\lambda-3}^{n_{\lambda-1}},\\
f_\lambda&=r_\lambda^{n_1}.r_1^{n_2}\ldots r_{\lambda-2}^{n_{\lambda-1}}.
\end{aligned}\right.
\]
Quod systema $\lambda-1$ aequationum atque $\lambda-1$ indeterminatarum $n$ est, nam aequationibus omnibus multiplicatis per condicionem $f_1 f_2\ldots f_\lambda=r_1 r_2\ldots r_\lambda=1$ aequationem identicam $1=1$ obtinemus, unde sequitur, ut quaevis istarum
\Folio{147}%
aequationum e $\lambda-1$ reliquis deduci possit. Quodsi in systemate (II) logarithmos pro numeris adhibemus atque signis $\log f_k=\varphi_k$, $\log r_k=\varrho_k$ valores logarithmorum naturalium denotamus, obtinetur:
\[
\mathrm{(III.)}\qquad\left\{\begin{aligned}
\varphi_1&=n_1\varrho_1+n_2\varrho_2+\cdots+n_{\lambda-1}\varrho_{\lambda-1},\\
\varphi_2&=n_1\varrho_2+n_2\varrho_3+\cdots+n_{\lambda-1}\varrho_\lambda,\\
\vdots&\qquad\vdots\qquad\vdots\qquad\vdots\\
\varphi_\lambda&=n_1\varrho_\lambda+n_2\varrho_1+\cdots+n_{\lambda-1}\varrho_{\lambda-2}.
\end{aligned}\right.
\]
Quibus aequationibus deinceps per $1,\alpha,\alpha^2,\ldots\alpha^{\lambda-1}$ multiplicatis (ubi $\alpha$ radix aliqua unitatis $\lambda$\textsuperscript{ta} est) iisque additis eadem qua in \S~1 usi sumus ratione obtinemus:
\[
\mathrm{(IV.)}\quad \varphi_1+\varphi_2\alpha+\cdots+\varphi_\lambda\alpha^{\lambda-1}=(n_1+n_2\alpha^{-1}+\cdots+n_{\lambda-1}\alpha^{-(\lambda-2)}).(\varrho_1+\varrho\,\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1}).
\]
Iam positis:
\[
\begin{aligned}
\varphi_1+\varphi_2\alpha+\varphi_3\alpha^2+\cdots+\varphi_\lambda\alpha^{\lambda-1}&=\varphi(\alpha),\\
\varrho_1+\varrho_2\alpha+\varrho_3\alpha^2+\cdots+\varrho_\lambda\alpha^{\lambda-1}&=\varrho(\alpha)
\end{aligned}
\]
erit
\[
\varphi(\alpha)=\varrho(\alpha)(n_1+n_2\alpha^{-1}+\cdots+n_{\lambda-1}\alpha^{-(\lambda-2)}),
\]
ergo:
\[
\mathrm{(V.)}\quad\frac{\varphi(\alpha).\varrho(\alpha^2).\varrho(\alpha^3)\ldots\varrho(\alpha^{\lambda-1})}{\varrho(\alpha).\varrho(\alpha^2).\varrho(\alpha^3)\ldots\varrho(\alpha^{\lambda-1})}=n_1+n_2\alpha^{-1}+\cdots+n_{\lambda-1}\alpha^{-(\lambda-2)},
\]
quae aequatio systematis (III) solutionem repraesentat. Etenim posito brevitatis causa:
\[
\frac{\varphi(\alpha).\varrho(\alpha^2)\ldots\varrho(\alpha^{\lambda-1})}{\varrho(\alpha).\varrho(\alpha^2)\ldots\varrho(\alpha^{\lambda-1})}=\psi(\alpha)
\]
atque designante $\alpha$ radicem unitatis $\lambda$\textsuperscript{tam} \emph{primitivam} aequatio (V) locum tenet aequationum:
\[
\psi(\alpha^k)=n_1+n_2\,\alpha^{-k}+\cdots+n_{\lambda-1}\alpha^{-k(\lambda-2)}
\quad(k=1,2,\ldots\lambda-1).
\]
Unde (sicut pag.~4) colligimus esse:
\[
\alpha^k\psi(\alpha)+\alpha^{2k}\psi(\alpha^2)+\cdots+\alpha^{(\lambda-1)k}\psi(\alpha^{\lambda-1})=\lambda n_{k+1}-(n_1+n_2+\cdots+n_{\lambda-1})
\]
pro valoribus $k=0,1,\ldots\lambda-2$ et
\[
\alpha^{\lambda-1}\psi(\alpha)+\alpha^{2(\lambda-1)}\psi(\alpha^2)+\cdots+\alpha^{(\lambda-1)^2}\psi(\alpha^{\lambda-1})=-(n_1+n_2+\cdots+n_{\lambda-1}),
\]
ergo denique:
\[
\mathrm{(VI.)}\quad\lambda n_{k+1}=(\alpha^k-\alpha^{-1})\,\psi(\alpha)+(\alpha^{2k}-\alpha^{-2})\,\psi(\alpha^2)+\cdots+(\alpha^{(\lambda-1)k}-\alpha)\,\psi(\alpha^{\lambda-1}),
\]
qua aequatione re vera quodvis $n$ quantitatibus $\varrho$ et $\varphi$ expressum est.

Sed etiam determinantem systematis (III) non evanescere demonstrandum est. Qui determinans denominator sinistrae partis aequationis (V)
\Folio{148}%
scilicet productum
\[
\varrho(\alpha).\varrho(\alpha^2)\ldots\varrho(\alpha^{\lambda-1})
\]
est, designante $\alpha$ radicem primitivam. Ergo probandum est, nullum istius producti factorem evanescere, seu quantitatem
\[
\varrho_1+\varrho_2\alpha+\varrho_3\alpha^2+\cdots+\varrho_\lambda\alpha^{\lambda-1}
\quad\text{i.~e.}\quad\sum_{k=0}^{k=\lambda-1}\varrho_{k+1}\alpha^k
\]
pro quavis unitatis radice $\lambda$\textsuperscript{ta} unitate excepta a nihilo diversam esse. --- Iam substituto ipsius $\varrho_{k+1}$ valore scilicet:
\[
\varrho_{k+1}=\log r_{k+1}=\log\frac{(1-\omega^{g^{k+1}})(1-\omega^{g^{k+1+\lambda}})\ldots(1-\omega^{g^{k+1+(\mu-1)\lambda}})}{(1-\omega^{g^k})(1-\omega^{g^{k+\lambda}})\ldots(1-\omega^{g^{k+(\mu-1)\lambda}})}
\]
sive:
\[
\begin{aligned}
\varrho_{k+1}={}&\log(1-\omega^{g^{k+1}})+\log(1-\omega^{g^{k+1+\lambda}})+\cdots+\log(1-\omega^{g^{k+1+(\mu-1)\lambda}})\\
&-\log(1-\omega^{g^k})-\log(1-\omega^{g^{k+\lambda}})-\cdots-\log(1-\omega^{g^{k+(\mu-1)\lambda}})
\end{aligned}
\]
$\varrho(\alpha)$ sive $\sum\varrho_{k+1}\alpha^k$ abit in:
\[
\left\{\begin{aligned}{}
&\sum_{0}^{\lambda-1}\{\log(1-\omega^{g^{k+1}})+\log(1-\omega^{g^{k+1+\lambda}})+\cdots+\log(1-\omega^{g^{k+1+(\mu-1)\lambda}})\}\,\alpha^k\\
-&\sum_{0}^{\lambda-1}\{\log(1-\omega^{g^k})+\log(1-\omega^{g^{k+\lambda}})+\cdots+\log(1-\omega^{g^{k+(\mu-1)\lambda}})\}\,\alpha^k
\end{aligned}\right.
\]
sive
\[
\sum_{k=0}^{k=\mu\lambda-1}\alpha^k.\log(1-\omega^{g^{k+1}})-\sum_{k=0}^{k=\mu\lambda-1}\alpha^k.\log(1-\omega^{g^k}),
\]
ratione scilicet habita aequationis $\alpha^{k+s\lambda}=\alpha^k$.

Iam cum sit:
\[
-\log(1-\omega^{g^k})=\frac{\omega^{g^k}}{1}+\frac{\omega^{2g^k}}{2}+\frac{\omega^{3g^k}}{3}+\cdots,
\]
fit:
\[
-\sum_0^{\mu\lambda-1}\alpha^k\log(1-\omega^{g^k})=\sum_n\sum_{k=0}^{k=\mu\lambda-1}\alpha^k.\frac{\omega^{ng^k}}{n},
\]
in qua summatione $n$ omnes numeros integros positivos ad numerum $\nu$ primos designat. Nam pro valoribus $n=r\nu$ fit:
\[
\omega^{ng^k}=1\quad\text{et}\quad\sum_0^{\mu\lambda-1}\frac{\alpha^k}{n}=\frac1n(1+\alpha+\alpha^2+\cdots+\alpha^{\mu\lambda-1})=0.
\]

Quodsi Cli. \emph{Jacobi} signis utimur, expressio
\[
\sum_n\sum_0^{\mu\lambda-1}\alpha^k.\frac{\omega^{ng^k}}{n}\quad\text{abit in}\quad\sum_n\frac{1}{n}(\alpha,\omega^n),
\]
ubi
\[
(\alpha,\omega)=\omega+\alpha\,\omega^g+\alpha^2\,\omega^{g^2}+\cdots+\alpha^{\nu-2}\,\omega^{g^{\nu-2}},
\]
\Folio{149}%
et adhibita relatione $(\alpha,\omega^n)=\alpha^{-\mathrm{Ind.}n}(\alpha,\omega)$ obtinemus:
\[
-\sum\alpha^k.\log(1-\omega^{g^k})=(\alpha,\omega)\sum\frac{\alpha^{-\mathrm{Ind.}n}}{n}
\]
et mutato $\omega$ in $\omega^g$:
\[
\sum\alpha^k.\log(1-\omega^{g^{k+1}})=-(\alpha,\omega^g)\sum\frac{\alpha^{-\mathrm{Ind.}n}}{n}
\]
i.~e.
\[
\sum\alpha^k.\log(1-\omega^{g^{k+1}})=-\alpha^{-1}(\alpha,\omega).\sum\frac{\alpha^{-\mathrm{Ind.}n}}{n}.
\]
Ergo habemus denique:
\[
\varrho(\alpha)=(1-\alpha^{-1})(\alpha,\omega)\sum_n\frac{\alpha^{-\mathrm{Ind.}n}}{n}.
\]

Iam neque factor $(\alpha,\omega)$ neque $(1-\alpha^{-1})$ evanescere potest. Prior enim sententia ex aequatione $(\alpha,\omega)(\alpha^{-1},\omega)=\pm\nu$, secunda ex eo, quod $\alpha$ ab unitate diversum positum est, elucet. Restat igitur, ut factorem $\sum\dfrac{\alpha^{-\mathrm{Ind.}n}}{n}$ non evanescere probetur. Tum etiam $\sum\dfrac{\alpha^{+\mathrm{Ind.}n}}{n}$ evanescere deberet, id quod pro nullo $\alpha$, quod sit radix aequationis $x^{\nu-1}=1$, ideoque etiam pro nulla radice unitatis $\lambda$\textsuperscript{ta} $\alpha$ fieri posse Cl. \emph{Lejeune-Dirichlet} in illustri illa commentatione „de progressione arithmetica infinita“ etc. (\S~4 et~5) singularibus illis methodis demonstravit.

\Unit{la10}

\begin{center}
{\bfseries \S\ 10.}
\end{center}

Si in valoribus quantitatum $n$, aequatione IV \S~9 determinatis, numeros integros quam maximos secernimus, ita ut sint $n_1=E_1+\delta_1$, $n_2=E_2+\delta_2$, $\ldots$, quantitatibus $\delta$ inter $0$ et $1$ acceptis, aequationes II \S~9 mutantur in:
\[
\mathrm{(I.)}\quad f_1=r_1^{E_1}.r_2^{E_2}\ldots r_{\lambda-1}^{E_{\lambda-1}}.r_1^{\delta_1}r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}\quad\text{etc.}
\]
Ex quibus aequationibus, cum et $f_1$ et $r_1^{E_1}.r_2^{E_2}\ldots r_{\lambda-1}^{E_{\lambda-1}}$ unitates integrae complexae sint, alter quoque dextrae partis factor: $r_1^{\delta_1}.r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}$ unitas integra complexa sit oportet. Ponatur igitur:
\[
\mathrm{(II.)}\qquad\left\{\begin{aligned}
r_1^{\delta_1}r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}&=F_1=A\varepsilon+A_1\varepsilon_1+\cdots+A_{\lambda-1}\varepsilon_{\lambda-1},\\
r_2^{\delta_1}r_3^{\delta_2}\ldots r_\lambda^{\delta_{\lambda-1}}&=F_2=A\varepsilon_1+A_1\varepsilon_2+\cdots+A_{\lambda-1}\varepsilon,\\
&\vdots\qquad\qquad\vdots\qquad\qquad\vdots\\
r_\lambda^{\delta_1}r_1^{\delta_2}\ldots r_{\lambda-2}^{\delta_{\lambda-1}}&=F_\lambda=A\varepsilon_{\lambda-1}+A_1\varepsilon+\cdots+A_{\lambda-1}\varepsilon_{\lambda-2}
\end{aligned}\right.
\]
designantibus $A,A_1,\ldots$ numeros integros. Quo facto secundum aequationes
\Folio{150}%
illas VII \S~1 has quae sequuntur aequationes tanquam istius systematis aequationum II solutionem nanciscimur:
\[
\mathrm{(III.)}\quad\left\{\begin{aligned}
-\nu.A&=F_1(\mu-\varepsilon)+F_2(\mu-\varepsilon_1)+\cdots+F_\lambda(\mu-\varepsilon_{\lambda-1}),\\
-\nu.A_1&=F_1(\mu-\varepsilon_1)+F_2(\mu-\varepsilon_2)+\cdots+F_\lambda(\mu-\varepsilon),\\
&\quad\vdots\qquad\vdots\qquad\vdots\qquad\vdots\\
-\nu.A_{\lambda-1}&=F_1(\mu-\varepsilon_{\lambda-1})+F_2(\mu-\varepsilon)+\cdots+F_\lambda(\mu-\varepsilon_{\lambda-2}).
\end{aligned}\right.
\]

Periodos $\varepsilon$ minores esse numero $\mu$, quo numerum terminorum periodi designavimus, facile perspicitur. Nam quaevis periodus $\varepsilon$ (posito $\tfrac12\mu=\mathfrak{m}$) formae est:
\[
\omega^{k_1}+\omega^{-k_1}+\omega^{k_2}+\omega^{-k_2}+\cdots+\omega^{k_{\mathfrak{m}}}+\omega^{-k_{\mathfrak{m}}}
\]
sive igitur formae
\[
2.\left\{\cos\frac{2k_1\pi}{\nu}+\cos\frac{2k_2\pi}{\nu}+\cdots+\cos\frac{2k_{\mathfrak{m}}\pi}{\nu}\right\},
\]
quod aggregatum cosinuum ipsorum numero $\tfrac12\mu$ minus esse in promptu est.

Deinde absolutos ipsorum $F$ valores limites quosdam $\mathfrak{F}_1,\mathfrak{F}_2,\ldots$ superare non posse ex aequationibus II et condicionibus, quibus ibidem quantitates $\delta$ sunt circumscriptae, colligi potest. Unde sequitur, ut quantitates quoque $-\nu A,-\nu A_1,\ldots$ limitibus quibusdam contineantur, scilicet cum quantitates $\mu-\varepsilon$ sint positivae:
\[
\begin{aligned}
\mathfrak{F}_1(\mu-\varepsilon_k)+\mathfrak{F}_2(\mu-\varepsilon_{k+1})+\cdots+\mathfrak{F}_\lambda(\mu-\varepsilon_{k-1})&>-\nu A_k,\\
-\mathfrak{F}_1(\mu-\varepsilon_k)-\mathfrak{F}_2(\mu-\varepsilon_{k+1})-\cdots-\mathfrak{F}_\lambda(\mu-\varepsilon_{k-1})&<-\nu A_k,
\end{aligned}
\]
sive
\[
\frac1\nu\,\{\mathfrak{F}_1(\mu-\varepsilon_k)+\cdots+\mathfrak{F}_\lambda(\mu-\varepsilon_{k-1})\}>A_k>-\frac1\nu\,\{\mathfrak{F}_1(\mu-\varepsilon_k)+\cdots+\mathfrak{F}_\lambda(\mu-\varepsilon_{k-1})\}.
\]
Cum vero $A_k$ numerus integer esse debeat, multitudinem tantum finitam numerorum $A,A_1,\ldots$ etiamque igitur numerum finitum unitatum $F$, quae forma in II accepta gaudeant, existere posse patet.

Quae cum conferamus cum aequatione I, sequitur, ut quaelibet unitas $f$ potestatibus integris unitatum coniunctarum $r_1,r_2,\ldots r_{\lambda-1}$ et unitatibus quibusdam numeri finiti exprimi possint; i.~e. ut cunctae unitates forma
\[
F.r_1^{k_1}.r_2^{k_2}\ldots r_{\lambda-1}^{k_{\lambda-1}}
\]
contineantur, designantibus $k_1,k_2,\ldots$ numeros integros et $F$ unitatem quandam e numero unitatum finito electam, sive denique ut numerus unitatum fundamentalium, quarum potestatibus integris omnis unitas repraesentari queat, finitus sit.

\Unit{la11}
\Folio{151}%

\begin{center}\textbf{\S~11.}\end{center}

Iam accuratius, quibus limitibus numeri integri $A$, $A_1$, $\ldots$ sint circumscripti, consideraturi sumus, quo labor inveniendi unitates fundamentales aliquanto diminuatur. Ad quem finem disquisitionem instituamus de illa expressione ipsius $-\nu A_k$ (\S~10, III):
\[
\text{(I.)}\qquad F_1(\mu-\varepsilon_k)+F_2(\mu-\varepsilon_{k+1})+\cdots+F_\lambda(\mu-\varepsilon_{k-1}),
\]
ubi
\[
F_n=r_n^{\delta_1}.r_{n+1}^{\delta_2}\ldots r_{n-2}^{\delta_{\lambda-1}},
\]
eamque consideremus tanquam functionem quantitatum $\delta$. Quotientes differentiales istius functionis I respectu quantitatum $\delta_1$, $\delta_2$, $\ldots$ sunt:
\[
\text{(II.)}\quad \left\{\begin{array}{@{}l@{}l@{}l@{}l@{}}
F_1(\mu-\varepsilon_k)\varrho_1&{}+F_2(\mu-\varepsilon_{k+1})\varrho_2&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_\lambda,\\
F_1(\mu-\varepsilon_k)\varrho_2&{}+F_2(\mu-\varepsilon_{k+1})\varrho_3&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_1,\\
\hfil\vdots\hfil&\hfil\vdots\hfil&&\hfil\vdots\hfil,\\
F_1(\mu-\varepsilon_k)\varrho_{\lambda-1}&{}+F_2(\mu-\varepsilon_{k+1})\varrho_\lambda&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_{\lambda-2},
\end{array}\right.
\]
in quibus formulis notatione iam supra adhibita, $\log r_k=\varrho_k$, usi sumus.

Quotientes differentiales secundi et quidem ii, quos expressionum (II) prima respectu $\delta_1$, secunda respectu $\delta_2$ etc. differentiatis obtinemus, erunt:
\[
\left\{\begin{array}{@{}l@{}l@{}l@{}l@{}}
F_1(\mu-\varepsilon_k)\varrho_1^2&{}+F_2(\mu-\varepsilon_{k+1})\varrho_2^2&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_\lambda^2,\\
F_1(\mu-\varepsilon_k)\varrho_2^2&{}+F_2(\mu-\varepsilon_{k+1})\varrho_3^2&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_1^2,\\
\hfil\vdots\hfil&\hfil\vdots\hfil&&\hfil\vdots\hfil,\\
F_1(\mu-\varepsilon_k)\varrho_{\lambda-1}^2&{}+F_2(\mu-\varepsilon_{k+1})\varrho_\lambda^2&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_{\lambda-2}^2,
\end{array}\right.
\]
quas expressiones pro quibusvis quantitatum $\delta$ valoribus positivas manere elucet. Unde facili consideratione colligi potest, functionem illam (I), dum variabiles $\delta$ intervallum inter $0$ et $1$ percurrunt, valorem haud maiorem obtinere posse eo, qui inter valores functionis extremis ipsorum $\delta$ valoribus respondentes maximus sit. Quare quaestio de valore ipsius $\nu A_k$ absolute maximo ad disquisitionem valorum, qui ad valores quantitatum $\delta$ hos: $0$ et $1$ pertinent, restringitur. Valoribus igitur quantitatum $r$ computatis, quantitates $F$ combinationibus quibusvis valorum $0$ et $1$ pro ipsis $\delta$ (multitudinis igitur $2^{\lambda-1}$) respondentes computentur, ut valor earum maximus $M$ inveniatur. Sit numerus integer ipso $\frac{M}{\nu}$ minor eique proximus $=n$; iam unitates omnes complexae, quarum coefficientes inter $-n$ et $+n$ sunt, statuendae atque inter eas, quae ad alias reduci possunt, reiiciendae, ut tandem numerus unitatum fundamentalium quam minimus restet.

\Folio{152}%
Sic e.~g. posito $\nu=7$, $\lambda=3$ atque
\[
r_1=\omega+\omega^{-1},\quad r_2=\omega^2+\omega^{-2},\quad r_3=\omega^3+\omega^{-3}
\]
iste numerus $n=1$ sine magno labore invenitur, ita ut valores coefficientium sint $-1$, $0$, $+1$. Numeri igitur complexi $24$ disquirendi\footnote{Nempe omissis his: $0$, $\varepsilon_1+\varepsilon_2+\varepsilon_3$, $-\varepsilon_1-\varepsilon_2-\varepsilon_3$.}, inter quos vero terni factores sunt coniuncti. Inter octo illos, qui supersunt, rursus bini numeros aequales sed signo tantum oppositos praebent, ita ut denique hi quatuor restent:
\[
\begin{array}{@{}l@{}}
\varepsilon_1=\omega+\omega^{-1},\\
\varepsilon_1+\varepsilon_2=\omega+\omega^{-1}+\omega^2+\omega^{-2}=\varepsilon_2.\varepsilon_3,\\
\varepsilon_1+\varepsilon_2-\varepsilon_3=\omega+\omega^{-1}+\omega^2+\omega^{-2}-\omega^3-\omega^{-3}=-\varepsilon_2.\varepsilon_3^3\Sic{k152a},\\
\varepsilon_1-\varepsilon_2\quad\text{unitas complexa non est.}
\end{array}
\]
Cumque tres illas unitates unitatibus ipsis $\varepsilon$ exprimere liceat, has ipsas tanquam fundamentales accipere possumus, i.~e. quarum potestatibus integris omnes unitates complexae ad $\nu=7$, $\lambda=3$ pertinentes repraesentari possint.

Haud inutile videtur hoc ipsum exemplum paulo uberius exponere, ut id de quo agitur magis in promptu sit. Cum enim sit:
\[
\operatorname{Nm}(x\varepsilon+y\varepsilon_1+z\varepsilon_2)=(x+y+z)^3-7(xy^2+yz^2+zx^2+xyz),
\]
solutionem aequationis
\[
(x+y+z)^3-7(xy^2+yz^2+zx^2+xyz)=\pm1
\]
numeris integris ita invenimus, ut numeri $x$, $y$, $z$ integri determinentur aequationibus\footnote{v.~III. \S~10.}:
\[
\left\{\begin{aligned}
-7x&=(\omega+\omega^{-1})^m(\omega^2+\omega^{-2})^n(2-\omega-\omega^{-1})\\
&\quad{}+(\omega^2+\omega^{-2})^m(\omega^3+\omega^{-3})^n(2-\omega^2-\omega^{-2})\\
&\quad{}+(\omega^3+\omega^{-3})^m(\omega+\omega^{-1})^n(2-\omega^3-\omega^{-3}),\\
-7y&=(\omega+\omega^{-1})^m(\omega^2+\omega^{-2})^n(2-\omega^2-\omega^{-2})\\
&\quad{}+(\omega^2+\omega^{-2})^m(\omega^3+\omega^{-3})^n(2-\omega^3-\omega^{-3})\\
&\quad{}+(\omega^3+\omega^{-3})^m(\omega+\omega^{-1})^n(2-\omega-\omega^{-1}),\\
-7z&=(\omega+\omega^{-1})^m(\omega^2+\omega^{-2})^n(2-\omega^3-\omega^{-3})\\
&\quad{}+(\omega^2+\omega^{-2})^m(\omega^3+\omega^{-3})^n(2-\omega-\omega^{-1})\\
&\quad{}+(\omega^3+\omega^{-3})^m(\omega+\omega^{-1})^n(2-\omega^2-\omega^{-2}),
\end{aligned}\right.
\]
designantibus $m$, $n$ quoslibet numeros integros. Quod exemplum analogiam aequationis Pellianae prae se ferre apparet.

\Unit{la12}
\Folio{153}%

\begin{center}\textbf{\S~12.}\end{center}

Postquam demonstravimus numerum unitatum fundamentalium finitum esse, de hoc ipso numero disquisitiones instituamus ac primum quidem illum numerum ipso $\lambda-1$ minorem esse non posse sumus probaturi.

Sint igitur unitates fundamentales: $f$, $f'$, $f''$, $\ldots$, quarum logarithmi resp. literis $\varphi$, $\varphi'$, $\varphi''$, $\ldots$ designentur. Quodsi literis
\[
r_1,\quad r_2,\quad\ldots\quad r_\lambda;\quad\varrho_1,\quad\varrho_2,\quad\ldots\quad\varrho_\lambda
\]
eandem quam in paragraphis antecedentibus tribuimus vim, hae ipsae unitates potestatibus integris ipsorum $f$ exprimi possint oportet. Quare sit:
\[
\begin{aligned}
r_1&=f^{a_1}.{f'}^{b_1}.{f''}^{c_1}\ldots,&
\varrho_1&=a_1\varphi+b_1\varphi'+c_1\varphi''+\cdots,\\
r_2&=f^{a_2}.{f'}^{b_2}.{f''}^{c_2}\ldots,&
\varrho_2&=a_2\varphi+b_2\varphi'+c_2\varphi''+\cdots,\\
&\qquad\vdots&&\qquad\qquad\vdots\\
r_{\lambda-1}&=f^{a_{\lambda-1}}.{f'}^{b_{\lambda-1}}.{f''}^{c_{\lambda-1}}\ldots,&
\varrho_{\lambda-1}&=a_{\lambda-1}\varphi+b_{\lambda-1}\varphi'+c_{\lambda-1}\varphi''+\cdots.
\end{aligned}
\]
Cum vero numerus quantitatum $\varphi$ sit $\leqq\lambda-2$, his ipsis eliminatis certe una restabit aequatio formae:
\[
\text{(I.)}\qquad n_1\varrho_1+n_2\varrho_2+\cdots+n_{\lambda-1}\varrho_{\lambda-1}=0,
\]
in qua aequatione $n_1$, $n_2$, $\ldots$ non omnes nihilo aequales atque numeri integri esse deberent, cum et ipsa $a$, $b$, $c$, $\ldots$ numeri sint integri. Id quod esse non posse sequentibus probatur.

Ex aequatione enim (I) colligimus aequationem:
\[
r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}=1,
\]
unde rursus mutatis periodis, quae expressionibus $r$ continentur, hoc oritur aequationum systema:
\[
\begin{aligned}
r_1^{n_1}r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}&=1,\\
r_2^{n_1}r_3^{n_2}\ldots r_\lambda^{n_{\lambda-1}}&=1,\\
\vdots\qquad\vdots\quad&\\
r_\lambda^{n_1}r_1^{n_2}\ldots r_{\lambda-2}^{n_{\lambda-1}}&=1.
\end{aligned}
\]
Unde per aequationem (IV) \S~9 obtinemus:
\[
(n_1+n_2\alpha^{-1}+\cdots+n_{\lambda-1}\alpha^{-(\lambda-2)})(\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1})=0
\]
pro quoque ipsius $\alpha$ valore. Cum autem factorem secundum non evanescere iam supra (\S~9) demonstratum sit, factor prior pro quoque ipsius $\alpha$ valore unitate excepta evanescere deberet, id quod fieri nequit, nisi $n_1=n_2=\cdots=0$.

\Unit{la13}
\Folio{154}%

\begin{center}\textbf{\S~13.}\end{center}

Antequam vero ad ulteriorem disquisitionem accedamus, minime a re abhorrere videtur notationem quandam indicare, qua formulae magnopere contrahantur. Designantibus enim $r_1$, $r_2$, $\ldots$ $r_{\lambda-1}$, $r_\lambda$ unitates aliquas coniunctas, denotamus productum:
\[
r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}
\]
signo:
\[
r_1^{n_1+n_2\alpha+\cdots+n_{\lambda-1}\alpha^{\lambda-2}}\qquad\text{sive}\quad r_1^{n(\alpha)}.
\]
Id quod ita quoque exhiberi potest, ut dicamus, posito
\[
r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}=f_1,
\]
pro aequationibus illis (IV \S~9):
\[
\varphi(\alpha^k)=(n_1+n_2\alpha^{-k}+\cdots+n_{\lambda-1}\alpha^{-k(\lambda-2)})\varrho(\alpha^k)
\]
substitui aequationem:
\[
f_1=r_1^{n_1+n_2\alpha+\cdots+n_{\lambda-1}\alpha^{\lambda-2}}.
\]
Iam primum adnotandum est, productum $r_1^{n_1}.r_2^{n_2}\ldots r_\lambda^{n_\lambda}$ aequatione
\[
r_1.r_2\ldots r_\lambda=1
\]
ad productum $\lambda-1$ terminorum pariterque numerum complexum $n(\alpha)$ ope aequationis
\[
1+\alpha+\alpha^2+\cdots+\alpha^{\lambda-1}=0
\]
ad expressionem $\lambda-1$ terminorum redigi posse.

E definitione statim sequuntur aequationes:
\[
\begin{aligned}
r_1^{n(\alpha)}&=r_2^{\alpha^{-1}n(\alpha)}=r_3^{\alpha^{-2}n(\alpha)}=\cdots=r_\lambda^{\alpha^{-(\lambda-1)}n(\alpha)},\\
r_1^{m(\alpha)+n(\alpha)}&=r_1^{m(\alpha)}.r_1^{n(\alpha)}.
\end{aligned}
\]
Etiamque altera verarum potestatum virtute hoc nostrum symbolum gaudet, scilicet:
\[
\bigl[r_1^{n(\alpha)}\bigr]^{m(\alpha)}=r_1^{n(\alpha).m(\alpha)}.
\]
Posito enim
\[
r_1^{n(\alpha)}=s_1\quad\text{et}\quad \bigl[r_1^{n(\alpha)}\bigr]^{m(\alpha)}=s_1^{m(\alpha)}=t_1
\]
habemus aequationes:
\[
r_1^{n_1}.r_2^{n_2}\ldots=s_1,\qquad r_2^{n_1}.r_3^{n_2}\ldots=s_2,\qquad\ldots,
\]
quae posito $\log s_k=\sigma_k$ secundum \S~9, (II), (III), (IV) eandem habent vim
\Folio{155}%
quam aequatio:
\[
n(\alpha^{-1})\varrho(\alpha)=\sigma(\alpha),
\]
quae ipsa, ut supra, aequationum $\lambda-1$ locum tenet. Eodem modo est:
\[
m(\alpha^{-1}).\sigma(\alpha)=\tau(\alpha),\quad\text{ergo}\quad n(\alpha^{-1}).m(\alpha^{-1})\varrho(\alpha)=\tau(\alpha),
\]
pro qua igitur aequatione, quod ad definitionem nostram, substituere possumus hanc: $t_1=r_1^{n(\alpha).m(\alpha)}$ q.~e.~d.

Iam patet, posito $\lambda$ numerum primum esse, istos exponentes symbolicos sicuti numeros complexos tractari posse, cum omnes eorum reductiones eo tantum nitantur, ut sit:
\[
1+\alpha+\alpha^2+\cdots+\alpha^{\lambda-1}=0,
\]
id quod cum nostra definitione consentit, scilicet
\[
r_1^{1+\alpha+\cdots+\alpha^{\lambda-1}}=r_1.r_2\ldots r_\lambda=1=r_1^0.
\]

Deinde praemittendum est, literis $r$ illa priore vi gaudentibus, cum nullum factorem $\varrho(\alpha)$ evanescere demonstratum sit, unitates $r_1^{n(\alpha)}$ et $r_1^{m(\alpha)}$ aequales esse non posse nisi $n_1=m_1$, $n_2=m_2$, $\ldots$, $n_{\lambda-1}=m_{\lambda-1}$ i.~e. nisi $n(\alpha)=m(\alpha)$ pro omnibus $\lambda^{\text{tis}}$ unitatis radicibus excepta unitate.

Demonstravimus in \S~9 quamvis unitatem complexam forma
\[
r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}
\]
contineri, quae quantitates $n$ etiam loco citato determinatae sunt. Iam vero istas quantitates rationales esse probabimus. --- Etenim initio \S~10, posita unitate integra complexa
\[
f_1=r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}},
\]
etiam productum
\[
r_1^{\delta_1}.r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}
\]
unitatem integram esse ostendimus, si quantitates $\delta$ residua sunt ipsorum $n$ numero integro quam maximo subtracto. Cum vero quivis numerus irrationalis, variis numeris integris multiplicatus, innumera praebeat residua unitate minora eaque inter se diversa, cumque unitas $f$ ad potestatem aliquam integram evecta rursus unitas integra sit, variis potestatibus integris unitatis $f$ innumeras unitates inter se diversas formae
\[
r_1^{\delta_1}.r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}
\]
(ubi $\delta_1$, $\delta_2$, $\ldots<1$) obtineri posse elucet. Illo autem \S~10 finitum tantummodo numerum unitatum complexarum huius formae existere demonstravimus;
\Folio{156}%
id quod itaque a propositione nostra, quantitates $n$ irrationales esse, abhorret. --- Quod cum conferamus cum forma \S~10 (sub finem) omnes unitates formae esse patet:
\[
r_1^{\frac{m(\alpha)}{n}}.r_1^{k(\alpha)},
\]
designantibus $m(\alpha)$, $k(\alpha)$ numeros integros complexos, $n$ numerum realem, in qua quidem numerus fractionum diversarum $\frac{m(\alpha)}{n}$ finitus est.

\Unit{la14}

\begin{center}\textbf{\S~14.}\end{center}

Iam primum ad casum simpliciorem accedamus, in quo scilicet $\lambda$ numerus primus ponitur. Quem quoque talem supponimus, ut quivis numerus formae $k\lambda+g^d$ (designante $d$ divisorem numeri $\lambda-1$) in $d$ factores complexos dissolvi queat (v.~\S~6).

Cum secundum supra dicta numerus unitatum formae $r^{\frac{m(\alpha)}{n}}$ (quibus praeter ipsas $r$ ad repraesentandas omnes opus sit) finitus sit, hae ipsae sint:
\[
\text{(I.)}\qquad r^{\frac{m(\alpha)}{n}},\quad r^{\frac{m'(\alpha)}{n'}},\quad\ldots\,.
\]
Iam sit factor numerorum $m(\alpha)$ et $n$ communis maximus $v(\alpha)$\footnote{De factore communi maximo sermonem esse posse, e suppositione illa de natura ipsius $\lambda$ facta elucet. (Cf.~adnotatio ad.~\S~4).}, ita ut
\[
m(\alpha)=a(\alpha).v(\alpha),\quad n=c(\alpha).v(\alpha),
\]
loco illius exponentis $\frac{m(\alpha)}{n}$ scribere licet hunc: $\frac{a(\alpha)}{c(\alpha)}$. Cumque $a(\alpha)$ et $c(\alpha)$ nullum amplius factorem communem habeant, numerus inveniri potest $b(\alpha)$ talis, ut sit (v.~\S~4)
\[
b(\alpha).a(\alpha)\equiv1\quad(\mathrm{mod.}\,c(\alpha))
\]
sive
\[
b(\alpha).a(\alpha)=1+F(\alpha).c(\alpha).
\]
Cum vero $r^{\frac{m(\alpha)}{n}}$ sive $r^{\frac{a(\alpha)}{c(\alpha)}}$ unitas integra sit, eadem proprietate unitatem $r^{\frac{a(\alpha).b(\alpha)}{c(\alpha)}}$ sive $r^{\frac{1}{c(\alpha)}}.r^{F(\alpha)}$ ideoque etiam unitatem $r^{\frac{1}{c(\alpha)}}$ gaudere patet. De qua unitate cum illa unitas data deduci possit, scilicet evehendo eam ad potestatem integram $a(\alpha)$, hanc ipsam loco illius accipere convenit. Hinc elucet, pro illis unitatibus (I) accipi posse unitates huius formae:
\[
\text{(II.)}\qquad r^{\frac{1}{n(\alpha)}},\quad r^{\frac{1}{n'(\alpha)}},\quad\ldots\,.
\]

\Folio{157}%
Ut harum unitatum binae in unam conflentur, sit factor numerorum $n(\alpha)$ et $n'(\alpha)$ communis maximus $c(\alpha)$, ita ut sit
\[
n(\alpha)=c(\alpha).m(\alpha),\quad n'(\alpha)=c(\alpha).m'(\alpha).
\]
Iam cum numeri $m(\alpha)$ et $m'(\alpha)$ nullum amplius habeant factorem communem, numerus inveniri potest $a(\alpha)$ talis, ut sit (v.~\S~4)
\[
a(\alpha).m(\alpha)\equiv1\quad(\mathrm{mod.}\,m'(\alpha))
\]
sive
\[
a(\alpha).m(\alpha)+b(\alpha).m'(\alpha)=1.
\]
Cum vero unitates $r^{\frac{1}{n(\alpha)}}$ et $r^{\frac{1}{n'(\alpha)}}$ integrae sint, unitates quoque $r^{\frac{b(\alpha)}{n(\alpha)}}$ et $r^{\frac{a(\alpha)}{n'(\alpha)}}$ etiamque $r^{\frac{b(\alpha)}{n(\alpha)}}.r^{\frac{a(\alpha)}{n'(\alpha)}}$ sive $r^{\frac{b(\alpha)}{n(\alpha)}+\frac{a(\alpha)}{n'(\alpha)}}$ integras esse in promptu est. Est vero:
\[
\frac{b(\alpha)}{n(\alpha)}+\frac{a(\alpha)}{n'(\alpha)}
=\frac{1}{c(\alpha)}\left\{\frac{b(\alpha)}{m(\alpha)}+\frac{a(\alpha)}{m'(\alpha)}\right\}
=\frac{1}{c(\alpha).m(\alpha).m'(\alpha)},
\]
unde igitur unitatem $r^{\frac{1}{c(\alpha).m(\alpha).m'(\alpha)}}$ integram esse liquet. De qua cum illae unitates $r^{\frac{1}{n(\alpha)}}$ et $r^{\frac{1}{n'(\alpha)}}$ evehendo eam resp. ad potestates integras $m'(\alpha)$ et $m(\alpha)$ deduci possint, hanc ipsam loco illarum accipere licet. Qua ratione agendi iterata denique loco unitatum (I) vel (II) una restabit formae $r^{\frac{1}{v(\alpha)}}$, qua praeter unitates $r$ ad repraesentandas omnes unitates opus erit. Quodsi $r^{\frac{1}{v(\alpha)}}=u$ ponimus, est $r=u^{v(\alpha)}$, ex qua aequatione, ut ipsae unitates $r$ integris ipsorum $u$ potestatibus exprimi possint, sequitur; ergo forma:
\[
u_1^{n(\alpha)}=u_1^{n_1}.u_2^{n_2}\ldots u_{\lambda-1}^{n_{\lambda-1}},
\]
designantibus $n_1$, $n_2$, $\ldots$ $n_{\lambda-1}$ quoscunque numeros integros reales, omnes unitates integrae complexae eaeque solae continentur.

Postquam hanc methodum quasi geneticam exposuimus, aliam allaturi sumus rationem, quae huius paragraphi summam a posteriori probet.

\Unit{la15}

\begin{center}\textbf{\S~15.}\end{center}

Unitas $r$ nisi ipsa fundamentalis est, praeter eas unitates, quae potestatibus ipsius $r$ integris complexis repraesentari possunt, numerus finitus existet unitatum formae: $r^{\frac{m(\alpha)}{n}}$. Inter quas erit una quaedam (vel plures), in qua norma exponentis i.~e. $\operatorname{Nm}\frac{m(\alpha)}{n}$ reliquis minor est. Qualem unitatem
\Folio{158}%
litera $u$ designemus. Quae unitas eam habet proprietatem, ut si quae exstet unitas integra formae: $u^{\frac{h(\alpha)}{k}}$, norma exponentis i.~e. $\operatorname{Nm}\frac{h(\alpha)}{k}$ unitate maior sit oporteat. Etenim cum
\[
r^{\frac{m(\alpha)}{n}}=u
\]
ideoque
\[
r^{\frac{m(\alpha)}{n}.\frac{h(\alpha)}{k}}=u^{\frac{h(\alpha)}{k}}
\]
praetereaque $\operatorname{Nm}\frac{m(\alpha)}{n}.\frac{h(\alpha)}{k}>\operatorname{Nm}\frac{m(\alpha)}{n}$ secundum suppositionem de unitate $u$ factam esse debeat, illa condicio $\operatorname{Nm}\frac{h(\alpha)}{k}>1$ sponte manat. --- Iam demonstrabimus, unitatem $u$ illa ratione electam fundamentalem esse, sive nullam existere unitatem integram, nisi quae eius potestate integra complexa repraesentari possit. Quodsi enim unitas exstet formae $u^{\frac{h(\alpha)}{k}}$ sive formae $u^{\frac{m(\alpha)}{n(\alpha)}}$, ubi numeros $m(\alpha)$ et $n(\alpha)$ omni factore communi carere supponere licet, numerus $a(\alpha)$ inveniri potest talis, ut sit (v.~\S~4)
\[
a(\alpha)m(\alpha)\equiv1\quad(\mathrm{mod.}\,n(\alpha)).
\]
Cum vero unitas $u^{\frac{m(\alpha)}{n(\alpha)}}$ ideoque $u^{a(\alpha)\frac{m(\alpha)}{n(\alpha)}}$ integra sit, ratione supra (\S~14) adhibita unitatem quoque $u^{\frac{1}{n(\alpha)}}$ integram esse colligimus. Ergo secundum supra exhibita $\operatorname{Nm}\frac{1}{n(\alpha)}\geqq1$ esse debet i.~e. $\operatorname{Nm}n(\alpha)\leqq1$. Cum vero $\operatorname{Nm}n(\alpha)$ tanquam numerus integer unitate minor esse nequeat, tantum restat, ut sit $\operatorname{Nm}n(\alpha)=1$, i.~e. ut numerus $n(\alpha)$ unitas complexa sit. Unde ut fractio $\frac{m(\alpha)}{n(\alpha)}$ tanquam numerus complexus integer scribi possit atque igitur ut omnes unitates integrae potestatibus ipsius $u$ integris complexis repraesentari possint sequitur.

\Unit{la16}

\begin{center}\textbf{\S~16.}\end{center}

Postquam ostendimus, existere unitates quasdam fundamentales numeri $\lambda-1$ easque coniunctas in numeris $\lambda$ illa virtute initio \S~14 memorata praeditis, de his ipsis quaedam adnotamus. Designentur unitates aliquae fundamentales ut supra literis: $u_1$, $u_2$, $\ldots$ $u_{\lambda-1}$, has ipsas tales esse ostendimus, ut $u_1^{n(\alpha)}$ cunctas repraesentet unitates, posito $n(\alpha)$ numerum aliquem integrum complexum. Quaeque unitates $u$ ea ipsa proprietate gaudent, fundamentales
\Folio{159}%
sunt. Nunc designante $k(\alpha)$ unitatem aliquam complexam integram atque posito: $u_1^{k(\alpha)}=v_1$, aperte est:
\[
u_1^{k(\alpha)k(\alpha^2)\ldots k(\alpha^{\lambda-1})}=u_1=v_1^{k(\alpha^2)\ldots k(\alpha^{\lambda-1})}=v_1^{K(\alpha)},
\]
quae aequatio ipsam unitatem $u$ potestate integra complexa ipsius $v$ repraesentat, unde hanc ipsam quoque unitatem $v$ fundamentalem esse elucet. Sive posita aliqua unitate fundamentali $u$, omnes unitates fundamentales eaeque solae forma continentur: $u^{k(\alpha)}$, designante $k(\alpha)$ unitatem complexam. Hinc colligimus existere tot unitates fundamentales quot unitates diversae ex numeris integris et radicibus unitatis $\lambda^{\text{tis}}$ compositae, ergo pro $\lambda=2$ duae, pro $\lambda=3$ sex, pro $\lambda\geqq5$ numerus infinitus exstat unitatum fundamentalium coniunctarum. --- Etiamque unitates $\lambda-1$ non coniunctae statui possunt, quarum potestatibus integris cunctae repraesentari possunt unitates. Posito enim:
\[
\left\{\begin{aligned}
u_1^{a_1}.u_2^{a_2}\ldots u_{\lambda-1}^{a_{\lambda-1}}&=A,\\
u_1^{b_1}.u_2^{b_2}\ldots u_{\lambda-1}^{b_{\lambda-1}}&=B,\\
\vdots\qquad\vdots&\quad\vdots\ ,
\end{aligned}\right.
\]
designantibus $a$, $b$, $\ldots$ numeros integros, obtinebimus aequationes $\lambda-1$:
\[
\left\{\begin{aligned}
a_1\log u_1+a_2\log u_2+\cdots+a_{\lambda-1}\log u_{\lambda-1}&=\log A,\\
b_1\log u_1+b_2\log u_2+\cdots+b_{\lambda-1}\log u_{\lambda-1}&=\log B,\\
\vdots\qquad\qquad\vdots\quad&\qquad\vdots\ ,
\end{aligned}\right.
\]
ex quo systemate quantitates $\log u_1$, $\log u_2$, $\ldots$ determinari possunt, idque hac ratione:
\[
\Delta.\log u_1=m_1.\log A+m_2.\log B+\cdots,
\]
designante $\Delta$ determinantem illius systematis, $m_1$, $m_2$, $\ldots$ numeros quosdam integros. Hinc iam patet, si systema istud ea gaudet proprietate, ut sit $\Delta=\pm1$, unitates $u$ ideoque omnes unitates potestatibus integris unitatum $A$, $B$, $\ldots$ exprimi posse. Unde etiam tales unitates $A$, $B$, $\ldots$ infinitis modis (dummodo $\lambda\geqq3$) eligi posse, plane in promptu est.

Quae ut ad unum tantum exemplum adhibeamus, ponamus uti in \S~11 $\nu=7$, $\lambda=3$. Loco citato ostendimus unitates: $u_1=\omega+\omega^{-1}$, $u_2=\omega^2+\omega^{-2}$ sive $u_1=\varepsilon_1$, $u_2=\varepsilon_2$ fundamentales esse. Iam cum sint unitates pro $\lambda=3$ sex scilicet:
\[
1,\quad\alpha,\quad\alpha^2,\quad-1,\quad-\alpha,\quad-\alpha^2,
\]
habemus sexies binas unitates coniunctas fundamentales:
\[
\begin{array}{@{}llll@{}}
u_1^1\ \text{ergo}&\varepsilon_1,\quad\varepsilon_2,&u_1^{-1}\ \ldots&\varepsilon_1+\varepsilon_2,\quad\varepsilon_2+\varepsilon_3,\\
u_1^\alpha\ \ldots&\varepsilon_2,\quad\varepsilon_3,&u_1^{-\alpha}\ \ldots&\varepsilon_2+\varepsilon_3,\quad\varepsilon_3+\varepsilon_1,\\
u_1^{\alpha^2}\ \ldots&\varepsilon_3,\quad\varepsilon_1,&u_1^{-\alpha^2}\ \ldots&\varepsilon_3+\varepsilon_1,\quad\varepsilon_1+\varepsilon_2,
\end{array}
\]
\Folio{160}%
deinde positis $u_1^{a_1}.u_2^{a_2}=A$, $u_1^{b_1}.u_2^{b_2}=B$, erit:
\[
\begin{aligned}
a_1\log u_1+a_2\log u_2&=\log A,\\
b_1\log u_1+b_2\log u_2&=\log B,
\end{aligned}
\]
ideoque $\Delta=a_1b_2-a_2b_1=\pm1$ condicio illa, ut unitates $A$ et $B$ partes unitatum fundamentalium agant. Cui aequationi innumeris modis satisfieri potest. E.~g. positis:
\[
a_1=3,\quad a_2=2,\quad b_1=4,\quad b_2=3
\]
habemus ut unitates fundamentales:
\[
\begin{aligned}
A&=u_1^3.u_2^2=5\varepsilon_1+\varepsilon_2+3\varepsilon_3,\\
B&=u_1^4.u_2^3=11\varepsilon_1+2\varepsilon_2+7\varepsilon_3\Sic{k160a}.
\end{aligned}
\]

\Unit{la17}

\begin{center}\textbf{\S~17.}\end{center}

Nunc omissa suppositione illa, qua statuitur, omnem numerum primum formae $k\lambda+g^h$ in $h$ factores complexos discerpi posse, servata vero ea, qua $\lambda$ numerum esse primum continetur, unitates investigemus.

Quodsi literis $r_1,r_2,\ldots r_{\lambda-1}$ aliquas unitates coniunctas\footnote{Quae vero tales esse debent, ut expressio illa $\operatorname{Nm}(\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1})$ non evanescat (cf. \S~9).} designamus, quaevis unitas integris istius unitatis datae potestatibus repraesentari potest, adiuncto numero finito certarum quarundam fractarum ipsorum $r$ potestatum. Quare sint cunctae unitates, quibus praeter ipsas $r$ ad exprimendas omnes unitates opus sit:
\[
\text{(I.)}\qquad r^{\frac{m(\alpha)}{n}},\quad r^{\frac{m'(\alpha)}{n'}},\quad\ldots\;.
\]
Iam si $n=kl$ et numerus $k$ ad numerum $l$ primus est, existunt numeri $g$ et $h$ tales, ut sit
\[
hk+gl=1,
\]
ergo
\[
\frac{hk^2}{n}+g=\frac{1}{l},\quad\frac{gl^2}{n}+h=\frac{1}{k};
\]
quare loco unitatis $r^{\frac{m(\alpha)}{n}}$ accipi possunt unitates
\[
r^{\frac{m(\alpha)}{k}},\quad r^{\frac{m(\alpha)}{l}},
\]
cum illa unitas $r^{\frac{m(\alpha)}{n}}$ tanquam productum
\[
r^{g.\frac{m(\alpha)}{k}}.r^{h.\frac{m(\alpha)}{l}}
\]
\Folio{161}%
repraesentari potest. Eadem ratione probari potest, pro istis unitatibus (I) accipi posse unitates huius formae
\[
\text{(II.)}\qquad r^{\frac{k(\alpha)}{p^a}},\quad r^{\frac{k'(\alpha)}{q^b}},\quad\ldots,
\]
quorum exponentium numeratores et denominatores factores reales communes non habere supponimus. Sit vero summa ipsius $p$ potestas, qua numerus $\operatorname{Nm}k(\alpha)$ dividi possit: $p^{n\delta}$, ubi $\delta$ divisor ipsius $\lambda-1$ est is, ad quem $p\;(\mathrm{mod.}\,\lambda)$ pertinet. Iam in \S~5 probavimus ista statuta condicione eaque addita, ut productum $\pi p$\footnote{Numerus $\pi$ talis eligendus, ut sit ad $p$ primus, id quod tantum pro certis numerorum $\operatorname{Nm}(\varepsilon-\varepsilon_r)$ factoribus fieri nequit (v. \S~5). His numeris vero methodus supra exhibita facili negotio adaptatur.} discerpi possit in $\delta$ factores complexos coniunctos, ita ut $\operatorname{Nm}p(\varepsilon)=\pi p$ sit, aequationem locum habere:
\[
\text{(III.)}\qquad \pi^n k(\alpha)=f(\alpha).p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots,
\]
ubi $m+m_1+\cdots=n$ esse debet. Iam numero $\operatorname{Nm}f(\alpha)$ nullum amplius factorem $p$ contineri patet, ideoque exstare numerum $x$ talem, ut sit $x.\operatorname{Nm}f(\alpha)\equiv1\;(\mathrm{mod.}\,p^a)$. Unde cum unitas $r^{\frac{\pi^n k(\alpha)}{p^a}}$ integra sit, unitatem quoque hanc:
\[
r^{\frac{p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots}{p^a}}=s
\]
integram esse colligimus, atque ex hac ipsa illam unitatem datam $r^{\frac{k(\alpha)}{p^a}}$ deduci posse facile intelligitur. Posito enim $y$ numero tali, ut sit $y\pi^n\equiv1\;(\mathrm{mod.}\,p^a)$, ex aequatione (III) sequitur congruentia:
\[
yf(\alpha).p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots\equiv k(\alpha)\;(\mathrm{mod.}\,p^a)
\]
sive aequatio:
\[
yf(\alpha).p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots=k(\alpha)+p^a.\varphi(\alpha),
\]
\[
\text{unde}\quad s^{yf(\alpha)}=r^{\frac{k(\alpha)}{p^a}}.r^{\varphi(\alpha)}\quad\text{sive}\quad r^{\frac{k(\alpha)}{p^a}}=s^{yf(\alpha)}.r^{-\varphi(\alpha)}.
\]
Quod si ad omnes illas unitates (II) adhibemus, sequitur, ut pro illis hae accipi possint unitates:
\[
\text{(IV.)}\qquad r^{\frac{p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots}{p^a}},\quad r^{\frac{q(\varepsilon)^m.q(\varepsilon_1)^{m_1}\ldots}{q^a}},\quad\ldots\;.
\]
Qua in serie unitatum, si quae iisdem gaudent denominatoribus, eas hac ratione in unam conflare possumus. Sint datae:
\[
r^{\frac{p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots}{p^a}},\quad r^{\frac{p(\varepsilon)^n.p(\varepsilon_1)^{n_1}\ldots}{p^a}},
\]
\Folio{162}%
sitque complexus factorum $p(\varepsilon)$ utrique numeratori communium $f(\varepsilon)$, ita ut existant aequationes:
\[
\begin{aligned}
p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots&=f(\varepsilon).p(\varepsilon_h)^v.p(\varepsilon_{h'})^{v'}\ldots=f(\varepsilon).\varphi(\varepsilon),\\
p(\varepsilon)^n.p(\varepsilon_1)^{n_1}\ldots&=f(\varepsilon).p(\varepsilon_k)^w.p(\varepsilon_{k'})^{w'}\ldots=f(\varepsilon).\psi(\varepsilon),
\end{aligned}
\]
ubi nullum $k$ nulli $h$ aequivalere potest. Quodsi numeri $i,i'\ldots$ tales sunt, ut coniuncti cum ipsis $k$ et $h$ seriem indicum $1,2,\ldots\frac{\lambda-1}{\delta}$ expleant, atque ponitur:
\[
\varphi(\varepsilon)+\psi(\varepsilon).p(\varepsilon_i)p(\varepsilon_{i'})\ldots=\chi(\varepsilon),
\]
in numero $\operatorname{Nm}\chi(\varepsilon)$ factor $p$ inesse nequit, id quod ratione supra (\S~4) exhibita probari potest. Quare numerus exstat $x$, qui congruentiae satisfaciat: $x.\operatorname{Nm}\chi(\varepsilon)\equiv1\;(\mathrm{mod.}\,p^a)$. Deinde cum unitates:
\[
r^{\frac{f(\varepsilon)\varphi(\varepsilon)}{p^a}}\quad\text{et}\quad r^{\frac{f(\varepsilon).\psi(\varepsilon)}{p^a}}\quad\text{ideoque}\quad r^{\frac{f(\varepsilon)\chi(\varepsilon)}{p^a}}
\]
integrae sint, ope illius congruentiae $x.\operatorname{Nm}f(\varepsilon)\Sic{k162a}\equiv1\;(\mathrm{mod.}\,p^a)$ etiam unitatem $r^{\frac{f(\varepsilon)}{p^a}}$ integram esse colligimus, ex qua quidem illas duas superiores deduci posse plane in promptu est.

Iam si quae exstant unitates seriei IV, quarum exponentium denominatores diversae potestates eiusdem numeri primi sunt, eas quoque in unam conflari posse hoc modo probamus. Sint datae unitates integrae:
\[
r^{\frac{\varphi(\varepsilon)}{p^a}},\quad r^{\frac{\psi(\varepsilon)}{p^b}},
\]
ubi $b<a$. Fractionis $\frac{\psi(\varepsilon)}{p^b}$ et numeratore et denominatore numero $\pi p^{a-b}$\Sic{k162b} multiplicatis obtinemus:
\[
\frac{\psi(\varepsilon)}{p^b}=\frac{p(\varepsilon_1)^{a-b}p(\varepsilon_2)^{a-b}\ldots\psi(\varepsilon)}{\pi^{a-b}p^a}=\frac{\chi(\varepsilon)}{\pi^{a-b}p^a}.
\]
Iam unitates $r^{\frac{\varphi(\varepsilon)}{p^a}}$ et $r^{\frac{\chi(\varepsilon)}{p^a}}$ methodo modo exhibita in unam possunt conflari, ex qua illas duas derivare licet. Ab hac vero unitate $r^{\frac{\chi(\varepsilon)}{p^a}}$ illa data $r^{\frac{\psi(\varepsilon)}{p^b}}$ facile deducitur. Est enim
\[
r^{\frac{\chi(\varepsilon)}{p^a}}=r^{\pi^{a-b}\frac{\psi(\varepsilon)}{p^b}},
\]
unde si $x$ est numerus talis, ut sit
\Folio{163}%
\[
x.\pi^{a-b}\equiv1\;(\mathrm{mod.}\,p^b)\quad\text{sive}\quad x\pi^{a-b}=1+kp^b,
\]
erit:
\[
r^{x.\frac{\chi(\varepsilon)}{p^a}}.r^{-k\psi(\varepsilon)}=r^{\frac{\psi(\varepsilon)}{p^b}}.
\]
Ex quibus dictis patet, loco illarum unitatum (I), vel (II), vel (IV) accipi posse unitates quasdam:
\[
\text{(V.)}\qquad r^{\frac{k(\alpha)}{p^a}},\quad r^{\frac{k'(\alpha)}{q^b}},\quad\ldots,
\]
in quibus $p,q,\ldots$ numeri sint primi inter se diversi, quaeque coniunctae cum ipsis $r$ ad repraesentandas omnes unitates sufficiant. Iam probaturi sumus has ipsas unitates conflari posse in hanc:
\[
r_1^{\frac{k(\alpha)}{p^a}+\frac{k'(\alpha)}{q^b}+\frac{k''(\alpha)}{t^c}+\cdots}=s_1.
\]
Quam enim unitatem integram esse elucet, atque unitates illas (V) ope unitatum $r_1,r_2,\ldots r_{\lambda-1}$ ex unitate $s$ deduci posse hoc modo probatur. Cum productum $q^b.t^c\ldots$ ad ipsum $p$ primum sit, numerus inveniri potest $x$ talis, ut sit:
\[
x.q^b.t^c\ldots\equiv1\;(\mathrm{mod.}\,p^a)\quad\text{sive}\quad x.q^b.t^c\ldots=1+np^a,
\]
quare erit
\[
s^{x.q^b.t^c\ldots}=r_1^{\frac{k(\alpha)}{p^a}}.r_1^{nk(\alpha)+t^c\ldots k'(\alpha)+\cdots}\Sic{k163a},
\]
unde unitatem $r_1^{\frac{k(\alpha)}{p^a}}$ re vera potestatibus integris unitatum $r$ et $s$ exprimi posse manifestum est. Cuius explicationis summam hoc modo exhibere possumus: Acceptis quibuslibet unitatibus coniunctis $r_1,r_2,\ldots r_{\lambda-1}$, semper inveniri potest systema unitatum coniunctarum $s_1,s_2,\ldots s_{\lambda-1}$ tale, ut omnes unitates integris istarum unitatum $r$ et $s$ potestatibus exprimi liceat.

Iam cum summam tam determinatam neque de numero neque de natura unitatum fundamentalium casu generali huc usque consequi potuerimus, quam paragraphis 14 et 15 suppositione illa speciali explicavimus, relictis iis, quae insuper his methodis derivari possunt, si unitates „$r$“ certa quadam ratione eliguntur, ad casum eum transeamus, in quo $\lambda$ numerus est compositus.

\Unit{la18}

\begin{center}\textbf{\S~18.}\end{center}

Nostra methodus cum eo nitatur, quod istas symbolicas exponentium expressiones ratione numerorum re vera complexorum tractavimus, etiam casu quo $\lambda$ numerus est compositus, tales instituamus unitates, ut his adiumentis
\Folio{164}%
uti possimus. Quem ad finem sit „$d$“ aliquis ipsius $\lambda$ divisor, qui factores primos $p$ $q$, $\ldots$ contineat, atque „$r$“ unitas illa in \S~9 memorata; ostendamus exstare unitates $s_1,s_2,\ldots$ eiusmodi, ut his aequationibus satisfaciant:
\[
\text{(I.)}\qquad s_k=s_{d+k}=s_{2d+k}=\cdots=s_{(\delta-1)d+k}\quad\text{posito}\quad\delta d=\lambda,
\]
praetereaque his:
\[
\text{(II.)}\qquad\left\{\begin{aligned}
s_k.s_{\frac{d}{p}+k}.s_{2\frac{d}{p}+k}\ldots s_{(p-1)\frac{d}{p}+k}&=1,\\
s_k.s_{\frac{d}{q}+k}.s_{2\frac{d}{q}+k}\ldots s_{(q-1)\frac{d}{q}+k}&=1,\\
\vdots\qquad\qquad\vdots\qquad\qquad&\phantom{=}\vdots,
\end{aligned}\right.
\]
sive his quae illis aequivalent, si $\log s_k=\sigma_k$ et $\alpha$ radix quaevis aequationis $x^\lambda=1$ ponitur:
\[
\text{(III.)}\quad\begin{aligned}
\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1}
&=\sigma_{d+1}+\sigma_{d+2}\alpha+\cdots+\sigma_d\alpha^{\lambda-1},\\
\text{ergo}\quad&=\alpha^{-d}(\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1})
\end{aligned}
\]
atque his:
\[
\text{(IV.)}\quad\left\{\begin{aligned}
(\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1})
(1+\alpha^{-\frac{d}{p}}+\alpha^{-2\frac{d}{p}}+\cdots+\alpha^{-(p-1)\frac{d}{p}})&=0,\\
(\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1})
(1+\alpha^{-\frac{d}{q}}+\alpha^{-2\frac{d}{q}}+\cdots+\alpha^{-(q-1)\frac{d}{q}})&=0,\\
\vdots\qquad\qquad\qquad\quad\vdots\qquad\qquad\qquad\quad&\phantom{=}\vdots.
\end{aligned}\right.
\]
Quae ipsae condiciones explentur, si expressio $\sigma(\alpha)$ pro quovis ipsius $\alpha$ valore exceptis iis, qui radices unitatis $d$\textsuperscript{tae} primitivae sunt, evanescit. Quod si fit, aequatio (III), quae pro valoribus ipsius $\alpha$ aequationi $\alpha^d=1$ sufficientibus re ipsa expletur, etiam pro reliquis ipsius $\alpha$ valoribus locum tenet. Deinde aequationes (IV), quae pro iis tantum ipsius $\alpha$ valoribus, qui radices primitivae $d$\textsuperscript{tae} sunt, re ipsa explentur, etiam pro reliquis ipsius $\alpha$ valoribus valent. Iam ponamus:
\[
\text{(V.)}\qquad s_1=r_1^{a_1+a_2\alpha+\cdots+a_{\lambda-1}\alpha^{\lambda-2}}=r_1^{a_1}r_2^{a_2}\ldots r_{\lambda-1}^{a_{\lambda-1}},
\]
ubi
\[
\begin{gathered}
a_1+a_2\alpha+\cdots+a_{\lambda-1}\alpha^{\lambda-2}\\
=(1+\alpha^d+\cdots+\alpha^{(\delta-1)d})
(1+\alpha+\alpha^2+\cdots+\alpha^{\frac{d}{p}-1})
(1+\alpha+\alpha^2+\cdots+\alpha^{\frac{d}{q}-1})\ldots\;.
\end{gathered}
\]
Ex qua aequatione numeri $a_1,a_2,\ldots$ ita sunt determinandi, ut explicato producto dextrae partis eoque solius aequationis $\alpha^\lambda=1$ ope reducto singularum ipsius $\alpha$ potestatum coefficientes quantitatibus $a_1,a_2\ldots$ aequales ponantur, sive hoc modo, ut positis in aequatione (V) singulis ipsius $\alpha$ valoribus ex his $(\lambda-1)$ aequationibus illae $(\lambda-1)$ quantitates „$a$“ determinentur. --- Unitates „$s$“ sic definitas illis aequationibus (I), (II), (III), (IV) satisfacere
\Folio{165}%
iam probaturi sumus. --- Ex illa enim aequatione (V) sequitur modo in \S~10\Sic{k165a} tradito, ut sit:
\[
\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1}=a(\alpha^{-1})(\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1})
\]
pro quavis radice $\alpha$. Cum vero expressio:
\[
a(\alpha^{-1})=\frac{1-\alpha^{-\lambda}}{1-\alpha^{-d}}.\frac{1-\alpha^{-\frac{d}{p}}}{1-\alpha^{-1}}.\frac{1-\alpha^{-\frac{d}{q}}}{1-\alpha^{-1}}\ldots
\]
pro omnibus ipsius $\alpha$ valoribus exceptis radicibus $d$\textsuperscript{tis} primitivis evanescat, etiam expressionem $\sigma(\alpha)$ hanc ipsam habere proprietatem ideoque unitates „$s$“ illis condicionibus sufficere patet.

Quaecunque unitates illis aequationibus (I), (II), (III), (IV) satisfaciunt classem efficiunt unitatum eam, quam ad divisorem „$d$“ pertinere dicimus. Iam primum unitates eiusdem classis inter se comparabimus, et quidem omnes potestatibus vel integris vel fractis unius systematis unitatum coniunctarum exprimi posse probabimus. Etenim sint unitates aliquae ad divisorem $d$ pertinentes hae: $f_1,f_2,\ldots f_d$; designentur deinde valores absoluti logarithmorum harum quantitatum signis: $\varphi_1,\varphi_2,\ldots\varphi_d$; hoc aequationum systema semper solvi potest:
\[
\text{(VI.)}\qquad\left\{\begin{aligned}
\varphi_1&=n_1\sigma_1+n_2\sigma_2+\cdots+n_k\sigma_k,\\
\varphi_2&=n_1\sigma_2+n_2\sigma_3+\cdots+n_k\sigma_{k+1},\\
\vdots&\qquad\qquad\vdots\qquad\quad\vdots\\
\varphi_d&=n_1\sigma_d+n_2\sigma_1+\cdots+n_k\sigma_{k-1},
\end{aligned}\right.
\]
ubi indeterminatae sunt quantitates $n_1,n_2,\ldots n_k$ atque numerus harum quantitatum, litera $k$ designatus, numerus ille est, quem \emph{Gauss} signo $\varphi(d)$ denotat, i.~e. numerus numerorum ad ipsum „$d$“ primorum eoque minorum. Designante $w$ radicem aequationis $w^d=1$ pro qualibet hac radice $w$, ratione in \S~9 exhibita prodit aequatio:
\[
\text{(VII.)}\quad\begin{aligned}{}
&\varphi_1+\varphi_2w+\cdots+\varphi_dw^{d-1}\\
&\qquad=(n_1+n_2w^{-1}+\cdots+n_kw^{k-1})\Sic{k165b}(\sigma_1+\sigma_2w+\cdots+\sigma_dw^{d-1}).
\end{aligned}
\]
Quam aequationem pro omnibus radicibus $w$ non primitivis re ipsa expleri ex eo elucet, quod his casibus et $\varphi(w)$ et $\sigma(w)$ evanescunt, cum et unitates $f$ et unitates $s$ in classe ad divisorem $d$ pertinente insint\footnote{v. quae supra indicata sit unitatum ad classem pertinentium proprietas.}. --- Singuli ipsius $w$ valores primitivi totidem aequationes praebent formae (VII), quarum igitur numerus $k$ numero indeterminatarum aequalis est. Ut igitur indeterminatas ex iis determinari posse ostendamus, tantummodo determinantem systematis
\Folio{166}%
illius non evanescere probandum est. Determinans autem cum sit:
\[
\sigma(w).\sigma(w^h).\sigma(w^{h'})\ldots,
\]
designantibus $h,h',\ldots$ systema numerorum inter se incongruorum ad ipsum $d$ primorum, aliquis factor $\sigma(w^h)$ evanescere deberet, ideoque foret:
\[
\sigma_1+\sigma_2w+\sigma_3w^2+\cdots+\sigma_dw^{d-1}=0
\]
pro aliqua radice primitiva $w$, sive ratione habita aequationum (I) nec non aequationis huius: $\alpha^\delta=w$ esse deberet:
\[
\sigma_1+\sigma_2\alpha^\delta+\sigma_3\alpha^{2\delta}+\cdots+\sigma_\lambda\alpha^{\delta(\lambda-1)}=0
\]
pro aliqua radice primitiva $\alpha$. --- Iam cum sit secundum aequationem (V):
\[
\sigma_1+\sigma_2\alpha^\delta+\cdots+\sigma_\lambda\alpha^{\delta(\lambda-1)}
=(\varrho_1+\varrho_2\alpha^\delta+\cdots+\varrho_\lambda\alpha^{\delta(\lambda-1)})(a_1+a_2\alpha^\delta+\cdots),
\]
esse deberet:
\[
\varrho(\alpha^\delta)(a_1+a_2\alpha^\delta+\cdots)=0,
\]
sive substituto ipsius $a(\alpha^\delta)$ valore et posito $\alpha^\delta=w$:
\[
\varrho(\alpha^\delta).\delta.\frac{1-w^{\frac{d}{p}}}{1-w}.\frac{1-w^{\frac{d}{q}}}{1-w}\ldots=0,
\]
id quod fieri nequit, cum nullum factorem $(1-w^{\frac{d}{p}}),\ldots$, designante $w$ radicem \emph{primitivam} $d$\textsuperscript{tam}, evanescere pateat, neque factorem $\varrho(\alpha^\delta)$ nihilo aequivalere posse supra in \S~9 demonstratum sit.

Iam cum probaverimus, quamvis unitatem ad ipsum „$d$“ pertinentem potestatibus ipsorum $s$ repraesentari posse\footnote{Nempe si in aequationibus (VI) a logarithmis ad numeros transeas.}, exponentes harum potestatum non irrationales esse ex eo elucet, quod, cum unitates $s$ potestatibus integris unitatum $r$ expressae sint, etiam unitates quaedam potestatibus ipsorum „$r$“ irrationalibus repraesentari possent, id quod fieri non posse in \S~13 demonstravimus. Quare forma generalis unitatum ad divisorem „$d$“ pertinentium erit:
\[
s_1^{\frac{m_1}{n}}.s_2^{\frac{m_2}{n}}\ldots s_k^{\frac{m_k}{n}}
\]
sive:
\[
s_1^{\frac{1}{n}(m_1+m_2w+\cdots+m_kw^{k-1})}
\]
designantibus $n,m_1,m_2,\ldots$ numeros integros reales.

In quibus unitatibus exponentes symbolicos tanquam veros numeros complexos tractare possumus, quia omnes eorum reductiones aequationibus nituntur:
\Folio{167}%
\[
\left\{\begin{aligned}
1+w^{\frac{d}{p}}+w^{2\frac{d}{p}}+\cdots+w^{(p-1)\frac{d}{p}}&=0,\\
1+w^{\frac{d}{q}}+w^{2\frac{d}{q}}+\cdots+w^{(q-1)\frac{d}{q}}&=0,\\
\vdots\qquad\qquad\vdots\qquad\qquad&\phantom{=}\vdots
\end{aligned}\right.
\]
et
\[
1+w+w^2+\cdots+w^{d-1}=0,
\]
cumque re vera sit:
\[
s^{1+w^{\frac{d}{p}}+\cdots+w^{(p-1)\frac{d}{p}}}=s_1.s_{\frac{d}{p}+1}\ldots s_{(p-1)\frac{d}{p}+1}=1=s_1^0\quad\text{etc.}
\]
nec non:
\[
s_1^{1+w+\cdots+w^{d-1}}=s_1.s_2\ldots s_d=1=s_1^0.
\]

\Unit{la19}

\begin{center}\textbf{\S~19.}\end{center}

Respectu habito eorum, quae in \S~7 cum explicata tum indicata sint, atque posito „$\lambda$“ numerum esse eiusmodi, ut quivis numerus primus formae $k\lambda+r$ in $n$ factores complexos, compositos e radicibus unitatis $\lambda$\textsuperscript{tis}, discerpi possit, si statuamus $g,g',g'',\ldots$ resp. numerorum $p^a,q^b,t^c,\ldots$ radices primitivas,
\[
\lambda=p^a.q^b.t^c\ldots,\quad r\equiv\frac{\lambda}{p^a}.g^h+\frac{\lambda}{q^b}.{g'}^{h'}+\frac{\lambda}{t^c}{g''}^{h''}+\cdots\;(\mathrm{mod.}\,\lambda),
\]
\postdisplaypenalty=10000\relax
\[
n=h.h'.h''\ldots\mbox{\footnotemark},
\]
\postdisplaypenalty=0\relax \footnotetext{Numeri $h,h',\ldots$ resp. multipla numerorum $p^{a-1},q^{b-1},\ldots$ esse debent.}
omnino eadem qua in \S~15 usi sumus ratione probatur, exstare in quavis classe unitatem $u$, cuius potestatibus integris complexis omnes unitates ad eandem classem pertinentes repraesentari possint. Cumque quivis numerus complexus integer ex unitatis radicibus $d$\textsuperscript{tis} compositus ad expressionem $\varphi(d)$ terminorum integram redigi possit\footnote{v. \S~7.}, $\varphi(d)$ unitates coniunctas exstare patet, quarum potestatibus integris omnes unitates ad divisorem $d$ pertinentes exprimi possint.

Iam eadem qua in \S~16 usi sumus ratione probari potest, designante „$u$“ unitatem fundamentalem classis ad ipsum $d$ pertinentis, omnes reliquas eiusdem classis unitates fundamentales easque solas forma contineri: $u^{m(w)}$, si $m(w)$ numerus est talis, ut $\operatorname{Nm}m(w)=1$. Etiamque unitates non coniunctae statui possunt fundamentales multitudinis $\varphi(d)$, et quidem numerus unitatum diversarum, quae statui possunt, fundamentalium coniunctarum erit
\Folio{168}%
infinitus, dummodo $\varphi(d)>2$, ergo $d\geqq8$\Slp{k168a}, numerus vero unitatum fundamentalium non coniunctarum erit infinitus, quando $\varphi(d)\geqq2$, ergo $d>2$.

Denique omissa illa suppositione, qua statuitur, omnem numerum primum formae $k\lambda+r$ in $n$ factores complexos discerpi posse, ratione illa in \S~17 exhibita demonstrari potest: dato quocunque systemate unitatum coniunctarum ad classem aliquam pertinentium\footnote{Ea tantum condicione, ut expressio illa $\sigma(w)$ pro nullo valore ipsius $w$ primitivo evanescat. v. \S~18.}, semper existere aliud systema, quo alteri adiuncto cunctae eiusdem classis unitates repraesentari possint. Et quidem secundum supra adnotata utrarumque unitatum tantummodo $\varphi(d)$\textsuperscript{nis} opus erit.

Iam etiam probemus numerum unitatum fundamentalium ipso $\varphi(d)$ minorem non sufficere ad repraesentandas omnes unitates eiusdem classis. Quem ad finem sint unitates quaedam fundamentales: $f,f',f'',\ldots$, itaque illas quoque unitates „$s$“ potestatibus harum $f$ integris repraesentari posse oportet. Quare sit posito $\log f=\varphi$, $\log f'=\varphi'$, $\ldots$ et $k=\varphi(d)$:
\[
\left\{\begin{aligned}
\sigma_1&=a_1\varphi+b_1\varphi'+c_1\varphi''+\cdots,\\
\sigma_2&=a_2\varphi+b_2\varphi'+c_2\varphi''+\cdots,\\
\vdots&\qquad\quad\vdots\qquad\quad\vdots\\
\sigma_k&=a_k\varphi+b_k\varphi'+c_k\varphi''+\cdots.
\end{aligned}\right.
\]
Cum vero numerus ipsorum $f$ itaque ipsorum $\varphi$ sit $\leqq k-1$, his ipsis eliminatis certe una restabit aequatio formae huiusce:
\[
\text{(I.)}\qquad n_1\sigma_1+n_2\sigma_2+\cdots+n_k\sigma_k=0,
\]
in qua aequatione $n_1,n_2,\ldots$ numeri esse debent integri atque non omnes nihilo aequales. Id quod fieri non posse sequentibus probatur. Ex aequatione enim (I) sequitur: $s_1^{n_1}s_2^{n_2}\ldots s_k^{n_k}=1$, unde mutatis periodis iis, quae unitatibus „$s$“ continentur, oritur systema aequationum:
\[
\left\{\begin{aligned}
s_1^{n_1}s_2^{n_2}\ldots s_k^{n_k}&=1,\\
s_2^{n_1}s_3^{n_2}\ldots s_{k+1}^{n_k}&=1,\\
\vdots\qquad\quad\vdots&\phantom{=}\vdots,
\end{aligned}\right.
\]
ex quo ope formulae (IV) \S~9 deducimus aequationem:
\[
(n_1+n_2w^{-1}+\cdots+n_kw^{-k+1})(\sigma_1+\sigma_2w+\cdots+\sigma_dw^{d-1})=0
\]
pro qualibet $d$\textsuperscript{ta} radice unitatis $w$. Cum autem factorem alterum pro nulla
\Folio{169}%
radice $w$ primitiva evanescere supra (\S~18) demonstratum sit, factor prior pro his omnibus $k$ valoribus ipsius $w$ evanescere deberet; id quod (nisi $n_1=n_2=\cdots=0$) fieri non posse ex \S~7 colligitur.

\Unit{la20}

\begin{center}\textbf{\S~20.}\end{center}

Iam quid ex hac singularum classium disquisitione pro universis unitatibus colligi possit, inquiramus. Quodsi supponimus numerum $\lambda$ illa virtute, initio \S~19 memorata, gaudere, ea ipsa proprietate divisores quoque ipsius $\lambda$ praeditos esse patet. Hoc igitur casu pro quolibet divisore „$d$“ exstant quaedam unitates fundamentales coniunctae, quarum $\varphi(d)$ ad repraesentandas omnes huius classis unitates sufficiunt; quae designentur notis $u_{d,1},u_{d,2},\ldots$, earumque logarithmi sint $v_{d,1},v_{d,2},\ldots\;$.

Sit „$r$“ unitas aliqua, atque formetur ex ea unitas classis ad divisorem „$d$“ pertinentis illa ipsa ratione, qua initio \S~18 usi sumus. Sitque haec unitas „$s$“, ita ut habeamus servata designatione illic adhibita:
\[
r_1^{a_1}r_2^{a_2}\ldots r_{\lambda-1}^{a_{\lambda-1}}=r_1^{a(\alpha)}=s_1.
\]
Sed esse debet
\[
s_1=u_{d,1}^{n_1}.u_{d,2}^{n_2}\ldots u_{d,k}^{n_k}
\]
designantibus $n_1,n_2\ldots$ numeros quosdam integros. Itaque habemus aequationem:
\[
\text{(I.)}\quad\begin{aligned}{}
&\sigma_1+\sigma_2w+\cdots+\sigma_dw^{d-1}\\
&\qquad=(n_1+n_2w^{-1}+\cdots+n_kw^{-(k-1)})(v_{d,1}+v_{d,2}w+\cdots+v_{d,d}w^{d-1})
\end{aligned}
\]
ratione saepe usitata pro qualibet radice $w$ aequationis $w^d=1$. Deinde est:
\[
\text{(II.)}\quad \sigma_1+\sigma_2\alpha\cdots+\sigma_\lambda\alpha^{\lambda-1}
=a(\alpha^{-1})(\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1})
\]
pro quaque radice unitatis $\lambda$\textsuperscript{ta}. Substituta igitur pro $\alpha$ radice $w$ obtinemus:
\[
a(w^{-1})(\varrho_1+\varrho_2w+\cdots+\varrho_\lambda w^{\lambda-1})=\sigma_1+\sigma_2w+\cdots+\sigma_\lambda w^{\lambda-1},
\]
atque per aequationem (I) aliquanto mutatam:
\[
\text{(III.)}\quad\left\{\begin{aligned}{}
&{}\kern3em\relax a(w^{-1})(\varrho_1+\varrho_2w+\cdots+\varrho_\lambda w^{\lambda-1})\\
&=(n_1+n_2w^{-1}+\cdots+n_kw^{-(k-1)})(v_{d,1}+v_{d,2}w+\cdots+v_{d,\lambda}w^{\lambda-1}).
\end{aligned}\right.
\]
Quotiescunque igitur $n(w^{-1})$, numero $a(w^{-1})$ divisus, residuum habet $c(w^{-1})$, ita ut
\[
n(w^{-1})=m(w^{-1})a(w^{-1})+c(w^{-1})
\]
sit (designante $w$ radicem primitivam), habemus aequationem:
\[
\begin{aligned}
a(w^{-1})(\varrho_1+\varrho_2w+\cdots)&=a(w^{-1})m(w^{-1})(v_{d,1}+v_{d,2}w+\cdots)\\
&\quad+c(w^{-1})(v_{d,1}+v_{d,2}w+\cdots),
\end{aligned}
\]
\Folio{170}%
atque si ponimus unitatem:
\[
r_1.u_{d,1}^{-m_1}.u_{d,2}^{-m_2}\ldots u_{d,k}^{-m_k}=t_1
\]
et $\log.t_1=\tau_1$, erit:
\[
a(\alpha^{-1})(\tau_1+\tau_2\alpha+\cdots+\tau_\lambda\alpha^{\lambda-1})=c(\alpha^{-1})(v_{d,1}+v_{d,2}\alpha+\cdots+v_{d,\lambda}\alpha^{\lambda-1})
\]
pro quoque ipsius $\alpha$ valore, qui radicem $d$\textsuperscript{tam} primitivam praebet. Pro omnibus reliquis ipsius $\alpha$ valoribus erit:
\[
\tau_1+\tau_2\alpha+\cdots+\tau_\lambda\alpha^{\lambda-1}=\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1},
\]
cum pro his ipsius $\alpha$ valoribus sit $v_{d,1}+v_{d,2}\alpha+\cdots=0$.

Unde elucet, quamvis unitatem „$r$“ ope unitatum „$u$“ ad unitatem „$t$“ reduci posse talem, ut si unitas classis ad „$d$“ pertinentis ratione supra indicata ex ea formetur atque potestate ipsius „$u$“ complexa repraesentetur, exponens certo quodam residuorum systemate modulo $a(w)$ contineatur\footnote{Sic supra pro unitate „$r$“, ad quam exponens $k(w)$\Sic{k170a} pertinebat, ad unitatem „$t$“ reducta est, ad quam exponens $c(w)$, qui est residuum ipsius $n(w)$ modulo $a(w)$, pertinet.}. Hinc tanquam corollarium sequitur, ut si tales tantum unitates existant, quarum exponentes illi cuncti residua nihilo aequalia habeant, quascunque unitates integris ipsorum „$u$“ potestatibus exprimere liceat, itaque numerus unitatum fundamentalium sit:
\[
\varphi(\lambda)+\cdots+\varphi(d)+\cdots=\lambda-1
\]
secundum notum illud theorema.

Statutis certis quibusdam residuorum systematis modulis $a(w),a'(w'),\ldots$ pro singulis ipsius $\lambda$ divisoribus, sit unitas „$r$“ eiusmodi, ut exponentes, ad quos pertinent unitates classium ex illa „$r$“ formatae, pro singulis $a(w)$ residuis quibusdam ex istis systematis aequales sint; tum brevitatis causa seriem quandam residuorum ad unitatem „$r$“ pertinere dicemus. Iam primum ex illis supra dictis concludimus, cunctas unitates unitatibus „$u$“ et unitatibus „$r$“ repraesentari posse.

Deinde supponamus divisores ipsius $\lambda$ certo aliquo ordine dispositos:
\[
d_1,\quad d_2,\quad\ldots\quad d_i;
\]
sint porro unitates „$r$“ tales, ut residua, quae ad eas respectu divisoris $d_1$ pertineant, non evanescant; sint unitates „$s$“ tales, ut residuis respectu $d_1$ evanescentibus residua, quae ad eas respectu divisoris $d_2$ pertineant, non evanescant etc. Inter has unitates $r,s,t,\ldots$ omnes illas, quae supra ipso „$r$“ denotatae sunt, inveniri apertum est. Deinde adnotamus, pro divisore
\Folio{171}%
ultimo tales unitates existere non posse. Tum enim residua respectu omnium divisorum, excepto ipso $d_i$, evanescere deberent ideoque, posito illam unitatem $z$ eiusque logarithmum $\zeta$ esse, aequatio
\[
\zeta_1+\zeta_2\alpha+\cdots+\zeta_\lambda\alpha^{\lambda-1}=0
\]
pro omnibus ipsius $\alpha$ valoribus exceptis radicibus $d_i$\textsuperscript{tis} primitivis locum habere deberet. Itaque unitas $z$ in ipsa classe ad divisorem $d_i$ pertinente inest (v. \S~18) atque in aequatione:
\[
\begin{aligned}{}
&a(w^{-1})(\zeta_1+\zeta_2w+\cdots+\zeta_\lambda w^{\lambda-1})\\
&\qquad=(n_1+n_2w^{-1}+\cdots)(v_{d_i,1}+v_{d_i,2}w+\cdots),
\end{aligned}
\]
ubi $w$ est radix $d_i$\textsuperscript{ta} primitiva, numerus $n(w)$ ipso $a(w)$ dividi posse deberet, proptereaque residuum respectu divisoris $d_i$ quoque evanesceret.

Iam unitates „$r$“ inter se reducendae sunt. Primum, si quae existant, ad quas idem residuum respectu ipsius $d_1$ pertineat, e.~g. $r$ et $r'$, pro his accipi possunt unitates $r$ et $\dfrac{r}{r'}$, quarum alteram ad genus unitatum „$s$“ (vel inter ipsas $t,\ldots$) referendam esse patet, quippe quae eius residuum respectu $d_1$ evanescat. Unde concludimus, quaecunque unitates $r$ eodem residuo respectu $d_1$ gaudeant, ex eis unam tantum eligendam esse, cum ceterae ope huius et unitatum $s,t,\ldots$ repraesentari possint. --- Deinde sit $n(w)$ residuum alicuius „$r$“ respectu $d_1$ (ubi $w$ radix primitiva $d_1$\textsuperscript{ta}), sitque $\varphi(w)$ factor communis maximus numerorum $n(w)$ et illius $a(w)$, ita ut sit
\[
n(w)=\varphi(w).m(w),
\]
numerum invenire licet $\psi(w)$ talem, ut sit
\postdisplaypenalty=10000\relax
\[
m(w)\psi(w)\equiv1\;(\mathrm{mod.}\,a(w))\mbox{\footnotemark},
\]
\postdisplaypenalty=0\relax \footnotetext{Cf. \S~4 et \S~7.}
ergo
\[
n(w)\psi(w)\equiv\varphi(w)\;(\mathrm{mod.}\,a(w)).
\]
Itaque cum unitas $r_1^{\psi(\alpha)}$ quoque integra sit, unitas existit, cuius residuum respectu $d_1$ ipse numerus $\varphi(w)$ est. Quae si litera $r'$ designatur, erit ${r'}^{m(\alpha)}$ unitas, cuius residuum respectu $d_1$ numerus $n(w)$, quae igitur secundum supra dicta pro illa unitate $r$ accipi potest. Hinc sequitur, ut loco omnium earum unitatum, quarum residua eundem factorem communem maximum $\varphi(w)$ cum numero $a(w)$ habeant, unam tantum, cuius residuum ipse hic numerus $\varphi(w)$ sit, accipere liceat.

\Folio{172}%
Sint unitatum $r$ et $r'$ residua respectu $d_1$ numeri $\varphi(w)$ et $\psi(w)$, qui uterque numerum illum $a(w)$ metiens supponi potest. Tum erit factor communis maximus numerorum
\[
m(w)\varphi(w)+n(w)\psi(w),\quad a(w)
\]
ipse factor communis numerorum $\varphi(w)$ et $\psi(w)$. Positis enim $m(w)$, $n(w)$ numeros esse tales, ut sit
\[
m(w)\varphi(w)+n(w)\psi(w)\equiv\chi(w)\;(\mathrm{mod.}\,a(w)),
\]
ubi $\chi(w)$ factor est communis maximus ipsorum $\varphi(w)$ et $\psi(w)$, illa sententia elucet. Cumque etiam $r^{m(w)}.{r'}^{n(w)}$ unitas sit integra eaque talis, ut residuum respectu $d_1$ sit $\chi(w)$, hanc ipsam unitatem, ex qua ope unitatum $s,t,\ldots$ unitates illae $(r,r')$ derivari possunt, loco duarum unitatum $r,r'$ accipere licet. Quaecunque igitur unitates variorum respectu $d_1$ residuorum existunt, semper una talis pro iis accipi potest, cuius residuum respectu $d_1$ factor omnium residuorum communis maximus sit. Et, si respicimus supra dicta, pro hac ipsa talis statui potest unitas, ut residuum respectu $d_1$ sit factor ipsius $a(w)$.

Quae cum de unitatibus $r$ exposuerimus, ad unitates $s,t,\ldots$ adhibere liceat, concludimus, praeter unitates „$u$“ ad repraesentandas omnes unitates his tantum opus esse: unitate quadam „$r$“ (cum eius coniunctis), cuius residuum respectu $d_1$ est factor ipsius $a(w)$; unitate quadam „$s$“, cuius residuum respectu $d_2$ est factor ipsius $b(w')$ etc. Itaque hanc obtinemus seriem unitatum fundamentalium:
\[
\begin{array}{cccccc}
u_{d_1},&u_{d_2},&u_{d_3},&\ldots&u_{d_{i-1}},&u_{d_i},\\
r,&s,&t,&\ldots&z.&
\end{array}
\]

Iam si residuum, quod ad unitatem $r$ respectu $d_1$ pertinet, $\varphi(w)$ ponitur, ita ut sit $a(w)=\varphi(w).\psi(w)$, habemus aequationem:
\[
a(w^{-1})(\varrho_1+\varrho_2w+\cdots)=\varphi(w^{-1})(v_{d_1,1}+v_{d_1,2}w+\cdots)
\]
vel
\[
\psi(w^{-1})(\varrho_1+\varrho_2w+\cdots)=v_{d_1,1}+v_{d_1,2}w+\cdots,
\]
pro qualibet radice $d_1$\textsuperscript{ta} primitiva $w$. Unde patet unitatem $r^{\psi(\alpha)}.u_{d_1,1}^{-1}$ esse talem, ut eius residuum respectu $d_1$ sit nihilo aequale, eamque igitur unitatibus $u_{d_2},u_{d_3},\ldots$ et $s,t,\ldots$ repraesentari posse. Ergo ipsae unitates coniunctae $u_{d_1}$ unitatibus „$r$“ et reliquis utriusque seriei unitatibus
\Folio{173}%
exprimuntur. Inter has vero unitates „$r$“ eae, quarum index numero $\varphi(d_1)$ maior est, ad priores reducuntur. Sit enim (posito $\varphi(d_1)=k$)
\[
x^k+c_{k-1}x^{k-1}+\cdots+c_1x+c=0
\]
illa aequatio, quarum radices sunt radices unitatis $d_1$\textsuperscript{tae} primitivae, in qua coefficientem ipsius $x^k$ unitatem esse e forma illius aequationis in \S~7 exhibita manifestum est, et fingamus unitatem integram:
\[
r_1^c.r_2^{c_1}\ldots r_{k-1}^{c_{k-2}}.r_k^{c_{k-1}}.r_{k+1}=x_1,
\]
ideoque posito $\log x_i=\xi_i$:
\[
(c+c_1\alpha+\cdots+c_{k-1}\alpha^{k-1}+\alpha^k)(\varrho_1+\varrho_2\alpha+\cdots)=\xi_1+\xi_2\alpha+\cdots.
\]
Cum vero $c(\alpha)$, eaque de re $\xi(\alpha)$, pro illo ipsius $\alpha$ valore $\alpha=w$ evanescat, unitas $x_1$ unitatibus $u_{d_2}\ldots$ atque unitatibus $s,t,\ldots$ repraesentari potest. Ergo $r_{k+1}$ unitatibus $r_1,r_2,\ldots r_k$ et unitatibus utriusque illius seriei reliquis exprimi potest; pariterque $r_{k+2}$ unitatibus $r_2,r_3,\ldots r_{k+1}$ ideoque unitatibus $r_1,r_2,\ldots r_k$ et reliquis etc. etc. Itaque pro illis unitatibus „$u_{d_1}$“ et „$r$“ tantum accipiendae sunt unitates:
\[
r_1,\quad r_2,\quad\ldots\quad r_{\varphi(d_1)}.
\]
Simili modo pro unitatibus $u_{d_2}$ et $s$ tantum accipiendae sunt unitates
\[
s_1,\quad s_2,\quad\ldots\quad s_{\varphi(d_2)},
\]
quia sicuti supra et unitates ceterae cum $s_1$ coniunctae et unitates „$u_{d_2}$“ per unitates $s_1,s_2,\ldots s_{\varphi(d_2)}$ adiunctis illis $u_{d_3},\ldots t,\ldots z$, exprimi possunt. Denique pro unitatibus $u_{d_{i-1}}$ et $z$ accipiendae sunt unitates
\[
z_1,\quad z_2,\quad\ldots\quad z_{\varphi(d_{i-1})},
\]
quia his ipsis ope unitatum $u_{d_i}$ illae repraesentari possunt. Habemus igitur tanquam unitates fundamentales, ad repraesentandas omnes unitates sufficientes, has:
\[
\begin{array}{cccc}
r_1,&r_2,&\ldots&r_{\varphi(d_1)},\\
s_1,&s_2,&\ldots&s_{\varphi(d_2)},\\
\vdots&\vdots&&\vdots\\
z_1,&z_2,&\ldots&z_{\varphi(d_{i-1})},\\
u_{d_i,1},&u_{d_i,2},&\ldots&u_{d_i,\varphi(d_i)},
\end{array}
\]
\Folio{174}%
quia ceteras cum ipsis $u_{d_i}$ coniunctas unitates „$u$“ illis exprimi posse iam supra adnotavimus. Numerus igitur unitatum fundamentalium erit:
\[
\varphi(d_1)+\varphi(d_2)+\cdots+\varphi(d_i)=\lambda-1,
\]
eumque numerum ipso $\lambda-1$ minorem esse non posse in \S~12 demonstravimus.

Numerus igitur unitatum fundamentalium hic idem est, qui erat casu quo $\lambda$ numerus primus, sed cum casu generali, tanquam unitates fundamentales semper unitates accipi posse \emph{coniunctas}, non probaverimus, num re vera unitates fundamentales \emph{coniunctae} pro quovis $\lambda$ existant, in dubio remanet. Haec autem quaestio quanti sit momenti ex eo elucet, quod problema illud Diophanteum (v. \S~11) inveniendorum numerorum $x,x_1,\ldots x_{\lambda-1}$ aequationi
\[
\operatorname{Nm}(x\varepsilon+x_1\varepsilon_1+\cdots+x_{\lambda-1}\varepsilon_{\lambda-1})=\pm1
\]
satisfacientium systematis unitatum fundamentalium \emph{coniunctarum} perfecte solvitur. Nam si omnes unitates forma $u_1^{n(\alpha)}$ sive
\[
(\xi\varepsilon+\xi_1\varepsilon_1+\cdots+\xi_{\lambda-1}\varepsilon_{\lambda-1})^{n(\alpha)}
\]
continentur, cuncta ipsorum $x$ systemata \emph{functionibus rationalibus integris} illius unius systematis $(\xi)$ repraesentari possunt. Sin vero duorum systematum unitatum coniunctarum opus est, omnia systemata ipsorum $x$ nonnisi duobus systematis $(\xi)$, $(\xi')$ modo rationali exprimi possunt. Quoniam autem in \S~17 demonstratum est, acceptis quibuslibet unitatibus coniunctis $r_1,r_2,\ldots r_{\lambda-1}$ semper inveniri posse alterum systema $s_1,s_2,\ldots s_{\lambda-1}$ tale, ut omnes unitates integris istarum unitatum $r$ et $s$ potestatibus exprimi liceat, sequitur, ut accepto quolibet systemate $x^0,x_1^0,\ldots x_{\lambda-1}^0$ alterum systema $x',x'_1,\ldots x'_{\lambda-1}$ inveniri possit tale, ut omnia systemata ipsorum $x$ tanquam functiones rationales integrae illarum $2\lambda$ quantitatum $x^0,x'$ repraesentari possint. Sed cum e disquisitionibus illis generalibus Cli. \emph{Lejeune-Dirichlet}, quas supra pagina huius dissertationis secunda\footnote{Paginae, quascunque allegavi, ab initio huius dissertationis numerandae sunt.} commemoravimus, tantummodo concludi possit, $\lambda-1$ quantitatum $x$ systemata sive $\lambda(\lambda-1)$ quantitates $x$ ad repraesentanda cuncta ipsorum $x$ systemata sufficere, casu quem in hac dissertatione tractavimus speciali problema Diophanteum, quaestione unitatum complexarum exhibitum, peculiarem ac simpliciorem solutionem admittere bene animadvertendum est.

\begin{center}\rule{.43\linewidth}{.4pt}\end{center}

\clearpage\endgroup
\begingroup\EnterLanguage{e}{o}{english}
\bookmark[dest=KR-e-title,level=0]{English AI translation}
\Unit{title} \begin{center} \vspace*{.8cm} {\large OUTLINES OF AN ARITHMETIC THEORY}\par {\large OF ALGEBRAIC QUANTITIES.} \end{center}\par\bigskip\begin{center}\large OUTLINES\\[.4em] OF AN ARITHMETIC THEORY\\ OF ALGEBRAIC QUANTITIES.\par
\medskip\rule{3em}{.3pt}\par\medskip FESTSCHRIFT\\[.22em] {\normalsize FOR}\\[.22em] MR. ERNST EDUARD KUMMER\\ {\normalsize ON THE FIFTIETH ANNIVERSARY OF HIS DOCTORATE,}\\ {\small SEPTEMBER 10, 1881,}\par\medskip {\small BY}\par\medskip \textbf{L. KRONECKER.}\par\bigskip {\footnotesize A NEW EDITION OF THE INAUGURAL DISSERTATION PUBLISHED ON SEPT. 10, 1845, IS APPENDED:\\ DE UNITATIBUS COMPLEXIS.}\par\bigskip BERLIN.\\ {\small PRINTED AND PUBLISHED BY G. REIMER.}\\ 1882. \end{center}

\Unit{ded} \begin{center} {\Large\bfseries TO MR. ERNST EDUARD KUMMER}\par
\vspace{0.5em} {for September~10, 1881.} \end{center}

Dear Friend! Your pupil for forty-seven years and your friend for nearly as long, I believe I may publish this Festschrift for the anniversary of your doctorate. Its purpose, rather than its contents, probably also justifies my appending a new, complete edition of my doctoral dissertation, which I dedicated to you on September~10, 1845, but which was not printed to the end at the time. The pages of both works tell of what I owe you. But only imperfectly. In truth I owe you my mathematical existence; in the science to which you drew me early, as in the friendship you offered me early, I owe you a substantial part of the happiness of my life.

\begin{flushright} \textsc{Leopold Kronecker.} \end{flushright}

\clearpage
\Unit{contents}
\par\Needspace{6\baselineskip}\begin{center} {\Large\bfseries Table of Contents.} \end{center}

\noindent\Go{\Here-start}{\textbf{Outlines of an Arithmetical Theory of Algebraic Quantities.}}\hfill\Go{\Here-start}{\textbf{1--122}}\par\smallskip
\par\Needspace{6\baselineskip}\begin{center}\textbf{Part I.}\end{center} \TocLine{de1}{\S\ 1.}{Domains of rationality.}{3} \TocLine{de2}{\S\ 2.}{Algebraic quantities; their classification into genera.}{5} \TocLine{de3}{\S\ 3.}{Natural domains of rationality and genus domains.}{7} \TocLine{de4}{\S\ 4.}{The decomposition of polynomials in variables into irreducible factors.}{10} \TocLine{de5}{\S\ 5.}{Integral algebraic quantities; their classification into species.}{13} \TocLine{de6}{\S\ 6.}{Linear representation of the quantities of the principal species by a finite number of elements.}{16} \TocLine{de7}{\S\ 7.}{Special cases in which the linear representation of the quantities of the species requires only as many elements as the order.}{19} \TocLine{de8}{\S\ 8.}{The discriminants of genera and species.}{20} \TocLine{de9}{\S\ 9.}{The relations between discriminants of different genera, one of which is contained in the other.}{25} \TocLine{de10}{\S\ 10.}{Systems of equations; their discriminants and their various resolvents.}{27} \TocLine{de11}{\S\ 11.}{The special systems of equations defining conjugate algebraic quantities. \emph{Galois}'s algebraic principle.}{32} \TocLine{de12}{\S\ 12.}{The genera of rational functions of several indeterminate quantities.}{34} \TocLine{de13}{\S\ 13.}{Establishing the arithmetical existence of algebraic quantities.}{42}

\par\Needspace{6\baselineskip}\begin{center} {\bfseries Part II.} \end{center}

\TocLine{de14}{\S\ 14.}{The greatest common divisors of integral algebraic quantities.}{45} \TocLine{de15}{\S\ 15.}{The algebraic divisors.}{48} \TocLine{de16}{\S\ 16.}{The algebraic divisors formed from linear forms.}{53} \TocLine{de17}{\S\ 17.}{The general algebraic divisors; their equivalence to the special ones formed from linear forms.}{55} \TocLine{de18}{\S\ 18.}{The decomposition of the algebraic divisors into irreducible factors.}{60} \TocLine{de19}{\S\ 19.}{The algebraic integers and their divisors. \emph{Kummer}'s principle of equivalence.}{63} \TocLine{de20}{\S\ 20.}{Introduction of divisor systems of different levels.}{70} \TocLine{de21}{\S\ 21.}{The properties of divisor systems.}{77} \TocLine{de22}{\S\ 22.}{The integral algebraic forms of the various levels; their absolute equivalence; their resolution into irreducible factors.}{84} \TocLine{de23}{\S\ 23.}{The relative equivalence of integral algebraic forms.}{96} \TocLine{de24}{\S\ 24.}{The fundamental forms, in particular the linear forms of the realm of algebraic numbers.}{98} \TocLine{de25}{\S\ 25.}{The fundamental equations; the discriminant forms and their divisors of the various levels.}{108}\par\medskip
\noindent\Go{\Here-latin}{\textbf{De unitatibus complexis.}\quad (Dissertatio inauguralis arithmetica).}\hfill\Go{\Here-latin}{123--174}\par

\clearpage
\Unit{start}

\Folio{1}%
Working on algebra and number theory at the same time led me early on to pay particular attention to the arithmetic side of algebra. Thus my investigation of the complex numbers formed from the roots of \emph{Abel}ian equations led me to this problem in algebra and arithmetic: to set up all \emph{Abel}ian equations for an arbitrary domain of rationality. I communicated its solution to the Academy here in June 1853. Ever since, both in print and in my university lectures, I have laid particular stress on the arithmetic points of view in algebra, and I have often applied arithmetic methods to particular algebraic questions. But I could scarcely give an account of this work without being able to appeal to the general theory, and so for some time I have been thinking of publishing a detailed work on it. Obstacles of various kinds, above all the wish to fill the many gaps still left in the investigation, held me back. Now, however, the wish to present to my friend and teacher on his anniversary the results of sustained research, gathered and put in order, has prevailed, though I was as conscious at the outset of the difficulty of what I had undertaken as I was afterward, at its close, of the imperfection of the work.

Since the work has grown beyond the bounds of a memoir, I have divided it into two parts to make it easier to survey. In the first, the wider and narrower spheres in which algebraic quantities exist are fixed, and the manner of their existence is set out more precisely, including the case in which several of them at once are defined, or really only called for, by some
\Folio{2}%
number of algebraic equations. The second part develops the arithmetic properties of \emph{integral} algebraic quantities, that is, those that concern their divisibility. --- The first part starts from the infinite multitude of algebraic quantities in a sphere and gives concrete expression, by a common representation, to what is at first only a grouping in thought into genera and species. The second starts from an arbitrary finite number of integral algebraic quantities and provides an algebraic expression for the concept of a common divisor, which at first is called for only by analogy with integral rational quantities. Just as the more elementary task of representing all the integral algebraic quantities of a genus could be met only by taking linear functions of several algebraic quantities in place of polynomials in \emph{one}, that is, by associating other elements of the genus with the powers of a single algebraic quantity so as to turn fractional “ideal” quantities into actual ones\footnote{Mr. \emph{Dedekind} also used this way of representing the quantities in the special case of algebraic numbers, and published it in 1871, before I did (cf. the preliminary note to my memoir in Journ. f. Math. vol. 91, p. 301). The significance of fractional ideal numbers is already set out on p. 31 of \emph{Kummer}'s 1859 memoir “Ueber die allgemeinen Reciprocitätsgesetze.”}, so the higher problem of representing the common divisor of integral algebraic quantities required the association of “integral algebraic forms,” to move that divisor from the sphere of mere abstraction into the reality of algebraic structures. From the union of these two principles of representation I derive in the final section the fundamental equations, by means of which the whole theory of algebraic quantities can be reduced to that of rational functions of variables. And since the number of variables and the level of the forms both increase in this reduction, we see that the concept of their different levels, introduced along with the forms themselves, can take the place of the concept of algebraic irrationality.

I have pointed out in the work itself, at the places concerned, that many questions belonging to the subject are still unsettled and that many of the points treated need to be worked out more fully; the title already suggests as much. I have meant, or been able, to give here only the “outlines” of an essentially new way of treating algebraic quantities.

\Unit{de1}
\Folio{3}%

\begin{center} {\Large\bfseries Part One.}\par\vspace{1em} {\large\bfseries \S\ 1.}\par {\bfseries Domains of rationality.} \end{center}

As in my earlier papers, for example those printed in the Monthly Reports of the Berlin Academy for June 1853, February 1873, and March 1879, I use the quantities $\R', \R'', \R''',\ldots$ to fix a particular domain of rationality $(\R',\R'',\R''',\ldots)$. In the first of the papers just mentioned, the quantities characterizing the domain of rationality are denoted by $A, B, C,\ldots$. As explained more fully loc. cit., the fixing of such a domain, first introduced there, was indispensable to clarifying the theory of algebraic equations. The need to specify precisely what is to count as rational in a particular investigation comes out clearly in \emph{Galois} and even earlier in \emph{Abel}, especially in the introduction to his unfinished paper “sur la résolution algébrique des équations” (Oeuvres complètes, Tome II p. 185). Yet, as one then sees, \emph{Abel} does not go back in his discussion to the necessary foundation of rational functions with integer coefficients, but on the contrary leaves the coefficients to be specified more precisely later; in \emph{Galois}, the subsequent development makes it superfluous to specify precisely what is “rational.” In the last of the papers mentioned above, as I have always done in my university lectures as well, I used the expression “district of rationality” to mark the fact that in a certain respect its boundaries may be drawn arbitrarily. Yet I think the expression chosen here, “domain,” is preferable because the idea of space is less sharply marked in it, and because it consequently fits better with the other terms introduced in my works and university lectures, which, following \emph{Gauss}'s classical example, are all borrowed from the systematics of the descriptive natural sciences. Moreover, in ordinary usage, too, the concept of a “domain” does not altogether exclude the possibility of drawing its boundaries differently, even if in it --- by contrast with the expression “district” --- this possibility is less strongly marked.

\Folio{4}%
The domain of rationality $(\R',\R'',\R''',\ldots)$ contains, as the notation itself makes clear, all quantities that are rational functions of the quantities $\R',\R'',\R''',\ldots$ with integer coefficients. This stipulation that the coefficients are to be integers is added only here at the outset, to rule out any misunderstanding. In what follows, as in all my earlier papers, the expression “a rational function of the quantities $\R$” is always to be used, without further qualification, in its original and only precise sense, that of a rational function with integer coefficients. If at particular points in the investigation we are to leave aside the nature of the coefficients of rational functions of the quantities $\R$, it is better to describe them as functions that contain the elements $\R$ rationally or that are formed from them by rational operations.

The “domain of rationality $(\R',\R'',\R''',\ldots)$” is meant to gather all the rational functions of the elements $\R$ together in a single concept --- only to make the theory easier to express --- and we shall go on in the same way to group “quantities” into closed circles or categories according to definite common properties, which are to be explained in their own right. The expression “quantity” is to be taken here in the broadest sense it has in arithmetic and algebra; in general it is also to include such structures as “rational functions of indeterminates,” so-called “forms in arbitrarily many variables,” and so on, to which the notion of magnitude, of “being larger or smaller,” is altogether foreign. But the ordinary numerical quantities, the rational as well as the algebraic irrational numbers, also belong among the quantities to be treated. It must therefore be made explicit that although “being larger or smaller” has its full meaning here, magnitude will play no part in any of the groupings that follow, since they are to be made on more general grounds. In \S\ 3, for example, when the concept of genus is introduced, the quantity $\sqrt{2}$, which belongs to a genus of its own, lies a long way off \emph{“in concept”} from any rational number, however close it may lie to the square root of \emph{two}. Likewise, in the later distinction between integers and fractions, there is a separation in concept between
\Folio{5}%
numbers in the two categories that are neighbors in magnitude. For precisely this reason, and because we are accustomed to picturing numerical quantities as set next to one another, or grouped in space in some way, by their magnitude rather than by their algebraic properties, I think it fitting to avoid terms of a decidedly spatial stamp and to use only such general expressions as can scarcely be avoided --- such as that very word “domain” --- or general images that, through their varied use in ordinary speech, have already all but lost their original spatial meaning. From this point of view I have also thought it best not to adopt \emph{Dedekind}'s term “field,” but to keep in essentials to my older terminology, especially since --- at least for the investigations before us --- I did not think it necessary to form a wholly new concept to gather together the rational functions of specified quantities $\R',\R'',\R''',\ldots$, and the word “domain of rationality” seemed a plain and natural way to express just that grouping.

Fixing the domain of rationality makes it a perfectly definite question whether a polynomial in one or more variables whose coefficients belong to that domain can be decomposed, for the coefficients of the factors are required to belong to that very same domain. In this sense, then, a polynomial in arbitrarily many variables with coefficients from the domain of rationality $(\R',\R'',\R''',\ldots)$ is always to be called simply “irreducible” or “indecomposable” if it contains no such polynomial, that is, no polynomial in the same variables with coefficients from the same domain of rationality, as a factor (cf. \S\ 4). Factors independent of the variables are left out of account for the time being, since they are not to be fixed until we take up the \emph{polynomials} in $\R',\R'',\R''',\ldots$, that is, the \emph{integral} quantities of the domain.

\Unit{de2}

\begin{center} {\large\bfseries \S\ 2.}\par {\bfseries Algebraic quantities; their classification into genera.} \end{center}

Each root of an irreducible equation of the $n^{\mathrm{th}}$ degree whose coefficients belong to the domain of rationality $(\R',\R'',\R''',\ldots)$ is called an
\Folio{6}%
algebraic function of the $n^{\mathrm{th}}$ order of the quantities $\R',\R'',\R''',\ldots$. The $n$ roots of one and the same equation are “conjugate algebraic functions” of $\R',\R'',\R''',\ldots$.

If we add or “adjoin” a particular algebraic function of the $n^{\mathrm{th}}$ order of $\R',\R'',\R''',\ldots$ to those very quantities $\R$, the totality of the quantities in the new domain of rationality that are algebraic functions of the $n^{\mathrm{th}}$ order constitutes a particular \emph{“genus”} (\emph{genus}) of algebraic functions of the $n^{\mathrm{th}}$ order of $\R',\R'',\R''',\ldots$, and thus a special genus of quantities \emph{“arising”} from the domain $(\R',\R'',\R''',\ldots)$. The number $n$ is also to specify the \emph{“order of the genus”}. If $\G,\G'$ are two algebraic functions of different genera, such that all the functions of the genus $\G$ belong to the domain of rationality $(\G',\R',\R'',\R''',\ldots)$, the relation of the two genera is to be expressed by saying that the genus $\G$ is \emph{“contained”} in the genus $\G'$. --- The order of the contained genus $\G$ is a divisor of the order of the containing genus $\G'$. For if $f(x)$ denotes a rational function of $x$, and $x_1,x_2,\ldots x_n$ denote the $n$ conjugate algebraic functions $x$, then clearly \emph{every} irreducible factor of the product
\[
\Pi\bigl(y-f(x_k)\bigr) \qquad (k=1,2,\ldots n)
\]
must vanish at \emph{every} one of the conjugate values $y=f(x_k)$, and so these irreducible factors must all be identical. The number of mutually \emph{distinct} values $f(x_k)$, that is, the order of the algebraic function $f(x)$, is therefore a divisor of $n$ (cf. my paper cited above, from March 1879). --- When conjugate algebraic functions belong to different genera, the genera themselves are called \emph{“conjugate”}. Thus there are at most as many mutually conjugate genera as their order. If their number is only \emph{one}, that is, if the genus has no conjugates, it is a “\emph{Galois} genus.”

The domain of rationality $(\G',\R',\R'',\R''',\ldots)$ comprises, besides the algebraic functions of the genus $\G'$, all those belonging to the genera contained in $\G'$. The rational functions of $\R',\R'',\R''',\ldots$ are also to be counted among them, since they form, in a sense, the genus of the first order. This domain is to be called “\emph{the domain of the genus $\G'$},” and the addition
\Folio{7}%
of the word “domain” thus gives the concept of genus a wider meaning. The totality of the algebraic functions of highest order contained in the genus \emph{domain} forms the genus itself in the narrower sense of the word. The relation of the genera to the domain $(\R',\R'',\R''',\ldots)$ from which they arise can aptly be expressed by calling it the “\emph{stem-domain}” of the genera that arise from it. Every genus domain contains its stem-domain.

If $\G',\G'',\G''',\ldots$ are arbitrary genera of algebraic functions of $\R',\R'',\R''',\ldots$, the totality of the quantities of the domain of rationality $(\G',\G'',\G''',\ldots \R',\R'',\R''',\ldots)$ again forms a genus domain $(\G,\R',\R'',\R''',\ldots)$, as explained more fully in the second paragraph of the following section. The determining genus $\G$ is characterized as much by the fact that it consists of the algebraic functions of highest order in the domain $(\G',\G'',\G''',\ldots \R',\R'',\R''',\ldots)$ as by the fact that it is the genus of lowest order in which all the genera $\G',\G'',\G''',\ldots$ are contained.

\Unit{de3}

\begin{center} {\large\bfseries \S\ 3.}\par {\bfseries Natural domains of rationality and genus domains.} \end{center}

The choice of the quantities $\R',\R'',\R''',\ldots$, that is, of the elements of a domain of rationality, is not in itself subject to any restriction. But for the treatment of algebraic quantities there is no point at all in including transcendental numerical quantities or transcendental functions of variables among the elements, since the results are unchanged when such transcendental quantities are replaced by new independent variables. For once the results of the theory of algebraic functions of $\R',\R'',\R''',\ldots$ have been developed for the case in which the transcendental $\R$ are replaced by independent variables, the nature of the results and the way they were derived mean that they can be altered or modified only by a specialization of quantities $\R$ that introduces \emph{algebraic} relations among them\footnote{In the unfinished paper by \emph{Abel} mentioned above (Oeuvres complètes 1839 Tome II p. 185) there are passages, for example on pp. 188 and 196, which seem to show that when \emph{Abel} first took up the subject he still thought it necessary to consider the case of transcendental quantities $\R$ as well.}. It may therefore, without loss of generality,
\Folio{8}%
be assumed \emph{that the elements of a domain of rationality consist only of a number of variable or indeterminate quantities and algebraic functions of them.}

It is clear in itself that any rational function of the elements of a domain of rationality can be added to them without changing the domain, and conversely that any one of the quantities $\R$ that is a rational function of the others can be left out. Further, if one of the quantities $\R$ is an \emph{algebraic} function of the others, any other function of the same genus can be put in its place. Now for two algebraic functions of different genera $\G',\G''$ we can always find, in infinitely many ways, linear functions with integer coefficients $\mathfrak{N}'\G'+\mathfrak{N}''\G''$ that represent the genus of lowest order in which both genera are contained. Thus if $\G'$ and $\G''$ occur among the elements, we can first add $\mathfrak{N}'\G'+\mathfrak{N}''\G''$ and then leave out both $\G'$ and $\G''$. Proceeding in this way we arrive by degrees at the result stated at the end of \S\ 2, that the domain of rationality $(\G',\G'',\G''',\ldots \R',\R'',\R''',\ldots)$ is identical with a domain of rationality $(\G,\R',\R'',\R''',\ldots)$, in which $\G$ is determined as the genus of lowest order containing all the genera $\G',\G'',\G''',\ldots$. We can accordingly restrict ourselves in the end to domains of rationality $(\R',\R'',\R''',\ldots)$ whose elements are a number of variable or indeterminate quantities, to which at most \emph{one} algebraic function of those quantities is added. Since \emph{Galois}, the technical expression for adding quantities $\R$ that modify the domain of rationality in a way essential to the algebraic investigation has been adjunction. The most general assumption can therefore be put as follows: we are to take a number of variables for the quantities $\R$ and adjoin to them at most \emph{one} algebraic function. This includes the case in which the quantities $\R$ are altogether absent, that is, when the domain of rationality is that of the rational numbers and hence is the \emph{“absolute”} domain of rationality. This domain can clearly also be denoted by assuming just \emph{one} quantity $\R$, equal to \emph{one}. The algebraic functions of the quantities $\R$, that is, the algebraic quantities arising from the domain of rationality, are in this case \emph{“algebraic numbers”}; they plainly are so also when just \emph{one} element
\Folio{9}%
$\R$ is assumed, and is itself equal to a specified algebraic number.

Though there was no objection to speaking of algebraic functions of the quantities $\R$ in the general case in which the elements $\R$ include a number of variable or indeterminate quantities, this expression no longer seems entirely fitting when there is only \emph{one} quantity $\R=1$. To include this special case in the \emph{wording} as well, it is better, even in the general case of variable or indeterminate quantities $\R$, to refer to the algebraic functions of those quantities as algebraic \emph{quantities} arising from the domain of rationality $(\R)$. Yet since applying the concept of algebraic functions to the special case $\R=1$ seems questionable only on the surface, we can use the concept and the wording that goes with it alongside the other wording, which better fits the case $\R=1$.

In general a domain of rationality is a domain of quantities delimited \emph{arbitrarily}, but only as far as the concept permits. For a domain of rationality can be enlarged only by adding arbitrarily chosen elements $\R$, so any arbitrary extension of its boundaries also requires it to take in \emph{all} quantities expressible rationally by means of the new element. But there are domains of rationality that are \emph{naturally} delimited, such as the realm of ordinary rational numbers, which as the absolute domain is contained in all domains of rationality and, just as it was denoted by $\R=1$, also in a sense represents the absolute unity of the concept of rationality. The realm of rational functions of $\R',\R'',\R''',\ldots$, when these all denote independent variables, is also “\emph{naturally}” delimited. It contains the realm of rational numbers and, more generally, the realm of rational functions of \emph{some} of the variables $\R',\R'',\R''',\ldots$.

The different genera of algebraic functions “arise” from a domain of rationality; they can in turn be gathered, in whole or in part, into a larger domain that necessarily contains the original domain of rationality. It is clear in itself that if the elements $\R'_0,\R''_0,\ldots$ belong to a domain of rationality $(\R',\R'',\ldots)$, the domain of rationality $(\R'_0,\R''_0,\ldots)$ is a subdomain of the one with the elements $\R',\R'',\ldots$. If the elements $\R'_0,\R''_0,\ldots$
\Folio{10}%
and $\R',\R'',\ldots$ are \emph{mutually} expressible rationally in terms of one another, the two domains of rationality they determine are identical.

\emph{All} the genera of algebraic quantities arising from a natural domain of rationality together form a closed realm of quantities that includes the stem-domain itself. Examples are the entire realm of algebraic numbers and the entire realm of algebraic functions of independent variables $\R',\R'',\ldots$, which includes the former. But we can also join such a smaller \emph{entire} realm $(\R'_0,\R''_0,\ldots)$ to a larger domain of rationality $(\R'_0,\R''_0,\ldots,\R',\R'',\ldots)$. Thus, for example, in the case $\R_0=1$, we can combine a domain of rationality $(\R',\R'',\ldots)$ formed from variable elements $\R$ with the realm of all algebraic numbers, that is, set the “constants” aside in treating algebraic functions of the variables $\R',\R'',\ldots$. This is what is generally done, for example, in investigations in analytic geometry when $\R',\R'',\ldots$ denote the coordinates. Thus when asking whether a polynomial $F(x,y,z)$ can be decomposed, if we take $F(x,y,z)=0$ as the equation of an algebraic surface, it generally does not matter whether the coefficients of the factors are rational numbers or not. But as this example shows, for particular questions we need to adjoin only \emph{particular} quantities, so instead of adjoining infinitely many quantities from the outset, it is enough to reserve the option of adjoining the particular quantities that arise in the investigation itself. --- In general, then, as explained above, the arithmetic treatment of algebraic quantities has to be restricted to domains of rationality whose elements are all independent variables and to those to which a genus of algebraic functions of those variables has also been adjoined, that is, to “\emph{natural stem-domains and genus domains}” (cf. my paper “Ueber die verschiedenen \emph{Sturm}schen Reihen” in the Monthly Reports of the Berlin Academy for February 1873, pp. 122 and 123).

\Unit{de4}
\Related{Earlier English excerpts from this section and its note}{english}

\begin{center} {\large\bfseries \S\ 4.}\par {\bfseries The decomposition of polynomials in variables into irreducible factors.} \end{center}

The definition of irreducibility laid down in Art. 1 has no firm foundation until a method is given by which, for a definite given function, it can be
\Folio{11}%
decided whether the function is irreducible or not under that definition\footnote{The analogous need, which to be sure has often gone unheeded, makes itself felt in many other cases, in definitions as well as in proofs, and I shall return to it on another occasion, in general and in detail.}. The method that first suggests itself, of finding the coefficients of the divisors of a polynomial in variables by elimination from the equations they satisfy, is not to be recommended, if only because a natural and complete development of the theory of elimination needs the decomposition of polynomials into their factors. A new method will therefore be set out here that calls only on simple tools already available at this point.

First suppose we have to decide whether a polynomial in one variable $x$ with integer coefficients has rational divisors or not. If its degree is $2n$ or $2n+1$, we plainly need to find only any divisors of the $n^{\mathrm{th}}$ degree or lower. Now if $r_0,r_1,r_2,\ldots r_n$ are arbitrary distinct positive or negative integers, and we set
\[
g_0(x)=\frac{(x-r_1)(x-r_2)\cdots(x-r_n)}{(r_0-r_1)(r_0-r_2)\cdots(r_0-r_n)},\qquad
g_1(x)=\frac{(x-r_0)(x-r_2)\cdots(x-r_n)}{(r_1-r_0)(r_1-r_2)\cdots(r_1-r_n)},\quad\ldots,
\]
then every polynomial $f(x)$ with integer coefficients and degree at most $n$ can be expressed as a linear function of the $n+1$ functions $g(x)$ with integer coefficients, and in fact
\[
f(x)=f(r_0)g_0(x)+f(r_1)g_1(x)+\cdots+f(r_n)g_n(x).
\]
If, then, $f(x)$ is to be a divisor of the given function $F(x)$, the coefficient of $g_h(x)$ in this representation must be a divisor of the integer $F(r_h)$, and we therefore have only a finite number of systems of coefficients to examine to find all the divisors of $F(x)$ or to be sure that $F(x)$ is irreducible. --- The very same procedure can be extended directly to polynomials in several variables, or it can be used in passing successively to 2, 3, and more variables. But even on its own it is (theoretically) quite sufficient for functions of several variables, since a polynomial in $x,x',x'',x''',\ldots x^{(n)}$, if we set
\[
x'=c_1x^g,\qquad x''=c_2x^{g^2},\qquad x'''=c_3x^{g^3},\qquad \ldots \qquad x^{(n)}=c_nx^{g^n}
\]
and take $g$ sufficiently large, becomes a polynomial
\Folio{12}%
in the single variable $x$ that can fully take the place of the transformed function of $x,x',x'',\ldots x^{(n)}$ as far as decomposability is concerned, and in algebraic respects generally. For when $g$ is large enough, the various products of powers of the $n+1$ variables $x$ are turned into polynomials in the single variable $x$, all of different degrees and hence linearly independent. (Cf. my communication in the Monthly Reports of the Berlin Academy for November 1880, pp. 938, 939.)

Now that a method has been given for decomposing a polynomial in arbitrarily many variables with integer coefficients into its irreducible factors when the natural domain of rationality is kept fixed in defining irreducibility, all that remains is to carry out the decomposition when one of the quantities $\R$ is an algebraic quantity. This is done as follows, if for simplicity we single out one of the variables and so need only decompose a polynomial $F(x)$ whose coefficients belong to a domain of rationality $(\R,\R',\R'',\ldots)$ in which $\R$ is an algebraic function of the remaining quantities $\R',\R'',\R''',\ldots$. We may assume that the function $F(x)$ has no repeated factors, since otherwise we could rid it of repeated factors by dividing it by the greatest divisor that the function $F(x)$ has in common with its derivative. First put $z+u\R$ in place of $x$ in $F(x)$, where $u$ denotes an indeterminate. Further, consider $F$ itself as a function of $x$ and of the algebraic quantity $\R$ belonging to the domain of rationality, which may thus occur in the coefficients too; accordingly denote the function $F$ by $F(x,\R)$ and form the product of all the mutually conjugate expressions
\[
F(z+u\R,\R),
\]
that is, all those that arise when the algebraic quantities conjugate to $\R$ are substituted for $\R$. This product is a polynomial in $z$ whose coefficients are rational functions of the variables $\R',\R'',\R''',\ldots$, so by what precedes it can be decomposed into irreducible factors. If these factors are $F_1(z), F_2(z),\ldots$, then, as is easy to see, the greatest common divisors of
\[
F(z+u\R,\R) \quad \text{and} \quad F_h(z)
\]
\Folio{13}%
for $h=1,2,\ldots$ form the irreducible factors of $F(z+u\R,\R)$, from which the factors of $F(x)$ itself follow at once when $x-u\R$ is put back in place of $z$. It remains to note that $z+u\R$ was introduced in place of $x$ to ensure that $\R$ occurs in the coefficients.

For every polynomial in arbitrarily many variables whose coefficients belong to a domain of rationality $(\R',\R'',\R''',\ldots)$ laid down in advance, we have now shown that it can be decomposed into irreducible factors. That such a decomposition is possible in only one way and is therefore completely determinate rests --- since for the reason given above we can restrict ourselves to functions of one variable --- simply on the theorem that a product of two polynomials in $x$ can be divisible by an irreducible factor only if one of the two functions has that factor. In the absolute domain of rationality this theorem still holds when the irreducible factor is a function of degree \emph{zero}, and so does not contain $x$ at all. Such an irreducible factor is therefore an ordinary prime number, and in Art. 42 of \emph{Gauss}'s Disqq. Arithm. it is already shown that a product $\varphi(x)\psi(x)$ cannot be divisible by a prime number $p$ unless one of the factors $\varphi(x)$ or $\psi(x)$ is divisible by $p$. In the assumed case $\R=1$, the functions whose decomposition has been worked out are \emph{polynomials in arbitrarily many variables with integer coefficients}. The discussion above therefore gives the method for decomposing any such function into irreducible factors and the proof that this can be done in only one completely determinate way.

\Unit{de5}

\begin{center} {\large\bfseries \S\ 5.}\par {\bfseries Integral algebraic quantities; their classification into species.} \end{center}

If the domain of rationality $(\R',\R'',\R''',\ldots)$ is natural, that is, if it is the domain $\R=1$ or if the elements $\R$ are all independent variables, then the polynomials in $\R',\R'',\R''',\ldots$ with integer coefficients form a subdomain that is itself closed in the sense that it also contains all polynomials with integer coefficients in the quantities it contains. These polynomials in $\R',\R'',\R''',\ldots$ are to be called simply the “\emph{integral}” quantities of the
\Folio{14}%
domain of rationality. For the subdomain comprising them, one might also aptly introduce the name \emph{“domain of integrity”}, by analogy with “domain of rationality.” But I shall scarcely use that name in the present work. I shall simply use square brackets to denote the subdomain of “\emph{integral}” quantities of a domain of rationality with the elements $\R',\R'',\R''',\ldots$, thus distinguishing the domain $[\R',\R'',\R''',\ldots]$ from the whole domain of rationality $(\R',\R'',\R''',\ldots)$. With this understood, the definition of \emph{integral algebraic} functions can be given in a simple form.

A quantity $x$ is to be called an “\emph{integral algebraic function of the variables $\R$}” or an “\emph{integral algebraic quantity}” if it satisfies an equation in which the coefficient of the highest power of $x$ is \emph{one} and the other coefficients are polynomials in the variables $\R$ with integer coefficients, and so are quantities of the domain $[\R',\R'',\R''',\ldots]$. In the case $\R=1$ integral algebraic quantities are also to be called “\emph{algebraic integers}.” In the case of variable $\R$, a quantity is characterized as an integral algebraic function of one of the variables $\R$ by the fact that it never becomes infinite for finite values of that variable. Since integral algebraic functions of integral algebraic quantities are plainly integral algebraic quantities themselves, the totality of the integral algebraic quantities arising from a natural stem-domain $[\R',\R'',\R''',\ldots]$ forms a self-contained realm of algebraic quantities.

For every natural domain of rationality $(\R',\R'',\R''',\ldots)$ the theorem holds that an integral algebraic quantity, if rational, must also be a polynomial in $\R',\R'',\R''',\ldots$ with integer coefficients. For if a fractional rational function of $\R',\R'',\R''',\ldots$ is to satisfy an equation of the $n^{\mathrm{th}}$ degree in which the coefficient of $x^n$ is \emph{one} and the other coefficients are polynomials in $\R',\R'',\R''',\ldots$ with integer coefficients, then clearly the $n^{\mathrm{th}}$ power of the numerator of the fractional rational function must be divisible by its denominator. But since by \S\ 4 we can assume that the numerator and denominator have been decomposed into their irreducible factors, this is impossible unless the denominator is \emph{one}. If one of the quantities $\R$ is an algebraic function of the others, and the domain of rationality is therefore a genus domain, the theorem --- in precisely the foregoing
\Folio{15}%
form --- no longer holds without restriction. For example, for $\R=\sqrt{-3}$ the cube root of unity $\frac12(-1+\sqrt{-3})$, though it appears in fractional form, is algebraically integral.

Let $(\R',\R'',\R''',\ldots)$ denote a natural domain of rationality, as throughout this section and the next, and let $\mathfrak{S}',\mathfrak{S}'',\mathfrak{S}''',\ldots$ be any \emph{integral} algebraic quantities of the genus $\G$ arising from that domain. Then among the polynomials with integer coefficients in
\[
\R',\quad \R'',\quad \R''',\ldots;\qquad \mathfrak{S}',\quad \mathfrak{S}'',\quad \mathfrak{S}''',\ldots,
\]
those that belong to the genus form a particular \emph{“species”} (\emph{“Art”} or \emph{“Species”}) of it. Just as the concept of genus was extended in \S\ 2 by that of the genus domain, so the concept of species is to be extended as well, and the \emph{“species domain”} $[\R',\R'',\R''',\ldots;\mathfrak{S}',\mathfrak{S}'',\mathfrak{S}''',\ldots]$ is to comprise \emph{all} the polynomials with integer coefficients in the “elements” $\R$ and $\mathfrak{S}$. Thus the species domain also includes integral algebraic quantities of genera that do not belong to the genus $\G$ but are only contained in it. It is, however, contained wholly in the genus \emph{domain} $(\G)$ and so forms a subdomain of it. Different species of one and the same genus, like the genera themselves, also stand in the relation to one another that one is contained in the other, that is, that one species domain is included in the other. The domains of all the particular species of a genus are, of course, contained in the entire domain of integral algebraic quantities of the genus. But that this entire domain is itself a “species domain” in the sense defined above, that is, that there are integral algebraic quantities $\mathfrak{S}',\mathfrak{S}'',\mathfrak{S}''',\ldots$ by means of which, together with the quantities $\R$, all integral algebraic quantities of the genus can be represented integrally and rationally, requires a separate proof. This is one of the foundations of the arithmetic theory of algebraic quantities. To express its relation to the other species, the species determined by such quantities $\mathfrak{S}$ is to be called the \emph{“principal species”} (\emph{“Haupt-Art”} or \emph{“Haupt-Species”}).

Under the definitions given, the different species of algebraic quantities contain \emph{only integral} algebraic quantities in the first place. Still, as a reminder, the adjective “integral” will generally
\Folio{16}%
be added. It should also be emphasized that the “quantities of the principal species” are identical with the “integral algebraic quantities of the genus.” We shall prefer one expression or the other only according as the emphasis is on the concept of genus or that of species.

The name “species” (“Art” or “Species”) for the categories of integral algebraic quantities distinguished here is borrowed from \emph{Dirichlet}. In the second part of his famous memoir “Recherches sur diverses applications de l'Analyse infinitésimale à la Théorie des Nombres” (Journal für Mathematik, vol. 21, p. 2), he called the quadratic forms that \emph{Gauss} called “properly and improperly primitive” forms of the first and second species (formes de première et de seconde espèce). If we pass from the quadratic forms to the complex numbers that arise from their linear factors, the two \emph{Dirichlet} species correspond to just those for which the name was introduced above. Otherwise, however, it is the different “orders” of the quadratic forms that correspond to the “species” distinguished here among the associated complex numbers, and it seems to me an advantage to avoid \emph{Gauss}'s word “order,” which already has so many meanings, by using \emph{Dirichlet}'s term in a wider sense.

\Unit{de6}

\begin{center} {\large\bfseries \S\ 6.}\par {\bfseries Linear representation of the quantities of the principal species by a finite number of elements.} \end{center}

To prove that all the integral algebraic quantities of a genus $\G$ arising from the natural domain of rationality $(\R',\R'',\R''',\ldots)$ do indeed form a “species,” and specifically the “principal species,” as was said in the preceding section, I shall now show that every integral algebraic quantity of the genus $\G$ can be represented as a homogeneous linear function of a finite number of such quantities with coefficients from the domain $[\R',\R'',\R''',\ldots]$, that is, with coefficients that are polynomials in $\R',\R'',\R''',\ldots$ with integer coefficients. I rely in the first instance on the fact that every quantity of a genus of the $n^{\mathrm{th}}$ order can be expressed as a homogeneous linear function of $n$ linearly independent quantities of the genus, that is, of $n$ quantities between which there is no linear relation with rational coefficients belonging to the domain $(\R',\R'',\R''',\ldots)$. In such a representation,
\Folio{17}%
however, the coefficients of the homogeneous linear function need not be integral, even when each of the $n$ quantities and the quantity represented are integral. But in this case the determinant formed from the $n$ quantities used for the representation and their conjugates is clearly the only denominator that occurs in the coefficients. We can therefore represent all integral algebraic quantities of the genus as homogeneous linear functions of $n$ integral quantities of the genus in such a way that the coefficients are fractional functions of $\R',\R'',\R''',\ldots$ with a fixed denominator. This denominator is the square of that determinant, and hence, as a symmetric polynomial in conjugate integral algebraic quantities, it is a polynomial in $\R',\R'',\R''',\ldots$ and is to be called “\emph{the discriminant of the $n$ quantities}.” But since not \emph{all} linear functions of the $n$ quantities with such coefficients are \emph{integral} algebraic quantities of the genus, we have only to determine the conditions on the coefficients under which the quantity represented is algebraically integral. Clearly it suffices here, as throughout this section and the preceding one, to consider only natural domains of rationality, in which the quantities $\R$ are merely independent variables and so include no algebraic quantity. In the simplest case, when the number of these variables is zero, or in other words $\R=1$, it is enough to take for the coefficients all proper fractions whose denominator is the discriminant, and to test all the algebraic numbers that result in this way to see whether or not they are \emph{integral}. If we then add those that turn out to be algebraically integral as new elements to the original $n$ elements of the representation, it is clear that a homogeneous linear function of all these elements with integer coefficients is itself an algebraic integer of the genus, and also suffices to represent \emph{all} of them. --- When the quantities $\R',\R'',\R''',\ldots$ are variables, we must call on the general theory of elimination (cf. \S\ 10). If, for example, there are only two variables $\R'=v$, $\R''=w$, we can assume that the number giving the degree of the discriminant in $v$ also gives its total degree in $v$ and $w$, since this can always be arranged by a linear transformation of the two variables. Then a homogeneous linear function of the $n$ linearly independent algebraic quantities that initially serve as elements of the representation is
\Folio{18}%
to be formed, taking its coefficients to be polynomials in $v$ divided by the discriminant, with the degree of these polynomials less than the degree of the discriminant. The coefficients of these $n$ polynomials in $v$ are now to be determined as polynomials in $w$ so that the assumed homogeneous linear function of the $n$ elements is algebraically integral. This gives a system of equations for the polynomials in $w$ to be determined. Its coefficients are polynomials in $w$, and --- as is clear from the way it arises --- it must be such that if two different systems of functions
\[
\varphi_1(w),\quad \varphi_2(w),\quad \ldots;\quad \psi_1(w),\quad \psi_2(w),\quad \ldots
\]
were to satisfy it, their linear combinations
\[
\lambda\varphi_1(w)+\mu\psi_1(w),\quad \lambda\varphi_2(w)+\mu\psi_2(w),\quad \ldots
\]
would also have to satisfy the system. From the nature of the problem itself we infer that the resolvent of the system of equations (cf. \S\ 10) must be linear, and that a number of the functions of $w$ to be determined come out as linear functions of the rest, in the form
\[
\varphi_1\theta_1+\varphi_2\theta_2+\cdots+\varphi_m\theta_m=\varphi_{m+1}\theta,\quad
\varphi_1\theta'_1+\varphi_2\theta'_2+\cdots+\varphi_m\theta'_m=\varphi_{m+2}\theta,\quad \ldots,
\]
where $\varphi_1,\varphi_2,\ldots$ are the functions to be determined, and $\theta,\theta_1,\theta_2,\ldots,\theta'_1,\theta'_2,\ldots$ are specified polynomials in $w$. The functions $\varphi_1,\varphi_2,\ldots$ are accordingly subject only to the condition that the expressions
\[
\varphi_1\theta_1+\varphi_2\theta_2+\cdots+\varphi_m\theta_m,\quad
\varphi_1\theta'_1+\varphi_2\theta'_2+\cdots+\varphi_m\theta'_m,\quad \ldots
\]
are all to be divisible by $\theta$. If all the functions $\varphi$ are taken to have degree less than $\theta$, this gives linear equations for the coefficients of the $m$ functions $\varphi_1,\varphi_2,\ldots\varphi_m$. For simplicity, in using this method to find a general form for the integral algebraic quantities of a genus, I have left the numerical coefficients out of account and made sure only that the quantity represented is integral in the variables $v$ and $w$, that is, that it never becomes infinite for finite values of those variables. But the method itself can also be used to find, from that general form, the more special one that contains only integral algebraic quantities in the full sense of the word. It leads quite directly to a series of such quantities that can serve as elements for representing all the integral algebraic
\Folio{19}%
quantities of the genus in the manner specified above, namely, so that a homogeneous linear function of the elements with coefficients that are polynomials in $v$ and $w$ represents every integral algebraic function of $v$ and $w$ belonging to the genus.

\Unit{de7}

\begin{center} {\large\bfseries \S\ 7.}\par {\bfseries Special cases in which the linear representation of the quantities of the species\\ requires only as many elements as the order.} \end{center}

In special cases, to represent all the quantities of a specified species, it is enough to have a system of elements whose number does not exceed the order of the genus. This holds in particular throughout for the domain $\R=1$, and also in the case of a single variable $\R$, provided that the numerical coefficients are then left out of account. Under the same condition --- whether the condition is \emph{necessary} may be left open --- it also holds in the domain of $n$ independent variables $(\R',\R'',\ldots\R^{(n)})$ for all genera represented by an arbitrary rational function of the $n$ roots of the equation
\[
x^n+\R'x^{n-1}+\R''x^{n-2}+\cdots+\R^{(n)}=0
\]
(cf. \S\ 12). To set out a method for reducing the number of elements, I choose the case in which there is only one variable $\R=v$. If $n$ denotes the order of the genus, and the $n+m$ integral algebraic quantities $x',x'',\ldots x^{(n+m)}$ form a system of elements sufficient to represent all the integral algebraic quantities of the species, we can think of them as arranged so that the discriminant of the \emph{first} $n$ quantities is of the lowest possible degree, that is, so that every other discriminant is of higher or equal degree in $v$. The last $m$ elements can now be represented as homogeneous linear functions of the first $n$, with coefficients that are fractional rational functions of $v$ whose denominator is that discriminant of the first $n$ elements or a divisor of it. By adding homogeneous linear functions of $x',x'',\ldots x^{(n)}$ whose coefficients are \emph{polynomials} in $v$, we can therefore modify the remaining elements $x$ so that in their representation by $x',x'',\ldots x^{(n)}$ the numerators of the coefficients are of lower degree than their denominators and \emph{polynomials} in $v$ do not occur as coefficients at all.

\Folio{20}%
After this modification, which may have reduced the number of elements as well as the degree of the discriminants, we arrange the elements together again in the manner specified, that is, the first $n$ together with those of the last $m$ that are left. If we then apply the above procedure to the new system of elements, and go on repeating it, we must at some point reach the case in which the first $n$ elements --- because their discriminant is already of the lowest possible degree --- stay where they are. In that case no further elements can occur. For in its representation by the first $n$ elements, any such element $x^{(n+1)}$ would have to have at least \emph{one} coefficient of negative degree in $v$, and if this is the coefficient of $x'$, the discriminant of the $n$ elements $x'',x''',\ldots x^{(n+1)}$ would be of lower degree than that of the elements $x',x'',\ldots x^{(n)}$. I add that exactly the same deduction applies to the case $\R=1$, with the proviso that in place of the magnitude of the degree in $v$ we take the magnitude of the numbers themselves (cf. \S\ 24).

\Unit{de8}

\begin{center} {\large\bfseries \S\ 8.}\par {\bfseries The discriminants of genera and species.} \end{center}

A system of integral algebraic quantities $x',x'',\ldots x^{(n+m)}$ of a specified species such that all its quantities can be represented in the form
\[
\varphi'x'+\varphi''x''+\cdots+\varphi^{(n+m)}x^{(n+m)},
\]
where $\varphi',\varphi'',\ldots\varphi^{(n+m)}$ denote polynomials in $\R',\R'',\R''',\ldots$ with integer coefficients, is to be called a “fundamental system of the species,” and if the species is the principal species, also a “fundamental system \emph{of the genus}.”

For the definition of an “integral algebraic quantity” or an “integral algebraic function of the elements $\R$” laid down in \S\ 5 to remain valid for a \emph{genus} domain $(\R',\R'',\R''',\ldots)$ as well, the elements taken from the adjoined genus must be chosen so that all integral algebraic quantities in the genus domain that arise from the stem-domain can be expressed as \emph{polynomials} in those elements. This is the case, for example, if all the elements of a fundamental system of the adjoined genus are included among the elements $\R$.

\Folio{21}%
Every fundamental system can be assumed to have been reduced to its necessary elements, that is, to elements none of which can be represented as a homogeneous linear function of the rest with coefficients that are polynomials in the quantities $\R$. All the discriminants of sets of $n$ elements of a fundamental system form a system of discriminants that, taken as a whole, is itself fundamental, so to speak. Also, if we form the square of the determinant
\[
\left|x_i^{(h)}\right| \qquad (h,i=1,2,\ldots n+m),
\]
in which $x_1^{(h)},x_2^{(h)},\ldots x_n^{(h)}$ denote mutually conjugate algebraic quantities, while $x_{n+1}^{(h)},x_{n+2}^{(h)},\ldots x_{n+m}^{(h)}$ denote indeterminates or variables, we arrive at an integral homogeneous “form” in those $m(m+n)$ variables, whose coefficients form a fundamental system of discriminants and which therefore stands for that system. This system of discriminants is equally represented by any homogeneous linear function of the discriminants with indeterminate coefficients $u',u'',\ldots$, that is, by a homogeneous linear form in the variables $u$ whose coefficients are the various discriminants of a fundamental system. Such a linear form, and more generally --- if we abstract from every way of representing it --- \emph{the totality of what the discriminants of a fundamental system and the quantities representable as homogeneous polynomials in them} (with integral rational coefficients belonging to the domain $[\R',\R'',\R''',\ldots]$) \emph{have in common}, that is, the complex of all the properties of those discriminants that are preserved in integral homogeneous combinations of them, clearly belongs to \emph{every} discriminant of any $n$ functions of the species or --- if it is the principal species --- of the genus. It thus forms a complex of properties that belong to the species or genus as such, and hence a complex of “invariants” of the species or genus in the higher sense of the word\footnote{Cf. \S\ 25 and also the account of the more general concept of an invariant at the end of my paper printed in the Monthly Reports of the Berlin Academy for April 1874.}.

If the quantities $\R$ are the elements of a natural domain of rationality, that is, if the quantities $\R$ include only independent variables and no algebraic quantities, there is always a polynomial in them with integer coefficients (for $\R=1$, an
\Folio{22}%
integer different from \emph{one}) that is a common divisor of all the discriminants of the fundamental system and can therefore aptly be called the “discriminant of the species or genus” (as in my paper, cited above, of April 1874). This is no longer always so when a genus of algebraic quantities belongs to the domain of rationality, that is, when it is a genus domain. Thus, as I mentioned in the Monthly Reports of the Berlin Academy for June 1862, p. 368, the genera of singular moduli of elliptic functions have the remarkable property that when certain square roots are adjoined, with the equation of the moduli breaking up into factor equations, they no longer have a “discriminant of the genus.” Further, the equation I set up in the Monthly Reports of the Berlin Academy for June 1861, p. 611,
\[
x^6+4ax^5+10bx^3+4cx-4ac+5b^2=0
\]
has the property that, apart from the factor \emph{five}, its discriminant is the square of a polynomial in the quantities $a,b,c$ with integer coefficients, and that if the square root of this polynomial in $a,b,c$ is adjoined, the genus of algebraic functions of the quantities $a,b,c$ represented by a root of the equation has no discriminant.

If there are fundamental systems of $n$ elements, that is, of exactly as many elements as the order, the discriminant of the elements of the fundamental system is itself the discriminant of the species or genus, and it alone then represents the “invariant.” If the number of independent variables $\R$ is $\nu$, a particular genus of algebraic functions of them represents a $\nu$-fold manifold, and the discriminant of the genus, when set equal to zero, represents a $(\nu-1)$-fold manifold. But the invariants of the genus include not only this $(\nu-1)$-fold manifold but also all the manifolds of smaller extent, that is, the $(\nu-2)$-fold, $(\nu-3)$-fold, and so on, in which all the discriminants of a fundamental system of more than $n$ elements vanish at once. Whether such invariants actually occur, however, remains open.

Since every algebraic quantity arising from a domain $(\R',\R'',\R''',\ldots)$ can be expressed as a homogeneous linear function of $n$ linearly independent algebraic quantities of the genus with coefficients belonging to the domain of rationality $(\R',\R'',\R''',\ldots)$, the discriminants of any $n$ algebraic quantities of the genus stand to one another in
\Folio{23}%
quadratic ratios, that is, ratios of squares of rational quantities of the domain. What, in \emph{Sylvester}'s manner, is called the discriminant of a homogeneous form
\[
c_nx^n+c_{n-1}x^{n-1}y+\cdots+c_1xy^{n-1}+c_0y^n
\]
or the discriminant of the equation
\[
c_nx^n+c_{n-1}x^{n-1}+\cdots+c_1x+c_0=0
\]
is, by the definitions above, the discriminant of the $n$ algebraic quantities
\[
c_nx^{n-1}+c_{n-1}x^{n-2}+\cdots+c_1,\quad
c_nx^{n-2}+c_{n-1}x^{n-3}+\cdots+c_2,\quad \ldots,\quad c_nx+c_{n-1},\quad 1,
\]
which are all \emph{integral} algebraic functions of the $n+1$ quantities $c$ when $x$ denotes a root of that equation of the $n^{\mathrm{th}}$ degree. The discriminants of all equations belonging to the same genus\footnote{The concept of genus is transferred here, as in the Monthly Reports of the Berlin Academy for March 1879, p. 214, from the algebraic quantities to the equations that define them. --- I formerly called the discriminant of the equation satisfied by an integral algebraic quantity $x$ simply the discriminant of the quantity $x$, and called the divisor of it identical with the discriminant of the genus its “essential” divisor, and the other its “inessential” divisor.}
\[
c_nx^n+c_{n-1}x^{n-1}+\cdots+c_1x+c_0=0,
\]
in which the coefficients $c$ can clearly be assumed to be \emph{integral} rational quantities of the domain, therefore stand in quadratic ratios to one another and all have the discriminant of the genus as a common divisor. This is not always the \emph{greatest} common divisor, to be sure; but it can be shown that only a divisor of a certain \emph{power} of the discriminant of the genus can be the greatest common divisor of all the discriminants of the equations. The proof of this property of discriminants, which is of the highest importance for the theory of algebraic equations, rests on the following elementary theorem on determinants.

Suppose the product of the $n(n-1)$ differences of $n$ homogeneous linear functions of the variables $u_1,u_2,\ldots u_n$
\[
a_{11}u_1+a_{12}u_2+\cdots+a_{1n}u_n,\quad \ldots,\quad a_{n1}u_1+a_{n2}u_2+\cdots+a_{nn}u_n
\]
is expanded in the different products of powers of the quantities $u$. The resulting coefficients $\Phi(a_{11},\ldots a_{nn})$, which are polynomials in the coefficients $a_{ik}$ with integer coefficients, then satisfy an equation
\[
\sum \Phi(a_{11},\ldots a_{nn})\Psi(a_{11},\ldots a_{nn})=|a_{ik}|^{n(n-1)}\qquad(i,k=1,2,\ldots n),
\]
in which the multipliers $\Psi$ are also polynomials in the coefficients $a_{ik}$ with integer coefficients, and in which the summation is to extend over all the coefficients
\Folio{24}%
$\Phi$. Note that the functions $\Phi$ and $\Psi$ are symmetric in the different rows of coefficients $a_{ik}$. The theorem follows at once if we set
\[
\sum_k a_{ik}u_k=|a_{ik}|v_i \qquad (i,k=1,2,\ldots n),
\]
so that, if the quantities $\alpha_{ik}$ denote the cofactors of the quantities $a_{ik}$, the variables $u$ are determined from the new variables $v$ by means of the equations
\[
\sum_k \alpha_{ik}v_k=u_i \qquad (i,k=1,2,\ldots n).
\]
For then
\[
|a_{ik}|^{n(n-1)}\Pi(v_g-v_h)=\sum \Phi_{r_1,r_2,\ldots r_n}u_1^{r_1}u_2^{r_2}\cdots u_n^{r_n}\qquad(i,k=1,2,\ldots n),
\]
where the product sign on the left runs over all pairs of distinct values $g,h=1,2,\ldots n$, and the summation sign on the right over all systems of exponents $r_1,r_2,\ldots r_n$. This equation becomes an identity when we replace the quantities $u$ on the right by the linear functions $\sum \alpha_{1k}v_k$, $\sum \alpha_{2k}v_k$, $\ldots$. If we then compare the coefficients of the term $v_1^{2(n-1)}\cdot v_2^{2(n-2)}\cdots v_{n-1}^2$ on the two sides, we arrive at the equation
\[
|a_{ik}|^{n(n-1)}=\sum \Phi(a_{11},\ldots a_{nn})\Psi(a_{11},\ldots a_{nn}),
\]
since on the right each coefficient $\Phi_{r_1,r_2,\ldots r_n}$ appears multiplied by a polynomial in the cofactors of $a_{11},\ldots a_{nn}$ with integer coefficients, and so in fact by a polynomial in those quantities themselves with integer coefficients.

If we now take in place of the $n^2$ quantities $a_{ik}$ the integral algebraic quantities $x_i^{(k)}$, that is, $n$ conjugate rows of $n$ elements each, the expressions denoted by $\Phi$ form the coefficients in the expansion of the discriminant of
\[
u_1x'+u_2x''+\cdots+u_nx^{(n)}
\]
in products of powers of $u_1,u_2,\ldots u_n$. The quantities $\Phi$ are therefore \emph{integral} rational quantities of the domain, and by the theorem above their greatest common divisor must be a divisor of the $\ordpow{\frac{1}{2}n(n-1)}$ power of the discriminant of the $n$ elements
\[
x',\quad x'',\quad \ldots\quad x^{(n)}.
\]
If, further, as above, the $n+m$ integral algebraic quantities
\[
x',\quad x'',\quad \ldots\quad x^{(n+m)}
\]
\Folio{25}%
form a fundamental system, the linear expression with indeterminate coefficients
\[
u_1x'+u_2x''+\cdots+u_{n+m}x^{(n+m)}
\]
represents the most general integral algebraic quantity of the genus, and the discriminant of the equation it satisfies can have no divisor independent of the quantities $u$ that is not a divisor of the $\ordpow{\frac{1}{2}n(n-1)}$ power of every discriminant of any $n$ elements $x$, that is, a divisor of the $\ordpow{\frac{1}{2}n(n-1)}$ power of the discriminant of the genus. This is the real aim of the preceding development. It follows that all the discriminants of the different equations of the genus, that is, all the discriminants found by giving the quantities $u$ all possible values, can have no divisor in common that is not also a divisor of the $\ordpow{\frac{1}{2}n(n-1)}$ power of the discriminant of the genus, provided, that is, that a polynomial in the indeterminate quantities $u$ which has no divisor independent of them can be made to have no common divisor with a given polynomial in $\R',\R'',\R''',\ldots$ by a suitable choice of $u_1,u_2,\ldots u_{n+m}$. This is always possible when at least one variable occurs among the quantities $\R$, whereas for $\R=1$, to be sure, the expression $u^p-u$, for example, though it has no factor independent of $u$, is divisible by $p$ for every integer value of $u$ if $p$ is prime (cf. \S\ 25).

In the preceding discussion we have often spoken of divisors and in particular of “greatest common divisors” of polynomials in $\R',\R'',\R''',\ldots$. For natural domains of rationality, this is fully justified by the possibility, established in \S\ 4, of decomposing polynomials in variables with integer coefficients into irreducible factors. For genus domains, however, we must refer to the justification that follows only in the second part.

\Unit{de9}

\begin{center} {\large\bfseries \S\ 9.}\par {\bfseries The relations between discriminants of different genera,\\ one of which is contained in the other.} \end{center}

If the integral algebraic quantity $x$ represents a genus of the $n^{\mathrm{th}}$ order and the integral algebraic quantity $y$ a genus of the $mn^{\mathrm{th}}$ order containing the former, the $mn$ conjugate
\Folio{26}%
quantities $y$ divide into $n$ groups of $m$ quantities each. Each of these $n$ groups consists of the $m$ quantities $y$ that remain conjugate to one another when a particular one of the $n$ conjugate quantities $x$ is adjoined. For the equation of the $mn^{\mathrm{th}}$ degree that $y$ satisfies breaks up into $n$ equations of the $m^{\mathrm{th}}$ degree that are in a sense conjugate to one another. Indeed, if the group of quantities $y$ belonging to $x_k$ is denoted by $y_{1k},y_{2k},\ldots y_{mk}$, we have
\[
(y-y_{1k})(y-y_{2k})\cdots(y-y_{mk})=G(y,x_k),
\]
where $G(y,x)$ denotes a polynomial in $y$ and $x$ whose coefficients belong to the domain of rationality $(\R',\R'',\R''',\ldots)$. The equation
\[
\prod_k G(y,x_k)=0 \qquad (k=1,2,\ldots n)
\]
is therefore the equation of the $mn^{\mathrm{th}}$ degree by which the algebraic quantity $y$ is defined. If now, for an arbitrary series of integral algebraic quantities $y',y'',y''',\ldots y^{(r)}$ of the genus denoted by $y$, we form the $mn$ rows of conjugate quantities
\[
y'_{ik},\quad y''_{ik},\quad y'''_{ik},\quad \ldots\quad y^{(r)}_{ik}\qquad(i=1,2,\ldots m;\ k=1,2,\ldots n)
\]
and then in this system of quantities replace each of the $n$ rows
\[
y'_{1k},\quad y''_{1k},\quad y'''_{1k},\quad \ldots\quad y^{(r)}_{1k}\qquad(k=1,2,\ldots n)
\]
by the row of sums
\[
\sum_{i=1}^{i=m}y'_{ik},\quad \sum_{i=1}^{i=m}y''_{ik},\quad \sum_{i=1}^{i=m}y'''_{ik},\quad \ldots\quad \sum_{i=1}^{i=m}y^{(r)}_{ik}\qquad(k=1,2,\ldots n),
\]
all of which are quantities of the genus $x_k$, we get a system of $mn$ rows of $r$ elements each, with $n$ of the rows belonging one to each of the $n$ conjugate genera $x_1,x_2,\ldots x_n$. It follows that the discriminant of any $mn$ integral algebraic quantities of the genus $y$ can be represented as a homogeneous linear function of discriminants of the genus $x$ \emph{in such a way} that the coefficients are integral algebraic quantities. Thus each “invariant” of the genus $x$ is in a sense included among the “invariants” of the genus $y$, and in particular \emph{the discriminant of the genus $x$ is a divisor of the discriminant of the genus $y$ that contains it}. Since, further, every discriminant of any $mn$ quantities of the genus $y$ is divisible by the discriminant of the genus, it follows \emph{that the discriminant of a genus of algebraic quantities $x$ is a divisor of the discriminant
\Folio{27}%
of every equation (even a reducible one) with the property that the quantities of that genus $x$ can be expressed rationally in terms of one of its roots}.

\Unit{de10}

\begin{center} {\large\bfseries \S\ 10.}\par {\bfseries Systems of equations; their discriminants and their various resolvents.} \end{center}

The concept of the discriminant of a genus developed above has many uses in the theory of elimination, and one of the most important is to be mentioned briefly here. --- Let $F_1,F_2,\ldots F_n$ be homogeneous polynomials in the $n+1$ variables $x^0,x',x'',\ldots x^{(n)}$ that are complete expressions of degrees $r_1,r_2,\ldots r_n$. Then the system of equations
\[
F_1=0,\quad F_2=0,\quad \ldots\quad F_n=0
\]
defines the ratios of the $n+1$ quantities $x$ as algebraic functions of the coefficients of $F_1,F_2,\ldots F_n$. All these algebraic functions belong to a particular genus, and the discriminant of that genus is a polynomial in those coefficients with integer coefficients, which can also be defined in the following way, independently of the general discussion above. Let $F_0$ denote an arbitrary homogeneous function (a linear one, for example) of the $n+1$ quantities $x$ with indeterminate coefficients. The elimination resultant of the $n+1$ homogeneous equations
\[
F_1=0,\quad F_2=0,\quad \ldots\quad F_n=0,\quad |F_{gh}|=0\qquad(g,h=0,1,\ldots n)
\]
has a factor independent of the coefficients of the function $F_0$ that can aptly be called the discriminant of the system of functions $(F_1,F_2,\ldots F_n)$ or of the system of equations
\[
F_1=0,\quad F_2=0,\quad \ldots\quad F_n=0
\]
and that agrees exactly with the discriminant of the genus. Only its sign would still need to be specified separately.

The discriminant of the system of functions $(F_1,F_2,\ldots F_n)$ is irreducible, as I shall prove in another memoir. Its vanishing gives the necessary and sufficient condition for two systems of values satisfying the equations $F=0$ to become identical with one another.

I reserve the treatment of fully general systems of equations, which would take up too much room here, for a separate
\Folio{28}%
paper; but a sketch of the method and a statement of the main results must find a place here, since I shall have to refer to them in the following sections. A system of arbitrarily many algebraic equations for $z^0,z',z'',\ldots z^{(n-1)}$ whose coefficients belong to the domain of rationality $(\R',\R'',\R''',\ldots)$ defines algebraic relations between the quantities $z$ and $\R$. Finding and setting out these relations is the aim of the theory of elimination. The $m$ functions $G_1,G_2,\ldots G_m$ which, set equal to zero, form the equations are to be taken as polynomials in the $n$ quantities $z$, while their coefficients need only be rational (integral or fractional) functions of the quantities $\R$ with integer coefficients. There is to be no restriction on the number of functions, denoted by $m$; it may, as in the special case above --- the so-called general case --- be equal to $n$, that is, to the number of quantities $z$ to be determined, but it may also be greater or less than that number $n$. If the quantities $z$ are taken to vary without restriction, the equations $G=0$ impose a certain restriction on this variability, and characterizing it more closely may be called the task of elimination. But the indeterminacy of any indeterminate quantities $\R',\R'',\R''',\ldots$, or, if they are taken as variables, their unrestricted variability, is to be maintained. That is, we are to characterize only the restriction on the variability of the quantities $z$ that requires no restriction on the variability of the quantities $\R$. The distinction made precise here between the variables $z$ and those that occur among the quantities $\R$ is of the greatest importance. It involves no restriction on generality, but merely separates the various tasks that can be set in elimination according to what they ask for. (Cf. the distinction between the indeterminates $u$ and the variables $\R$ in the conclusions of \S\ 22.)

To free the functions $G$ from accidental features, we are to apply a general linear transformation to the quantities $z$, leaving its specialization open for later. If we denote the $n$ transformed variables by $x',x'',\ldots x^{(n)}$, we are now to introduce in place of $x^{(n)}$ a linear function
\[
u_1x'+u_2x''+\cdots+u_nx^{(n)}
\]
with indeterminate coefficients $u$, which we may denote by $x$%
\Folio{29}%
. In place of the $m$ equations $G=0$ we then have as many equations
\[
H_1=0,\quad H_2=0,\quad \ldots\quad H_m=0,
\]
in which $H_1,H_2,\ldots H_m$ are polynomials in $x,x',x'',\ldots x^{(n-1)}$ and their coefficients are rational functions of the quantities $u$ and $\R$. These coefficients can also be assumed to be \emph{integral} in $u_1,\ldots u_n$, since all we need to do to secure this is multiply by a power of $u_n$. Each of the functions $H$ can further be assumed free of any repeated factors. Finally, the greatest common divisor of all the functions $H$ can be taken out. Let it be
\[
F_1(x,x',x'',\ldots x^{(n-1)}),
\]
and let the quotient on dividing $H_\alpha$ by $F_1$ be $K_\alpha$. Then the system of equations $H=0$, apart from what the equation $F_1=0$ expresses, is equivalent to the system of equations $K=0$. If we now form two linear combinations of the latter $m$ equations
\[
U_1K_1+U_2K_2+\cdots+U_mK_m=0,
\qquad
V_1K_1+V_2K_2+\cdots+V_mK_m=0,
\]
expand the resultant from eliminating $x^{(n-1)}$ in products of powers of the indeterminates $U,V$, and set each coefficient equal to zero, we arrive at a system of equations for the $n-1$ quantities $x,x',x'',\ldots x^{(n-2)}$ that can be taken as our new starting point. We are accordingly to denote the greatest common divisor of all those coefficients of the resultant, after any repeated factors have been removed, by $F_2(x,x',x'',\ldots x^{(n-2)})$. By applying the procedure repeatedly we arrive, step by step, at a series of functions
\[
F_1(x,x',x'',\ldots x^{(n-1)}),\quad
F_2(x,x',x'',\ldots x^{(n-2)}),\quad \ldots\quad F_n(x),
\]
which, set equal to zero, form a system of equations equivalent to the original system $G=0$. The product equation
\[
F_1\cdot F_2\cdots F_n=0
\]
is the total resolvent of the system of equations $G=0$. Each partial resolvent $F_k=0$ represents an $(n-k)$-fold manifold singled out by the equations $G=0$ from the whole $n$-fold manifold $(z)$, hence a figure of $(n-k)$-fold extent. In general, then, an arbitrary system of equations $G=0$ can define a number of figures of every extent, points, lines, and so on, that is, a number of zero-fold, one-fold, two-fold, $\ldots$ $(n-1)$-fold manifolds $(z)$, \emph{simultaneously}.

\Folio{30}%
The functions $F_k$, considered as functions of $u_1,u_2,\ldots u_n$, can all be resolved into linear factors. Each linear factor of $F_k$, set equal to zero, gives the last $k$ quantities $x$, namely $x^{(n-k+1)},x^{(n-k+2)},\ldots x^{(n)}$, as algebraic functions of the first $n-k$ quantities $x',x'',\ldots x^{(n-k)}$. For such a linear factor has the form
\[
x-u_1\varphi'-u_2\varphi''-\cdots-u_n\varphi^{(n)},
\]
where $\varphi',\varphi'',\ldots\varphi^{(n)}$ denote algebraic functions of $x',x'',\ldots x^{(n-k)}$, and the first $n-k$ quantities $\varphi$ are identical, one by one, with the first $n-k$ quantities $x$ themselves. Thus, on substituting the value of $x$, we are left with the single sum
\[
u_{n-k+1}(x^{(n-k+1)}-\varphi^{(n-k+1)})+\cdots+u_n(x^{(n)}-\varphi^{(n)})
\]
which, when set equal to zero, represents, since the quantities $u$ are indeterminate, the system of $k$ equations
\[
x^{(n-k+1)}=\varphi^{(n-k+1)},\quad\ldots\quad x^{(n)}=\varphi^{(n)}
\]
and hence an $(n-k)$-fold manifold. Since the partial resolvent $F_k=0$ thus stands for a system of $k$ equations, we shall say that both the function $F_k$ and the equation $F_k=0$ are of the “\emph{$k$\textsuperscript{th} level}.”

We may imagine the individual functions $F_k$, viewed as functions of $x,x',\ldots x^{(n-k)}$, resolved into irreducible factors with due regard for the domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$. Each of these irreducible factors, and indeed any divisor $\Phi$ of the product $F_1F_2\ldots F_n$, when set equal to zero, represents the total resolvent of a certain system of equations. To find this system we take the divisor $\Phi$ singled out from that product and replace $x$ again by its value
\[
u_0x^0+u_1x'+\cdots+u_{n-1}x^{(n-1)}
\]
and then assign a number of definite sets of values to the quantities $u$. It is easy to see that $n+1$ such sets of values always suffice\Slp{k30a} for the resulting equations
\[
\Phi_1=0,\quad\Phi_2=0,\quad\ldots\quad\Phi_{n+1}=0
\]
to have $\Phi=0$ as their total resolvent. We thus arrive at the result
\begin{quote}
that the entire content of any divisor of the resolvent of a system of equations for $n$ quantities $z$ can be represented by a system of only $n+1$ equations, and consequently that any system of arbitrarily many equations can be replaced by one of only $n+1$ equations.
\end{quote}

\Folio{31}%
The degree of the resolvent of a system of equations is called the “order” of the system. The system of equations is called irreducible if its resolvent is irreducible. If the irreducible system of equations represents a figure extending in $(n-k)$ dimensions, it is impossible to express by a system of algebraic equations a mere \emph{part} of it that likewise has $(n-k)$ dimensions. Even for a resolvent $F_n=0$ that represents only isolated points of the $n$-fold manifold $(z)$, the concept of irreducibility retains its meaning relative to the chosen domain of rationality. Only the powers of irreducible resolvents have been left entirely out of consideration here, since the very method of forming the resolvent required us to remove repeated factors.

The part of the resolvent of any system of equations that represents an $(n-k)$-fold manifold $(z)$ expresses a relation between $n-k+1$ quantities $x$
\[
F_k(x,x',x'',\ldots x^{(n-k)})=0
\]
while the $n$ variables $z$ can be expressed rationally in terms of these $n-k+1$ quantities $x$ and the quantities $u$ and $\mathfrak{R}$. Moreover, we can assign the indeterminate quantities $u$ \emph{particular} values that still allow such a representation. If we denote the function $F_k$ for such particular values of the quantities $u$ by $\Phi$, then the equation $\Phi=0$ represents an $(n-k)$-fold manifold separated out from the $(n-k+1)$-fold manifold $x,x',x'',\ldots x^{(n-k)}$, to which the $(n-k)$-fold manifold separated out from the $n$-fold manifold $(z)$ is uniquely related. Thus any $m$-dimensional figure in a manifold of arbitrarily many dimensions can be made to correspond uniquely to one taken from a manifold of only $(m+1)$ dimensions.

Finally, one of the main results of the general theory of elimination deserves special emphasis. The concept of an algebraic quantity, which in \S~2 we associated with the study of a single equation, needs no extension whatever when we bring systems of equations within the scope of our inquiry. For if a number of quantities are defined jointly by any number of algebraic equations whose coefficients belong to the domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, then, as the theory of elimination shows, each one of the quantities so defined is an algebraic function of $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$ even in the \emph{narrower} sense of the word given in \S~2.

\Unit{de11}
\Folio{32}%

\begin{center}
{\large\bfseries \S~11.}\par
{\bfseries The special systems of equations defining conjugate algebraic quantities. \emph{Galois}'s algebraic principle.}
\end{center}

The general theory of elimination, as sketched in the preceding section, reveals the true source of the new light that \emph{Galois} shed on the theory of algebraic equations exactly half a century ago.

Let $c_1,c_2,\ldots c_n$ be quantities in the domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, and let
\[
(A)\qquad x^n-c_1x^{n-1}+c_2x^{n-2}-\cdots\pm c_n=0
\]
be an irreducible equation with roots $\xi_1,\xi_2,\ldots\xi_n$, which are therefore conjugate algebraic functions of the quantities $\mathfrak{R}$. Further, let
\[
\mathfrak{f}_1(x_1,x_2,\ldots x_n),\quad\mathfrak{f}_2(x_1,x_2,\ldots x_n),\quad\ldots\quad\mathfrak{f}_n(x_1,x_2,\ldots x_n)
\]
be the $n$ functions that the identity
\[
(x-x_1)(x-x_2)\ldots(x-x_n)=x^n-\mathfrak{f}_1x^{n-1}+\mathfrak{f}_2x^{n-2}-\cdots\pm\mathfrak{f}_n
\]
defines as the “elementary symmetric” functions of $x_1,x_2,\ldots x_n$. We can then regard the $n$ quantities $\xi$ as determined just as well by the system of $n$ equations
\[
(B)\qquad \mathfrak{f}_k(\xi_1,\xi_2,\ldots\xi_n)=c_k\qquad (k=1,2,\ldots n)
\]
as by the \emph{one} equation $(A)$, and it is this higher conception of what an algebraic equation determines that underlies \emph{Galois}'s treatment of algebraic equations, even if he did not state it outright. To see this we need only treat the special system of equations defining $n$ \emph{conjugate} algebraic quantities
\[
(C)\qquad \mathfrak{f}_k(x_1,x_2,\ldots x_n)=c_k\qquad(k=1,2,\ldots n)
\]
by the general method developed in the preceding section.

The system of equations
\[
(C)\qquad \mathfrak{f}_k(x_1,x_2,\ldots x_n)=c_k\qquad(k=1,2,\ldots n)
\]
can only have a resolvent of the $n$\textsuperscript{th} level, for we can deduce the following system from it as well
\[
(\overline{A})\qquad x_k^n-c_1x_k^{n-1}+c_2x_k^{n-2}-\cdots\pm c_n=0\qquad(k=1,2,\ldots n).
\]
It must be stressed, however, that the two systems of equations $(C)$ and $(\overline{A})$
\Folio{33}%
are by no means equivalent. The latter, of order $n^n$, contains the former, which is only of order $n!$.

Now if $F(x)=0$ denotes the resolvent of the system of equations $(C)$ and if
\[
x=u_1x_1+u_2x_2+\cdots+u_nx_n,
\]
then the coefficients of $F(x)$ are polynomials in the indeterminates $u_1,u_2,\ldots u_n$ and rational functions of the quantities $\mathfrak{R}$. Since the equations $(C)$ can be satisfied only by sets of values
\[
x_1=\xi_{r_1},\quad x_2=\xi_{r_2},\quad\ldots\quad x_n=\xi_{r_n}
\]
where $r_1,r_2,\ldots r_n$ denote certain permutations of the numbers $1,2,\ldots n$, $F(x)$ must equal the product, taken over all these permutations,
\[
\Pi(x-u_1\xi_{r_1}-u_2\xi_{r_2}-\cdots-u_n\xi_{r_n}).
\]
But if we add any equations whatever to the system $(C)$ and denote the resulting system by $(\overline{C})$, this new system, like the original one, can have only a resolvent of this same form
\[
\Pi(x-u_1\xi_{r_1}-u_2\xi_{r_2}-\cdots-u_n\xi_{r_n})=0.
\]
Thus, whatever equations may hold for $x_1,x_2,\ldots x_n$, provided only that we can deduce $n$ equations $(C)$ from them, the resolvent must always be of the kind indicated. Let us now denote by
\[
G(x,\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)=0
\]
the \emph{Galois} equation whose $n!$ roots are represented by
\[
x=u_1x_{i_1}+u_2x_{i_2}+\cdots+u_nx_{i_n}
\]
for all $n!$ permutations $i_1,i_2,\ldots i_n$. Then the coefficients of the function $G$ of $x,\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ are polynomials in $u_1,u_2,\ldots u_n$ with integer coefficients. One of the irreducible factors of $G(x,c_1,c_2,\ldots c_n)$, set equal to zero, must therefore represent the resolvent of the system of equations $(\overline{C})$. Such a factor is thus a polynomial in $x$ and the indeterminates $u_1,u_2,\ldots u_n$ with coefficients in the domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$. Let us denote it by
\[
g(x,u_1,u_2,\ldots u_n).
\]
Then, in the notation introduced above, we have
\[
g(x,u_1,u_2,\ldots u_n)=\Pi(x-u_1\xi_{r_1}-u_2\xi_{r_2}-\cdots-u_n\xi_{r_n}),
\]
or if we arrange the linear factors of the product --- instead of according to $u_1,u_2,\ldots u_n$ ---
\Folio{34}%
according to $\xi_1,\xi_2,\ldots\xi_n$,
\[
g(x,u_1,u_2,\ldots u_n)=\Pi(x-u_{r_1}\xi_1-u_{r_2}\xi_2-\cdots-u_{r_n}\xi_n).
\]
It follows that
\begin{quote}
$g(x,u_1,u_2,\ldots u_n)$, considered as a function of the indeterminates $u_1,u_2,\ldots u_n$, remains unchanged under certain permutations denoted by $r_1,r_2,\ldots r_n$,
\end{quote}
\noindent and thus, starting from any \emph{particular} equation $(A)$, we arrive at general functions of $n$ indeterminate quantities that have the property of retaining their value unchanged under certain permutations of these quantities. Here lies the great importance of \emph{Galois}'s algebraic principle of taking as the basis of the inquiry, in place of a single equation, the \emph{system of equations} that defines the conjugate roots simultaneously. \emph{Galois} himself saw clearly that his new way of looking at algebraic equations makes it possible to abstract from any single equation with quite particular coefficients, for instance from any numerical equation, the only properties\footnote{In a later paper I shall set out in full the conditions under which the properties of algebraic equations that follow from \emph{Galois}'s principle, and which I call “affects,” are in fact the only ones.} essential to algebraic theory. He gave a full account of this method, which leads to true understanding, by showing that in what he called the “group of substitutions” each particular equation has a property independent of the numerical values of the coefficients or roots. It seems to me, though, that \emph{Galois}'s theory still admits of further \emph{formal} development through the slight modification introduced here, in which the abstract substitutions and their groups give way to the concrete functions that remain unchanged under a group of permutations.

\Unit{de12}

\begin{center}
{\large\bfseries \S~12.}\par
{\bfseries The genera of rational functions of several indeterminate quantities.}
\end{center}

Now that we have seen how \emph{Galois}'s principle gives us, for each particular algebraic equation, a polynomial in $n$ indeterminates $u$ characteristic of that equation, we can take these functions themselves
\Folio{35}%
as our starting point. If we put $x_1,x_2,\ldots x_n$ in place of the indeterminates $u_1,u_2,\ldots u_n$, we have, then, to investigate the changes that polynomials in the $n$ indeterminate quantities $x$ undergo when we permute the quantities $x$ in them in every possible way. But this inquiry finds its natural place in the arithmetical theory of algebraic quantities as soon as we regard the polynomials in $x_1,x_2,\ldots x_n$ as algebraic functions of the $n$ elementary symmetric functions $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$, and this, then, is the point at which \emph{Galois}'s results fit into the general theory.

If we take the $n$ functions $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ in place of $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$, so that $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)$ denotes the domain of rationality, then every rational function of $x_1,x_2,\ldots x_n$ is an algebraic function arising from the domain and as such belongs to a definite genus, which we shall now call simply a “\emph{genus of functions of $x_1,x_2,\ldots x_n$}”\footnote{See my paper in the Monatsbericht for March 1879, mentioned several times already, from which I have also taken several passages here word for word.}. We shall extend the concept “conjugate,” as well as that of order, to these genera of functions, and in the case of \emph{polynomials} in $x_1,x_2,\ldots x_n$ we can also apply the concept of “species.”

Each of the individual quantities $x$ represents a genus of the $n$\textsuperscript{th} order. The linear function
\[
u_1x_1+u_2x_2+\cdots+u_nx_n
\]
with indeterminate coefficients $u$ represents the “\emph{Galois} genus,” which is of order $n!$ and contains all the other genera under it. The orders of the individual genera are therefore divisors of $n!$. If we denote a genus by $\mathfrak{g}$, its order by $\varrho$ and the quotient $\frac{n!}{\varrho}$ by $r$, then $r$ is the number of “\emph{permutations of the genus $\mathfrak{g}$},” that is, the number of \emph{those permutations of $x_1,x_2,\ldots x_n$} that leave a function of the genus $\mathfrak{g}$ unchanged. If the genus $\mathfrak{g}$ is contained under the genus $\mathfrak{g}'$, then $\varrho$ divides $\varrho'$, so that $r'$, the number of permutations of $\mathfrak{g}'$, divides the number $r$ of permutations of $\mathfrak{g}$, and evidently the former permutations themselves are included among the latter.

\Folio{36}%
The genera divide into “\emph{proper}” genera of functions of $n$ quantities and “\emph{improper}” ones, according as the equation $x^n-\mathfrak{f}_1x^{n-1}+\mathfrak{f}_2x^{n-2}-\cdots\pm\mathfrak{f}_n=0$ remains irreducible or becomes reducible on adjoining them. The improper genera can therefore be reduced to genera of functions of fewer than $n$ quantities.

If we adjoin the functions belonging to a \emph{proper} genus $\mathfrak{g}$ to the symmetric functions and accordingly fix the extended domain $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n,\mathfrak{g})$ in place of the domain of rationality $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)$, we change the algebraic character of the algebraic function defined by the equation
\[
x^n-\mathfrak{f}_1x^{n-1}+\mathfrak{f}_2x^{n-2}-\cdots\pm\mathfrak{f}_n=0
\]
and it thereby enters a special “class” of algebraic quantities. The classes of algebraic functions thus defined comprise the individual genera. If we extend the concepts of genus and class from algebraic functions to the equations they satisfy, then, once we have fixed a domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, all those irreducible equations $\Phi(x)=0$ that arise from one another by rational substitution for $x$ belong to one and the same genus, and all those for which those functions of the roots that belong to a definite genus $\mathfrak{g}$ belong also to the fixed domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ belong to the same class. The class of algebraic quantities and equations thus depends, like the genus and the order, on the domain of rationality we adopt. But once this domain is fixed, the class is characterized by a special, \emph{essential} property of the equation that persists under all rational transformations of $x$. To distinguish it from the other properties of the equation I therefore call it the “\emph{affect}” of the equation, borrowing an expression from \emph{Jacobi}, though he used it in a different sense. An irreducible equation
\[
(A)\qquad x^n-c_1x^{n-1}+c_2x^{n-2}-\cdots\pm c_n=0,
\]
whose coefficients $c$ belong to the domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, thus has a special affect if a definite genus of functions of its roots, which we shall call the “affect genus,” likewise belongs to the fixed domain of rationality. The group of permutations of the affect genus is \emph{Galois}'s “group of the equation.” If
\Folio{37}%
the affect genus is represented by $\mathfrak{g}(x_1,x_2,\ldots x_n)$, then it is the system of $n+1$ equations
\[
(\overline{B})\qquad \mathfrak{g}(\xi_1,\xi_2,\ldots\xi_n)=c_0,\quad\mathfrak{f}_k(\xi_1,\xi_2,\ldots\xi_n)=c_k\qquad(k=1,2,\ldots n),
\]
that takes the place of the single equation $(A)$ according to \emph{Galois}'s principle. And if we take $x_1,x_2,\ldots x_n$ as the unknowns of a system of equations, then the system of $n+1$ equations
\[
(\overline{C})\qquad \mathfrak{g}(x_1,x_2,\ldots x_n)=c_0,\quad\mathfrak{f}_k(x_1,x_2,\ldots x_n)=c_k\qquad(k=1,2,\ldots n)
\]
is such that it is satisfied only by the $r$ sets of values
\[
x_1=\xi_{r_1},\quad x_2=\xi_{r_2},\quad\ldots\quad x_n=\xi_{r_n}
\]
characterized by the $r$ permutations $(r_1,r_2,\ldots r_n)$ of the genus $\mathfrak{g}$. It is therefore of order $r$ and forms the irreducible part of the system of equations denoted above by $(C)$
\[
\mathfrak{f}_k(x_1,x_2,\ldots x_n)=c_k\qquad(k=1,2,\ldots n),
\]
which is of order $n!$. We shall also call the number $r$ the order of the affect and of the class it determines. Accordingly,
\begin{quote}
always assuming a fixed domain of rationality, an algebraic quantity of the $n$\textsuperscript{th} order and the equation that defines it belong to a definite class of order $r$ if the system of equations that defines the $n$ conjugate algebraic quantities simultaneously is of order $r$ and can be represented by $n+1$ equations $(\overline{C})$, the first of which contains a function of a special genus that determines the class, while each of the remaining $n$ contains just one of the elementary symmetric functions.
\end{quote}
\noindent As we have seen, every irreducible part of a system of equations defining $n$ conjugate algebraic quantities can be represented by $n+1$ equations and, except when the order is $n!$, by no fewer. This falls under the general theorem stated in the preceding section for arbitrary systems of equations. But a most remarkable peculiarity of these $n+1$ equations is that they can be put in what we might call the “separated form” $(\overline{C})$, in which one side of each equation contains only polynomials in the unknowns with integer coefficients, independent of the given quantities $\mathfrak{R}$,
\Folio{38}%
and the other side only rational functions of the quantities $\mathfrak{R}$.

This peculiar “separated form” of the equations $(\overline{C})$ gives us the best starting point for explaining the difference in principle between \emph{Abel}'s and \emph{Galois}'s ways of treating algebraic equations. For \emph{Abel} stops at the rational functions $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$ given by the particular equation or to be found from it, which make up the right-hand side of the system $(\overline{C})$, whereas \emph{Galois}, at least implicitly in setting up the group, abstracts from the particular equation problem the functions on the left-hand side of the system $(\overline{C})$, the only ones of theoretical importance. Admittedly, it is precisely this complete abstraction that causes \emph{Galois} to miss one of the most interesting problems that \emph{Abel} encounters, and also treats, in the theory of the algebraic equation. It is the problem of constructing all equations of a given class for a given domain of rationality, and one reason I want to examine it more closely here is that it brings out so clearly the arithmetical nature of algebraic questions.

If, as above, $\mathfrak{g}$ denotes a function of a genus of the $\varrho$\textsuperscript{th} order, then $\mathfrak{g}$ and the elementary symmetric functions $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ satisfy an equation
\[
\Phi(\mathfrak{g},\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)=0,
\]
where $\Phi$ is a polynomial in the $n+1$ quantities $\mathfrak{g},\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ with integer coefficients, of degree $\varrho$ in $\mathfrak{g}$. Now, if there are to be equations of a class determined by the genus $\mathfrak{g}$ for a domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, there must exist $n+1$ rational functions of the quantities $\mathfrak{R}$
\[
\varphi_0,\quad\varphi_1,\quad\varphi_2,\quad\ldots\quad\varphi_n
\]
for which the equation
\[
\Phi(\varphi_0,\varphi_1,\varphi_2,\ldots\varphi_n)=0
\]
holds. The problem of constructing all equations with a given affect is thus entirely arithmetical in nature. It is what is called a Diophantine problem for the given domain of rationality, one that admittedly seems as difficult as it is interesting. So far as I know, even in the simplest case, where $\mathfrak{g}$ denotes an alternating function, the problem has yet to be solved for general $n$. In this case
\Folio{39}%
the degree of $\Phi$ in $\mathfrak{g}$ is as small as possible, only \emph{two}. Yet the difficulty of the problem seems not to grow with the degree. For in the case where $\mathfrak{g}$ represents a cyclic function and the degree is therefore as large as possible, I gave the solution as early as my communication of June 1853 cited above. At that time, to be sure, for general domains of rationality I still had to exclude the case where $n$ is a power of \emph{two}, but I later settled this case too and found in the process that for $n=8,16,32,\ldots$ the problem does in fact have quite a different character than for the other numbers $n$.

Since the polynomials $x_1,x_2,\ldots x_n$ can be regarded as algebraic functions of $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ and as such form the very genera that served to define the genera of functions, it must be possible, by \S~6, to represent all the polynomials belonging to a genus, which thus form the principal species, linearly in terms of a definite number of elements. As I already mentioned in \S~7, the number that suffices in this case is no greater than the order of the genus. I first presented this fundamental theorem in my university lectures in the winter of 1870/71 and will give a brief account here of the argument I gave then.

We can represent the fundamental system of the \emph{Galois} genus by the $n!$ elements
\[
x_1^{h_1}x_2^{h_2}\ldots x_{n-1}^{h_{n-1}}\qquad(h_k=0,1,\ldots n-k;\ k=1,2,\ldots n-1).
\]
I first proved this in my paper “Ueber die verschiedenen \emph{Sturm}schen Reihen” in the Monatsbericht of the Berlin Academy for Feb.~1873, already cited above. For the product
\[
(x-x_k)(x-x_{k+1})\ldots(x-x_n)
\]
is, for each of the $n$ values $k=1,2,\ldots n$, a polynomial in $x$ of the $(n-k+1)$\textsuperscript{th} degree, whose coefficients are polynomials, with integer coefficients, in
\[
x_1,\quad x_2,\quad\ldots\quad x_{k-1};\qquad \mathfrak{f}_1,\quad\mathfrak{f}_2,\quad\ldots\quad\mathfrak{f}_n
\]
and hence, when set equal to zero, gives an equation for $x_k$. With its aid we can express every power of $x_k$ higher than the $(n-k)$\textsuperscript{th} in terms of lower powers in such a way that the coefficients are polynomials in $x_1,x_2,\ldots x_{k-1}$ and $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ with integer coefficients. Proceeding in this way successively for $k=n,n-1,n-2,\ldots$, we can reduce any function with integer coefficients
\Folio{40}%
of $x_1,x_2,\ldots x_n$ to one of degree only $n-k$ in each $x_k$, whose coefficients are polynomials, with integer coefficients, in the elementary symmetric functions $\mathfrak{f}$. Such a “reduced form” of a polynomial in $x_1,x_2,\ldots x_n$ is evidently completely determined\Slp{k40a} and is precisely its representation by the fundamental system just given for the \emph{Galois} genus. This also shows in the simplest, most natural way that every symmetric polynomial in $x_1,x_2,\ldots x_n$ can be represented as a polynomial in $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ with integer coefficients.

Imagine the above elements of a fundamental system of the \emph{Galois} genus arranged in order of dimension, with those of the same dimension gathered into a group, and denote them in turn by $\gamma',\gamma'',\gamma''',\ldots$. From them we can form corresponding polynomials of a given genus, $\mathfrak{g}',\mathfrak{g}'',\mathfrak{g}''',\ldots$, by adding together all the distinct functions that arise from an element $\gamma$ under the $r$ permutations of the genus. Clearly we can then represent every polynomial of the genus $\mathfrak{g}$ as a linear function of $\mathfrak{g}',\mathfrak{g}'',\mathfrak{g}''',\ldots$ whose coefficients are polynomials in $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ with integer coefficients. The $n!$ elements thus form a fundamental system of the genus $\mathfrak{g}$ in the full sense of the word. But we shall now show that all these $n!$ elements can be represented linearly in terms of just $\varrho$ of them if we admit as coefficients polynomials in $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ with rational numerical coefficients, that is, including fractional ones. Thus, for a fundamental system in this slightly restricted sense of the word, we need no more elements than the order $\varrho$ of the genus (cf. the beginning of \S~7).

In any representation of a function $\mathfrak{g}$ in terms of the functions $\gamma$
\[
(\Gamma)\qquad \mathfrak{g}^{(k)}=\varphi'_k\gamma'+\varphi''_k\gamma''+\varphi'''_k\gamma'''+\cdots,
\]
where $\varphi'_k,\varphi''_k,\varphi'''_k,\ldots$ are polynomials in $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ with integer coefficients, the only functions $\gamma$ that can occur are those of the group represented by $\mathfrak{g}$ itself or of earlier groups. If we add together all the equations $(\Gamma)$ that arise from it under the $r$ permutations of the genus, we get an equation
\[
(G)\qquad r\mathfrak{g}^{(k)}=m'\varphi'_k\mathfrak{g}'+m''\varphi''_k\mathfrak{g}''+m'''\varphi'''_k\mathfrak{g}'''+\cdots,
\]
in which $m',m'',m''',\ldots$ are integers, each a divisor of $r$,
\Folio{41}%
since $\Sigma\gamma$, when the sum extends over all $r$ permutations, gives the corresponding function $\mathfrak{g}$ several times over. Equation $(G)$ shows that all those functions $\mathfrak{g}^{(k)}$ whose representation $(\Gamma)$ in terms of the elements $\gamma$ involves only elements of earlier groups at the same time reduce to linear functions of \emph{elements of the genus} $\mathfrak{g}$ in those earlier groups. The coefficients of these linear functions are polynomials in $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ with rational numerical coefficients. We may therefore omit all the elements $\mathfrak{g}$ that can be reduced in the way indicated. There remain only those functions $\mathfrak{g}^{(k)}$ whose representation $(\Gamma)$ also contains elements $\gamma$ of the same group as the function $\mathfrak{g}$ represented, and these with integer coefficients. If we denote these linear aggregates of elements $\gamma$ of the highest dimension, which have only integer coefficients, by $\Gamma^{(k)}$, then $\mathfrak{g}^{(k)}-\Gamma^{(k)}$ is a function whose representation in terms of the elements $\gamma$ contains only elements of lower dimension. Now take the individual functions $\mathfrak{g}^{(k)}$ belonging to one and the same group in any order. If one of the aggregates $\Gamma^{(k)}$ can be represented linearly in terms of the aggregates $\Gamma^{(k-1)},\Gamma^{(k-2)},\ldots$ of preceding elements $\mathfrak{g}^{(k-1)},\mathfrak{g}^{(k-2)},\ldots$, then the element $\mathfrak{g}^{(k)}$ itself can be expressed as a linear function of preceding elements $\mathfrak{g}^{(k-1)},\mathfrak{g}^{(k-2)},\ldots$. For if
\[
\Gamma^{(k)}=c'\Gamma^{(k-1)}+c''\Gamma^{(k-2)}+\cdots,
\]
we have
\[
\begin{aligned}\mathfrak{g}^{(k)}&=c'\mathfrak{g}^{(k-1)}+c''\mathfrak{g}^{(k-2)}+\cdots+(\mathfrak{g}^{(k)}-\Gamma^{(k)})\\&\quad-c'(\mathfrak{g}^{(k-1)}-\Gamma^{(k-1)})-c''(\mathfrak{g}^{(k-2)}-\Gamma^{(k-2)})-\cdots,\end{aligned}
\]
and the entire second part on the right of this equation, like each individual term $\mathfrak{g}-\Gamma$, contains in its representation by the elements $\gamma$ only elements of lower dimension than $\mathfrak{g}^{(k)}$. Hence, as a function of the genus $\mathfrak{g}$, it satisfies the very conditions under which, as we showed above, such a function can be represented linearly in terms of elements $\mathfrak{g}$ of lower dimension belonging to the genus. Once we omit all those elements $\mathfrak{g}^{(k)}$ whose corresponding aggregates $\Gamma^{(k)}$ can be expressed linearly in terms of the aggregates of earlier elements, there remain only elements
\[
\mathfrak{g}_1,\quad\mathfrak{g}_2,\quad\mathfrak{g}_3,\ldots
\]
that are linearly independent of one another in the sense that no relation
\[
\psi_1\mathfrak{g}_1+\psi_2\mathfrak{g}_2+\psi_3\mathfrak{g}_3+\cdots=0
\]
\Folio{42}%
can hold in which $\psi_1,\psi_2,\psi_3,\ldots$ are polynomials in $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$. For even among the corresponding aggregates of highest dimension $\Gamma_1,\Gamma_2,\Gamma_3,\ldots$ no linear relation with coefficients $\psi$ can hold. The number of functions $\mathfrak{g}$ left must therefore be exactly $\varrho$, since this is the number of linearly independent functions of the genus $\mathfrak{g}$.

If we denote the discriminant of the genus designated by $x_k$, namely the product
\[
\Pi(x_i-x_k)\qquad (i,k=1,2,\ldots n;\ i\gtrless k)
\]
by $\mathfrak{D}$, then the discriminant of the \emph{Galois} genus is $\mathfrak{D}^{\frac12 n!}$. By \S~8, therefore, the discriminant of every other genus, too, is a power of $\mathfrak{D}$. For every such genus is contained under the \emph{Galois} genus. Its discriminant must therefore divide a power of $\mathfrak{D}$ and hence, since $\mathfrak{D}$ is irreducible in the domain of rationality $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n)$, must itself be a power of $\mathfrak{D}$.

Let $\mathfrak{g}_1,\mathfrak{g}_2,\mathfrak{g}_3,\ldots$ be polynomials in $x_1,x_2,\ldots x_n$ with integer coefficients, belonging to the genus $\mathfrak{g}$ and forming a fundamental system of that genus in the sense specified above. Then by \S~8 the discriminant of the equation satisfied by
\[
u_1\mathfrak{g}_1+u_2\mathfrak{g}_2+u_3\mathfrak{g}_3+\cdots
\]
can contain no factor independent of the indeterminate quantities $u$ except one that divides a power of the discriminant of the genus $\mathfrak{g}$. Hence, if we expand that discriminant in products of powers of the indeterminate quantities $u$, the greatest common divisor of all the coefficients in the expansion can only be a power of $\mathfrak{D}$. It follows that for any given values of $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$, provided only that $\mathfrak{D}$ does not vanish for these values, we can always find infinitely many particular functions of each genus $\mathfrak{g}$ all of whose conjugates are distinct from one another, and in terms of which, therefore, every other function of the same genus can be expressed rationally.

\Unit{de13}

\begin{center}
{\large\bfseries \S~13.}\par
{\bfseries Establishing the arithmetical existence of algebraic quantities.}
\end{center}

The property of the genera of algebraic functions of $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ developed at the close of the preceding section provides the main foundation for a proof, modeled on \emph{Gauss}'s proof of 1815,
\Folio{43}%
of the existence of the roots of algebraic equations. I presented this proof as early as the winter of 1870/71 in my course at the university here, and ever since then I have given it in almost the same way in my lectures on the theory of algebraic equations. --- The proof rests on “improper” genera of functions, which arise when, given a genus $\mathfrak{g}(x_1,x_2,\ldots x_h)$ with $h<\frac12 n$, we form a new one represented by
\[
(z-\mathfrak{g}(x_1,x_2,\ldots x_h))(z-\mathfrak{g}(x_{h+1},x_{h+2},\ldots x_{2h})).
\]
For if we take in succession $h=1,2,4,\ldots 2^\nu$ and denote the corresponding genera by $\mathfrak{g}_0,\mathfrak{g}_1,\mathfrak{g}_2,\ldots\mathfrak{g}_\nu$, then the number giving the order of the genus $\mathfrak{g}_\mu$ contains exactly the $(\nu-\mu)$\textsuperscript{th} power of $2$ if the number $n$ contains no higher power than the $\nu$\textsuperscript{th} power of $2$. The order of $\mathfrak{g}_\nu$ is therefore odd. Further, $\mathfrak{g}_{\mu-1}$ is a root of a quadratic equation whose coefficients belong to the genus $\mathfrak{g}_\mu$, so that
\[
\mathfrak{g}_{\mu-1}=\varphi(\mathfrak{g}_\mu)+\sqrt{\psi(\mathfrak{g}_\mu)}.
\]
Here $\varphi$ and $\psi$ denote polynomials in $\mathfrak{g}_\mu$ whose coefficients are rational functions of $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$. The only denominator that can occur in them is the discriminant of the equation satisfied by the particular function $\mathfrak{g}_\mu$ chosen to represent the genus, or a divisor of that discriminant. The chain of these equations for $\mu=1,2,\ldots\nu$ thus gives $\mathfrak{g}_0$, or $x_1$, which we can take in its place, as an explicit integral algebraic function of $\mathfrak{g}_\nu$ and $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ containing only square roots, divided by a polynomial in $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ that can only be a divisor of the product of certain discriminants. If we denote this product by $\mathfrak{p}$, there is therefore an algebraic function $\theta(y)$ that can be formed from polynomials in $y,\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ with integer coefficients by means of square roots alone, and that gives $\mathfrak{p}x_1$ when we take $y=\mathfrak{g}_\nu$ in it. The algebraic function $\theta(y)$ is of order $2^\nu$. Hence there is an equation $\mathfrak{P}(x,y)=0$ of degree $2^\nu$ satisfied by the value $x=\frac{\theta(y)}{\mathfrak{p}}$, and, if the coefficient of the highest power of $x$ is one, its remaining coefficients are all polynomials in $y,\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ divided by powers of $\mathfrak{p}$. Now
\[
\underset{h}{\Pi}(x-x_h)=\mathfrak{P}(x,\mathfrak{g}_\nu)\qquad(h=1,2,3,\ldots 2^\nu)
\]
and consequently
\[
\mathfrak{F}(x)=\mathfrak{P}(x,\mathfrak{g}_\nu)\mathfrak{Q}(x,\mathfrak{g}_\nu),
\]
\Folio{44}%
where $\mathfrak{Q}$, just like $\mathfrak{P}$, denotes a polynomial in $x,\mathfrak{g}_\nu$ whose coefficients are rational functions of the quantities $\mathfrak{f}$ with only powers of $\mathfrak{p}$ in the denominator. If, then, $\mathfrak{G}(y)=0$ is the equation defining $\mathfrak{g}_\nu$ as an algebraic function of the quantities $\mathfrak{f}$, there must be an identity
\[
\mathfrak{F}(x)=\mathfrak{P}(x,y)\mathfrak{Q}(x,y)+\mathfrak{G}(y)\mathfrak{R}(x,y)
\]
in which $\mathfrak{R}(x,y)$ too denotes a function of the same kind as $\mathfrak{P}$ and $\mathfrak{Q}$. If we put $x=\frac{\theta(y)}{\mathfrak{p}}$ here, then $\mathfrak{P}(x,y)=0$, and we get the following identity, that is, an equation that holds for every value whatever of $y$,
\[
\mathfrak{F}\left(\frac{\theta(y)}{\mathfrak{p}}\right)=\mathfrak{G}(y)\,\mathfrak{R}\left(\frac{\theta(y)}{\mathfrak{p}},y\right),
\]
which shows that the equation $\mathfrak{F}(x)=0$ is satisfied by the algebraic quantity $\frac{\theta(y)}{\mathfrak{p}}$ if $y$ satisfies the equation $\mathfrak{G}(y)=0$ and $\mathfrak{p}$ does not vanish. Now what alone makes this last inference possible is the fact proved at the end of the preceding section. For values of $\mathfrak{f}_1,\mathfrak{f}_2,\ldots\mathfrak{f}_n$ for which the discriminant of the equation $\mathfrak{F}(x)=0$ differs from zero, the functions $\mathfrak{g}_1,\mathfrak{g}_2,\ldots\mathfrak{g}_\nu$ can always be chosen so that each of the discriminants in question, and thus also their product $\mathfrak{p}$, has a value different from zero. It follows that every equation is satisfied by an explicit algebraic function, containing only square roots, of a quantity $y$ that is itself a root of an equation of odd degree.

It deserves emphasis that this argument, like the paper of \emph{Gauss} of 1815 cited above, sets forth a much more \emph{specific} kind of existence for algebraic quantities than any of the other methods of proof. The difference stands out especially clearly if we analyze more closely the concept of the real roots of algebraic equations, assumed above for equations of odd degree, as I have regularly done in my university lectures. And I intend to publish this analysis too at the next opportunity. The proof given here establishes, in the true sense of the word, the \emph{arithmetical} existence of algebraic quantities and hence fits perfectly into the systematic account I have tried to give in the present work.

\Unit{de14}
\Folio{45}%
\begin{center}
\textbf{Part II.}
\end{center}

\begin{center}
\textbf{\S~14.}
\par
\textbf{The greatest common divisors of integral algebraic quantities.}
\end{center}

The concept of divisibility comes directly with that of integral algebraic quantities (cf. \S~5). An integral algebraic quantity $x$ is divisible by another $x'$ if the quotient on dividing $x$ by $x'$ is again an integral algebraic quantity. Here we take the divisor $x'$ as given. But the other question too, how to find or exhibit the divisors of given algebraic quantities, is very easy to treat. In fact, we need only adjoin to the algebraic quantities of a given species or kind $\mathfrak{S}$ \emph{linear functions of them with indeterminate coefficients} to exhibit explicitly, without any symbolism or any of the means of abstraction, the greatest common divisors of any two algebraic quantities in the whole species $\mathfrak{S}$. For if $u',u'',\ldots$ denote indeterminate quantities and $x,x',x'',\ldots$ integral algebraic quantities of a given species $\mathfrak{S}$, the product
\[
\Pi(x+u'x'+u''x''+\cdots),
\]
taken over all conjugate values, which we may also, in the usual terminology, call the “norm” of $x+u'x'+u''x''+\cdots$ and accordingly denote by
\[
\mathrm{Nm}(x+u'x'+u''x''+\cdots)
\]
is a polynomial in the quantities $u$ whose coefficients are integral rational quantities of the domain. Let us for the moment leave aside --- as we may without loss of generality --- the case in which the quantities $\mathfrak{R}$ are not all independent of one another, and so assume a natural domain of rationality. The concept of the greatest common divisor of all these coefficients is then justified at once, since the coefficients are now simply integers or polynomials in independent variables with integer coefficients. We may also characterize this very same divisor as the greatest divisor of the norm of $x+u'x'+u''x''+\cdots$ independent of the indeterminates $u$, and what remains of the norm after we remove this divisor is a
\Folio{46}%
polynomial in $u',u'',\ldots$ whose coefficients are integral rational quantities of the domain and do not all have one and the same divisor in common. If, following \emph{Gauss}, we call this polynomial, though it is not homogeneous, a “\emph{primitive form of degree $n$ in $u',u'',\ldots$}” that can be resolved into linear factors and whose “\emph{derived form}” is the norm of $x+u'x'+u''x''+\cdots$, and if we denote it by
\[
\mathrm{Fm}(x+u'x'+u''x''+\cdots),
\]
then by definition the “norm” and the “form” satisfy a relation
\[
P\mathbin{.}\mathrm{Fm}(x+u'x'+u''x''+\cdots)=\mathrm{Nm}(x+u'x'+u''x''+\cdots),
\]
in which $P$ is an integral rational quantity of the domain. With this understood, we can represent “\emph{the greatest common divisor}” of any number of integral algebraic quantities $x,x',x'',\ldots$ completely by the fraction
\[
\frac{x+u'x'+u''x''+\cdots}{\mathrm{Fm}(x+u'x'+u''x''+\cdots)}
\]
since every linear function $x+v'x'+v''x''+\cdots$ with arbitrary coefficients $v$ is divisible by this fraction, whereas the quotient can no longer have any such fraction as a divisor. To see the first point, we need only form the equation satisfied by the quotient
\[
\frac{x+v'x'+v''x''+\cdots}{x+u'x'+u''x''+\cdots}\mathbin{.}\mathrm{Fm}(x+u'x'+u''x''+\cdots)
\]
that is, if we denote this quotient by $Q(x,x',x'',\ldots)$, the equation
\[
\mathrm{Nm}(X-Q(x,x',x'',\ldots))=0,
\]
in which $X$ is the unknown. For if, to shorten the notation, we put first
\[
\mathrm{Fm}(x+u'x'+u''x''+\cdots)=F
\]
and then
\[
X-F=w,\quad u'X-v'F=w',\quad u''X-v''F=w'',\ldots
\]
the norm on the left of the equation takes the form
\[
\frac{\mathrm{Fm}(wx+w'x'+w''x''+\cdots)}{\mathrm{Fm}(x+u'x'+u''x''+\cdots)},
\]
and it is now evident that this expression is a polynomial in the quantities
\Folio{47}%
$X,\ \mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\allowbreak{}\ldots,\allowbreak{}\ u',u'',\ldots v',v'',\ldots$ with integer coefficients. Moreover, the coefficient of the highest power of $X$ is one, so that, when we equate the expression to zero, its roots are \emph{integral} algebraic quantities.\Slp{k47a} As for the second point, that the quotient denoted by $Q(x,x',x'',\ldots)$ cannot still be divisible by a fraction
\[
\frac{x_1+u_1'x_1'+u_1''x_1''+\cdots}{\mathrm{Fm}(x_1+u_1'x_1'+u_1''x_1''+\cdots)}
\]
we see this at once on taking the norm after division. For if
\[
P_1\mathbin{.}\mathrm{Fm}(x_1+u_1'x_1'+u_1''x_1''+\cdots)=\mathrm{Nm}(x_1+u_1'x_1'+u_1''x_1''+\cdots)
\]
this norm is equal to
\[
\frac{1}{P_1}\mathrm{Fm}(x+v'x'+v''x''+\cdots)\mathbin{.}\bigl(\mathrm{Fm}(x+u'x'+u''x''+\cdots)\mathbin{.}\mathrm{Fm}(x_1+u_1'x_1'+u_1''x_1''+\cdots)\bigr)^{n-1},
\]
and is therefore integral only if $P_1=1$.

There can be no objection to representing the divisors of integral algebraic quantities as fractions, for even in elementary arithmetic we extend the original idea of division from integers to fractions. I first used \emph{complex} fractional numbers as moduli or divisors in \S~6 of my doctoral dissertation “De unitatibus complexis” (Berlin 1845), exactly as they were used a few years later in \emph{Kummer}’s definition of ideal numbers (cf. the note in \S~19), and they have been of substantial service in particular in the \emph{exponents} of the units. But it was only much later, in passing from complex numbers to decomposable forms (cf. \S~19), that I was led to combine the device of fractional divisors with that “methodical device of indeterminate coefficients,” to strip away all the pointless and sometimes confusing details peculiar to the special cases. And then the divisors of integral algebraic quantities did indeed appear in a simple, clear, natural form, in which, for the special case of ordinary numbers, that is, for $\mathfrak{R}=1$, a single concrete algebraic structure unites all the abstract properties used both in \emph{Kummer}’s characterization of ideal numbers and in \emph{Dedekind}’s definition of “ideals.” The reason for this success is simply that these divisors extend the range of the algebraic quantities from which we start far enough to give full scope once again to the simple laws of divisibility that hold for
\Folio{48}%
integers and for polynomials in variables and that undergo modification when we pass to integral algebraic quantities. Thus in introducing these divisors I have taken a course that differs in principle from the methods used so far. What underlies it is the “\emph{principle of associating new systems of quantities with the given genus and species of algebraic quantities}”\footnote{Cf. the further discussion of “association” in \S~22.}.

\Unit{de15}

\begin{center}
\textbf{\S~15.}
\par
\textbf{The algebraic divisors.}
\end{center}

An integral algebraic quantity whose norm is one, and which therefore divides every integral algebraic quantity, will be called an “algebraic unit.” These units are divisible by no other integral algebraic quantities. The “primitive forms” that constitute the denominators of those “divisors of integral algebraic quantities” have this very same property. The numerators alone could therefore serve to represent the divisors if, in the quotients of division, we disregarded denominators of this kind, which are divisible by no integral algebraic quantity. Later (in \S~22) I shall use this point of view systematically. Here at the outset I think I ought to give preference to the above representation of the divisors, since it calls for \emph{no abstraction whatever}. It seems permissible, though, to introduce an appropriate shorthand for speaking and writing. To avoid using a special symbol each time for the \emph{form} of a linear expression $x+u'x'+u''x''+\cdots$, by the “modulus $[x+u'x'+u''x''+\cdots]$” or “the divisor $[x+u'x'+u''x''+\cdots]$” we shall understand the linear expression itself divided by the primitive form that arises from it, and use
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots]\quad\text{or}\quad \mathrm{div}[x+u'x'+u''x''+\cdots]
\]
to denote it. In the spirit of the “methodical device of indeterminate coefficients” so often used in this work, which led to the above way of forming divisors, we have called the expressions $x+u'x'+u''x''+\cdots$
\Folio{49}%
linear functions of the quantities $x$ with indeterminate coefficients $u$. From a more general point of view, however, it is better to take the quantities $x$ as the coefficients of the indeterminates $u$ and so to regard these algebraic expressions as “linear forms” with integral algebraic coefficients. For besides the algebraic divisors already introduced, which arose from linear forms, we can form still more general ones from forms of any degree. Indeed it is \emph{necessary} to include these in our discussion, since on dividing a linear form by one of the divisors introduced above we get as quotient a polynomial of higher degree in the indeterminates, hence a “form” of higher degree.

To define the more general divisors we must now first define the forms.

\noindent I.\quad A polynomial in any number of indeterminate quantities $u,v,w,\ldots$ will be called an “\emph{integral}” \emph{(rational) form of the domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ in the indeterminates $u,v,w,\ldots$} if its coefficients are \emph{integral} quantities of the natural domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, that is, quantities of the domain denoted in \S~5 by $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, and an “\emph{integral algebraic form of the genus $\mathfrak{G}$ and the species $\mathfrak{S}$}” if its coefficients are integral algebraic quantities of a genus domain $(\mathfrak{G})$ and a species domain $(\mathfrak{S})$ and at least one of them belongs to the species $\mathfrak{S}$ itself.

Integral algebraic forms, in the wider sense of the term, include integral rational forms, just as integral algebraic quantities include integral rational ones.

\noindent II.\quad If the indeterminates enter the forms only linearly, we shall call them “integral rational” or “integral algebraic \emph{linear forms}.”

\noindent III.\quad Integral rational forms are called “\emph{primitive}” if their coefficients have no common divisor. An integral algebraic form is to be called primitive if its norm is primitive.

Later, in \S~22, we shall draw a further distinction between properly and improperly primitive forms.

I see no objection to extending the usual term “form” to nonhomogeneous polynomials. What
\Folio{50}%
makes the term apt is that, unlike the designation “\emph{function} of the quantities $u,v,w,\ldots$,” it singles out the coefficients as essential and the indeterminates as inessential. Since here, just as in ordinary usage, the word “form” in itself already means an expression integral and rational in the indeterminates of the form, we could quite safely apply the adjectives “integral rational” and “integral algebraic,” intended to characterize the nature of the \emph{coefficients}, to the forms themselves in the definitions just given. In what follows we shall also carry the concepts of conjugacy, norm, etc., like those of genus and species, over from the \emph{coefficients} to the algebraic forms themselves.

\noindent IV.\quad If we divide an integral algebraic form by the primitive form whose derived form is the norm of the algebraic form, the quotient represents a general “\emph{algebraic modulus or divisor},” whose “\emph{elements}” are the coefficients of the algebraic form.

I wish to stress that this definition still holds in the special case where the integral algebraic form reduces to an integral \emph{rational} form, so that the number of conjugates is one and the norm therefore coincides with the integral rational form itself.

Under the definitions just given, the integral algebraic quantities themselves are included among both the integral algebraic forms and the algebraic divisors, and it was precisely to include them that we had to give up the restriction to homogeneous forms. The relation of the integral algebraic quantities to the forms and divisors among which they are included is easy to characterize as follows:

\noindent V.\quad In a given species or kind the integral algebraic \emph{quantities} form the “principal class” of algebraic divisors. They also belong to the principal class of integral algebraic forms (cf. \S~22, VII), just as the algebraic units in a sense constitute the principal class of \emph{primitive} algebraic forms.

The above definitions allow us to specify exactly and simply what it means for forms and divisors to be divisible.

\noindent\Folio{51}%
 VI.\quad An integral algebraic form is divisible by an algebraic divisor if the quotient is likewise an integral algebraic form.

\noindent VII.\quad An algebraic divisor will be called divisible by another divisor if the form that constitutes the numerator of the first is divisible by the second.

We shall use the concept of divisibility just introduced to define congruence in the usual way, following \emph{Gauss}, and shall occasionally use \emph{Gauss}’s sign for congruence as well.

Since we use the fractions defined above (IV) as algebraic divisors only in their capacity as divisors, we must count as equivalent all those that can take one another’s place completely in this capacity. To put this explicitly, let me add the following proposition:

\noindent VIII.\quad Two algebraic divisors are “absolutely equivalent” if each is divisible by the other.\par\hspace*{2em}An algebraic divisor is equivalent to one, and so is no divisor at all in the proper sense of the word, if and only if the integral algebraic form from which it was formed is primitive.

I have added the adjective “absolute” because later (p.~64) I shall also introduce a concept of “relative equivalence.”

The first proposition to follow these definitions shows how primitive forms have the character of units and thus constitutes a fundamental theorem for algebraic forms and divisors.

\noindent IX.\quad If the product of two integral algebraic forms, one of them primitive, is congruent to zero modulo an algebraic divisor, the other form must itself be divisible by the divisor.

If we replace the \emph{algebraic} forms and quantities in this proposition by integral \emph{rational} ones, it falls within the discussion already given in \S~4, for then the forms and quantities are simply polynomials in variables with integer coefficients and so can be resolved into irreducible factors. But we can easily reduce the general proposition to this special case. For if the divisor belongs to the principal class, our hypothesis requires
\Folio{52}%
an equation
\[
(A)\quad F(u,v,w,\ldots)\mathbin{.}G(u,v,w,\ldots)=X\mathbin{.}H(u,v,w,\ldots)
\]
in which $X$ denotes an integral algebraic quantity and $F,\ G,\ H$ integral algebraic forms, the first of them primitive. We have denoted the indeterminates of the forms by $u,v,w,\ldots$. From equation $(A)$ we have at once
\[
(B)\quad \mathrm{Nm}\left(z-\frac{G(u,v,w,\ldots)}{X}\right)=\mathrm{Nm}\left(z-\frac{H(u,v,w,\ldots)}{F(u,v,w,\ldots)}\right),
\]
where, as above, the sign $\mathrm{Nm}$ indicates the product taken over all conjugate algebraic quantities and forms. If we give this equation $(B)$ the form
\[
(C)\quad\begin{aligned}{}&\mathrm{Nm} F(u,v,w,\ldots)\mathbin{.}\mathrm{Nm}\bigl(zX-G(u,v,w,\ldots)\bigr)\\ &{}=\mathrm{Nm} X\mathbin{.}\mathrm{Nm}\bigl(zF(u,v,w,\ldots)-H(u,v,w,\ldots)\bigr),\end{aligned}
\]
we see that it contains precisely the hypotheses mentioned above of the proposition we are to prove for the case of rational forms and quantities. For in place of the forms and quantities occurring in equation $(A)$
\[
F,\qquad G,\qquad X,\qquad H
\]
we now have in equation $(C)$ the expressions
\[
\mathrm{Nm} F,\quad \mathrm{Nm}(zX-G),\quad \mathrm{Nm} X,\quad \mathrm{Nm}(zF-H)
\]
Of these expressions the first represents a primitive integral rational form in the indeterminates $u,v,w,\ldots$, the second and fourth each an integral rational form in the indeterminates $z,u,v,w,\ldots$ and the third an integral rational quantity of the domain. Hence by the argument of \S~4 we conclude from equation $(C)$ that the first factor on the right must divide the second factor on the left, so that the left side of equation $(B)$ must be \emph{integral}. Thus in the equation for $z$
\[
\mathrm{Nm}\left(z-\frac{G(u,v,w,\ldots)}{X}\right)=0
\]
the coefficients are all algebraically integral, and so
\[
\frac{G(u,v,w,\ldots)}{X}
\]
is algebraically integral or, as the proposition asserts, $G(u,v,w,\ldots)$ is divisible by $X$. --- Finally, if for the integral algebraic
\Folio{53}%
quantity $X$ we substitute a divisor, $\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]$, in which $x,x',x'',\ldots$ denote integral algebraic quantities and $\varphi,\varphi',\varphi'',\ldots$ the various products of powers of indeterminate quantities $\mathfrak{v},\ \mathfrak{w},\ldots$, then equation $(A)$ modified accordingly gives the relation
\[
(A')\quad FG\Phi=PH,
\]
where $\Phi$ and $P$ are defined by the equation
\[
(\varphi x+\varphi'x'+\varphi''x''+\cdots)\Phi=P\mathbin{.}\mathrm{Fm}(\varphi x+\varphi'x'+\varphi''x''+\cdots)
\]
and, for simplicity, we have omitted the indeterminates of the various forms. Equation $(A')$ passes into $(A)$ when we substitute $G$ for $G\Phi$ and $X$ for $P$. It follows from the argument above that we must have the congruence
\[
G\Phi\equiv0\quad(\mathrm{mod.}\,P)
\]
and hence, since
\[
P=\Phi\mathbin{.}\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]
\]
$G$ must indeed, as the proposition above asserts, be divisible by the divisor denoted by $\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]$.

\Unit{de16}

\begin{center}
\textbf{\S~16.}
\par
\textbf{The algebraic divisors formed from linear forms.}
\end{center}

As we shall see presently, each of the more general divisors is absolutely equivalent to a divisor formed from linear forms. It suffices, then, to set out the properties of these special divisors, first introduced in \S~14, and we must begin with them, since we shall need them to prove the equivalence with the more general divisors.

As we have already seen in \S~14, the chief property of the divisors that arise from linear forms is that \emph{every} linear form is divisible by a divisor whose elements are the coefficients of the linear form. In terms of the definitions laid down in \S~15 this gives the proposition:

\noindent I.\quad Divisors that have the same elements are absolutely equivalent to one another.

Here, as throughout for the present, by divisors we mean only those that arise from linear forms. The following properties come directly from the definition of these special divisors.

\noindent\Folio{54}%
 II.\quad We may add to the elements of an algebraic divisor any quantity divisible by it, and we may omit any element congruent to zero modulo the divisor formed from the remaining elements. That is, these changes merely transform the divisor into one absolutely equivalent to it.

\noindent III.\quad The greatest common divisor of two algebraic divisors is represented by a third divisor whose elements include those of both, so that
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots+y+v'y'+v''y''+\cdots]
\]
is the greatest common divisor of
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots]\qquad\text{and}\qquad \mathrm{mod}[y+v'y'+v''y''+\cdots]
\]
if we take the divisibility of a divisor in the sense defined above (\S~15, VII), that is, as actual divisibility of its numerator.

It follows that the algebraic divisors have the property we took as our starting point in constructing them in \S~14, p.~46, namely, that every algebraic divisor represents the greatest common divisor of its elements. --- If the greatest common divisor of two divisors is equivalent to one, they have “no common divisor” in the proper sense of the word and may also be called “relatively prime to one another.”

\noindent IV.\quad We form the product of two algebraic divisors by actually multiplying the numerators, that is,
\[
\begin{aligned}{}&\mathrm{mod}[x+u'x'+u''x''+\cdots]\mathbin{.}\mathrm{mod}[y+v'y'+v''y''+\cdots]\\ &\sim \mathrm{mod}[xy+w'xy'+w''x'y+\cdots],\end{aligned}
\]
since in fact, first, each individual element of the linear expression on the right
\[
xy+w'xy'+w''x'y+\cdots,
\]
and hence the expression itself, is divisible by the product on the left, and second, each term of the expanded product
\[
(x+u'x'+u''x''+\cdots)(y+v'y'+v''y''+\cdots)
\]
is an element of the modulus on the right and so is divisible by it.

\noindent\Folio{55}%
 V.\quad If the product of two algebraic divisors is divisible by a third, and the first divisor has no common divisor with the third, then the second is divisible by the third.

For if the elements of the three divisors are
\[
x,x',x'',\ldots;\qquad y,y',y'',\ldots;\qquad z,z',z'',\ldots
\]
then by hypothesis we have, for the modulus $\mathrm{mod}[z+w'z'+w''z''+\cdots]$
\[
(x+u'x'+u''x''+\cdots)(y+v'y'+v''y''+\cdots)\equiv0,
\]
and hence also
\[
(x+u'x'+u''x''+\cdots+z+w'z'+w''z''+\cdots)(y+v'y'+v''y''+\cdots)\equiv0,
\]
and by hypothesis the modulus we form from the first of these two factors is equivalent to one.

\Unit{de17}

\begin{center}
\textbf{\S~17.}
\par
\textbf{The general algebraic divisors; their equivalence to the special ones formed from linear forms.}
\end{center}

Apart from the definition of the principal class (\S~15, V), we have so far made no use of the concept of species or genus in discussing the “algebraic divisors.” In fact, once we settle what we mean when we say that expressions $x+u'x'+u''x''+\cdots$ are “conjugate” to one another, we need nothing more to form the norm and from it the divisor’s denominator, denoted by $\mathrm{Fm}(x+u'x'+u''x''+\cdots)$. But the concept of the particular \emph{species}, and with it that of the \emph{genus}, arises of its own accord when we consider a number of integral algebraic quantities together, namely the concept of the species and genus of lowest order that contain them. In this sense the concept of the greatest common divisor of integral algebraic quantities $x,x',x'',\ldots$ gives us also that of the species determined by the elements $x,x',x'',\ldots$ and of the genus to which the species belongs.

Only when we fix the species or, to be precise, the genus to which the species belongs can we give a definite meaning to the concept of irreducibility for an algebraic divisor. For the present we shall define it as follows, taking as our basis here --- as also in what follows --- only the \emph{principal species}, that is, those that comprise \emph{all} the integral quantities of a genus.

\noindent\Folio{56}%
 I.\quad An algebraic divisor is “irreducible” or “prime” (prime modulus, prime factor, prime divisor) if it is divisible by no other “proper” divisor of the species or genus fixed upon, that is, if the only divisors of the species by which it is divisible are those equivalent to itself or to one.

Let me emphasize expressly that this definition uses only the concept of divisibility of divisors (as in \S~15, VII), not that of their decomposability, that is, of whether we can represent them as products of other divisors. Yet this restricted definition suffices to derive a second fundamental theorem of the theory of divisors, with the help of which we shall then complete the definition of irreducibility.

\noindent II.\quad Algebraic divisors that have the same elements are absolutely equivalent in the sense of the definition given in \S~15, VIII.

To prove the theorem in general it plainly suffices to treat the case where one of the two divisors arose from a linear form. That every other algebraic divisor is divisible by such a divisor follows at once from the fact that, by \S~14 and \S~16, I, each individual element of a divisor formed from a linear form contains that divisor as a factor. It remains only to prove the converse, that $x+u'x'+u''x''+\cdots$ is divisible by $\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]$ when, as above, $x,x',x'',\ldots$ denote integral algebraic quantities and $\varphi,\varphi',\varphi'',\ldots$ the various products of powers of any indeterminate quantities $v,w,\ldots$.

By the definition of irreducibility given under No.~I and the proposition stated in \S~16, V, a product of integral algebraic quantities of a given genus $\mathfrak{G}$ can be divisible by an irreducible divisor formed from a linear form only if one of the factors of the product is divisible by it. This proposition holds just as well for integral algebraic \emph{forms} in any number of indeterminates. For suppose it proved for the case of $m-1$ indeterminates and imagine both factors of the product expanded in ascending powers of the $m$\textsuperscript{th} indeterminate $u$. If we assume that in one factor only the first $h$ coefficients, in the other only the first $k$ coefficients, are divisible by an irreducible divisor, we can conclude at once that in the product of the two factors the coefficient of $u^{h+k}$ cannot contain the irreducible divisor. For
\Folio{57}%
this coefficient --- if we consider only divisibility by the divisor --- reduces to the product of the coefficient of $u^h$ in one factor and that of $u^k$ in the other, both of which we have assumed indivisible by it. --- Now let $\mathfrak{G}$ denote any genus containing all the conjugate algebraic forms $x+u'x'+u''x''+\cdots$, and $\mathfrak{D}$ an algebraic divisor of $\mathrm{Nm}(\varphi x+\varphi'x'+\varphi''x''+\cdots)$ formed from a linear form and irreducible in the sense of this genus, that is, a divisor of that factor of this norm which is independent of the indeterminates $v,\ w,\ldots$ occurring in $\varphi,\varphi',\varphi'',\ldots$. Then by the proposition just proved one of the conjugates of the expression $\varphi x+\varphi'x'+\varphi''x''+\cdots$ must be divisible by $\mathfrak{D}$, and hence this expression $\varphi x+\varphi'x'+\varphi''x''+\cdots$ must itself contain one of the conjugates of the divisor $\mathfrak{D}$ as a factor. Accordingly, if we divide $\varphi x+\varphi'x'+\varphi''x''+\cdots$ by the divisor in question, we get as quotient another integral algebraic form of the genus $\mathfrak{G}$, and we must continue these divisions until the quotient is a primitive form. By this procedure we thus represent the expression $\varphi x+\varphi'x'+\varphi''x''+\cdots$ from which we started as a product of irreducible algebraic divisors arising from linear forms and a primitive form of the genus $\mathfrak{G}$. Hence if, by the rule of multiplication (\S~16, IV), we combine the product of the irreducible divisors into a single algebraic divisor of the genus $\mathfrak{G}$ formed from a linear form, $\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]$, we have
\[
(A)\quad \varphi x+\varphi'x'+\varphi''x''+\cdots=\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]\mathbin{.}\mathfrak{F}(\mathfrak{u},\mathfrak{u}',\ldots v,w,\ldots),
\]
where $\mathfrak{F}$ is a primitive form. Only the \emph{second} factor on the right contains the indeterminates $v,\ w,\ldots$ and is therefore a linear homogeneous function of the various products of their powers, which we have denoted by $\varphi,\varphi',\varphi'',\ldots$. Equation $(A)$ therefore represents a series of equations
\[
(A')\quad x^{(k)}=\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]\mathbin{.}\mathfrak{F}^{(k)}(\mathfrak{u},\mathfrak{u}',\ldots)\quad\scriptstyle(k=0,1,2,\ldots),
\]
in which $\mathfrak{F}^{(k)}$ are integral algebraic forms of the genus $\mathfrak{G}$ in the indeterminates $\mathfrak{u},\mathfrak{u}',\ldots$, or a series of congruences
\[
x^{(k)}\equiv0\quad\bigl(\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]\bigr)\quad\scriptstyle(k=0,1,2,\ldots).
\]
Thus if $u',u'',\ldots$ are new indeterminates, we have the congruence
\[
x+u'x'+u''x''+\cdots\equiv0\quad\bigl(\mathrm{mod}[\mathfrak{u}\mathfrak{x}+\mathfrak{u}'\mathfrak{x}'+\mathfrak{u}''\mathfrak{x}''+\cdots]\bigr),
\]
\Folio{58}%
which together with equation $(A)$ shows that
\[
(x+u'x'+u''x''+\cdots)\mathbin{.}\mathfrak{F}(\mathfrak{u},\mathfrak{u}',\ldots v,w,\ldots)
\]
is divisible by $\varphi x+\varphi'x'+\varphi''x''+\cdots$ and hence also by the more general algebraic divisor to be denoted by $\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]$. And since $\mathfrak{F}$ is a \emph{primitive} form, it follows from the first fundamental theorem stated in \S~15, IX that we do indeed have the congruence
\[
x+u'x'+u''x''+\cdots\equiv0\quad\bigl(\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]\bigr)
\]
and hence the equivalence
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots]\sim \mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]
\]
which is the content of the second fundamental theorem we set out to prove.

Since \emph{every} algebraic divisor, as we have just proved, is equivalent to one that arises from a linear form, we need use only these special divisors. The second fundamental theorem shows that if we wish to confine ourselves to the domain of these special divisors, we can stay within it even in \emph{division}. For if a divisor $\mathrm{mod}[z+w'z'+w''z''+\cdots]$ is to be divisible by another, $\mathrm{mod}[y+v'y'+v''y''+\cdots]$, then by definition (\S~15, VI) the quotient, apart from the denominator of the first modulus, must be an integral algebraic form, and the divisor formed from such a form is always equivalent to a linear-form divisor. But to make this decisive point still clearer, let
\[
\mathrm{Nm}(y+v'y'+v''y''+\cdots)=Q\mathbin{.}\mathrm{Fm}(y+v'y'+v''y''+\cdots).
\]
If now the modulus with elements $z$ is to be divisible by the modulus with elements $y$, then by definition (\S~15, V and VI) the expression
\[
(B)\quad\frac{z+w'z'+w''z''+\cdots}{y+v'y'+v''y''+\cdots}\mathbin{.}\mathrm{Fm}(y+v'y'+v''y''+\cdots)
\]
or the identical expression
\[
(B')\quad\frac{1}{Q}(z+w'z'+w''z''+\cdots)\mathbin{.}\frac{\mathrm{Nm}(y+v'y'+v''y''+\cdots)}{y+v'y'+v''y''+\cdots}
\]
must be an integral algebraic form. In this latter form $(B')$ it is evident that the expression is \emph{integral} in the indeterminates $v,\ w$. Imagine it expanded in the various products of powers of the indeterminates $v,\ w$ and, for simplicity, denote all these distinct
\Folio{59}%
products by $\varphi,\varphi',\varphi'',\ldots$. The expression then takes the form
\[
\varphi x+\varphi'x'+\varphi''x''+\cdots,
\]
and by hypothesis the coefficients of the linearly independent functions $\varphi,\varphi',\varphi'',\ldots$, denoted by $x,x',x'',\ldots$, must be \emph{integral} algebraic quantities.

Thus the congruence
\[
(C)\quad z+w'z'+w''z''+\cdots\equiv0\quad\bigl(\mathrm{mod}[y+v'y'+v''y''+\cdots]\bigr),
\]
which expresses the hypothesis that one divisor is divisible by the other, entails an equation
\[
(\bar{C})\quad (\varphi x+\varphi'x'+\varphi''x''+\cdots)\mathbin{.}\mathrm{mod}[y+v'y'+v''y''+\cdots]=z+w'z'+w''z''+\cdots
\]
and from this equation we shall now deduce the equivalence $(D)$
\[
\mathrm{mod}[x+u'x'+u''x''+\cdots]\mathbin{.}\mathrm{mod}[y+v'y'+v''y''+\cdots]\sim \mathrm{mod}[z+w'z'+w''z''+\cdots]
\]
That the divisor on the right is divisible by the product of the two divisors on the left follows from the first fundamental property of divisors. For since each element $x$ is divisible by $\mathrm{mod}[x+u'x'+u''x''+\cdots]$ (cf. \S~16, I), the product on the left of equation $(\bar{C})$ and hence also $z+w'z'+w''z''+\cdots$ must be divisible by the product on the left of the equivalence $(D)$. Conversely, for the product of the two divisors on the left of the equivalence $(D)$ to be divisible by the divisor on the right, it is necessary and sufficient that
\[
(x+u'x'+u''x''+\cdots)(y+v'y'+v''y''+\cdots)\mathbin{.}\mathrm{Fm}(z+w'z'+w''z''+\cdots)
\]
be divisible by $z+w'z'+w''z''+\cdots$ or, in view of equation $(\bar{C})$, by
\[
(\varphi x+\varphi'x'+\varphi''x''+\cdots)\mathbin{.}\mathrm{mod}[y+v'y'+v''y''+\cdots]
\]
Thus we have to prove that the expression
\[
\frac{x+u'x'+u''x''+\cdots}{\varphi x+\varphi'x'+\varphi''x''+\cdots}\mathbin{.}\mathrm{Fm}(y+v'y'+v''y''+\cdots)\mathbin{.}\mathrm{Fm}(z+w'z'+w''z''+\cdots)
\]
is \emph{integral}, that is, an integral algebraic form. If we denote this expression by $\Phi$ and put
\[
\frac{\mathrm{Nm}(z+w'z'+w''z''+\cdots)}{\mathrm{Fm}(z+w'z'+w''z''+\cdots)}=R,
\]
\Folio{60}%
then by equation $(\bar{C})$ we have
\[
\Phi R=G,
\]
where $G$ denotes the integral algebraic form
\[
(x+u'x'+u''x''+\cdots)(y+v'y'+v''y''+\cdots)\mathbin{.}\frac{\mathrm{Nm}(z+w'z'+w''z''+\cdots)}{z+w'z'+w''z''+\cdots}
\]
Now by the second fundamental theorem above we have the congruence
\[
x+u'x'+u''x''+\cdots\equiv0\quad\bigl(\mathrm{mod}[\varphi x+\varphi'x'+\varphi''x''+\cdots]\bigr)
\]
so that $\Phi\mathbin{.}\mathrm{Fm}(\varphi x+\varphi'x'+\varphi''x''+\cdots)$ or
\[
\frac{G}{R}\mathrm{Fm}(\varphi x+\varphi'x'+\varphi''x''+\cdots)
\]
is an integral algebraic form. It follows from the first fundamental theorem (\S~15, IX) that $G$ itself must be divisible by $R$ and hence that $\Phi$ is indeed an integral algebraic form. This proves that the equivalence $(D)$ follows from the congruence $(C)$, and therefore that when one algebraic divisor is divisible by another, we can again represent the quotient as just such a divisor formed from a linear form.

We can now also replace the above definition of irreducibility (I) by the following:

\noindent $\mathrm{I}'$.\quad An algebraic divisor is irreducible or prime if it is not equivalent to a product of algebraic divisors of the genus fixed upon.

Further, as a corollary of the second fundamental theorem above, we may state the proposition:

\noindent $\mathrm{II}'$.\quad Every element of any general algebraic divisor is divisible by that divisor,

\noindent which extends the first fundamental property of the special divisors introduced in \S~14 to the more general ones.

\Unit{de18}

\begin{center}
\textbf{\S~18.}
\par
\textbf{The decomposition of the algebraic divisors into irreducible factors.}
\end{center}

To complete the justification of the definition of irreducibility given under No.~I of the preceding section, it remains to show that we can always determine whether a given algebraic divisor satisfies the conditions of irreducibility. Later, in \S~25, I shall indeed show how, with the help of further developments of the theory, we can exhibit directly the irreducible divisors
\Folio{61}%
of a given algebraic quantity. Still, it seems appropriate to show how we can supply this necessary addition to the foundations of the theory laid in the preceding section from the very start, though the method is less simple and less elegant. We need exhibit the irreducible divisors only for the principal species, that is, for the genus.

To find all the irreducible divisors of a given algebraic quantity, we plainly need look only for those contained in its norm. It suffices, then, to show how to determine all the irreducible divisors of an irreducible integral rational quantity of the domain $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$\footnote{I hardly need mention that, in speaking of “irreducible integral \emph{rational} quantities of the domain $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, the expression “irreducibility” refers to this domain itself, as I pointed out already in \S~1, so that such quantities can have no integral rational divisors, though they may well have \emph{algebraic} divisors.}. For $\mathfrak{R}=1$ this is a prime number $p$, and we must begin by listing all the algebraic integers of the genus in which the coefficients of the elements of the fundamental system are nonnegative and less than $p$. Next, letting $x$ stand for all these algebraic numbers, imagine forming all the divisors $\mathrm{div}[x+up]$ and, from those that are not equivalent to one, all the greatest common divisors. This series of divisors then contains all those by which $p$ is divisible. If we leave out those equivalent to one and those that contain other divisors of the series as factors, we are left with \emph{all the distinct algebraic prime divisors of $p$}. For they satisfy the criteria we laid down for them, namely, that they be divisible by no other divisor --- which would of course itself have to be a divisor of $p$ --- and that they be inequivalent to one. --- In the case of variables $\mathfrak{R}$, we follow the procedure just described for $\mathfrak{R}=1$ and determine the irreducible divisors of any irreducible integral rational quantity of the domain in a way entirely analogous to that given in \S~6 for finding the elements of a fundamental system.

If we divide an algebraic divisor of the genus $\mathfrak{G}$ formed from a linear form by one of the algebraic divisors it contains, the quotient, by the argument at the end of the preceding section,
\Folio{62}%
is again such an algebraic divisor. \emph{Thus by repeated division we arrive at the complete decomposition of an algebraic divisor of the genus $\mathfrak{G}$ into its irreducible divisors, and by the proposition in} \S~16, V \emph{this decomposition is uniquely determined}. In particular, we can therefore represent every irreducible integral rational quantity of the domain as a product of irreducible algebraic divisors of the genus $\mathfrak{G}$, and at least one of the prime divisors occurs more than once in this product if and only if that integral rational quantity divides the discriminant of the genus (cf. \S~25). We shall call the \emph{distinct} irreducible algebraic divisors of one and the same irreducible integral rational quantity of the domain “\emph{conjoined algebraic divisors}” or “\emph{factors}” (divisores conjuncti)\footnote{Since the term “conjugate” already has a definite meaning, I had to choose a different name for the new concept, and I thought I had found a suitable name in the closely related expression “numeri conjuncti”, which \emph{Gauss} too used for the quantities $a+bi$. The fact that for \emph{these} quantities, as also for the numbers formed from roots of unity, Latin uses the expression “numeri conjuncti” and German and French the word “conjugirt” could be no argument against introducing the term, since in these cases --- as indeed in all cases where the genus has no conjugates and so is a \emph{Galois} genus --- the two concepts we have distinguished actually coincide.} whereas by the convention already made above (p.~50) two algebraic divisors are called “\emph{conjugate}” (divisores conjugati) if the elements of one are the conjugates (in the usual sense) of those of the other. The product of the distinct conjoined divisors of an irreducible integral rational factor $P$ of the discriminant of the genus --- since such a factor $P$, as just mentioned, contains at least one of the conjoined divisors more than once --- has the property that when raised to a certain power it becomes divisible by the integral rational quantity of the domain denoted by $P$. --- The norm of an irreducible algebraic divisor is equivalent to a power of an irreducible integral (rational) quantity of the domain $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$. The exponent of this power will designate the “order” of the irreducible divisor. Hence for a genus of order $n$ the sum of the orders of all the conjoined irreducible divisors of an irreducible integral rational quantity is $n$ if this quantity does not divide the discriminant and so contains none of the conjoined algebraic divisors more than once.

\Folio{63}%
In the case $\mathfrak{R}=1$ we can find, for every algebraic divisor of the genus $\mathfrak{G}$ and the species $\mathfrak{S}$, a set of such numbers that forms a complete residue system. The number of distinct numbers in this system equals or is equivalent to the norm of the divisor. If there are no genera conjugate to $\mathfrak{G}$, that is, if $\mathfrak{G}$ is a \emph{Galois} genus, this follows directly from three facts. First, the number of elements of a residue system for a product of divisors always equals the product of the numbers of elements for the individual divisors. Second, the number of elements is the same for conjugate divisors. And third, the number of elements of a residue system for a divisor $m$, when $m$ denotes an ordinary number, is plainly $m^n$, since the residue system then consists of all the numbers we get by assigning to the $n$ coefficients of the elements of a fundamental system all values incongruent modulo $m$. The general theorem on the number of elements of a residue system for an \emph{arbitrary} genus can be deduced from that for a \emph{Galois} genus. But it can also be based directly on the particular way in which we can form the residue systems for prime divisors. For by the very procedure that gives us a fundamental system of a species and genus we can form the residue system for a prime divisor of order $h$, whose norm is $p^h$, in such a way that all the numbers are merely linear functions of $h$ elements of the fundamental system, and it follows that there are precisely $p^h$ such numbers incongruent modulo the prime divisor.

\Unit{de19}

\begin{center}
\textbf{\S~19.}
\par
\textbf{The algebraic integers and their divisors. \emph{Kummer}'s principle of equivalence.}
\end{center}

The algebraic divisors formed from linear forms, which we introduced in \S~14 and whose properties we developed in the sections that followed, are quite sufficient in the simplest case $\mathfrak{R}=1$ to settle the theory of the algebraic quantities that arise from the domain of rationality, that is, the theory of \emph{algebraic numbers}. We need only extend the definition of equivalence Mr.~\emph{Kummer} gave for his ideal divisors to these \emph{actual} algebraic divisors to complete the theory of each of the special
\Folio{64}%
“species” (Species) of algebraic numbers as well. But since we have already given a definition of equivalence for algebraic divisors above (\S~15, VIII), it seems necessary, when applying
\[
\text{\emph{“Kummer's principle of equivalence”}}
\]
to distinguish the new “\emph{broader} equivalence,” which depends on the particular “species” of algebraic numbers in question, from the \emph{narrower} “absolute” equivalence by adding the qualification “relative.”

If two divisors $\varphi$ and $\psi$, when multiplied by one and the same divisor $\chi$, are each absolutely equivalent to a divisor of the principal class, this establishes a “relative equivalence” of the divisors $\varphi$ and $\psi$ that refers specifically to the “species.” In place of the condition just given for relative equivalence we may also require \emph{this}, that there exist two divisors of the principal class, hence two algebraic \emph{quantities} $\eta,\theta$, that belong to the specified species and for which the products of divisors $\theta\varphi$ and $\eta\psi$ are absolutely equivalent. Thus we can represent the quotient $\dfrac{\varphi}{\psi}$ of relatively equivalent divisors by the quotient $\dfrac{\eta}{\theta}$ of integral algebraic quantities multiplied by a quotient of primitive forms. Relatively equivalent divisors, then, are those that in the sense of absolute equivalence differ from one another only by factors that are integral algebraic quantities of the specified species, and so absolutely equivalent divisors are a fortiori relatively equivalent.

All the divisors of integral algebraic quantities of a given species that are relatively equivalent to one another constitute a “\emph{class}.” For the case of algebraic numbers $(\mathfrak{R}=1)$ treated here, it now follows at once by the method I used in \S~6 of my doctoral dissertation (see the citation in \S~14) that the number of classes is finite. This method rests solely on the number of elements in a complete residue system for a complex modulus, whether the modulus is an actual fractional complex number --- as it was in my dissertation --- or a modulus symbol, that is, an “ideal number” in \emph{Kummer}'s theory or an “ideal” in \emph{Dedekind}'s. That the method applies quite generally is self-evident. It was the starting point of my investigations into the more general complex numbers, and even \emph{before} my dissertation I had
\Folio{65}%
handed \emph{Dirichlet} a paper in which I had used that method to prove that the number of multipliers for representing numbers as norms of integral complex numbers is finite, though admittedly only for complex numbers defined as polynomials, with integer coefficients, in an algebraic integer.

Let $N$ be the integer (absolutely) equivalent to the norm of any divisor $\varphi$, and then choose an integer $k$ subject to the condition
\[
k^n\leqq N<(k+1)^n,
\]
where $n$, as always, is the order of the genus. Now imagine forming all the algebraic integers of the principal species or of the genus for which the coefficients of the $n$ elements of a fundamental system take only the values $0,1,2,\ldots k$. At least two of these numbers must then be congruent to one another modulo $\varphi$, since the entire residue system contains only $N$ numbers, hence fewer than $(k+1)^n$. There are therefore algebraic integers of the principal species, divisible by the divisor $\varphi$, whose coefficients are all smaller than $k$\Slp{k65a} in absolute value. The norm of such a number is less than $M.N$ if $M$ is such that the norms of all algebraic numbers in which the coefficients of the elements are proper fractions do not exceed $M$. It follows that the number of divisor classes is finite, and from this in turn that every divisor, raised to a certain power whose exponent divides the number of classes, becomes a divisor of the principal class. These divisors are absolutely equivalent to algebraic integers of the genus $\mathfrak{G}$. We can therefore represent \emph{every} divisor by a root of an algebraic integer of the genus $\mathfrak{G}$, and a finite number of such algebraic integers of higher genus already suffices to express every algebraic divisor of the genus $\mathfrak{G}$ as the product of one of these numbers and a \emph{fractional} algebraic number of the genus $\mathfrak{G}$. If, however, we are to use only algebraic \emph{integers} to represent the algebraic divisors of a genus $\mathfrak{G}$, we can of course do this in infinitely many ways, but the question admits of a more precise formulation. First let me point out that in bringing in algebraic integers of other genera to represent the divisors of $\mathfrak{G}$ we must use them in one particular way, namely as multipliers. Bringing them in is thus a certain restricted way of “adjoining” them, and accordingly, following
\Folio{66}%
\emph{Eisenstein}\footnote{See \emph{Crelle}s Journal, vol.~28, p.~318. In the terminology introduced here, the association of forms in \emph{Eisenstein}'s sense corresponds exactly, in the theory of a particular species of algebraic numbers, to the association of algebraic divisors.}, let us call it “\emph{associating}” them. Since all algebraic integers that differ from one another only by units are “absolutely equivalent” as divisors, we may replace any associated number by one absolutely equivalent to it. Further, if we carry over the definition given above, we are to call two associated numbers relatively equivalent as soon as they differ only by factors that are numbers of the genus $\mathfrak{G}$. Now the first numbers that suggest themselves for association are certain roots of algebraic integers of the genus $\mathfrak{G}$. But we must bear in mind that these roots --- if they are to serve to represent \emph{all} divisors --- cannot be gathered into a single genus. The question then arises whether there is nevertheless some definite genus $\Gamma$ that suffices to represent all divisors. If there is, we must be able to represent all those roots of infinitely many algebraic integers of the genus $\mathfrak{G}$ by numbers of the genus $\Gamma$ multiplied by units. This genus $\Gamma$, then, associated in a \emph{natural} way with the genus $\mathfrak{G}$, must give the fullest information on all questions of divisibility in the latter. But I tried to get to the bottom of the question of the \emph{genera to be associated}, not to find the best \emph{means} of treating complex numbers\footnote{See Mr.~\emph{Dedekind}'s paper “Sur la théorie des nombres entiers algébriques” in the Bulletin des Sciences mathématiques et astronomiques, $2^{\mathrm{me}}$ série, vol.~I, 1, p.~83. Page~50 of the separate printing.} --- for from the very beginning I have considered the representation of divisors introduced in \S~14, which owes its origin to another kind of association, a perfectly natural and extraordinarily valuable means --- but because from the outset it seemed to me that here was a supreme \emph{goal} worth striving for in the theory of algebraic numbers. I had already recognized the importance of this question when I first studied the singular moduli of elliptic functions, and its importance was then confirmed when \emph{Weierstrass}'s transcendental representation of the prime functions settled the analogous question for algebraic functions of one variable. Finding all those results in the theory of general complex numbers that have their exact counterparts in the theory of numbers arising from quadratic equations or, what comes to the same thing,
\Folio{67}%
in the theory of binary quadratic forms presented no difficulty whatever, once the concept of an indecomposable divisor had been adequately fixed and defined. The principles \emph{Gauss} laid down, together with \emph{Dirichlet}'s methods, sufficed perfectly for the purpose, and as early as 1858 I developed those very results in a paper on general complex numbers\footnote{It is to the paper just mentioned that the following passage in \emph{Kummer}'s memoir on the general laws of reciprocity refers: “\emph{On these theorems, as indeed on the general theorems common to all theories of complex numbers, I can also refer to a paper by Mr.~Kronecker, soon to appear, in which the theory of the most general complex numbers, in its connection with the theory of decomposable forms of all degrees, is developed in full and with magnificent simplicity}”. (Abhandlungen der Königl. Akademie der Wissenschaften zu Berlin 1859 p.~57). I had already shown this same paper to \emph{Dirichlet} in the summer of 1858, at a meeting in Ilsenburg arranged for the purpose, and explained its results in greater detail.}. Only the question of associating genera had no counterpart in earlier investigations. It was an entirely new, surprising and interesting phenomenon that met my eyes when, in working on the complex multiplication of elliptic functions (in the winter of 1856), I encountered genera of algebraic numbers associated in the way I have described with the genera of square roots of negative integers. Such a genus $\Gamma$ associated with the genus $\sqrt{-n}$ supplies, as I pointed out in a communication printed in the Monatsbericht for October 1857, all the ideal divisors, in \emph{Kummer}'s terminology, of the genus $\sqrt{-n}$. Its order equals the number of classes of the genus $\sqrt{-n}$, and indeed all the deeper properties of the genus $\sqrt{-n}$ that concern composition and the division into classes have their counterpart, so to speak, in the elementary properties of the associated genus $\Gamma$. What I learned from this example led me to think that I ought to defer publishing my work on complex numbers until I could bring it to its proper conclusion by settling that question, and for this very reason I then also held back the publication mentioned in the quotation from \emph{Kummer}. But other considerations (see the Introduction) have now led me to decide to set out here my method of treating algebraic quantities and numbers. I was all the readier to do so because recently, that is, at the beginning of last year, I came to understand a priori,
\Folio{68}%
that is, quite apart from their analytic origin, the nature of those genera associated with the genera $\sqrt{-n}$, and so found new ways to study the general question of this kind of association.

\emph{Kummer}'s principle of equivalence, or division into classes, for ideal numbers, which I mentioned at the beginning of this section, is of fundamental importance for the theory of algebraic numbers and, in its further development, for the general arithmetic theory of algebraic quantities as well. True, this was already the underlying idea concealed in \emph{Gauss}'s theory of the composition of quadratic forms. But what gives \emph{Kummer}'s introduction of ideal numbers its great and lasting value is precisely that he freed this very kernel of thought from the formal covering in which \emph{Gauss} had wrapped it and, by a new definition, did away with the need for the somewhat cumbersome apparatus. \emph{Kummer}'s \emph{terminology}, well suited to the original abstract concept of ideal divisors, does not, of course, fit those actual divisors, whether they appear as fractions, as associated integers or, as in \S~22, as associated forms. But the idea of the ideal survives when we apply \emph{Kummer's principle of equivalence} to divisors, however defined. This principle of equivalence or division into classes is the whole substance of what is original and new in the theory of ideal numbers. As \emph{divisors} I had already used ideal numbers in the form of actual fractional numbers in my doctoral dissertation and in the more general investigations mentioned above, and, as I have already said, in precisely the way they are used in \emph{Kummer}'s definition\footnote{See \emph{Kummer}'s paper in vol.~35 of \emph{Crelle}s Journal, p.~342. There he defines divisibility of a complex number $f(\alpha)$ by a prime factor of $q$ with the aid of a complex number $\psi(\eta)$ whose norm contains the prime $q$ as a factor only to the first power. The congruence that defines divisibility is
\[
f(\alpha)\Psi(\eta)\equiv 0\ (\mathrm{mod.}\,q),\quad\text{where}\quad\Psi(\eta)=\frac{N\psi(\eta)}{\psi(\eta)}\quad\text{holds.}
\]
As a \emph{divisor}, the ideal prime factor of $q$ so defined is simply the fraction $\dfrac{q}{\Psi(\eta)}$, and this becomes the fraction $\dfrac{p}{\varphi(\varepsilon)}$ introduced as a modulus in \S~6 of my doctoral dissertation when we put $p$ in place of $q$ and denote the period by $\varepsilon$ instead of $\eta$.}. Yet the idea of considering such
\Folio{69}%
divisors in their own right as well, and linking a definition of equivalence to them, lay far beyond the notion of divisors as such. For my part, I could not get that far in my work on complex numbers from 1843 to 1846. When, later, in 1856 and 1857, my study of the complex multiplication of elliptic functions led me back to my earlier investigations of complex numbers formed from roots of arbitrary equations $F(x)=0$ with integer coefficients, I could draw on \emph{Kummer}'s principle, already known for a decade. In applying it I first used the device described in \S~25 for general algebraic quantities, that of decomposing the \emph{congruence} $F(x)\equiv 0$ for the various prime moduli, to explain divisibility by an ideal prime factor or divisor. I used the representation of divisors by linear forms only to pass from the “ideal” numbers to decomposable forms. At first I tried to overcome the difficulty that the inessential prime factors of the discriminant --- which I then called “irregular” on account of this irregular behavior --- presented in decomposing the congruence $F(x)\equiv 0$ by taking other equations of the same genus as my starting point. But I soon had recourse to that “methodical device of indeterminate coefficients” and, to rule out every accident of the particular choice of an equation, took as my basis a “fundamental equation” (see \S~25), that is, an equation whose $n$ roots are linear functions of indeterminate quantities $u_1,u_2,\ldots u_n$ and which represents all equations of the genus with integer coefficients as soon as we imagine substituting all possible integers for $u_1,u_2,\ldots u_n$.

Thus the original purpose of the investigation was to set up the “fundamental equations.” As it went on, it revealed the proper \emph{starting point} of the theory, the true general form of complex numbers, and at the same time led to the method of attaining the \emph{aims} of the theory “\emph{completely}” and “\emph{in the simplest way}” by associating linear forms and divisors (see \S~22).

To justify the definition of relative equivalence we still need to give a procedure for deciding whether two given divisors are equivalent or not. But the question of relative
\Folio{70}%
equivalence reduces at once to the question whether a given number can be represented as the norm of a complex number, and once we have found the units we can settle this latter question by examining a finite number of norms of complex numbers.

\Unit{de20}

\begin{center}
\textbf{\S~20.}
\par
\textbf{Introduction of divisor systems of different levels.}
\end{center}

The arguments in \S~14 through \S~17 show that even for genus domains $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, that is, even when there are algebraic relations among the quantities $\mathfrak{R}$, we can actually exhibit the greatest common divisor of any two integral rational quantities of the domain, hence every necessary divisor --- without generalizing the concept of division in any way or departing in any way from its proper meaning. Passing from the sphere of integral \emph{rational} numbers or integral \emph{rational} functions of variables to the sphere of integral \emph{algebraic} quantities of a genus simply calls for no extension of the concept of division. But such an extension does prove necessary as soon as we pass from domains containing no variable $\mathfrak{R}$ to ones with variables $\mathfrak{R}$, or, if we leave numbers out of account, from domains with only one variable $\mathfrak{R}$ to ones with two or more variables $\mathfrak{R}$. Yet here again the step from rational to algebraic quantities calls for nothing new to be introduced. \emph{To preserve the definitions in passing from the rational to the algebraic} was the requirement that served me from the very outset as a guiding principle in treating algebraic quantities.

Integral rational functions of several variables, when grouped into systems of two or more functions, may of course still have a divisor common to all of them. But in addition they may have “\emph{something in common}” which, when we equate all the functions to zero, we can characterize as a figure of a certain extent or as a collection, a “complex,” of several algebraic figures of different extents. With the help of the general theory of elimination we can also define what they “have in common” as a property of the functions themselves, that is, without using either the systems of values of the
\Folio{71}%
variables for which the functions vanish simultaneously or the point of view they suggest, hence without leaving the “\emph{arithmetic}” ground which is the same for all domains of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ as for the domain of ordinary rational numbers, provided we take the quantities $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$ to be indeterminate quantities and insist that they remain so, as distinct from variable quantities. It was the study of what an arbitrary number of polynomials in several variables “have in common” that led me in 1865 to take up the theory of elimination anew, and out of it came that “interpolation formula for polynomials in several variables\footnote{See my communication in the Monatsbericht der Akademie der Wissenschaften for December 1865.}” which brought out so clearly the meaning of what we are to consider common to a number of functions. Until then \emph{Lagrange}'s interpolation formula had been generalized only in the trivial way, so to speak, of setting up a polynomial in \emph{several} variables $x_1,x_2,\ldots x_n$ that takes prescribed values when we assign to the variable $x_1$ any one of the $\nu_1$ values for which $F_1(x_1)=0$, to the variable $x_2$ any one of the $\nu_2$ values for which $F_2(x_2)=0$, and so on. But there was neither any difficulty nor anything out of the ordinary in generalizing the formula in this way. Only when we dropped the restriction that each of the functions $F$ contains just \emph{one} of the variables did the question become interesting and the solution significant. For suppose we want a polynomial in $x_1,x_2,\ldots x_n$ to take, for the $m$ systems of values defined by the $n$ equations
\[
F_i(x_1,x_2,\ldots x_n)=0 \tag*{\scriptsize$(i=1,2,\ldots n)$}
\]
namely,
\[
x_1=\xi_{1k},\quad x_2=\xi_{2k},\quad\ldots\quad x_n=\xi_{nk} \tag*{\scriptsize$(k=1,2,\ldots m)$}
\]
$m$ prescribed values. All we need for this --- just as in the case where $n=1$ --- is to solve the problem under the special assumption that $m-1$ of the prescribed values are zero. But a polynomial in $x_1,x_2,\ldots x_n$ that vanishes for the $m-1$ systems of values
\[
x_1=\xi_{1k},\quad x_2=\xi_{2k},\quad\ldots\quad x_n=\xi_{nk} \tag*{\scriptsize$(k=2,3,\ldots m)$}
\]
obviously represents a generalization of the result of dividing $F_1(x_1)$ by $x_1-\xi_1$ in the case $n=1$.
\Folio{72}%
Constructing such a function thus gave us the very extension of the concept of division that we need in passing from polynomials in one variable to functions of several variables. If we express the functions $F_i$ as homogeneous linear functions of $x_1-\xi_{1k},\,x_2-\xi_{2k},\,\ldots$ so that
\[
F_i=(x_1-\xi_{1k})F_{1i}^{(k)}+(x_2-\xi_{2k})F_{2i}^{(k)}+\cdots+(x_n-\xi_{nk})F_{ni}^{(k)}
\]
we find that $F_{1i}^{(k)},\,F_{2i}^{(k)},\,\ldots$ are polynomials in $x_1,x_2,\ldots x_n$ and $\xi_{1k},\xi_{2k},\ldots \xi_{nk}$. The determinant
\[
\bigl|F_{hi}^{(1)}\bigr| \tag*{\scriptsize$(h,i=1,2,\ldots n)$}
\]
is then a polynomial in $x_1,x_2,\ldots x_n$ and $\xi_{11},\xi_{21},\ldots \xi_{n1}$ which vanishes for the $m-1$ systems of values
\[
x_1=\xi_{1k},\quad x_2=\xi_{2k},\quad\ldots\quad x_n=\xi_{nk} \tag*{\scriptsize$(k=2,3,\ldots m)$}
\]
and so can be used directly to construct a general interpolation formula. Now this very determinant obviously has the property that when multiplied by one of the expressions $x_i-\xi_{ik}$ it gives a homogeneous linear function of $F_1,F_2,\ldots F_n$. Thus the counterpart in several variables of divisibility by a polynomial $F(x)$ --- in the case of one variable --- is \emph{the possibility of representing it as a homogeneous linear function of several polynomials $F(x_1,x_2,\ldots x_n)$}. The analogy with ordinary division seems to justify the following shorthand, which I have often used in my university lectures. We call the system of elements $F_1,F_2,\ldots F_n$, in relation to the homogeneous linear functions formed from them, a
\[
\text{\emph{divisor system}\quad or\quad\emph{modular system of the }} n^{\mathrm{th}}\ \text{\emph{level}}\ (F_1,F_2,\ldots F_n)
\]
and take the congruence
\[
G(x_1,x_2,\ldots x_n)\equiv 0\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n)
\]
to mean that the polynomial $G(x_1,x_2,\ldots x_n)$ can be expressed as a homogeneous linear function of $F_1,F_2,\ldots F_n$ whose coefficients are likewise polynomials in $x_1,x_2,\ldots x_n$. Thus that congruence asserts that there is an equation
\[
G(x_1,x_2,\ldots x_n)=\sum_{h=1}^{h=n} P_h(x_1,x_2,\ldots x_n)F_h(x_1,x_2,\ldots x_n),
\]
in which $P_1,P_2,\ldots P_n$ stand for polynomials in the $n$ variables $x$. Two modular systems are to be considered “equivalent” if each function
\Folio{73}%
of either is congruent to zero with respect to the other. Accordingly the equivalence
\[
(F_1,F_2,\ldots F_n)\sim(\Phi_1,\Phi_2,\ldots\Phi_n)
\]
is defined by requiring the following system of congruences
\[
F_h\equiv 0\ (\mathrm{modd.}\,\Phi_1,\Phi_2,\ldots\Phi_n),\quad
\Phi_h\equiv 0\ (\mathrm{modd.}\,F_1,F_2,\ldots F_n)
\tag*{\scriptsize$(h=1,2,\ldots n)$}
\]
to hold. If we retain the assumption on which I based my argument in the communication of Dec. 1865 mentioned above, namely that the discriminant of the system of equations $F_1=0,\,F_2=0,\,\ldots\, F_n=0$ differs from zero, then the system of equations
\[
G(\xi_{1k},\xi_{2k},\ldots\xi_{nk})=0 \tag*{\scriptsize$(k=1,2,\ldots m)$}
\]
is not merely a \emph{consequence} of the congruence
\[
G(x_1,x_2,\ldots x_n)\equiv 0\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
but conversely this congruence also follows from that system of equations. This follows from the fact that the resultant of $n+1$ polynomials in $n$ variables can be expressed as a homogeneous linear function of the $n+1$ functions. For suppose we take the $n+1$ functions $F_0,F_1,\ldots F_n$ to be \emph{complete} polynomials in $x_1,x_2,\ldots x_n$, that is, complete expressions of dimensions $\nu_0,\nu_1,\ldots\nu_n$ with indeterminate coefficients $c^{(0)},c^{(1)},\ldots c^{(n)}$. The resultant is then a polynomial, with integer coefficients, in all these coefficients $c$ and vanishes as soon as the coefficients $c$ take any values for which the $n+1$ functions $F$ can vanish simultaneously. Now replace in the resultant the coefficients $c^{(k)}_{000\ldots}$, which are the terms independent of $x_1,x_2,\ldots x_n$ in the functions $F_k$, by the differences $c^{(k)}_{000\ldots}-F_k$. The $n$ equations $F=0$ are then satisfied identically, and so the resultant too is \emph{identically} zero. If we now expand it in powers of $F_1,F_2,\ldots F_n$, we arrive at the proposition stated above, that we can express the resultant of polynomials as a homogeneous linear function of those functions, and do so in such a way that the coefficients are polynomials in $x_1,x_2,\ldots x_n$. Put $F_0=x-(u_1x_1+u_2x_2+\cdots+u_nx_n)$. The resultant then becomes a polynomial in $x$. If we denote this function by $F(x)$, we therefore have
\[
F(u_1x_1+u_2x_2+\cdots+u_nx_n)\equiv 0\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
and the \emph{equation}
\[
F(u_1x_1+u_2x_2+\cdots+u_nx_n)=0
\]
\Folio{74}%
is the form in which the resolvent of the system of equations
\[
F_1=0,\quad F_2=0,\quad \ldots\quad F_n=0
\]
appears. If, in the resultant of the $n+1$ general functions $F_0,F_1,\ldots F_n$, we replace the coefficients $c^{(k)}_{000\ldots}$ as above by the differences $c^{(k)}_{000\ldots}-F_k$ and then differentiate with respect to any coefficient $c^{(i)}_{h_1,h_2,\ldots h_n}$ multiplied by $x_1^{h_1}x_2^{h_2}\ldots x_n^{h_n}$, we get an identity
\[
-R'x_1^{h_1}x_2^{h_2}\ldots x_n^{h_n}+\overline{R}=0,
\]
in which $R'$ denotes the partial derivative of the resultant with respect to $c^{(i)}_{000\ldots}$ and $\overline{R}$ the partial derivative with respect to $c^{(i)}_{h_1,h_2,\ldots h_n}$. But in $R'$ and $\overline{R}$ we must still imagine the coefficients $c^{(k)}_{000\ldots}$ replaced, for all $n$ values $k=1,2,\ldots n$, by the differences $c^{(k)}_{000\ldots}-F_k$. If we now let these differences revert to the coefficients $c^{(k)}_{000\ldots}$ themselves, that equation obviously becomes a congruence for the modular system $(F_0,F_1,\ldots F_n)$, and for the case $F_0=x-(u_1x_1+u_2x_2+\cdots+u_nx_n)$ considered above we therefore have a congruence
\[
Px_1^{h_1}x_2^{h_2}\ldots x_n^{h_n}\equiv Q\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
in which $P$ and $Q$ denote polynomials in $u_1x_1+u_2x_2+\cdots+u_nx_n$. If, finally, we choose $P_1(x)$ so that for every root of the equation $F(x)=0$ we have
\[
P(x)P_1(x)=1
\]
then
\[
P(x)P_1(x)\equiv 1\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
and so
\[
x_1^{h_1}x_2^{h_2}\ldots x_n^{h_n}\equiv P_1(x)Q(x)\quad(\mathrm{modd.}\,F_1,F_2,\ldots F_n),
\]
and we see from this that \emph{every polynomial in $x_1,x_2,\ldots x_n$ is congruent, for the modular system $(F_1,F_2,\ldots F_n)$, to a polynomial in the one linear combination $u_1x_1+u_2x_2+\cdots+u_nx_n$, and that in this way every congruence for this modular system can be turned into one for the simple modulus $F(x)$}.

The preceding argument, in which we started from \emph{general} functions $F_1,F_2,\ldots F_n$, still holds for all special functions, provided only that the discriminant differs from zero. For in this case $R'$ does not vanish at the same time as the resultant and hence $P(x)$
\Folio{75}%
is not congruent to zero $\mathrm{modd.}\,F_1,F_2,\ldots F_n$. Thus, provided the resolvent denoted above by $F(x)=0$ of the system of equations
\[
F_1=0,\quad F_2=0,\quad\ldots\quad F_n=0
\]
contains no repeated factors, we can transfer the factorization of the polynomial $F(x)$ in one variable directly to the “factorization of the divisor system $(F_1,F_2,\ldots F_n)$” by forming the individual systems of equations corresponding to the different factors of the resolvent. Whenever one of these systems requires more than $n$ equations\footnote{I showed above in \S~10 that $n+1$ always suffice.}, we need only introduce $n$ linear combinations with indeterminate coefficients to conclude that the polynomial in $x$ which, when equated to zero, gives the resolvent is congruent to zero for a modular system whose elements (more than $n$ of them), when equated to zero, give those equations. For suppose $F(x)=\Phi(x)\Psi(x)$, and let
\[
\begin{aligned}
\Phi(x)=0&\quad\text{be the resolvent of the system of equations}\quad \Phi_1=0,\quad\Phi_2=0,\quad\ldots\quad\Phi_r=0,\\
\Psi(x)=0&\quad\text{be the resolvent of the system of equations}\quad \Psi_1=0,\quad\Psi_2=0,\quad\ldots\quad\Psi_r=0,
\end{aligned}
\]
and finally let $V(x,v_1,v_2,\ldots)=0$ be the resolvent of $n$ equations
\[
v_1\Phi_1+v_2\Phi_2+\cdots+v_r\Phi_r=0,\quad v'_1\Phi_1+v'_2\Phi_2+\cdots+v'_r\Phi_r=0,\quad\ldots\, .,
\]
and likewise $W(x,w_1,w_2,\ldots)=0$ the resolvent of $n$ equations
\[
w_1\Psi_1+w_2\Psi_2+\cdots+w_r\Psi_r=0,\quad w'_1\Psi_1+w'_2\Psi_2+\cdots+w'_r\Psi_r=0,\quad\ldots\, .,
\]
Then $\Phi(x)$ is the greatest divisor of $V(x,v_1,v_2,\ldots)$ independent of the indeterminates $v$, and $\Psi(x)$ the greatest divisor of $W(x,w_1,w_2,\ldots)$ independent of the indeterminates $w$. Further, as we showed above, $V(x,v_1,v_2,\ldots)$ is congruent to zero for the modular system
\[
(v_1\Phi_1+v_2\Phi_2+\cdots+v_r\Phi_r,\quad v'_1\Phi_1+v'_2\Phi_2+\cdots+v'_r\Phi_r,\quad\ldots\, .)
\]
and so also
\[
V(x,v_1,v_2,\ldots)\equiv 0\quad(\mathrm{modd.}\,\Phi_1,\Phi_2,\ldots\Phi_r);
\]
finally, if we denote the various coefficients of the terms $v_1^{k_1}v_2^{k_2}\ldots$ in $V(x,v_1,v_2,\ldots)$ by $\Phi(x)P_1(x),\allowbreak{}\,\allowbreak{}\Phi(x)P_2(x),\,\ldots$, we have
\[
\Phi(x)P_1(x)\equiv 0,\quad\Phi(x)P_2(x)\equiv 0,\quad\ldots\, .\qquad(\mathrm{modd.}\,\Phi_1,\Phi_2,\ldots\Phi_r)
\]
and therefore, since by hypothesis the functions $P(x)$ do not all have a divisor in common and there are therefore functions $Q(x)$ for which
\Folio{76}%
\[
P_1(x)Q_1(x)+P_2(x)Q_2(x)+\cdots=1
\]
we have
\[
\Phi(x)\equiv 0\quad(\mathrm{modd.}\,\Phi_1,\Phi_2,\ldots\Phi_r),
\]
and likewise
\[
\Psi(x)\equiv 0\quad(\mathrm{modd.}\,\Psi_1,\Psi_2,\ldots\Psi_r).
\]
The system of equations
\[
\Phi_i\Psi_k=0 \tag*{\scriptsize$(i,k=1,2,\ldots r)$,}
\]
which consists of $r^2$ equations, is obviously satisfied only when one or the other of the two systems of equations
\[
\Phi_k=0\quad\text{or}\quad\Psi_k=0 \tag*{\scriptsize$(k=1,2,\ldots r)$}
\]
is satisfied, that is, when the resolvent $\Phi=0$ or $\Psi=0$ is satisfied. But by hypothesis the functions $\Phi$ and $\Psi$ have no common divisor, since $F(x)$ or $\Phi(x)\Psi(x)$ has no repeated factors. Hence $\Phi\Psi=0$ or $F=0$ must be the resolvent of the system of equations
\[
\Phi_i\Psi_k=0 \tag*{\scriptsize$(i,k=1,2,\ldots r)$}
\]
as well as of the system of equations
\[
F_k=0 \tag*{\scriptsize$(k=1,2,\ldots r)$,}
\]
and so the two modular systems
\[
(\Phi_i\Psi_k)\quad\text{and}\quad(F_k) \tag*{\scriptsize$(i,k=1,2,\ldots r)$}
\]
are equivalent to one another. This gives the rule for composing two modular systems. To form all the elements of the composite system we must multiply each element of one system in turn by each element of the other.

Still assuming that the discriminant differs from zero, we see from the preceding argument that we must be able to decompose the modular system $(F_1,F_2,\ldots F_n)$ into as many “factors” as the function $F(x)$. For functions of several variables, then, we have this theorem as well. If a polynomial $G(x_1,x_2,\ldots x_n)$ vanishes for any one system of values at the same time as the $n$ polynomials $F_1,F_2,\ldots F_n$, it must necessarily be congruent to zero for the modular system $(F_1,F_2,\ldots F_n)$ if that system is irreducible.

\Unit{de21}
\Folio{77}%

\begin{center}
{\large\bfseries \S\ 21.}\par
{\bfseries The properties of divisor systems.}
\end{center}

The definitions developed in the preceding section from the theory of elimination rest on one thing alone. In considering homogeneous linear functions of \emph{several} elements we abstract from the coefficients just as we do for a single element in forming the concept of congruence, and as \emph{Gauss}'s notation expresses it. If we now carry these definitions over to the general sphere of an \emph{arbitrary} domain of rationality $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$, we arrive at the following definitions. They must serve as the basis for treating the polynomials in $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$ arithmetically, that is, the integral rational quantities of an arbitrary domain, if we are to give an exhaustive account of what any number of such quantities $M_1,\ M_2,\ M_3,\ \ldots$ have in common and what thus corresponds to the one thing of the kind there is in the case $\mathfrak{R}=1$, the greatest common divisor of an arbitrary series of integers $m_1,\ m_2,\ m_3,\ \ldots$.

I.\quad Every homogeneous linear function of $M_1,\ M_2,\ M_3,\ \ldots$ with integral coefficients belonging to the domain $(\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots)$ is said to “contain the modular system $(M_1,M_2,M_3,\ldots)$” or again to be “congruent to zero for this modular system,” and we have
\[
M\equiv M'\quad(\mathrm{modd.}\,M_1,M_2,M_3,\ldots),
\]
if the difference $M-M'$ contains the modular system $(M_1,M_2,M_3,\ldots)$. The analogy with the simple case in which the number of elements of the system is one is so complete that we may also, without misgiving, use the term “divisor system” in place of “modular system,” as we have already done above. It expresses the analogy more directly.

II.\quad A modular system $(M_1,M_2,\ldots)$ contains another $(M'_1,M'_2,\ldots)$ if every element of the former contains the modular system $(M'_1,M'_2,\ldots)$. If each of the two modular systems contains the other, they are equivalent, and we write $(M_1,M_2,\ldots)\sim(M'_1,M'_2,\ldots)$.

III.\quad Any quantity containing a modular system $(M_1,M_2,\ldots)$ may be added to its elements, and likewise any element of a modular system may be omitted if it is congruent to zero for the modular system formed by the others. That is, the changes indicated merely transform
\Folio{78}%
the modular system into an equivalent one. Hence if the number one is congruent to zero for a modular system $(M_1,M_2,\ldots)$, this system is equivalent to one and so is no modular system at all in the proper sense of the word.

IV.\quad The modular system common to two modular systems $(M_1,M_2,\ldots)$, $(M'_1,M'_2,\ldots)$, that is, contained in both at once, is formed by the elements of both and is thus represented by the system $(M_1,M_2,\ldots,M'_1,M'_2,\ldots)$, since obviously \emph{every} modular system contained in the first two at once is also contained in this third one.

V.\quad A modular system $(M_1,M_2,\ldots)$ whose individual elements are the various products $M'_hM''_k$ of pairs of elements, one from each of two modular systems $(M'_1,M'_2,\ldots)$, $(M''_1,M''_2,\ldots)$, is said to be “put together or composed of these two systems,” and in view of the analogy between composition and multiplication we shall also call these two systems “factors.”

We shall extend the term “composition” to equivalent systems as a matter of course, and accordingly call any system equivalent to the system $(M'_hM''_k)$ composed of the two systems $(M')$ and $(M'')$ as well. Thus the elements of the composite system are characterized as \emph{bilinear} functions of the elements $M',\ M''$ of the two systems, with integral coefficients belonging to the domain.

A modular system $(M.M',M_1,M_2,\ldots)$ is composed of the two systems
\[
(M,M_1,M_2,\ldots),\quad (M',M_1,M_2,\ldots)
\]
if the modular system $(M,M')\sim 1$, since we can then always replace each pair of elements $M_kM,\ M_kM'$ arising in the composition by $M_k$.

VI.\quad A modular system is called irreducible (or a prime modular system) if it is not composed of two others, each of which is a modular system in the proper sense of the word.

VII.\quad If the quantities $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$ contain just $\mathfrak{n}-1$ mutually independent variable or indeterminate quantities $\mathfrak{R}',\ \mathfrak{R}'',\ \ldots\ \mathfrak{R}^{(\mathfrak{n}-1)}$, there are modular systems of the first, second, $\ldots$ $\mathfrak{n}$\textsuperscript{th} “\emph{level},” and hence also modular systems composed of systems of different levels. Modular systems of level $\mathfrak{m}$ are in themselves $\mathfrak{m}$-fold systems and cannot be formed from fewer than $\mathfrak{m}$ elements.

To resolve a modular system into its factors of the various levels we proceed just as in elimination,
\Folio{79}%
except that we must also take the numerical quantities into account. First we must take out of all the elements their greatest common divisor (in the narrower sense of \S\ 14), that is, the divisor of the first level. From the elements thus freed of their greatest common divisor we must now form two linear functions with indeterminate coefficients $U$, and then introduce in place of one of the variables $\mathfrak{R}',\ \mathfrak{R}'',\ \ldots$, say $\mathfrak{R}^{(\mathfrak{n}-1)}$, a linear function of them all with indeterminate coefficients $u$. If we denote this function by $\mathfrak{R}$, the resultant we get on eliminating $\mathfrak{R}^{(\mathfrak{n}-2)}$ from those two linear functions contains only the $\mathfrak{n}-2$ variables $\mathfrak{R},\ \mathfrak{R}',\ \ldots\ \mathfrak{R}^{(\mathfrak{n}-3)}$. From this resultant we must separate out the greatest divisor independent of the quantities $U$, if it has such a divisor. The modular system then splits, by the rule given under No.~V --- provided the condition stated there is met --- into two systems, one corresponding to the divisor separated out, the other to the remaining divisor of the resultant. The former constitutes the entire modular system of the second level contained in the original one, while the other can now contain only modular systems of higher levels. We then proceed in the same way with this latter system. --- Let $\mathfrak{M}_1,\ \mathfrak{M}_2,\ \ldots$ be the elements of a modular system of level $\mathfrak{m}$, and more particularly of one with no admixture of systems of higher levels either. Then the resultant of $\mathfrak{m}$ linear combinations with indeterminate coefficients $U$ is a polynomial in $\mathfrak{R},\ \mathfrak{R}',\ \ldots\ \mathfrak{R}^{(\mathfrak{n}-\mathfrak{m}-1)}$ and of the indeterminate quantities $U$, and so, for $\mathfrak{m}=\mathfrak{n}$, of the latter \emph{alone}. Now denote by $\mathfrak{N}$ the part of the resultant left after we have separated out the entire factor independent of the quantities $U$. Then those $\mathfrak{m}$ linear combinations of the elements $\mathfrak{M}$, divided by $\mathfrak{N}$, form the $\mathfrak{m}$ elements of a divisor system of level $\mathfrak{m}$ equivalent to the original system, which consists of arbitrarily many elements $\mathfrak{M}$. Here, however, we assume that the factor separated out of the resultant consists entirely of distinct factors. Observe further that if there are still algebraic quantities $\mathfrak{R}$, we must always use the corresponding equation in forming the resultant.

Forming modular systems of level $\mathfrak{m}$ from only $\mathfrak{m}$ elements is exactly analogous to the method of representing simple divisors as fractions by means of linear functions. If only integral rational quantities of the domain are to serve as elements of the system, then
\Folio{80}%
in general, even in natural domains of rationality, a number of elements equal to the level does not suffice. There are also systems that require more elements, much as there are genera of algebraic quantities for which the requisite number of elements of the fundamental system exceeds the order of the genus. It seems appropriate, then, to say that those irreducible divisor systems that admit of a representation by as many elements as their level belong to the “principal class.” Then clearly, if none of the quantities $\mathfrak{R}$ depend algebraically on the others, all irreducible divisors of the first level belong to the principal class. Further, if the number of quantities $\mathfrak{R}$ is one, that is, if we are treating the polynomials in \emph{one} indeterminate quantity $\mathfrak{R}'$ with integer coefficients arithmetically, we must also consider divisor systems of the second level in which one element is an integer and the others are polynomials in $\mathfrak{R}'$ with integer coefficients. These systems can therefore be resolved at once into systems in which the integer is a prime power $p^m$, and we then need deal with the remaining elements only in the sense of congruence to the modulus $p^m$. For $m=1$ we can then represent such a divisor system of the second level, in the way familiar from the theory of congruences, as a product of irreducible systems of two elements $(F(\mathfrak{R}'),p)$, where $F(\mathfrak{R}')$ denotes a polynomial in $\mathfrak{R}'$ irreducible modulo $p$. This puts the theory of higher congruences in a new light and connects it with quite different parts of number theory. In this theory, too, we find the first hints of divisor systems of the second level, both in the paper Mr.~\emph{Dedekind} published from the papers \emph{Gauss} left at his death and in \emph{Schönemann}'s earlier articles, though from a more limited point of view. The natural and far-reaching distinction between modular systems according to their various levels, the separation of divisor systems that are \emph{truly} multiple from those that merely stand for simple divisors, could only have emerged from the arithmetical treatment of polynomials in \emph{several} variables, and to my knowledge nothing has yet been published on this subject. It is true that \emph{Dedekind}'s investigations, which concern only the case $\mathfrak{R}=1$, also rest essentially --- to put it in the terminology adopted here --- on the study of homogeneous linear functions
\Folio{81}%
of several elements with integral coefficients belonging to the domain of rationality, and so implicitly on the study of “divisor systems” as well. Yet since for algebraic numbers there are only divisors of the first level, these systems are only such as take the place of simple divisors. Besides, there is a further difference in conception precisely in the fact that \emph{Dedekind} takes as his starting point the homogeneous linear function itself, while I take the system of its elements as a divisor system. In fact Mr.~\emph{Dedekind}, himself calling attention to the departure from \emph{Kummer}'s view, begins his exposition with the totality of actual numbers divisible by an ideal divisor, while my definitions have always, both before and after the introduction of \emph{Kummer}'s ideal divisors, aimed, in keeping with \emph{Kummer}'s line of thought, at preserving the very concept of divisor. And it was precisely the elements of the homogeneous linear functions that gave a clear indication in this direction, for in treating functions of several variables they necessarily took the place of what the divisor is for functions of a single variable.

Divisor systems that take the place of simple divisors, and hence are not themselves of higher level, can serve, like fractional divisors, as tools of inquiry. But bringing them together in linear forms as above best serves the purpose, both in concept and in form. We can most easily illustrate the relation between the different ways of representing divisors by \emph{Kummer}'s ideal numbers. For suppose, in \emph{Kummer}'s notation, that $\varphi(\alpha)$ and $\psi(\alpha)$ are two equivalent ideal numbers which, when both are multiplied by the same ideal number $f(\alpha)$, give the actual numbers $\Phi(\alpha)$ and $\Psi(\alpha)$, and that no two of the three ideal numbers have a common divisor. Then clearly we may use the fraction
\[
\frac{\Phi(\alpha)}{\Psi(\alpha)}\quad\text{in place of the ideal modulus}\quad\varphi(\alpha),
\]
and the divisor system
\[
(\Phi(\alpha),\Psi(\alpha))\quad\text{in place of the ideal modulus}\quad f(\alpha)
\]
for the purpose. But this system of two elements is not a modular system of the \emph{second level}, since, in the manner explained in \S\ 14, if
\[
\mathrm{Nm}(u\Phi(\alpha)+v\Psi(\alpha))=\mathrm{Nm}\,f(\alpha).F(u,v)
\]
\Folio{82}%
holds, it can be replaced by the simple divisor
\[
\frac{u\Phi(\alpha)+v\Psi(\alpha)}{F(u,v)}
\]
Nevertheless, we can also trace the origin of that divisor system of two elements to a modular system of the second level in the proper sense. For if we denote by $X(x)=0$ the irreducible equation satisfied by $\alpha$, then in the arithmetical theory of polynomials in $x$ with integer coefficients we also have to consider divisor systems of the second level in which $X(x)$ is one of the elements. All these special systems, seen from another point of view, are the subject of the theory of the complex numbers formed from $\alpha$, and the resolution of these systems into their irreducible factors agrees perfectly with the resolution of the complex numbers into their ideal prime factors (cf. \S\ 25). The relation of the individual theories of complex numbers to the arithmetical theory of polynomials in one variable with integer coefficients, which embraces them all, can be seen most clearly --- as can the peculiar nature of modular systems of higher levels in general --- if we take the number of independent variables $\mathfrak{R}$, denoted above by $\mathfrak{n}-1$, greater than one. Take, for instance, $\mathfrak{n}=4$ and think of the three variables $\mathfrak{R}$ as any coordinates in space. The divisors of the first level are then either numbers or polynomials in the coordinates, whose vanishing thus represents surfaces. Among the divisor systems of the second level there are some whose elements cannot possibly all vanish at once and one of whose elements can be chosen to be a number, but there are others for which the simultaneous vanishing of all the elements represents a curve. Among the modular systems of the third level there are some that similarly represent systems of points. The curves that form the complete intersection of two surfaces then belong to the principal class of those divisor systems of the second level, and here, to our surprise, we find a higher point of view from which the question of representing integers as norms of complex numbers appears most directly linked to the question of representing geometric figures in isolation. Finally, the analogy to the relation touched on above, that of the arithmetical theory of polynomials in one variable with integer coefficients to the individual theories of complex numbers, appears, for the case
\Folio{83}%
$\mathfrak{n}=4$, for instance, in the relation of the analytic geometry of space to the individual “geometries” on particular algebraic surfaces.

What precedes is only an introduction, by no means an exhaustive treatment of modular systems of higher levels. Thus we carried out the factorization of such modular systems above not in complete generality but only under certain restrictions. We must leave the removal of these restrictions for another occasion. We can begin to illustrate the questions that arise here with the very simplest case of divisor systems of the second level, that of a single variable $\mathfrak{R}'$, and this gives us an opportunity at the same time to bring out in principle the distinctive features of divisor systems of higher levels as compared with simple divisors. If we put the variable $x$ in place of $\mathfrak{R}'$, then in the theory of polynomials in $x$ with integer coefficients we meet the divisor systems of the second level
\[
(x,p),\quad (x^2,px,p^2),\quad (x^2+p,p^2),\quad (x,pq)
\]
where $p$ and $q$ are to denote two distinct odd primes. The last three modular systems clearly contain the first, and the second and fourth can each be represented as the product of two factors, one of which is $(x,p)$. For we do indeed have
\[
(x^2,px,p^2)\sim(x,p)^2,\quad (x,pq)\sim(x,p)(x,q),
\]
since $(x^2,px,qx,pq)\sim(x,pq)$. But the third modular system $(x^2+p,p^2)$, though “containing” the first in the sense of the definition given above, is at the same time indecomposable by the corresponding definition given above. Thus it does not contain the first system in the way an ordinary number contains one of its divisors, but more nearly in the way a genus domain of higher order contains one of lower order. This departure from the laws of ordinary divisibility is peculiar to modular systems of higher levels. If we treat the divisors of the first level too as divisor \emph{systems}, we must prove that they do \emph{not} have this very peculiarity. This did not escape Mr.~\emph{Dedekind} either. In his exceedingly careful and penetrating way of reasoning, which seems as necessary as it is admirable given his wholly abstract definitions, he expressly stressed the point in \S\ 172 of his “general theory of numbers.”\footnote{Vorlesungen über Zahlentheorie, 3rd edition, Braunschweig 1879. Supplement XI. p.~521.}

\Unit{de22}
\Folio{84}%
\Related{Earlier English renderings of three statements in this section}{english}
\begin{center}
{\large\bfseries \S\ 22.}\par
{\bfseries The integral algebraic forms of the various levels; their absolute equivalence; their resolution into irreducible factors.}
\end{center}

Take any domain of rationality, or more properly, domain of integrity $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, whether a natural domain or a genus domain. By the definition given above (\S\ 15, III) a form of the domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ is \emph{primitive} if its coefficients have no common divisor. But by the results of the investigations in \S\S\ 20 and 21 this condition means only that the coefficients are to have no common divisor \emph{of the first level}. Thus the condition laid down in \S\ 15, III makes a form primitive only in relation to divisors of the first level. With the help of the developments in the two preceding sections we must now narrow the concept of the “primitive,” and
\begin{quote}
what characterizes a \emph{properly} primitive form is that its coefficients are to have no divisor whatever of any level in common.
\end{quote}

For simplicity we have dropped the adjectives “integral” and “algebraic” from the expression “form” here, and we shall continue to do so throughout this section, since it can lead to no ambiguity. Let $F$ be a form of the domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ in the indeterminates $u',\ u'',\ u''',\ \ldots$, and let $U',\ U'',\ U''',\ \ldots$ be the various products of powers of the indeterminates $u',\ u'',\ u''',\ \ldots$ in the expansion of $F$, so that
\[
F=M'U'+M''U''+M'''U'''+\cdots
\]
where the coefficients $M$ are “integral” quantities of the domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$. By the definitions given in \S\ 21 the condition for $F$ to be properly primitive is then the equivalence
\[
(M',M'',M''',\ldots)\sim 1,
\]
that is, a form is properly primitive if the modular system whose elements are its coefficients is equivalent to one. The connection that comes out here between the two points of view --- one in which we consider the quantities $M$ quite abstractly as elements of a system, the other in which we use them as coefficients of a form to construct a concrete combination of quantities --- will now guide us in extending the definitions of \S\ 21 to forms whose coefficients are the quantities $M$.

\Folio{85}%
I.\quad We shall say that a form “\emph{contains}” another form if the system of coefficients of the latter is contained in that of the former (as defined in \S\ 21, II).

II.\quad If the form $F$ is contained in the form $F_0$ and conversely $F_0$ in $F$, the two forms are “absolutely equivalent” to each other (cf. \S\ 21, II).

III.\quad Every properly primitive form is absolutely equivalent to one.

IV.\quad The form $uF+F_0$, arising from a linear combination of any two forms $F$ and $F_0$ with the indeterminate coefficient $u$, is contained in each of the two forms $F$ and $F_0$ and constitutes their greatest common content (cf. \S\ 21, IV).

Hence if $F$ is contained in $F_0$, then $F$ is absolutely equivalent to the form $uF+F_0$.

V.\quad In keeping with the terminology introduced in \S\ 21, V we shall also call the form that arises by actually multiplying two other forms, and any form equivalent to such a product of two forms, the form compounded or composed of the first two.

VI.\quad A form is said to be “\emph{incapable of decomposition},” “\emph{irreducible}” or a “\emph{prime form}” if it is equivalent to no product of two \emph{nonprimitive} forms of the specified domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ (cf. \S\ 21, VI).

VII.\quad If the quantities $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$ contain just $\mathfrak{n}-1$ mutually independent variables $\mathfrak{R}',\ \mathfrak{R}'',\ \ldots\ \mathfrak{R}^{(\mathfrak{n}-1)}$, there are forms of the first, second, $\ldots$ $\mathfrak{n}$\textsuperscript{th} level and also forms composed of such forms of different levels (cf. \S\ 21, VII).

Forms of the second or a higher level, and in general those that contain no forms of the first level, are indeed primitive in the earlier, wider sense, but \emph{improperly} primitive, and this quality of being “improperly primitive” clearly admits of different “levels,” just as the forms themselves do.

Forms of level $\mathfrak{m}$ consist of $\mathfrak{m}$ or more terms. Those with at most $\mathfrak{m}$ terms, whose system of coefficients thus likewise consists of only $\mathfrak{m}$ elements, form the principal class together with all forms equivalent to them. In natural domains of rationality all forms of the first level
\Folio{86}%
belong to the principal class, but not all forms of higher level do (cf. \S\ 21).

VIII.\quad Different forms with \emph{the same coefficients} are absolutely equivalent to each other, since the definitions given above (under I and II) refer solely to the coefficients of the form.

Thus every form is absolutely equivalent to a \emph{linear} one.

IX.\quad If a homogeneous linear form $F$ is contained in another $F_0$, we can transform the former into the latter by substituting forms of the domain for the indeterminates of $F$. These forms are themselves linear whenever $F_0$ too is a linear form. In this case, then, we can transform the linear form $F$ that is contained into the form $F_0$ that contains it by a linear substitution with \emph{integral} coefficients, and this is at the same time a \emph{sufficient} condition for $F$ to be contained in $F_0$.

The “linear substitution” of course refers to the \emph{indeterminates} of the forms, and by “integral” coefficients we mean those that are polynomials in $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$, hence \emph{integral} quantities of the domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$. As a corollary of proposition IX we must also single out the following proposition:

X.\quad Equivalent homogeneous linear forms can be transformed into one another by substitutions with integral coefficients.

If the forms $F,\ F_0$ have the elements $M,\ M_0$ respectively, so that
\[
\tag{$A$}
F_0=\sum_h M_0^{(h)}u_0^{(h)},\quad F=\sum_k M^{(k)}u^{(k)}
\qquad {\scriptstyle(h=1,2,\ldots;\ k=1,2,\ldots)}
\]
then by definition I there are relations
\[
\tag{$B$}
M_0^{(h)}=\sum_k C_{hk}M^{(k)}
\qquad {\scriptstyle(h=1,2,\ldots;\ k=1,2,\ldots)}.
\]
Thus we have
\[
\tag{$C$}
F_0=\sum_h\sum_k C_{hk}M^{(k)}u_0^{(h)}
\qquad {\scriptstyle(h=1,2,\ldots;\ k=1,2,\ldots)},
\]
and consequently the substitution
\[
\tag{$\overline{C}$}
u^{(k)}=\sum_h C_{hk}u_0^{(h)}
\qquad {\scriptstyle(h=1,2,\ldots;\ k=1,2,\ldots)}
\]
transforms the form $F$ into the form $F_0$, as stated in the proposition numbered IX.

Since by \S\ 14 or \S\ 17, $\mathrm{II}'$ every element $M$ is divisible by the algebraic divisor formed from $F$, it follows, as equation $(C)$
\Folio{87}%
shows, that the form $F_0$ too has this property, that is, we have
\[
\tag{$D$}
\mathrm{Fm}(M'u'+M''u''+M'''u'''+\cdots).F_0\equiv 0\quad (\mathrm{mod.}\,F).
\]
What characterizes $F$ as a pure form of the first level is that the form denoted by $\mathrm{Fm}(M'u'+M''u''+M'''u'''+\dots)$ is properly primitive, since otherwise the norm of $F$ contains, besides the divisor of the first level common to all its coefficients, divisor systems of higher levels as well. If, then, such a form $F$ can be transformed into $F_0$ by a linear substitution with integral coefficients, the form $F_0$ multiplied by a properly primitive form is divisible by $F$. Conversely, we can also deduce the possibility of the transformation from what has just emerged as a consequence, as we shall now show.

Let $E,\ F,\ F_0$ be forms of the domain, linear or nonlinear, with $E$ a \emph{properly} primitive form and $F_0$ a \emph{pure form of the first level}. Further, let
\[
F_0=\sum_i M_0^{(i)}U_0^{(i)},\quad F=\sum_k M^{(k)}U^{(k)},
\]
where $U_0^{(i)},\ U^{(k)}$ denote products of powers of the indeterminates of the forms. Now suppose that the congruence
\[
\tag{$E$}
EF_0\equiv 0\quad(\mathrm{mod.}\,F)
\]
holds, so that $F$ too must be a pure form of the first level. In the notation introduced in \S\ 14 we can also write the assumed congruence as follows:
\[
\tag{$E'$}
E.\mathrm{Fm}(M'_0U'_0+M''_0U''_0+\cdots).\mathrm{mod}\,[M'_0U'_0+M''_0U''_0+\cdots]\equiv 0\quad(\mathrm{mod.}\,F),
\]
and here $\mathrm{Fm}(M'_0U'_0+M''_0U''_0+\cdots)$ is a \emph{properly} primitive form, since we have assumed $F_0$ to be a pure form of the first level. The product $E.\mathrm{Fm}(M'_0U'_0+M''_0U''_0+\cdots)$ is therefore also a properly primitive form, and let its expansion in products of powers of the indeterminates be $L'V'+L''V''+L'''V'''+\cdots$. The congruence $(E')$ then becomes
\[
\mathrm{mod}\,[M'_0U'_0+M''_0U''_0+\cdots].\sum_h L^{(h)}V^{(h)}\equiv 0\quad(\mathrm{mod.}\,F)
\]
Since by the second fundamental theorem (\S\ 17, II or $\mathrm{II}'$) every element of the form $F_0$ is divisible by $\mathrm{mod}\,[M'_0U'_0+M''_0U''_0+\cdots]$, we have for each of these elements $M_0^{(i)}$ the congruence
\[
M_0^{(i)}\sum_h L^{(h)}V^{(h)}\equiv 0\quad(\mathrm{mod.}\,F),
\]
from which we deduce the congruences modulo the \emph{modular system} of coefficients of $F$
\[
M_0^{(i)}L^{(h)}\equiv 0\quad(\mathrm{modd.}\,M',\ M'',\ M''',\ldots)
\]
\Folio{88}%
and finally, since the modular system $(L',\ L'',\ L''',\ldots)$ is equivalent to one, the congruences
\[
M'_0\equiv 0,\quad M''_0\equiv 0,\quad M'''_0\equiv 0,\quad\ldots\qquad(\mathrm{modd.}\,M',\ M'',\ M''',\ldots) \] follow. These congruences contain the necessary and sufficient condition for the form $F$ to be contained in $F_0$ and hence for $F$ to be transformable into $F_0$ by a substitution with integral coefficients.

It follows from the preceding argument that for pure forms of the first level we can replace definition IX above by the following:

$\mathrm{IX}'$.\quad A form $F$ is contained in $F_0$ if there exists a properly primitive form $E$ for which the product $EF_0$ is actually divisible by $F$.

If the two forms stand in this relation to each other both ways, they are equivalent, and so we arrive at the new criterion of equivalence:

$\mathrm{X}'$.\quad Two forms are absolutely equivalent if they differ only by factors that are properly primitive forms.

Of the two different criteria of equivalence X and $\mathrm{X}'$, the first rests on the transformation of forms, the second on their composition. Thus the first rests on \emph{Gauss}'s principle of equivalence, with which the theory of quadratic forms opens in Section V of the Disqq. Arithm. art.~157, the second on \emph{Kummer}'s principle of equivalence, which forms the starting point of his theory of ideal numbers, whereas \emph{Gauss} puts it to use only later in the development of the theory (Disqq. Arithm. art.~234 sqq.). That the two different definitions given under Nos.~X and $\mathrm{X}'$ for the equivalence of integral algebraic forms coincide exactly is the central point of the foregoing discussion, and the discussion itself rests essentially --- let this be well understood --- on the second fundamental theorem developed in \S\ 17, II.

Clearly it is the fact that \emph{properly} primitive forms have in every respect the character of units that this second definition of absolute equivalence $\mathrm{X}'$ makes the natural foundation of the arithmetical theory of integral algebraic quantities and forms, and on this natural foundation we can also build up the whole theory most simply. Thus, for example, we can state in the clearest possible way as the main theorems of the theory of forms the principal results that in \S\S\ 14 to 18
\Folio{89}%
we connected with the concept of algebraic divisors if we actually treat the properly primitive forms as units or “unit forms” and simply
\begin{quote}
call a form $F$ a factor or divisor of a form $F_0$ whenever $F_0$ is divisible by $F$ in the sense of absolute equivalence, that is, whenever $F_0$ multiplied by a properly primitive form is actually divisible by $F$.
\end{quote}

The two fundamental theorems (\S\ 15, IX and \S\ 17, II) then read as follows:

XI.\quad Absolutely equivalent forms have the same divisors.

XII.\quad Forms with the same coefficients are equivalent.

Thus the two propositions show, first, that equivalent forms can take each other's place in division by other forms, and second, that the integral algebraic quantities that constitute the coefficients of the forms are all that is essential to them (cf. No.~VIII).

Finally, we must put the result on the resolution of divisors given in \S\ 18 in the form of the following proposition:

XIII.\quad In the sense of absolute equivalence every integral algebraic form can be represented as a product of irreducible forms (prime forms), and in only one way, thus in a completely determinate way.

Both the definition of equivalence $\mathrm{X}'$ and the discussion we have linked to it here refer exclusively to pure forms of the first level, that is, to those forms
\[
M'u'+M''u''+M'''u'''+\cdots,
\]
for which the form denoted (already in \S\ 14) by $\mathrm{Fm}(M'u'+M''u''+M'''u'''+\dots)$ is \emph{properly} primitive. But they suffice entirely for the simplest case, that of algebraic numbers, where there are no divisors of higher levels. Further, they suffice for us to appreciate the general significance of introducing integral algebraic forms into the theory of algebraic quantities, and also to see how to extend the results to forms of higher level.

The “integral” quantities of any natural domain of rationality with the elements $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$, that is, polynomials with integer coefficients in arbitrarily many independent variables $\mathfrak{R}$, can, as we showed in \S\ 4, be resolved into irreducible factors in just one,
\Folio{90}%
hence determinate, way. The proof rests on just two facts:
\begin{quote}
first, we give a procedure by which we can resolve such a quantity into factors belonging to the prescribed domain of quantities, and hence can also recognize irreducibility, and

second, we can represent the greatest common divisor of two quantities, hence the number one if they are relatively prime, as a homogeneous linear function of them with coefficients likewise drawn from the prescribed domain of quantities.
\end{quote}

If we call these the two requirements for unique factorization into irreducible factors, it is well known that the second ceases to hold in general as soon as we pass from a natural domain of rationality to genus domains and leave the domains of quantities so determined as they stand. But enlarge this domain of quantities by all the integral algebraic \emph{forms} of the genus domain, and the second requirement is met. In this enlarged sphere of algebraic objects both the first requirement and the more general one \emph{of preserving the algebraic laws of calculation} are still met in full, with the single proviso that absolute equivalence must take the place of equality throughout. Thus, for example, the totality of forms in arbitrarily many indeterminates whose coefficients are integral algebraic \emph{numbers} of a given genus constitutes a domain in which all the operations of arithmetic and the simple laws of ordinary integers hold in full. Likewise, in passing from polynomials in the variables $\mathfrak{R}$ to integral algebraic functions we retain unique factorization into irreducible divisors (of the first level) (cf. XIII), if we associate all the forms of the first level, which include the integral algebraic functions themselves. Finally, if for the full development of the theory of integral functions (rational and algebraic) of variable quantities $\mathfrak{R}$ we also take the \emph{systems} of divisors into account, then the association of forms is necessary and sufficient to preserve the laws of factorization, and, mark this well, in natural domains just as much as in genus domains, so that
\Folio{91}%
the passage from the rational to the algebraic makes no difference here either.

In defining algebraic divisors in \S\S\ 14 and 15 and consequently also in factoring them, we left divisors of higher levels out of account. The forms there called primitive are not \emph{properly} primitive and so may still contain divisors of higher levels, and the definition (\S\ 15, VIII) of equivalence of algebraic divisors thus establishes for the forms from which they are made only an “equivalence \emph{of the first level}.” In those first investigations of divisors the very intention, to make it easier to survey the whole, was to take just the one step from the realm of polynomials to that of algebraic functions, without taking at the same time the other step from divisors of the first level to those of the second. But now that in \S\S\ 20 and 21 we have introduced and treated divisors of the various levels, first for natural and then for arbitrary domains of rationality, we can carry over the above definitions and results from forms of the first level to forms of higher level. In place of definitions $\mathrm{IX}'$, $\mathrm{X}'$ we have the following more general ones for pure forms of level $\mathfrak{m}$:

$\mathrm{IX}^{0}$.\quad Let $F_1,\ F_2,\ \ldots\ F_{\mathfrak{m}}$ denote integral algebraic forms that all have the same coefficients and thus differ only in their systems of indeterminates. Then one of these forms is contained in a form $F_0$ if $F_0$ is absolutely equivalent, in the sense of definition $\mathrm{X}'$, to a homogeneous polynomial in the $\mathfrak{m}$ forms $F_1,\ F_2,\ \ldots\ F_{\mathfrak{m}}$.

$\mathrm{X}^{0}$.\quad Two forms are absolutely equivalent if each contains the other.

Definition $\mathrm{IX}^{0}$ makes use of the criterion of equivalence $\mathrm{X}'$ given for forms of the first level, and thus so, implicitly, does definition $\mathrm{X}^{0}$, which refers back to the former. But that criterion $\mathrm{X}'$ would be too narrow for divisors of level $\mathfrak{m}$ and so would not suffice. Equivalence in the sense of definition $\mathrm{X}^{0}$ follows from equivalence by definition $\mathrm{X}'$, but the converse does not hold.

Since under any natural criterion of equivalence all forms with the same coefficients must be equivalent to one another, we can apply definition $\mathrm{X}^{0}$ to two such forms. A form $F$ of level $\mathfrak{m}$, which for different systems of
\Folio{92}%
indeterminates we may denote by $F_1,\ F_2,\ \ldots\ F_{\mathfrak{m}}$ as above in $\mathrm{IX}^{0}$, must then be representable, in the sense of the criterion of equivalence $\mathrm{X}'$, as a homogeneous linear function of $F_1,\ F_2,\ \ldots\ F_{\mathfrak{m}}$.\Slp{k92a} This can serve at the same time as a definition of the level $\mathfrak{m}$ of a pure form $F$, provided only we add that no number smaller than $\mathfrak{m}$ suffices for that representation. The general criterion of equivalence $\mathrm{X}^{0}$ for forms of all levels, like the more special one $\mathrm{X}'$ given for forms of the first level, agrees exactly with the earlier definition of equivalence based on transformation. In light of the investigations in \S\S\ 20 and 21, and with just the same exclusion of forms containing repeated factors as there, it allows us to state the general theorem on resolving integral algebraic forms into their irreducible factors of the various levels, which we must single out as a principal result:

$\mathrm{XIII}^{0}$.\quad In the sense of absolute equivalence $\mathrm{X}^{0}$ every integral algebraic form can be represented as a product of irreducible forms (prime forms), and in only one way, thus in a completely determinate way.

This theorem shows that the fundamental laws of ordinary numbers still hold even in the most general sphere of algebraic quantities --- when we associate the algebraic forms --- and at the same time it sets forth that general result of the theory of elimination developed in \S\ 10 in the wider sense of the arithmetical theory of algebraic quantities. For if $G',\ G'',\ G''',\ \ldots$ denote polynomials with integer coefficients in $\mathfrak{n}-1$ independently varying quantities $\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ \ldots$ and $U',\ U'',\ U''',\ \ldots$ the various products of powers of indeterminate quantities $u',\ u'',\ u''',\ \ldots$, then by \S\ 15, I
\[
\tag{$F$}
G'U'+G''U''+G'''U'''+\cdots
\]
is an integral rational form of the domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, and by \S\ 10 the equation
\[
G'U'+G''U''+G'''U'''+\cdots=0,
\]
which represents the system of equations
\[
\tag{$G$}
G'=0,\quad G''=0,\quad G'''=0,\quad\ldots
\]
establishes algebraic relations between the variables $\mathfrak{R}$, and the closer study of these relations was designated there as the task of the theory of elimination. Now if we represent the form $(F)$ by $\mathrm{XIII}^{0}$ as a product of prime forms, we find that these are of
\Folio{93}%
two kinds, in that some vanish for particular values of the variables $\mathfrak{R}$ while the others do not. To the latter belong, for instance, any primes that happen to be divisors of $(F)$. But the former prime forms, which can belong only to the first $\mathfrak{n}-1$ levels, give, when set equal to zero, the various irreducible resolvents of the system of equations $(G)$. And the systems of equations we get by setting the individual coefficients of each prime form in turn equal to zero constitute the individual irreducible parts, belonging to the various levels, of that original system $(G)$.

\begin{center}\rule{4em}{0.35pt}\end{center}

The association of integral algebraic forms, to which the further development of that “methodical device of indeterminate coefficients” has led, brings about, as the principal result $\mathrm{XIII}^{0}$ above shows, “the preservation of definitions and laws in passing from the rational to the algebraic” which we made a requirement at the beginning of \S\ 20. It supplies the “\emph{simplest}” apparatus necessary and sufficient to set forth the arithmetical properties of the most general algebraic quantities “\emph{completely}” and “\emph{in the simplest way}.” The expressions emphasized are taken from the first sentence of Mr.~\emph{Kirchhoff}'s Mechanik, in which he states that the task of mechanics is to describe the motions that take place in nature \emph{completely} and \emph{in the simplest way}. In the word “describe” we rightly find a hint as to the scientific apparatus to be used, and \emph{Kirchhoff}'s demand for simplicity applies as much to the means of description as to the description itself. To be sure, the simplest account of mechanical processes might in itself seem sufficient even if it called on the most highly developed resources of analysis. But that further advantage of the simplest means, as exemplified in \emph{Dirichlet}'s paper on the stability of equilibrium\footnote{Journal f. Mathematik vol.~32, p.~85.}, fulfills what \emph{Kirchhoff}'s second demand requires in a higher sense, that we seek out the simplest sources of knowledge.

In the arithmetical theory of algebraic quantities the association of forms is just as necessary as
\Folio{94}%
the association of imaginary with real quantities in analysis, and in general the two are comparable in many respects. Much as the line of real numbers expands by means of the “lateral unit”\footnote{\emph{Gauss} Werke vol.~II, p.~178.} into the plane of complex numbers, so the indeterminates of the integral algebraic forms enlarge a domain of quantities $[\mathfrak{R}',\ \mathfrak{R}'',\ \mathfrak{R}''',\ldots]$, so to speak, in its “dimension.” And \emph{exactly} as the biquadratic residue character on the line of real numbers can be discerned only from points on either side of it, so the laws of the phenomena at the boundary of the domain of \emph{forms}, a boundary constituted by the original domain of \emph{quantities}, can be stated in the simplest way only from points of view inside the domain of the forms associated with the quantities. Further, just as it is quite possible to develop the properties of functions of $x+yi$ “completely” by treating them as functions of $x$ and $y$, so too, in place of forms of the first level we can treat the systems of their coefficients “completely” as modular systems according to \S\ 21. In either case, however, such a treatment would fall short of \emph{Kirchhoff}'s second demand, and we should have missed what matters most for insight and understanding.

While the almost surprising simplicity and generality of the results we have reached show how well the association of forms serves our purpose, in domains with variable quantities $\mathfrak{R}$ it also seems wholly \emph{appropriate}, since the algebraic objects added stay entirely within the sphere of our inquiry. So much so, indeed, that we must take some care to distinguish the indeterminates of the forms $(u)$ from the indeterminates or variables $(\mathfrak{R})$ that constitute the elements of the domain, according to their very different places in the argument\footnote{A similar distinction between the variables $z$ and $\mathfrak{R}$ occurs in \S\ 10.}. But for the genus domains that arise from the absolute domain of rationality $\mathfrak{R}=1$, that is, for domains of algebraic \emph{numbers}, the association of forms with integral algebraic coefficients has at first sight something foreign about it. Yet to dispel this air of strangeness we need only recall how \emph{Gauss} introduced quadratic forms into pure arithmetic. Before \emph{Gauss} only quadratic forms of \emph{numbers} were known.
\Folio{95}%
It was \emph{Gauss} who, in dealing with quadratic forms, first abandoned the earlier narrow view that considered only which numbers could be represented and introduced forms with genuine “indeterminates” (indeterminatae) into arithmetic. This view of quadratic forms, entirely new and utterly different from the earlier one, is one of the most admirable conceptions of his far-seeing and penetrating mind. How much importance he himself attached to introducing indeterminates into arithmetic is clear from many passages of his new, systematic treatment of quadratic forms, founded on it in its main parts. It is the later parts of the development in particular, the composition of forms and the representation of binary forms by ternary ones, that rest on it. Right at the outset, the notation $(a,b,c)$ that \emph{Gauss} introduces for the form shows the subordinate place he assigns the indeterminates $x,\ y$ in the form $ax^2+2bxy+cy^2$. And in fact, once equivalence has been defined by the equations for transforming the coefficients, we could conceive and treat the whole of \emph{Gauss}'s theory of binary quadratic forms $ax^2+2bxy+cy^2$ as a theory of systems of three numbers $(a,b,c)$. But if we thus dispensed altogether with the indeterminates $x$ and $y$ as a basis for calculation, it would be much harder to keep the operations and results in view, and we should also lose essential theoretical points of view. --- This account may at the same time serve to illustrate by example the relation mentioned above between a theory of abstract modular systems and the theory of forms equipped with the indeterminates as a basis for calculation.

Some kind of association is necessary. We must extend either the “analytic” or the “dimensional” character of algebraic quantities if the laws of factorization are to retain their full force in passing from the rational to the algebraic sphere. While the above association of \emph{forms} extends the original domain of quantities in dimension, the kind of association mentioned in \S\ 19 alters the analytic character. For we had to associate \emph{Weierstrass}'s \emph{transcendental} prime functions with the \emph{algebraic} functions of one variable, and the singular moduli of elliptic functions with the algebraic numbers formed from square roots and hence rationally
\Folio{96}%
expressible in terms of cyclotomic quantities. \emph{Kummer}'s ideal numbers, too, are associated objects, at least in conception. Here, as in the above association of forms, a certain equivalence takes the place of equality, and precisely the same thing happens in \emph{every} step by which we extend the domain of arithmetic\footnote{\emph{Gauss} Werke vol.~II, p.~175.} by taking in new objects, that is, by “associating.”

\Unit{de23}

\begin{center}
{\large\bfseries \S\ 23.}\par
{\bfseries The relative equivalence of integral algebraic forms.}
\end{center}

In the preceding section we took an entirely arbitrary domain of rationality as our starting point and drew no distinction between natural domains and genus domains. This was perfectly admissible and also appropriate, for it showed clearly that the arguments given there require no distinction whatever between rational and algebraic functions. But for the discussion in this and the following sections such a distinction is essential. For these sections, then, let us fix at the outset a natural domain of rationality $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ and a particular genus $\mathfrak{G}$ and species $\mathfrak{S}$ of algebraic quantities arising from it. We can now use \emph{Kummer}'s principle of equivalence (cf.\ \S\ 19) to define relative equivalence (which depends on the particular species $\mathfrak{S}$) for the most general integral algebraic forms, much as we did in \S\ 19 for algebraic numbers and divisors of the first level.

\begin{quote}
I.\quad Two forms of any level are relatively equivalent if, when composed with the same form (\S\ 22, V), each is absolutely equivalent to an integral algebraic quantity of the species $\mathfrak{S}$, hence to a form which by \S\ 15, V belongs to the principal class.
\end{quote}

The condition just given for relative equivalence is always sufficient, but only for forms of the first level is it also necessary. For forms of higher levels we shall give the more general condition below ($\mathrm{I}^{0}$). But to lead up to it we must first modify this more restricted condition a little.

Two forms $F$ and $F_0$ that meet the condition just given must satisfy equations
\[
F\mathbin{.}\overline{F}\mathbin{.}\Phi=X\Psi,\qquad F'\mathbin{.}\overline{F}\mathbin{.}\Phi'=X'\Psi'
\]
\Folio{97}%
in which $X,X'$ denote integral algebraic quantities and $\overline{F},\Phi,\Psi,\Phi',\Psi'$ integral algebraic forms of the species $\mathfrak{S}$, the last four of which are properly primitive. This gives the relation $FX'\Phi\Psi'=F'X\Phi'\Psi$ and hence, since $\Phi\Psi'$ and $\Phi'\Psi$ are properly primitive forms of the species $\mathfrak{S}$, the \emph{absolute} equivalence $FX'\sim F'X$, in the narrower sense \emph{which we must keep to throughout whenever we use absolute equivalence in dealing with relative equivalence}\footnote{In \S\ 19 above (p.~64), too, the absolute equivalence of algebraic divisors used in defining relative equivalence must be taken in the narrower sense that the numerator of either algebraic divisor, divided by the other divisor, is an integral algebraic form \emph{of the specified species}.}. That is, the primitive forms that serve as factors to turn the equivalence into an equation must themselves belong to the species on which the concept of \emph{relative} equivalence depends. If we now include in the \emph{principal class} of forms of $\mathfrak{S}$ all those absolutely equivalent in this narrower sense to integral algebraic \emph{quantities} of the species $\mathfrak{S}$ (which already belong to it by \S\ 15, V), we can replace definition I above by a modification of it exactly analogous to the definition of absolute equivalence in \S\ 22, $\mathrm{X}'$.

\begin{quote}
$\mathrm{I}'$.\quad Integral algebraic forms are relatively equivalent if they differ only by factors belonging to the principal class. Thus for relative equivalence the forms of the principal class behave like units.
\end{quote}

This definition of relative equivalence suffices even for forms of higher levels if we replace the narrower definitions of the principal class and of absolute equivalence (\S\ 15, V and \S\ 22, $\mathrm{X}'$) by the broader and more general ones given in \S\ 22, VII and $\mathrm{X}^{0}$.

For forms of the \emph{first} level we have, moreover, the following counterparts of the conditions for absolute equivalence given in \S\ 22, II and X:

\begin{quote}
II.\quad Two integral algebraic forms $F,F'$ of the first level are relatively equivalent if the coefficients of $F$ multiplied by an integral algebraic quantity $X'$ and the coefficients of $F'$ multiplied by an integral algebraic quantity $X$ are such that one set can be expressed as homogeneous linear functions of the other, with the coefficients of the linear expressions belonging to the specified species domain $(\mathfrak{S})$.
\end{quote}

\Folio{98}%
\begin{quote}
III.\quad \emph{Linear} integral algebraic forms of the first level are relatively equivalent if, on multiplying each by an integral algebraic quantity of the species $\mathfrak{S}$, we can transform each into the other by linear substitutions with integral coefficients belonging to the species domain $(\mathfrak{S})$.
\end{quote}

Analogous conditions of transformation for the relative equivalence of forms of higher levels must wait for another occasion. These conditions will probably follow more simply from the point of view set out in \S\ 25, according to which we are to replace integral \emph{algebraic} forms of the $\mathfrak{m}$\textsuperscript{th} level in a domain with $\mathfrak{n}-1$ variables $\mathfrak{R}$ by integral \emph{rational} forms of the $(\mathfrak{m}+1)$\textsuperscript{th} level in a domain with $\mathfrak{n}$ variables $\mathfrak{R}$.

\Unit{de24}

\begin{center}
{\large\bfseries \S\ 24.}\par
{\bfseries The fundamental forms, in particular the linear forms of the realm of algebraic numbers.}
\end{center}

To show that it takes only the simplest means and, in particular, no formal apparatus whatever to set out the \emph{general} properties of integral algebraic forms, we have so far dispensed with any “reduction” of the forms. But we shall now show how to reduce them to certain “basic forms,” so that we can go on from there to some \emph{more specific} investigations.

If we multiply the elements of a modular system $(M',M'',M''',\ldots)$ of the genus $\mathfrak{G}$ by all the elements of a fundamental system of $(\mathfrak{G})$, we get an equivalent modular system $(M_0',M_0'',M_0''',\ldots)$ with the following property. Every integral quantity of the genus domain $\mathfrak{G}$ that contains the modular system $M_0$ can be expressed as a homogeneous linear function of $M_0',M_0'',M_0''',\ldots$ with integral coefficients belonging to the domain of rationality $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, hence to the \emph{stem-domain}. \emph{All} systems $M_0$ characterized by this property --- and there are such systems in every particular \emph{species} $\mathfrak{S}$ as well --- thus admit a more restricted representation than the one we have used so far, in which we allowed coefficients from the genus or the species itself. And though this more restricted representation will prove to be of particular interest, we must still take care not to confine ourselves to the more special systems $M_0$, since we would give up a good many advantages. By the method given in \S\S\ 6 and 7 we can reduce the systems $M_0$ to equivalent systems with as few
\Folio{99}%
elements as possible, and for $\mathfrak{R}=1$ the number of elements in these reduced systems is always $n$, that is, the number denoting the order of the species $\mathfrak{S}$. Let us call any form made up of them, that is, any form whose coefficients are the elements of this modular system $(M_0)$, a “\emph{basic form}” or “\emph{fundamental form}.” Thus a form whose coefficients are the distinct elements of a fundamental system of the species $\mathfrak{S}$ is a “\emph{properly primitive fundamental form}.”

\par\medskip\centerline{\rule{.23\linewidth}{.35pt}}\medskip
In the case of the absolute domain of rationality $\mathfrak{R}=1$, which we shall now consider more closely, every form has an equivalent linear basic form of $n$ terms
\[
u'x'+u''x''+\cdots+u^{(n)}x^{(n)},
\]
in which $x',x'',x''',\ldots$ denote algebraic integers of the species domain $(\mathfrak{S})$. This follows at once from the more general discussion above. Still, to give a clearer view of the argument leading to such basic forms, an argument exceedingly simple in conception, we shall give it here in full for this most elementary case $\mathfrak{R}=1$.

Let $\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots$ be any algebraic integers of a genus domain $(\mathfrak{G})$, at least one of which, say $\mathfrak{x}'$, belongs to the genus $\mathfrak{G}$ itself and so is of order $n$. Then by \S\ 5 the polynomials in $\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots$ with integer coefficients form a definite species domain $(\mathfrak{S})$ of the genus domain $(\mathfrak{G})$, which we shall denote by $[\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots]$. The \emph{homogeneous} polynomials in $\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots$, that is, those which, when expressed as polynomials, have no term independent of $\mathfrak{x}',\mathfrak{x}'',\mathfrak{x}''',\ldots$ and so are homogeneous integral \emph{linear} functions of the quantities $\mathfrak{x}$ with coefficients in the species domain $(\mathfrak{S})$, either fill the whole domain $(\mathfrak{S})$ or form a subdomain $(\overline{\mathfrak{S}})$ of $(\mathfrak{S})$. Since even the $n$\textsuperscript{th} power of each element $\mathfrak{x}$ can be expressed as a polynomial in $\mathfrak{x}$ of the $(n-1)$\textsuperscript{th} degree with integer coefficients, the products of powers of the elements $\mathfrak{x}$ in which the exponent is less than $n$ suffice to express all these homogeneous functions as homogeneous linear functions of those products with integer coefficients. Let us denote these new elements, which suffice for the \emph{linear} representation, by $\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots$. Then
\Folio{100}%
the system $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$ forms a modular system of the special kind already mentioned above. By virtue of this property we can express every number of the species $\mathfrak{S}$ that contains the modular system as a homogeneous linear function of the elements with integer coefficients, that is, coefficients belonging to the stem-domain $\mathfrak{R}=1$. For the purpose of this particular representation, too, the system is plainly equivalent to any other $(\mathfrak{x}_1',\mathfrak{x}_1'',\mathfrak{x}_1''',\ldots)$ with the property that each element of either system is a homogeneous linear function of the other with integer coefficients. Now suppose that in the system $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$ we express each element as a homogeneous linear function of any $n$ of them $\mathfrak{x}_0',\mathfrak{x}_0'',\ldots\,\mathfrak{x}_0^{(n)}$, subject only to the condition that they be linearly independent. The coefficients are then rational numbers, either integers or fractions. If in all these expressions we replace the integer coefficients by zero and reduce the fractional coefficients to the positive proper fractions that differ from them by integers, we get an equivalent system $(\mathfrak{x}_0',\mathfrak{x}_0'',\ldots\,\mathfrak{x}_0^{(n)},\mathfrak{x}_1^{(n+1)},\ldots)$ with the same first $n$ elements as the original system. If this system still has more than $n$ elements, at least \emph{one} of these $n$ elements, say $\mathfrak{x}_0'$, must actually occur in the linear expression for $\mathfrak{x}_1^{(n+1)}$ in terms of $\mathfrak{x}_0',\mathfrak{x}_0'',\ldots\,\mathfrak{x}_0^{(n)}$. The coefficient of $\mathfrak{x}_0'$ in the linear expression is then a proper fraction, and so the discriminant of the $n$ algebraic integers $\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots\,\mathfrak{x}_1^{(n+1)}$ is smaller than the discriminant of the first $n$ elements $\mathfrak{x}_0',\mathfrak{x}_0'',\ldots\,\mathfrak{x}_0^{(n)}$. Now even in the system $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$ we start with, we can take as the first $n$ elements those whose discriminant is as small as possible. The preceding argument thus shows

\begin{quote}
that a system of $n+1$ or more algebraic integers $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$ can be replaced either by one containing only $n$ of the elements $\mathfrak{x}_0$, or by one in which one of the discriminants is smaller than the smallest of all those that can be formed from the elements of the first system.
\end{quote}

But we must come to a point where the discriminants can be reduced no further. It follows, finally, that \emph{every} modular system of algebraic integers of the $n$\textsuperscript{th} order $(\mathfrak{x}_0',\mathfrak{x}_0'',\mathfrak{x}_0''',\ldots)$ can be replaced by a fundamental system $(x',x'',\ldots\,x^{(n)})$ of just $n$ elements. If the number one
\Folio{101}%
contains the fundamental modular system $(x',x'',\ldots\,x^{(n)})$, this is a fundamental system of the species $\mathfrak{S}$ or of the species domain $(\mathfrak{S})$.

If, following \S\ 22, we carry over what we have just found for “modular systems” to “forms,” we see that in the case before us every basic form is absolutely equivalent to a linear one with just $n$ coefficients. This gives us a new element in developing the theory of the integral algebraic forms that arise from the absolute domain of rationality $\mathfrak{R}=1$. To explain this more fully, let me give a brief outline of the theory here. This may also show that the more general results hold in every respect when applied to this special case.

The absolute domain of rationality of the rational numbers gives rise to the whole realm of integral algebraic forms whose coefficients are arbitrary algebraic integers. All polynomials in forms of this realm, in particular all algebraic integers, themselves belong to it, so that every integral rational operation keeps us within this realm. It is to this whole realm of forms itself, and not to the individual genus domains and species domains of integral algebraic forms that it embraces, that the concepts of conjugacy, norm\footnote{Only the concept of the “partial norm” belongs to the individual genus.}, containment and absolute equivalence of forms belong. The concepts of relative equivalence and of the fundamental form, on the other hand, belong to the individual species domains, and it is the genus domain that governs the concept of the irreducibility of a form.

An integral rational form is primitive if its coefficients have no divisor common to them all. An integral algebraic form is primitive if its norm is primitive. In the realm of forms we are considering here, all primitive forms are \emph{properly} primitive. The totality of primitive forms, which we also called unit forms above, includes the algebraic units. A form $F$ is contained in another form $F_0$ if we can express each coefficient of $F_0$ as a linear homogeneous function of the coefficients of $F$ in such a way that the coefficients of this function are algebraic integers
\Folio{102}%
(cf.\ \S\ 22, I and \S\ 21, II). We may add here a second definition of what it means for $F$ to be contained in $F_0$, precisely equivalent to the first and taken almost word for word from \S\ 22, $\mathrm{IX}'$. A form $F$ is contained in $F_0$ if there exists a primitive form (unit form) $E$ for which the product $E\mathbin{.}F_0$ is divisible by $F$ in the ordinary sense of the word. Two forms are absolutely equivalent if each contains the other. Thus either system of coefficients of equivalent forms can be expressed in terms of the other by homogeneous linear expressions with integral algebraic coefficients, and the quotient of two equivalent forms equals the quotient of two primitive forms. It follows at once from the first of the two conditions of equivalence that forms with the same coefficients, which thus differ only in their indeterminates, are absolutely equivalent. Every primitive form (unit form) is equivalent to one and hence a “unit” in the sense of absolute equivalence. In the same sense, then, we shall call a form $F$ contained in $F_0$ a divisor of $F_0$, and a linear homogeneous function of two or more forms $u'F'+u''F''+\cdots$ with indeterminate coefficients $u',u'',\ldots$ the greatest common divisor of $F',F'',\ldots$.

Once we fix a genus domain $(\mathfrak{G})$, every integral algebraic form is equivalent by \S\ 22, XIII to a fixed product of irreducible forms (prime forms). Once we fix a \emph{species domain} $(\mathfrak{S})$ of order $n$, every integral algebraic form is absolutely equivalent to a linear basic form of that same domain, in particular to one that is a linear function of just $n$ indeterminates $u',u'',\ldots\,u^{(n)}$ whose numerical coefficients are algebraic integers belonging to the species domain $(\mathfrak{S})$. For the rest of this section we shall use the term “basic form” \emph{only} in this narrower sense. The primitive linear basic forms are those whose coefficients form a fundamental system of the species domain $(\mathfrak{S})$, and one of just $n$ elements at that. If a linear basic form $F$ is contained in any form $F_0$, we can, by \S\ 22, IX, transform it into $F_0$ by substituting for the indeterminates of $F$ \emph{integer forms} in the indeterminates of $F_0$, that is, forms whose coefficients are ordinary integers. If $F_0$ is itself a linear basic form, the forms we substitute are linear too, and we can thus transform one form into the other in the ordinary sense of the word, that is, we can pass from the form $F$ to $F_0$ by a linear
\Folio{103}%
substitution with integer coefficients. Hence a necessary and sufficient condition for the absolute equivalence of linear basic forms is that one can be transformed into the other by a substitution with integer coefficients and determinant one. Comparing this with the condition of equivalence given above, which rests on composition, we conclude that the existence of a transformation of
\[
\sum_h u^{(h)}x^{(h)}\quad\text{into}\quad\sum_k v^{(k)}y^{(k)}\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
by a substitution
\[
u^{(h)}=\sum_k c_{hk}v^{(k)}\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
or
\[
y^{(k)}=\sum_h c_{hk}x^{(h)}\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
with integer coefficients $c$ whose determinant is one implies at the same time the existence of two primitive forms $E,E'$ in the indeterminates $u,v$ for which the equation
\[
(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})\mathbin{.}E=(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})\mathbin{.}E'
\]
holds. By \S\ 15 such an equation establishes the equivalence of the two divisors formed from the linear forms
\[
\mathrm{mod}[u'x'+u''x''+\cdots+u^{(n)}x^{(n)}]\sim\mathrm{mod}[v'y'+v''y''+\cdots+v^{(n)}y^{(n)}],
\]
and the argument given there supplies the means of finding suitable primitive forms $E$ and $E'$. For the product
\[
(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})\mathbin{.}\mathrm{Fm}(v'y'+v''y''+\cdots v^{(n)}y^{(n)})
\]
must be divisible by $v'y'+v''y''+\cdots+v^{(n)}y^{(n)}$ and the quotient must then be primitive, as must the form denoted by $\mathrm{Fm}$. Thus, to take a simple example from the species of integral algebraic forms denoted by $\sqrt{-31}$, the three forms
\[
\begin{gathered}5u+(2+\sqrt{-31})u',\qquad (1+3\sqrt{-31})v+(1-2\sqrt{-31})v',\\
5w+(1-2\sqrt{-31})w'\end{gathered}
\]
are absolutely equivalent to one another. Only the first two are basic forms of the species. The third belongs to a species contained in it. Hence, too, the substitutions that transform the first two into each other and into the third have ordinary integers for coefficients, but those that transform the third into either of the first two have algebraic integers of the species for coefficients. In fact,
\[
\begin{gathered} \begin{aligned}u&=-v+v'\\
u'&=3v-2v'\end{aligned},\quad \begin{aligned}v&=2u+u'\\
v'&=3u+u'\end{aligned};\\
\begin{aligned}u&=w+w'\\
u'&=-2w'\end{aligned},\quad \begin{aligned}w&=u+2(6+\sqrt{-31})u'\\
w'&=(4-\sqrt{-31})u'\end{aligned} \end{gathered}
\]
\Folio{104}%
are the substitutions in question, and the equation
\[
\begin{multlined}\dfrac{5u+(2+\sqrt{-31})u'}{5v+(1-2\sqrt{-31})v'}\\
{}=\dfrac{5uv+(2+\sqrt{-31})u'v+(1+2\sqrt{-31})uv'-(12-\sqrt{-31})u'v'}{5v^2+2vv'+25v^{\prime 2}}\end{multlined}
\]
exhibits the quotient of the first and third forms as the quotient of two primitive forms.

The integral algebraic \emph{numbers} of the species $\mathfrak{S}$ and all forms absolutely equivalent to them make up its principal class. Two forms of the species $\mathfrak{S}$ are relatively equivalent to one another if, on multiplication by forms of the principal class, they become absolutely equivalent to one another, that is, if in the sense of absolute equivalence they differ only by algebraic numbers as factors. Thus in the sense of relative equivalence the forms of the principal class behave like units (cf.\ \S\ 23, $\mathrm{I}'$). The forms relatively equivalent to one another make up, in each case, a class of forms of the species $\mathfrak{S}$. By the second definition, given in \S\ 23, II, two forms are relatively equivalent if the \emph{ratios} of the coefficients of either can be transformed into those of the coefficients of the other by a linear substitution whose numerical coefficients are algebraic integers of the species domain $(\mathfrak{S})$. Applying this definition of equivalence to linear basic forms with $n$ coefficients, we find that a necessary and sufficient condition for
\[
u'x'+u''x''+\cdots+u^{(n)}x^{(n)}\quad\text{rel. equiv.}\quad v'y'+v''y''+\cdots+v^{(n)}y^{(n)}
\]
is the existence of a substitution
\[
x':x'':\ldots:x^{(n)}=\textstyle\sum\limits_k c_{1k}y^{(k)}:\textstyle\sum\limits_k c_{2k}y^{(k)}:\ldots:\textstyle\sum\limits_k c_{nk}y^{(k)}\qquad {\scriptstyle(k=1,2,\ldots\,n)},
\]
in which the $n^2$ coefficients $c$ are integers with determinant one. This condition of equivalence deserves special emphasis, since we can base on it an entirely new way of conceiving and treating the algebraic integers of a given species domain $(\mathfrak{S})$. The whole theory then takes the form of a theory of the \emph{proportions} of $n$ numbers of the specified species, which we must conceive of as grouped in systems. In a forthcoming paper, in which I shall develop the \emph{more special} theory of algebraic integers, I intend to go into this theory of proportions in more detail as well. Here I shall add only that it was my investigations into the singular moduli of elliptic functions that first drew my attention to the point of view I have just indicated. For there
\Folio{105}%
the algebraic numbers $x$ defined by equations $ax^2+bx+c=0$, which are (in general) fractional, hence the ratios of two algebraic \emph{integers} of a particular species, forced themselves upon me as a subject for arithmetical treatment, and in just such a way that the criterion for equivalence of two algebraic numbers $x$ and $x_0$ defined by the equations $ax^2+bx+c=0$, $a_0x_0^2+b_0x_0+c_0=0$ agrees with that for the quadratic forms $(a,b,c)$, $(a_0,b_0,c_0)$.

By the \emph{third} definition given in \S\ 23, III, two linear basic forms (of $n$ terms) are relatively equivalent if, after multiplication by algebraic integers of the species $\mathfrak{S}$, each can be transformed into the other by linear substitutions whose coefficients are ordinary integers. This definition applies directly to the decomposable homogeneous forms of the $n$\textsuperscript{th} degree that arise from the linear basic forms. For let
\[
u'x'+u''x''+\cdots+u^{(n)}x^{(n)},\qquad v'y'+v''y''+\cdots+v^{(n)}y^{(n)}
\]
be relatively equivalent linear basic forms of the species $\mathfrak{S}$. Let $x^0,y^0$ also be algebraic integers of the species $\mathfrak{S}$, and suppose that
\[
y^0(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})
\]
passes into
\[
x^0(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})
\]
by a substitution
\[
u^{(h)}=c_{h1}v'+c_{h2}v''+\cdots+c_{hn}v^{(n)}\qquad {\scriptstyle(h=1,2,\ldots\,n)}
\]
whose $n^2$ coefficients $c_{hi}$ are ordinary integers with determinant \emph{one}, so that the equation
\[
(A)\qquad y^0\mathbin{.}\sum_h u^{(h)}x^{(h)}=x^0\mathbin{.}\sum_k v^{(k)}y^{(k)}\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
holds whenever the transformation condition
\[
(B)\qquad u^{(h)}=\sum_k c_{hk}v^{(k)},\quad |c_{hk}|=1\qquad {\scriptstyle(h,k=1,2,\ldots\,n)}
\]
is satisfied. If we now take the norm of both sides of $(A)$ and write, for short,
\[
\mathrm{Nm}\,x^0=X,\quad\mathrm{Nm}\,y^0=Y,
\]
and further, in the notation of \S\ 14,
\[
\begin{aligned}\mathrm{Nm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})&=P\mathbin{.}\mathrm{Fm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)}),\\
\mathrm{Nm}(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})&=Q\mathbin{.}\mathrm{Fm}(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})\end{aligned}
\]
\Folio{106}%
we get the equation
\[
P\mathbin{.}Y\mathbin{.}\mathrm{Fm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})=Q\mathbin{.}X\mathbin{.}\mathrm{Fm}(v'y'+v''y''+\cdots+v^{(n)}y^{(n)}),
\]
and hence, since both forms denoted by $\mathrm{Fm}$ are primitive, the equality
\[
\mathrm{Fm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})=\mathrm{Fm}(v'y'+v''y''+\cdots+v^{(n)}y^{(n)})
\]
must hold, that is, one of these forms must pass into the other under the substitution $(B)$. The primitive forms
\[
\mathrm{Fm}(u'x'+u''x''+\cdots+u^{(n)}x^{(n)})
\]
are nothing other than the “\emph{general homogeneous integral forms with integer coefficients that split into linear factors and have as many indeterminates as their dimension}.” These are the forms that have chiefly been considered up to now in generalizing binary quadratic forms. Yet since their theory follows directly from that of the linear basic forms, it proves to be merely a certain \emph{part} of the general theory of “\emph{integral algebraic forms}.” But besides having the advantage of greater generality, this theory accords just as well with the ideas that guided \emph{Gauss} in introducing indeterminates into arithmetic as with those that guided \emph{Kummer} in creating the ideal numbers. And by developing the use of indeterminate quantities in general still further on the one hand, and on the other converting ideal divisors into actual algebraic expressions in indeterminate quantities, it mediates between the two “opposed” views, that of the theory of decomposable forms and that of the theory of complex numbers. All the results that follow from the theory of composition can be developed for integral algebraic forms just as clearly and comprehensively as for \emph{Kummer}'s ideal numbers, and, taking up Mr.\ \emph{Schering}'s memoir on the fundamental classes\footnote{“Die Fundamentalclassen der zusammensetzbaren arithmetischen Formen” by \emph{Ernst Schering} (Abhandlungen d.\ Königl.\ Gesellsch.\ d.\ Wissensch.\ zu Göttingen, vol.~XIV, 1869).}, I have already shown this in a paper\footnote{Monatsbericht der Berliner Akad.\ d.\ Wissensch.\ Dec.~1, 1870.} in which --- to put it in the terminology introduced here --- I set out certain relations between the number of classes of integral algebraic forms of a genus and the corresponding number for forms of “contained” genera. From the same principles we can derive the ratio of the numbers of classes for the different species of a genus, a question of a more elementary order.
\Folio{107}%
It follows so simply because for any other species $\overline{\mathfrak{S}}$ the classes added to the fundamental classes of the principal species $\mathfrak{S}$ contain only forms that are products of primitive forms and of such algebraic integers of the principal species $\mathfrak{S}$ as can be expressed in the species $\overline{\mathfrak{S}}$ only as fractional numbers.

In \emph{Kummer}'s first paper the difference in density from one class of decomposable forms to another is rightly singled out as an essential defect of the theory of decomposable forms in comparison with that of complex numbers. This defect arises because in decomposable forms multiplication merges the linear factors, which must be treated separately as “integral algebraic forms.” Thus integral algebraic forms share with \emph{Kummer}'s ideal numbers the further advantage of having the same density in every class. For decomposable forms fail to meet this prerequisite for a sound concept of the number of classes when the conjugate linear factors do not all belong to different genera and when the usual definition of equivalence (based on linear transformation with determinant one for the substitution) is left unmodified. \emph{Gauss} introduced just such a modification for quadratic forms by restricting “\emph{proper} equivalence” to substitutions with positive determinants. Admittedly this restriction will not do for forms containing more than two indeterminates, but we can then impose other suitable restrictions, and the guiding principle for the definition of equivalence we are to introduce is

\begin{quote}
that under it the classes should all be equally dense and their number as small as possible.
\end{quote}

Finally, integral algebraic forms have this advantage over decomposable forms, that we can perform all rational operations on them --- whereas with decomposable forms we are confined to the multiplication involved in composition. Thus, just like ordinary integers or polynomials in variables, they can be added to one another, multiplied together and even divided by one another, and if we then replace the results of the calculation, that is, the forms that come out of it, by the linear basic forms absolutely equivalent to them, equivalence takes the place of equality.

\Unit{de25}
\Folio{108}%

\begin{center}
{\large\bfseries \S~25.}\par
{\bfseries The fundamental equations; the discriminant forms and their divisors of the various levels.}
\end{center}

Let $x',\,x'',\,\ldots\,x^{(n+m)}$, as in \S~8, denote the elements of a fundamental system of the species $\mathfrak{S}$, and distinguish the $n$ conjugates of each element by subscripts. The $n(n+m)$ integral algebraic quantities
\[
x_i^{(k)}\qquad (i=1,2,\ldots\,n;\ k=1,2,\ldots\,n+m)
\]
then form a system from which we get the fundamental system of discriminants by forming the various determinants of order $n$ of the system $x_i^{(k)}$ and squaring each of them. Now in the passage just cited we have already formed a “form” that stands for this system of discriminants, by introducing a system of $m(m+n)$ “indeterminates”
\[
x_h^{(k)}\qquad (h=n+1,n+2,\ldots\,n+m;\ k=1,2,\ldots\,n+m)
\]
and then taking the square of the determinant
\[
\lvert x_{k'}^{(k)}\rvert^2\qquad (k,k'=1,2,\ldots\,n+m)
\]
By the definition in \S~15, I, this is an integral (rational) form of the natural domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ in the $m(m+n)$ indeterminates $x_{n+1}^{(k)},\,x_{n+2}^{(k)},\,\ldots\,x_{n+m}^{(k)}$, and we can replace it by any form absolutely equivalent to it, even a linear one, for instance. We shall now call such a form the “\emph{discriminant form} of the species $\mathfrak{S}$ or of the species domain $(\mathfrak{S})$,” for, as the discussion in \S~8 in conjunction with the developments in \S~22 shows, it represents the whole collection of discriminants of the species domain. More precisely,

\begin{quote}
I.\quad The discriminant form is the greatest common divisor of all the discriminants of any $n$ integral algebraic \emph{forms} of the species domain and as such is a complete invariant of it.
\end{quote}

If a species domain $(\mathfrak{S})$ has a fundamental system of only $n$ elements, the discriminant form belongs to the principal class, and its place is then taken by the integral rational form of $\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots$ that we called “the discriminant of the species” in \S~8.

By the definition given at the beginning of the preceding section, the expression
\[
u'x'+u''x''+\cdots+u^{(n+m)}x^{(n+m)}
\]
\Folio{109}%
represents a “linear, properly primitive fundamental form” in the indeterminates $u$, and we shall denote it simply by $\mathfrak{S}$, since it represents the species $\mathfrak{S}$ when we replace the indeterminates $u$ by integral quantities of the natural domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$. If we denote the product
\[
\prod_i(x-u'x_i'-u''x_i''-\cdots-u^{(n+m)}x_i^{(n+m)})\qquad(i=1,2,\ldots\,n)
\]
by $\mathfrak{F}(x)$ and the product
\[
\prod_h(x-u'x_h'-u''x_h''-\cdots-u^{(n+m)}x_h^{(n+m)})\qquad(h=n+1,n+2,\ldots\,n+m),
\]
in which the quantities $x_h$ stand, as above, for $m(m+n)$ indeterminates, by $F(x)$, then the properly primitive fundamental form denoted by $\mathfrak{S}$ satisfies the equation
\[
\mathfrak{F}(\mathfrak{S})=0,
\]
which we shall therefore call the “\emph{fundamental equation} of the species domain $(\mathfrak{S})$.”

In light of the later developments we can give the determinant theorem of \S~8 a simpler form. As stated there, the theorem was that the $n(n-1)$\textsuperscript{th} power of the determinant of $n$ linear expressions
\[
\sum_k a_{ik}u_k\qquad (i,k=1,2,\ldots\,n)
\]
is a linear homogeneous function of the coefficients $\Phi$ that occur in the expansion of the product
\[
\prod_{h,i}\left(\sum_k a_{hk}u_k-\sum_k a_{ik}u_k\right)\qquad(h,i,k=1,2,\ldots\,n;\ h\gtrless i)
\]
Since it follows that $\lvert a_{ik}\rvert^{n(n-1)}$ is congruent to zero for the “modular system” $\Phi$ and hence is divisible by every \emph{form} whose coefficients are the elements of this modular system, we have
\[
\lvert a_{ik}\rvert^{n(n-1)}\quad\text{\emph{divisible by}}\quad\prod_{h,i}\left(\sum_k a_{hk}u_k-\sum_k a_{ik}u_k\right)\qquad(h,i,k=1,2,\ldots\,n),
\]
in the sense of absolute equivalence.

The discriminant of the equation $\mathfrak{F}(x)=0$ divides the discriminant of the equation $\mathfrak{F}(x).F(x)=0$, and this in turn, by the determinant theorem as we have stated it here, divides
\[
\lvert x_{k'}^k\rvert^{n(n-1)}\qquad(k,k'=1,2,\ldots\,n).
\]
With the aid of Theorem I above we thus have the theorem

\begin{quote}
II.\quad For every species domain the discriminant of the fundamental equation divides the $\tfrac12 n(n-1)$\textsuperscript{th} power of the discriminant form, and so, besides the discriminant form itself, contains only divisors of that form.
\end{quote}

\Folio{110}%
When we express the individual elements $x',\,x'',\,x''',\,\ldots$ of the fundamental system as polynomials of degree $(n-1)$ in $\mathfrak{S}$, the coefficients appear as fractions, namely as integral rational forms of the domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ divided by the discriminant of the fundamental equation. In lowest terms, then, these fractions have only denominators that divide the discriminant of the fundamental equation. Imagine all these denominators, which are polynomials in the variables $\mathfrak{R}$ and the indeterminates $u$ with integer coefficients, resolved into their irreducible factors as in \S~4, and the factors sorted into two groups, one comprising the (properly or improperly) primitive \emph{forms} (in the indeterminates $u$), the other the rational \emph{quantities} of the domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$. Then, after division by the discriminant form, the discriminant of the fundamental equation can still contain divisors of that form only if factors of the second group \emph{do} occur. If none occur, the discriminant of the fundamental equation is therefore equivalent to the discriminant form, at least in the earlier, wider sense that the two differ only by factors that are (properly or improperly) primitive forms. But one easily finds examples of species domains for which no such equivalence holds, so that certain irreducible divisors of the discriminant form, and indeed divisors of the first level, occur more often in the discriminant of the fundamental equation than in the discriminant form itself. It is otherwise with the principal species, to which we shall now confine ourselves.

Let $x',\,x'',\,\ldots\,x^{(n+m)}$ be the elements of the fundamental system of the principal species $\mathfrak{S}$ or of the genus $\mathfrak{G}$. Since the linear properly primitive fundamental form
\[
u'x'+u''x''+\cdots+u^{(n+m)}x^{(n+m)},
\]
represents all the integral algebraic quantities of the genus, we shall denote it by $\mathfrak{G}$. If now for a variable $\mathfrak{R}$ we put
\[
\mathfrak{F}(\mathfrak{R})=\prod_i(\mathfrak{R}-u'x_i'-u''x_i''-\cdots-u^{(n+m)}x_i^{(n+m)})\qquad(i=1,2,\ldots\,n)
\]
and denote the discriminant of the equation $\mathfrak{F}(\mathfrak{R})=0$ by $\mathfrak{D}$ and the square of the determinant
\[
\lvert x_{k'}^k\rvert^2\qquad(k,k'=1,2,\ldots\,n)
\]
by $D$, we shall call
\Folio{111}%
\begin{quote}
$\mathfrak{F}(\mathfrak{R})=0$ the “fundamental equation \emph{of the genus},”\\
$\mathfrak{D}$ the “discriminant of the fundamental equation \emph{of the genus}” and\\
$D$ the “discriminant form \emph{of the genus}.”
\end{quote}
By Theorem I above, $D$ is then the greatest common divisor of all the discriminants of the genus and so also a divisor of $\mathfrak{D}$, and by Theorem II, $\mathfrak{D}$ in turn divides $D^{\frac12 n(n-1)}$. Now let $\mathfrak{H}$ denote an integral algebraic form derived from the form $\mathfrak{G}$ by replacing the indeterminates $u',\,u'',\,\ldots$ by $v',\,v'',\,\ldots$, and further distinguish the conjugates of $\mathfrak{G}$ and $\mathfrak{H}$ by subscripts corresponding to the conjugate values of the elements $x$. Then
\[
\mathfrak{H}_i-\mathfrak{H}_k=\sum_h v^{(h)}(x_i^{(h)}-x_k^{(h)})\qquad(h=1,2,\ldots\,n+m).
\]
By \S~17, II, this expression represents an integral algebraic form divisible by the algebraic divisor
\[
\operatorname{mod}\Bigl[\sum_h u^{(h)}(x_i^{(h)}-x_k^{(h)})\Bigr]\quad\text{or}\quad\operatorname{mod}[\mathfrak{G}_i-\mathfrak{G}_k]\qquad(h=1,2,\ldots\,n+m)
\]
and hence, in the notation introduced in \S~14,
\[
\frac{\mathfrak{H}_i-\mathfrak{H}_k}{\mathfrak{G}_i-\mathfrak{G}_k}\operatorname{Fm}(\mathfrak{G}_i-\mathfrak{G}_k)
\]
is an integral algebraic form. Accordingly,
\[
\operatorname{Fm}(\mathfrak{G}_i-\mathfrak{G}_k)\cdot\sum_k\frac{\mathfrak{H}_i-\mathfrak{H}_k}{\mathfrak{G}_i-\mathfrak{G}_k}\qquad(k=1,2,\ldots\,i-1,i+1,\ldots\,n)
\]
is also an integral algebraic form, and one of the genus $\mathfrak{G}_i$. If we think of $\mathfrak{H}$ as a polynomial of degree $(n-1)$ in $\mathfrak{G}$, the coefficients appear, as we have already mentioned, as fractions whose denominators have irreducible factors that we separated above into two groups. We can now clear the factors of the first group that occur in the denominators, since they are primitive forms, by multiplying $\mathfrak{H}$ by the primitive form required for the purpose. Once this is done, let us drop all the terms of the form in which the coefficients of the powers of $\mathfrak{G}$ are \emph{integral}. If $\mathfrak{G}^m$ is now the highest power of $\mathfrak{G}$ that occurs in the resulting form, which we may denote by $\mathfrak{H}^0$, then the coefficient of $\mathfrak{G}^m$ is a fraction whose denominator $N$ is a quantity of the domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, since it contains only factors of the second group. Yet this same coefficient,
\Folio{112}%
multiplied by $(n-m)$, gives the coefficient of $\mathfrak{G}^{m-1}$, that is, of the highest power of $\mathfrak{G}$, in the form
\[
\operatorname{Fm}(\mathfrak{G}_i-\mathfrak{G}_k)\cdot\sum_k\frac{\mathfrak{H}_i^0-\mathfrak{H}_k^0}{\mathfrak{G}_i-\mathfrak{G}_k}\qquad(k=1,2,\ldots\,i-1,i+1,\ldots\,n),
\]
and so, unless the denominator $N$ is a number that divides $(n-m)$, we can use this form to construct another in the way indicated, of degree only $(m-2)$ in $\mathfrak{G}$. But such forms cannot exist for arbitrarily small degrees $m$, in particular for $m=0$, and it follows that when we express the elements denoted by $x',\,x'',\,\ldots$ of the form $\mathfrak{H}$ as polynomials in $\mathfrak{G}$, the only denominators that can occur in the coefficients are properly primitive forms and those factors of the discriminant form that are either improperly primitive forms in the indeterminates $u$ or integers in the sequence $2,\,3,\,\ldots\,n-2$. We can restrict this sequence of numbers still further, but instead of going into this in detail I shall add the more important observation that the sequence, and hence the second alternative altogether, drops out if the genus $\mathfrak{G}$ has no conjugates, that is, if it is a \emph{Galois} genus. For in this case we can use the form
\[
\frac{\mathfrak{H}_i^0-\mathfrak{H}_k^0}{\mathfrak{G}_i-\mathfrak{G}_k}\operatorname{Fm}(\mathfrak{G}_i-\mathfrak{G}_k)
\]
itself for the reduction, in place of the sum formed from it above, since it too then belongs to the genus $\mathfrak{G}$, and if we denote this form derived from $\mathfrak{H}^0$ by $\mathfrak{H}'$, then form $\mathfrak{H}''$ from $\mathfrak{H}'$ in the same way, and so on, $\mathfrak{H}^{(m)}$ reduces simply to the coefficient of $\mathfrak{G}^m$ in $\mathfrak{H}^0$. It follows that this coefficient must be an integral rational quantity of the domain, so a denominator $N$ of the second group cannot occur at all. In substance the preceding argument agrees with the one I gave in \S~5 of my paper “über die Discriminante algebraischer Functionen einer Variabeln\footnote{Journal für Mathematik, vol.~91, p.~301 ff.}”, but the developments in the present work have made it possible to simplify the presentation and lay bare the heart of the matter. The argument shows

\Folio{113}%
\begin{quote}
III.\quad that for any genus $\mathfrak{G}$ the discriminant $\mathfrak{D}$ of the fundamental equation either agrees with the discriminant form $D$ of the genus in the sense of complete absolute equivalence (\S~22, $\mathrm{X}^0$) or at any rate, in the same sense of equivalence, can contain, besides $D$ itself, only such divisors of $D$ as are forms of a level higher than the first or --- if the genus $\mathfrak{G}$ has conjugates --- numbers in the sequence $2,\,3,\,\ldots\,n-2$.
\end{quote}

I have not yet been able to determine whether such superfluous numerical divisors actually occur in the discriminant of the fundamental equation. I have tried in vain to find an example,\Slp{k113a} but I have been no more able to prove the contrary. So the restriction may be unnecessary. In substance the further result we can draw from (III) above,

\begin{quote}
IV.\quad that the whole arithmetical theory of algebraic quantities can be reduced to a theory of polynomials in variables and indeterminates with integer coefficients,
\end{quote}

holds. For the divisors of the first level, the only ones considered earlier, it can even be freed of every restriction, and since we shall apply the result to these divisors and use them to explain it more fully, let me put it more specifically as follows.

\begin{quote}
$\mathrm{IV}^0$.\quad The arithmetical theory of the algebraic quantities of a genus domain denoted by $(\mathfrak{G},\allowbreak{}\mathfrak{R}',\allowbreak{}\mathfrak{R}'',\allowbreak{}\ldots\,\allowbreak{}\mathfrak{R}^{(\mathfrak{n}-1)})$ is to be replaced by the theory of the integral rational “\emph{forms}” of a natural domain of rationality in $\mathfrak{n}$ variables $(\mathfrak{R}^{0},\mathfrak{R}',\ldots\,\mathfrak{R}^{(\mathfrak{n}-1)})$, in such a way that the integral \emph{algebraic} forms of level $\mathfrak{m}$ belonging to that genus domain give way to the integral \emph{rational} forms of this natural domain of rationality whose level is $\mathfrak{m}+1$.
\end{quote}

Where the second alternative above occurs, the only forms that would require special treatment (for instance, passing to a higher genus) are those of a level higher than the first that are factors of the discriminant form of $\mathfrak{G}$. For forms of the first level, however, I shall give here a full account of that reduction from the algebraic to the rational, so important in principle.

As above, let $\mathfrak{F}(\mathfrak{R})=0$ denote the fundamental equation of the genus denoted by $\mathfrak{G}$, so that $\mathfrak{F}(\mathfrak{G})=0$. Further, let $P$ be an irreducible 
\Folio{114}%
polynomial in the variables $\mathfrak{R}',\,\mathfrak{R}'',\,\mathfrak{R}''',\,\ldots$, hence a quantity of the domain of rationality $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, and finally let $F(\mathfrak{R})$ denote any polynomial in $\mathfrak{R}$ whose coefficients are quantities of the same domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, that is, a polynomial in $\mathfrak{R},\,\mathfrak{R}',\,\mathfrak{R}'',\,\mathfrak{R}''',\,\ldots$ with integer coefficients. Then we can express the necessary and sufficient condition for
\[
\operatorname{Nm}F(\mathfrak{G})\equiv0\quad(\mathrm{mod.}\,P)
\]
by saying that the two forms
\[
P+\mathfrak{v}\mathfrak{F}(\mathfrak{R}),\quad P+vF(\mathfrak{R})
\]
have a common divisor of the second level. For if they do not, the resultant of eliminating $\mathfrak{R}$ from $\mathfrak{F}(\mathfrak{R})$ and $F(\mathfrak{R})$ cannot be divisible by $P$, and since we can write it in the form
\[
\Phi(\mathfrak{R})F(\mathfrak{R})+\Psi(\mathfrak{R})\mathfrak{F}(\mathfrak{R})
\]
it is also equal to $\Phi(\mathfrak{G})F(\mathfrak{G})$. The norm of this product, $\operatorname{Nm}\Phi(\mathfrak{G})\cdot\operatorname{Nm}F(\mathfrak{G})$, is therefore the $n$\textsuperscript{th} power of the resultant, and consequently $\operatorname{Nm}F(\mathfrak{G})$ is not divisible by $P$. But if, on the other hand, the two forms have a common divisor of the second level, at least one of the irreducible factors of $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ must be contained in $P+vF(\mathfrak{R})$. The first of the two forms is a form of the second level, and its irreducible factors, as we shall show below (p.~117), are all distinct. If we disregard forms of level higher than the second, that is, take them to be equivalent to one, just as we did with forms of the second level in treating algebraic divisors in \S\S~14 ff., we can express the factorization by the following equivalence:
\[
P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})\sim(P+\mathfrak{v}_1\mathfrak{F}_1(\mathfrak{R}))(P+\mathfrak{v}_2\mathfrak{F}_2(\mathfrak{R}))\ldots,\tag{A}
\]
and it follows that the norm of $\mathfrak{F}(\mathfrak{R})$ taken over all the roots of the equation $\mathfrak{F}_1(\mathfrak{R})=0$ is divisible by $P$. This norm agrees in absolute value with $\operatorname{Nm}\mathfrak{F}_1(\mathfrak{G})$, so that we have the congruence
\[
\operatorname{Nm}(P+\mathfrak{v}_1\mathfrak{F}_1(\mathfrak{G}))\equiv0\quad(\mathrm{mod.}\,P)\tag{B}
\]
Thus the assumption that the form $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ is contained in $P+vF(\mathfrak{R})$ does indeed imply the congruence
\[
\operatorname{Nm}(P+vF(\mathfrak{G}))\equiv0\quad(\mathrm{mod.}\,P)
\]
\Folio{115}%
and so, finally, also the congruence
\[
\operatorname{Nm}F(\mathfrak{G})\equiv0\quad(\mathrm{mod.}\,P)
\]
--- We can derive the above factorization of the form $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ into irreducible forms of the second level from the factorization of the congruence $\mathfrak{F}(\mathfrak{R})\equiv0\ (\mathrm{mod.}\,P)$ into its factors irreducible $(\mathrm{mod.}\,P)$. For if we express such a factorization by the congruence
\[
\mathfrak{F}(\mathfrak{R})\equiv f_1(\mathfrak{R})^{n_1}f_2(\mathfrak{R})^{n_2}\ldots\quad(\mathrm{mod.}\,P)\tag{C}
\]
where the functions $f_1(\mathfrak{R}),\,f_2(\mathfrak{R}),\,\ldots$ are understood to be irreducible in the sense of congruence modulo $P$, this congruence amounts simply to the equation
\[
\mathfrak{F}(\mathfrak{R})=f_1(\mathfrak{R})^{n_1}f_2(\mathfrak{R})^{n_2}\ldots+P\cdot\overline{\mathfrak{F}}(\mathfrak{R}).\tag{C\textsuperscript{0}}
\]
Since $\mathfrak{F}(\mathfrak{R})$ is irreducible, the greatest common divisor of $\overline{\mathfrak{F}}(\mathfrak{R})$ and $f_1(\mathfrak{R})^{n_1}$, in the sense of congruence modulo $P$, can only be a power of $f_1(\mathfrak{R})$ whose exponent is less than $n_1$, and factoring $\overline{\mathfrak{F}}(\mathfrak{R})$ therefore gives an equation
\[
\overline{\mathfrak{F}}(\mathfrak{R})=f_1(\mathfrak{R})^{m_1}f_2(\mathfrak{R})^{m_2}\ldots+P\cdot\overline{\overline{\mathfrak{F}}}(\mathfrak{R}),
\]
where $n_1>m_1,\,n_2>m_2,\,\ldots$. If we now factor $\overline{\overline{\mathfrak{F}}}(\mathfrak{R})$ in turn and continue in the same way, we finally arrive at an equation in which the function of $\mathfrak{R}$ multiplied by $P$ no longer contains any of the factors $f_1(\mathfrak{R}),\,f_2(\mathfrak{R}),\,\ldots$ in the sense of congruence modulo $P$. For one of these factors, say $f_1(\mathfrak{R})$, we therefore get an equation
\[
\begin{aligned}
\mathfrak{F}(\mathfrak{R})={}&f_1(\mathfrak{R})^{n_1}\varphi(\mathfrak{R})+P f_1(\mathfrak{R})^{m_1}\varphi_1(\mathfrak{R})\\
&+P^2 f_1(\mathfrak{R})^{l_1}\varphi_2(\mathfrak{R})+\cdots+P^r\varphi_r(\mathfrak{R}),
\end{aligned}\tag{D}
\]
in which $\varphi_r(\mathfrak{R})$, taken modulo $P$, has no factor in common with $\mathfrak{F}(\mathfrak{R})$, so that $\operatorname{Nm}\varphi_r(\mathfrak{G})$ is not divisible by $P$, and in which, moreover, the conditions
\[
n_1\geqq r,\qquad m_1\geqq r-1,\qquad l_1\geqq r-2,\ldots
\]
hold. If now in equation $(D)$ we substitute for the variable $\mathfrak{R}$ the value $\mathfrak{G}$, we get an equation for the fraction
\[
\frac{P}{f_1(\mathfrak{G})}\operatorname{Nm}\varphi_r(\mathfrak{G}),
\]
that characterizes it as an \emph{integral} algebraic form, and since this fraction can also be written as one with denominator $P$,
\Folio{116}%
it follows that $P$ must be a divisor of the discriminant form, and indeed one belonging to the second group, since $P$ is an integral rational quantity of the domain. But by Theorem (III) above no such divisors exist except possibly --- if the genus $\mathfrak{G}$ has conjugates --- numbers in the sequence $2,\,3,\,\ldots\,n-2$. Further, if $P$ does not divide the discriminant form and hence does not divide the discriminant of the fundamental equation either, none of the exponents $n_1,\,n_2,\,\ldots$ in the congruence $(C)$ is greater than one. Thus it follows from the preceding argument that --- apart from the case where $P$ is both one of the numbers $2,\,3,\,\ldots\,n-2$ and a divisor of the discriminant form, and where the genus $\mathfrak{G}$ has conjugates as well --- it is always the case that
\begin{quote}
the function $\overline{\mathfrak{F}}(\mathfrak{R})$ defined by equation $(C^0)$ is relatively prime to the function $\mathfrak{F}(\mathfrak{R})$ in the sense of congruence modulo $P$, and hence $\operatorname{Nm}\overline{\mathfrak{F}}(\mathfrak{G})$ is not divisible by $P$.
\end{quote}

The result just derived establishes the complete regularity of the factorization of the congruence $\mathfrak{F}(\mathfrak{R})\equiv0\ (\mathrm{mod.}\,P)$ into its irreducible factors as expressed by the congruence $(C)$ or by the equation $(C^0)$. It gives us at once the decomposition of $P$ into the irreducible algebraic divisors of the genus $\mathfrak{G}$ to which we alluded at the beginning of \S~18 (p.~60), namely\Slp{k116a}
\[
P\sim\operatorname{mod}[P+\mathfrak{v}_1 f_1(\mathfrak{G})]^{n_1}\cdot\operatorname{mod}[P+\mathfrak{v}_2 f_2(\mathfrak{G})]^{n_2}\ldots,\tag{A\textsuperscript{0}}
\]
as well as the factorization of the form $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ of the second level into its irreducible factors:
\[
P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})\sim(P+\mathfrak{v}_1 f_1(\mathfrak{R})^{n_1})(P+\mathfrak{v}_2 f_2(\mathfrak{R})^{n_2})\ldots,\tag{\(A'\)}
\]
so that in the equivalence $(A)$ above we must put
\[
\mathfrak{F}_1(\mathfrak{R})=f_1(\mathfrak{R})^{n_1},\qquad\mathfrak{F}_2(\mathfrak{R})=f_2(\mathfrak{R})^{n_2},\ldots
\]
From this we can also derive, if $F(\mathfrak{R})$ denotes as above any polynomial in $\mathfrak{R},\,\mathfrak{R}',\,\mathfrak{R}'',\,\ldots$ with integer coefficients, the factorization of the forms
\[
F(\mathfrak{R})+\mathfrak{v}\mathfrak{F}(\mathfrak{R})\tag{E}
\]
(as in $(A)$, in the sense of equivalence). Among the irreducible forms of the second level that occur, when we fix $\mathfrak{F}(\mathfrak{R})$, as factors of the infinitely many forms $(E)$, those that constitute the principal class (in the sense of the relative equivalence determined by fixing $\mathfrak{F}(\mathfrak{R})$, in exact agreement with the definition in \S~23, I) are the ones that occur among
\Folio{117}%
the forms $(E)$ themselves and thus consist of two terms, one of which has $\mathfrak{F}(\mathfrak{R})$ itself as its coefficient. For the remaining irreducible factors of the forms $(E)$ are forms $P+\mathfrak{v}_k f_k(\mathfrak{R})^{n_k}$.

It is important to observe that the forms $P+\mathfrak{v}_k f_k(\mathfrak{R})^{n_k}$ of the second level are irreducible even when $n_k>1$. Thus, as we anticipated above (p.~114), the factorization $(A')$ of the forms $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ always gives distinct irreducible factors, but in the decomposition $(A^0)$ of $P$ into algebraic divisors, divisors occur more than once if and only if $P$ is an irreducible factor of the discriminant form. For if it is not, the numbers $n_1,\,n_2,\,\ldots$ are all equal to one, as we have already stressed above (p.~116). If, on the other hand, $P$ is a factor of the discriminant form, at least one of the numbers must be greater than one, since the function $\mathfrak{F}(\mathfrak{R})$ then has a divisor in common with its derivative with respect to $\mathfrak{R}$ in the sense of congruence modulo $P$. We can put the theorem just proved in these terms,
\begin{quote}
that of all the irreducible integral rational quantities of a domain $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$, those and only those that divide the discriminant form of the genus $\mathfrak{G}$ contain irreducible algebraic divisors of the genus more than once.\Slp{k117a}
\end{quote}
When the genus $\mathfrak{G}$ has conjugates, we can infer the theorem at once from its validity for a \emph{Galois} genus containing the genus $\mathfrak{G}$.

If we replace an arbitrary domain of rationality $[\mathfrak{R}',\mathfrak{R}'',\mathfrak{R}''',\ldots]$ by the absolute domain of ordinary integers, $P$ is a prime number and the quantity $\mathfrak{R}$ introduced above is the only variable. There are then no forms of level higher than the second, so the factorization $(A')$ of the form $P+\mathfrak{v}\mathfrak{F}(\mathfrak{R})$ of the second level into its irreducible factors holds in the sense of complete absolute equivalence (\S~22, $\mathrm{X}^0$). In substance this factorization agrees with that of the congruence $\mathfrak{F}(\mathfrak{R})\equiv0\ (\mathrm{mod.}\,P)$, and to use \emph{the latter} for the decomposition $(A^0)$ of a prime number $P$ into its algebraic prime divisors or (in \emph{Kummer}’s language) into its ideal prime factors is as simple as it is natural. As I have already mentioned in \S~19 (p.~69), when I first began to study the theory of algebraic numbers I tried to use the theory of higher congruences for this purpose, and if we leave the factors of the discriminant aside, we can indeed do so in the most elementary and straightforward
\Folio{118}%
way. For to carry over \emph{Kummer}’s definition of ideal numbers to functions with integer coefficients of a root of an equation $\varphi(x)=0$ with integer coefficients, all we have to do is to set up the linear congruence conditions on the coefficients of a polynomial $\psi(x)$ with integer coefficients under which the elimination resultant of $\varphi(x)$ and $\psi(x)$ is divisible by a prime number $p$. But clearly $\varphi(x)$ and $\psi(x)$, taken modulo $p$, must then have a common divisor, and so the congruence conditions amount simply to this, that $\psi(x)$ must have as a divisor, in the sense of a congruence modulo $p$, one of the factors of $\varphi(x)$ irreducible modulo $p$. This is little more than a different guise for the elementary results developed in \emph{Schönemann}’s paper\footnote{Journal f. Mathematik vol.~31, p.~269.} already cited in \S~21 (p.~80). But it is quite another matter when we take the prime factors of the discriminant into account as well. An attempt to include these too in a theory built on that restricted way of representing complex numbers (as polynomials in a single algebraic integer) is to be found in \emph{Zolotareff}’s paper published in the latest volume of \emph{Resal}’s journal. This attempt, however, has, I believe, failed. And after \emph{Dedekind}’s publications of 1871, cited by \emph{Zolotareff} at the beginning of his paper, in which the need to abandon that restricted basis for the theory of complex numbers was shown with such clarity and precision, an attempt to retain it all the same had to appear hopeless from the outset, as contrary to the very nature of the subject. That connection with the theory of higher congruences succeeds only for the \emph{fundamental equation}, whose formation rests on the one hand on the construction of the fundamental system and on the other on the association of “forms,” and for no particular equation of a genus of algebraic numbers. Since in the case of the absolute domain of rationality considered here the discriminant form is equivalent to an ordinary integer, we may take $D$ to mean this integer itself, and the quotient $\dfrac{\mathfrak{D}}{D}$ is then a primitive form in the indeterminates $u$, possibly multiplied, only if the genus $\mathfrak{G}$ has conjugates, by powers of those prime factors of $D$ that are less than $n-1$. If this is actually the case, the
\Folio{119}%
discriminant of every particular numerical equation of the genus $\mathfrak{G}$ naturally has the same superfluous factors. But even if it is not the case, and the quotient $\dfrac{\mathfrak{D}}{D}$ is therefore simply a primitive form without a numerical factor, this form can still have one and the same divisor for all integral values of the indeterminates $u$. This happens, for instance (cf. the end of \S~8, p.~25), when the primitive form can be written as a homogeneous polynomial in expressions $u^p-u$ alone and $p$ is prime. Such a case occurs in a genus of algebraic numbers given by Mr.~\emph{Dedekind} and defined by the cubic equation $\alpha^3-\alpha^2-2\alpha-8=0$\footnote{\emph{R. Dedekind}, “Ueber den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen.” Abhandlungen der Königl. Gesellschaft der Wissensch. zu Göttingen. Vol.~23, p.~30.}. Here, if $u$ denotes an indeterminate, $\alpha+\dfrac{4u}{\alpha}$ is a root of a fundamental equation, and its discriminant contains besides $D$ only the square of the primitive form $2u^3+u^2+u-2$, which, to be sure, is divisible by $2$ for every integer value of $u$. I myself, when I first took up this theory in 1858, found a similar example among the thirteenth roots of unity. These examples simply show that the association of forms is in the nature of the subject even in the more special theory of algebraic numbers as well as in the general theory of algebraic quantities. Yet I must not leave unmentioned here the remarkable fact that even in this more elementary question of representing complex numbers, just as in the higher question of representing their prime divisors, a second kind of association, that of algebraic numbers of higher order, leads to the same goal. Indeed, it is easy to see that we can always choose the indeterminates of that primitive form which represents a root of the fundamental equation as \emph{integral algebraic} numbers to suit the purpose in question, and if, for example, we put a cube root of unity for $u$ above, the absolute value of the primitive form becomes one.

\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
If there are variables $\mathfrak{R}$ at all in the domain of rationality, the discriminant form always contains forms of higher levels as repeated
\Folio{120}%
divisors. They constitute “the singularities” of the discriminant form, whose investigation is of the greatest interest but probably also presents great difficulties. It is all the more important to point out that a paper recently published by Mr.~\emph{Netto}\footnote{\emph{E. Netto}, “Zur Theorie der Discriminanten”. Journal f. Mathematik, vol.~90, p.~164.}, which like the present work treats algebraic problems in the spirit of arithmetic, already gives a series of results of this kind. To show what they mean for the general theory of algebraic quantities, I must return to the genera arising from a domain of rationality $(\mathfrak{f}_1,\mathfrak{f}_2,\ldots\,\mathfrak{f}_n)$, the subject of our discussion in \S~12. The integral algebraic quantities of these genera are polynomials in the variables $x_1,\,x_2,\,\ldots\,x_n$ and hence algebraic functions of the elementary symmetric functions, denoted by $\mathfrak{f}_1,\,\mathfrak{f}_2,\,\ldots\,\mathfrak{f}_n$, of the same $n$ variables $x$. In each of these genera there are fundamental systems with just as many elements as the order of the genus (cf. \S~12, p.~39), and we used $\varrho$ for this order above (\S~12, p.~35), as did Mr.~\emph{Netto} in the paper cited. Accordingly,\footnote{See the corollary to Theorem I above (p.~108).} a “discriminant of the genus” takes the place of the discriminant form, and it is a power of the discriminant of the equation
\[
x^n-\mathfrak{f}_1 x^{n-1}+\mathfrak{f}_2 x^{n-2}-\cdots\pm\mathfrak{f}_n=0,
\]
the exponent of which is determined in \emph{Netto}’s paper. The discriminant of each individual equation of the genus is divisible by this discriminant of the genus. Moreover, as Mr.~\emph{Netto} shows, each of the discriminants of the equations also contains as divisors (in the terminology adopted here) divisor systems or forms of higher level that are at the same time repeated divisors of the discriminant form itself. If, as seems likely to me, these results of \emph{Netto}’s can be used also for the fundamental equation introduced here, they would contribute to our knowledge of the primitive form $\dfrac{\mathfrak{D}}{D}$ (especially of its divisors of higher level) that is one of the main subjects of the preceding discussion (cf. Theorem III).

For a natural domain of rationality in $\mathfrak{n}-1$ variables $(\mathfrak{R}',\,\mathfrak{R}'',\,\ldots\,\mathfrak{R}^{(\mathfrak{n}-1)})$, a given genus of algebraic quantities
\Folio{121}%
represents an $(\mathfrak{n}-1)$-dimensional manifold in the sense that to every system of real values of the $\mathfrak{n}-1$ variables $\mathfrak{R}$ there corresponds a genus $\mathfrak{G}$ of values of algebraic quantities. The system of equations we get by setting the discriminant form $D$ equal to zero defines the “locus” of the points of the $(\mathfrak{n}-1)$-dimensional manifold $\mathfrak{R}$ at which all the elements of the fundamental system and hence \emph{all} the quantities of the genus coincide with conjugates, where, in fact, the very notion of genus ceases to apply. In general this locus is an $(\mathfrak{n}-2)$-dimensional manifold, but it may also include “isolated” manifolds of smaller extent, as I have already shown in the example of the genera defined by biquadratic equations\footnote{See my two communications published in the Monatsbericht der Berliner Akademie for Feb.~1878, which deal more generally with matters related to those discussed above.}. The manifolds of smaller extent are filled by those points $\mathfrak{R}$ at which more than two conjugate rows of elements of the fundamental system become identical, for example three rows or two pairs of rows, and all these special manifolds form the “singularities” of the entire $(\mathfrak{n}-2)$-dimensional manifold represented by $D=0$. The \emph{Sturm} sequences to be formed for any genus $\mathfrak{G}$ --- a more general case, then, than that of a single \emph{equation} --- serve only to subdivide the $(\mathfrak{n}-1)$-dimensional regions separated from one another by the $(\mathfrak{n}-2)$-dimensional manifold $D=0$, according to the number of real or complex rows of conjugate elements of the fundamental system. And since only those singularities separate these parts of the regions, a single consideration governs the formation of a \emph{Sturm} sequence of polynomials in the variables $\mathfrak{R}$, namely that, when set equal to zero, they should represent $(\mathfrak{n}-2)$-dimensional manifolds that contain certain of those singularities and otherwise have nothing in common with the manifold $D=0$. \emph{It follows that the whole theoretical significance of Sturm sequences is exhausted by those “singularities of the discriminant form”}\footnote{One must distinguish carefully between \emph{Sturm}’s original, classical \emph{method} and the \emph{Sturm} sequences or functions so much studied later. It is precisely in the investigations that go beyond the limited point of view of \emph{Sturm} sequences that this method also proves its worth. (See my communication cited above in the Monatsbericht d. Berl. Akademie for Feb.~1878, p.~149.)}, and these singularities themselves,
\Folio{122}%
when stripped of those aids to intuition and understood in purely arithmetical terms, are nothing other than
\begin{quote}
V.\quad \emph{the forms of higher level that the discriminant form contains as repeated divisors.}
\end{quote}

But this arithmetical conception goes beyond the “geometrical” one in just the same way as in \S~22 $\mathrm{XIII}^0$ (p.~92) in factoring a form into its irreducible factors, when here as there the forms include some that vanish for no system of values of the variables $\mathfrak{R}$ and so elude pictorial representation in geometry. Yet in my arithmetical investigations of the singular moduli I have found an example showing that just such forms, even pure \emph{numbers} among them, do occur as divisors of discriminants and can be of essential importance. The example occurs in the equations on which the division of elliptic functions with indeterminate moduli depends.

\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
We found the real starting point for the present arithmetical treatment of algebraic quantities in \S~3 by restricting the most general domains of rationality, though we still had to consider genus domains alongside the natural ones. Then in \S~8, immediately after introducing genera, we identified their characteristic invariants in the fundamental systems of discriminants, but from the standpoint we had reached there we could not yet see how very different their contents were. If now, in this final section, we have been able to set out above (IV) the further restriction of the domains of rationality and here (V) what we have learned of the different levels of the divisors contained in the discriminant form, then the arithmetical theory of algebraic quantities, by leading in its further development to the greatest possible simplification and the fullest clarification of its own foundations, has shown its inner truth and consistency.

\clearpage
\setcounter{footnote}{0}\clearpage
\Unit{latin}

\Folio{123}%
\begin{center}{\LARGE\bfseries On Complex Units.}\end{center}

\begin{center}An Inaugural Dissertation in Arithmetic{\footnote{This dissertation was submitted to the Faculty of Philosophy of the University of Berlin in the summer of 1845 and approved by the Faculty on the authority of the great \emph{Lejeune-Dirichlet}. Only part of it was printed then, namely sections 1--16, which appeared on September~10, 1845. The following sections, 17--20, have remained unpublished until now and appear here for the first time.}}.\end{center}

Everyone agrees that the introduction of complex numbers, which we owe to the great founder of this science himself, ranks among the chief advances in the theory of numbers. How much these numbers can do to advance the science is clear from their close connection with the residues of powers, with the theory of forms of higher degrees, and with the division of the circle. The great \emph{Gauss} was the first to publish investigations on complex numbers of the form $a+b\sqrt{-1}$, whose theory the distinguished \emph{Lejeune-Dirichlet} later treated more fully{\footnote{\emph{Crelle}s Journal, vol.~24.}}. The distinguished \emph{Jacobi} mentioned a more general species of complex numbers. He had come upon this question as he worked on the division of the circle{\footnote{Monatsberichte der Berliner Akademie, 1837 (p.~127 ff.). See also the paper by the illustrious \emph{Eisenstein}, “Beiträge zur Kreistheilung” (\emph{Crelle}s Journal, vol.~27).}}. This branch of the theory of numbers also includes an observation by the distinguished \emph{Jacobi}{\footnote{\emph{Crelle}s Journal, vol.~19, p.~314.}} and, more recently, the distinguished \emph{Kummer}'s treatise “de numeris complexis qui unitatis radicibus et numeris integris realibus constant,” and the illustrious \emph{Eisenstein}'s paper “de formis cubicis trium variabilium etc.”{\footnote{\emph{Crelle}s Journal, vol.~28.}}. --- This survey already shows how little has so far appeared in print on complex numbers, so that in what follows I shall for the most part be able to refer the reader only to that treatise by the distinguished \emph{Kummer}. But as I have been fortunate enough to find more elegant proofs of some theorems already given in that paper, as I shall also have to use certain others not yet given in order to investigate complex units, and as, finally, I should like, so far as I can at present,
\Folio{124}%
to present a connected whole, I prefer to take up the inquiry again almost from the beginning. To this end the first part of this dissertation on complex units will contain those investigations into complex numbers that might be called fundamental.

Finally I should add that very recently, while in Italy, the eminent \emph{Lejeune-Dirichlet} treated the principal questions about units by a method of the greatest generality and widest scope, and with truly remarkable simplicity. He is now about to publish an outline of this work. I learned of it when I had already finished these investigations of mine. Even so, it did not seem altogether useless to me to work them out in detail, both because the methods I shall present differ altogether from those general methods and because, in treating units composed of roots of unity, certain questions arise which I consider of some importance precisely as special questions.

\Unit{la1}
\begin{center}{\Large\bfseries FIRST PART.}\end{center}

\begin{center}\textbf{\S~1.}\end{center}

To avoid interrupting the course of our investigations later, we begin with the following lemma. We shall use it often, and it will shorten some of the proofs.

Suppose an algebraic equation of degree $n$ with integral coefficients (let the coefficient of $x^n$ be unity) has the $n$ roots $\alpha,\ \beta,\ \gamma$ etc., and that the same equation, if you take it as a congruence modulo $p$ (where $p$ is a prime number), has the $n$ roots $a,\ b,\ c$ etc. Let $f(\alpha,\beta,\gamma,\ldots)$ be a symmetric polynomial in the roots. I say that the congruence
\[
f(\alpha,\beta,\gamma,\ldots)\equiv f(a,b,c,\ldots)\;(\mathrm{mod.}\,p)
\]
holds.

\emph{Proof.} For we know that we can express every symmetric polynomial in the roots \emph{identically} as a polynomial in the expressions $\alpha+\beta+\gamma+\cdots$, $\alpha\beta+\alpha\gamma+\cdots$ etc. Thus $f(a,b,c,\ldots)$ must be the same polynomial in the expressions $a+b+\cdots$, $ab+ac+\cdots$ etc. as $f(\alpha,\beta,\gamma,\ldots)$ is in $\alpha+\beta+\gamma+\cdots$, $\alpha\beta+\alpha\gamma+\cdots$ etc. But we know that $a+b+c+\cdots$ is congruent to the coefficient of $x^{n-1}$, that is, to the quantity $\alpha+\beta+\gamma+\cdots$, and likewise $ab+ac+\cdots$
\Folio{125}%
to $\alpha\beta+\alpha\gamma+\cdots$ etc., modulo $p$. Our assertion follows at once.

Now let $\nu$ be a prime number and $\omega$ a primitive root of the equation $\omega^\nu=1$. Further, let $\varepsilon,\ \varepsilon_1,\ \ldots\ \varepsilon_{\lambda-1}$ be periods of the roots $\omega$, each containing $\mu$ terms, so that we have $\lambda\mu=\nu-1$ and
\[
\tag{I.}
\left\{\begin{aligned}\varepsilon&=\omega+\omega^{g^\lambda}+\omega^{g^{2\lambda}}+\cdots+\omega^{g^{(\mu-1)\lambda}},\\\varepsilon_1&=\omega^g+\omega^{g^{\lambda+1}}+\omega^{g^{2\lambda+1}}+\cdots+\omega^{g^{(\mu-1)\lambda+1}},\\&{}\kern3em\relax \vdots\qquad\quad\vdots\qquad\quad\vdots\\\varepsilon_{\lambda-1}&=\omega^{g^{\lambda-1}}+\omega^{g^{2\lambda-1}}+\omega^{g^{3\lambda-1}}+\cdots+\omega^{g^{\mu\lambda-1}},\end{aligned}\right.
\]
where $g$ is a primitive root of $\nu$. From these equations we infer at once
\[
\varepsilon_{\varkappa\lambda+r}=\varepsilon_r\quad\text{and}\quad1+\varepsilon+\varepsilon_1+\cdots+\varepsilon_{\lambda-1}=0.
\]

Now put
\begingroup
\postdisplaypenalty=10000\relax
\[
a\varepsilon+a_1\varepsilon_1+a_2\varepsilon_2+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}=f(\varepsilon)\mbox{\footnotemark},
\]
\postdisplaypenalty=0\relax \footnotetext{For this same linear function of the periods can be expressed as a polynomial in $\varepsilon$ itself.}\endgroup
where the letters $a,\ a_1,\ \ldots\ a_{\lambda-1}$ denote real integers. I call such an expression $f(\varepsilon)$ a complex number. Since every rational function of the periods can be expressed as a linear function of all the periods, it is clear that we can put the product of complex numbers back into the form $f(\varepsilon)$. Further, by the same reasoning that the distinguished \emph{Kummer} used in the treatise already cited (\S~1), it follows from the equation
\[
a\varepsilon+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}=b\varepsilon+b_1\varepsilon_1+\cdots+b_{\lambda-1}\varepsilon_{\lambda-1}
\]
that $a=b,\ a_1=b_1,\ \ldots\ a_{\lambda-1}=b_{\lambda-1}$.

We call the numbers $f(\varepsilon_1),\ f(\varepsilon_2),\ \ldots\ f(\varepsilon_{\lambda-1})$ conjugate to the number $f(\varepsilon)$. If for brevity we put $f(\varepsilon)=f,\ f(\varepsilon_1)=f_1$ etc., we easily see that the following equations hold:
\[
\tag{II.}
\left\{\begin{aligned}a\varepsilon&+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}&&=f,\\a\varepsilon_1&+a_1\varepsilon_2+\cdots+a_{\lambda-1}\varepsilon&&=f_1,\\&\vdots\qquad\quad\vdots\qquad\vdots\\a\varepsilon_{\lambda-1}&+a_1\varepsilon+\cdots+a_{\lambda-1}\varepsilon_{\lambda-2}&&=f_{\lambda-1}.\end{aligned}\right.
\]
To solve this system of equations for the quantities $a,\ a_1,\ \ldots$, we use the letter $\alpha$ to denote any root of the equation $\alpha^\lambda=1$. Then, multiplying the first equation by $1$, the second by $\alpha$, the third by $\alpha^2$ etc., the last by $\alpha^{\lambda-1}$, and adding, we get the equation
\Folio{126}%
\[
\tag{III.}
\begin{gathered}(\varepsilon+\varepsilon_1\alpha+\varepsilon_2\alpha^2+\cdots+\varepsilon_{\lambda-1}\alpha^{\lambda-1})(a+a_1\alpha^{-1}+a_2\alpha^{-2}+\cdots+a_{\lambda-1}\alpha^{-(\lambda-1)})\\=f+f_1\alpha+f_2\alpha^2+\cdots+f_{\lambda-1}\alpha^{\lambda-1}\end{gathered}
\]
for every $\lambda$\textsuperscript{th} root of unity $\alpha$.

Now the expression $\varepsilon+\varepsilon_1\alpha+\cdots+\varepsilon_{\lambda-1}\alpha^{\lambda-1}$ is precisely what the distinguished \emph{Jacobi} denotes by $F(\alpha)$ in the paper cited above{\footnote{Monatsberichte der Berliner Akademie 1837 (p.~128).}}. We therefore call on the formula he gives there,
\[
(\varepsilon+\varepsilon_1\alpha+\cdots+\varepsilon_{\lambda-1}\alpha^{\lambda-1})(\varepsilon+\varepsilon_1\alpha^{-1}+\cdots+\varepsilon_{\lambda-1}\alpha^{-(\lambda-1)})=\nu\mathbin{.}\alpha^{\frac12(\nu-1)}=\nu\mathbin{.}\alpha^{\frac12\mu\lambda},
\]
which holds for every value of $\alpha$ except $\alpha=1$. Using this formula and multiplying equation (III) by $\varepsilon+\varepsilon_1\alpha^{-1}+\varepsilon_2\alpha^{-2}+\cdots+\varepsilon_{\lambda-1}\alpha^{-(\lambda-1)}$, we arrive at the equation
\[
\tag{IV.}
\begin{gathered}\nu(a+a_1\alpha^{-1}+a_2\alpha^{-2}+\cdots+a_{\lambda-1}\alpha^{-(\lambda-1)})\\=(f+f_1\alpha+\cdots+f_{\lambda-1}\alpha^{\lambda-1})\mathbin{.}(\varepsilon+\varepsilon_1\alpha^{-1}+\cdots+\varepsilon_{\lambda-1}\alpha^{-(\lambda-1)})\end{gathered}
\]
(assuming $\mu$ even), which holds for every value of $\alpha$ except unity. Hence we may conclude
\[
\tag{V.}
\left\{\begin{aligned}\nu a&=f\varepsilon+f_1\varepsilon_1+f_2\varepsilon_2+\cdots+f_{\lambda-1}\varepsilon_{\lambda-1}+m,\\\nu a_1&=f\varepsilon_1+f_1\varepsilon_2+f_2\varepsilon_3+\cdots+f_{\lambda-1}\varepsilon+m,\\&\qquad\quad\vdots\qquad\quad\vdots\qquad\qquad\qquad\vdots\\\nu a_{\lambda-1}&=f\varepsilon_{\lambda-1}+f_1\varepsilon+f_2\varepsilon_1+\cdots+f_{\lambda-1}\varepsilon_{\lambda-2}+m.\end{aligned}\right.
\]
For if, given any quantities $b$ and $c$, we have the system of equations
\[
\begin{aligned}b+b_1\alpha+\cdots+b_r\alpha^r+\cdots+b_{\lambda-1}\alpha^{\lambda-1}&=c+c_1\alpha+\cdots+c_r\alpha^r+\cdots+c_{\lambda-1}\alpha^{\lambda-1},\\b+b_1\alpha^2+\cdots+b_r\alpha^{2r}+\cdots+b_{\lambda-1}\alpha^{2(\lambda-1)}&=c+c_1\alpha^2+\cdots+c_r\alpha^{2r}+\cdots+c_{\lambda-1}\alpha^{2(\lambda-1)},\\\vdots\qquad\qquad\vdots\qquad\quad\vdots\qquad&\vdots\qquad\quad\vdots\qquad\quad\vdots\\b+b_1\alpha^{\lambda-1}+\cdots+b_r\alpha^{(\lambda-1)r}+\cdots+b_{\lambda-1}\alpha&=c+c_1\alpha^{\lambda-1}+\cdots+c_r\alpha^{(\lambda-1)r}+\cdots+c_{\lambda-1}\alpha,\end{aligned}
\]
then by multiplying the first equation by $\alpha^{-r}$, the second by $\alpha^{-2r}$ etc., and adding, we easily deduce the equation
\[
\lambda b_r-(b+b_1+\cdots+b_{\lambda-1})=\lambda c_r-(c+c_1+\cdots+c_{\lambda-1})\quad\text{or}\quad b_r=c_r+m,
\]
where $m$ is constant with respect to $r$.

To determine the quantity $m$, we note that on adding these $\lambda$ equations we get
\[
\tag{VI.}
\nu(a+a_1+\cdots+a_{\lambda-1})=(f+f_1+\cdots+f_{\lambda-1})(\varepsilon+\varepsilon_1+\cdots+\varepsilon_{\lambda-1})+\lambda m.
\]
But $\varepsilon+\varepsilon_1+\cdots+\varepsilon_{\lambda-1}=-1$, and putting $\alpha=1$ in equation (III) gives $a+a_1+\cdots+a_{\lambda-1}=-(f+f_1+\cdots+f_{\lambda-1})$, so that equation (VI) becomes
\Folio{127}%
\[
-(\nu-1)(f+f_1+\cdots+f_{\lambda-1})=\lambda m\quad\text{or}\quad-\mu(f+f_1+\cdots+f_{\lambda-1})=m.
\]
Substituting this value of $m$, we get the following equations representing the systems (II) and (V):
\[
\tag{VII.}
\left\{\begin{aligned}f_r&=a\varepsilon_r+a_1\varepsilon_{r+1}+\cdots+a_{\lambda-1}\varepsilon_{r-1},\\-\nu a_r&=f(\mu-\varepsilon_r)+f_1(\mu-\varepsilon_{r+1})+\cdots+f_{\lambda-1}(\mu-\varepsilon_{r-1})\end{aligned}\right.
\]
for the values $0,\ 1,\ 2,\ \ldots\ \lambda-1$ of $r$.

Now by analogy with the complex numbers made up of roots of unity belonging to composite numbers $(\nu)$, it is convenient to take complex numbers $f(\varepsilon)$ in the form
\[
f(\varepsilon)=a+a_1\varepsilon+a_2\varepsilon^2+\cdots+a_{\lambda-1}\varepsilon^{\lambda-1},
\]
although from now on we shall take complex \emph{units} in the form given above. --- We can clearly put the product of such numbers $f(\varepsilon)$ back into the same form. For any period can be expressed as a polynomial in a single period, and any polynomial in the period $\varepsilon$ can be reduced by means of the equation of degree $\lambda$ whose roots are $\varepsilon,\ \varepsilon_1,\ \ldots\ \varepsilon_{\lambda-1}$, to degree $(\lambda-1)$. Finally, from the equality of two complex numbers we can clearly infer equality of the respective coefficients, since a polynomial of degree $(\lambda-1)$ in a period cannot vanish unless all its coefficients vanish.

The product of all the conjugate numbers, being an invariant polynomial in the periods, is a real integer and is called the norm. Thus
\[
f(\varepsilon)f(\varepsilon_1)\cdots f(\varepsilon_{\lambda-1})=\operatorname{Nm} f(\varepsilon)
\]
and this is the norm with respect to $\varepsilon$. For if we view $f(\varepsilon)$ as a function of another period, for example of $\omega$ itself, so that $f(\varepsilon)=\varphi(\omega)$, we clearly have
\[
\operatorname{Nm}\varphi(\omega)=\varphi(\omega)\varphi(\omega_1)\cdots\varphi(\omega_{\nu-2})\quad\text{or}\quad\operatorname{Nm}\varphi(\omega)=(\operatorname{Nm} f(\varepsilon))^\mu.
\]
And we need never fear that using the same symbol will give rise to ambiguity. The definition itself also gives the equations
\[
\operatorname{Nm} f(\varepsilon)=\operatorname{Nm} f(\varepsilon_r)\quad\text{and}\quad\operatorname{Nm}(f(\varepsilon)\mathbin{.}\varphi(\varepsilon))=\operatorname{Nm} f(\varepsilon)\mathbin{.}\operatorname{Nm}\varphi(\varepsilon).
\]
Since
\[
(\operatorname{Nm} f(\varepsilon))^\mu=\operatorname{Nm}\varphi(\omega)\equiv1\;(\mathrm{mod.}\,\nu),
\]
provided the number $\operatorname{Nm} f(\varepsilon)$ is relatively prime to $\nu$ (the distinguished \emph{Kummer}'s treatise, \S~2), it follows that every norm with respect to $\varepsilon$ is a $\lambda$\textsuperscript{th} power residue modulo $\nu$.

\Unit{la2}
\Folio{128}%

\begin{center}\textbf{\S~2.}\end{center}

Let $p$ be a prime number such that $p^\mu\equiv1\;(\mathrm{mod.}\,\nu)$, and let
\[
p=p(\varepsilon)p(\varepsilon_1)\cdots p(\varepsilon_{\lambda-1})=\operatorname{Nm} p(\varepsilon).
\]
The very reasoning that the distinguished \emph{Kummer} used in his treatise (\S~5) proves that these factors cannot be split up any further into complex factors composed of these same periods $\varepsilon$, and that they are distinct from one another. Further, the distinguished \emph{Kummer} has recently shown that the congruence of degree $\lambda$
\[
(x-\varepsilon)(x-\varepsilon_1)\cdots(x-\varepsilon_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p)
\]
always has $\lambda$ roots if $p$ satisfies the condition $p^\mu\equiv1\;(\mathrm{mod.}\,\nu)${\footnote{In the paper “de divisoribus formarum quarundam etc.”, to appear shortly, or again in the paper by the distinguished \emph{Schoenemann} (\emph{Crelle}s Journal, vol.~19, p.~306).}}. Let us denote these roots by the letters $e,\ e_1,\ \ldots\ e_{\lambda-1}${\footnote{We note that each $e_r$ is the same polynomial in $e$ as $\varepsilon_r$ is in $\varepsilon$.}}. We now have the following two theorems.

1.~If $f(\varepsilon)$ is a complex number whose norm is divisible by the prime number $p$, one of the numbers $f(e),\ f(e_1),\ \ldots$ will be congruent to zero modulo $p$. And when $p$ divides one of the numbers $f(e)$, $\operatorname{Nm} f(\varepsilon)$ too has $p$ as a factor.

\emph{Proof.} Since the product $f(\varepsilon)f(\varepsilon_1)\cdots f(\varepsilon_{\lambda-1})$ is a symmetric polynomial in the roots of the equation $(x-\varepsilon)(x-\varepsilon_1)\cdots(x-\varepsilon_{\lambda-1})=0$, our first lemma gives
\[
\begin{gathered}f(\varepsilon)f(\varepsilon_1)\cdots f(\varepsilon_{\lambda-1})\equiv f(e)f(e_1)\cdots f(e_{\lambda-1})\;(\mathrm{mod.}\,p)\\\text{or}\quad\operatorname{Nm} f(\varepsilon)\equiv f(e)f(e_1)\cdots f(e_{\lambda-1})\;(\mathrm{mod.}\,p),\end{gathered}
\]
from which the two theorems follow of themselves.

2.~\emph{Theorem.} Let $p(\varepsilon),\ p(\varepsilon_1),\ \ldots$ be the complex prime factors of the prime number $p$, and let $p(e)$ be the factor that satisfies the condition $p(e)\equiv0\;(\mathrm{mod.}\,p)$. Then the congruence
\[
e\equiv\varepsilon\;(\mathrm{mod.}\,p(\varepsilon))
\]
holds.

\emph{Proof.} Put
\[
(e-\varepsilon)p(\varepsilon_1)p(\varepsilon_2)\cdots p(\varepsilon_{\lambda-1})=\varphi(\varepsilon),
\]
whence
\[
(e-\varepsilon_1)p(\varepsilon)p(\varepsilon_2)\cdots p(\varepsilon_{\lambda-1})=\varphi(\varepsilon_1)\quad\text{etc.}
\]
Then $\varphi(e)=0$ and $\varphi(e_1)\equiv\varphi(e_2)\equiv\cdots\equiv\varphi(e_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p)$, since all these numbers contain the factor $p(e)$, which we assumed congruent to zero. Now by that lemma
\[
\varphi(\varepsilon)+\varphi(\varepsilon_1)+\cdots+\varphi(\varepsilon_{\lambda-1})\equiv\varphi(e)+\varphi(e_1)+\cdots+\varphi(e_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p).
\]

\Folio{129}%
Next we have $\varphi(\varepsilon)^2+\varphi(\varepsilon)\varphi(\varepsilon_1)+\cdots+\varphi(\varepsilon)\varphi(\varepsilon_{\lambda-1})\equiv\varphi(\varepsilon)^2$, since the remaining products contain all the factors $p(\varepsilon)$ and thus $p$ itself. Hence we have $\varphi(\varepsilon)^2\equiv0\;(\mathrm{mod.}\,p)$. Now if we suppose $p$ relatively prime to $\nu$, we have $p^{\nu-1}\equiv1\;(\mathrm{mod.}\,\nu)$ and (cf.~\S~3, 1)
\[
\varphi(\varepsilon)^{p^{\nu-1}}\equiv\varphi(\varepsilon^{p^{\nu-1}})\equiv\varphi(\varepsilon)\;(\mathrm{mod.}\,p).
\]
But
\[
\varphi(\varepsilon)^{p^{\nu-1}}=\varphi(\varepsilon)^{p^{\nu-1}-2}\mathbin{.}\varphi(\varepsilon)^2\equiv0\;(\mathrm{mod.}\,p),
\]
so that finally
\[
\begin{gathered}\varphi(\varepsilon)\equiv0\;(\mathrm{mod.}\,p),\quad\text{i.e.}\\(e-\varepsilon)p(\varepsilon_1)p(\varepsilon_2)\cdots p(\varepsilon_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p(\varepsilon)p(\varepsilon_1)\cdots p(\varepsilon_{\lambda-1})),\end{gathered}
\]
and hence
\[
e-\varepsilon\equiv0\;(\mathrm{mod.}\,p(\varepsilon)).
\]

In the case $p=\nu$ we have $\operatorname{Nm} p(\varepsilon)=\nu$, and if we put $p(\varepsilon)=f(\omega)$ we have $\operatorname{Nm} f(\omega)=(\operatorname{Nm} p(\varepsilon))^\mu$, hence $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,\nu^\mu)$. For this reason $f(1)\equiv0\;(\mathrm{mod.}\,\nu)$ (the distinguished \emph{Kummer}'s treatise, \S~2). Thus, since $(1-\omega)(1-\omega^2)\cdots=\nu$, we also have $f(1)\equiv0\;(\mathrm{mod.}\,(1-\omega))$. Then the congruence $1\equiv\omega\;(\mathrm{mod.}\,(1-\omega))$ gives us $f(\omega)\equiv0\;(\mathrm{mod.}\,(1-\omega))$.

Now put $f(\omega)=(1-\omega)f'(\omega)$. We then have $\operatorname{Nm} f'(\omega)\equiv0\;(\mathrm{mod.}\,\nu^{\mu-1})$,

hence, as above, $f'(\omega)=(1-\omega)f''(\omega)$.

In this way we finally get $f(\omega)=(1-\omega)^\mu\varphi(\omega)$. But
\[
\operatorname{Nm} f(\omega)=\nu^\mu=\nu^\mu\operatorname{Nm}\varphi(\omega),
\]
so that $\varphi(\omega)$ is clearly a complex unit. Hence we also have
\[
(1-\omega)^\mu\equiv0\;(\mathrm{mod.}\,f(\omega))\quad\text{or}\quad(\mathrm{mod.}\,p(\varepsilon)).
\]

Next we infer in the same way from the congruence $\operatorname{Nm}(e-\varepsilon)\equiv0\;(\mathrm{mod.}\,\nu)$ that
\[
(e-\varepsilon)=(1-\omega)^\mu\psi(\omega)\quad\text{or}\quad(e-\varepsilon)\equiv0\;(\mathrm{mod.}\,(1-\omega)^\mu).
\]
Taking account of the congruence $(1-\omega)^\mu\equiv0\;(\mathrm{mod.}\,p(\varepsilon))$ we finally get
\[
e-\varepsilon\equiv0\;(\mathrm{mod.}\,p(\varepsilon)).
\]

3.~\emph{Theorem.} If we have two complex prime factors of the same prime number $p$ which are not conjugate, for example $p(\varepsilon)$ and $p^1(\varepsilon)$, we get each factor $p^1(\varepsilon)$ from the corresponding $p(\varepsilon)$ by multiplying by complex units{\footnote{This theorem is only a special case of Theorem 2 in \S~3.}}.

\emph{Proof.} Let $p(e)$ and $p^1(e)$ be the factors divisible by $p$ itself. Then
\[
p^1(e)\equiv0\;(\mathrm{mod.}\,p)\quad\text{and hence also}\quad(\mathrm{mod.}\,p(\varepsilon)).
\]
But $e\equiv\varepsilon\;(\mathrm{mod.}\,p(\varepsilon))$, so $p^1(\varepsilon)\equiv0\;(\mathrm{mod.}\,p(\varepsilon))$, that is, $p^1(\varepsilon)=p(\varepsilon)\mathbin{.}\varphi(\varepsilon)$, where $\varphi(\varepsilon)$ is a complex unit, since $\operatorname{Nm} p^1(\varepsilon)=p=\operatorname{Nm} p(\varepsilon)\mathbin{.}\operatorname{Nm}\varphi(\varepsilon)=p\mathbin{.}\operatorname{Nm}\varphi(\varepsilon)$, hence $\operatorname{Nm}\varphi(\varepsilon)=1$.

\Folio{130}%
4.~\emph{Theorem.} When the norm of the complex number $p(\varepsilon)$ is a prime number $p$ different from $\nu$, the number $p$ can divide only one of the numbers $p(e)$.

\emph{Proof.} Suppose $p(e)\equiv p(e_r)\equiv0\;(\mathrm{mod.}\,p)$. Then $p(e_r)\equiv0\;(\mathrm{mod.}\,p(\varepsilon))$. Next, since we have $e\equiv\varepsilon$ and $e_r\equiv\varepsilon_r\;(\mathrm{mod.}\,p(\varepsilon))${\footnote{See the second note to \S~2.}}, it follows that
\[
p(\varepsilon_r)\equiv0\;(\mathrm{mod.}\,p(\varepsilon))\quad\text{or}\quad p(\varepsilon_r)=p(\varepsilon)\mathbin{.}\varphi(\varepsilon).
\]
Hence, since $p(\varepsilon)\mathbin{.}p(\varepsilon_1)\cdots p(\varepsilon_{\lambda-1})\equiv0\;(\mathrm{mod.}\,p)$, we also have
\[
\varphi(\varepsilon)\mathbin{.}p(\varepsilon)\mathbin{.}p(\varepsilon_1)\cdots p(\varepsilon_{\lambda-1})=p(\varepsilon_r)^2\mathbin{.}p(\varepsilon_1)\cdots p(\varepsilon_{r-1})p(\varepsilon_{r+1})\cdots\equiv0\;(\mathrm{mod.}\,p)
\]
and likewise
\begingroup
\postdisplaypenalty=10000\relax
\[
p(\varepsilon_r)^{p^\mu}\mathbin{.}p(\varepsilon_1)\cdots p(\varepsilon_{r-1})p(\varepsilon_{r+1})\cdots\equiv p(\varepsilon_r)\mathbin{.}p(\varepsilon_1)\cdots\equiv0\mbox{\footnotemark}\;(\mathrm{mod.}\,p),
\]
\postdisplaypenalty=0\relax \footnotetext{See \S~3, 1.}\endgroup
that is,
\[
\frac{\operatorname{Nm} p(\varepsilon)}{p(\varepsilon)}=\frac{p}{p(\varepsilon)}\equiv0\;(\mathrm{mod.}\,p),\quad\text{or}\quad\frac{p}{p(\varepsilon)}=p\mathbin{.}f(\varepsilon)
\]
or finally $1=f(\varepsilon)\mathbin{.}p(\varepsilon)$. You can easily see that this is impossible if you take the norm of both sides of the equation. For then we would have $1=p\mathbin{.}\operatorname{Nm} f(\varepsilon)$.

\Unit{la3}

\begin{center}\textbf{\S~3.}\end{center}

Since we may also view all complex numbers made up of periods as functions of the roots themselves, and since this simpler form better suits what follows, we shall adopt it wherever we can without restricting the generality of our questions.

1.~\emph{Theorem.} When a norm $\operatorname{Nm} f(\omega)$ contains a prime number $p$ belonging to the exponent $\mu$ modulo $\nu$, the $\mu$\textsuperscript{th} power of $p$ must divide that same norm.

\emph{Proof.} Since $\mu\mathbin{.}\lambda=\nu-1$ and $p$ belongs to the number $\mu$, put $p\equiv g^\lambda$. Now by a familiar argument
\[
f(\omega)\equiv f(\omega),\quad f(\omega)^p\equiv f(\omega^p),\quad f(\omega)^{p^2}\equiv f(\omega^{p^2}),\quad\ldots\ f(\omega)^{p^{\mu-1}}\equiv f(\omega^{p^{\mu-1}})\;(\mathrm{mod.}\,p).
\]
Multiplying these congruences together, we get
\[
f(\omega)^{1+p+p^2+\cdots+p^{\mu-1}}\equiv f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\;(\mathrm{mod.}\,p).
\]
If in this congruence we substitute the values $\omega^g,\ \omega^{g^2},\ \ldots\ \omega^{g^{\lambda-1}}$ in turn for $\omega$ and multiply together the congruences that arise in this way, we get
\[
\left\{f(\omega)\mathbin{.}f(\omega^g)\cdots f(\omega^{g^{\lambda-1}})\right\}^{1+p+\cdots+p^{\mu-1}}\equiv\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,p)
\]
\Folio{131}%
or, putting $f(\omega)\mathbin{.}f(\omega^g)\cdots f(\omega^{g^{\lambda-1}})=\varphi(\omega)$,
\[
\varphi(\omega)^{1+p+\cdots+p^{\mu-1}}\equiv0\;(\mathrm{mod.}\,p).
\]

Now since $1+p+\cdots+p^{\mu-1}<p^\mu$, we certainly also have
\[
\varphi(\omega)^{p^\mu}\equiv0\;(\mathrm{mod.}\,p).
\]

But
\[
\varphi(\omega)^{p^\mu}\equiv\varphi(\omega^{p^\mu})\equiv\varphi(\omega)\;(\mathrm{mod.}\,p),\quad\text{hence}\quad\varphi(\omega)\equiv0\;(\mathrm{mod.}\,p).
\]
Thus, on changing the roots $\omega$, we get the relations
\[
\varphi(\omega)\equiv\varphi(\omega^{g^\lambda})\equiv\varphi(\omega^{g^{2\lambda}})\equiv\cdots\equiv\varphi(\omega^{g^{(\mu-1)\lambda}})\equiv0\;(\mathrm{mod.}\,p),
\]
and finally, by the definition of $\varphi(\omega)$,
\[
\operatorname{Nm} f(\omega)=\varphi(\omega)\mathbin{.}\varphi(\omega^{g^\lambda})\cdots\varphi(\omega^{g^{(\mu-1)\lambda}})\equiv0\;(\mathrm{mod.}\,p^\mu).
\]

2.~\emph{Theorem.} If a prime number $p$ divides a norm $\operatorname{Nm} f(\omega)$, belongs to the exponent $\mu$ modulo $\nu$, and can be decomposed into $\lambda$ complex prime factors composed of the periods $\varepsilon$, the quotient of that norm by the highest power of the prime number contained in it can itself be represented as a norm.

\emph{Proof.} First we note that, by what we have said above, the highest power of $p$ contained in the number $\operatorname{Nm} f(\omega)$ must be a multiple of $\mu$. Now let $p=\operatorname{Nm} p(\varepsilon)$, and then put
\begingroup
\postdisplaypenalty=10000\relax
\[
f(\omega)\mathbin{.}f(\omega^{g^\lambda})\mathbin{.}f(\omega^{g^{2\lambda}})\cdots f(\omega^{g^{(\mu-1)\lambda}})=\varphi(\varepsilon)\mbox{\footnotemark}.
\]
\postdisplaypenalty=0\relax \footnotetext{\emph{Gauss} disq. arithm. 345.}\endgroup

Then by our hypothesis
\[
\operatorname{Nm} f(\omega)=\operatorname{Nm}\varphi(\varepsilon)\equiv0\;(\mathrm{mod.}\,p),
\]
so that by \S~2, 1, $\varphi(e_r)\equiv0\;(\mathrm{mod.}\,p)$ and hence $(\mathrm{mod.}\,p(\varepsilon))$. And since by \S~2, 2 we have $e\equiv\varepsilon\;(\mathrm{mod.}\,p(\varepsilon))$, we get $\varphi(\varepsilon_r)\equiv0\;(\mathrm{mod.}\,p(\varepsilon))$, or, changing the periods, $\varphi(\varepsilon)\equiv0\;(\mathrm{mod}\,p(\varepsilon_{-r}))$, that is,
\[
f(\omega)\mathbin{.}f(\omega^{g^\lambda})\cdots f(\omega^{g^{(\mu-1)\lambda}})\equiv0\;(\mathrm{mod.}\,p(\varepsilon_{-r})),
\]
or, if we take account of the congruence $p\equiv g^\lambda\;(\mathrm{mod.}\,\nu)$,
\[
f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\equiv0\;(\mathrm{mod.}\,p(\varepsilon_{-r})).
\]

But
\begingroup
\postdisplaypenalty=10000\relax
\[
f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\equiv f(\omega)^{1+p+\cdots+p^{\mu-1}}\;(\mathrm{mod.}\,p)\mbox{\footnotemark}
\]
\postdisplaypenalty=0\relax \footnotetext{See the preceding paragraph.}\endgroup
and hence also $(\mathrm{mod.}\,p(\varepsilon_{-r}))$, so that by the argument given above
\[
f(\omega)\equiv0\;(\mathrm{mod.}\,p(\varepsilon_{-r}))\quad\text{or}\quad f(\omega)=\psi(\omega)\mathbin{.}p(\varepsilon_{-r}).
\]

\Folio{132}%
Taking norms, we get the equation
\[
\operatorname{Nm} f(\omega)=p^\mu\mathbin{.}\operatorname{Nm}\psi(\omega)\quad\text{or}\quad\operatorname{Nm}\frac{f(\omega)}{p^\mu}=\operatorname{Nm}\psi(\omega)\quad\text{Q.E.D.}
\]

Now it is easy to see that, by applying this method over and over again, we can deduce from the hypothesis $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,p^{n\mathbin{.}\mu})$ a congruence of the form
\[
f(\omega)\equiv0\;(\mathrm{mod.}\,p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\cdots),
\]
where $m+m'+\cdots=n$. Finally we have the following theorem. When a norm is divisible by a number whose real prime factors can be split into as many complex factors as possible{\footnote{We say that a prime number $p$ belonging to a divisor $\mu$ of $\nu-1$ can be split into as many complex factors as possible if it can be resolved into $\frac{\nu-1}{\mu}$ complex factors made up of the periods $\varepsilon$ and conjugate to one another.}}, the quotient of that norm by the highest power of that number contained in the norm can itself be represented as a norm.

\emph{Note.} If $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,\nu)$, we have $f(\omega)\equiv0\;(\mathrm{mod.}\,(1-\omega))${\footnote{See \S~2, 2.}}, and likewise from the congruence $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,\nu^m)$ we deduce the congruence
\[
f(\omega)\equiv0\;(\mathrm{mod.}\,(1-\omega)^m).
\]

\Unit{la4}

\begin{center}\textbf{\S~4.}\end{center}

Let $f(\omega)$ be any complex number and $N$ a real number whose real prime factors can be split into as many complex factors as possible, and let $\varphi(\omega)$ be the greatest common factor of the numbers $f(\omega)$ and $N${\footnote{We can speak of a greatest common factor because the prime factors of $N$ can be resolved into complex factors, so that we can apply the theorem of \S~3, 2 to them all. In any case the proof itself will show this.}}. We can find a number $\psi(\omega)$ such that $\psi(\omega)\mathbin{.}f(\omega)\equiv\varphi(\omega)\;(\mathrm{mod.}\,N)${\footnote{We take a real modulus because, if it is complex, we can make it real by multiplying by the conjugate factors.}}.

\emph{Proof.} First let $N$ be a power of a prime number, so that $N=p^\pi$. Next let $p=\operatorname{Nm} p(\varepsilon)$ and $p\equiv g^\lambda\;(\mathrm{mod.}\,\nu)$.

Now by \S.~3, 2 we have
\[
f(\omega)=F(\omega)\mathbin{.}p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots,
\]
where $p^{m+m'+\cdots}$ is the highest power of $p$ contained in the number $\operatorname{Nm} f(\omega)$. Thus $\operatorname{Nm} F(\omega)$ is a number relatively prime to $p$, so there is a number $x$ such that $x\mathbin{.}\operatorname{Nm} F(\omega)\equiv1\;(\mathrm{mod.}\,p^\pi)$. Hence we have
\Folio{133}%
\[
\tag{I.}
\begin{aligned}x\mathbin{.}F(\omega^2)F(\omega^3)\cdots F(\omega^{\nu-1})\mathbin{.}f(\omega)&=x\mathbin{.}\operatorname{Nm} F(\omega)\mathbin{.}p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots\\&\equiv p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots\;(\mathrm{mod.}\,p^\pi).\end{aligned}
\]

Let us denote by $P(\varepsilon)$ the product of all the factors common to the product $p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots$ and the number $p^\pi$, that is, the product $p(\varepsilon)^\pi\mathbin{.}p(\varepsilon_1)^\pi\ldots$, so that
\[
\begin{aligned}P(\varepsilon)\mathbin{.}p(\varepsilon_a)^\alpha\mathbin{.}p(\varepsilon_{a'})^{\alpha'}\ldots&=P(\varepsilon)\mathbin{.}A(\varepsilon)=p(\varepsilon_k)^m\mathbin{.}p(\varepsilon_{k'})^{m'}\ldots,\\P(\varepsilon)\mathbin{.}p(\varepsilon_b)^\beta\mathbin{.}p(\varepsilon_{b'})^{\beta'}\ldots&=P(\varepsilon)\mathbin{.}B(\varepsilon)=p^\pi.\end{aligned}
\]

It is now clear that no index $a$ is equal to any index $b$. Let $c,\ c',\ \ldots$ be the indices which together with the indices $a$ and $b$ make up the series $0,\ 1,\ 2,\ \ldots\ \lambda-1$, put $C(\varepsilon)=p(\varepsilon_c)\mathbin{.}p(\varepsilon_{c'})\ldots$, and form the expression
\[
V(\varepsilon)=A(\varepsilon)+B(\varepsilon)\mathbin{.}C(\varepsilon).
\]
The number $p$ cannot divide the norm of this expression, for then for one solution $e$ of the congruence $\operatorname{Nm}(e-\varepsilon)\equiv0\;(\mathrm{mod.}\,p)$ we would have $V(e)\equiv0\;(\mathrm{mod.}\,p)${\footnote{See \S~2, 1.}}, that is,
\[
A(e)+B(e)\mathbin{.}C(e)\equiv0.
\]
But for any $e$ only one of the factors $p(e)$ can be congruent to zero{\footnote{See \S~2, 4.}}. Thus either $A(e)$ or $B(e)$ or $C(e)$, and certainly not $A(e)+B(e)\mathbin{.}C(e)$, will be congruent to zero. So there is now a number $y$ such that $y\mathbin{.}\operatorname{Nm} V(\varepsilon)\equiv1\;(\mathrm{mod.}\,p^\pi)$ or, substituting the value of $V(\varepsilon)$,
\[
\begin{gathered}y\mathbin{.}V(\varepsilon_1)\cdots V(\varepsilon_{\lambda-1})A(\varepsilon)\\{}+y\mathbin{.}V(\varepsilon_1)\cdots V(\varepsilon_{\lambda-1})B(\varepsilon)\mathbin{.}C(\varepsilon)\equiv1\;(\mathrm{mod.}\,p^\pi).\end{gathered}
\]
Multiplying this congruence by the number $P(\varepsilon)$ and taking account of the equation $B(\varepsilon)\mathbin{.}P(\varepsilon)=p^\pi$, we get
\[
\tag{II.}
y\mathbin{.}V(\varepsilon_1)\cdots V(\varepsilon_{\lambda-1})A(\varepsilon)\mathbin{.}P(\varepsilon)\equiv P(\varepsilon)\;(\mathrm{mod.}\,p^\pi).
\]

Hence, if we take account of congruence (I),
\[
x\mathbin{.}F(\omega^2)\cdots F(\omega^{\nu-1})\mathbin{.}f(\omega)\equiv A(\varepsilon)\mathbin{.}P(\varepsilon)\;(\mathrm{mod.}\,p^\pi)
\]
and put
\[
x\mathbin{.}F(\omega^2)\cdots F(\omega^{\nu-1})\mathbin{.}y\mathbin{.}V(\varepsilon_1)\cdots V(\varepsilon_{\lambda-1})=\psi(\omega),
\]
we finally arrive at the congruence
\[
\psi(\omega)\mathbin{.}f(\omega)\equiv P(\varepsilon)\;(\mathrm{mod.}\,p^\pi),
\]
where the very definition of the expression $P(\varepsilon)$ shows that the number $P(\varepsilon)$ is the greatest common factor of the numbers $f(\omega)$ and $p^\pi$. If we write this congruence as an equation, letting $G(\omega)$ denote a complex integer,
\Folio{134}%
we get
\[
\psi(\omega)\mathbin{.}f(\omega)=P(\varepsilon)+G(\omega)\mathbin{.}p^\pi\quad\text{or}\quad\psi(\omega)\mathbin{.}\frac{f(\omega)}{p^\pi}=\frac{1}{B(\varepsilon)}+G(\omega).
\]

In the case $p=\nu$ we have $f(\omega)=(1-\omega)^\pi F(\omega)$, where the number $\operatorname{Nm} F(\omega)$ is relatively prime to $\nu${\footnote{See the note at the end of section 3.}}. Now if we put $x\mathbin{.}\operatorname{Nm} F(\omega)\equiv1\;(\mathrm{mod.}\,\nu^\pi)$ and
\[
x\mathbin{.}F(\omega^2)\mathbin{.}F(\omega^3)\cdots F(\omega^{\nu-1})=\psi(\omega)
\]
we get
\[
\psi(\omega)f(\omega)\equiv(1-\omega)^\pi\;(\mathrm{mod.}\,\nu^\pi).
\]

Now put $N=p^a\mathbin{.}q^b\ldots$, where $p,\ q,\ \ldots$ are distinct prime numbers. We can find numbers $\psi_1(\omega),\ \psi_2(\omega),\ \ldots$ such that
\[
\begin{gathered}\psi_1(\omega)\mathbin{.}f(\omega)\equiv P(\varepsilon)\;(\mathrm{mod.}\,p^a),\qquad\psi_2(\omega)\mathbin{.}f(\omega)\equiv Q(\varepsilon')\;(\mathrm{mod.}\,q^b),\quad\ldots,\end{gathered}
\]
where $P(\varepsilon)$ is the greatest common factor of the numbers $f(\omega)$ and $p^a$, $Q(\varepsilon')$ the greatest common factor of the numbers $f(\omega)$ and $q^b$ etc. Thus we have
\[
\begin{aligned}Q(\varepsilon')\mathbin{.}R(\varepsilon'')\ldots\psi_1(\omega)\mathbin{.}f(\omega)&=\chi_1(\omega)f(\omega)\equiv P(\varepsilon)\,Q(\varepsilon')\ldots\;(\mathrm{mod.}\,p^a),\\P(\varepsilon)\mathbin{.}R(\varepsilon'')\ldots\psi_2(\omega)\mathbin{.}f(\omega)&=\chi_2(\omega)f(\omega)\equiv P(\varepsilon)\,Q(\varepsilon')\ldots\;(\mathrm{mod.}\,q^b).\\\vdots\qquad\quad\vdots\quad&\vdots\end{aligned}
\]

Next we can find a complex number $\psi(\omega)$ such that
\[
\psi(\omega)\equiv\chi_1(\omega)\;(\mathrm{mod.}\,p^a),\qquad\psi(\omega)\equiv\chi_2(\omega)\;(\mathrm{mod.}\,q^b),\quad\ldots,
\]
since we can satisfy these very congruences for the individual coefficients of the powers of the roots $\omega$ in the functions $\chi(\omega)$. We thus obtain, finally,
\[
\psi(\omega)\mathbin{.}f(\omega)\equiv P(\varepsilon)\mathbin{.}Q(\varepsilon')\mathbin{.}R(\varepsilon'')\ldots\;(\mathrm{mod.}\,N),
\]
where the right side of the congruence contains the greatest common factor of the numbers $f(\omega)$ and $N$.

\Unit{la5}

\begin{center}\textbf{\S~5.}\end{center}

We have already said (see \S.~2) that, given any prime number $p$ satisfying the condition $p^\mu\equiv1\;(\mathrm{mod.}\,\nu)$, there always exists a number $\pi$ such that $\pi p=\operatorname{Nm}(e-\varepsilon)$. In general we can choose this number $\pi$ relatively prime to $p$. For if $\pi$ contains the number $p$ and so $\operatorname{Nm}(e-\varepsilon)$ contains the number $p^2$, we have
\[
\begin{gathered}\operatorname{Nm}(p+e-\varepsilon)=\pi'p=\operatorname{Nm}(e-\varepsilon)\\{}+p\left\{(e-\varepsilon_1)(e-\varepsilon_2)\cdots+(e-\varepsilon)(e-\varepsilon_2)\cdots+\cdots\right\}+p^2\{\cdots\}.\end{gathered}
\]

Now if $\pi'$ too contained the factor $p$, the bracketed expression that multiplies $p$
\Folio{135}%
would also be congruent to zero modulo $p$. Since this expression is a symmetric function of the $\varepsilon$, it would still have to be congruent to zero on replacing the quantities $\varepsilon$ by the numbers $e$. But then all the terms except the first vanish, so that we obtain
\[
(e-e_1)(e-e_2)\cdots\equiv0\;(\mathrm{mod.}\,p)
\]
or, in other words,
\[
e\equiv e_r\;(\mathrm{mod.}\,p),
\]
which can happen only for certain numbers $p$ that are themselves divisors of the number $\operatorname{Nm}(\varepsilon-\varepsilon_r)$. For if $e\equiv e_r\;(\mathrm{mod.}\,p)$, we also have
\[
\begin{aligned}(e-e_r)(e_1-e_{r+1})\cdots(e_{\lambda-1}-e_{r+\lambda-1})&\equiv0\\&\equiv(\varepsilon-\varepsilon_r)(\varepsilon_1-\varepsilon_{r+1})\cdots\\&\equiv\operatorname{Nm}(\varepsilon-\varepsilon_r)\;(\mathrm{mod.}\,p).\end{aligned}
\]

\emph{Theorem.} If a prime number $p$ belonging to the exponent $\mu$ modulo $\nu$ divides the norm $\operatorname{Nm} f(\omega)$ of a complex number, and $\pi p=\operatorname{Nm}(e-\varepsilon)$, some factor $e-\varepsilon_k$ must divide the number $\pi\mathbin{.}f(\omega)$.

\emph{Proof.} Put
\begingroup
\postdisplaypenalty=10000\relax
\[
f(\omega)\mathbin{.}f(\omega^{g^\lambda})\cdots f(\omega^{g^{(\mu-1)\lambda}})=\varphi(\varepsilon)\mbox{\footnotemark}.
\]
\postdisplaypenalty=0\relax \footnotetext{See \emph{Gauss} disq. arithm. 345.}\endgroup

We then have $\operatorname{Nm} f(\omega)=\operatorname{Nm}\varphi(\varepsilon)\equiv0\;(\mathrm{mod.}\,p)$, so by \S~2, 1,
\[
\varphi(e_r)\equiv0\;(\mathrm{mod.}\,p)\quad\text{and}\quad\pi\mathbin{.}\varphi(e_r)\equiv0\;(\mathrm{mod.}\,\pi\mathbin{.}p)\quad\text{and hence}\quad(\mathrm{mod.}\,(e-\varepsilon)).
\]

Next, since clearly $e\equiv\varepsilon$ and $e_r\equiv\varepsilon_r\;(\mathrm{mod.}\,(e-\varepsilon))$, we get the congruences
\[
\pi\varphi(e_r)\equiv\pi\mathbin{.}\varphi(\varepsilon_r)\equiv0\;(\mathrm{mod.}\,(e-\varepsilon))\quad\text{or}\quad\pi\mathbin{.}\varphi(\varepsilon)\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_{-r}))
\]
that is,
\[
\pi\mathbin{.}f(\omega)\mathbin{.}f(\omega^{g^\lambda})\cdots f(\omega^{g^{(\mu-1)\lambda}})\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_{-r}))
\]
or, if we take account of the congruence $p\equiv g^\lambda$,
\[
\pi\mathbin{.}f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_{-r})).
\]

But
\[
\pi\mathbin{.}f(\omega)\mathbin{.}f(\omega^p)\cdots f(\omega^{p^{\mu-1}})\equiv\pi\mathbin{.}f(\omega)^{1+p+\cdots+p^{\mu-1}}\;(\mathrm{mod.}\,\pi p)\quad\text{and hence}\quad(\mathrm{mod.}\,(e-\varepsilon_{-r})),
\]
and so, by the argument used above,
\[
\pi\mathbin{.}f(\omega)\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_{-r}))\quad\text{Q.E.D.}
\]

Repeating this argument, we easily infer, on the assumption that $\operatorname{Nm} f(\omega)\equiv0\;(\mathrm{mod.}\,p^{n\mathbin{.}\mu})$, that the following congruence holds:
\[
\pi^n\mathbin{.}f(\omega)\equiv0\;(\mathrm{mod.}\,(e-\varepsilon_k)^m\mathbin{.}(e-\varepsilon_{k'})^{m'}\ldots),
\]
where $m+m'+\cdots=n$.

\Unit{la6}
\Folio{136}%

\begin{center}
{\bfseries \S\ 6.}
\end{center}

Let $p$ be a prime number such that $p^\mu\equiv 1\;(\mathrm{mod.}\,\nu)$ and $\pi p=\operatorname{Nm}(e-\varepsilon)$, and let $\pi$ be prime to $p$. Next put
\[
(e-\varepsilon_1)(e-\varepsilon_2)\ldots(e-\varepsilon_{\lambda-1})=\varphi(\varepsilon),
\]
where clearly $p$ cannot divide $\varphi(\varepsilon)$, for if we put $\varphi(\varepsilon)=p.\,\psi(\varepsilon)$ we would have
\[
(e-\varepsilon).\varphi(\varepsilon)=\operatorname{Nm}(e-\varepsilon)=\pi p=p.(e-\varepsilon)\,\psi(\varepsilon),
\]
hence
\[
\pi=(e-\varepsilon)\,\psi(\varepsilon)\quad\text{and}\quad\pi^\lambda=\pi p.\operatorname{Nm}\psi(\varepsilon),
\]
and so $\pi$ itself would be divisible by $p$. --- Now let us use the fractional complex number $\dfrac{p}{\varphi(\varepsilon)}$ as a modulus in the investigation that follows. We can easily do so if we agree to
\[
\text{let the congruence }a\equiv b\;\left(\mathrm{mod.}\,\frac{m}{n}\right)\quad\text{stand for }an\equiv bn\;(\mathrm{mod.}\,m).
\]

It is now clear that
\[
e\equiv\varepsilon\;\left(\mathrm{mod.}\,\frac{p}{\varphi(\varepsilon)}\right);
\]
for in fact
\[
(e-\varepsilon)\,\varphi(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p),\quad\text{since}\quad(e-\varepsilon)\,\varphi(\varepsilon)=\operatorname{Nm}(e-\varepsilon)=\pi p.
\]
Next, if a complex number $f(\varepsilon)$ satisfies the congruence
\[
f(\varepsilon)\equiv 0\;\left(\mathrm{mod.}\,\frac{p}{\varphi(\varepsilon)}\right),
\]
the number $p$ must divide its norm. For from this congruence we infer that $f(\varepsilon).\varphi(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$ or $\operatorname{Nm}f(\varepsilon).\operatorname{Nm}\varphi(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p^\lambda)$, and since we have $\operatorname{Nm}\varphi(\varepsilon)=p^{\lambda-1}\pi^{\lambda-1}$, we get $\pi^{\lambda-1}\operatorname{Nm}f(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$ and, since $\pi$ is prime to $p$,
\[
\operatorname{Nm}f(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p).
\]
It follows from the congruence
\[
e\equiv\varepsilon\;\left(\mathrm{mod.}\,\frac{p}{\varphi(\varepsilon)}\right)
\]
that every complex number is congruent to a real number, namely
\[
f(\varepsilon)\equiv f(e)\;\left(\mathrm{mod.}\,\frac{p}{\varphi(\varepsilon)}\right),
\]
so it is clear that there are $p$ incongruent residues for this modulus, the numbers $0,1,2,\ldots p-1$. Indeed, there can clearly be no more, since every complex number is congruent to a real
\Folio{137}%
number and every real number to one of these numbers modulo $p$, and so also modulo $\dfrac{p}{\varphi(\varepsilon)}$. But if two of these numbers were congruent to each other, their difference would be congruent to zero. If we denote this difference by the letter $d$, we would have $d.\varphi(\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$, hence $d^\lambda.\operatorname{Nm}\varphi(\varepsilon)=d^\lambda.\pi^{\lambda-1}.p^{\lambda-1}\equiv 0\;(\mathrm{mod.}\,p^\lambda)$, hence $d^\lambda.\pi^{\lambda-1}\equiv 0\;(\mathrm{mod.}\,p)$, which is impossible since $\pi$ is prime to $p$ and $d<p$.

Now take a number $k$ such that $k^\lambda\leqq p<(k+1)^\lambda$ and consider all the complex numbers of the form $c+c_1\varepsilon+\cdots+c_{\lambda-1}\varepsilon^{\lambda-1}$ in which the coefficients $c$ take the values $0,1,2,\ldots k$. There will be $(k+1)^\lambda>p$ of these numbers, so two of them will certainly be congruent to each other modulo $\dfrac{p}{\varphi(\varepsilon)}$. Subtracting one from the other, we get a complex number $f(\varepsilon)$ whose coefficients all lie between $-k$ and $+k$ and whose norm contains the number $p$ as a factor, since the number itself is congruent to zero modulo $\dfrac{p}{\varphi(\varepsilon)}$. So let $\operatorname{Nm}f(\varepsilon)=np$.

Now if we use the letter $M_\lambda$ for the greatest value of the expression
\[
\operatorname{Nm}(x+x_1\varepsilon+\cdots+x_{\lambda-1}\varepsilon^{\lambda-1})
\]
on condition that the quantities $x$ all lie between $-1$ and $+1$, we get
\[
\frac{np}{k^\lambda}=\operatorname{Nm}\frac{f(\varepsilon)}{k},\quad\text{and hence}\quad\frac{np}{k^\lambda}<M_\lambda
\]
or
\[
np<M_\lambda\,k^\lambda<M_\lambda p,\quad\text{so finally}\quad n<M_\lambda.
\]

This gives us the following theorem of great importance. Given any number $p$ that satisfies the condition $p^\mu\equiv 1\;(\mathrm{mod.}\,\nu)$, we can always find a number $n$ smaller than a certain finite quantity independent of $p$ and such that we can resolve the product $np$ into $\lambda$ conjugate complex factors. This theorem corresponds to the fundamental theorem in the theory of quadratic forms according to which the number of reduced forms is finite. We must also observe that this procedure cannot be applied to those prime numbers $p$ that divide the numbers $\operatorname{Nm}(\varepsilon-\varepsilon_r)$, so there are only finitely many such primes. --- Further, once we have determined the quantity $M$, we can use this theorem to find the smallest possible number of values of $n$ we need if, for every prime number $p$ with the property just mentioned, one of the products $np$ is to be the norm of a complex number.

Suppose we want, for certain numbers $\nu$ and for every divisor $\lambda$ of $\nu-1$, to resolve all the prime numbers that are residues of $\lambda$\textsuperscript{th} powers modulo $\nu$ into $\lambda$ complex
\Folio{138}%
factors\footnote{We may also put this by saying that for these numbers $\nu$ all prime numbers of the forms $k\nu+g^\lambda$ can be resolved into $\lambda$ conjugate complex factors. A moment's thought shows that this is equivalent to our assertion.}. All we need is for the prime numbers that are residues of a $\lambda$\textsuperscript{th} power modulo $\nu$ and smaller than the quantities $M_\lambda$ in question to split into $\lambda$ conjugate complex factors\footnote{We must add that the prime numbers that divide the numbers $\operatorname{Nm}(\varepsilon-\varepsilon_r)$ must each be investigated separately.}. --- For let $\lambda$ be a divisor of $\nu-1$ and let $d$ denote any divisor of $\lambda$ except $\lambda$ itself. We have to prove that any prime number that is a residue of a $\lambda$\textsuperscript{th} power can be resolved into $\lambda$ complex factors, provided this holds for the prime numbers $p$ smaller than $M_\lambda$ and, further, all prime numbers that are residues of $d$\textsuperscript{th} powers can be split into $d$ complex factors. For we can represent $np$ as a norm, and the prime factors of $n$ are either residues of $d$\textsuperscript{th} powers or residues of a $\lambda$\textsuperscript{th} power, and are $\leqq n<M_\lambda$, so they can be split into complex factors. In view of the theorem of \S~3, 2, this clearly proves our assertion. Now if we first take for $\lambda$ the prime factors of $\nu-1$, the condition on the divisors of $\lambda$ drops out. All that remains is for the prime numbers that are residues of a $\lambda$\textsuperscript{th} power and smaller than the quantity $M_\lambda$ to split into $\lambda$ complex factors. Passing next to those divisors $\lambda$ that consist of just two prime numbers, we clearly need only add a similar condition. And as we go on in just the same way to the divisors of $\nu-1$ made up of more prime factors, we evidently arrive at last at the condition stated above. --- Thus, to give just one example, if we put $\nu=5$, the simplest methods already give $M_4=49$ for the number $\nu-1=4$. Now the three prime numbers of the form $5n+1$ smaller than $M$, namely $11$, $31$, $41$, can be split into four conjugate complex factors formed from fifth roots of unity\footnote{See the dissertation of the distinguished \emph{Kummer}, p.~21.}. Next, for the divisor $\lambda=2$, all prime numbers that are quadratic residues of $5$ can be resolved into two complex factors $(a+a_1\varepsilon).(a+a_1\varepsilon_1)$. We can either derive this by the very same method or prove it from the theory of forms of the second degree. For
\[
(a+a_1\varepsilon)(a+a_1\varepsilon_1)=(a+a_1\omega+a_1\omega^{-1}).(a+a_1\omega^2+a_1\omega^{-2})=a^2-aa_1-a_1^2.
\]
We infer, then, that every prime number of the form $5n+1$ can be split into four and every prime number of the form $5n-1$ into two conjugate complex factors formed from fifth roots of unity.

\Unit{la7}
\Folio{139}%

\begin{center}
{\bfseries \S\ 7.}
\end{center}

As we now turn to composite numbers $\nu$, we observe that to spare ourselves repetition we shall generally refer the reader to the methods given for prime numbers, since with few exceptions they apply in full to what follows.

Let $\nu=a^\alpha.b^\beta.c^\gamma\ldots$ be a composite number, where $a,b,c,\ldots$ denote distinct prime numbers, and let $\omega$ be a primitive root of the equation $x^\nu=1$. Familiar methods show that this very root is a root of the equation
\[
f(x)=\frac{(x^\nu-1)(x^{\frac{\nu}{ab}}-1)(x^{\frac{\nu}{ac}}-1)\ldots}{(x^{\frac{\nu}{a}}-1)(x^{\frac{\nu}{b}}-1)(x^{\frac{\nu}{c}}-1)\ldots}=0
\]
which is of the $\varphi(\nu)$\textsuperscript{th} degree\footnote{$\varphi(\nu)$ counts the numbers prime to $\nu$ and smaller than it.} and embraces all the primitive $\nu$\textsuperscript{th} roots of unity. We omit the proof here that this equation is irreducible, or that no equation of lower degree with integral coefficients can have some of the roots $\omega$ as its roots\footnote{I shall shortly publish the proof in question.}, since the limits of this little book leave us no room to give it here. It follows from this property of the equation that any polynomial in $\omega$ that vanishes for certain values of $\omega$ is zero for all the remaining values as well. If this were otherwise, the greatest common factor of this function and the function $f(x)$, itself also a polynomial, would nevertheless have only those particular roots $\omega$ and would be a factor of the function $f(x)$, which is impossible. --- Now denote the primitive roots of the numbers $a^\alpha,b^\beta,\ldots$ by the letters $g,h,\ldots$ in that order, and next put $\dfrac{\nu}{a^\alpha}=a'$, $\dfrac{\nu}{b^\beta}=b'$, $\ldots$. Then, as we know, the form
\[
a'g^m+b'h^n+\cdots
\]
gives a system of numbers prime to $\nu$ and incongruent to each other if we give $m,n,\ldots$ in turn the successive values $1,2,\ldots a^{\alpha-1}(a-1)$, $1,2,\ldots b^{\beta-1}(b-1)$, etc. --- Now let $\lambda$ be any divisor of $a^{\alpha-1}(a-1)$ that is a multiple of $a^{\alpha-1}$, let $\lambda'$ be a divisor of $b^{\beta-1}(b-1)$ that is a multiple of $b^{\beta-1}$, etc., so that we have
\[
\lambda\mu=a^{\alpha-1}(a-1),\quad\lambda'\mu'=b^{\beta-1}(b-1),\quad\ldots,
\]
\Folio{140}%
and put
\[
\varepsilon_{k,k',\ldots}=\sum_{m=0}^{m=\mu-1}\sum_{n=0}^{n=\mu'-1}\ldots\omega^{a'g^{m\lambda+k}+b'h^{n\lambda'+k'}+\cdots}
\]
or
\[
\varepsilon_{k,k',\ldots}=\sum_m\omega^{a'g^{m\lambda+k}}.\sum_n\omega^{b'h^{n\lambda'+k'}}\ldots,
\]
These expressions play the part of the periods for prime numbers $\nu$. --- The number of terms in such an expression will be $\mu.\mu'.\mu''\ldots$, the number of distinct periods $\varepsilon$ will be $\lambda.\lambda'.\lambda''\ldots$, since the quantities $k,k',\ldots$ can take the values $0,1,2,\ldots\lambda-1$, $0,1,2,\ldots\lambda'-1$, etc., respectively.

The product $\prod(x-\varepsilon)$, where the symbol $\prod$ must extend over all the values of $\varepsilon$, is clearly a symmetric function of the roots $\omega$, so the coefficients of the powers of $x$ are integers. --- By means of the equation $\prod(x-\varepsilon)=0$, which is of degree $\lambda.\lambda'.\lambda''\ldots$, we can express any power of $\varepsilon$ of degree $\geqq\lambda\lambda'\lambda''\ldots$ in terms of lower powers.

Two periods $\varepsilon$ with different indices cannot be equal.

For in the first place, the equation $\varepsilon_{0,0,\ldots}=\varepsilon_{k,k',k'',\ldots}$ would imply an equation of the form $\varepsilon_{0,0,\ldots}=\varepsilon_{k,mk',nk'',\ldots}$\footnote{Namely, by changing $\omega$ itself, as we may do according to what we said above.}, where $m,n,\ldots$ denote arbitrary integers. Now putting $m=b^{\beta-1}(b-1)$, $n=c^{\gamma-1}(c-1)$, etc., we get $\varepsilon_{0,0,0,\ldots}=\varepsilon_{k,0,0,\ldots}$ or, if we use the second definition of the $\varepsilon$ and cancel the factors common to the two sides,
\[
\sum\omega^{a'g^{m\lambda}}=\sum\omega^{a'g^{m\lambda+k}},
\]
and since $\omega^{a'}$ is a primitive root of the equation $x^{a^\alpha}=1$, it suffices to prove the theorem for the roots of unity whose orders are powers of prime numbers. For this purpose, to save writing, we use the symbol $\varepsilon_k$ for the expression $\sum\omega^{a'g^{m\lambda+k}}$ and the letter $\omega$ for the primitive $a^{\alpha}$\textsuperscript{th} root of unity itself. Finally put $a^{\alpha-1}(a-1)=\mathfrak{a}$, so that we have $\varepsilon_k=\sum\omega^{g^{m\lambda+k}}$. Now from the equation $\varepsilon_0=\varepsilon_k$ we infer $\varepsilon_1=\varepsilon_{k+1}$, $\varepsilon_2=\varepsilon_{k+2}$, etc., and hence
\[
\mathrm{I.}\quad
\varepsilon+\varrho\,\varepsilon_1+\varrho^2\,\varepsilon_2+\cdots+\varrho^{\lambda-1}\varepsilon_{\lambda-1}
=\varepsilon_k+\varrho\,\varepsilon_{k+1}+\varrho^2\,\varepsilon_{k+2}+\cdots+\varrho^{\lambda-1}\varepsilon_{k+\lambda-1},
\]
where $\varrho$ is any root of the equation $x^{\mathfrak{a}}=1$. Putting
\[
\omega+\varrho\,\omega^g+\varrho^2\omega^{g^2}+\cdots+\varrho^{\mathfrak{a}-1}\omega^{g^{\mathfrak{a}-1}}=(\varrho,\omega)
\]
we get by I, for any value of $\varrho$ that is a root of the equation $x^\lambda=1$,
\[
(\varrho,\omega)=(\varrho,\omega^{g^k})=(\varrho,\omega).\varrho^{-k},\quad\text{whence}\quad(\varrho,\omega)\,(1-\varrho^{-k})=0,
\]
\Folio{141}%
and let us now prove that this certainly cannot happen for primitive roots $\varrho$ of the equation $x^\lambda=1$. For these, $1-\varrho^{-k}$ cannot vanish, since $k<\lambda$. Further, $(\varrho,\omega)$ does not vanish, for we can show\footnote{We omit a fuller discussion of this.} that the product $(\varrho,\omega)(\varrho^{-1},\omega)=\pm a^\alpha$ unless $\varrho^{a^{\alpha-2}(a-1)}=1$. And since we have assumed that $\lambda$ is a multiple of $a^{\alpha-1}$ and that $\varrho$ is a primitive root of the equation $x^\lambda=1$, we readily see that the root $\varrho$ cannot satisfy the equation $\varrho^{a^{\alpha-2}(a-1)}=1$ and hence that the quantity $(\varrho,\omega)$ does not vanish.

If $A,A_1,\ldots$ are real integers, an expression of the form
\postdisplaypenalty=10000\relax
\[
A+A_1\varepsilon+A_2\varepsilon^2+\cdots+A_{L-1}\varepsilon^{L-1}=f(\varepsilon)\mbox{\footnotemark}
\]
\postdisplaypenalty=0\relax \footnotetext{We have put $L=\lambda.\lambda'.\lambda''\ldots$}
will be called a complex number.

From the equation $f(\varepsilon)=0$ we infer that $f(\varepsilon_k)=0$, since $f(\varepsilon)$ is a polynomial in the roots $\omega$. --- Next we infer from the relation $f(\varepsilon)=0$ that $A=A_1=A_2=\cdots=0$. For since $f(x)$ vanishes for all the periods $\varepsilon$, that is, for $L$ values of $x$ (which we proved above to be distinct), and yet is only of the $L-1$\textsuperscript{th} degree, its coefficients must vanish. Hence the following theorems are plain. When two complex numbers are equal, their corresponding conjugates are equal, and so are their corresponding coefficients.

Every period $\varepsilon_{k,k',k'',\ldots}$ can be represented as a polynomial in a single period, with rational coefficients. To prove this we must first take $\nu$ to be a power of a prime number $(\nu=a^\alpha)$. Now let the letter $\omega$ denote a primitive root of the equation $x^{a^\alpha}=1$ and put
\[
\omega^{g^k}+\omega^{g^{\lambda+k}}+\cdots+\omega^{g^{(\mu-1)\lambda+k}}=\varepsilon_k=\varepsilon(\omega^{g^k}),
\]
finally, let $\lambda=a^{\alpha-1}.d$ and $d.\mu=a-1$. --- Since the root $\omega$ satisfies the equation
\[
1+\omega^{a^{\alpha-1}}+\omega^{2a^{\alpha-1}}+\cdots+\omega^{(a-1)a^{\alpha-1}}=0
\]
and hence
\[
\omega^r+\omega^{r+a^{\alpha-1}}+\omega^{r+2a^{\alpha-1}}+\cdots+\omega^{r+(a-1)a^{\alpha-1}}=0,
\]
we have the equations
\[
\varepsilon(\omega^r)+\varepsilon(\omega^{a^{\alpha-1}+r})+\cdots+\varepsilon(\omega^{(a-1)a^{\alpha-1}+r})=0,
\]
in which the number $r$ can take the values $1,2,\ldots a^{\alpha-1}-1$. But these equations coincide in groups of $\mu$, so the number of distinct
\Folio{142}%
equations is $\dfrac{a^{\alpha-1}-1}{\mu}+1$ if we add the one for $r=0$, namely
\[
\mu+\varepsilon(\omega^{a^{\alpha-1}})+\cdots+\varepsilon(\omega^{(a-1)a^{\alpha-1}})=0.
\]

The total number of distinct expressions $\varepsilon(\omega^r)$ is $\dfrac{a^\alpha-1}{\mu}$, but by these equations we can express $\dfrac{a^{\alpha-1}-1}{\mu}+1$ of them linearly in terms of the rest, so that only $\dfrac{a^\alpha-a^{\alpha-1}}{\mu}-1$ or $\lambda-1$ remain. Now it is easy to see that we can represent any power of $\varepsilon(\omega^{g^k})$ as a linear function of \emph{all} the expressions $\varepsilon(\omega^r)$ and hence as a linear function of some $(\lambda-1)$ of the quantities $\varepsilon(\omega^r)$. So suppose we have represented the powers $\varepsilon_k^2,\varepsilon_k^3,\ldots\varepsilon_k^{\lambda-1}$ in terms of $\lambda-1$ expressions $\varepsilon(\omega^r)$, among them $\varepsilon_k$ and $\varepsilon(\omega^n)$. Eliminating the remaining $\lambda-3$ quantities $\varepsilon(\omega^r)$ from these $\lambda-2$ equations will leave an equation of the form
\[
A+A_1\varepsilon_k+A_2\varepsilon_k^2+\cdots+A_{\lambda-1}\varepsilon_k^{\lambda-1}=B\varepsilon(\omega^n),
\]
where the coefficients $A$ certainly cannot all vanish. That the coefficient $B$ cannot vanish, and hence that the solution is genuine, is clear from the fact that a polynomial of the $(\lambda-1)$\textsuperscript{th} degree in the period $\varepsilon_k$ cannot vanish unless the coefficients themselves are zero\footnote{This follows by the method given above (p.~19).}.

If now we take $\nu$ to be any composite number and put
\[
\sum\omega^{a'g^{m\lambda+k}}=\varepsilon_k,\qquad\sum\omega^{b'h^{n\lambda+k'}}=\varepsilon'_{k'},\quad\text{etc.}
\]
and hence, by our definition, $\varepsilon_{k,k',\ldots}=\varepsilon_k.\varepsilon'_{k'}\ldots$, we know that we can express this product as a product of rational functions of $\varepsilon,\varepsilon',\varepsilon'',\ldots$. It remains, then, to prove that we can represent any product $\varepsilon^i.\varepsilon'^{i'}\ldots$ in terms of the powers $(\varepsilon.\varepsilon'.\varepsilon''\ldots)$, $(\varepsilon.\varepsilon'.\varepsilon''\ldots)^2$, $\ldots$ $(\varepsilon.\varepsilon'.\varepsilon''\ldots)^{L-1}$. Now since we can express any $i$\textsuperscript{th} power of $\varepsilon$ in terms of its first power, its second, and so on up to its $(\lambda-1)$\textsuperscript{th}, we can represent those $L-1$ powers of the quantity $(\varepsilon.\varepsilon'.\varepsilon''\ldots)$ in terms of the various products $\varepsilon^i.\varepsilon'^{i'}\ldots$ in which $i<\lambda$, $i'<\lambda'$, $\ldots$, and of which there are thus $\lambda.\lambda'.\lambda''\ldots=L$. Or if we leave out the product $\varepsilon^0.\varepsilon'^{0}\ldots=1$, there remain $L-1$ products in terms of which we have expressed the powers $(\varepsilon.\varepsilon'\ldots)^2$, $(\varepsilon.\varepsilon'\ldots)^3$, $\ldots$. If from these $L-2$ equations we eliminate all the products except $\varepsilon.\varepsilon'.\varepsilon''\ldots$ and some particular $\varepsilon^i.\varepsilon'^{i'}\ldots$, thus eliminating $L-3$ of them, we get an equation of the form
\[
A+A_1(\varepsilon.\varepsilon'\ldots)+A_2(\varepsilon.\varepsilon'\ldots)^2+\cdots+A_{L-1}(\varepsilon.\varepsilon'\ldots)^{L-1}=B\varepsilon^i.\varepsilon'^{i'}\ldots,
\]
\Folio{143}%
in which the coefficients $A$ certainly cannot all vanish. Hence the coefficient $B$ clearly does not vanish, since a function of the period $\varepsilon$ of the $L-1$\textsuperscript{th} degree cannot vanish unless all its coefficients vanish (see above, p.~19).

What we have said makes it clear enough that we can bring any product of complex numbers back to the form
\[
A+A_1\varepsilon+A_2\varepsilon^2+\cdots+A_{L-1}\varepsilon^{L-1}
\]
and that it is therefore itself a complex number.

The product of all the conjugate numbers is called the norm and is denoted as above by $\operatorname{Nm}f(\varepsilon)$.

Now for prime numbers $\nu$ the distinguished \emph{Kummer} proved that the congruence $\operatorname{Nm}(x-\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$ of the $\lambda$\textsuperscript{th} degree has $\lambda$ roots, both when the prime number $p$ satisfies the condition $p^\mu\equiv 1\;(\mathrm{mod.}\,\nu)$ and when $p=\nu$ (see \S~2). By the same method we can prove the corresponding result when $\nu$ is composite, namely, that the congruence $\operatorname{Nm}(x-\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$ of degree $\lambda\lambda'\lambda''\ldots$ has that many real roots if we suppose $p$ to be a number such that $p^\mu\equiv 1\;(\mathrm{mod.}\,a^\alpha)$, $p^{\mu'}\equiv 1\;(\mathrm{mod.}\,b^\beta)$, $\ldots$, or even if we take one of the prime factors of $\nu$ itself, for example $p=a$, provided $a^{\mu'}\equiv 1\;(\mathrm{mod.}\,b^\beta)$, etc.\footnote{This also follows from a general theorem given by the distinguished \emph{Schönemann} (\emph{Crelle}s Journal, vol.~19, p.~293).}.

For prime numbers $p$ that satisfy only the congruences
\[
p^{a^k.\delta}\equiv 1\;(\mathrm{mod.}\,a^\alpha),\quad p^{b^{k'}.\delta'}\equiv 1\;(\mathrm{mod.}\,b^\beta),\quad\ldots,
\]
where $\delta,\delta'\ldots$ are divisors of the numbers $a-1,b-1,\ldots$ and all or some of the numbers $k,k',\ldots$ are $>0$, we shall have $\operatorname{Nm}(x-\varepsilon)\equiv 0\;(\mathrm{mod.}\,p)$, where $\varepsilon$ denotes a period formed from primitive roots of the equation $z^{a^{\alpha-k}.b^{\beta-k'}\ldots}=1$, and there will be $\dfrac{\varphi(\nu)}{a^k.\delta.b^{k'}.\delta'\ldots}$ roots $x$ of this congruence.

With these preliminaries we can now prove almost without effort, for composite numbers $\nu$, the theorems corresponding to those given in sections 2--6 for prime numbers $\nu$.

\Unit{la8}
\Folio{144}%
\begin{center}
{\large\bfseries PART TWO.}
\end{center}

\begin{center}
{\bfseries \S\ 8.}
\end{center}

Giving the letters $\nu,\mu,\lambda,\omega,\varepsilon$ the same meaning as in \S~1 and again taking complex numbers of the form
\[
a\varepsilon+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}=f(\varepsilon)
\]
we call any such complex number whose norm is $\pm 1$ a complex unit.

Thus the study of complex units is the same as the study of certain forms of higher degree $F=1$. For the norm of the number
\[
a\varepsilon+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}
\]
is plainly a form of the $\lambda$\textsuperscript{th} degree in $\lambda$ indeterminates $a,a_1,\ldots a_{\lambda-1}$ and indeed with the prime number $\nu$ as its determinant, if I may call it that\footnote{Cf. \emph{Eisenstein}, „de formis cubicis etc.“ (\emph{Crelle}s Journal, vol.~28).}. That these equations $F=1$ play much the same part as Pell's equation is especially clear from the fact that when $\lambda=2$ and $\nu\equiv 1\;(\mathrm{mod.}\,4)$ we have
\[
\varepsilon=-\tfrac12+\tfrac12\sqrt{\nu},\quad\varepsilon_1=-\tfrac12-\tfrac12\sqrt{\nu},
\]
whence
\[
\operatorname{Nm}f(\varepsilon)=\tfrac14\bigl\{(a+a_1)^2-\nu(a-a_1)^2\bigr\}.
\]
First we note that the roots of unity $\omega$ themselves are called simple units, and we shall show that any complex unit can be made real by multiplying it by a simple unit. In this proof we shall follow almost exactly in the footsteps of the distinguished \emph{Kummer}\footnote{The dissertation of the distinguished \emph{Kummer}, \S~4.}.

Since we can also regard every function of the periods as a function of the roots themselves, put $f(\varepsilon)=\varphi(\omega)$ and let $\operatorname{Nm}f(\varepsilon)=1$, hence also $\operatorname{Nm}\varphi(\omega)=1$. Further let
\[
\frac{\varphi(\omega)}{\varphi(\omega^{-1})}=\psi(\omega),
\]
This number is clearly integral, for
\[
\psi(\omega)=\varphi(\omega)^2\varphi(\omega^2)\ldots\varphi(\omega^{\nu-2}).
\]
Now if we put
\[
\psi(\omega)=c+c_1\omega+c_2\omega^2+\cdots+c_{\nu-1}\omega^{\nu-1}
\]
\Folio{145}%
and add the equations
\[
\begin{aligned}
\psi(\omega).\psi(\omega^{-1})&=1,\quad\psi(\omega^2).\psi(\omega^{-2})=1,\quad\ldots\\
\psi(\omega^{\nu-1}).\psi(\omega^{-(\nu-1)})&=1
\end{aligned}
\]
we get
\postdisplaypenalty=10000\relax
\[
\nu\,(c^2+c_1^2+\cdots+c_{\nu-1}^2)-(c+c_1+\cdots+c_{\nu-1})^2=\nu-1\mbox{\footnotemark},
\]
\postdisplaypenalty=0\relax \footnotetext{Cf. what we set out on p.~4.}
hence
\[
c+c_1+\cdots+c_{\nu-1}\equiv\pm 1\;(\mathrm{mod.}\,\nu),
\]
so we can also take this sum of the coefficients equal to $\pm 1$. Thus we have
\[
c^2+c_1^2+\cdots+c_{\nu-1}^2=1,
\]
from which it follows that we must have $c_n=\pm 1$ and all the remaining numbers $c$ equal to zero. We have therefore found that
\[
\psi(\omega)=\frac{\varphi(\omega)}{\varphi(\omega^{-1})}=\pm\omega^n
\]
whence (since we can infer from the congruence $\varphi(\omega)\equiv\omega^n\varphi(\omega^{-1})\;(\mathrm{mod.}\,(1-\omega))$ that the sign $+$ holds)
\[
\varphi(\omega)=\omega^n.\varphi(\omega^{-1})
\]
and finally, putting $-n\equiv 2m\;(\mathrm{mod.}\,\nu)$,
\[
\omega^m\varphi(\omega)=\omega^{-m}\varphi(\omega^{-1}).
\]
This equation shows that by multiplying any unit $\varphi(\omega)$ by a certain simple unit we can arrange for it to stay the same when $\omega$ is changed into $\omega^{-1}$, that is, for it to become a function of $\omega+\omega^{-1},\ \omega^2+\omega^{-2},\ldots$ and so to be real. Thus, if we return to units of the form $f(\varepsilon)$, we may take the complex units to be functions of periods with an \emph{even} number of terms.

We shall now show that for any numbers $\nu$ and $\lambda$ there are infinitely many units, all distinct. For if we put
\[
\varphi(\omega)=\frac{(1-\omega^g)(1-\omega^{g^{\lambda+1}})\ldots(1-\omega^{g^{(\mu-1)\lambda+1}})}{(1-\omega)(1-\omega^{g^\lambda})\ldots(1-\omega^{g^{(\mu-1)\lambda}})}=\psi(\varepsilon)
\]
the norm of this expression is easily seen to be unity, since the numerator and denominator both have norm $\nu^\mu$. Next, the expression is clearly an integral complex number, since each individual factor $(1-\omega^{g^{k\lambda+1}})$ of the numerator is separately divisible by a certain factor $(1-\omega^{g^{k\lambda}})$ of the denominator, for $\dfrac{1-\omega^{g^{k\lambda+1}}}{1-\omega^{g^{k\lambda}}}=\dfrac{1-x^g}{1-x}$ if we put $\omega^{g^{k\lambda}}=x$. Finally, the expression is a function of the periods $\varepsilon$, since it remains unchanged when we replace
\Folio{146}%
the root $\omega$ by $\omega^{g^{k\lambda}}$. It is clear, then, that $\psi(\varepsilon)$ is an integral complex unit. --- It is also plain that the products
\[
\psi(\varepsilon)^n.\psi(\varepsilon_1)^{n_1}\ldots\psi(\varepsilon_{\lambda-1})^{n_{\lambda-1}},
\]
where $n_1,n_2,\ldots n_{\lambda-1}$ denote any integers whatever, are integral complex units, and we shall prove below that they are all distinct.

We note that every quantity $\psi(\varepsilon_k)$ is real and positive. For since we have assumed that $\mu$ is even, to each factor
\[
1-\omega^{g^{n\lambda+k+1}}\qquad\text{there corresponds the factor}\qquad 1-\omega^{-g^{n\lambda+k+1}}
\]
and when we multiply these two factors we get $2-2\cos v=4\sin^2\tfrac12 v$, where
\[
v=\frac{2}{\nu}.g^{n\lambda+k+1}.\pi.
\]
It is now clear that both the numerator and the denominator of $\psi(\varepsilon_k)$ are positive.

\Unit{la9}

\begin{center}
{\bfseries \S\ 9.}
\end{center}

Take the unit $\psi(\varepsilon)=c\varepsilon+c_1\varepsilon_1+\cdots+c_{\lambda-1}\varepsilon_{\lambda-1}$ that we have just proved to be real and positive, and put
\[
\mathrm{(I.)}\qquad\left\{\begin{aligned}
c\varepsilon+c_1\varepsilon_1+\cdots+c_{\lambda-1}\varepsilon_{\lambda-1}&=r_1,\\
c\varepsilon_1+c_1\varepsilon_2+\cdots+c_{\lambda-1}\varepsilon&=r_2,\\
\vdots\qquad\vdots\qquad\vdots&\quad\vdots\\
c\varepsilon_{\lambda-1}+c_1\varepsilon+\cdots+c_{\lambda-1}\varepsilon_{\lambda-2}&=r_\lambda.
\end{aligned}\right.
\]
Next let a unit $a\varepsilon+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}$ be given and similarly denote the absolute values of its conjugate factors by the letters $f_1,f_2,\ldots f_\lambda$ in turn. Now put
\[
\mathrm{(II.)}\qquad\left\{\begin{aligned}
f_1&=r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}},\\
f_2&=r_2^{n_1}.r_3^{n_2}\ldots r_\lambda^{n_{\lambda-1}},\\
f_3&=r_3^{n_1}.r_4^{n_2}\ldots r_1^{n_{\lambda-1}},\\
&\qquad\vdots\qquad\vdots\qquad\vdots\\
f_{\lambda-1}&=r_{\lambda-1}^{n_1}.r_\lambda^{n_2}\ldots r_{\lambda-3}^{n_{\lambda-1}},\\
f_\lambda&=r_\lambda^{n_1}.r_1^{n_2}\ldots r_{\lambda-2}^{n_{\lambda-1}}.
\end{aligned}\right.
\]
This is a system of $\lambda-1$ equations in $\lambda-1$ unknowns $n$, for if we multiply all the equations together, the condition $f_1 f_2\ldots f_\lambda=r_1 r_2\ldots r_\lambda=1$ gives us the identity $1=1$. It follows that we can deduce any one of these
\Folio{147}%
equations from the remaining $\lambda-1$. If in the system (II) we use logarithms in place of the numbers and denote the values of the natural logarithms by $\log f_k=\varphi_k$, $\log r_k=\varrho_k$, we get
\[
\mathrm{(III.)}\qquad\left\{\begin{aligned}
\varphi_1&=n_1\varrho_1+n_2\varrho_2+\cdots+n_{\lambda-1}\varrho_{\lambda-1},\\
\varphi_2&=n_1\varrho_2+n_2\varrho_3+\cdots+n_{\lambda-1}\varrho_\lambda,\\
\vdots&\qquad\vdots\qquad\vdots\qquad\vdots\\
\varphi_\lambda&=n_1\varrho_\lambda+n_2\varrho_1+\cdots+n_{\lambda-1}\varrho_{\lambda-2}.
\end{aligned}\right.
\]
Multiplying these equations in turn by $1,\alpha,\alpha^2,\ldots\alpha^{\lambda-1}$ (where $\alpha$ is any $\lambda$\textsuperscript{th} root of unity) and adding them, we get, by the same method we used in \S~1,
\[
\mathrm{(IV.)}\quad \varphi_1+\varphi_2\alpha+\cdots+\varphi_\lambda\alpha^{\lambda-1}=(n_1+n_2\alpha^{-1}+\cdots+n_{\lambda-1}\alpha^{-(\lambda-2)}).(\varrho_1+\varrho\,\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1}).
\]
Now if we put
\[
\begin{aligned}
\varphi_1+\varphi_2\alpha+\varphi_3\alpha^2+\cdots+\varphi_\lambda\alpha^{\lambda-1}&=\varphi(\alpha),\\
\varrho_1+\varrho_2\alpha+\varrho_3\alpha^2+\cdots+\varrho_\lambda\alpha^{\lambda-1}&=\varrho(\alpha)
\end{aligned}
\]
we have
\[
\varphi(\alpha)=\varrho(\alpha)(n_1+n_2\alpha^{-1}+\cdots+n_{\lambda-1}\alpha^{-(\lambda-2)}),
\]
hence
\[
\mathrm{(V.)}\quad\frac{\varphi(\alpha).\varrho(\alpha^2).\varrho(\alpha^3)\ldots\varrho(\alpha^{\lambda-1})}{\varrho(\alpha).\varrho(\alpha^2).\varrho(\alpha^3)\ldots\varrho(\alpha^{\lambda-1})}=n_1+n_2\alpha^{-1}+\cdots+n_{\lambda-1}\alpha^{-(\lambda-2)},
\]
and this equation gives the solution of the system (III). In fact, if for brevity we put
\[
\frac{\varphi(\alpha).\varrho(\alpha^2)\ldots\varrho(\alpha^{\lambda-1})}{\varrho(\alpha).\varrho(\alpha^2)\ldots\varrho(\alpha^{\lambda-1})}=\psi(\alpha)
\]
and let $\alpha$ denote a \emph{primitive} $\lambda$\textsuperscript{th} root of unity, equation (V) takes the place of the equations
\[
\psi(\alpha^k)=n_1+n_2\,\alpha^{-k}+\cdots+n_{\lambda-1}\alpha^{-k(\lambda-2)}
\quad(k=1,2,\ldots\lambda-1).
\]
From this we infer (as on p.~4) that
\[
\alpha^k\psi(\alpha)+\alpha^{2k}\psi(\alpha^2)+\cdots+\alpha^{(\lambda-1)k}\psi(\alpha^{\lambda-1})=\lambda n_{k+1}-(n_1+n_2+\cdots+n_{\lambda-1})
\]
for the values $k=0,1,\ldots\lambda-2$ and
\[
\alpha^{\lambda-1}\psi(\alpha)+\alpha^{2(\lambda-1)}\psi(\alpha^2)+\cdots+\alpha^{(\lambda-1)^2}\psi(\alpha^{\lambda-1})=-(n_1+n_2+\cdots+n_{\lambda-1}),
\]
and so finally
\[
\mathrm{(VI.)}\quad\lambda n_{k+1}=(\alpha^k-\alpha^{-1})\,\psi(\alpha)+(\alpha^{2k}-\alpha^{-2})\,\psi(\alpha^2)+\cdots+(\alpha^{(\lambda-1)k}-\alpha)\,\psi(\alpha^{\lambda-1}),
\]
and this equation does indeed express any $n$ in terms of the quantities $\varrho$ and $\varphi$.

But we must also show that the determinant of the system (III) does not vanish. This determinant is the denominator of the left side of equation (V),
\Folio{148}%
namely the product
\[
\varrho(\alpha).\varrho(\alpha^2)\ldots\varrho(\alpha^{\lambda-1})
\]
where $\alpha$ denotes a primitive root. We must therefore prove that no factor of this product vanishes, or that the quantity
\[
\varrho_1+\varrho_2\alpha+\varrho_3\alpha^2+\cdots+\varrho_\lambda\alpha^{\lambda-1}
\quad\text{i.e.}\quad\sum_{k=0}^{k=\lambda-1}\varrho_{k+1}\alpha^k
\]
is different from zero for every $\lambda$\textsuperscript{th} root of unity except unity itself. --- Now if we substitute the value of $\varrho_{k+1}$, namely
\[
\varrho_{k+1}=\log r_{k+1}=\log\frac{(1-\omega^{g^{k+1}})(1-\omega^{g^{k+1+\lambda}})\ldots(1-\omega^{g^{k+1+(\mu-1)\lambda}})}{(1-\omega^{g^k})(1-\omega^{g^{k+\lambda}})\ldots(1-\omega^{g^{k+(\mu-1)\lambda}})}
\]
or
\[
\begin{aligned}
\varrho_{k+1}={}&\log(1-\omega^{g^{k+1}})+\log(1-\omega^{g^{k+1+\lambda}})+\cdots+\log(1-\omega^{g^{k+1+(\mu-1)\lambda}})\\
&-\log(1-\omega^{g^k})-\log(1-\omega^{g^{k+\lambda}})-\cdots-\log(1-\omega^{g^{k+(\mu-1)\lambda}})
\end{aligned}
\]
then $\varrho(\alpha)$ or $\sum\varrho_{k+1}\alpha^k$ becomes
\[
\left\{\begin{aligned}{}
&\sum_{0}^{\lambda-1}\{\log(1-\omega^{g^{k+1}})+\log(1-\omega^{g^{k+1+\lambda}})+\cdots+\log(1-\omega^{g^{k+1+(\mu-1)\lambda}})\}\,\alpha^k\\
-&\sum_{0}^{\lambda-1}\{\log(1-\omega^{g^k})+\log(1-\omega^{g^{k+\lambda}})+\cdots+\log(1-\omega^{g^{k+(\mu-1)\lambda}})\}\,\alpha^k
\end{aligned}\right.
\]
or
\[
\sum_{k=0}^{k=\mu\lambda-1}\alpha^k.\log(1-\omega^{g^{k+1}})-\sum_{k=0}^{k=\mu\lambda-1}\alpha^k.\log(1-\omega^{g^k}),
\]
since, of course, we have the equation $\alpha^{k+s\lambda}=\alpha^k$.

Now since
\[
-\log(1-\omega^{g^k})=\frac{\omega^{g^k}}{1}+\frac{\omega^{2g^k}}{2}+\frac{\omega^{3g^k}}{3}+\cdots,
\]
we have
\[
-\sum_0^{\mu\lambda-1}\alpha^k\log(1-\omega^{g^k})=\sum_n\sum_{k=0}^{k=\mu\lambda-1}\alpha^k.\frac{\omega^{ng^k}}{n},
\]
where in the summation $n$ denotes all positive integers prime to the number $\nu$. For when $n=r\nu$ we have
\[
\omega^{ng^k}=1\quad\text{and}\quad\sum_0^{\mu\lambda-1}\frac{\alpha^k}{n}=\frac1n(1+\alpha+\alpha^2+\cdots+\alpha^{\mu\lambda-1})=0.
\]

Now in the notation of the distinguished \emph{Jacobi} the expression
\[
\sum_n\sum_0^{\mu\lambda-1}\alpha^k.\frac{\omega^{ng^k}}{n}\quad\text{becomes}\quad\sum_n\frac{1}{n}(\alpha,\omega^n),
\]
where
\[
(\alpha,\omega)=\omega+\alpha\,\omega^g+\alpha^2\,\omega^{g^2}+\cdots+\alpha^{\nu-2}\,\omega^{g^{\nu-2}},
\]
\Folio{149}%
and if we apply the relation $(\alpha,\omega^n)=\alpha^{-\mathrm{Ind.}n}(\alpha,\omega)$ we get
\[
-\sum\alpha^k.\log(1-\omega^{g^k})=(\alpha,\omega)\sum\frac{\alpha^{-\mathrm{Ind.}n}}{n}
\]
and on changing $\omega$ to $\omega^g$
\[
\sum\alpha^k.\log(1-\omega^{g^{k+1}})=-(\alpha,\omega^g)\sum\frac{\alpha^{-\mathrm{Ind.}n}}{n}
\]
that is,
\[
\sum\alpha^k.\log(1-\omega^{g^{k+1}})=-\alpha^{-1}(\alpha,\omega).\sum\frac{\alpha^{-\mathrm{Ind.}n}}{n}.
\]
Thus finally we have
\[
\varrho(\alpha)=(1-\alpha^{-1})(\alpha,\omega)\sum_n\frac{\alpha^{-\mathrm{Ind.}n}}{n}.
\]

Now neither the factor $(\alpha,\omega)$ nor $(1-\alpha^{-1})$ can vanish. For the first assertion is clear from the equation $(\alpha,\omega)(\alpha^{-1},\omega)=\pm\nu$, the second from our assumption that $\alpha$ differs from unity. It remains, then, to prove that the factor $\sum\dfrac{\alpha^{-\mathrm{Ind.}n}}{n}$ does not vanish. If it did, $\sum\dfrac{\alpha^{+\mathrm{Ind.}n}}{n}$ would also have to vanish. But the distinguished \emph{Lejeune-Dirichlet}, in his celebrated memoir, „de progressione arithmetica infinita“ etc. (\S~4 and~5), proved by those remarkable methods of his that this is impossible for any $\alpha$ that is a root of the equation $x^{\nu-1}=1$, and so also for any $\lambda$\textsuperscript{th} root of unity $\alpha$.

\Unit{la10}

\begin{center}
{\bfseries \S\ 10.}
\end{center}

If we separate out the largest possible integers from the values of the quantities $n$ determined by equation IV of \S~9, so that $n_1=E_1+\delta_1$, $n_2=E_2+\delta_2$, $\ldots$, taking the quantities $\delta$ between $0$ and $1$, equations II of \S~9 become
\[
\mathrm{(I.)}\quad f_1=r_1^{E_1}.r_2^{E_2}\ldots r_{\lambda-1}^{E_{\lambda-1}}.r_1^{\delta_1}r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}\quad\text{etc.}
\]
It follows from these equations, since both $f_1$ and $r_1^{E_1}.r_2^{E_2}\ldots r_{\lambda-1}^{E_{\lambda-1}}$ are integral complex units, that the other factor on the right, $r_1^{\delta_1}.r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}$, must also be an integral complex unit. Put, then,
\[
\mathrm{(II.)}\qquad\left\{\begin{aligned}
r_1^{\delta_1}r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}&=F_1=A\varepsilon+A_1\varepsilon_1+\cdots+A_{\lambda-1}\varepsilon_{\lambda-1},\\
r_2^{\delta_1}r_3^{\delta_2}\ldots r_\lambda^{\delta_{\lambda-1}}&=F_2=A\varepsilon_1+A_1\varepsilon_2+\cdots+A_{\lambda-1}\varepsilon,\\
&\vdots\qquad\qquad\vdots\qquad\qquad\vdots\\
r_\lambda^{\delta_1}r_1^{\delta_2}\ldots r_{\lambda-2}^{\delta_{\lambda-1}}&=F_\lambda=A\varepsilon_{\lambda-1}+A_1\varepsilon+\cdots+A_{\lambda-1}\varepsilon_{\lambda-2}
\end{aligned}\right.
\]
where $A,A_1,\ldots$ denote integers. Having done so, we get from equations
\Folio{150}%
VII of \S~1 the following equations as the solution of the system of equations II
\[
\mathrm{(III.)}\quad\left\{\begin{aligned}
-\nu.A&=F_1(\mu-\varepsilon)+F_2(\mu-\varepsilon_1)+\cdots+F_\lambda(\mu-\varepsilon_{\lambda-1}),\\
-\nu.A_1&=F_1(\mu-\varepsilon_1)+F_2(\mu-\varepsilon_2)+\cdots+F_\lambda(\mu-\varepsilon),\\
&\quad\vdots\qquad\vdots\qquad\vdots\qquad\vdots\\
-\nu.A_{\lambda-1}&=F_1(\mu-\varepsilon_{\lambda-1})+F_2(\mu-\varepsilon)+\cdots+F_\lambda(\mu-\varepsilon_{\lambda-2}).
\end{aligned}\right.
\]

It is easy to see that the periods $\varepsilon$ are less than $\mu$, which we used to denote the number of terms in a period. For every period $\varepsilon$ (putting $\tfrac12\mu=\mathfrak{m}$) is of the form
\[
\omega^{k_1}+\omega^{-k_1}+\omega^{k_2}+\omega^{-k_2}+\cdots+\omega^{k_{\mathfrak{m}}}+\omega^{-k_{\mathfrak{m}}}
\]
and thus of the form
\[
2.\left\{\cos\frac{2k_1\pi}{\nu}+\cos\frac{2k_2\pi}{\nu}+\cdots+\cos\frac{2k_{\mathfrak{m}}\pi}{\nu}\right\},
\]
and plainly the sum of these cosines is less than their number $\tfrac12\mu$.

Next we can infer from equations II and the conditions imposed there on the quantities $\delta$ that the absolute values of the quantities $F$ cannot exceed certain bounds $\mathfrak{F}_1,\mathfrak{F}_2,\ldots$. It follows that the quantities $-\nu A,-\nu A_1,\ldots$ also lie within certain bounds. In fact, since the quantities $\mu-\varepsilon$ are positive,
\[
\begin{aligned}
\mathfrak{F}_1(\mu-\varepsilon_k)+\mathfrak{F}_2(\mu-\varepsilon_{k+1})+\cdots+\mathfrak{F}_\lambda(\mu-\varepsilon_{k-1})&>-\nu A_k,\\
-\mathfrak{F}_1(\mu-\varepsilon_k)-\mathfrak{F}_2(\mu-\varepsilon_{k+1})-\cdots-\mathfrak{F}_\lambda(\mu-\varepsilon_{k-1})&<-\nu A_k,
\end{aligned}
\]
or
\[
\frac1\nu\,\{\mathfrak{F}_1(\mu-\varepsilon_k)+\cdots+\mathfrak{F}_\lambda(\mu-\varepsilon_{k-1})\}>A_k>-\frac1\nu\,\{\mathfrak{F}_1(\mu-\varepsilon_k)+\cdots+\mathfrak{F}_\lambda(\mu-\varepsilon_{k-1})\}.
\]
But since $A_k$ must be an integer, there can clearly be only finitely many numbers $A,A_1,\ldots$ and so also only finitely many units $F$ of the form we took in II

Comparing these results with equation I, we see that any unit $f$ can be expressed in terms of integral powers of the conjugate units $r_1,r_2,\ldots r_{\lambda-1}$ and a certain finite number of units. That is, all units are of the form
\[
F.r_1^{k_1}.r_2^{k_2}\ldots r_{\lambda-1}^{k_{\lambda-1}}
\]
where $k_1,k_2,\ldots$ denote integers and $F$ a unit chosen from a finite number of units. Or finally, there are only finitely many fundamental units whose integral powers suffice to represent every unit.

\Unit{la11}
\Folio{151}%

\begin{center}\textbf{\S~11.}\end{center}

We shall now examine more closely the bounds on the integers $A$, $A_1$, $\ldots$, to save some of the work of finding the fundamental units. To this end let us investigate the expression for $-\nu A_k$ (\S~10, III)
\[
\text{(I.)}\qquad F_1(\mu-\varepsilon_k)+F_2(\mu-\varepsilon_{k+1})+\cdots+F_\lambda(\mu-\varepsilon_{k-1}),
\]
where
\[
F_n=r_n^{\delta_1}.r_{n+1}^{\delta_2}\ldots r_{n-2}^{\delta_{\lambda-1}},
\]
and consider it as a function of the quantities $\delta$. The derivatives of this function I with respect to the quantities $\delta_1$, $\delta_2$, $\ldots$ are
\[
\text{(II.)}\quad \left\{\begin{array}{@{}l@{}l@{}l@{}l@{}}
F_1(\mu-\varepsilon_k)\varrho_1&{}+F_2(\mu-\varepsilon_{k+1})\varrho_2&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_\lambda,\\
F_1(\mu-\varepsilon_k)\varrho_2&{}+F_2(\mu-\varepsilon_{k+1})\varrho_3&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_1,\\
\hfil\vdots\hfil&\hfil\vdots\hfil&&\hfil\vdots\hfil,\\
F_1(\mu-\varepsilon_k)\varrho_{\lambda-1}&{}+F_2(\mu-\varepsilon_{k+1})\varrho_\lambda&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_{\lambda-2},
\end{array}\right.
\]
where we have used the notation $\log r_k=\varrho_k$ introduced above.

The second derivatives, specifically those we find by differentiating the first of the expressions (II) with respect to $\delta_1$, the second with respect to $\delta_2$, etc., will be
\[
\left\{\begin{array}{@{}l@{}l@{}l@{}l@{}}
F_1(\mu-\varepsilon_k)\varrho_1^2&{}+F_2(\mu-\varepsilon_{k+1})\varrho_2^2&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_\lambda^2,\\
F_1(\mu-\varepsilon_k)\varrho_2^2&{}+F_2(\mu-\varepsilon_{k+1})\varrho_3^2&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_1^2,\\
\hfil\vdots\hfil&\hfil\vdots\hfil&&\hfil\vdots\hfil,\\
F_1(\mu-\varepsilon_k)\varrho_{\lambda-1}^2&{}+F_2(\mu-\varepsilon_{k+1})\varrho_\lambda^2&{}+\cdots&{}+F_\lambda(\mu-\varepsilon_{k-1})\varrho_{\lambda-2}^2,
\end{array}\right.
\]
and these expressions clearly remain positive whatever values the quantities $\delta$ take. A little thought then shows that as the variables $\delta$ run through the interval between $0$ and $1$, no value of the function (I) can exceed the largest of the values it takes when each $\delta$ is at one end or the other of the interval. Thus our inquiry into the greatest absolute value of $\nu A_k$ reduces to examining the values that correspond to $0$ and $1$ for the quantities $\delta$. So once we have computed the values of the quantities $r$, let us compute the quantities $F$ corresponding to all possible combinations of the values $0$ and $1$ for the $\delta$'s (hence $2^{\lambda-1}$ in number), to find their greatest value $M$. Let $n$ be the integer immediately below $\frac{M}{\nu}$. We must now list all the complex units whose coefficients lie between $-n$ and $+n$ and discard those among them that we can reduce to others, so that in the end as few fundamental units as possible remain.

\Folio{152}%
Thus, for example, if we put $\nu=7$, $\lambda=3$ and
\[
r_1=\omega+\omega^{-1},\quad r_2=\omega^2+\omega^{-2},\quad r_3=\omega^3+\omega^{-3}
\]
we find the number $n=1$ without much trouble, so that the coefficients take the values $-1$, $0$, $+1$. So we must examine $24$ complex numbers\footnote{That is, we omit $0$, $\varepsilon_1+\varepsilon_2+\varepsilon_3$, $-\varepsilon_1-\varepsilon_2-\varepsilon_3$.}, but among them the factors are conjugate in threes. The eight that remain again fall into pairs, the two numbers in each pair being equal in magnitude and opposite in sign, so that in the end we are left with these four:
\[
\begin{array}{@{}l@{}}
\varepsilon_1=\omega+\omega^{-1},\\
\varepsilon_1+\varepsilon_2=\omega+\omega^{-1}+\omega^2+\omega^{-2}=\varepsilon_2.\varepsilon_3,\\
\varepsilon_1+\varepsilon_2-\varepsilon_3=\omega+\omega^{-1}+\omega^2+\omega^{-2}-\omega^3-\omega^{-3}=\varepsilon_2.\varepsilon_3^3,\\
\varepsilon_1-\varepsilon_2\quad\text{is not a complex unit.}
\end{array}
\]
And since we can express those three units in terms of the units $\varepsilon$ themselves, we may take the latter as fundamental, that is, as units whose integral powers can represent all the complex units belonging to $\nu=7$, $\lambda=3$.

It seems worth working out this particular example a little more fully, to make the point at issue clearer. For since
\[
\operatorname{Nm}(x\varepsilon+y\varepsilon_1+z\varepsilon_2)=(x+y+z)^3-7(xy^2+yz^2+zx^2+xyz),
\]
we solve the equation
\[
(x+y+z)^3-7(xy^2+yz^2+zx^2+xyz)=\pm1
\]
in integers by determining the integers $x$, $y$, $z$ from the equations\footnote{See III. \S~10.}
\[
\left\{\begin{aligned}
-7x&=(\omega+\omega^{-1})^m(\omega^2+\omega^{-2})^n(2-\omega-\omega^{-1})\\
&\quad{}+(\omega^2+\omega^{-2})^m(\omega^3+\omega^{-3})^n(2-\omega^2-\omega^{-2})\\
&\quad{}+(\omega^3+\omega^{-3})^m(\omega+\omega^{-1})^n(2-\omega^3-\omega^{-3}),\\
-7y&=(\omega+\omega^{-1})^m(\omega^2+\omega^{-2})^n(2-\omega^2-\omega^{-2})\\
&\quad{}+(\omega^2+\omega^{-2})^m(\omega^3+\omega^{-3})^n(2-\omega^3-\omega^{-3})\\
&\quad{}+(\omega^3+\omega^{-3})^m(\omega+\omega^{-1})^n(2-\omega-\omega^{-1}),\\
-7z&=(\omega+\omega^{-1})^m(\omega^2+\omega^{-2})^n(2-\omega^3-\omega^{-3})\\
&\quad{}+(\omega^2+\omega^{-2})^m(\omega^3+\omega^{-3})^n(2-\omega-\omega^{-1})\\
&\quad{}+(\omega^3+\omega^{-3})^m(\omega+\omega^{-1})^n(2-\omega^2-\omega^{-2}),
\end{aligned}\right.
\]
where $m$, $n$ denote any integers. The analogy between this example and Pell's equation is plain.

\Unit{la12}
\Folio{153}%

\begin{center}\textbf{\S~12.}\end{center}

Now that we have shown that the number of fundamental units is finite, let us investigate the number itself. We shall first prove that it cannot be less than $\lambda-1$.

Let the fundamental units, then, be $f$, $f'$, $f''$, $\ldots$, and denote their logarithms, in that order, by the letters $\varphi$, $\varphi'$, $\varphi''$, $\ldots$. If we give the letters
\[
r_1,\quad r_2,\quad\ldots\quad r_\lambda;\quad\varrho_1,\quad\varrho_2,\quad\ldots\quad\varrho_\lambda
\]
the same meaning as in the preceding sections, we must be able to express these very units in integral powers of the $f$'s. So put
\[
\begin{aligned}
r_1&=f^{a_1}.{f'}^{b_1}.{f''}^{c_1}\ldots,&
\varrho_1&=a_1\varphi+b_1\varphi'+c_1\varphi''+\cdots,\\
r_2&=f^{a_2}.{f'}^{b_2}.{f''}^{c_2}\ldots,&
\varrho_2&=a_2\varphi+b_2\varphi'+c_2\varphi''+\cdots,\\
&\qquad\vdots&&\qquad\qquad\vdots\\
r_{\lambda-1}&=f^{a_{\lambda-1}}.{f'}^{b_{\lambda-1}}.{f''}^{c_{\lambda-1}}\ldots,&
\varrho_{\lambda-1}&=a_{\lambda-1}\varphi+b_{\lambda-1}\varphi'+c_{\lambda-1}\varphi''+\cdots.
\end{aligned}
\]
But as the number of quantities $\varphi$ is $\leqq\lambda-2$, eliminating them will certainly leave one equation of the form
\[
\text{(I.)}\qquad n_1\varrho_1+n_2\varrho_2+\cdots+n_{\lambda-1}\varrho_{\lambda-1}=0,
\]
in which the $n_1$, $n_2$, $\ldots$ would have to be integers, not all zero, since the $a$, $b$, $c$, $\ldots$ are themselves integers. The following argument proves that this is impossible.

For equation (I) gives us the equation
\[
r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}=1,
\]
and if we now permute the periods that enter into the expressions $r$, we get the system of equations
\[
\begin{aligned}
r_1^{n_1}r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}&=1,\\
r_2^{n_1}r_3^{n_2}\ldots r_\lambda^{n_{\lambda-1}}&=1,\\
\vdots\qquad\vdots\quad&\\
r_\lambda^{n_1}r_1^{n_2}\ldots r_{\lambda-2}^{n_{\lambda-1}}&=1.
\end{aligned}
\]
Hence by equation (IV) of \S~9 we have
\[
(n_1+n_2\alpha^{-1}+\cdots+n_{\lambda-1}\alpha^{-(\lambda-2)})(\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1})=0
\]
for every value of $\alpha$. But we have already shown (\S~9) that the second factor does not vanish. The first would therefore have to vanish for every value of $\alpha$ except unity, which is impossible unless $n_1=n_2=\cdots=0$.

\Unit{la13}
\Folio{154}%

\begin{center}\textbf{\S~13.}\end{center}

Before we go any further, however, this seems a good place to introduce a notation that will shorten our formulas considerably. If $r_1$, $r_2$, $\ldots$ $r_{\lambda-1}$, $r_\lambda$ denote some conjugate units, we write the product
\[
r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}
\]
by the symbol
\[
r_1^{n_1+n_2\alpha+\cdots+n_{\lambda-1}\alpha^{\lambda-2}}\qquad\text{or}\quad r_1^{n(\alpha)}.
\]
We can also put it this way. If we set
\[
r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}=f_1,
\]
we replace the equations (IV \S~9)
\[
\varphi(\alpha^k)=(n_1+n_2\alpha^{-k}+\cdots+n_{\lambda-1}\alpha^{-k(\lambda-2)})\varrho(\alpha^k)
\]
by the equation
\[
f_1=r_1^{n_1+n_2\alpha+\cdots+n_{\lambda-1}\alpha^{\lambda-2}}.
\]
First observe that we can use the equation
\[
r_1.r_2\ldots r_\lambda=1
\]
to reduce the product $r_1^{n_1}.r_2^{n_2}\ldots r_\lambda^{n_\lambda}$ to a product of $\lambda-1$ terms, and likewise use the equation
\[
1+\alpha+\alpha^2+\cdots+\alpha^{\lambda-1}=0
\]
to reduce the complex number $n(\alpha)$ to an expression of $\lambda-1$ terms.

The definition immediately gives the equations
\[
\begin{aligned}
r_1^{n(\alpha)}&=r_2^{\alpha^{-1}n(\alpha)}=r_3^{\alpha^{-2}n(\alpha)}=\cdots=r_\lambda^{\alpha^{-(\lambda-1)}n(\alpha)},\\
r_1^{m(\alpha)+n(\alpha)}&=r_1^{m(\alpha)}.r_1^{n(\alpha)}.
\end{aligned}
\]
Our symbol has another property of ordinary powers, namely
\[
\bigl[r_1^{n(\alpha)}\bigr]^{m(\alpha)}=r_1^{n(\alpha).m(\alpha)}.
\]
For if we put
\[
r_1^{n(\alpha)}=s_1\quad\text{and}\quad \bigl[r_1^{n(\alpha)}\bigr]^{m(\alpha)}=s_1^{m(\alpha)}=t_1
\]
we have the equations
\[
r_1^{n_1}.r_2^{n_2}\ldots=s_1,\qquad r_2^{n_1}.r_3^{n_2}\ldots=s_2,\qquad\ldots,
\]
which, if we put $\log s_k=\sigma_k$, are equivalent by \S~9, (II), (III), (IV) to
\Folio{155}%
the equation
\[
n(\alpha^{-1})\varrho(\alpha)=\sigma(\alpha),
\]
which itself, as above, takes the place of $\lambda-1$ equations. In the same way
\[
m(\alpha^{-1}).\sigma(\alpha)=\tau(\alpha),\quad\text{hence}\quad n(\alpha^{-1}).m(\alpha^{-1})\varrho(\alpha)=\tau(\alpha),
\]
and so by our definition we can replace this last equation by $t_1=r_1^{n(\alpha).m(\alpha)}$, Q.E.D.

It is now clear that if we take $\lambda$ to be a prime number, we can treat these symbolic exponents just like complex numbers. For all their reductions rest solely on the equation
\[
1+\alpha+\alpha^2+\cdots+\alpha^{\lambda-1}=0,
\]
which agrees with our definition, since
\[
r_1^{1+\alpha+\cdots+\alpha^{\lambda-1}}=r_1.r_2\ldots r_\lambda=1=r_1^0.
\]

We must first make one more observation. If the letters $r$ have their earlier meaning, then, since we have proved that none of the factors $\varrho(\alpha)$ vanishes, the units $r_1^{n(\alpha)}$ and $r_1^{m(\alpha)}$ can be equal only if $n_1=m_1$, $n_2=m_2$, $\ldots$, $n_{\lambda-1}=m_{\lambda-1}$, that is, only if $n(\alpha)=m(\alpha)$ for all the $\lambda^{\text{th}}$ roots of unity except unity itself.

We showed in \S~9 that every complex unit has the form
\[
r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}}
\]
and in the same place we also determined the quantities $n$. We shall now prove that these quantities are rational. --- For at the beginning of \S~10 we showed that if we put
\[
f_1=r_1^{n_1}.r_2^{n_2}\ldots r_{\lambda-1}^{n_{\lambda-1}},
\]
for an integral complex unit, the product
\[
r_1^{\delta_1}.r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}
\]
is itself an integral unit if the quantities $\delta$ are the remainders left on subtracting from each $n$ the greatest possible integer. Now any irrational number, multiplied by different integers, gives infinitely many distinct remainders less than unity, and if we raise a unit $f$ to any integral power we again get an integral unit. Clearly, then, the various integral powers of the unit $f$ would give us infinitely many distinct units of the form
\[
r_1^{\delta_1}.r_2^{\delta_2}\ldots r_{\lambda-1}^{\delta_{\lambda-1}}
\]
(where $\delta_1$, $\delta_2$, $\ldots<1$). Yet in that same \S~10 we proved that only finitely many complex units of this form exist,
\Folio{156}%
which therefore contradicts our supposition that the quantities $n$ are irrational. --- Comparing this with the form given toward the end of \S~10, we see that all units have the form
\[
r_1^{\frac{m(\alpha)}{n}}.r_1^{k(\alpha)},
\]
where $m(\alpha)$, $k(\alpha)$ denote complex integers and $n$ a real number. Only finitely many distinct fractions $\frac{m(\alpha)}{n}$ occur.

\Unit{la14}

\begin{center}\textbf{\S~14.}\end{center}

Let us first take up the simpler case in which we assume that $\lambda$ is a prime number. We also assume that for this prime any number of the form $k\lambda+g^d$ (where $d$ denotes a divisor of the number $\lambda-1$) can be resolved into $d$ complex factors (see \S~6).

By what we have said above, we need only finitely many units of the form $r^{\frac{m(\alpha)}{n}}$ (besides the $r$'s themselves) to represent all the units. Let them be
\[
\text{(I.)}\qquad r^{\frac{m(\alpha)}{n}},\quad r^{\frac{m'(\alpha)}{n'}},\quad\ldots\,.
\]
Now let $v(\alpha)$\footnote{That we can speak of a greatest common factor is clear from our assumption about the nature of $\lambda$. (Cf. the note to \S~4).} be the greatest common factor of the numbers $m(\alpha)$ and $n$. Then, if we put
\[
m(\alpha)=a(\alpha).v(\alpha),\quad n=c(\alpha).v(\alpha),
\]
we can write the exponent $\frac{m(\alpha)}{n}$ as $\frac{a(\alpha)}{c(\alpha)}$. And since $a(\alpha)$ and $c(\alpha)$ now have no common factor, we can find a number $b(\alpha)$ such that (see \S~4)
\[
b(\alpha).a(\alpha)\equiv1\quad(\mathrm{mod.}\,c(\alpha))
\]
or
\[
b(\alpha).a(\alpha)=1+F(\alpha).c(\alpha).
\]
But since $r^{\frac{m(\alpha)}{n}}$, or $r^{\frac{a(\alpha)}{c(\alpha)}}$, is an integral unit, the unit $r^{\frac{a(\alpha).b(\alpha)}{c(\alpha)}}$, or $r^{\frac{1}{c(\alpha)}}.r^{F(\alpha)}$, clearly has the same property, and so too does the unit $r^{\frac{1}{c(\alpha)}}$. We can recover the given unit from this last one simply by raising it to the integral power $a(\alpha)$, so it is natural to use this last unit in its place. Clearly, then, in place of the units (I) we can take units of the form
\[
\text{(II.)}\qquad r^{\frac{1}{n(\alpha)}},\quad r^{\frac{1}{n'(\alpha)}},\quad\ldots\,.
\]

\Folio{157}%
To combine two of these units into one, let $c(\alpha)$ be the greatest common factor of the numbers $n(\alpha)$ and $n'(\alpha)$, so that
\[
n(\alpha)=c(\alpha).m(\alpha),\quad n'(\alpha)=c(\alpha).m'(\alpha).
\]
Now the numbers $m(\alpha)$ and $m'(\alpha)$ no longer have a common factor, so we can find a number $a(\alpha)$ such that (see \S~4)
\[
a(\alpha).m(\alpha)\equiv1\quad(\mathrm{mod.}\,m'(\alpha))
\]
or
\[
a(\alpha).m(\alpha)+b(\alpha).m'(\alpha)=1.
\]
Since the units $r^{\frac{1}{n(\alpha)}}$ and $r^{\frac{1}{n'(\alpha)}}$ are integral, it is plain that the units $r^{\frac{b(\alpha)}{n(\alpha)}}$ and $r^{\frac{a(\alpha)}{n'(\alpha)}}$ are integral too, as is $r^{\frac{b(\alpha)}{n(\alpha)}}.r^{\frac{a(\alpha)}{n'(\alpha)}}$ or $r^{\frac{b(\alpha)}{n(\alpha)}+\frac{a(\alpha)}{n'(\alpha)}}$. But we have
\[
\frac{b(\alpha)}{n(\alpha)}+\frac{a(\alpha)}{n'(\alpha)}
=\frac{1}{c(\alpha)}\left\{\frac{b(\alpha)}{m(\alpha)}+\frac{a(\alpha)}{m'(\alpha)}\right\}
=\frac{1}{c(\alpha).m(\alpha).m'(\alpha)},
\]
so the unit $r^{\frac{1}{c(\alpha).m(\alpha).m'(\alpha)}}$ is clearly integral. Since we can derive the units $r^{\frac{1}{n(\alpha)}}$ and $r^{\frac{1}{n'(\alpha)}}$ from this one by raising it to the integral powers $m'(\alpha)$ and $m(\alpha)$ in that order, we may take this one in their place. By repeating the process we shall finally have in place of the units (I) or (II) a single unit of the form $r^{\frac{1}{v(\alpha)}}$ which we shall need besides the units $r$ to represent all the units. If we put $r^{\frac{1}{v(\alpha)}}=u$, we have $r=u^{v(\alpha)}$, and from this equation it follows that we can express the units $r$ themselves in integral powers of the $u$'s. Thus the form
\[
u_1^{n(\alpha)}=u_1^{n_1}.u_2^{n_2}\ldots u_{\lambda-1}^{n_{\lambda-1}},
\]
where $n_1$, $n_2$, $\ldots$ $n_{\lambda-1}$ denote any real integers, includes all the integral complex units and only those.

Now that we have described this method, which shows, so to speak, how the units arise, we shall give another proof, a posteriori, of the main result of this section.

\Unit{la15}

\begin{center}\textbf{\S~15.}\end{center}

Unless the unit $r$ is itself fundamental, there will be, besides the units we can represent by powers of $r$ with complex integer exponents, a finite number of units of the form $r^{\frac{m(\alpha)}{n}}$. Among these there will be one (or more) for which the norm of the exponent, that is, $\operatorname{Nm}\frac{m(\alpha)}{n}$, is smaller than for the rest. Let us denote such a unit
\Folio{158}%
by the letter $u$. This unit has the property that if there is any integral unit of the form $u^{\frac{h(\alpha)}{k}}$, the norm of the exponent, that is, $\operatorname{Nm}\frac{h(\alpha)}{k}$, must be greater than unity. For we have
\[
r^{\frac{m(\alpha)}{n}}=u
\]
and hence
\[
r^{\frac{m(\alpha)}{n}.\frac{h(\alpha)}{k}}=u^{\frac{h(\alpha)}{k}}
\]
and, moreover, by our assumption about the unit $u$, we must have $\operatorname{Nm}\frac{m(\alpha)}{n}.\frac{h(\alpha)}{k}>\operatorname{Nm}\frac{m(\alpha)}{n}$. The condition $\operatorname{Nm}\frac{h(\alpha)}{k}>1$ follows of itself. --- We shall now prove that the unit chosen in this way is fundamental, in other words, that no integral unit exists unless we can represent it by a power of $u$ with a complex integer exponent. For if there is a unit of the form $u^{\frac{h(\alpha)}{k}}$ or of the form $u^{\frac{m(\alpha)}{n(\alpha)}}$, where we may suppose that the numbers $m(\alpha)$ and $n(\alpha)$ have no common factor, we can find a number $a(\alpha)$ such that (see \S~4)
\[
a(\alpha)m(\alpha)\equiv1\quad(\mathrm{mod.}\,n(\alpha)).
\]
Now the unit $u^{\frac{m(\alpha)}{n(\alpha)}}$, and hence also $u^{a(\alpha)\frac{m(\alpha)}{n(\alpha)}}$, is integral, so by the argument used above (\S~14) we conclude that the unit $u^{\frac{1}{n(\alpha)}}$ is integral too. Thus by what we have shown above we must have $\operatorname{Nm}\frac{1}{n(\alpha)}\geqq1$, that is, $\operatorname{Nm}n(\alpha)\leqq1$. But $\operatorname{Nm}n(\alpha)$, being an integer, cannot be less than unity. The only possibility left is $\operatorname{Nm}n(\alpha)=1$, that is, the number $n(\alpha)$ is a complex unit. It follows that we can write the fraction $\frac{m(\alpha)}{n(\alpha)}$ as a complex integer and hence represent all integral units by powers of $u$ with complex integer exponents.

\Unit{la16}

\begin{center}\textbf{\S~16.}\end{center}

We have shown that for numbers $\lambda$ with the property mentioned at the beginning of \S~14 there are $\lambda-1$ fundamental units conjugate to one another. We shall now make a few remarks about these very units. As above, let us denote a set of fundamental units by the letters $u_1$, $u_2$, $\ldots$ $u_{\lambda-1}$. We have shown that for these units $u_1^{n(\alpha)}$ represents all units as $n(\alpha)$ ranges over the complex integers. And any units $u$ with this very property are
\Folio{159}%
fundamental. Now if $k(\alpha)$ denotes any integral complex unit and we put $u_1^{k(\alpha)}=v_1$, plainly
\[
u_1^{k(\alpha)k(\alpha^2)\ldots k(\alpha^{\lambda-1})}=u_1=v_1^{k(\alpha^2)\ldots k(\alpha^{\lambda-1})}=v_1^{K(\alpha)},
\]
This equation represents the unit $u$ itself as a power of $v$ with a complex integer exponent, so it is clear that this unit $v$ too is fundamental. In other words, given any fundamental unit $u$, the form $u^{k(\alpha)}$, where $k(\alpha)$ denotes a complex unit, includes all the fundamental units and only those. It follows that there are as many fundamental units as there are distinct units composed of integers and $\lambda^{\text{th}}$ roots of unity. Thus for $\lambda=2$ there are two, for $\lambda=3$ there are six, and for $\lambda\geqq5$ there are infinitely many conjugate fundamental units. --- We can also choose $\lambda-1$ units that are not conjugate and whose integral powers can represent all the units. For if we put
\[
\left\{\begin{aligned}
u_1^{a_1}.u_2^{a_2}\ldots u_{\lambda-1}^{a_{\lambda-1}}&=A,\\
u_1^{b_1}.u_2^{b_2}\ldots u_{\lambda-1}^{b_{\lambda-1}}&=B,\\
\vdots\qquad\vdots&\quad\vdots\ ,
\end{aligned}\right.
\]
where $a$, $b$, $\ldots$ denote integers, we get the $\lambda-1$ equations
\[
\left\{\begin{aligned}
a_1\log u_1+a_2\log u_2+\cdots+a_{\lambda-1}\log u_{\lambda-1}&=\log A,\\
b_1\log u_1+b_2\log u_2+\cdots+b_{\lambda-1}\log u_{\lambda-1}&=\log B,\\
\vdots\qquad\qquad\vdots\quad&\qquad\vdots\ ,
\end{aligned}\right.
\]
From this system we can determine the quantities $\log u_1$, $\log u_2$, $\ldots$ as follows:
\[
\Delta.\log u_1=m_1.\log A+m_2.\log B+\cdots,
\]
where $\Delta$ denotes the determinant of the system and $m_1$, $m_2$, $\ldots$ certain integers. It is now clear that if the system is such that $\Delta=\pm1$, we can express the units $u$, and hence all units, in integral powers of the units $A$, $B$, $\ldots$. It is therefore also quite plain that we can choose such units $A$, $B$, $\ldots$ in infinitely many ways (provided $\lambda\geqq3$).

To apply these remarks to just one example, let us put $\nu=7$, $\lambda=3$ as in \S~11. There we showed that the units $u_1=\omega+\omega^{-1}$, $u_2=\omega^2+\omega^{-2}$, or $u_1=\varepsilon_1$, $u_2=\varepsilon_2$, are fundamental. Now since for $\lambda=3$ there are six units, namely
\[
1,\quad\alpha,\quad\alpha^2,\quad-1,\quad-\alpha,\quad-\alpha^2,
\]
we have six pairs of conjugate fundamental units:
\[
\begin{array}{@{}llll@{}}
u_1^1\ \text{hence}&\varepsilon_1,\quad\varepsilon_2,&u_1^{-1}\ \ldots&\varepsilon_1+\varepsilon_2,\quad\varepsilon_2+\varepsilon_3,\\
u_1^\alpha\ \ldots&\varepsilon_2,\quad\varepsilon_3,&u_1^{-\alpha}\ \ldots&\varepsilon_2+\varepsilon_3,\quad\varepsilon_3+\varepsilon_1,\\
u_1^{\alpha^2}\ \ldots&\varepsilon_3,\quad\varepsilon_1,&u_1^{-\alpha^2}\ \ldots&\varepsilon_3+\varepsilon_1,\quad\varepsilon_1+\varepsilon_2,
\end{array}
\]
\Folio{160}%
Next, if we put $u_1^{a_1}.u_2^{a_2}=A$, $u_1^{b_1}.u_2^{b_2}=B$, we shall have
\[
\begin{aligned}
a_1\log u_1+a_2\log u_2&=\log A,\\
b_1\log u_1+b_2\log u_2&=\log B,
\end{aligned}
\]
and thus $\Delta=a_1b_2-a_2b_1=\pm1$ is the condition for the units $A$ and $B$ to play the part of fundamental units. We can satisfy this equation in countless ways. For example, putting
\[
a_1=3,\quad a_2=2,\quad b_1=4,\quad b_2=3
\]
we have the fundamental units
\[
\begin{aligned}
A&=u_1^3.u_2^2=5\varepsilon_1+\varepsilon_2+3\varepsilon_3,\\
B&=u_1^4.u_2^3=-(11\varepsilon_1+2\varepsilon_2+7\varepsilon_3).
\end{aligned}
\]

\Unit{la17}

\begin{center}\textbf{\S~17.}\end{center}

Let us now investigate the units, dropping the assumption that every prime number of the form $k\lambda+g^h$ can be resolved into $h$ complex factors, but keeping the assumption that $\lambda$ is a prime number.

Now if we use the letters $r_1,r_2,\ldots r_{\lambda-1}$ to denote any conjugate units\footnote{They must, however, be such that the expression $\operatorname{Nm}(\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1})$ does not vanish (cf. \S~9).}, we can represent any unit by integral powers of the given unit, together with a finite number of particular fractional powers of the $r$'s. So let the following be all the units we need besides the $r$'s themselves to express all the units:
\[
\text{(I.)}\qquad r^{\frac{m(\alpha)}{n}},\quad r^{\frac{m'(\alpha)}{n'}},\quad\ldots\;.
\]
Now if $n=kl$ and the number $k$ is prime to $l$, there are numbers $g$ and $h$ such that
\[
hk+gl=1,
\]
hence
\[
\frac{hk^2}{n}+g=\frac{1}{l},\quad\frac{gl^2}{n}+h=\frac{1}{k};
\]
so in place of the unit $r^{\frac{m(\alpha)}{n}}$ we may take the units
\[
r^{\frac{m(\alpha)}{k}},\quad r^{\frac{m(\alpha)}{l}},
\]
since we can represent the unit $r^{\frac{m(\alpha)}{n}}$ as the product
\[
r^{g.\frac{m(\alpha)}{k}}.r^{h.\frac{m(\alpha)}{l}}.
\]
\Folio{161}%
By the same argument we can show that in place of the units (I) we may take units of the form
\[
\text{(II.)}\qquad r^{\frac{k(\alpha)}{p^a}},\quad r^{\frac{k'(\alpha)}{q^b}},\quad\ldots,
\]
where we assume that the numerators and denominators of these exponents have no real factors in common. Now let the highest power of $p$ that divides the number $\operatorname{Nm}k(\alpha)$ be $p^{n\delta}$, where $\delta$ is that divisor of $\lambda-1$ to which $p\;(\mathrm{mod.}\,\lambda)$ belongs. We proved in \S~5 that under this condition, with the further condition that we can resolve the product $\pi p$\footnote{We must choose the number $\pi$ prime to $p$. This is impossible only for certain factors of the numbers $\operatorname{Nm}(\varepsilon-\varepsilon_r)$ (see \S~5). But we can easily adapt the method given above to these numbers.} into $\delta$ conjugate complex factors so that $\operatorname{Nm}p(\varepsilon)=\pi p$, the following equation holds:
\[
\text{(III.)}\qquad \pi^n k(\alpha)=f(\alpha).p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots,
\]
where we must have $m+m_1+\cdots=n$. Now clearly the number $\operatorname{Nm}f(\alpha)$ no longer contains any factor $p$, and so there is a number $x$ such that $x.\operatorname{Nm}f(\alpha)\equiv1\;(\mathrm{mod.}\,p^a)$. Hence, since the unit $r^{\frac{\pi^n k(\alpha)}{p^a}}$ is integral, we infer that the unit
\[
r^{\frac{p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots}{p^a}}=s
\]
is integral too, and it is easy to see that from this very unit we can derive the given unit $r^{\frac{k(\alpha)}{p^a}}$. For if we take $y$ such that $y\pi^n\equiv1\;(\mathrm{mod.}\,p^a)$, equation (III) gives the congruence
\[
yf(\alpha).p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots\equiv k(\alpha)\;(\mathrm{mod.}\,p^a)
\]
or the equation
\[
yf(\alpha).p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots=k(\alpha)+p^a.\varphi(\alpha),
\]
\[
\text{hence}\quad s^{yf(\alpha)}=r^{\frac{k(\alpha)}{p^a}}.r^{\varphi(\alpha)}\quad\text{or}\quad r^{\frac{k(\alpha)}{p^a}}=s^{yf(\alpha)}.r^{-\varphi(\alpha)}.
\]
Applying this to all the units (II), we see that we may take in their place the units
\[
\text{(IV.)}\qquad r^{\frac{p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots}{p^a}},\quad r^{\frac{q(\varepsilon)^m.q(\varepsilon_1)^{m_1}\ldots}{q^a}},\quad\ldots\;.
\]
In this series we can combine any units with the same denominators into a single unit as follows. Suppose we are given
\[
r^{\frac{p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots}{p^a}},\quad r^{\frac{p(\varepsilon)^n.p(\varepsilon_1)^{n_1}\ldots}{p^a}},
\]
\Folio{162}%
and let the product of the factors $p(\varepsilon)$ common to both numerators be $f(\varepsilon)$, so that we have the equations
\[
\begin{aligned}
p(\varepsilon)^m.p(\varepsilon_1)^{m_1}\ldots&=f(\varepsilon).p(\varepsilon_h)^v.p(\varepsilon_{h'})^{v'}\ldots=f(\varepsilon).\varphi(\varepsilon),\\
p(\varepsilon)^n.p(\varepsilon_1)^{n_1}\ldots&=f(\varepsilon).p(\varepsilon_k)^w.p(\varepsilon_{k'})^{w'}\ldots=f(\varepsilon).\psi(\varepsilon),
\end{aligned}
\]
where no $k$ can be equivalent to any $h$. Now if the numbers $i,i'\ldots$ together with the $k$ and $h$ make up the full series of indices $1,2,\ldots\frac{\lambda-1}{\delta}$, and we put
\[
\varphi(\varepsilon)+\psi(\varepsilon).p(\varepsilon_i)p(\varepsilon_{i'})\ldots=\chi(\varepsilon),
\]
the number $\operatorname{Nm}\chi(\varepsilon)$ cannot contain the factor $p$, as we can prove by the method given above (\S~4). So there is a number $x$ that satisfies the congruence $x.\operatorname{Nm}\chi(\varepsilon)\equiv1\;(\mathrm{mod.}\,p^a)$. Next, since the units
\[
r^{\frac{f(\varepsilon)\varphi(\varepsilon)}{p^a}}\quad\text{and}\quad r^{\frac{f(\varepsilon).\psi(\varepsilon)}{p^a}}\quad\text{and hence}\quad r^{\frac{f(\varepsilon)\chi(\varepsilon)}{p^a}}
\]
are integral, we infer from the congruence $x.\operatorname{Nm}\chi(\varepsilon)\equiv1\;(\mathrm{mod.}\,p^a)$ that the unit $r^{\frac{f(\varepsilon)}{p^a}}$ too is integral, and it is quite plain that we can derive the two preceding units from it.

Now if there are units in the series IV in which the denominators of the exponents are different powers of the same prime number, we prove as follows that we can combine these too into a single unit. Suppose we are given the integral units
\[
r^{\frac{\varphi(\varepsilon)}{p^a}},\quad r^{\frac{\psi(\varepsilon)}{p^b}},
\]
where $b<a$. Multiplying both the numerator and the denominator of the fraction $\frac{\psi(\varepsilon)}{p^b}$ by the number $(\pi p)^{a-b}$, we get
\[
\frac{\psi(\varepsilon)}{p^b}=\frac{p(\varepsilon_1)^{a-b}p(\varepsilon_2)^{a-b}\ldots\psi(\varepsilon)}{\pi^{a-b}p^a}=\frac{\chi(\varepsilon)}{\pi^{a-b}p^a}.
\]
Now by the method just given we can combine the units $r^{\frac{\varphi(\varepsilon)}{p^a}}$ and $r^{\frac{\chi(\varepsilon)}{p^a}}$ into one, from which we can derive them both. And from the unit $r^{\frac{\chi(\varepsilon)}{p^a}}$ we can easily derive the given unit $r^{\frac{\psi(\varepsilon)}{p^b}}$. For we have
\[
r^{\frac{\chi(\varepsilon)}{p^a}}=r^{\pi^{a-b}\frac{\psi(\varepsilon)}{p^b}},
\]
so if $x$ is a number such that
\Folio{163}%
\[
x.\pi^{a-b}\equiv1\;(\mathrm{mod.}\,p^b)\quad\text{or}\quad x\pi^{a-b}=1+kp^b,
\]
we shall have
\[
r^{x.\frac{\chi(\varepsilon)}{p^a}}.r^{-k\psi(\varepsilon)}=r^{\frac{\psi(\varepsilon)}{p^b}}.
\]
It is clear from what we have said that in place of the units (I), or (II), or (IV) we may take certain units
\[
\text{(V.)}\qquad r^{\frac{k(\alpha)}{p^a}},\quad r^{\frac{k'(\alpha)}{q^b}},\quad\ldots,
\]
where $p,q,\ldots$ are distinct prime numbers, and these units together with the $r$'s suffice to represent all the units. We shall now prove that we can combine these very units into the single unit
\[
r_1^{\frac{k(\alpha)}{p^a}+\frac{k'(\alpha)}{q^b}+\frac{k''(\alpha)}{t^c}+\cdots}=s_1.
\]
For this unit is clearly integral, and we can prove as follows that with the help of the units $r_1,r_2,\ldots r_{\lambda-1}$ we can derive the units (V) from the unit $s$. Since the product $q^b.t^c\ldots$ is prime to $p$, we can find a number $x$ such that
\[
x.q^b.t^c\ldots\equiv1\;(\mathrm{mod.}\,p^a)\quad\text{or}\quad x.q^b.t^c\ldots=1+np^a,
\]
so that
\[
s^{x.q^b.t^c\ldots}=r_1^{\frac{k(\alpha)}{p^a}}.r_1^{nk(\alpha)+x.t^c\ldots k'(\alpha)+\cdots},
\]
and thus it is plain that we can indeed express the unit $r_1^{\frac{k(\alpha)}{p^a}}$ in integral powers of the units $r$ and $s$. We may sum up the argument as follows. Given any conjugate units $r_1,r_2,\ldots r_{\lambda-1}$, we can always find a system of conjugate units $s_1,s_2,\ldots s_{\lambda-1}$ such that we can express all units in integral powers of these units $r$ and $s$.

So far, in the general case, we have been unable to reach as definite a conclusion either about the number or about the nature of the fundamental units as we set out in sections 14 and 15 under that special assumption. So let us leave aside what more we can derive by these methods if we choose the units “$r$” in a certain way, and pass to the case where $\lambda$ is a composite number.

\Unit{la18}

\begin{center}\textbf{\S~18.}\end{center}

Since our method rests on treating these symbolic expressions for exponents just as we treated actual complex numbers, let us construct units, even when $\lambda$ is composite, in such a way that we can use these
\Folio{164}%
aids. To this end let “$d$” be any divisor of $\lambda$ that contains the prime factors $p$, $q$, $\ldots$, and let “$r$” be the unit mentioned in \S~9. Let us show that there are units $s_1,s_2,\ldots$ that satisfy the equations
\[
\text{(I.)}\qquad s_k=s_{d+k}=s_{2d+k}=\cdots=s_{(\delta-1)d+k}\quad\text{putting}\quad\delta d=\lambda,
\]
and also the equations
\[
\text{(II.)}\qquad\left\{\begin{aligned}
s_k.s_{\frac{d}{p}+k}.s_{2\frac{d}{p}+k}\ldots s_{(p-1)\frac{d}{p}+k}&=1,\\
s_k.s_{\frac{d}{q}+k}.s_{2\frac{d}{q}+k}\ldots s_{(q-1)\frac{d}{q}+k}&=1,\\
\vdots\qquad\qquad\vdots\qquad\qquad&\phantom{=}\vdots,
\end{aligned}\right.
\]
or, what comes to the same thing if we put $\log s_k=\sigma_k$ and take $\alpha$ to be any root of the equation $x^\lambda=1$, the equations
\[
\text{(III.)}\quad\begin{aligned}
\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1}
&=\sigma_{d+1}+\sigma_{d+2}\alpha+\cdots+\sigma_d\alpha^{\lambda-1},\\
\text{hence}\quad&=\alpha^{-d}(\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1})
\end{aligned}
\]
and
\[
\text{(IV.)}\quad\left\{\begin{aligned}
(\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1})
(1+\alpha^{-\frac{d}{p}}+\alpha^{-2\frac{d}{p}}+\cdots+\alpha^{-(p-1)\frac{d}{p}})&=0,\\
(\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1})
(1+\alpha^{-\frac{d}{q}}+\alpha^{-2\frac{d}{q}}+\cdots+\alpha^{-(q-1)\frac{d}{q}})&=0,\\
\vdots\qquad\qquad\qquad\quad\vdots\qquad\qquad\qquad\quad&\phantom{=}\vdots.
\end{aligned}\right.
\]
These very conditions are fulfilled if the expression $\sigma(\alpha)$ vanishes for every value of $\alpha$ except the primitive $d$\textsuperscript{th} roots of unity. For then equation (III), which holds of itself for values of $\alpha$ that satisfy the equation $\alpha^d=1$, holds for the remaining values of $\alpha$ as well. Next, equations (IV), which hold of themselves only for those values of $\alpha$ that are primitive $d$\textsuperscript{th} roots, hold for the remaining values of $\alpha$ as well. Now put
\[
\text{(V.)}\qquad s_1=r_1^{a_1+a_2\alpha+\cdots+a_{\lambda-1}\alpha^{\lambda-2}}=r_1^{a_1}r_2^{a_2}\ldots r_{\lambda-1}^{a_{\lambda-1}},
\]
where
\[
\begin{gathered}
a_1+a_2\alpha+\cdots+a_{\lambda-1}\alpha^{\lambda-2}\\
=(1+\alpha^d+\cdots+\alpha^{(\delta-1)d})
(1+\alpha+\alpha^2+\cdots+\alpha^{\frac{d}{p}-1})
(1+\alpha+\alpha^2+\cdots+\alpha^{\frac{d}{q}-1})\ldots\;.
\end{gathered}
\]
From this equation we are to determine the numbers $a_1,a_2,\ldots$ by expanding the product on the right, reducing it by means of the equation $\alpha^\lambda=1$ alone and equating the coefficients of the several powers of $\alpha$ to the quantities $a_1,a_2\ldots$. Or we may proceed as follows. Substitute the several values of $\alpha$ in equation (V) and determine the $(\lambda-1)$ quantities “$a$” from these $(\lambda-1)$ equations. --- We shall now prove that the units “$s$” so defined satisfy
\Folio{165}%
equations (I), (II), (III), (IV). --- For from equation (V) we have, by the method given in \S~9,
\[
\sigma_1+\sigma_2\alpha+\cdots+\sigma_\lambda\alpha^{\lambda-1}=a(\alpha^{-1})(\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1})
\]
for any root $\alpha$. Now as the expression
\[
a(\alpha^{-1})=\frac{1-\alpha^{-\lambda}}{1-\alpha^{-d}}.\frac{1-\alpha^{-\frac{d}{p}}}{1-\alpha^{-1}}.\frac{1-\alpha^{-\frac{d}{q}}}{1-\alpha^{-1}}\ldots
\]
vanishes for all values of $\alpha$ except the primitive $d$\textsuperscript{th} roots, it is clear that the expression $\sigma(\alpha)$ has this very property too, and hence that the units “$s$” meet those conditions.

All the units that satisfy equations (I), (II), (III), (IV) form what we call the class of units belonging to the divisor “$d$.” First we shall compare units of the same class and prove, in fact, that we can express them all in integral or fractional powers of a single system of conjugate units. For let the following be any units belonging to the divisor $d$: $f_1,f_2,\ldots f_d$. Denote the absolute values of the logarithms of these quantities by $\varphi_1,\varphi_2,\ldots\varphi_d$. We can always solve the following system of equations:
\[
\text{(VI.)}\qquad\left\{\begin{aligned}
\varphi_1&=n_1\sigma_1+n_2\sigma_2+\cdots+n_k\sigma_k,\\
\varphi_2&=n_1\sigma_2+n_2\sigma_3+\cdots+n_k\sigma_{k+1},\\
\vdots&\qquad\qquad\vdots\qquad\quad\vdots\\
\varphi_d&=n_1\sigma_d+n_2\sigma_1+\cdots+n_k\sigma_{k-1},
\end{aligned}\right.
\]
Here the unknowns are the quantities $n_1,n_2,\ldots n_k$, and their number, denoted by the letter $k$, is the number for which \emph{Gauss} uses the symbol $\varphi(d)$, that is, the number of numbers prime to “$d$” and smaller than it. Let $w$ denote a root of the equation $w^d=1$. For any such root $w$ the method given in \S~9 yields the equation
\[
\text{(VII.)}\quad\begin{aligned}{}
&\varphi_1+\varphi_2w+\cdots+\varphi_dw^{d-1}\\
&\qquad=(n_1+n_2w^{-1}+\cdots+n_kw^{-(k-1)})(\sigma_1+\sigma_2w+\cdots+\sigma_dw^{d-1}).
\end{aligned}
\]
That this equation holds of itself for all the roots $w$ that are not primitive is clear from the fact that in these cases both $\varphi(w)$ and $\sigma(w)$ vanish, since both the units $f$ and the units $s$ belong to the class corresponding to the divisor $d$\footnote{See the property of the units belonging to the class pointed out above.}. --- Each primitive value of $w$ gives us one equation of the form (VII), so their number $k$ equals the number of unknowns. Thus to show that we can determine the unknowns from these equations, we need only prove that the determinant of
\Folio{166}%
this system does not vanish. Now since the determinant is
\[
\sigma(w).\sigma(w^h).\sigma(w^{h'})\ldots,
\]
where $h,h',\ldots$ denote a system of pairwise incongruent numbers prime to $d$, some factor $\sigma(w^h)$ would have to vanish, and hence we should have
\[
\sigma_1+\sigma_2w+\sigma_3w^2+\cdots+\sigma_dw^{d-1}=0
\]
for some primitive root $w$, or, if we take account of equations (I) and also of the equation $\alpha^\delta=w$, we should have
\[
\sigma_1+\sigma_2\alpha^\delta+\sigma_3\alpha^{2\delta}+\cdots+\sigma_\lambda\alpha^{\delta(\lambda-1)}=0
\]
for some primitive root $\alpha$. --- Now since by equation (V)
\[
\sigma_1+\sigma_2\alpha^\delta+\cdots+\sigma_\lambda\alpha^{\delta(\lambda-1)}
=(\varrho_1+\varrho_2\alpha^\delta+\cdots+\varrho_\lambda\alpha^{\delta(\lambda-1)})(a_1+a_2\alpha^\delta+\cdots),
\]
we should have
\[
\varrho(\alpha^\delta)(a_1+a_2\alpha^\delta+\cdots)=0,
\]
or, substituting the value of $a(\alpha^\delta)$ and putting $\alpha^\delta=w$,
\[
\varrho(\alpha^\delta).\delta.\frac{1-w^{\frac{d}{p}}}{1-w}.\frac{1-w^{\frac{d}{q}}}{1-w}\ldots=0,
\]
which is impossible. For clearly none of the factors $(1-w^{\frac{d}{p}}),\ldots$ can vanish when $w$ denotes a \emph{primitive} $d$\textsuperscript{th} root, and we showed above in \S~9 that the factor $\varrho(\alpha^\delta)$ cannot be zero either.

Now that we have proved that we can represent any unit belonging to “$d$” by powers of the $s$'s\footnote{That is, if we pass from logarithms to numbers in equations (VI).}, it is easy to see that the exponents of these powers cannot be irrational. For since we have expressed the units $s$ in integral powers of the units $r$, we could then represent certain units by irrational powers of the units “$r$” too, which we showed in \S~13 to be impossible. So the general form of the units belonging to the divisor “$d$” will be
\[
s_1^{\frac{m_1}{n}}.s_2^{\frac{m_2}{n}}\ldots s_k^{\frac{m_k}{n}}
\]
or
\[
s_1^{\frac{1}{n}(m_1+m_2w+\cdots+m_kw^{k-1})}
\]
where $n,m_1,m_2,\ldots$ denote real integers.

For these units we can treat the symbolic exponents as actual complex numbers, since all their reductions rest on the equations
\Folio{167}%
\[
\left\{\begin{aligned}
1+w^{\frac{d}{p}}+w^{2\frac{d}{p}}+\cdots+w^{(p-1)\frac{d}{p}}&=0,\\
1+w^{\frac{d}{q}}+w^{2\frac{d}{q}}+\cdots+w^{(q-1)\frac{d}{q}}&=0,\\
\vdots\qquad\qquad\vdots\qquad\qquad&\phantom{=}\vdots
\end{aligned}\right.
\]
and
\[
1+w+w^2+\cdots+w^{d-1}=0,
\]
and since we actually have
\[
s^{1+w^{\frac{d}{p}}+\cdots+w^{(p-1)\frac{d}{p}}}=s_1.s_{\frac{d}{p}+1}\ldots s_{(p-1)\frac{d}{p}+1}=1=s_1^0\quad\text{etc.}
\]
as well as
\[
s_1^{1+w+\cdots+w^{d-1}}=s_1.s_2\ldots s_d=1=s_1^0.
\]

\Unit{la19}

\begin{center}\textbf{\S~19.}\end{center}

In view of what we explained and what we indicated in \S~7, if we suppose that “$\lambda$” is a number such that we can resolve every prime number of the form $k\lambda+r$ into $n$ complex factors composed of $\lambda$\textsuperscript{th} roots of unity, provided we take $g,g',g'',\ldots$ to be primitive roots of the numbers $p^a,q^b,t^c,\ldots$ in that order, and put
\[
\lambda=p^a.q^b.t^c\ldots,\quad r\equiv\frac{\lambda}{p^a}.g^h+\frac{\lambda}{q^b}.{g'}^{h'}+\frac{\lambda}{t^c}{g''}^{h''}+\cdots\;(\mathrm{mod.}\,\lambda),
\]
\postdisplaypenalty=10000\relax
\[
n=h.h'.h''\ldots\mbox{\footnotemark},
\]
\postdisplaypenalty=0\relax \footnotetext{The numbers $h,h',\ldots$ must be multiples of the numbers $p^{a-1},q^{b-1},\ldots$ in that order.}
then by the very same argument we used in \S~15 we can prove that in every class there is a unit $u$ whose powers with complex integer exponents can represent all the units belonging to that class. And since we can reduce any complex integer composed of $d$\textsuperscript{th} roots of unity to an integral expression of $\varphi(d)$ terms\footnote{See \S~7.}, there are clearly $\varphi(d)$ conjugate units whose integral powers can express all units belonging to the divisor $d$.

Now by the same argument we used in \S~16 we can prove that if “$u$” denotes a fundamental unit of the class belonging to $d$, then the form $u^{m(w)}$, where $m(w)$ is a number such that $\operatorname{Nm}m(w)=1$, includes all the remaining fundamental units of the same class and only those. We can also choose $\varphi(d)$ fundamental units that are not conjugate. In fact, the number of distinct units we can choose as conjugate fundamental units will be
\Folio{168}%
infinite provided $\varphi(d)>2$, hence $d\geqq8$\Slp{k168a}, while the number of fundamental units that are not conjugate will be infinite when $\varphi(d)\geqq2$, hence $d>2$.

Finally, if we drop the assumption that we can resolve every prime number of the form $k\lambda+r$ into $n$ complex factors, we can prove by the method given in \S~17 that, given any system of conjugate units belonging to some class\footnote{On the sole condition that the expression $\sigma(w)$ vanish for no primitive value of $w$. See \S~18.}, there always exists another system which, together with the first, can represent all the units of that class. And in fact, as we observed above, we shall need only $\varphi(d)$ units of each system.

Let us now also prove that with fewer than $\varphi(d)$ fundamental units we cannot represent all the units of the same class. To this end take any fundamental units $f,f',f'',\ldots$. We must then be able to represent the units “$s$” too by integral powers of these $f$'s. So, putting $\log f=\varphi$, $\log f'=\varphi'$, $\ldots$ and $k=\varphi(d)$, let us write
\[
\left\{\begin{aligned}
\sigma_1&=a_1\varphi+b_1\varphi'+c_1\varphi''+\cdots,\\
\sigma_2&=a_2\varphi+b_2\varphi'+c_2\varphi''+\cdots,\\
\vdots&\qquad\quad\vdots\qquad\quad\vdots\\
\sigma_k&=a_k\varphi+b_k\varphi'+c_k\varphi''+\cdots.
\end{aligned}\right.
\]
Now if the number of $f$'s and hence of $\varphi$'s is $\leqq k-1$, eliminating the latter will certainly leave us one equation of the form
\[
\text{(I.)}\qquad n_1\sigma_1+n_2\sigma_2+\cdots+n_k\sigma_k=0,
\]
where $n_1,n_2,\ldots$ must be integers and cannot all be zero. The following argument shows that this is impossible. For from equation (I) we have $s_1^{n_1}s_2^{n_2}\ldots s_k^{n_k}=1$, and on permuting the periods that enter into the units “$s$” we get the system of equations
\[
\left\{\begin{aligned}
s_1^{n_1}s_2^{n_2}\ldots s_k^{n_k}&=1,\\
s_2^{n_1}s_3^{n_2}\ldots s_{k+1}^{n_k}&=1,\\
\vdots\qquad\quad\vdots&\phantom{=}\vdots,
\end{aligned}\right.
\]
from which, by formula (IV) of \S~9, we derive the equation
\[
(n_1+n_2w^{-1}+\cdots+n_kw^{-k+1})(\sigma_1+\sigma_2w+\cdots+\sigma_dw^{d-1})=0
\]
for any $d$\textsuperscript{th} root of unity $w$. But since we showed above (\S~18)
\Folio{169}%
that the second factor vanishes for no primitive root $w$, the first factor would have to vanish for all these $k$ values of $w$. It follows from \S~7 that this is impossible (unless $n_1=n_2=\cdots=0$).

\Unit{la20}

\begin{center}\textbf{\S~20.}\end{center}

Let us now inquire what we can infer about all units together from this investigation of the several classes. If we suppose that the number $\lambda$ has the property mentioned at the beginning of \S~19, clearly the divisors of $\lambda$ have that very property too. In this case, then, for every divisor “$d$” there are certain conjugate fundamental units of which $\varphi(d)$ suffice to represent all the units of this class. Denote them by $u_{d,1},u_{d,2},\ldots$ and let their logarithms be $v_{d,1},v_{d,2},\ldots\;$.

Take any unit “$r$” and from it form a unit of the class belonging to the divisor “$d$” in just the way we did at the beginning of \S~18. Call this unit “$s$,” so that, keeping the notation we used there, we have
\[
r_1^{a_1}r_2^{a_2}\ldots r_{\lambda-1}^{a_{\lambda-1}}=r_1^{a(\alpha)}=s_1.
\]
But we must have
\[
s_1=u_{d,1}^{n_1}.u_{d,2}^{n_2}\ldots u_{d,k}^{n_k}
\]
where $n_1,n_2\ldots$ denote certain integers. Thus, by the argument we have so often used, we have the equation
\[
\text{(I.)}\quad\begin{aligned}{}
&\sigma_1+\sigma_2w+\cdots+\sigma_dw^{d-1}\\
&\qquad=(n_1+n_2w^{-1}+\cdots+n_kw^{-(k-1)})(v_{d,1}+v_{d,2}w+\cdots+v_{d,d}w^{d-1})
\end{aligned}
\]
for any root $w$ of the equation $w^d=1$. Next we have
\[
\text{(II.)}\quad \sigma_1+\sigma_2\alpha\cdots+\sigma_\lambda\alpha^{\lambda-1}
=a(\alpha^{-1})(\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1})
\]
for any $\lambda$\textsuperscript{th} root of unity. So substituting the root $w$ for $\alpha$ we get
\[
a(w^{-1})(\varrho_1+\varrho_2w+\cdots+\varrho_\lambda w^{\lambda-1})=\sigma_1+\sigma_2w+\cdots+\sigma_\lambda w^{\lambda-1},
\]
and, by a slight change in equation (I),
\[
\text{(III.)}\quad\left\{\begin{aligned}{}
&{}\kern3em\relax a(w^{-1})(\varrho_1+\varrho_2w+\cdots+\varrho_\lambda w^{\lambda-1})\\
&=(n_1+n_2w^{-1}+\cdots+n_kw^{-(k-1)})(v_{d,1}+v_{d,2}w+\cdots+v_{d,\lambda}w^{\lambda-1}).
\end{aligned}\right.
\]
Thus whenever $n(w^{-1})$ on division by the number $a(w^{-1})$ leaves the residue $c(w^{-1})$, so that
\[
n(w^{-1})=m(w^{-1})a(w^{-1})+c(w^{-1})
\]
where $w$ denotes a primitive root, we have the equation
\[
\begin{aligned}
a(w^{-1})(\varrho_1+\varrho_2w+\cdots)&=a(w^{-1})m(w^{-1})(v_{d,1}+v_{d,2}w+\cdots)\\
&\quad+c(w^{-1})(v_{d,1}+v_{d,2}w+\cdots),
\end{aligned}
\]
\Folio{170}%
and if we take the unit
\[
r_1.u_{d,1}^{-m_1}.u_{d,2}^{-m_2}\ldots u_{d,k}^{-m_k}=t_1
\]
and put $\log.t_1=\tau_1$, we shall have
\[
a(\alpha^{-1})(\tau_1+\tau_2\alpha+\cdots+\tau_\lambda\alpha^{\lambda-1})=c(\alpha^{-1})(v_{d,1}+v_{d,2}\alpha+\cdots+v_{d,\lambda}\alpha^{\lambda-1})
\]
for every value of $\alpha$ that gives a primitive $d$\textsuperscript{th} root. For all the remaining values of $\alpha$ we shall have
\[
\tau_1+\tau_2\alpha+\cdots+\tau_\lambda\alpha^{\lambda-1}=\varrho_1+\varrho_2\alpha+\cdots+\varrho_\lambda\alpha^{\lambda-1},
\]
since for these values of $\alpha$ we have $v_{d,1}+v_{d,2}\alpha+\cdots=0$.

Thus it is clear that with the help of the units “$u$” we can reduce any unit “$r$” to a unit “$t$” of the following kind. If we use the method just given to form from it the unit of the class belonging to “$d$” and represent it by a complex power of “$u$,” the exponent lies in a certain system of residues modulo $a(w)$\footnote{Thus above we reduced the unit “$r$,” to which the exponent $n(w)$ belonged, to the unit “$t$,” to which the exponent $c(w)$ belongs. This is the residue of $n(w)$ modulo $a(w)$.}. It follows as a corollary that if the only units that exist are those for which all these exponents have residues equal to zero, we can express any units in integral powers of the units “$u$”, and hence the number of fundamental units is
\[
\varphi(\lambda)+\cdots+\varphi(d)+\cdots=\lambda-1
\]
by the well-known theorem.

Choose definite systems of residues modulo $a(w),a'(w'),\ldots$ for the several divisors of $\lambda$. Let “$r$” be a unit such that the exponents to which the units of the classes formed from this “$r$” correspond are, for the several $a(w)$, equal to certain residues in those systems. We shall then say for short that a certain sequence of residues belongs to the unit “$r$.” First of all we conclude from what we said above that we can represent all units by the units “$u$” and the units “$r$.”

Next suppose that the divisors of $\lambda$ are arranged in some definite order
\[
d_1,\quad d_2,\quad\ldots\quad d_i;
\]
further, let the units “$r$” be those whose residues with respect to the divisor $d_1$ do not vanish. Let the units “$s$” be those whose residues with respect to $d_1$ vanish while their residues with respect to the divisor $d_2$ do not, and so on. Clearly the units $r,s,t,\ldots$ include all those that we denoted above by “$r$.” Next we observe that for the last divisor
\Folio{171}%
no such units can exist. For then the residues would have to vanish for all the divisors except $d_i$ itself. So, calling this unit $z$ and its logarithm $\zeta$, we should have the equation
\[
\zeta_1+\zeta_2\alpha+\cdots+\zeta_\lambda\alpha^{\lambda-1}=0
\]
for all values of $\alpha$ except the primitive $d_i$\textsuperscript{th} roots. Hence the unit $z$ belongs to the very class corresponding to the divisor $d_i$ (see \S~18), and in the equation
\[
\begin{aligned}{}
&a(w^{-1})(\zeta_1+\zeta_2w+\cdots+\zeta_\lambda w^{\lambda-1})\\
&\qquad=(n_1+n_2w^{-1}+\cdots)(v_{d_i,1}+v_{d_i,2}w+\cdots),
\end{aligned}
\]
where $w$ is a primitive $d_i$\textsuperscript{th} root, the number $n(w)$ would have to be divisible by $a(w)$ itself, so the residue with respect to the divisor $d_i$ would vanish too.

We must now reduce the units “$r$” by means of one another. First, if any of them have the same residue with respect to $d_1$, for example $r$ and $r'$, we may take in their place the units $r$ and $\dfrac{r}{r'}$. Clearly we must count the latter among the units “$s$” (or among the $t,\ldots$ themselves), since its residue with respect to $d_1$ vanishes. Hence we conclude that of all the units $r$ with the same residue with respect to $d_1$ we need choose only one, since we can represent the rest with the help of this one and the units $s,t,\ldots$. --- Next let $n(w)$ be the residue of some “$r$” with respect to $d_1$ (where $w$ is a primitive $d_1$\textsuperscript{th} root), and let $\varphi(w)$ be the greatest common factor of the numbers $n(w)$ and $a(w)$, so that
\[
n(w)=\varphi(w).m(w),
\] Then we can find a number $\psi(w)$ such that
\postdisplaypenalty=10000\relax
\[
m(w)\psi(w)\equiv1\;(\mathrm{mod.}\,a(w))\mbox{\footnotemark},
\]
\postdisplaypenalty=0\relax \footnotetext{Cf. \S~4 and \S~7.}
hence
\[
n(w)\psi(w)\equiv\varphi(w)\;(\mathrm{mod.}\,a(w)).
\]
Thus, since the unit $r_1^{\psi(\alpha)}$ too is integral, there is a unit whose residue with respect to $d_1$ is the very number $\varphi(w)$. If we denote this unit by the letter $r'$, then ${r'}^{m(\alpha)}$ will be a unit whose residue with respect to $d_1$ is the number $n(w)$, so by what we have said we may take it in place of the unit $r$. It follows that we may take, in place of all the units whose residues have the same greatest common factor $\varphi(w)$ with the number $a(w)$, just one unit whose residue is this very number $\varphi(w)$.

\Folio{172}%
Let the residues of the units $r$ and $r'$ with respect to $d_1$ be the numbers $\varphi(w)$ and $\psi(w)$, each of which we may suppose to divide the number $a(w)$. Then the greatest common factor of the numbers
\[
m(w)\varphi(w)+n(w)\psi(w),\quad a(w)
\]
will be the very factor common to $\varphi(w)$ and $\psi(w)$. For this is clear if we take $m(w)$, $n(w)$ to be numbers such that
\[
m(w)\varphi(w)+n(w)\psi(w)\equiv\chi(w)\;(\mathrm{mod.}\,a(w)),
\]
where $\chi(w)$ is the greatest common factor of $\varphi(w)$ and $\psi(w)$. And since $r^{m(w)}.{r'}^{n(w)}$ too is an integral unit and its residue with respect to $d_1$ is $\chi(w)$, we may take this very unit, from which we can derive the units $(r,r')$ with the help of the units $s,t,\ldots$, in place of the two units $r,r'$. Thus whatever units there are with different residues with respect to $d_1$, we may always take in their place a single unit whose residue with respect to $d_1$ is the greatest common factor of all the residues. And if we bear in mind what we said above, we may take in place of this very unit one whose residue with respect to $d_1$ is a factor of $a(w)$.

Since we may apply what we have said about the units $r$ to the units $s,t,\ldots$, we conclude that besides the units “$u$” we need only the following to represent all the units: a certain unit “$r$” (with its conjugates) whose residue with respect to $d_1$ is a factor of $a(w)$, a certain unit “$s$” whose residue with respect to $d_2$ is a factor of $b(w')$, and so on. Thus we get this series of fundamental units:
\[
\begin{array}{cccccc}
u_{d_1},&u_{d_2},&u_{d_3},&\ldots&u_{d_{i-1}},&u_{d_i},\\
r,&s,&t,&\ldots&z.&
\end{array}
\]

Now if we put $\varphi(w)$ for the residue belonging to the unit $r$ with respect to $d_1$, so that $a(w)=\varphi(w).\psi(w)$, we have the equation
\[
a(w^{-1})(\varrho_1+\varrho_2w+\cdots)=\varphi(w^{-1})(v_{d_1,1}+v_{d_1,2}w+\cdots)
\]
or
\[
\psi(w^{-1})(\varrho_1+\varrho_2w+\cdots)=v_{d_1,1}+v_{d_1,2}w+\cdots,
\]
for any primitive $d_1$\textsuperscript{th} root $w$. It follows that the unit $r^{\psi(\alpha)}.u_{d_1,1}^{-1}$ has residue zero with respect to $d_1$ and that we can therefore represent it by the units $u_{d_2},u_{d_3},\ldots$ and $s,t,\ldots$. Thus we can express the conjugate units $u_{d_1}$ themselves by the units “$r$” and the remaining units of the two
\Folio{173}%
series. But among the units “$r$” we can reduce those whose index exceeds $\varphi(d_1)$ to the preceding ones. For let us put $\varphi(d_1)=k$ and take
\[
x^k+c_{k-1}x^{k-1}+\cdots+c_1x+c=0
\]
to be the equation whose roots are the primitive $d_1$\textsuperscript{th} roots of unity. From the form of that equation given in \S~7 it is plain that the coefficient of $x^k$ is unity. And let us form the integral unit
\[
r_1^c.r_2^{c_1}\ldots r_{k-1}^{c_{k-2}}.r_k^{c_{k-1}}.r_{k+1}=x_1,
\]
so that, putting $\log x_i=\xi_i$, we have
\[
(c+c_1\alpha+\cdots+c_{k-1}\alpha^{k-1}+\alpha^k)(\varrho_1+\varrho_2\alpha+\cdots)=\xi_1+\xi_2\alpha+\cdots.
\]
But since $c(\alpha)$ vanishes, and hence $\xi(\alpha)$ too, when $\alpha$ takes the value $\alpha=w$, we can represent the unit $x_1$ by the units $u_{d_2}\ldots$ and the units $s,t,\ldots$. Thus we can express $r_{k+1}$ in terms of the units $r_1,r_2,\ldots r_k$ and the remaining units in the two series. Likewise we can express $r_{k+2}$ in terms of the units $r_2,r_3,\ldots r_{k+1}$ and hence of the units $r_1,r_2,\ldots r_k$ and the rest, and so on, and so on. So in place of the units “$u_{d_1}$” and “$r$” we need take only the units
\[
r_1,\quad r_2,\quad\ldots\quad r_{\varphi(d_1)}.
\]
Similarly, in place of the units $u_{d_2}$ and $s$ we need take only the units
\[
s_1,\quad s_2,\quad\ldots\quad s_{\varphi(d_2)},
\]
since, as above, we can express both the other units conjugate to $s_1$ and the units “$u_{d_2}$” in terms of the units $s_1,s_2,\ldots s_{\varphi(d_2)}$ together with $u_{d_3},\ldots t,\ldots z$. Finally, in place of the units $u_{d_{i-1}}$ and $z$ we must take the units
\[
z_1,\quad z_2,\quad\ldots\quad z_{\varphi(d_{i-1})},
\]
since with the help of the units $u_{d_i}$ we can represent those units by these very ones. Thus as fundamental units sufficient to represent all units we have the following:
\[
\begin{array}{cccc}
r_1,&r_2,&\ldots&r_{\varphi(d_1)},\\
s_1,&s_2,&\ldots&s_{\varphi(d_2)},\\
\vdots&\vdots&&\vdots\\
z_1,&z_2,&\ldots&z_{\varphi(d_{i-1})},\\
u_{d_i,1},&u_{d_i,2},&\ldots&u_{d_i,\varphi(d_i)},
\end{array}
\]
\Folio{174}%
For we have already observed above that we can express by these the remaining units “$u$” conjugate to the $u_{d_i}$. Hence the number of fundamental units will be
\[
\varphi(d_1)+\varphi(d_2)+\cdots+\varphi(d_i)=\lambda-1,
\]
and we showed in \S~12 that this number cannot be less than $\lambda-1$.

Thus the number of fundamental units here is the same as it was when $\lambda$ was prime. But since we have not proved that in the general case we can always take \emph{conjugate} units as fundamental units, it remains in doubt whether \emph{conjugate} fundamental units really exist for every $\lambda$. How much depends on this question is clear from the fact that systems of \emph{conjugate} fundamental units completely solve the Diophantine problem (see \S~11) of finding the numbers $x,x_1,\ldots x_{\lambda-1}$ that satisfy the equation
\[
\operatorname{Nm}(x\varepsilon+x_1\varepsilon_1+\cdots+x_{\lambda-1}\varepsilon_{\lambda-1})=\pm1
\]
For if the form $u_1^{n(\alpha)}$ or
\[
(\xi\varepsilon+\xi_1\varepsilon_1+\cdots+\xi_{\lambda-1}\varepsilon_{\lambda-1})^{n(\alpha)}
\]
includes all units, we can represent all the systems of $x$'s by \emph{polynomials} in that one system $(\xi)$. But if we need two systems of conjugate units, we can express all the systems of $x$'s rationally only by means of two systems $(\xi)$, $(\xi')$. Now we showed in \S~17 that, given any conjugate units $r_1,r_2,\ldots r_{\lambda-1}$, we can always find a second system $s_1,s_2,\ldots s_{\lambda-1}$ such that we can express all units in integral powers of these units $r$ and $s$. It follows that, given any system $x^0,x_1^0,\ldots x_{\lambda-1}^0$, we can find a second system $x',x'_1,\ldots x'_{\lambda-1}$ such that we can represent all the systems of $x$'s as polynomials in those $2\lambda$ quantities $x^0,x'$. But from the general investigations of the eminent \emph{Lejeune-Dirichlet}, which we mentioned above on the second page of this dissertation\footnote{All the pages I have cited are to be counted from the beginning of this dissertation.}, we can infer only that $\lambda-1$ systems of quantities $x$, or $\lambda(\lambda-1)$ quantities $x$, suffice to represent all the systems of $x$'s. It is well worth observing, then, that in the special case we have treated in this dissertation the Diophantine problem posed by the question of complex units admits of a simpler solution of its own.

\begin{center}\rule{.43\linewidth}{.4pt}\end{center}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Each entry leads to the page of the print on which the term is explained or first stands, in both texts. The two numbers on the right are pages of this reader. The line below names works in English that use the term; they are listed \Go{sources}{at the end}. Where no work is named, the word is ordinary mathematical English. ``Our own rendering'' means that we found no established English word. The line also says how the matter is called today, where that has changed.\par\smallskip
\noindent Kronecker's words had no settled English when the book appeared, and the later books each chose their own. Some of his words were used by others for something else. What he calls a species is an order for Dedekind and today; he avoids that word on purpose (\Go{e-f-16}{p.~16}), and the translation follows him.\par
\par\medskip
\TermHeading
\Subhead{Domains and genera}\Rule
\TermRow{1}{Rationalitäts-Bereich}{domain of rationality}{f-3}{\Go{ref-10}{Dickson}, \Go{ref-5}{Macaulay}, \Go{ref-4}{Gray}, \Go{ref-6}{Fine}; all rational functions of given quantities with integer coefficients; now a field. Hancock has \emph{realm of rationality}}
\TermRow{2}{Rationalitäts-Bezirk}{district of rationality}{f-3}{our own rendering; the word he had used before}
\TermRow{3}{natürlicher Rationalitäts-Bereich}{natural domain of rationality}{f-9}{\Go{ref-6}{Fine}; that of the rational numbers, or of the rational functions of independent variables; Edwards: \emph{natural field}}
\TermRow{4}{Stammbereich}{stem-domain}{f-7}{our own rendering; the domain from which a genus arises; now the ground field}
\TermRow{5}{Integritäts-Bereich}{domain of integrity}{f-14}{\Go{ref-5}{Macaulay}; the integral functions of the elements with integer coefficients; now \emph{integral domain}}
\TermRow{6}{algebraische Grösse}{algebraic quantity}{f-5}{\Go{ref-8}{Hancock 1931}}
\TermRow{7}{Gattung}{genus}{f-6}{\Go{ref-6}{Fine}; all algebraic quantities that give the same extension of the domain. Cole, in Netto's book, has \emph{family}; Hancock keeps the German word}
\TermRow{8}{Ordnung (einer Gattung)}{order (of a genus)}{f-6}{\Go{ref-9}{Cole}, \Go{ref-6}{Fine}; the degree of the extension}
\TermRow{9}{Gattungs-Bereich}{genus domain}{f-7}{our own rendering; now an extension field}
\TermRow{10}{\emph{Galois}sche Gattung}{\emph{Galois} genus}{f-6}{\Go{ref-6}{Fine}; a genus equal to its conjugates; now a normal extension}
\TermRow{11}{adjungiren}{to adjoin}{f-6}{\Go{ref-10}{Dickson}, \Go{ref-9}{Cole}, \Go{ref-6}{Fine}; to add a quantity to a domain}
\TermRow{12}{conjugirt}{conjugate}{f-6}{\Go{ref-9}{Cole}, \Go{ref-8}{Hancock 1931}, \Go{ref-14}{Reid}, \Go{ref-6}{Fine}}
\TermRow{13}{Reich}{realm}{f-10}{\Go{ref-14}{Reid}, \Go{ref-8}{Hancock 1931}; the whole of the algebraic numbers, or of the algebraic functions. Reid and Hancock call a field a realm}
\Subhead{Integral quantities and species}\Rule
\TermRow{14}{ganze Function}{polynomial}{f-10}{\Go{ref-14}{Reid}, \Go{ref-7}{Edwards}; in the variables that are named. Fine and Cole: \emph{integral function}; Macaulay: \emph{whole function}}
\TermRow{15}{ganze ganzzahlige Function}{polynomial with integer coefficients}{f-11}{\Go{ref-7}{Edwards}; Fine: \emph{integral function with integral coefficients}}
\TermRow{16}{Unbestimmte}{indeterminate}{f-28}{\Go{ref-12}{Smith}, \Go{ref-6}{Fine}; he keeps the indeterminates $u$ apart from the variables}
\TermRow{17}{ganze algebraische Grösse}{integral algebraic quantity}{f-14}{\Go{ref-8}{Hancock 1931}, \Go{ref-6}{Fine}; a root of an equation with integral coefficients and first coefficient one}
\TermRow{18}{ganze algebraische Zahl}{algebraic integer}{f-63}{\Go{ref-14}{Reid}, \Go{ref-7}{Edwards}}
\TermRow{19}{Art, Species}{species}{f-15}{our own rendering; the integral quantities of a genus that come from given ones; now an \emph{order}. Hancock keeps the two words}
\TermRow{20}{Haupt-Art, Haupt-Species}{principal species}{f-15}{our own rendering; all integral quantities of the genus; now the ring of integers, or the maximal order}
\TermRow{21}{Art-Bereich}{species domain}{f-15}{our own rendering}
\TermRow{22}{Fundamentalsystem}{fundamental system}{f-20}{\Go{ref-12}{Smith}, \Go{ref-6}{Fine}; of a species: elements from which all its quantities are formed linearly with integral coefficients; now, for numbers, an integral basis. Smith has the words for units}
\TermRow{23}{Discriminante}{discriminant}{f-17}{\Go{ref-10}{Dickson}, \Go{ref-8}{Hancock 1931}, \Go{ref-11}{Burnside--Panton}, \Go{ref-6}{Fine}}
\TermRow{24}{Norm (\emph{norma})}{norm}{f-45}{\Go{ref-8}{Hancock 1931}, \Go{ref-14}{Reid}, \Go{ref-12}{Smith}}
\Subhead{Elimination}\Rule
\TermRow{25}{Werthsystem}{system of values}{f-27}{}
\TermRow{26}{Resolvente}{resolvent}{f-29}{\Go{ref-5}{Macaulay}, \Go{ref-10}{Dickson}, \Go{ref-9}{Cole}, \Go{ref-6}{Fine}}
\TermRow{27}{Gesammtresolvente}{total resolvent}{f-29}{\Go{ref-5}{Macaulay}; also \emph{complete resolvent} there, and in Fine}
\TermRow{28}{Theilresolvente}{partial resolvent}{f-29}{\Go{ref-5}{Macaulay}, \Go{ref-6}{Fine}}
\TermRow{29}{Resultante}{resultant}{f-29}{\Go{ref-11}{Burnside--Panton}, \Go{ref-5}{Macaulay}}
\TermRow{30}{Mannigfaltigkeit}{manifold}{f-22}{\Go{ref-1}{Klein}; of points; Macaulay has \emph{spread}, Klein and Fine \emph{manifoldness}}
\TermRow{31}{Gebilde}{figure}{f-29}{what a system of equations represents: points, lines and so on}
\TermRow{32}{Stufe}{level}{f-30}{our own rendering; the number of independent conditions, now the height or codimension; in Macaulay's book \emph{rank}}
\TermRow{33}{Affect}{affect}{f-36}{\Go{ref-6}{Fine}; what sets an equation apart from the general one; now its Galois group}
\TermRow{34}{irreductibel}{irreducible}{f-5}{\Go{ref-2}{van Atten--Sundholm}, \Go{ref-10}{Dickson}, \Go{ref-8}{Hancock 1931}}
\Subhead{Divisors and forms}\Rule
\TermRow{35}{grösster gemeinsamer Theiler}{greatest common divisor}{f-45}{\Go{ref-8}{Hancock 1931}, \Go{ref-14}{Reid}, \Go{ref-12}{Smith}}
\TermRow{36}{algebraischer Divisor}{algebraic divisor}{f-48}{his counterpart to Kummer's ideal numbers and Dedekind's ideals}
\TermRow{37}{algebraische Form}{algebraic form}{f-48}{\Go{ref-3}{Gauthier}; a polynomial in indeterminates whose coefficients are algebraic quantities}
\TermRow{38}{primitive Form; eigentlich primitive Form}{primitive form; properly primitive form}{f-49}{\Go{ref-12}{Smith}, \Go{ref-13}{Mathews}; after Gauss: the coefficients have no common divisor}
\TermRow{39}{Einheitsform}{unit form}{f-89}{our own rendering; another name for a properly primitive form}
\TermRow{40}{Primform}{prime form}{f-85}{our own rendering; an irreducible form}
\TermRow{41}{verbundene Divisoren}{conjoined divisors}{f-62}{our own rendering; the different irreducible divisors of one irreducible quantity of the domain. He keeps them apart from conjugate divisors}
\TermRow{42}{absolute Aequivalenz}{absolute equivalence}{f-51}{\Go{ref-3}{Gauthier}; each of two forms or divisors is divisible by the other}
\TermRow{43}{relative Aequivalenz}{relative equivalence}{f-64}{our own rendering; equivalence up to integral quantities as factors; the classes are now ideal classes}
\TermRow{44}{Hauptclasse}{principal class}{f-50}{\Go{ref-12}{Smith}, \Go{ref-8}{Hancock 1931}; the class of the quantities themselves}
\TermRow{45}{Association; associiren}{association; to associate}{f-66}{\Go{ref-6}{Fine}; to put new quantities or forms beside those of a genus, so that every common divisor becomes one of them; the word is Eisenstein's}
\TermRow{46}{Divisoren-System, Modulsystem}{divisor system, modular system}{f-72}{\Go{ref-5}{Macaulay}, \Go{ref-8}{Hancock 1931}; now a system of generators of an ideal}
\TermRow{47}{Grundform, Fundamentalform}{basic form, fundamental form}{f-99}{our own rendering; a form with the elements of a certain divisor system as its coefficients; other forms are reduced to it}
\TermRow{48}{Fundamentalgleichung}{fundamental equation}{f-109}{our own rendering; the equation of the fundamental form. With indeterminate coefficients it stands for all equations of the genus}
\TermRow{49}{Discriminanten-Form}{discriminant form}{f-108}{our own rendering}
\Subhead{The Latin dissertation}\Rule
\TermRow{50}{numerus complexus}{complex number}{f-123}{\Go{ref-12}{Smith}; a sum of roots of unity, or of periods, with integers as coefficients}
\TermRow{51}{numeri coniuncti}{conjugate numbers}{f-125}{\Go{ref-14}{Reid}, \Go{ref-8}{Hancock 1931}}
\TermRow{52}{periodus}{period}{f-125}{\Go{ref-12}{Smith}; Gauss's sums of roots of unity}
\TermRow{53}{radix primitiva}{primitive root}{f-125}{\Go{ref-12}{Smith}, \Go{ref-13}{Mathews}, \Go{ref-14}{Reid}}
\TermRow{54}{unitas complexa}{complex unit}{f-123}{\Go{ref-12}{Smith}}
\TermRow{55}{unitates fundamentales}{fundamental units}{f-150}{\Go{ref-12}{Smith}, \Go{ref-14}{Reid}}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that are no longer used, or that have a meaning of their own in this book. The links on the right open the page on which a sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The notes at the foot of the page are numbered through the treatise, and again through the dissertation. The print marks them with stars and daggers that begin anew on every page. What the print sets in bold italics, names included, is in italics here. The title pages keep the wording of the print. Titles of works stay in their own language in the translation. A small circle in the German or Latin text marks a \Go{misprints}{misprint of the print}. A small dot, in both texts, marks a place on which there is a remark.\par
\Subhead{How the book refers to itself}
\KSym{85}{V, \quad X$'$, \quad X$^0$}{Definitions and theorems have Roman numbers that begin again in a section. A stroke or a small zero belongs to the number: in \S~22, X$'$ is the criterion of equivalence for forms of the first level, and X$^0$ is the general one, for every level (\Go{e-f-91}{p.~91}).}
\KSym{174}{p.~2, \quad p.~11}{In the dissertation Kronecker counts the pages from its own beginning. His page~1 is p.~123 of this volume.}
\Subhead{Domains, genera and species}
\KSym{3}{$(\R',\ \R'',\ \R''',\ \ldots)$}{The domain of rationality of the quantities $\R',\R'',\R''',\ldots$, that is, all rational functions of them with integer coefficients. Today it is the field $\mathbb{Q}(\R',\R'',\R''',\ldots)$.}
\KSym{9}{$\R=1$}{The domain of the ordinary rational numbers.}
\KSym{14}{$[\R',\ \R'',\ \R''',\ \ldots]$}{With square brackets, the polynomials in these quantities with integer coefficients, today the ring $\mathbb{Z}[\R',\R'',\R''',\ldots]$. This is a domain of integrity.}
\KSym{6}{$\G$}{An algebraic function of $\R',\R'',\ldots$, and also the genus to which it belongs. The order $n$ of the genus is the degree of the extension.}
\KSym{15}{$\mathfrak{S}$}{First an integral algebraic quantity, later the species itself: a ring of integral algebraic quantities of the genus.}
\KSym{20}{$x',\ x'',\ \ldots\ x^{(n+m)}$}{The elements of a fundamental system of a species. The strokes number the elements, a subscript numbers the conjugates.}
\KSym{78}{$\mathfrak{n}, \quad \mathfrak{m}$}{A domain with $\mathfrak{n}-1$ independent variables has divisor systems of the levels $1$ to $\mathfrak{n}$. The letter $\mathfrak{m}$ stands for one of these levels.}
\Subhead{Divisors and forms}
\KSym{45}{$\mathrm{Nm}(x+u'x'+u''x''+\cdots)$}{The norm, the product of all conjugate expressions. The indeterminates $u$ remain as they are.}
\KSym{46}{$\mathrm{Fm}(x+u'x'+u''x''+\cdots)$}{The primitive form that belongs to the linear expression: its norm, divided by the greatest common divisor $P$ of the coefficients of the norm, so that $P\cdot\mathrm{Fm}=\mathrm{Nm}$.}
\KSym{48}{$\mathrm{mod}[x+u'x'+\cdots], \quad \mathrm{div}[x+u'x'+\cdots]$}{The algebraic divisor, the linear expression divided by its primitive form. It stands for the greatest common divisor of $x,x',x'',\ldots$, where today one takes the ideal generated by them.}
\KSym{72}{$(F_1,\ F_2,\ \ldots\ F_n)$}{A divisor system or modular system, today an ideal given by generators.}
\KSym{72}{$G\equiv 0\quad(\mathrm{modd.}\,F_1,\ F_2,\ \ldots\ F_n)$}{$G$ is a sum of multiples of $F_1,F_2,\ldots F_n$, that is, it lies in the ideal. The double d marks the plural of \emph{mod.}}
\KSym{54}{$\sim$}{Equivalence of divisors, and from \Go{e-f-73}{p.~73} on also of modular systems: each of the two is divisible by the other.}
\Subhead{The dissertation}
\KSym{125}{$\nu, \quad \lambda, \quad \mu, \quad g$}{$\nu$ is a prime number, $\lambda\mu=\nu-1$, and $g$ is a primitive root of $\nu$.}
\KSym{125}{$\omega, \quad \varepsilon,\ \varepsilon_1,\ \ldots\ \varepsilon_{\lambda-1}$}{$\omega$ is a primitive root of the equation $\omega^\nu=1$. The letters $\varepsilon$ stand for its $\lambda$ periods, each a sum of $\mu$ of the roots.}
\KSym{125}{$f(\varepsilon)=a\varepsilon+a_1\varepsilon_1+\cdots+a_{\lambda-1}\varepsilon_{\lambda-1}$}{A complex number: a linear function of the periods with integers as coefficients. The numbers $f(\varepsilon_1),f(\varepsilon_2),\ldots$, also written $f_1,f_2,\ldots$, are conjugate to it.}

\clearpage\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent The German and Latin text follows the print, misprints included; it was compared with photographs of the print twice. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. The right reading comes from a calculation, from the same formula elsewhere in the book or from the sentence itself; the last column says which, where it is not obvious. The spelling of the time is no misprint.\par\medskip
\MisHeading
\Mis{k8a}{f-8}{p.~8}{unter denen}{unter der}{the genus of lowest order is meant, as at the end of the sentence: “unter der die sämmtlichen Gattungen … enthalten sind”}
\Mis{k12a}{f-12}{p.~12}{Function von $x$; $F_h(x)$}{Function von $z$; $F_h(z)$}{$x$ has been replaced by $z+u\mathfrak{R}$, and the factors are $F_1(z), F_2(z),\ldots$}
\Mis{k23a}{f-23}{p.~23}{Die Discriminante aller}{Die Discriminanten aller}{the verbs that belong to it stand in the plural}
\Mis{k24a}{f-24}{p.~24}{$v_1^{n-1}\cdot v_2^{n-2}\cdots v_{n-1}$}{$v_1^{2(n-1)}\cdot v_2^{2(n-2)}\cdots v_{n-1}^2$}{the product of the $n(n-1)$ differences is of degree $n(n-1)$; this term has the coefficient $+1$ or $-1$ in it}
\Mis{k26a}{f-26}{p.~26}{von je $n$ Grössen der Gattung $y$}{von je $mn$ Grössen der Gattung $y$}{the genus of $y$ is of order $mn$}
\Mis{k33a}{f-33}{p.~33}{Gleichungssystems $(C)$ repräsentiren}{Gleichungssystems $(\overline{C})$ repräsentiren}{$(C)$ itself is of order $n!$, and its resolvent is all of $G$; an irreducible factor belongs to a system $(\overline{C})$, as on p.~37. Found by Erwan Penchèvre (2018)}
\Mis{k37a}{f-37}{p.~37}{der $n$ Gleichungen}{der $n+1$ Gleichungen}{the system $(\overline{C})$ has $n+1$ equations, as the text says just below}
\Mis{k39a}{f-39}{p.~39}{Functionen $x_1,x_2,\ldots$}{Functionen von $x_1,x_2,\ldots$}{functions of the $x$ are meant}
\Mis{k41a}{f-41}{p.~41}{$c_1\Gamma^{(k-1)}+c_2\Gamma^{(k-2)}$}{$c'\Gamma^{(k-1)}+c''\Gamma^{(k-2)}$}{the next display calls these coefficients $c',c''$}
\Mis{k44a}{f-44}{p.~44}{$\mathfrak{g}_1,\mathfrak{g}_2,\ldots\mathfrak{g}_n$}{$\mathfrak{g}_1,\mathfrak{g}_2,\ldots\mathfrak{g}_\nu$}{the functions are $\mathfrak{g}_0,\ldots\mathfrak{g}_\nu$, p.~43}
\Mis{k74a}{f-74}{p.~74}{$u_1x_1+u_2x+\cdots$}{$u_1x_1+u_2x_2+\cdots$}{index lost}
\Mis{k95a}{f-95}{p.~95}{der ternären durch binäre Formen}{der binären durch ternäre Formen}{Gauss represents binary forms by ternary ones (Disquisitiones arithmeticae, art.~278 ff.)}
\Mis{k104a}{f-104}{p.~104}{$-(12-\sqrt{-31}\,u'v')$}{$-(12-\sqrt{-31})\,u'v'$}{the bracket closes too late; multiplying out shows it}
\Mis{k126a}{f-126}{p.~126}{aequationibus $\nu$ additis}{aequationibus $\lambda$ additis}{there are $\lambda$ equations (V); their sum gives $\lambda m$}
\Mis{k131a}{f-131}{p.~131}{$(\mathrm{mod.}\,\vert p)$}{$(\mathrm{mod.}\,p)$}{a stray stroke}
\Mis{k134a}{f-134}{p.~134}{$\psi(\omega),\ \psi_2(\omega)$}{$\psi_1(\omega),\ \psi_2(\omega)$}{as in the display that follows}
\Mis{k134b}{f-134}{p.~134}{$p^\mu\equiv1\;(\mathrm{mod.}\,p)$}{$p^\mu\equiv1\;(\mathrm{mod.}\,\nu)$}{$p$ belongs to the exponent $\mu$ modulo $\nu$, p.~131}
\Mis{k140a}{f-140}{p.~140}{$\varepsilon_1=\varepsilon_k+1$, $\varepsilon_2=\varepsilon_k+2$}{$\varepsilon_1=\varepsilon_{k+1}$, $\varepsilon_2=\varepsilon_{k+2}$}{indices, as in formula I}
\Mis{k152a}{f-152}{p.~152}{$=-\varepsilon_2.\varepsilon_3^3$}{$=\varepsilon_2.\varepsilon_3^3$}{both sides are $2.6039\ldots$ for $\nu=7$}
\Mis{k160a}{f-160}{p.~160}{$u_1^4.u_2^3=11\varepsilon_1+2\varepsilon_2+7\varepsilon_3$}{$u_1^4.u_2^3=-(11\varepsilon_1+2\varepsilon_2+7\varepsilon_3)$}{the left side is $-0.2131\ldots$, the printed right side $+0.2131\ldots$}
\Mis{k162a}{f-162}{p.~162}{$x.\operatorname{Nm}f(\varepsilon)$}{$x.\operatorname{Nm}\chi(\varepsilon)$}{the congruence set up just before; it removes $\chi$ from the exponent}
\Mis{k162b}{f-162}{p.~162}{$\pi p^{a-b}$}{$(\pi p)^{a-b}$}{the denominator $p^b$ becomes $\pi^{a-b}p^a$}
\Mis{k163a}{f-163}{p.~163}{$t^c\ldots k'(\alpha)$}{$x.t^c\ldots k'(\alpha)$}{the exponent is $x.q^b.t^c\ldots$}
\Mis{k165a}{f-165}{p.~165}{in \S~10}{in \S~9}{the method is that of (IV) in \S~9}
\Mis{k165b}{f-165}{p.~165}{$n_kw^{k-1}$}{$n_kw^{-(k-1)}$}{the exponents descend, as on pp.~168 and 169}
\Mis{k170a}{f-170}{p.~170}{exponens $k(w)$}{exponens $n(w)$}{the exponent of the unit of the class is called $n(w)$, p.~169}
\Subhead{Remarks on the content}
\noindent These places stand unchanged in both texts. A small dot in the text leads here.\par\medskip
\Rule
\Rem{k30a}{f-30}{p.~30}{}{There is no proof here. Julius König gave one in his \emph{Einleitung in die allgemeine Theorie der algebraischen Gröszen} (Leipzig, 1903), pp.~234 ff. Even $n$ equations are enough for $n$ quantities: Uwe Storch, Archiv der Mathematik 23 (1972), 403--404; David Eisenbud and E.~Graham Evans, Inventiones mathematicae 19 (1973), 107--112.}
\Rem{k40a}{f-40}{p.~40}{}{For a proof of this, after notes of Kronecker's lectures, see Harold M.~Edwards, \emph{Kronecker's Arithmetical Theory of Algebraic Quantities} (1992), pp.~134--135.}
\Rem{k47a}{f-47}{p.~47}{}{So $Q$ satisfies an equation with integral coefficients and first coefficient one. That the coefficients of the form $Q$ are then integral as well is a further theorem, whose proof Dedekind missed here. It follows from what Kronecker proved in 1883 in \emph{Zur Theorie der Formen höherer Stufen}: Erwan Penchèvre, \emph{La théorie arithmétique des grandeurs algébriques de Kronecker (1882)} (\href{https://arxiv.org/abs/1801.04327}{arXiv:1801.04327}, 2018), pp.~22 and 37--38.}
\Rem{k65a}{f-65}{p.~65}{}{The coefficients $0,1,\ldots k$ are subtracted from one another, so that $k$ itself can occur. What follows needs only that no coefficient is greater than $k$ in absolute value.}
\Rem{k92a}{f-92}{p.~92}{}{Some forms are not covered by this. With three variables $x,y,z$ let $F=uxy+u'xz+u''yz$; it stands for three lines through a point, so that $\mathfrak{m}=2$. Two forms $F_1,F_2$ with the same coefficients vanish together on a fourth line through this point, which moves with the indeterminates. $F$ does not vanish on it, and neither does any properly primitive form. So $F$ is no linear function of $F_1$ and $F_2$; by $\mathrm{IX}^0$ no form at all contains it, and $\mathrm{XIII}^0$ does not reach it. Penchèvre (2018, p.~34) had left the question open.}
\Rem{k113a}{f-113}{p.~113}{}{Such divisors do occur when the domain has two variables, and even in a \emph{Galois} genus. Adjoin $\sqrt{\mathfrak{R}'}$ and $\sqrt{\mathfrak{R}''}$ to $[\mathfrak{R}',\mathfrak{R}'']$. Then $n=4$, a fundamental system is $1,\,\sqrt{\mathfrak{R}'},\,\sqrt{\mathfrak{R}''},\,\sqrt{\mathfrak{R}'\mathfrak{R}''}$, and $D=2^8\mathfrak{R}'^2\mathfrak{R}''^2$, while $\mathfrak{D}$ contains the factor $2^{12}$. Modulo 2 this is an example of Daniel Ferrand, \emph{Monogenous Algebras. Back to Kronecker} (\href{https://arxiv.org/abs/math/0310260}{arXiv:math/0310260}, 2003), p.~11, who also proves when such a thing cannot happen (p.~9). The argument for \emph{Galois} genera on p.~112 passes over the fact that $\mathfrak{H}'$ contains $\mathfrak{G}_k$ besides $\mathfrak{G}_i$ and that both change with the conjugate. For algebraic numbers Kurt Hensel proved that no such divisors occur (Journal für Mathematik 113, 1894, pp.~61--83).}
\Rem{k116a}{f-116}{p.~116}{}{This does not hold in every domain. In the genus of the remark on p.~113 the number $P=2$ gives $\mathfrak{F}(\mathfrak{R})\equiv f_1(\mathfrak{R})^2$, but 2 is irreducible there. For algebraic numbers it is right (Hensel, 1894). Harold M.~Edwards wrote in 1990 that he knew of no proof for the general case (quoted by Penchèvre, p.~38).}
\Rem{k117a}{f-117}{p.~117}{}{Domains with variables have exceptions. Adjoin $\sqrt{\mathfrak{R}'}$ to $[\mathfrak{R}']$: the discriminant form is $4\mathfrak{R}'$, and 2 divides it, but 2 is irreducible in this genus, whose integral quantities are the polynomials in $\sqrt{\mathfrak{R}'}$ with integer coefficients. When its coefficients contain variables, a function can be irreducible modulo $P$ and still have a divisor in common with its derivative.}
\Rem{k168a}{f-168}{p.~168}{}{$\varphi(d)>2$ holds for $d=5$ and for every $d\geqq7$; the exceptions are $d=1,2,3,4,6$.}
\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Works cited in the glossary}
\noindent The numbers after a work lead back to the entries of the glossary that name it.\par\medskip
\GRef{1}{Felix Klein, \emph{The Evanston Colloquium: Lectures on Mathematics}, reported by Alexander Ziwet. New York: Macmillan, 1894.\enspace{\sffamily\footnotesize \Go{g-30}{30}}}
\GRef{2}{Mark van Atten and Göran Sundholm, introduction to L.~E.~J.~Brouwer, \emph{The unreliability of the logical principles}, preprint of 5~November 2015.\enspace\href{https://arxiv.org/abs/1511.01113}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-34}{34}}}
\GRef{3}{Yvon Gauthier, \emph{Kronecker in Contemporary Mathematics. General Arithmetic as a Foundational Programme}. Reports on Mathematical Logic 48 (2013), 37--65.\enspace\href{https://doi.org/10.4467/20842589RM.13.002.1254}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-37}{37}, \Go{g-42}{42}}}
\GRef{4}{Jeremy Gray, \emph{Algebraic Geometry between Noether and Noether}. Revue d'histoire des mathématiques 3 (1997), 1--48.\enspace\href{https://www.numdam.org/item/10.24033/rhm.60.pdf}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-1}{1}}}
\GRef{5}{Francis Sowerby Macaulay, \emph{The Algebraic Theory of Modular Systems}. Cambridge: University Press, 1916.\enspace{\sffamily\footnotesize \Go{g-1}{1}, \Go{g-5}{5}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-29}{29}, \Go{g-46}{46}}}
\GRef{6}{Henry B.~Fine, \emph{Kronecker and his arithmetical theory of the algebraic equation}. Bulletin of the New York Mathematical Society 1 (1892), 173--184.\enspace\href{https://doi.org/10.1090/S0002-9904-1892-00065-1}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-1}{1}, \Go{g-3}{3}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-26}{26}, \Go{g-28}{28}, \Go{g-33}{33}, \Go{g-45}{45}}}
\GRef{7}{Harold M.~Edwards, \emph{Kronecker's Arithmetical Theory of Algebraic Quantities}. Jahresbericht der Deutschen Mathematiker-Vereinigung 94 (1992), 130--139.\enspace\href{https://www.math.uni-bielefeld.de/JB_DMV/JB_DMV_094_3.pdf}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-18}{18}}}
\GRef{8}{Harris Hancock, \emph{Foundations of the Theory of Algebraic Numbers}, vol.~I. New York: Macmillan, 1931.\enspace{\sffamily\footnotesize \Go{g-6}{6}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-17}{17}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-44}{44}, \Go{g-46}{46}, \Go{g-51}{51}}}
\GRef{9}{Eugen Netto, \emph{The Theory of Substitutions and Its Applications to Algebra}, revised by the author and translated by Frank Nelson Cole. Ann Arbor: Register Publishing Company, 1892.\enspace{\sffamily\footnotesize \Go{g-8}{8}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-26}{26}}}
\GRef{10}{Leonard Eugene Dickson, \emph{Modern Algebraic Theories}. Chicago: Sanborn, 1926.\enspace{\sffamily\footnotesize \Go{g-1}{1}, \Go{g-11}{11}, \Go{g-23}{23}, \Go{g-26}{26}, \Go{g-34}{34}}}
\GRef{11}{William Snow Burnside and Arthur William Panton, \emph{The Theory of Equations}, second edition. Dublin: Hodges, Figgis, 1886.\enspace{\sffamily\footnotesize \Go{g-23}{23}, \Go{g-29}{29}}}
\GRef{12}{Henry John Stephen Smith, \emph{Report on the Theory of Numbers} (1859--1865), in his \emph{Collected Mathematical Papers}, vol.~I. Oxford: Clarendon Press, 1894.\enspace{\sffamily\footnotesize \Go{g-16}{16}, \Go{g-22}{22}, \Go{g-24}{24}, \Go{g-35}{35}, \Go{g-38}{38}, \Go{g-44}{44}, \Go{g-50}{50}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-55}{55}}}
\GRef{13}{George Ballard Mathews, \emph{Theory of Numbers}, part~I. Cambridge: Deighton, Bell, 1892.\enspace{\sffamily\footnotesize \Go{g-38}{38}, \Go{g-53}{53}}}
\GRef{14}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}. New York: Macmillan, 1910.\enspace{\sffamily\footnotesize \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-18}{18}, \Go{g-24}{24}, \Go{g-35}{35}, \Go{g-51}{51}, \Go{g-53}{53}, \Go{g-55}{55}}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This is the whole of the book that Leopold Kronecker published in Berlin with G.~Reimer in 1882, in the original languages and in English: the dedication to Kummer, the treatise \emph{Grundzüge einer arithmetischen Theorie der algebraischen Grössen} (pp.~1--122) and the dissertation \emph{De unitatibus complexis} (pp.~123--174). Of the dissertation \S\S~1--16 had been printed in 1845. \S\S~17--20 appeared here for the first time, as the note on \Go{e-f-123}{p.~123} says. The treatise also came out in the \emph{Journal für die reine und angewandte Mathematik} 92 (1882), pp.~1--122, and the dissertation in vol.~93, pp.~1--52. The treatise was printed again in volume~II of Kronecker's \emph{Werke}, edited by Kurt Hensel, pp.~237--387, with other page numbers.\par

\Subhead{The author}
\noindent Leopold Kronecker was born in Liegnitz, now Legnica, on 7~December 1823 and died in Berlin on 29~December 1891. Kummer was his teacher at the school in Liegnitz, and later his colleague in Berlin; the \Go{e-ded}{dedication} tells what Kronecker owed him. When the dissertation was approved, on Dirichlet's judgment, Kronecker was twenty-one.\par

\Subhead{\AtKey{english}Earlier translations and studies}
\noindent We found no complete English translation of either work. We know of two passages of the treatise that have been in English before:\par\smallskip
\noindent\hangindent=1.5em\hangafter=1 \Go{e-de4}{\S~4}, pp.~10--11, where Kronecker asks for a method that decides whether a function is irreducible, with his note: Mark van Atten and Göran Sundholm, introduction to L.~E.~J.~Brouwer, \emph{The unreliability of the logical principles}, \S~11, notes 40 and~41 (\href{https://arxiv.org/abs/1511.01113}{arXiv:1511.01113}).\par
\noindent\hangindent=1.5em\hangafter=1 \Go{e-de22}{\S~22}, pp.~86, 91 and~92, the statements X, X$^0$ and XIII$^0$, in a shortened form: Yvon Gauthier, \emph{Kronecker in Contemporary Mathematics. General Arithmetic as a Foundational Programme}, Reports on Mathematical Logic 48 (2013), pp.~42--43 and~48 (\href{https://doi.org/10.4467/20842589RM.13.002.1254}{doi:10.4467/20842589RM.13.002.1254}).\par\smallskip
\noindent Henry B.~Fine, who had met Kronecker, retold \S\S~1--13 in English in 1892, with many of the formulas: \emph{Kronecker and his arithmetical theory of the algebraic equation} (\href{https://doi.org/10.1090/S0002-9904-1892-00065-1}{Bulletin of the New York Mathematical Society 1}, pp.~173--184). Harold M.~Edwards spoke on the book a hundred years after Kronecker's death: \emph{Kronecker's Arithmetical Theory of Algebraic Quantities}, \href{https://www.math.uni-bielefeld.de/JB_DMV/JB_DMV_094_3.pdf}{Jahresbericht der Deutschen Mathematiker-Vereinigung 94} (1992), pp.~130--139. A full study is Erwan Penchèvre, \emph{La théorie arithmétique des grandeurs algébriques de Kronecker (1882)} (\href{https://arxiv.org/abs/1801.04327}{arXiv:1801.04327}, 2018).\par
\noindent Our translation was made without these works. On 29~December 2026 they were read beside it. Fine's words are in the \Go{glossary}{glossary}, and most of them are ours too, such as \emph{genus}, \emph{affect} and \emph{association}. As Edwards does, we write \emph{polynomial} for \emph{ganze Function}, where Fine has \emph{integral function}, and \emph{algebraic integer}. Penchèvre found the misprint on \Go{e-f-33}{p.~33}. Seven of the \Go{misprints}{remarks} come from this reading. Two larger works we have not read: Jules Molk's commentary in French, \href{https://doi.org/10.1007/BF02400412}{Acta mathematica 6} (1885), pp.~1--165, and Edwards's \emph{Divisor Theory} (Boston: Birkhäuser, 1990).\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of every section in both languages. The words at the head of a page open the same section in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation the number stands beside the line in which the page begins, to within a few words. The \Go{symbols}{guide to the notation} explains Kronecker's signs, the \Go{glossary}{glossary} his words.\par

\Subhead{The German and Latin text}
\noindent The text is an AI transcription. It was read against photographs of the print page by page, twice. Mistakes had been put into it on purpose, and the readers were not told; in the second reading they found 171 of 178. The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints}, 26 in all, are listed with their corrections.\par

\Subhead{The English text}
\noindent The English text is an AI translation, made from the text of this edition. The model was told to imagine the author speaking today: every sentence translated in full and clear at the first reading, the author's images kept, the English as formal as the author meant to sound, and nothing added. The instructions in full are \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/blob/main/editions/kronecker/how_it_was_made.yaml}{on GitHub}. A program compared the formulas, page marks and notes with the original. The whole translation was then read beside the original, paragraph by paragraph, and corrected. Mistakes had been put in for this reading too: in pp.~1--29 all 18 were found, and in the rest of this book and three others 58 of~60.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent Pages 1--29 were transcribed by ChatGPT in June 2026; the model was not recorded. OpenAI GPT-6.2 Sol at reasoning effort max transcribed pp.~30--174 on 27~December 2026, in ten parts, and translated them; on the same day it made a new translation of the title pages, the contents and pp.~1--29. OpenAI GPT-6.3 Astra at reasoning effort max (Codex) prepared the title page and put the parts together. Claude Sonnet 5.6 at effort medium read the transcription against the print, in nine runs each time, and Claude Opus 5.5 at effort high decided the doubtful places. Claude Opus 5.5 at effort medium, in three runs, read the English of pp.~30--174 beside the original, Claude Opus 5.6 at effort max that of pp.~1--29.
The translator and the readers noted places where the book itself seemed wrong. Claude Opus 5.5 at effort high looked them up in the photographs, and other runs of Claude Opus 5.5 and 5.6 at effort high tried to refute each correction by calculation. Claude Opus 5.6 at effort max decided what remained, added the misprints it found itself, made the glossary, the guide to the notation and the remarks, and set the reader. On 29~December it read the earlier translations and studies, changed about 240 places of the English after them, and added one misprint and seven remarks.\par\smallskip
\noindent The first transcription follows the \href{https://archive.org/details/grundzgeeinerar01krongoog}{copy scanned by Google}, the readings the \href{https://archive.org/details/grundarithmetisc00kronrich}{copy of the University of California}, both at the Internet Archive. The title page is that of the \href{https://doi.org/10.3931/e-rara-101354}{copy of the ETH Library in Zurich}. The photographs are not reproduced. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/kronecker}{on GitHub}.\par\smallskip
\noindent The book is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}